\documentclass[11pt]{article}
\usepackage[a4paper,left=23mm,right=23mm,top=24mm,bottom=22mm,headheight=16pt,headsep=13pt,footskip=27pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,textcomp}
\usepackage[scaled=.98]{XCharter}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,etoolbox,newunicodechar,needspace,array,longtable,booktabs,multirow,graphicx,xcolor,tikz}
\usepackage[xcharter,scaled=.98]{newtxmath}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{multicol}
\usepackage{paracol}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\usepackage[user,abspage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{devasource}
\input{style}
\makeatletter
\Bothfalse\newif\ifWithSa\newif\ifSan
\renewcommand{\ENset}{\normalfont\fontsize{11.4}{16.4}\selectfont\parindent=0pt\parskip=0pt\tolerance=900\emergencystretch=1.8em\relax}
\renewcommand{\SAset}{\normalfont\fontsize{12}{18.8}\selectfont\parindent=0pt\parskip=0pt\tolerance=3000\emergencystretch=1.6em\hyphenpenalty=20\exhyphenpenalty=5000\spaceskip=.31em plus .2em minus .09em\relax}
\newcommand{\WideText}{\newgeometry{left=27mm,right=27mm,top=25mm,bottom=25mm,headheight=16pt,headsep=14pt,footskip=28pt}}
\renewcommand{\RowC}[2]{\ifSan#2\else#1\fi\vskip\RowGap}
\newcommand{\InBar}[1]{\vskip 6pt{\color{Ochre}\Barred{#1}}\vskip 13pt}
\newcommand{\VerseSa}[3]{{\SAset\fontsize{#1}{#2}\selectfont\color{Ink}\raggedright\hyphenpenalty=5000\interlinepenalty=10000\noindent\strut#3\strut\par}}
\renewcommand{\VerseA}[2]{\needspace{6\baselineskip}\ifSan\InBar{\VerseSa{13.6}{21}{#2}}\else\InBar{{\let\PrSa\@gobbletwo\VerseSa{13.4}{20.6}{#2}}\nobreak\vskip 4pt{\ENset\fontsize{13}{18}\selectfont\color{Ink}\interlinepenalty=10000\noindent\strut#1\strut\par}}\fi}

\renewcommand{\HeadGap}[2]{\vskip #1pt\needspace{#2\baselineskip}}
\renewcommand{\HeadB}[6]{\par\clearpage\ifSan\Drop{s-#1}{1}{#2}\SAhead{\fontsize{21}{31}\selectfont\color{Ink}#5}\SAhead{\fontsize{12.6}{19}\selectfont#6}\else\Drop{#1}{0}{#2}\ENhead{\fontsize{21}{26}\selectfont\color{Ink}#3}\vskip 3pt\ENhead{\itshape#4}\fi\vskip 6pt\Rule\vskip 12pt}
\renewcommand{\HeadC}[6]{\HeadGap{20}{10}\ifSan\SAhead{\Drop{s-#1}{2}{#2}{\fontsize{11}{15}\selectfont\color{Ochre}#5}\\\fontsize{15}{22}\selectfont\color{Ink}#6}\else\ENhead{\Drop{#1}{1}{#2}{\sffamily\fontsize{9.4}{12}\selectfont\color{Ochre}#3}\\*[1pt]\fontsize{14}{18}\selectfont\bfseries\color{Ink}#4}\fi\nobreak\vskip\RowGap}

\newcommand{\Beside}[1]{\vadjust{\vbox to 0pt{\vss\hbox to\hsize{#1}\kern\dp\strutbox}}}

\renewcommand{\PrSa}[2]{\leavevmode\AtKey{sa#1}\Beside{\llap{\normalfont\fontsize{9}{10}\selectfont\hyperlink{en#1}{\color{Ochre}\SN{#2}}\hskip 3mm\hskip\PrOut}\hfil}}
\newcommand{\Label}[2]{\hyperlink{#1}{\color{Faint}#2}}
\newcommand{\Mk}[5]{\leavevmode\AtKey{#1}\Beside{\hfil\rlap{\hskip 3.5mm\normalfont\sffamily\fontsize{7.4}{9}\selectfont\ifnum#2>0 \Label{nt#2}{\ifnum#2=#3 note #2\else notes #2--#3\fi}\ifnum#4>0 \enspace\fi\fi\ifnum#4>0 \Label{ft#4}{\ifnum#4=#5 formula #4\else formulas #4--#5\fi}\fi}}}
\newcommand{\NtHead}[3]{\par\addvspace{14pt}\needspace{6\baselineskip}\ENhead{{\sffamily\fontsize{9.4}{12}\selectfont\Go{#1}{#2}}\enspace\bfseries\color{Ink}#3}\nobreak\vskip 5pt}
\newcommand{\AtNum}[2]{\noindent\llap{\AtKey{#1}\normalfont\sffamily\scriptsize\color{Ochre}#2\hskip 3mm}}
\newcommand{\OnPage}[1]{\unskip\nobreak\hskip .5em plus .1em{\sffamily\fontsize{8}{10}\selectfont\hyperlink{#1}{\color{Faint}p.\,\PageFor{#1}}}}
\newcommand{\Nt}[4]{\par{\ENset\fontsize{10.4}{14.4}\selectfont\AtNum{nt#1}{#1}\ifx\relax#3\relax\else{\bfseries\color{Ink}#3}\hskip .5em plus .3em\relax\fi\emergencystretch=4em\relax#4\OnPage{#2}\par}\vskip 4pt}

\renewcommand{\RdP}[1]{\par\noindent\llap{\hbox to 6mm{\normalfont\sffamily\scriptsize\color{Ochre}#1\hss}}}

\makeatother
\input{own}\newunicodechar{ā}{\Uni{0101}{\={a}}}
\newunicodechar{ū}{\Uni{016B}{\={u}}}
\newunicodechar{ō}{\Uni{014D}{\={o}}}
\newunicodechar{ē}{\Uni{0113}{\={e}}}
\newunicodechar{Ā}{\Uni{0100}{\={A}}}
\newunicodechar{ī}{\Uni{012B}{\=\i}}
\newunicodechar{ṭ}{\Uni{1E6D}{\DotB{t}}}
\newunicodechar{ṇ}{\Uni{1E47}{\DotB{n}}}
\newunicodechar{′}{\Uni{2032}{\ensuremath{'}}}
\newunicodechar{″}{\Uni{2033}{\ensuremath{''}}}
\newunicodechar{°}{\Uni{00B0}{\textdegree}}
\newunicodechar{−}{\Uni{2212}{\ensuremath{-}}}
\newunicodechar{×}{\Uni{00D7}{\ensuremath{\times}}}
\newunicodechar{·}{\Uni{00B7}{\textperiodcentered}}
\newunicodechar{²}{\Uni{00B2}{\textsuperscript{2}}}
\newunicodechar{³}{\Uni{00B3}{\textsuperscript{3}}}
\newunicodechar{⁴}{\Uni{2074}{\textsuperscript{4}}}
\newunicodechar{⁵}{\Uni{2075}{\textsuperscript{5}}}
\newunicodechar{½}{\Uni{00BD}{\Vulg{1}{2}}}
\newunicodechar{⅓}{\Uni{2153}{\Vulg{1}{3}}}
\newunicodechar{ǜ}{\Uni{01DC}{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}
\newunicodechar{ǎ}{\Uni{01CE}{\v{a}}}
\newunicodechar{ě}{\Uni{011B}{\v{e}}}
\newunicodechar{ǐ}{\Uni{01D0}{\v{\i}}}
\newunicodechar{ǔ}{\Uni{01D4}{\v{u}}}
\newunicodechar{α}{\Uni{03B1}{\ensuremath{\alpha}}}
\newunicodechar{β}{\Uni{03B2}{\ensuremath{\beta}}}
\newunicodechar{γ}{\Uni{03B3}{\ensuremath{\gamma}}}
\newunicodechar{δ}{\Uni{03B4}{\ensuremath{\delta}}}
\newunicodechar{ε}{\Uni{03B5}{\ensuremath{\varepsilon}}}
\newunicodechar{ζ}{\Uni{03B6}{\ensuremath{\zeta}}}
\newunicodechar{η}{\Uni{03B7}{\ensuremath{\eta}}}
\newunicodechar{θ}{\Uni{03B8}{\ensuremath{\theta}}}
\newunicodechar{ }{~}
\GlyphSourceBegin{TC}{0}{ZONQCM+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<057B> <3000>
<0582> <3007>
<0585> <300A>
<0586> <300B>
<058B> <3010>
<058C> <3011>
<0D44> <3760>
<2527> <4E00>
<2528> <4E01>
<252C> <4E03>
<2531> <4E08>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<2540> <4E11>
<2545> <4E14>
<254A> <4E16>
<254D> <4E19>
<255D> <4E26>
<2565> <4E2D>
<2578> <4E3B>
<2583> <4E43>
<2585> <4E45>
<258E> <4E4B>
<2591> <4E4E>
<25A0> <4E58>
<25A1> <4E59>
<25A6> <4E5D>
<25A9> <4E5F>
<25D0> <4E7E>
<25D7> <4E82>
<25E1> <4E88>
<25E4> <4E8B>
<25E5> <4E8C>
<25E7> <4E8E>
<25EC> <4E91>
<25EE> <4E92>
<25F0> <4E94>
<25FE> <4E9E>
<2601> <4E9F>
<2606> <4EA1>
<2608> <4EA2>
<260B> <4EA4>
<260D> <4EA5>
<260F> <4EA6>
<2619> <4EAC>
<261B> <4EAD>
<2633> <4EBA>
<263A> <4EC1>
<2647> <4ECA>
<264C> <4ECD>
<2655> <4ED5>
<265A> <4ED8>
<2668> <4EE3>
<266C> <4EE5>
<268D> <4EFB>
<2694> <4EFF>
<26A8> <4F0F>
<26DD> <4F38>
<26E2> <4F3C>
<26EE> <4F46>
<26F9> <4F4D>
<26FD> <4F4F>
<2704> <4F55>
<270B> <4F5A>
<270E> <4F5C>
<2731> <4F75>
<2743> <4F7F>
<274F> <4F86>
<2755> <4F8B>
<2764> <4F94>
<2771> <4F9D>
<27A5> <4FBF>
<27AE> <4FC2>
<27BB> <4FCA>
<27D1> <4FDA>
<27D6> <4FDD>
<27F4> <4FF1>
<2800> <4FF8>
<2809> <4FFE>
<2822> <500D>
<2843> <501F>
<2849> <5023>
<284F> <5026>
<2886> <5047>
<288D> <5049>
<28DD> <5076>
<28F7> <5085>
<290C> <5091>
<291D> <5099>
<2951> <50B3>
<2974> <50C5>
<29EB> <5104>
<2A5D> <5143>
<2A62> <5146>
<2A65> <5148>
<2A66> <5149>
<2A69> <514B>
<2A6C> <514C>
endbfchar
100 beginbfchar
<2A6E> <514D>
<2A92> <5165>
<2A96> <5167>
<2A99> <5169>
<2AA0> <516B>
<2AA3> <516C>
<2AA5> <516D>
<2AAB> <5171>
<2AB1> <5176>
<2AB5> <5179>
<2AB9> <517C>
<2ACB> <518A>
<2ACE> <518D>
<2AFA> <51AA>
<2AFC> <51AC>
<2B56> <51E1>
<2B8D> <5206>
<2B8F> <5207>
<2B92> <520A>
<2B93> <520B>
<2BA2> <5217>
<2BAA> <521D>
<2BB5> <5225>
<2BBC> <5229>
<2BD6> <523B>
<2BE6> <5247>
<2BEE> <524D>
<2BF3> <524F>
<2C28> <526F>
<2C2F> <5272>
<2C57> <5289>
<2C78> <529B>
<2C7C> <529F>
<2C7D> <52A0>
<2CCE> <52D8>
<2CCF> <52D9>
<2CD6> <52DD>
<2D0C> <52FE>
<2D32> <5316>
<2D34> <5317>
<2D5B> <532A>
<2D8D> <5341>
<2D8F> <5343>
<2D93> <5347>
<2D94> <5348>
<2D96> <534A>
<2DA2> <5352>
<2DA7> <5357>
<2DAC> <535A>
<2DC7> <536F>
<2DCB> <5371>
<2DD5> <5377>
<2DDC> <537B>
<2DDF> <537D>
<2E0C> <539F>
<2E0D> <53A0>
<2E13> <53A5>
<2E3D> <53BB>
<2E4A> <53C3>
<2E52> <53C8>
<2E56> <53CB>
<2E58> <53CD>
<2E64> <53D6>
<2E66> <53D7>
<2E7B> <53E4>
<2E7C> <53E5>
<2E7D> <53E6>
<2E81> <53EA>
<2E89> <53EF>
<2E8E> <53F3>
<2EA3> <5404>
<2EA7> <5408>
<2EAB> <540C>
<2EAC> <540D>
<2EB1> <5411>
<2EBF> <541B>
<2EEA> <5433>
<2EFA> <543E>
<2F39> <5468>
<2F56> <547C>
<2F57> <547D>
<2F6A> <548C>
<2FB9> <54C1>
<2FDE> <54E1>
<3029> <5510>
<3053> <552F>
<3080> <5546>
<308C> <554F>
<30D9> <5584>
<3125> <55AC>
<3129> <55AE>
<317B> <55DA>
<318D> <55E3>
<31E7> <5617>
<3271> <5668>
<328B> <5676>
<3333> <56D1>
<333D> <56D8>
<3342> <56DB>
<334A> <56E0>
endbfchar
100 beginbfchar
<3373> <56FA>
<3390> <570B>
<339F> <5713>
<33A3> <5716>
<33AC> <571C>
<33B2> <571F>
<33BC> <5728>
<33C6> <5730>
<33E5> <5747>
<33F1> <574E>
<340E> <5764>
<343D> <5782>
<345C> <579B>
<345E> <579C>
<34A0> <57CE>
<35FD> <589E>
<3637> <58C1>
<3686> <58EB>
<3688> <58EC>
<36BF> <590F>
<36CF> <5916>
<36D3> <591A>
<36E6> <5927>
<36EA> <5929>
<36EC> <592A>
<36ED> <592B>
<36F5> <5931>
<36FD> <5937>
<3712> <5947>
<3716> <5949>
<371B> <594E>
<3766> <5973>
<3781> <597D>
<378D> <5982>
<37C4> <5999>
<3841> <59CB>
<395E> <5A41>
<3BA8> <5B30>
<3BEC> <5B50>
<3BFD> <5B5D>
<3BFF> <5B5F>
<3C05> <5B63>
<3C1E> <5B70>
<3C2B> <5B78>
<3C4D> <5B88>
<3C50> <5B89>
<3C54> <5B8B>
<3C6D> <5B97>
<3C6F> <5B98>
<3C73> <5B9A>
<3C75> <5B9B>
<3C77> <5B9C>
<3C84> <5BA4>
<3C97> <5BAE>
<3CA2> <5BB3>
<3CAB> <5BB6>
<3CB2> <5BB9>
<3CC5> <5BC4>
<3CC7> <5BC5>
<3CC9> <5BC6>
<3CCB> <5BC7>
<3CE2> <5BD3>
<3CE8> <5BD6>
<3CFD> <5BDF>
<3D03> <5BE1>
<3D0E> <5BE6>
<3D1B> <5BEB>
<3D35> <5BF6>
<3D37> <5BF8>
<3D4F> <5C07>
<3D50> <5C08>
<3D57> <5C0B>
<3D59> <5C0D>
<3D5D> <5C0F>
<3D62> <5C11>
<3D6B> <5C19>
<3D6C> <5C1A>
<3D7D> <5C24>
<3DA5> <5C3A>
<3DA8> <5C3C>
<3DAA> <5C3E>
<3DC6> <5C4F>
<3DD0> <5C55>
<3DE5> <5C62>
<3DEA> <5C64>
<3DFB> <5C6C>
<3E04> <5C71>
<3E48> <5C91>
<410F> <5DDE>
<411C> <5DE6>
<411E> <5DE7>
<4127> <5DEE>
<412C> <5DF1>
<412D> <5DF2>
<412E> <5DF3>
<413B> <5DFD>
<4143> <5E03>
<4162> <5E19>
<4168> <5E1D>
<417E> <5E2B>
endbfchar
100 beginbfchar
<4190> <5E36>
<4193> <5E38>
<41EE> <5E73>
<41EF> <5E74>
<41F3> <5E76>
<41FE> <5E7C>
<4203> <5E7E>
<4222> <5E8F>
<422B> <5E95>
<4234> <5E9A>
<4248> <5EA6>
<4266> <5EB5>
<4268> <5EB6>
<426B> <5EB7>
<426F> <5EB8>
<428E> <5EC9>
<42CD> <5EE3>
<42FF> <5EFA>
<4324> <5F0F>
<432F> <5F15>
<4333> <5F17>
<4344> <5F1F>
<4353> <5F26>
<4356> <5F27>
<4373> <5F35>
<43BE> <5F59>
<43CD> <5F62>
<43E5> <5F70>
<43E7> <5F71>
<43F9> <5F7C>
<4402> <5F80>
<4409> <5F85>
<4410> <5F8B>
<4413> <5F8C>
<4419> <5F90>
<441A> <5F91>
<4422> <5F97>
<442D> <5F9E>
<443B> <5FA7>
<443E> <5FA9>
<4441> <5FAA>
<444D> <5FAE>
<445B> <5FB7>
<4467> <5FBD>
<446F> <5FC3>
<4471> <5FC5>
<4489> <5FD7>
<44CC> <5FFD>
<44F8> <601D>
<4509> <6027>
<4543> <6050>
<4546> <6052>
<456F> <606A>
<4578> <606F>
<459F> <6089>
<45B1> <6094>
<45C3> <609F>
<461A> <60D1>
<462D> <60DC>
<4633> <60DF>
<4671> <6108>
<4680> <610F>
<4734> <616E>
<47BF> <61B6>
<47E4> <61C9>
<4860> <620A>
<4863> <620C>
<4869> <6210>
<4870> <6216>
<488E> <622A>
<489F> <6234>
<48B2> <623F>
<48B4> <6240>
<48D0> <624B>
<48D3> <624D>
<48F2> <6263>
<491D> <627F>
<492D> <6289>
<4942> <6298>
<4999> <62D8>
<499E> <62DB>
<49D7> <6307>
<49DD> <6309>
<4A09> <6328>
<4A81> <6377>
<4A9F> <6388>
<4AAE> <6392>
<4AD0> <63A5>
<4AD6> <63A8>
<4AD9> <63AA>
<4B26> <63DA>
<4B57> <63F4>
<4CA5> <64B0>
<4CCE> <64C5>
<4CF7> <64DA>
<4DBB> <6536>
<4DC0> <6539>
<4DC9> <653F>
<4DD0> <6545>
<4DEB> <6558>
endbfchar
50 beginbfchar
<4DEC> <6559>
<4DF7> <6562>
<4E11> <6574>
<4E1B> <6578>
<4E35> <6587>
<4E51> <6597>
<4E56> <659B>
<4E58> <659C>
<4E67> <65A5>
<4E72> <65AF>
<4E75> <65B0>
<4E88> <65B9>
<4E8C> <65BC>
<4E90> <65BD>
<4E97> <65C1>
<4EAB> <65CB>
<4EC4> <65D7>
<4EE1> <65E3>
<4EE3> <65E5>
<4EE4> <65E6>
<4EE7> <65E8>
<4F1D> <660C>
<4F20> <660E>
<4F2A> <6613>
<4F2B> <6614>
<4F3A> <661F>
<4F46> <6625>
<4F52> <662F>
<4F6C> <6642>
<4F9E> <6666>
<4FAD> <666F>
<4FBC> <667A>
<4FFD> <66A2>
<5076> <66E9>
<5085> <66F0>
<5087> <66F2>
<5089> <66F4>
<5091> <66F8>
<509A> <66FE>
<50A1> <6700>
<50B1> <6708>
<50B3> <6709>
<50BF> <6712>
<50D3> <671B>
<50D7> <671D>
<E5E3> <58A8>
<F243> <5168>
<F246> <5177>
<F273> <53CA>
<F2F7> <5FDD>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{3000}{057B}{1000}\GC{3007}{0582}{1000}\GC{300A}{0585}{1000}\GC{300B}{0586}{1000}\GC{3010}{058B}{1000}%
\GC{3011}{058C}{1000}\GC{3760}{0D44}{1000}\GC{4E00}{2527}{1000}\GC{4E01}{2528}{1000}\GC{4E03}{252C}{1000}%
\GC{4E08}{2531}{1000}\GC{4E09}{2532}{1000}\GC{4E0A}{2533}{1000}\GC{4E0B}{2534}{1000}\GC{4E0D}{2536}{1000}%
\GC{4E11}{2540}{1000}\GC{4E14}{2545}{1000}\GC{4E16}{254A}{1000}\GC{4E19}{254D}{1000}\GC{4E26}{255D}{1000}%
\GC{4E2D}{2565}{1000}\GC{4E3B}{2578}{1000}\GC{4E43}{2583}{1000}\GC{4E45}{2585}{1000}\GC{4E4B}{258E}{1000}%
\GC{4E4E}{2591}{1000}\GC{4E58}{25A0}{1000}\GC{4E59}{25A1}{1000}\GC{4E5D}{25A6}{1000}\GC{4E5F}{25A9}{1000}%
\GC{4E7E}{25D0}{1000}\GC{4E82}{25D7}{1000}\GC{4E88}{25E1}{1000}\GC{4E8B}{25E4}{1000}\GC{4E8C}{25E5}{1000}%
\GC{4E8E}{25E7}{1000}\GC{4E91}{25EC}{1000}\GC{4E92}{25EE}{1000}\GC{4E94}{25F0}{1000}\GC{4E9E}{25FE}{1000}%
\GC{4E9F}{2601}{1000}\GC{4EA1}{2606}{1000}\GC{4EA2}{2608}{1000}\GC{4EA4}{260B}{1000}\GC{4EA5}{260D}{1000}%
\GC{4EA6}{260F}{1000}\GC{4EAC}{2619}{1000}\GC{4EAD}{261B}{1000}\GC{4EBA}{2633}{1000}\GC{4EC1}{263A}{1000}%
\GC{4ECA}{2647}{1000}\GC{4ECD}{264C}{1000}\GC{4ED5}{2655}{1000}\GC{4ED8}{265A}{1000}\GC{4EE3}{2668}{1000}%
\GC{4EE5}{266C}{1000}\GC{4EFB}{268D}{1000}\GC{4EFF}{2694}{1000}\GC{4F0F}{26A8}{1000}\GC{4F38}{26DD}{1000}%
\GC{4F3C}{26E2}{1000}\GC{4F46}{26EE}{1000}\GC{4F4D}{26F9}{1000}\GC{4F4F}{26FD}{1000}\GC{4F55}{2704}{1000}%
\GC{4F5A}{270B}{1000}\GC{4F5C}{270E}{1000}\GC{4F75}{2731}{1000}\GC{4F7F}{2743}{1000}\GC{4F86}{274F}{1000}%
\GC{4F8B}{2755}{1000}\GC{4F94}{2764}{1000}\GC{4F9D}{2771}{1000}\GC{4FBF}{27A5}{1000}\GC{4FC2}{27AE}{1000}%
\GC{4FCA}{27BB}{1000}\GC{4FDA}{27D1}{1000}\GC{4FDD}{27D6}{1000}\GC{4FF1}{27F4}{1000}\GC{4FF8}{2800}{1000}%
\GC{4FFE}{2809}{1000}\GC{500D}{2822}{1000}\GC{501F}{2843}{1000}\GC{5023}{2849}{1000}\GC{5026}{284F}{1000}%
\GC{5047}{2886}{1000}\GC{5049}{288D}{1000}\GC{5076}{28DD}{1000}\GC{5085}{28F7}{1000}\GC{5091}{290C}{1000}%
\GC{5099}{291D}{1000}\GC{50B3}{2951}{1000}\GC{50C5}{2974}{1000}\GC{5104}{29EB}{1000}\GC{5143}{2A5D}{1000}%
\GC{5146}{2A62}{1000}\GC{5148}{2A65}{1000}\GC{5149}{2A66}{1000}\GC{514B}{2A69}{1000}\GC{514C}{2A6C}{1000}%
\GC{514D}{2A6E}{1000}\GC{5165}{2A92}{1000}\GC{5167}{2A96}{1000}\GC{5168}{F243}{1000}\GC{5169}{2A99}{1000}%
\GC{516B}{2AA0}{1000}\GC{516C}{2AA3}{1000}\GC{516D}{2AA5}{1000}\GC{5171}{2AAB}{1000}\GC{5176}{2AB1}{1000}%
\GC{5177}{F246}{1000}\GC{5179}{2AB5}{1000}\GC{517C}{2AB9}{1000}\GC{518A}{2ACB}{1000}\GC{518D}{2ACE}{1000}%
\GC{51AA}{2AFA}{1000}\GC{51AC}{2AFC}{1000}\GC{51E1}{2B56}{1000}\GC{5206}{2B8D}{1000}\GC{5207}{2B8F}{1000}%
\GC{520A}{2B92}{1000}\GC{520B}{2B93}{1000}\GC{5217}{2BA2}{1000}\GC{521D}{2BAA}{1000}\GC{5225}{2BB5}{1000}%
\GC{5229}{2BBC}{1000}\GC{523B}{2BD6}{1000}\GC{5247}{2BE6}{1000}\GC{524D}{2BEE}{1000}\GC{524F}{2BF3}{1000}%
\GC{526F}{2C28}{1000}\GC{5272}{2C2F}{1000}\GC{5289}{2C57}{1000}\GC{529B}{2C78}{1000}\GC{529F}{2C7C}{1000}%
\GC{52A0}{2C7D}{1000}\GC{52D8}{2CCE}{1000}\GC{52D9}{2CCF}{1000}\GC{52DD}{2CD6}{1000}\GC{52FE}{2D0C}{1000}%
\GC{5316}{2D32}{1000}\GC{5317}{2D34}{1000}\GC{532A}{2D5B}{1000}\GC{5341}{2D8D}{1000}\GC{5343}{2D8F}{1000}%
\GC{5347}{2D93}{1000}\GC{5348}{2D94}{1000}\GC{534A}{2D96}{1000}\GC{5352}{2DA2}{1000}\GC{5357}{2DA7}{1000}%
\GC{535A}{2DAC}{1000}\GC{536F}{2DC7}{1000}\GC{5371}{2DCB}{1000}\GC{5377}{2DD5}{1000}\GC{537B}{2DDC}{1000}%
\GC{537D}{2DDF}{1000}\GC{539F}{2E0C}{1000}\GC{53A0}{2E0D}{1000}\GC{53A5}{2E13}{1000}\GC{53BB}{2E3D}{1000}%
\GC{53C3}{2E4A}{1000}\GC{53C8}{2E52}{1000}\GC{53CA}{F273}{1000}\GC{53CB}{2E56}{1000}\GC{53CD}{2E58}{1000}%
\GC{53D6}{2E64}{1000}\GC{53D7}{2E66}{1000}\GC{53E4}{2E7B}{1000}\GC{53E5}{2E7C}{1000}\GC{53E6}{2E7D}{1000}%
\GC{53EA}{2E81}{1000}\GC{53EF}{2E89}{1000}\GC{53F3}{2E8E}{1000}\GC{5404}{2EA3}{1000}\GC{5408}{2EA7}{1000}%
\GC{540C}{2EAB}{1000}\GC{540D}{2EAC}{1000}\GC{5411}{2EB1}{1000}\GC{541B}{2EBF}{1000}\GC{5433}{2EEA}{1000}%
\GC{543E}{2EFA}{1000}\GC{5468}{2F39}{1000}\GC{547C}{2F56}{1000}\GC{547D}{2F57}{1000}\GC{548C}{2F6A}{1000}%
\GC{54C1}{2FB9}{1000}\GC{54E1}{2FDE}{1000}\GC{5510}{3029}{1000}\GC{552F}{3053}{1000}\GC{5546}{3080}{1000}%
\GC{554F}{308C}{1000}\GC{5584}{30D9}{1000}\GC{55AC}{3125}{1000}\GC{55AE}{3129}{1000}\GC{55DA}{317B}{1000}%
\GC{55E3}{318D}{1000}\GC{5617}{31E7}{1000}\GC{5668}{3271}{1000}\GC{5676}{328B}{1000}\GC{56D1}{3333}{1000}%
\GC{56D8}{333D}{1000}\GC{56DB}{3342}{1000}\GC{56E0}{334A}{1000}\GC{56FA}{3373}{1000}\GC{570B}{3390}{1000}%
\GC{5713}{339F}{1000}\GC{5716}{33A3}{1000}\GC{571C}{33AC}{1000}\GC{571F}{33B2}{1000}\GC{5728}{33BC}{1000}%
\GC{5730}{33C6}{1000}\GC{5747}{33E5}{1000}\GC{574E}{33F1}{1000}\GC{5764}{340E}{1000}\GC{5782}{343D}{1000}%
\GC{579B}{345C}{1000}\GC{579C}{345E}{1000}\GC{57CE}{34A0}{1000}\GC{589E}{35FD}{1000}\GC{58A8}{E5E3}{1000}%
\GC{58C1}{3637}{1000}\GC{58EB}{3686}{1000}\GC{58EC}{3688}{1000}\GC{590F}{36BF}{1000}\GC{5916}{36CF}{1000}%
\GC{591A}{36D3}{1000}\GC{5927}{36E6}{1000}\GC{5929}{36EA}{1000}\GC{592A}{36EC}{1000}\GC{592B}{36ED}{1000}%
\GC{5931}{36F5}{1000}\GC{5937}{36FD}{1000}\GC{5947}{3712}{1000}\GC{5949}{3716}{1000}\GC{594E}{371B}{1000}%
\GC{5973}{3766}{1000}\GC{597D}{3781}{1000}\GC{5982}{378D}{1000}\GC{5999}{37C4}{1000}\GC{59CB}{3841}{1000}%
\GC{5A41}{395E}{1000}\GC{5B30}{3BA8}{1000}\GC{5B50}{3BEC}{1000}\GC{5B5D}{3BFD}{1000}\GC{5B5F}{3BFF}{1000}%
\GC{5B63}{3C05}{1000}\GC{5B70}{3C1E}{1000}\GC{5B78}{3C2B}{1000}\GC{5B88}{3C4D}{1000}\GC{5B89}{3C50}{1000}%
\GC{5B8B}{3C54}{1000}\GC{5B97}{3C6D}{1000}\GC{5B98}{3C6F}{1000}\GC{5B9A}{3C73}{1000}\GC{5B9B}{3C75}{1000}%
\GC{5B9C}{3C77}{1000}\GC{5BA4}{3C84}{1000}\GC{5BAE}{3C97}{1000}\GC{5BB3}{3CA2}{1000}\GC{5BB6}{3CAB}{1000}%
\GC{5BB9}{3CB2}{1000}\GC{5BC4}{3CC5}{1000}\GC{5BC5}{3CC7}{1000}\GC{5BC6}{3CC9}{1000}\GC{5BC7}{3CCB}{1000}%
\GC{5BD3}{3CE2}{1000}\GC{5BD6}{3CE8}{1000}\GC{5BDF}{3CFD}{1000}\GC{5BE1}{3D03}{1000}\GC{5BE6}{3D0E}{1000}%
\GC{5BEB}{3D1B}{1000}\GC{5BF6}{3D35}{1000}\GC{5BF8}{3D37}{1000}\GC{5C07}{3D4F}{1000}\GC{5C08}{3D50}{1000}%
\GC{5C0B}{3D57}{1000}\GC{5C0D}{3D59}{1000}\GC{5C0F}{3D5D}{1000}\GC{5C11}{3D62}{1000}\GC{5C19}{3D6B}{1000}%
\GC{5C1A}{3D6C}{1000}\GC{5C24}{3D7D}{1000}\GC{5C3A}{3DA5}{1000}\GC{5C3C}{3DA8}{1000}\GC{5C3E}{3DAA}{1000}%
\GC{5C4F}{3DC6}{1000}\GC{5C55}{3DD0}{1000}\GC{5C62}{3DE5}{1000}\GC{5C64}{3DEA}{1000}\GC{5C6C}{3DFB}{1000}%
\GC{5C71}{3E04}{1000}\GC{5C91}{3E48}{1000}\GC{5DDE}{410F}{1000}\GC{5DE6}{411C}{1000}\GC{5DE7}{411E}{1000}%
\GC{5DEE}{4127}{1000}\GC{5DF1}{412C}{1000}\GC{5DF2}{412D}{1000}\GC{5DF3}{412E}{1000}\GC{5DFD}{413B}{1000}%
\GC{5E03}{4143}{1000}\GC{5E19}{4162}{1000}\GC{5E1D}{4168}{1000}\GC{5E2B}{417E}{1000}\GC{5E36}{4190}{1000}%
\GC{5E38}{4193}{1000}\GC{5E73}{41EE}{1000}\GC{5E74}{41EF}{1000}\GC{5E76}{41F3}{1000}\GC{5E7C}{41FE}{1000}%
\GC{5E7E}{4203}{1000}\GC{5E8F}{4222}{1000}\GC{5E95}{422B}{1000}\GC{5E9A}{4234}{1000}\GC{5EA6}{4248}{1000}%
\GC{5EB5}{4266}{1000}\GC{5EB6}{4268}{1000}\GC{5EB7}{426B}{1000}\GC{5EB8}{426F}{1000}\GC{5EC9}{428E}{1000}%
\GC{5EE3}{42CD}{1000}\GC{5EFA}{42FF}{1000}\GC{5F0F}{4324}{1000}\GC{5F15}{432F}{1000}\GC{5F17}{4333}{1000}%
\GC{5F1F}{4344}{1000}\GC{5F26}{4353}{1000}\GC{5F27}{4356}{1000}\GC{5F35}{4373}{1000}\GC{5F59}{43BE}{1000}%
\GC{5F62}{43CD}{1000}\GC{5F70}{43E5}{1000}\GC{5F71}{43E7}{1000}\GC{5F7C}{43F9}{1000}\GC{5F80}{4402}{1000}%
\GC{5F85}{4409}{1000}\GC{5F8B}{4410}{1000}\GC{5F8C}{4413}{1000}\GC{5F90}{4419}{1000}\GC{5F91}{441A}{1000}%
\GC{5F97}{4422}{1000}\GC{5F9E}{442D}{1000}\GC{5FA7}{443B}{1000}\GC{5FA9}{443E}{1000}\GC{5FAA}{4441}{1000}%
\GC{5FAE}{444D}{1000}\GC{5FB7}{445B}{1000}\GC{5FBD}{4467}{1000}\GC{5FC3}{446F}{1000}\GC{5FC5}{4471}{1000}%
\GC{5FD7}{4489}{1000}\GC{5FDD}{F2F7}{1000}\GC{5FFD}{44CC}{1000}\GC{601D}{44F8}{1000}\GC{6027}{4509}{1000}%
\GC{6050}{4543}{1000}\GC{6052}{4546}{1000}\GC{606A}{456F}{1000}\GC{606F}{4578}{1000}\GC{6089}{459F}{1000}%
\GC{6094}{45B1}{1000}\GC{609F}{45C3}{1000}\GC{60D1}{461A}{1000}\GC{60DC}{462D}{1000}\GC{60DF}{4633}{1000}%
\GC{6108}{4671}{1000}\GC{610F}{4680}{1000}\GC{616E}{4734}{1000}\GC{61B6}{47BF}{1000}\GC{61C9}{47E4}{1000}%
\GC{620A}{4860}{1000}\GC{620C}{4863}{1000}\GC{6210}{4869}{1000}\GC{6216}{4870}{1000}\GC{622A}{488E}{1000}%
\GC{6234}{489F}{1000}\GC{623F}{48B2}{1000}\GC{6240}{48B4}{1000}\GC{624B}{48D0}{1000}\GC{624D}{48D3}{1000}%
\GC{6263}{48F2}{1000}\GC{627F}{491D}{1000}\GC{6289}{492D}{1000}\GC{6298}{4942}{1000}\GC{62D8}{4999}{1000}%
\GC{62DB}{499E}{1000}\GC{6307}{49D7}{1000}\GC{6309}{49DD}{1000}\GC{6328}{4A09}{1000}\GC{6377}{4A81}{1000}%
\GC{6388}{4A9F}{1000}\GC{6392}{4AAE}{1000}\GC{63A5}{4AD0}{1000}\GC{63A8}{4AD6}{1000}\GC{63AA}{4AD9}{1000}%
\GC{63DA}{4B26}{1000}\GC{63F4}{4B57}{1000}\GC{64B0}{4CA5}{1000}\GC{64C5}{4CCE}{1000}\GC{64DA}{4CF7}{1000}%
\GC{6536}{4DBB}{1000}\GC{6539}{4DC0}{1000}\GC{653F}{4DC9}{1000}\GC{6545}{4DD0}{1000}\GC{6558}{4DEB}{1000}%
\GC{6559}{4DEC}{1000}\GC{6562}{4DF7}{1000}\GC{6574}{4E11}{1000}\GC{6578}{4E1B}{1000}\GC{6587}{4E35}{1000}%
\GC{6597}{4E51}{1000}\GC{659B}{4E56}{1000}\GC{659C}{4E58}{1000}\GC{65A5}{4E67}{1000}\GC{65AF}{4E72}{1000}%
\GC{65B0}{4E75}{1000}\GC{65B9}{4E88}{1000}\GC{65BC}{4E8C}{1000}\GC{65BD}{4E90}{1000}\GC{65C1}{4E97}{1000}%
\GC{65CB}{4EAB}{1000}\GC{65D7}{4EC4}{1000}\GC{65E3}{4EE1}{1000}\GC{65E5}{4EE3}{1000}\GC{65E6}{4EE4}{1000}%
\GC{65E8}{4EE7}{1000}\GC{660C}{4F1D}{1000}\GC{660E}{4F20}{1000}\GC{6613}{4F2A}{1000}\GC{6614}{4F2B}{1000}%
\GC{661F}{4F3A}{1000}\GC{6625}{4F46}{1000}\GC{662F}{4F52}{1000}\GC{6642}{4F6C}{1000}\GC{6666}{4F9E}{1000}%
\GC{666F}{4FAD}{1000}\GC{667A}{4FBC}{1000}\GC{66A2}{4FFD}{1000}\GC{66E9}{5076}{1000}\GC{66F0}{5085}{1000}%
\GC{66F2}{5087}{1000}\GC{66F4}{5089}{1000}\GC{66F8}{5091}{1000}\GC{66FE}{509A}{1000}\GC{6700}{50A1}{1000}%
\GC{6708}{50B1}{1000}\GC{6709}{50B3}{1000}\GC{6712}{50BF}{1000}\GC{671B}{50D3}{1000}\GC{671D}{50D7}{1000}%
\GlyphSourceBegin{TC}{1}{UZWIIF+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<50DA> <671F>
<50F0> <672A>
<50F1> <672B>
<50F3> <672C>
<50F9> <6731>
<5121> <674E>
<5131> <675C>
<514C> <6771>
<5162> <677E>
<517F> <6790>
<51DC> <67D0>
<5255> <6821>
<527B> <6839>
<5293> <6848>
<52E8> <6881>
<52F1> <6885>
<530B> <6893>
<5317> <689D>
<548C> <696D>
<549E> <6975>
<5576> <69EA>
<5663> <6A6B>
<57B1> <6B21>
<57CB> <6B32>
<57E0> <6B3D>
<57F2> <6B46>
<57FA> <6B49>
<5825> <6B5F>
<582C> <6B62>
<582D> <6B63>
<582F> <6B64>
<5831> <6B65>
<5850> <6B78>
<5865> <6B86>
<5869> <6B8A>
<58E0> <6BCD>
<58E4> <6BCF>
<58F1> <6BD4>
<5916> <6BEB>
<5954> <6C0F>
<5957> <6C10>
<598F> <6C34>
<599E> <6C42>
<59C8> <6C5D>
<59D8> <6C6A>
<5A18> <6C92>
<5A1E> <6C96>
<5A2F> <6CA1>
<5A65> <6CC9>
<5A77> <6CD5>
<5A8D> <6CE2>
<5A97> <6CE8>
<5AA5> <6CF0>
<5AC6> <6D0B>
<5AC9> <6D0E>
<5AFB> <6D32>
<5B01> <6D35>
<5B12> <6D41>
<5B6F> <6D88>
<5BCF> <6DC6>
<5C24> <6DF1>
<5C31> <6DF7>
<5C46> <6E05>
<5C61> <6E1B>
<5C80> <6E2C>
<5CA1> <6E3E>
<5CCC> <6E56>
<5CF4> <6E6E>
<5D2B> <6E96>
<5D46> <6EA5>
<5DEF> <6EFF>
<5E17> <6F14>
<5E31> <6F22>
<5E57> <6F38>
<5F76> <6FDF>
<5F8E> <6FEB>
<61B3> <7109>
<61E5> <7121>
<620F> <7136>
<627B> <7169>
<62DA> <7199>
<6316> <71B1>
<642A> <7230>
<642D> <7232>
<643E> <723E>
<6482> <725B>
<64AC> <7279>
<65CD> <7336>
<6628> <7368>
<6665> <7387>
<6668> <7389>
<666A> <738B>
<66C1> <73CD>
<6712> <7406>
<675E> <7433>
<67C0> <746A>
<6840> <74B0>
<6928> <7518>
<692C> <751A>
<6933> <751F>
endbfchar
100 beginbfchar
<693F> <7528>
<6944> <752B>
<694D> <7530>
<694E> <7531>
<694F> <7532>
<6950> <7533>
<6987> <7559>
<699F> <7567>
<69A5> <756B>
<69AE> <7570>
<69B6> <7576>
<69CE> <7587>
<69D9> <758F>
<69DC> <7591>
<6A37> <75C5>
<6A62> <75DB>
<6BAE> <7678>
<6BB3> <767C>
<6BB4> <767D>
<6BB5> <767E>
<6BC0> <7686>
<6BC1> <7687>
<6C23> <76C8>
<6C27> <76CA>
<6C28> <76CB>
<6C40> <76DB>
<6C4A> <76E1>
<6C4E> <76E3>
<6C62> <76EE>
<6C6C> <76F4>
<6C72> <76F8>
<6C83> <7701>
<6CA9> <771E>
<6DEB> <77E2>
<6DEE> <77E3>
<6DF1> <77E5>
<6E0B> <77F3>
<6F2B> <78BA>
<6F88> <78EC>
<700F> <793A>
<7044> <7956>
<70F2> <79AE>
<7127> <79CB>
<7131> <79D2>
<713C> <79D8>
<7143> <79DD>
<7152> <79E6>
<7159> <79EA>
<71EF> <7A3F>
<71FC> <7A46>
<720A> <7A4D>
<7256> <7A76>
<7260> <7A7A>
<72DE> <7AAE>
<7325> <7AC7>
<732F> <7ACA>
<7331> <7ACB>
<7356> <7ADF>
<7358> <7AE0>
<7360> <7AE3>
<7364> <7AE5>
<737A> <7AEF>
<73E0> <7B26>
<73EF> <7B2C>
<7424> <7B49>
<74C2> <7B95>
<74C6> <7B97>
<74DD> <7BA1>
<7515> <7BC0>
<75EC> <7C21>
<764A> <7C4D>
<773E> <7CBE>
<77DB> <7D04>
<77DF> <7D06>
<7835> <7D2F>
<7846> <7D39>
<7859> <7D42>
<787E> <7D55>
<78F9> <7D93>
<792F> <7DAB>
<7986> <7DD2>
<7995> <7DDA>
<79A8> <7DE3>
<79B3> <7DE8>
<79C3> <7DEF>
<7A6A> <7E3D>
<7A72> <7E41>
<7AF2> <7E7C>
<7B15> <7E8C>
<7C47> <7F6E>
<7C6E> <7F83>
<7C71> <7F85>
<7C82> <7F8E>
<7CAF> <7FA9>
<7D0B> <7FD2>
<7D6C> <7FFB>
<7D7B> <8001>
<7D7E> <8003>
<7D81> <8005>
<7D8C> <800C>
endbfchar
100 beginbfchar
<7DBE> <8026>
<7DDC> <8033>
<7E20> <8056>
<7E32> <805E>
<7E53> <806F>
<7EBB> <80A1>
<7EDD> <80B1>
<7EFE> <80C3>
<7F11> <80CC>
<7F48> <80E5>
<7F7B> <80FD>
<7FAC> <8117>
<8069> <8170>
<8172> <81E3>
<817F> <81EA>
<818F> <81F3>
<8192> <81F4>
<819E> <81FA>
<81A1> <81FB>
<81B5> <8207>
<81B6> <8208>
<81B9> <8209>
<81BC> <820A>
<81C0> <820D>
<81DB> <821B>
<81DE> <821C>
<82AD> <826E>
<82AF> <826F>
<8390> <82DF>
<83A1> <82E5>
<83A3> <82E6>
<840A> <8317>
<8448> <8332>
<847D> <8349>
<8542> <83AB>
<855A> <83BD>
<864E> <842C>
<8695> <8449>
<86B5> <8457>
<86D0> <8462>
<86D2> <8463>
<8750> <8499>
<87D1> <84CB>
<88F6> <8543>
<8A50> <85CE>
<8A53> <85CF>
<8ABD> <85F9>
<8AE7> <860A>
<8BA5> <865B>
<8BB0> <865F>
<8F04> <884C>
<8F05> <884D>
<8F0F> <8853>
<8F23> <8861>
<8F2E> <8868>
<8F66> <8881>
<9019> <88DC>
<919B> <897F>
<919F> <8981>
<91A8> <8986>
<91AD> <8988>
<91B2> <898B>
<91C2> <8996>
<91E5> <89AA>
<9202> <89BD>
<9209> <89C0>
<921B> <89D2>
<922F> <89DA>
<9242> <89E3>
<9265> <89F4>
<9280> <8A00>
<928F> <8A08>
<929A> <8A0E>
<92AC> <8A16>
<92B1> <8A18>
<92D7> <8A2A>
<92DE> <8A2D>
<92FA> <8A3B>
<9314> <8A46>
<9346> <8A5E>
<9356> <8A66>
<9372> <8A73>
<93A4> <8A8C>
<93BE> <8A98>
<93CA> <8A9E>
<93CE> <8AA0>
<93D7> <8AA4>
<93E6> <8AAA>
<93F4> <8AB0>
<93F7> <8AB2>
<942E> <8ACB>
<9448> <8AD6>
<9496> <8AF8>
<94B1> <8B02>
<94B4> <8B04>
<9512> <8B28>
<953A> <8B39>
<955E> <8B49>
<9578> <8B54>
<9585> <8B58>
endbfchar
100 beginbfchar
<95BA> <8B6F>
<95E2> <8B80>
<95FA> <8B8A>
<96D9> <8C41>
<96E7> <8C48>
<9713> <8C61>
<977A> <8CA0>
<978D> <8CAB>
<97B6> <8CC7>
<97E0> <8CE2>
<97EC> <8CEA>
<9801> <8CF8>
<988B> <8D64>
<98C3> <8D85>
<98CA> <8D8A>
<98E5> <8D99>
<991D> <8DB3>
<9941> <8DCB>
<9972> <8DEF>
<9B43> <8EF8>
<9B4F> <8F03>
<9B57> <8F09>
<9B67> <8F14>
<9B9E> <8F2F>
<9BD1> <8F49>
<9C40> <8F9B>
<9C68> <8FB0>
<9C6E> <8FB2>
<9C9C> <8FC4>
<9CBD> <8FD1>
<9CEC> <8FE5>
<9CF3> <8FE8>
<9D01> <8FED>
<9D09> <8FF0>
<9D37> <9000>
<9D61> <9010>
<9D7D> <901A>
<9D9C> <9023>
<9DB4> <902E>
<9DC0> <9032>
<9DD9> <903C>
<9DEA> <9042>
<9DF7> <9047>
<9E0B> <904E>
<9E1B> <9053>
<9E22> <9055>
<9E34> <905C>
<9E3B> <905E>
<9E3F> <9060>
<9E59> <9069>
<9E70> <9072>
<9E8A> <907A>
<9EB9> <908A>
<9EE3> <90A2>
<9EF0> <90AA>
<9F23> <90CE>
<9F3F> <90E1>
<9F49> <90E8>
<9F53> <90ED>
<9F6B> <90FD>
<9F80> <9109>
<A003> <9149>
<A128> <91C7>
<A12E> <91CB>
<A130> <91CD>
<A131> <91CE>
<A132> <91CF>
<A134> <91D0>
<A135> <91D1>
<A141> <91DD>
<A192> <9214>
<A236> <9285>
<A27A> <92B3>
<A307> <9304>
<A350> <932F>
<A3D5> <937C>
<A565> <9451>
<A6BC> <9577>
<A6C8> <9580>
<A6D4> <958B>
<A6DF> <9592>
<A6E1> <9593>
<A704> <95A9>
<A754> <95D5>
<A767> <95E1>
<A7BD> <962E>
<A7DB> <9644>
<A7E7> <964D>
<A7EC> <9650>
<A809> <9664>
<A823> <9673>
<A836> <967D>
<A845> <9685>
<A847> <9686>
<A851> <968B>
<A860> <9694>
<A86D> <969B>
<A884> <96A8>
<A897> <96B1>
<A8C0> <96C5>
endbfchar
47 beginbfchar
<A8E3> <96D6>
<A8EB> <96D9>
<A901> <96E2>
<A903> <96E3>
<A921> <96F2>
<A929> <96F6>
<A955> <9707>
<A979> <9716>
<A9F8> <9748>
<AA22> <975C>
<AA26> <975E>
<AA31> <9761>
<AA33> <9762>
<AA3C> <9769>
<AB3A> <97F6>
<AB50> <9801>
<AB53> <9803>
<AB57> <9806>
<AB59> <9808>
<ABC5> <984C>
<ABE2> <985E>
<ABF4> <9867>
<AC01> <986F>
<ACAD> <98DF>
<AD3F> <9918>
<AE42> <9996>
<AE46> <9999>
<B144> <9B2F>
<B194> <9B4F>
<B1B0> <9B5A>
<B1D0> <9B6F>
<B205> <9B91>
<B741> <9EC3>
<B76E> <9ED8>
<B77A> <9EDE>
<B868> <9F4A>
<B86C> <9F4B>
<B8AC> <9F61>
<B909> <9F8D>
<E666> <FF08>
<E667> <FF09>
<E678> <FF1A>
<E67B> <FF1D>
<F47B> <8087>
<F512> <8D77>
<F515> <8DDD>
<F64F> <FF0C>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{671F}{50DA}{1000}\GC{672A}{50F0}{1000}\GC{672B}{50F1}{1000}\GC{672C}{50F3}{1000}\GC{6731}{50F9}{1000}%
\GC{674E}{5121}{1000}\GC{675C}{5131}{1000}\GC{6771}{514C}{1000}\GC{677E}{5162}{1000}\GC{6790}{517F}{1000}%
\GC{67D0}{51DC}{1000}\GC{6821}{5255}{1000}\GC{6839}{527B}{1000}\GC{6848}{5293}{1000}\GC{6881}{52E8}{1000}%
\GC{6885}{52F1}{1000}\GC{6893}{530B}{1000}\GC{689D}{5317}{1000}\GC{696D}{548C}{1000}\GC{6975}{549E}{1000}%
\GC{69EA}{5576}{1000}\GC{6A6B}{5663}{1000}\GC{6B21}{57B1}{1000}\GC{6B32}{57CB}{1000}\GC{6B3D}{57E0}{1000}%
\GC{6B46}{57F2}{1000}\GC{6B49}{57FA}{1000}\GC{6B5F}{5825}{1000}\GC{6B62}{582C}{1000}\GC{6B63}{582D}{1000}%
\GC{6B64}{582F}{1000}\GC{6B65}{5831}{1000}\GC{6B78}{5850}{1000}\GC{6B86}{5865}{1000}\GC{6B8A}{5869}{1000}%
\GC{6BCD}{58E0}{1000}\GC{6BCF}{58E4}{1000}\GC{6BD4}{58F1}{1000}\GC{6BEB}{5916}{1000}\GC{6C0F}{5954}{1000}%
\GC{6C10}{5957}{1000}\GC{6C34}{598F}{1000}\GC{6C42}{599E}{1000}\GC{6C5D}{59C8}{1000}\GC{6C6A}{59D8}{1000}%
\GC{6C92}{5A18}{1000}\GC{6C96}{5A1E}{1000}\GC{6CA1}{5A2F}{1000}\GC{6CC9}{5A65}{1000}\GC{6CD5}{5A77}{1000}%
\GC{6CE2}{5A8D}{1000}\GC{6CE8}{5A97}{1000}\GC{6CF0}{5AA5}{1000}\GC{6D0B}{5AC6}{1000}\GC{6D0E}{5AC9}{1000}%
\GC{6D32}{5AFB}{1000}\GC{6D35}{5B01}{1000}\GC{6D41}{5B12}{1000}\GC{6D88}{5B6F}{1000}\GC{6DC6}{5BCF}{1000}%
\GC{6DF1}{5C24}{1000}\GC{6DF7}{5C31}{1000}\GC{6E05}{5C46}{1000}\GC{6E1B}{5C61}{1000}\GC{6E2C}{5C80}{1000}%
\GC{6E3E}{5CA1}{1000}\GC{6E56}{5CCC}{1000}\GC{6E6E}{5CF4}{1000}\GC{6E96}{5D2B}{1000}\GC{6EA5}{5D46}{1000}%
\GC{6EFF}{5DEF}{1000}\GC{6F14}{5E17}{1000}\GC{6F22}{5E31}{1000}\GC{6F38}{5E57}{1000}\GC{6FDF}{5F76}{1000}%
\GC{6FEB}{5F8E}{1000}\GC{7109}{61B3}{1000}\GC{7121}{61E5}{1000}\GC{7136}{620F}{1000}\GC{7169}{627B}{1000}%
\GC{7199}{62DA}{1000}\GC{71B1}{6316}{1000}\GC{7230}{642A}{1000}\GC{7232}{642D}{1000}\GC{723E}{643E}{1000}%
\GC{725B}{6482}{1000}\GC{7279}{64AC}{1000}\GC{7336}{65CD}{1000}\GC{7368}{6628}{1000}\GC{7387}{6665}{1000}%
\GC{7389}{6668}{1000}\GC{738B}{666A}{1000}\GC{73CD}{66C1}{1000}\GC{7406}{6712}{1000}\GC{7433}{675E}{1000}%
\GC{746A}{67C0}{1000}\GC{74B0}{6840}{1000}\GC{7518}{6928}{1000}\GC{751A}{692C}{1000}\GC{751F}{6933}{1000}%
\GC{7528}{693F}{1000}\GC{752B}{6944}{1000}\GC{7530}{694D}{1000}\GC{7531}{694E}{1000}\GC{7532}{694F}{1000}%
\GC{7533}{6950}{1000}\GC{7559}{6987}{1000}\GC{7567}{699F}{1000}\GC{756B}{69A5}{1000}\GC{7570}{69AE}{1000}%
\GC{7576}{69B6}{1000}\GC{7587}{69CE}{1000}\GC{758F}{69D9}{1000}\GC{7591}{69DC}{1000}\GC{75C5}{6A37}{1000}%
\GC{75DB}{6A62}{1000}\GC{7678}{6BAE}{1000}\GC{767C}{6BB3}{1000}\GC{767D}{6BB4}{1000}\GC{767E}{6BB5}{1000}%
\GC{7686}{6BC0}{1000}\GC{7687}{6BC1}{1000}\GC{76C8}{6C23}{1000}\GC{76CA}{6C27}{1000}\GC{76CB}{6C28}{1000}%
\GC{76DB}{6C40}{1000}\GC{76E1}{6C4A}{1000}\GC{76E3}{6C4E}{1000}\GC{76EE}{6C62}{1000}\GC{76F4}{6C6C}{1000}%
\GC{76F8}{6C72}{1000}\GC{7701}{6C83}{1000}\GC{771E}{6CA9}{1000}\GC{77E2}{6DEB}{1000}\GC{77E3}{6DEE}{1000}%
\GC{77E5}{6DF1}{1000}\GC{77F3}{6E0B}{1000}\GC{78BA}{6F2B}{1000}\GC{78EC}{6F88}{1000}\GC{793A}{700F}{1000}%
\GC{7956}{7044}{1000}\GC{79AE}{70F2}{1000}\GC{79CB}{7127}{1000}\GC{79D2}{7131}{1000}\GC{79D8}{713C}{1000}%
\GC{79DD}{7143}{1000}\GC{79E6}{7152}{1000}\GC{79EA}{7159}{1000}\GC{7A3F}{71EF}{1000}\GC{7A46}{71FC}{1000}%
\GC{7A4D}{720A}{1000}\GC{7A76}{7256}{1000}\GC{7A7A}{7260}{1000}\GC{7AAE}{72DE}{1000}\GC{7AC7}{7325}{1000}%
\GC{7ACA}{732F}{1000}\GC{7ACB}{7331}{1000}\GC{7ADF}{7356}{1000}\GC{7AE0}{7358}{1000}\GC{7AE3}{7360}{1000}%
\GC{7AE5}{7364}{1000}\GC{7AEF}{737A}{1000}\GC{7B26}{73E0}{1000}\GC{7B2C}{73EF}{1000}\GC{7B49}{7424}{1000}%
\GC{7B95}{74C2}{1000}\GC{7B97}{74C6}{1000}\GC{7BA1}{74DD}{1000}\GC{7BC0}{7515}{1000}\GC{7C21}{75EC}{1000}%
\GC{7C4D}{764A}{1000}\GC{7CBE}{773E}{1000}\GC{7D04}{77DB}{1000}\GC{7D06}{77DF}{1000}\GC{7D2F}{7835}{1000}%
\GC{7D39}{7846}{1000}\GC{7D42}{7859}{1000}\GC{7D55}{787E}{1000}\GC{7D93}{78F9}{1000}\GC{7DAB}{792F}{1000}%
\GC{7DD2}{7986}{1000}\GC{7DDA}{7995}{1000}\GC{7DE3}{79A8}{1000}\GC{7DE8}{79B3}{1000}\GC{7DEF}{79C3}{1000}%
\GC{7E3D}{7A6A}{1000}\GC{7E41}{7A72}{1000}\GC{7E7C}{7AF2}{1000}\GC{7E8C}{7B15}{1000}\GC{7F6E}{7C47}{1000}%
\GC{7F83}{7C6E}{1000}\GC{7F85}{7C71}{1000}\GC{7F8E}{7C82}{1000}\GC{7FA9}{7CAF}{1000}\GC{7FD2}{7D0B}{1000}%
\GC{7FFB}{7D6C}{1000}\GC{8001}{7D7B}{1000}\GC{8003}{7D7E}{1000}\GC{8005}{7D81}{1000}\GC{800C}{7D8C}{1000}%
\GC{8026}{7DBE}{1000}\GC{8033}{7DDC}{1000}\GC{8056}{7E20}{1000}\GC{805E}{7E32}{1000}\GC{806F}{7E53}{1000}%
\GC{8087}{F47B}{1000}\GC{80A1}{7EBB}{1000}\GC{80B1}{7EDD}{1000}\GC{80C3}{7EFE}{1000}\GC{80CC}{7F11}{1000}%
\GC{80E5}{7F48}{1000}\GC{80FD}{7F7B}{1000}\GC{8117}{7FAC}{1000}\GC{8170}{8069}{1000}\GC{81E3}{8172}{1000}%
\GC{81EA}{817F}{1000}\GC{81F3}{818F}{1000}\GC{81F4}{8192}{1000}\GC{81FA}{819E}{1000}\GC{81FB}{81A1}{1000}%
\GC{8207}{81B5}{1000}\GC{8208}{81B6}{1000}\GC{8209}{81B9}{1000}\GC{820A}{81BC}{1000}\GC{820D}{81C0}{1000}%
\GC{821B}{81DB}{1000}\GC{821C}{81DE}{1000}\GC{826E}{82AD}{1000}\GC{826F}{82AF}{1000}\GC{82DF}{8390}{1000}%
\GC{82E5}{83A1}{1000}\GC{82E6}{83A3}{1000}\GC{8317}{840A}{1000}\GC{8332}{8448}{1000}\GC{8349}{847D}{1000}%
\GC{83AB}{8542}{1000}\GC{83BD}{855A}{1000}\GC{842C}{864E}{1000}\GC{8449}{8695}{1000}\GC{8457}{86B5}{1000}%
\GC{8462}{86D0}{1000}\GC{8463}{86D2}{1000}\GC{8499}{8750}{1000}\GC{84CB}{87D1}{1000}\GC{8543}{88F6}{1000}%
\GC{85CE}{8A50}{1000}\GC{85CF}{8A53}{1000}\GC{85F9}{8ABD}{1000}\GC{860A}{8AE7}{1000}\GC{865B}{8BA5}{1000}%
\GC{865F}{8BB0}{1000}\GC{884C}{8F04}{1000}\GC{884D}{8F05}{1000}\GC{8853}{8F0F}{1000}\GC{8861}{8F23}{1000}%
\GC{8868}{8F2E}{1000}\GC{8881}{8F66}{1000}\GC{88DC}{9019}{1000}\GC{897F}{919B}{1000}\GC{8981}{919F}{1000}%
\GC{8986}{91A8}{1000}\GC{8988}{91AD}{1000}\GC{898B}{91B2}{1000}\GC{8996}{91C2}{1000}\GC{89AA}{91E5}{1000}%
\GC{89BD}{9202}{1000}\GC{89C0}{9209}{1000}\GC{89D2}{921B}{1000}\GC{89DA}{922F}{1000}\GC{89E3}{9242}{1000}%
\GC{89F4}{9265}{1000}\GC{8A00}{9280}{1000}\GC{8A08}{928F}{1000}\GC{8A0E}{929A}{1000}\GC{8A16}{92AC}{1000}%
\GC{8A18}{92B1}{1000}\GC{8A2A}{92D7}{1000}\GC{8A2D}{92DE}{1000}\GC{8A3B}{92FA}{1000}\GC{8A46}{9314}{1000}%
\GC{8A5E}{9346}{1000}\GC{8A66}{9356}{1000}\GC{8A73}{9372}{1000}\GC{8A8C}{93A4}{1000}\GC{8A98}{93BE}{1000}%
\GC{8A9E}{93CA}{1000}\GC{8AA0}{93CE}{1000}\GC{8AA4}{93D7}{1000}\GC{8AAA}{93E6}{1000}\GC{8AB0}{93F4}{1000}%
\GC{8AB2}{93F7}{1000}\GC{8ACB}{942E}{1000}\GC{8AD6}{9448}{1000}\GC{8AF8}{9496}{1000}\GC{8B02}{94B1}{1000}%
\GC{8B04}{94B4}{1000}\GC{8B28}{9512}{1000}\GC{8B39}{953A}{1000}\GC{8B49}{955E}{1000}\GC{8B54}{9578}{1000}%
\GC{8B58}{9585}{1000}\GC{8B6F}{95BA}{1000}\GC{8B80}{95E2}{1000}\GC{8B8A}{95FA}{1000}\GC{8C41}{96D9}{1000}%
\GC{8C48}{96E7}{1000}\GC{8C61}{9713}{1000}\GC{8CA0}{977A}{1000}\GC{8CAB}{978D}{1000}\GC{8CC7}{97B6}{1000}%
\GC{8CE2}{97E0}{1000}\GC{8CEA}{97EC}{1000}\GC{8CF8}{9801}{1000}\GC{8D64}{988B}{1000}\GC{8D77}{F512}{1000}%
\GC{8D85}{98C3}{1000}\GC{8D8A}{98CA}{1000}\GC{8D99}{98E5}{1000}\GC{8DB3}{991D}{1000}\GC{8DCB}{9941}{1000}%
\GC{8DDD}{F515}{1000}\GC{8DEF}{9972}{1000}\GC{8EF8}{9B43}{1000}\GC{8F03}{9B4F}{1000}\GC{8F09}{9B57}{1000}%
\GC{8F14}{9B67}{1000}\GC{8F2F}{9B9E}{1000}\GC{8F49}{9BD1}{1000}\GC{8F9B}{9C40}{1000}\GC{8FB0}{9C68}{1000}%
\GC{8FB2}{9C6E}{1000}\GC{8FC4}{9C9C}{1000}\GC{8FD1}{9CBD}{1000}\GC{8FE5}{9CEC}{1000}\GC{8FE8}{9CF3}{1000}%
\GC{8FED}{9D01}{1000}\GC{8FF0}{9D09}{1000}\GC{9000}{9D37}{1000}\GC{9010}{9D61}{1000}\GC{901A}{9D7D}{1000}%
\GC{9023}{9D9C}{1000}\GC{902E}{9DB4}{1000}\GC{9032}{9DC0}{1000}\GC{903C}{9DD9}{1000}\GC{9042}{9DEA}{1000}%
\GC{9047}{9DF7}{1000}\GC{904E}{9E0B}{1000}\GC{9053}{9E1B}{1000}\GC{9055}{9E22}{1000}\GC{905C}{9E34}{1000}%
\GC{905E}{9E3B}{1000}\GC{9060}{9E3F}{1000}\GC{9069}{9E59}{1000}\GC{9072}{9E70}{1000}\GC{907A}{9E8A}{1000}%
\GC{908A}{9EB9}{1000}\GC{90A2}{9EE3}{1000}\GC{90AA}{9EF0}{1000}\GC{90CE}{9F23}{1000}\GC{90E1}{9F3F}{1000}%
\GC{90E8}{9F49}{1000}\GC{90ED}{9F53}{1000}\GC{90FD}{9F6B}{1000}\GC{9109}{9F80}{1000}\GC{9149}{A003}{1000}%
\GC{91C7}{A128}{1000}\GC{91CB}{A12E}{1000}\GC{91CD}{A130}{1000}\GC{91CE}{A131}{1000}\GC{91CF}{A132}{1000}%
\GC{91D0}{A134}{1000}\GC{91D1}{A135}{1000}\GC{91DD}{A141}{1000}\GC{9214}{A192}{1000}\GC{9285}{A236}{1000}%
\GC{92B3}{A27A}{1000}\GC{9304}{A307}{1000}\GC{932F}{A350}{1000}\GC{937C}{A3D5}{1000}\GC{9451}{A565}{1000}%
\GC{9577}{A6BC}{1000}\GC{9580}{A6C8}{1000}\GC{958B}{A6D4}{1000}\GC{9592}{A6DF}{1000}\GC{9593}{A6E1}{1000}%
\GC{95A9}{A704}{1000}\GC{95D5}{A754}{1000}\GC{95E1}{A767}{1000}\GC{962E}{A7BD}{1000}\GC{9644}{A7DB}{1000}%
\GC{964D}{A7E7}{1000}\GC{9650}{A7EC}{1000}\GC{9664}{A809}{1000}\GC{9673}{A823}{1000}\GC{967D}{A836}{1000}%
\GC{9685}{A845}{1000}\GC{9686}{A847}{1000}\GC{968B}{A851}{1000}\GC{9694}{A860}{1000}\GC{969B}{A86D}{1000}%
\GC{96A8}{A884}{1000}\GC{96B1}{A897}{1000}\GC{96C5}{A8C0}{1000}\GC{96D6}{A8E3}{1000}\GC{96D9}{A8EB}{1000}%
\GC{96E2}{A901}{1000}\GC{96E3}{A903}{1000}\GC{96F2}{A921}{1000}\GC{96F6}{A929}{1000}\GC{9707}{A955}{1000}%
\GC{9716}{A979}{1000}\GC{9748}{A9F8}{1000}\GC{975C}{AA22}{1000}\GC{975E}{AA26}{1000}\GC{9761}{AA31}{1000}%
\GC{9762}{AA33}{1000}\GC{9769}{AA3C}{1000}\GC{97F6}{AB3A}{1000}\GC{9801}{AB50}{1000}\GC{9803}{AB53}{1000}%
\GC{9806}{AB57}{1000}\GC{9808}{AB59}{1000}\GC{984C}{ABC5}{1000}\GC{985E}{ABE2}{1000}\GC{9867}{ABF4}{1000}%
\GC{986F}{AC01}{1000}\GC{98DF}{ACAD}{1000}\GC{9918}{AD3F}{1000}\GC{9996}{AE42}{1000}\GC{9999}{AE46}{1000}%
\GC{9B2F}{B144}{1000}\GC{9B4F}{B194}{1000}\GC{9B5A}{B1B0}{1000}\GC{9B6F}{B1D0}{1000}\GC{9B91}{B205}{1000}%
\GC{9EC3}{B741}{1000}\GC{9ED8}{B76E}{1000}\GC{9EDE}{B77A}{1000}\GC{9F4A}{B868}{1000}\GC{9F4B}{B86C}{1000}%
\GC{9F61}{B8AC}{1000}\GC{9F8D}{B909}{1000}\GC{FF08}{E666}{1000}\GC{FF09}{E667}{1000}\GC{FF0C}{F64F}{1000}%
\GC{FF1A}{E678}{1000}\GC{FF1D}{E67B}{1000}%

\GlyphFace{TC}
\AddChapter{about}{About this book}{}
\AddChapter{contents}{Contents}{}
\AddChapter{p1}{The prefaces}{序}
\AddChapter{s0}{Chen Jixin’s preface, 1774}{陳際新序}
\AddChapter{s1}{Ruan Yuan’s preface, 1840}{阮元序}
\AddChapter{s2}{Cen Jiankong’s preface, 1839}{岑建功序}
\AddChapter{s3}{Table of contents}{目錄}
\AddChapter{p2}{Book 1: the nine rules}{卷一　步法}
\AddChapter{s4}{The circumference from the diameter}{圜徑求周}
\AddChapter{s5}{The sine, versed sine, chord, and sagitta from the arc}{弧背求正弦　正矢　通弦　矢}
\AddChapter{s6}{The arc from the chord, sine, versed sine, and sagitta}{通弦　正弦　正矢　矢求弧背}
\AddChapter{s7}{Shorter ways for large arcs}{餘弧求正弦正矢　借弧求弦求弧背}
\AddChapter{p3}{Book 2: examples}{卷二　用法}
\AddChapter{s8}{Sine and cosine of a given angle}{角度求八線}
\AddChapter{s9}{Two problems on a plane triangle}{直線三角形邊角相求}
\AddChapter{s10}{The place of the Sun on the equator}{弧線三角形邊角相求（一）}
\AddChapter{s11}{The place of Venus, by a perpendicular arc}{弧線三角形邊角相求（二）}
\AddChapter{s12}{The place of Venus, from three sides}{弧線三角形邊角相求（三）}
\AddChapter{p4}{Book 3: the chord}{卷三　法解上}
\AddChapter{s13}{How the explanation was found}{弧矢弦相求圖解}
\AddChapter{s14}{The chord of two parts, first way}{二分全弧通弦率數}
\AddChapter{s15}{The chord of two parts, second way}{二分全弧通弦率數又法}
\AddChapter{s16}{The chord of two parts, third way}{二分全弧通弦率數三法}
\AddChapter{s17}{Three, four, and five parts}{三分　四分　五分全弧通弦率數}
\AddChapter{s18}{Ten parts}{十分全弧通弦率數}
\AddChapter{s19}{A hundred parts}{百分全弧通弦率數}
\AddChapter{s20}{A thousand and ten thousand parts}{千分　萬分全弧通弦率數}
\AddChapter{s21}{From the chords of many parts to the arc}{弧背求通弦率數法解}
\AddChapter{s22}{The series turned around: the arc from the chord}{通弦求弧背法解}
\AddChapter{s23}{From the chord to the sine}{弧背正弦相求法解}
\AddChapter{p5}{Book 4: the versed sine}{卷四　法解下}
\AddChapter{s24}{The versed sine of two parts}{二分全弧正矢率數}
\AddChapter{s25}{Three, four, and five parts}{三分　四分　五分全弧正矢率數}
\AddChapter{s26}{Ten parts}{十分全弧正矢率數}
\AddChapter{s27}{A hundred parts}{百分全弧正矢率數}
\AddChapter{s28}{A thousand and ten thousand parts}{千分　萬分全弧正矢率數}
\AddChapter{s29}{From the versed sines of many parts to the arc}{弧背求正矢率數法解}
\AddChapter{s30}{The series turned around: the arc from the versed sine}{正矢求弧背法解}
\AddChapter{s31}{From the versed sine to the sagitta}{弧背矢相求法解}
\AddChapter{s32}{The complementary arc}{弧矢弦正餘互用法解}
\AddChapter{s33}{Borrowing an arc of 45 degrees}{借弧求正弦餘弦法解}
\AddChapter{s34}{The arc from a borrowed sine and cosine}{借正弦餘弦求弧背法解}
\AddChapter{p6}{The postscript}{跋}
\AddChapter{s35}{Luo Shilin’s postscript, 1839}{羅士琳跋}
\AddChapter{notes}{Notes}{}
\AddChapter{words}{Glossary}{}
\AddChapter{original}{The Chinese text}{}
\AddChapter{readings}{Readings}{}
\AddChapter{earlier}{Who worked on this text before}{}
\AddChapter{made}{How the English was made}{}
\AddChapter{edition}{Text, sources, and credits}{}

\renewcommand{\ENtitle}{Minggatu, \emph{Swift Methods for Circle-Division}}
\begin{document}
\pagestyle{nila}
\WideText\thispagestyle{empty}\AtKey{cover}\bookmark[dest=cover,level=0]{Minggatu, Swift Methods for Circle-Division}
\ENhead{\Series{CHINESE AND ENGLISH}}\vskip 8mm\SAhead{\fontsize{27}{40}\selectfont\color{Ink}割圜密率捷法}\SAhead{\fontsize{13.4}{21}\selectfont\color{Ink}明安圖}\vskip 5mm\ENhead{\fontsize{25}{30}\selectfont\color{Ink}Minggatu}\vskip 3pt\ENhead{\fontsize{16.6}{21}\selectfont\color{Ink}Swift Methods for Circle-Division and Precise Rates}\vskip 4pt\ENhead{\fontsize{12.4}{16.4}\selectfont\color{Ink}Nine endless series for the arc, its chord, its sine, and its versed sine, and how they were found. Completed by his pupils in 1774 and printed in 1839}\vskip 5mm\Rule\vskip 5mm
{\ENset\fontsize{11}{15.6}\selectfont\noindent How long is an arc when only its chord is known, and how long is the chord when only the arc is known? Around 1701 a French Jesuit, Pierre Jartoux, brought to Beijing three rules that answer such questions with multiplying, dividing, and adding alone, as closely as one likes. Nobody there was told why they are true. Minggatu, a Mongol at the office of the court astronomers, thought about it for more than thirty years. He divided an arc into two, three, four, and five parts, then into ten, a hundred, a thousand, and ten thousand, and each time he wrote the chord of the whole by means of the chord of one part. In the numbers he saw what is left when the parts become smaller and smaller without end. So he came to the three rules on a way of his own, and to six more. His pupils finished the book after his death. Here it is complete, with the prefaces, the figures, and every calculation.\par}\vskip 6mm
\begin{multicols}{2}\raggedcolumns\textwidth\linewidth
\CRow{about}{0}{About this book}{}{0}
\CRow{contents}{0}{Contents}{}{0}
\CRow{p1}{0}{The prefaces}{}{0}
\CRow{p2}{0}{Book 1: the nine rules}{}{0}
\CRow{p3}{0}{Book 2: examples}{}{0}
\CRow{p4}{0}{Book 3: the chord}{}{0}
\CRow{p5}{0}{Book 4: the versed sine}{}{0}
\CRow{p6}{0}{The postscript}{}{0}
\CRow{notes}{0}{Notes}{}{0}
\CRow{words}{0}{Glossary}{}{0}
\CRow{original}{0}{The Chinese text}{}{0}
\CRow{readings}{0}{Readings}{}{0}
\CRow{earlier}{0}{Who worked on this text before}{}{0}
\CRow{made}{0}{How the English was made}{}{0}
\CRow{edition}{0}{Text, sources, and credits}{}{0}
\end{multicols}
\vfill\Rule\vskip 6pt{\ENset\sffamily\fontsize{8.6}{11.4}\selectfont\color{Ink}\noindent\textbf{Earlier work.} Luo Jianjin has translated the book into modern Chinese, with notes (1998). Catherine Jami has written a study in English (1988) and a book in French (1990) on it, and Yoshio Mikami explained its method in English (1913). A complete translation into English is not known to us. See \Go{earlier}{Who worked on this text before}.\par\vskip 5pt\noindent\textbf{Generated under the coordination of Floris Alderliefste.} Chinese text AI-transcribed twice from the print of 1839, by Anthropic Claude Opus 5.6 and Claude Sonnet 5.6 (effort low), independently of each other; differences settled, glossary, and first English translation by Google Gemini 4 Carbon (effort high). English read beside the Chinese by Claude Opus 5.6 (effort high). All tables cell by cell, calculations, notes, and glossary by Claude Opus 5.6 (effort extra high). Figures, one wording throughout, corrections, and typesetting by Claude Opus 5.6 (effort max).\par}\clearpage
\Ptitle{about}{About this book}{BEFORE THE TEXT}{About this book}{}{}\Full{\textbf{The man.} Minggatu, called Ming Jing’an by his pupils, was a Mongol of the Plain White Banner. As a boy he was taught mathematics at the court of the Kangxi Emperor. He spent his life at the Directorate of Astronomy, which made the calendar, and became its director. When he died, in the 1760s, his book was not finished. His son Mingxin and his pupils Chen Jixin and Zhang Gong completed it in 1774. For sixty-five years it was only copied by hand. Then Cen Jiankong calculated everything again and had it printed in Yangzhou.}
\Full{\textbf{The four books.} Book 1 gives nine rules: the circumference from the diameter; the sine, versed sine, chord, and sagitta from the arc; and the arc from each of these four lines. Book 2 shows what they are good for: a sine without any table, two plane triangles, and the places of the Sun and of Venus. Books 3 and 4 give the reasons, Book 3 for the chord and the sine, Book 4 for the versed sine and the sagitta.}
\Full{\textbf{The idea.} Powers are lengths here. If the radius $R$ and the arc $s$ are the first two terms of a continued proportion, the next are $s^2/R$, $s^3/R^2$, and so on, each a line that can be drawn. If an arc is cut into equal parts, its chord can be written with such terms of the chord of one part. For a hundred parts, a thousand, and ten thousand Minggatu compares the numbers in front of the terms. The same whole numbers come back, 24, 80, 168, with a remainder that shrinks each time. “If, therefore, one takes the arc length itself directly as the second term,” he writes, “that fractional remainder necessarily vanishes completely.” What is left is the series for the chord. To get from the chord back to the arc, he turns the series around.}
\Full{\textbf{What is new in it.} He calculates with endless series as others do with numbers: he adds and multiplies them, puts one into another, and inverts them. On the way, in passages 49, 53, and 56, he meets 1, 1, 2, 5, 14, 42, 132, the numbers that are named today after Eugène Catalan. He gives them no name. That he has them was seen by Luo Jianjin in 1988.}
\Full{\textbf{How to read it.} For the rules begin at passage 9; for the thought behind them read passage 42, then the first way to the chord of two parts (43 to 49), the passage to the limit (74 to 80), and the step from the chord to the sine (89b and 90). The large tables of Books 3 and 4 can be passed over. A click on the number of a passage leads to the Chinese; the labels at the right lead to the notes, which also give each rule in today’s notation.}
\Full{\textbf{Numbers and fractions.} A small figure in brackets after a number, as in 7,568,426 (.3), is its first decimal. “5 parts of the ninth term” is five times the fraction that belongs to this term. In the calculations “right” and “left” often mean before and after, because the pages are read from right to left. Square brackets hold what we have added; beside a number they give the right value where the print has a slip.}
\Full{\textbf{Letters of the figures.} The print names points with the signs of old series: \SA{甲乙丙丁戊己庚辛壬癸} and \SA{子丑寅卯辰巳午未申酉戌亥}. Here they are \emph{A} to \emph{J} and \emph{K} to \emph{V}. Then follow the eight trigrams, \SA{乾兌離震巽坎艮坤}, here α to θ, and lodges of the Moon, \SA{角亢氐房心尾箕斗牛女虛危室壁奎婁胃}, here \emph{a} to \emph{q}.}

\Ptitle{contents}{Contents}{BEFORE THE TEXT}{Contents}{}{目錄}
\CRow{about}{0}{About this book}{}{-1.8}
\CRow{p1}{0}{The prefaces}{}{-1.8}
\CRow{s0}{5}{Chen Jixin’s preface, 1774}{}{-1.8}
\CRow{s1}{5}{Ruan Yuan’s preface, 1840}{}{-1.8}
\CRow{s2}{5}{Cen Jiankong’s preface, 1839}{}{-1.8}
\CRow{s3}{5}{Table of contents}{}{-1.8}
\CRow{p2}{0}{Book 1: the nine rules}{}{-1.8}
\CRow{s4}{5}{The circumference from the diameter}{}{-1.8}
\CRow{s5}{5}{The sine, versed sine, chord, and sagitta from the arc}{}{-1.8}
\CRow{s6}{5}{The arc from the chord, sine, versed sine, and sagitta}{}{-1.8}
\CRow{s7}{5}{Shorter ways for large arcs}{}{-1.8}
\CRow{p3}{0}{Book 2: examples}{}{-1.8}
\CRow{s8}{5}{Sine and cosine of a given angle}{}{-1.8}
\CRow{s9}{5}{Two problems on a plane triangle}{}{-1.8}
\CRow{s10}{5}{The place of the Sun on the equator}{}{-1.8}
\CRow{s11}{5}{The place of Venus, by a perpendicular arc}{}{-1.8}
\CRow{s12}{5}{The place of Venus, from three sides}{}{-1.8}
\CRow{p4}{0}{Book 3: the chord}{}{-1.8}
\CRow{s13}{5}{How the explanation was found}{}{-1.8}
\CRow{s14}{5}{The chord of two parts, first way}{}{-1.8}
\CRow{s15}{5}{The chord of two parts, second way}{}{-1.8}
\CRow{s16}{5}{The chord of two parts, third way}{}{-1.8}
\CRow{s17}{5}{Three, four, and five parts}{}{-1.8}
\CRow{s18}{5}{Ten parts}{}{-1.8}
\CRow{s19}{5}{A hundred parts}{}{-1.8}
\CRow{s20}{5}{A thousand and ten thousand parts}{}{-1.8}
\CRow{s21}{5}{From the chords of many parts to the arc}{}{-1.8}
\CRow{s22}{5}{The series turned around: the arc from the chord}{}{-1.8}
\CRow{s23}{5}{From the chord to the sine}{}{-1.8}
\CRow{p5}{0}{Book 4: the versed sine}{}{-1.8}
\CRow{s24}{5}{The versed sine of two parts}{}{-1.8}
\CRow{s25}{5}{Three, four, and five parts}{}{-1.8}
\CRow{s26}{5}{Ten parts}{}{-1.8}
\CRow{s27}{5}{A hundred parts}{}{-1.8}
\CRow{s28}{5}{A thousand and ten thousand parts}{}{-1.8}
\CRow{s29}{5}{From the versed sines of many parts to the arc}{}{-1.8}
\CRow{s30}{5}{The series turned around: the arc from the versed sine}{}{-1.8}
\CRow{s31}{5}{From the versed sine to the sagitta}{}{-1.8}
\CRow{s32}{5}{The complementary arc}{}{-1.8}
\CRow{s33}{5}{Borrowing an arc of 45 degrees}{}{-1.8}
\CRow{s34}{5}{The arc from a borrowed sine and cosine}{}{-1.8}
\CRow{p6}{0}{The postscript}{}{-1.8}
\CRow{s35}{5}{Luo Shilin’s postscript, 1839}{}{-1.8}
\CRow{notes}{0}{Notes}{}{-1.8}
\CRow{words}{0}{Glossary}{}{-1.8}
\CRow{original}{0}{The Chinese text}{}{-1.8}
\CRow{readings}{0}{Readings}{}{-1.8}
\CRow{earlier}{0}{Who worked on this text before}{}{-1.8}
\CRow{made}{0}{How the English was made}{}{-1.8}
\CRow{edition}{0}{Text, sources, and credits}{}{-1.8}

\clearpage
\HeadB{p1}{The prefaces}{The prefaces}{}{序}{}
\HeadC{s0}{Chen Jixin\9040\031s preface, 1774}{Passage 1}{Chen Jixin’s preface, 1774}{}{陳際新序}
\OrigHead{\SA{陳際新序}}
\Guide{Minggatu’s pupil tells how the dying master entrusted the unfinished book to his son and his pupils, and how they completed it.}
\Pr{\AtKey{eP001}\Mk{mP001}{1}{6}{0}{0}}{\hyperlink{oP001}{\color{Ochre}1}}{\textbf{Preface to Swift Methods for Circle-Division and Precise Rates.} Master Ming Jing’an, Director of the Directorate of Astronomy, personally received mathematical instruction in his boyhood from the Emperor Shengzu Ren, and never tired of it into old age. When his illness grew critical, he entrusted a portfolio of the manuscripts he was leaving behind to his youngest son Jingzhen and instructed (me, Jixin,) to continue and complete it, saying: “These are swift methods for circle-division and precise rates. Within them, the three methods for finding the circumference from the circle’s diameter and for finding the chord and the sagitta from the arc length originate in what Jartoux, Master Du Demei of the Far West, composed, and truly have no precedent in ancient or modern times. I urgently wish to share them with fellow students of the art, yet I regret that only the rules exist without their underlying principles having been set forth in detail, and I fear that people may harbor the suspicion that the golden needle has been withheld.}
\Pr{}{}{I have worked for years accumulating their explanations without being able to bring the enterprise to completion; if you and your fellow students make every effort to carry it on and finish it, that will fulfill my aim.” After the Master passed away, (I, Jixin,) traced out the threads and investigated them thoroughly, testing them against the spoken teachings I had heard from him face to face in ordinary days; whenever a doubtful point arose, I discussed it together with the Master’s youngest son Jingzhen and his disciple Zhang Liangting, while Liangting and Jingzhen also regularly joined in calculating, collating, and copying, until after several years, in the jiawu year, the book could at last be completed. Alas, the Master is gone! Those of us disciples who carried on his work feel both regret that we could not submit it to the Master for correction, and grief that the Master did not live to see the completion of this book with his own eyes.}
\Pr{}{}{In working out these explanations, the Master brought forth the principles he had grasped for himself, meeting the original author of the rules without prior design; this cannot be compared with merely deriving an explanation by following someone else’s ready-made rule, and one may therefore rightly call these the Master’s own bequeathed methods. Yet the Master’s sole wish was that a doubt of a thousand ages be resolved for all the world and for future generations; whether a method was established by another or by himself was something he never reckoned. Respectfully prefaced by his pupil Chen Jixin in the first month of summer of the jiawu year of Qianlong.}
\HeadC{s1}{Ruan Yuan\9040\031s preface, 1840}{Passage 2}{Ruan Yuan’s preface, 1840}{}{阮元序}
\OrigHead{\SA{阮元序}}
\Guide{The senior scholar of his time welcomes the book in print. He sets the rules of the Europeans against the ancient Chinese methods.}
\Pr{\AtKey{eP002}\Mk{mP002}{7}{13}{0}{0}}{\hyperlink{oP002}{\color{Ochre}2}}{\textbf{Preface to Swift Methods for Circle-Division and Precise Rates.} Formerly I kept in my family collection a manuscript portfolio titled \emph{Swift Methods for Circle-Division}, without knowing whose book it was, and for that reason it was not recorded in \emph{Biographies of Mathematical Astronomers}. Now, having retired from office and returned to Yangzhou, I read the four books of \emph{Swift Methods for Circle-Division and Precise Rates} collated and cut on blocks by Master Cen Shaozhou of Tianchang together with the postscript by Master Luo Mingxiang of Ganquan, and learned for the first time that this book was composed during the Qianlong reign by the Manchu bannerman Master Ming Jing’an. Ever since the \emph{Tables of the Eight Trigonometric Lines} were compiled, calculators have had ready-made numbers at hand while their underlying principle remained unrevealed, and among those who clung mechanically to the tables, who ever pushed back to ask why they are necessarily so?}
\Pr{}{}{This book, by contrast, penetrates and clarifies the methods through the author’s own understanding: whatever side or line one seeks, it takes no more than a few multiplications and divisions in one or two double-hours to obtain it, making it truly a swift method for pacing the heavens. Master Luo also intends to compile a supplement to \emph{Biographies of Mathematical Astronomers}, recounting those since the Song and Yuan dynasties who sought the great circle with devoted care and sought truth from concrete facts, continuing the biographical record from Qin, Li, Zhu, and Zhao down to Masters Ming and Chen of our own dynasty, so that scholars may obtain and practice the methods of the four elements and their kindred arts. Is that not a grand undertaking? Now, the men of the Great Western Ocean arrived at the close of the Ming, taking advantage of a time when our ancient methods had fallen out of transmission, and thus rendered service to celestial learning; yet when it came to their later followers, many practiced the heterodox teaching of the Lord of Heaven, deluding and enticing people and doing harm, and for that reason they were ordered to return to their own countries.}
\Pr{}{}{If people today come to understand our ancient methods all the more clearly, not only will the classical tradition be carried forward, but Western methods will no longer be monopolized as secret arts; books of the Central Lands may stand forth in clear array, and scholars who pace the heavens may walk the high road in flourishing numbers: that is my hope. Prefaced by Ruan Yuan, Old Man of the Studio of Moderating One’s Nature, in the first month of the twentieth year of Daoguang.}
\HeadC{s2}{Cen Jiankong\9040\031s preface, 1839}{Passages 3–5}{Cen Jiankong’s preface, 1839}{}{岑建功序}
\OrigHead{\SA{岑建功序}}
\Guide{Cen Jiankong, who had the book printed, gives a short history of the value of the circumference, from 3 to the many-figured numbers of his own day. Then he tells how the manuscript came to him and was printed.}
\Pr{\AtKey{eP003}\Mk{mP003}{14}{18}{0}{0}}{\hyperlink{oP003}{\color{Ochre}3}}{Circle-division is an ancient method: if the circle is not divided, there is no way to know the circle’s circumference. Ever since Liu Hui of the Wei dynasty commented on \emph{Nine Chapters on the Mathematical Art}, beginning his calculation from the regular hexagon inscribed in a circle by the base-and-altitude method, following the circuit of that six-cornered polygon yielded the ancient rate of diameter 1 to circumference 3, and from this the methods of arcs and sagittas arose. In the Yuan dynasty, Zhao Youqin in his \emph{New Book on Renovating Cosmological Images} began his calculation from the square inscribed in a circle, and from this the Westerners’ methods of the Six Fundamental Inscriptions, the Three Essential Theorems, and the Two Simplified Rules arose.}
\Pr{}{}{Also in the Yuan, Guo of Xingtai in his \emph{Draft Calculations of the Season-Granting Calendar} set up the celestial element unity to seek arcs and sagittas, yet still retained the ancient rate of diameter 1 to circumference 3, not realizing that a circumference of 3 merely states an approximate round number. The commentary on the “Small Width” chapter of the \emph{Nine Chapters} records the rate of Zhang Heng of the Han: the square on the circle’s circumference is 5 when the square on the surrounding square’s perimeter is 8, which is identical to the method of the problem “The three areas of the ring field” in \emph{Mathematical Treatise in Nine Sections} by Qin Jiushao of the Song, namely shifting the square of the diameter up by one decimal place as dividend and extracting the square root as the rate of the circle’s circumference.}
\Pr{}{}{Furthermore, the commentary on the “Rectangular Fields” chapter of the \emph{Nine Chapters} records Liu Xin’s rate of diameter 1,250 to circumference 3,927 (the commentary mentions Wang Mang’s bronze measure without specifying whose rate it was; here we determine it to be Liu Xin’s rate on the authority of the \emph{Book of Sui} treatise), Liu Hui’s rate of diameter 50 to circumference 157, and Wang Fan of Wu’s rate of diameter 45 to circumference 142. When it came to Zu Chongzhi, Aide of Nanxuzhou under the Liu Song dynasty, he opened up a more precise rate: taking a circle’s diameter of 100,000,000 units as 1 zhang, he bounded the circle’s circumference between an excess value of 3 zhang 1 chi 4 cun 1 fen 5 li 9 hao 2 miao 7 hu and a shortfall value of 3 zhang 1 chi 4 cun 1 fen 5 li 9 hao 2 miao 6 hu, the true value lying between the excess and shortfall; thereupon he fixed diameter 113 to circumference 355 as the precise rate, and also fixed diameter 7 to circumference 22 as the simple rate, and later generations followed him; these are the most precise of all.}
\Pr{}{}{Beyond these, under the Ming, Chen Jinmo’s Great Ultimate rate took diameter 1 to circumference 3.1525, while Xing Yunlu’s rate took diameter 1 to circumference 3.126, and the Three Powers wondrous rate took diameter 1 to circumference 3.12132034 (of Master Xing’s two rates, the former appears in \emph{Biographies of Mathematical Astronomers}, while the latter Three Powers wondrous rate appears in \emph{Comprehensive Examination of Ancient and Modern Pitch-Pipes and Calendars}); Fang Yizhi’s \emph{Tongya} records diameter 17 to circumference 52; and in the Kangxi reign Yuan Shilong’s Ingenious Method agreed with Gu Changfa’s rate in taking diameter 1 to circumference 3.125: all of these erred either on the side of shortfall or on the side of excess, and none matched Master Zu’s rate.}
\Pr{\AtKey{eP004}\Mk{mP004}{19}{24}{0}{0}}{\hyperlink{oP004}{\color{Ochre}4}}{Thereafter, the Western scholar Archimedes composed his \emph{Measurement of a Circle} in three propositions, whose second proposition established that the circumference falls short of 3 times the diameter plus 10 parts in 70, and exceeds 3 times the diameter plus 10 parts in 71; examined numerically, the shortfall rate is Master Zu’s simple rate, yet the simple rate is really greater than the precise rate, and the excess rate is even smaller than the precise rate by 6 parts in 8,023. Only Matteo Ricci and his colleagues, using inscribed and circumscribed polygons and repeatedly applying base-and-altitude root extractions to divide the circle again and again while comparing inner and outer bounds against each other, fixed diameter 1 to circumference 3.1415926535897932384, and from this constructed tables to find the eight trigonometric lines. The reasoning was precise, yet the numbers were laborious, and every calculation necessarily depended on consulting the tables.}
\Pr{}{}{Formerly, in reading \emph{Precious Pearls Recovered from the Red River} by Master Mei Wenmu, I saw recorded there that Jartoux had swift methods requiring no square-root extraction, establishing series of multiplications and divisions alone to find the precise rate of circumference to diameter as well as the sine and the versed sine; yet the root from which those rules were established had not been explained, and scholars constantly struggled without being able to uncover their guiding principle. Director Ming Jing’an and his disciple Master Chen Shunwu took Jartoux’s three methods (finding the circumference from the circle’s diameter and finding the sine and versed sine from the arc), extended and developed them, and further supplied six complementary methods for finding the arc from chords and sagittas, so that direct and inverse procedures generate one another in a complete cycle without any gap in meaning, adding detailed figures and explanations to compose this book.}
\Pr{}{}{I heard that someone kept it hidden as a private possession so that it remained unprinted. Instructor Wang Xiaoying at first harshly dismissed Jartoux’s rules as mere coincidence, and only upon seeing this book completely changed his view with regret, as may be seen in the third and sixth fascicles of \emph{Mathematical Studies from the Studio of Equilibrium}. Provincial graduate Dong of Yanghu likewise, because he had not seen this book, used pile summation to interpret continued proportions and composed \emph{Illustrated Explanations of Circle-Division}, included in \emph{Posthumous Writings of Fangli}.}
\Pr{\AtKey{eP005}\Mk{mP005}{25}{28}{0}{0}}{\hyperlink{oP005}{\color{Ochre}5}}{I, Jiankong, reflected privately that at a time like the present, when mathematical learning shines brightly and the methods of the celestial element, the four elements, and the Great Extension method of finding unity have one after another been brought back to light in the world, how could this book be allowed to sink once more into obscurity? Speaking of the matter at leisure with my friend Master Luo Mingxiang, Mingxiang showed me an old manuscript copy, stating that it had been traced from the original manuscript preserved in the family of Minister of Punishments Dai Jianke; I therefore promptly borrowed it, transcribed a working copy, proofread every calculation, and committed it to the woodblocks to share with fellow lovers of the art.}
\Pr{}{}{In my humble view this book unfolds the principles of circle-division without leaving anything out, and above all it lets one dispense with tables and find the eight trigonometric lines directly. Intendant Zhu Xiaoliang once used its method to compute the ratio of circumference to diameter to forty places, obtaining for diameter 1 a circumference of 3.141592653589793238462643186367472279514 (with a further remainder of 71519), which agrees with what is found by the fundamental polygon-division method. For in tracing out the origin of the rules, the book first sets up fractional sub-arcs of 10, 100, 1,000, and 10,000 parts, multiplying and dividing them according to the basic proportions so as to converge upon the denominators 24, 80, and 168 for chords and 12, 30, and 56 for sagittas, thereby enabling the odd-numbered and even-numbered terms of the continued proportion for arcs and sagittas to pass into one another, so that what nobody could previously penetrate becomes clear all at once: truly a method of the utmost precision and swiftness! All scribal character corruptions in the transcript and disorders in the laid-out calculations have been corrected, and wherever a passage was terse or difficult to set out in calculation, editorial notes have been added to explain it in detail.}
\Pr{}{}{Now that the cutting of the blocks is complete, I have recounted its origin in this way. Recorded on the sixteenth day of the first month of autumn in the jihai year of Daoguang by Cen Jiankong, courtesy name Shaozhou, of Tianchang.}
\HeadC{s3}{Table of contents}{Passages 6–8}{Table of contents}{}{目錄}
\OrigHead{\SA{目錄}}
\Guide{The titles of the four Books: the rules, their use, and the explanations for the chord and for the versed sine.}
\Pr{\AtKey{eP006}\Mk{mP006}{29}{29}{0}{0}}{\hyperlink{oP006}{\color{Ochre}6}}{Table of Contents of \emph{Swift Methods for Circle-Division and Precise Rates}. Book 1: Computational Procedures. Finding the circumference from the circle’s diameter; Finding the sine from the arc length; Finding the versed sine from the arc length; Finding the full chord from the arc length; Finding the sagitta from the arc length; Finding the arc length from the full chord; Finding the arc length from the sine; Finding the arc length from the versed sine; Finding the arc length from the sagitta; Finding the sine and versed sine from the complementary arc; Finding the given arc from the coversed sine and cosine; Finding the sine and cosine by borrowing an arc length; Finding the arc length by borrowing a sine and cosine.}
\Pr{\AtKey{eP007}\Mk{mP007}{30}{30}{0}{0}}{\hyperlink{oP007}{\color{Ochre}7}}{Book 2: Applications. Finding the eight trigonometric lines from angles in degrees (two problems); Finding sides and angles of plane rectilinear triangles from one another (two problems); Finding sides and angles of spherical triangles from one another (three problems). Book 3: Explanations of the Methods, Part 1. Explanations of the methods for finding the term-expressions of the full chord of the whole arc from the term-expressions of the full chord of a fractional sub-arc (eight problems in all); Explanation of the method for finding the full chord from the arc length; Explanation of the method for finding the arc length from the full chord; Explanation of the methods for finding the arc length and the sine from each other. Book 4: Explanations of the Methods, Part 2. Explanations of the methods for finding the term-expressions of the versed sine of the whole arc from the term-expressions of the versed sine of a fractional sub-arc (eight problems in all); Explanation of the method for finding the versed sine from the arc length; Explanation of the method for finding the arc length from the versed sine;}
\Pr{\AtKey{eP008}}{\hyperlink{oP008}{\color{Ochre}8}}{Explanation of the methods for finding the arc length and the sagitta from each other; Explanation of the mutual use of direct and complementary arcs, sagittas, and sines; Explanation of the method for finding the sine and cosine by borrowing an arc length; Explanation of the method for finding the arc length by borrowing a sine and cosine.}
\HeadB{p2}{Book 1: the nine rules}{Book 1: the nine rules}{}{卷一　步法}{}
\HeadC{s4}{The circumference from the diameter}{Passages 9–10}{The circumference from the diameter}{}{圜徑求周}
\OrigHead{\SA{圜徑求周}}
\Guide{The first of the nine series. Each entry is calculated from the one before it, and the sum is the circumference.}
\Pr{\AtKey{eP009}\Mk{mP009}{31}{31}{0}{0}}{\hyperlink{oP009}{\color{Ochre}9}}{\textbf{Swift Methods for Circle-Division and Precise Rates, Book 1: Computational Procedures.} \textbf{Method for finding the circumference from the circle’s diameter:} Set out the full diameter and multiply it by 3 as the first entry. Next, set out the first entry and divide it by 4, then divide by 2, and divide by 3 (or multiply the three divisors together to obtain 24 as divisor and divide by it in one step; follow this pattern below), obtaining the second entry. Next, set out the second entry, multiply it by 9, divide by 4, then divide by 4, and divide by 5, obtaining the third entry. Next, set out the third entry, multiply it by 25, divide by 4, then divide by 6, and divide by 7, obtaining the fourth entry.}
\Pr{}{}{Next, set out the fourth entry, multiply it by 49, divide by 4, then divide by 8, and divide by 9, obtaining the fifth entry. Next, set out the fifth entry, multiply it by 81, divide by 4, then divide by 10, and divide by 11, obtaining the sixth entry. Next, set out the sixth entry, multiply it by 121, divide by 4, then divide by 12, and divide by 13, obtaining the seventh entry. Next, set out the seventh entry, multiply it by 169, divide by 4, then divide by 14, and divide by 15, obtaining the eighth entry. Next, set out the eighth entry, multiply it by 225, divide by 4, then divide by 16, and divide by 17, obtaining the ninth entry.}
\Pr{}{}{Next, set out the ninth entry, multiply it by 289, divide by 4, then divide by 18, and divide by 19, obtaining the tenth entry. Next, set out the tenth entry, multiply it by 361, divide by 4, then divide by 20, and divide by 21, obtaining the eleventh entry. Add the eleven entries together, and the total obtained is the circle’s circumference.}
\Pr{\AtKey{eP010}\Mk{mP010}{32}{33}{0}{0}}{\hyperlink{oP010}{\color{Ochre}10}}{Note: This is in fact the method given below for finding the arc length from the full chord. Multiplying the full diameter by 3 gives the perimeter of the regular hexagon inscribed in the circle. Because each side of an inscribed regular hexagon equals the radius, the proportional multiplications and divisions by the radius drop out. The division by 4 is common to every step. At the first step one divides by 2 and by 3, at the second step by 4 and by 5, increasing the divisors by 1 in turn at each step. At the first step beyond the second entry one multiplies by 9, at the next by 25, increasing the base number by 2 in turn and squaring it as multiplier (3 squared is 9; 3 plus 2 gives 5, and 5 squared is 25; follow this pattern below).}
\Pr{}{}{Here a full diameter of 100,000,000 units is taken as the working example, so the recursion is carried to the eleventh entry; when the full diameter has fewer digits, fewer steps suffice, whereas if one continues increasing the multipliers and divisors according to this pattern to infinity, one can always obtain the exact value to any desired precision.}
\HeadC{s5}{The sine, versed sine, chord, and sagitta from the arc}{Passages 11–14}{The sine, versed sine, chord, and sagitta from the arc}{}{弧背求正弦　正矢　通弦　矢}
\OrigHead{\SA{弧背求正弦　正矢　通弦　矢}}
\Guide{Four series that lead from the arc to its straight lines. Here the reader learns what the terms of a continued proportion are.}
\Pr{\AtKey{eP011}\Mk{mP011}{34}{38}{0}{0}}{\hyperlink{oP011}{\color{Ochre}11}}{\textbf{Method for finding the sine from the arc length:} Take the given value of the arc length as the first entry. Next, taking the radius as the first term of a continued proportion and the arc length as the second term, find the third term of the continued proportion. Next, set out the first entry, multiply it by the third term, and divide by the first term to obtain the value of the fourth term; divide by 2 and divide by 3 to obtain the second entry, which is to be subtracted and is written separately. Next, set out the second entry, multiply it by the third term, and divide by the first term to obtain the value of the sixth term; divide by 4 and divide by 5 to obtain the third entry, which is to be added and is written beneath the first entry.}
\Pr{}{}{Next, set out the third entry, multiply it by the third term, and divide by the first term to obtain the value of the eighth term; divide by 6 and divide by 7 to obtain the fourth entry, which is to be subtracted and is written beneath the second entry. Add the first entry and the third together, and add the second entry and the fourth entry together; subtract the two totals from each other, and the result obtained is the sine. Note: This procedure successively finds the fourth, sixth, and eighth terms of the continued proportion in order to add to and subtract from the second term. For the fourth term one divides by 2 and by 3, and for the sixth term by 4 and by 5, increasing the divisors by 1 in turn at every step. The fourth term is subtracted, the sixth term is added, and the eighth term is subtracted again, alternating to balance excess and shortfall.}
\Pr{}{}{When the numbers are small, steps may be omitted; when the numbers are large, continue finding terms in succession. (Jiankong notes: Writing additive and subtractive terms in separate columns is the general Western convention. If one invokes the ancient root-extraction convention of distinguishing addition and subtraction by positive and negative signs, marking the second, fourth, sixth, eighth, and further subtractive entries as negative numbers with a diagonal stroke, that seems much more convenient than writing them separately, with no risk of confusion.)}
\Pr{\AtKey{eP012}\Mk{mP012}{39}{39}{0}{0}}{\hyperlink{oP012}{\color{Ochre}12}}{\textbf{Method for finding the versed sine from the arc length:} Taking the radius as the first term of a continued proportion and the arc length as the second term, find the third term of the continued proportion and divide it by 2 to obtain the first entry. Next, set out the first entry, multiply it by the third term, and divide by the first term to obtain the value of the fifth term; divide by 3 and divide by 4 to obtain the second entry, which is to be subtracted and is written separately. Next, set out the second entry, multiply it by the third term, and divide by the first term to obtain the value of the seventh term; divide by 5 and divide by 6 to obtain the third entry, which is to be added and is written beneath the first entry.}
\Pr{}{}{Next, set out the third entry, multiply it by the third term, and divide by the first term to obtain the value of the ninth term; divide by 7 and divide by 8 to obtain the fourth entry, which is to be subtracted and is written beneath the second entry. Add the first entry and the third entry together, and add the second entry and the fourth entry together; subtract the two totals from each other, and the result obtained is the versed sine. Note: This procedure successively finds the fifth, seventh, and ninth terms of the continued proportion to add to and subtract from half the third term. The third term uses division by 2, while the fifth term uses division by 3 and by 4, likewise increasing the divisors by 1 in turn at every step, and alternating addition and subtraction to balance the result; the method is in substance the same as that for finding the sine.}
\Pr{\AtKey{eP013}\Mk{mP013}{40}{41}{0}{0}}{\hyperlink{oP013}{\color{Ochre}13}}{\textbf{Method for finding the full chord from the arc length:} Take the given value of the arc length as the first entry. Next, taking the radius as the first term of a continued proportion and the arc length as the second term, find the third term of the continued proportion. Next, set out the first entry, multiply it by the third term, and divide by the first term to obtain the value of the fourth term; divide by 4, then divide by 2, and divide by 3 to obtain the second entry, which is to be subtracted and is written separately. Next, set out the second entry, multiply it by the third term, and divide by the first term to obtain the value of the sixth term; divide by 4, then divide by 4, and divide by 5 to obtain the third entry, which is to be added and is written beneath the first entry.}
\Pr{}{}{Next, set out the third entry, multiply it by the third term, and divide by the first term to obtain the value of the eighth term; divide by 4, then divide by 6, and divide by 7 to obtain the fourth entry, which is to be subtracted and is written beneath the second entry. Add the first entry and the third entry together, and add the second entry and the fourth entry together; subtract the two totals from each other, and the result obtained is the full chord. Note: This method is identical to that for finding the sine, except that an extra division by 4 is applied throughout. If one divides the third term by 4 beforehand as a precomputed constant for repeated use, then the division by 4 at each step can be omitted; the same holds for finding the arc length from the full chord.}
\Pr{\AtKey{eP014}\Mk{mP014}{42}{42}{0}{0}}{\hyperlink{oP014}{\color{Ochre}14}}{\textbf{Method for finding the sagitta from the arc length:} Taking the radius as the first term of a continued proportion and the arc length as the second term, find the third term of the continued proportion; divide by 4 and divide by 2 to obtain the first entry. Next, set out the first entry, multiply it by the third term, and divide by the first term to obtain the value of the fifth term; divide by 4, then divide by 3, and divide by 4 to obtain the second entry, which is to be subtracted and is written separately. Next, set out the second entry, multiply it by the third term, and divide by the first term to obtain the value of the seventh term; divide by 4, then divide by 5, and divide by 6 to obtain the third entry, which is to be added and is written beneath the first entry.}
\Pr{}{}{Next, set out the third entry, multiply it by the third term, and divide by the first term to obtain the value of the ninth term; divide by 4, then divide by 7, and divide by 8 to obtain the fourth entry, which is to be subtracted and is written beneath the second entry. Add the first entry and the third entry together, and add the second entry and the fourth entry together; subtract the two totals from each other, and the result obtained is the sagitta. Note: This method is identical to that for finding the versed sine from the arc length, except that an extra division by 4 is applied throughout. If one divides the third term by 4 beforehand as a precomputed constant for repeated use, then the division by 4 at each step can be omitted; the same holds for finding the arc length from the sagitta.}
\HeadC{s6}{The arc from the chord, sine, versed sine, and sagitta}{Passages 15–19}{The arc from the chord, sine, versed sine, and sagitta}{}{通弦　正弦　正矢　矢求弧背}
\OrigHead{\SA{通弦　正弦　正矢　矢求弧背}}
\Guide{Four series for the way back. All entries are added; for the versed sine and the sagitta a square root comes at the end.}
\Pr{\AtKey{eP015}\Mk{mP015}{43}{44}{0}{0}}{\hyperlink{oP015}{\color{Ochre}15}}{\textbf{Method for finding the arc length from the full chord:} Take the given value of the full chord as the first entry. Next, taking the radius as the first term of a continued proportion and the full chord as the second term, find the third term of the continued proportion. Next, set out the first entry, multiply it by the third term, and divide by the first term to obtain the value of the fourth term; divide by 4, then divide by 2, and divide by 3 to obtain the second entry. Next, set out the second entry, multiply it by 9, multiply again by the third term, and divide by the first term to obtain the value of the sixth term; divide by 4, then divide by 4, and divide by 5 to obtain the third entry.}
\Pr{}{}{Next, set out the third entry, multiply it by 25, multiply again by the third term, and divide by the first term to obtain the value of the eighth term; divide by 4, then divide by 6, and divide by 7 to obtain the fourth entry. Next, set out the fourth entry, multiply it by 49, multiply again by the third term, and divide by the first term to obtain the value of the tenth term; divide by 4, then divide by 8, and divide by 9 to obtain the fifth entry. Next, set out the fifth entry, multiply it by 81, multiply again by the third term, and divide by the first term to obtain the value of the twelfth term; divide by 4, then divide by 10, and divide by 11 to obtain the sixth entry.}
\Pr{}{}{Next, set out the sixth entry, multiply it by 121, multiply again by the third term, and divide by the first term to obtain the value of the fourteenth term; divide by 4, then divide by 12, and divide by 13 to obtain the seventh entry. Next, set out the seventh entry, multiply it by 169, multiply again by the third term, and divide by the first term to obtain the value of the sixteenth term; divide by 4, then divide by 14, and divide by 15 to obtain the eighth entry. Add all the entries together, and the total obtained is the arc length.}
\Pr{\AtKey{eP016}\Mk{mP016}{45}{46}{0}{0}}{\hyperlink{oP016}{\color{Ochre}16}}{Note: This is the very method used earlier for finding the circumference from the circle’s diameter; when the second term equals the first term, the proportional multiplications and divisions by them drop out. Across all these methods, whether finding a curved arc or a straight line, as soon as the leading nonzero digit of an entry falls below the last retained unit place, one may stop; if its leading digit still stands above that unit place, one must continue finding further entries in succession to achieve full precision.}
\Pr{}{}{\textbf{Method for finding the arc length from the sine:} Take the given value of the sine as the first entry. Next, taking the radius as the first term of a continued proportion and the sine as the second term, find the third term of the continued proportion. Next, set out the first entry, multiply it by the third term, and divide by the first term to obtain the value of the fourth term; divide by 2 and divide by 3 to obtain the second entry. Next, set out the second entry, multiply it by 9, multiply again by the third term, and divide by the first term to obtain the value of the sixth term; divide by 4 and divide by 5 to obtain the third entry.}
\Pr{}{}{Next, set out the third entry, multiply it by 25, multiply again by the third term, and divide by the first term to obtain the value of the eighth term; divide by 6 and divide by 7 to obtain the fourth entry. Next, set out the fourth entry, multiply it by 49, multiply again by the third term, and divide by the first term to obtain the value of the tenth term; divide by 8 and divide by 9 to obtain the fifth entry. Next, set out the fifth entry, multiply it by 81, multiply again by the third term, and divide by the first term to obtain the value of the twelfth term; divide by 10 and divide by 11 to obtain the sixth entry.}
\Pr{}{}{Next, set out the sixth entry, multiply it by 121, multiply again by the third term, and divide by the first term to obtain the value of the fourteenth term; divide by 12 and divide by 13 to obtain the seventh entry. Next, set out the seventh entry, multiply it by 169, multiply again by the third term, and divide by the first term to obtain the value of the sixteenth term; divide by 14 and divide by 15 to obtain the eighth entry. Add all the entries together, and the total obtained is the arc length.}
\Pr{\AtKey{eP017}\Mk{mP017}{47}{47}{0}{0}}{\hyperlink{oP017}{\color{Ochre}17}}{Note: This method is identical to that for finding the arc length from the full chord, except that the division by 4 is omitted throughout.}
\Pr{}{}{\textbf{Method for finding the arc length from the versed sine:} Double the versed sine as the first entry. Next, taking the radius as the first term of a continued proportion and twice the versed sine as the third term of the continued proportion, square the third term and divide by the first term to obtain the value of the fifth term; divide by 3 and divide by 4 to obtain the second entry. Next, set out the second entry, multiply it by 4, multiply again by the third term, and divide by the first term to obtain the value of the seventh term; divide by 5 and divide by 6 to obtain the third entry. Next, set out the third entry, multiply it by 9, multiply again by the third term, and divide by the first term to obtain the value of the ninth term; divide by 7 and divide by 8 to obtain the fourth entry.}
\Pr{}{}{Next, set out the fourth entry, multiply it by 16, multiply again by the third term, and divide by the first term to obtain the value of the eleventh term; divide by 9 and divide by 10 to obtain the fifth entry. Next, set out the fifth entry, multiply it by 25, multiply again by the third term, and divide by the first term to obtain the value of the thirteenth term; divide by 11 and divide by 12 to obtain the sixth entry. Next, set out the sixth entry, multiply it by 36, multiply again by the third term, and divide by the first term to obtain the value of the fifteenth term; divide by 13 and divide by 14 to obtain the seventh entry.}
\Pr{}{}{Next, set out the seventh entry, multiply it by 49, multiply again by the third term, and divide by the first term to obtain the value of the seventeenth term; divide by 15 and divide by 16 to obtain the eighth entry. Add all the entries together: their total becomes in turn the third term of a new continued proportion; multiply it by the radius, the first term of that continued proportion, and extract the square root to obtain the second term of the continued proportion, which is the arc length.}
\Pr{\AtKey{eP018}\Mk{mP018}{48}{48}{0}{0}}{\hyperlink{oP018}{\color{Ochre}18}}{Note: The principle of this method is the same as that for finding the arc length from the full chord or from the sine, differing only in requiring one final square-root extraction, and in having its divisions start from 3 and 4 while its multipliers increase by 1 at each step before being squared.}
\Pr{}{}{\textbf{Method for finding the arc length from the sagitta:} Set out the sagitta and multiply it by 8 (that is, multiplying by 4 and multiplying by 2) to obtain the first entry. Next, taking the radius as the first term of a continued proportion and the first entry as the third term of the continued proportion, square the third term and divide by the first term to obtain the value of the fifth term; divide by 4, then divide by 3, and divide by 4 to obtain the second entry. Next, set out the second entry, multiply it by 4, multiply again by the third term, and divide by the first term to obtain the value of the seventh term; divide by 4, then divide by 5, and divide by 6 to obtain the third entry.}
\Pr{}{}{Next, set out the third entry, multiply it by 9, multiply again by the third term, and divide by the first term to obtain the value of the ninth term; divide by 4, then divide by 7, and divide by 8 to obtain the fourth entry. Next, set out the fourth entry, multiply it by 16, multiply again by the third term, and divide by the first term to obtain the value of the eleventh term; divide by 4, then divide by 9, and divide by 10 to obtain the fifth entry. Next, set out the fifth entry, multiply it by 25, multiply again by the third term, and divide by the first term to obtain the value of the thirteenth term; divide by 4, then divide by 11, and divide by 12 to obtain the sixth entry.}
\Pr{\AtKey{eP019}\Mk{mP019}{49}{50}{0}{0}}{\hyperlink{oP019}{\color{Ochre}19}}{Next, set out the sixth entry, multiply it by 36, multiply again by the third term, and divide by the first term to obtain the value of the fifteenth term; divide by 4, then divide by 13, and divide by 14 to obtain the seventh entry. Next, set out the seventh entry, multiply it by 49, multiply again by the third term, and divide by the first term to obtain the value of the seventeenth term; divide by 4, then divide by 15, and divide by 16 to obtain the eighth entry. Add all the entries together: their total becomes in turn the third term of a new continued proportion; multiply it by the radius, the first term of that continued proportion, and extract the square root to obtain the second term of the continued proportion, which is the arc length.}
\Pr{}{}{Note: This method is identical to that for finding the arc length from the versed sine, except that the first entry includes an extra multiplication by 4 while every subsequent step includes an extra division by 4.}
\HeadC{s7}{Shorter ways for large arcs}{Passages 20–22}{Shorter ways for large arcs}{}{餘弧求正弦正矢　借弧求弦求弧背}
\OrigHead{\SA{餘弧求正弦正矢　借弧求弦求弧背}}
\Guide{For a large arc the series become slow. The complementary arc, or an arc of 30, 45, or 60 degrees with known lines, makes the calculation short again.}
\Pr{\AtKey{eP020}\Mk{mP020}{51}{52}{0}{0}}{\hyperlink{oP020}{\color{Ochre}20}}{The nine methods above are all of the utmost precision: whether one is given a circular arc to find a straight trigonometric line or given a straight trigonometric line to find a circular arc, even if carried to infinity they agree without fail. When the given quantity is large, however, the number of recursive steps required grows considerable, and therefore the following methods are added.}
\Pr{}{}{\textbf{Finding the sine and versed sine from the complementary arc:} Whenever the proposed arc exceeds 45 degrees, subtract it from the quadrant arc to obtain the complementary arc. Next, using the complementary arc according to the methods for finding the versed sine and the sine from the arc length, find the versed sine of the complementary arc, which is the coversed sine of the given arc; subtracting it from the radius yields the sine of the given arc. Likewise find the sine of the complementary arc, which is the cosine of the given arc; subtracting it from the radius yields the versed sine of the given arc.}
\Pr{}{}{\textbf{Finding the given arc from the coversed sine and cosine:} Whenever the proposed sine or versed sine corresponds to an arc greater than 45 degrees, subtract it from the radius to obtain the coversed sine or the cosine. Next, using the coversed sine or the cosine according to the methods for finding the arc length from the versed sine or from the sine, find the arc length, which is the complementary arc; subtracting it from the quadrant arc yields the given arc. When the two methods above are applied to finding the sine and versed sine from the arc length, they already save a great deal of labor; when applied to finding the arc length from the versed sine or the sine, however, cases remain where labor cannot yet be saved, and therefore the following further methods are set up.}
\Pr{\AtKey{eP021}\Mk{mP021}{53}{55}{0}{0}}{\hyperlink{oP021}{\color{Ochre}21}}{\textbf{Finding the sine and cosine by borrowing an arc} (the cosine is the difference between the radius and the versed sine; since triangle calculations rarely use the versed sine directly, we find the cosine by borrowing an arc): Whenever the proposed arc exceeds 30 degrees and lies within 60 degrees, borrow the arc length of 45 degrees and subtract it and the proposed arc length from each other to obtain the difference arc length; find the sine and the versed sine of the difference arc by the preceding methods.}
\Pr{}{}{Next, take the radius as the first term of a proportion, the trigonometric line of the borrowed arc (its sine and cosine have the same value) as the second term, and the sum or difference of the sine and versed sine of the difference arc (when the proposed arc is smaller than the borrowed arc, add them to find the sine and subtract them to find the cosine; when the proposed arc is greater than the borrowed arc, subtract them to find the sine and add them to find the cosine) as the third term, and find the fourth term, which is the trigonometric increment; add it to or subtract it from the trigonometric line of the borrowed arc (when the proposed arc is smaller than the borrowed arc, subtract to find the sine and add to find the cosine; when the proposed arc is greater than the borrowed arc, add to find the sine and subtract to find the cosine) to obtain the sine and cosine of the proposed arc.}
\Pr{}{}{\textbf{Finding the arc length by borrowing a sine and cosine:} Given a sine to find the arc length, if the sine lies within 3 tenths of the radius, find the arc directly by the basic sine-to-arc method; if it exceeds 9 tenths of the radius, find the given arc by the coversed-sine method. If it exceeds 3 tenths up to 6 tenths of the radius, borrow the sine and cosine of 30 degrees; if it exceeds 6 tenths up to 8 tenths of the radius, borrow the sine and cosine of 45 degrees; if it exceeds 8 tenths up to 9 tenths of the radius, borrow the sine and cosine of 60 degrees.}
\Pr{}{}{Method: First find the cosine of the given arc; then subtract the sine of the given arc and the sine of the borrowed arc from each other to obtain the sine difference as altitude, and subtract the cosine of the given arc and the cosine of the borrowed arc from each other to obtain the cosine difference as base, finding the hypotenuse, which is the full chord of the difference arc. Next, find the arc length from this chord by the preceding full-chord-to-arc method to obtain the difference arc, and add it to or subtract it from the borrowed arc (add when the sine of the given arc is greater than the sine of the borrowed arc; subtract when the sine of the given arc is smaller than the sine of the borrowed arc) to obtain the given arc.}
\Pr{\AtKey{eP022}}{\hyperlink{oP022}{\color{Ochre}22}}{Given a cosine to find the arc length, take the cosine as the sine of the complementary arc, find the arc length as before as the complementary arc of the given arc, and subtract it from the quadrant arc to obtain the given arc. End of Book 1 of \emph{Swift Methods for Circle-Division and Precise Rates}.}
\HeadB{p3}{Book 2: examples}{Book 2: examples}{}{卷二　用法}{}
\HeadC{s8}{Sine and cosine of a given angle}{Passages 23–29a}{Sine and cosine of a given angle}{}{角度求八線}
\OrigHead{\SA{角度求八線}}
\Guide{Two angles, 43°21′50″ and its complement, are worked out to seven figures, each in several ways. The results agree.}
\Pr{\AtKey{eP023}\Mk{mP023}{56}{59}{0}{0}}{\hyperlink{oP023}{\color{Ochre}23}}{\textbf{Swift Methods for Circle-Division and Precise Rates, Book 2: Practical Applications.} The reason modern methods are more precise than ancient ones is that they are able to use triangles. Yet the parts of a triangle cannot be found from one another without the tables of the eight trigonometric lines; if at a given moment one does not have the tables at hand, even someone thoroughly versed in those methods has no way to proceed. Only by using the present method is it very easy to construct tables, and when calculating triangles with it one obtains the very same numbers without using tables as by using tables; its utility may indeed be called far-reaching. Accordingly, several examples of the method are set forth as follows.}
\Pr{}{}{\textbf{Finding the eight trigonometric lines from an angular measure.} Suppose the radius of a circle is 10,000,000; what is the sine of 43 degrees 21 minutes 50 seconds?}
\Pr{}{}{Method: Convert the degrees of the full circle into 1,296,000 seconds as the first term of the proportion; double the fixed rate for the circumference (since the full diameter is set at 20,000,000, double that of the fixed rate, the fixed rate for the circumference is likewise doubled) to obtain 62,831,853 as the second term of the proportion; and convert the given angle into 156,110 seconds as the third term of the proportion. Multiplying and dividing gives the fourth term of the proportion, 7,568,426 (with a fractional tail of .3; carrying one decimal place ensures precision in the units digit, and the same applies hereafter), as the arc length (an angular measure is the abstract count of one full revolution, whereas the arc length is the curved line of the circumference upon a given radius); write this on the right as the first entry.}
\TabRow{\TabPiece{164.00mm}{[The arc of 43°21′50″; Book 2, leaf 1 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{23.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{70.43mm}>{\raggedleft\arraybackslash}p{27.99mm}}{\toprule 
1st term & full circle in seconds & 1,296,000\\
2nd term & doubled fixed rate for the circumference & 62,831,853\\
3rd term & given angle in seconds & 156,110\\
4th term & arc length & 7,568,426.3\\
\bottomrule}{}\hss}
\Pr{}{}{Next, taking the radius, 10,000,000, as the first term of the continued proportion and the first entry (that is, the arc length) as the second term of the continued proportion, multiply and divide to obtain the third term of the continued proportion, 5,728,107, as the constant for repeated use in the proportion.}
\Pr{\AtKey{eP024}\Mk{mP024}{60}{60}{0}{0}}{\hyperlink{oP024}{\color{Ochre}24}}{Next, set out the first entry, multiply it by the third term, and divide by the first term to obtain the value of the fourth term; dividing by 6 (which is the same as dividing by 2 and then dividing by 3) gives 722,545 (.8) as the second entry, written on the left. Next, set out the second entry, multiply it by the third term, and divide by the first term to obtain the value of the sixth term; dividing by 20 (which is the same as dividing by 4 and then dividing by 5; the rest follow this pattern) gives 20,694 as the third entry, written on the right. Next, set out the third entry, multiply it by the third term, and divide by the first term to obtain the value of the eighth term; dividing by 42 gives 282 as the fourth entry, written on the left (each successive result drops by two places; since the fourth entry still has three digits, one must compute the fifth entry).}
\PrWith{\ENset}{}{}{Next, set out the fourth entry, multiply it by the third term, and divide by the first term to obtain the value of the tenth term; dividing by 72 gives 2 (.2) as the fifth entry, written on the right (since the fifth entry has only one digit, the sixth entry necessarily falls below the kept fractional place and may therefore be omitted). Next, add together the three entries on the right to obtain a total of 7,589,122 (.5), and add together the two entries on the left to obtain a total of 722,827 (.8). Set out the total on the right and subtract from it the total on the left, giving 6,866,295 (rounding the fractional remainder .7 up to 1; in the older procedure one would successively subtract and add entry by entry, whereas writing the quantities to be added on the right and the quantities to be subtracted on the left requires only two additions and one subtraction, which is more convenient), which is, for 43 degrees 21 minutes 50 seconds, its sine line.}{67.09mm}{\TabPiece{67.09mm}{[Its sine; Book 2, leaf 2 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{11.79mm}>{\raggedleft\arraybackslash}p{18.99mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.79mm}>{\raggedleft\arraybackslash}p{16.12mm}}{\toprule \TabHead{Right} &  & \TabHead{Left} & \\[2pt]\midrule
Entry 1 & 7,568,426.3 & Entry 2 & 722,545.8\\
Entry 3 & 20,694.0 & Entry 4 & 282.0\\
Entry 5 & 2.2 &  & \\
\midrule
 & 7,589,122.5 &  & 722,827.8\\
 &  &  & \\
 & 7,589,122.5 &  & \\
 & 722,827.8 &  & \\
\midrule
 & 6,866,294.7 &  & \\
\bottomrule}{}}
\Pr{\AtKey{eP025}\Mk{mP025}{61}{63}{0}{0}}{\hyperlink{oP025}{\color{Ochre}25}}{Another rule: Borrow 45 degrees and subtract the given arc in degrees from it, leaving a remainder of 1 degree 38 minutes 10 seconds as the difference angle; converting to seconds and applying proportion gives the difference-arc length, 285,555 (.2).}
\TabRow{\TabPiece{164.00mm}{[The difference arc of 1°38′10″; Book 2, leaf 3 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{23.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{70.43mm}>{\raggedleft\arraybackslash}p{27.04mm}}{\toprule 
1st term & full circle in seconds & 1,296,000\\
2nd term & doubled fixed rate for the circumference & 62,831,853\\
3rd term & difference angle in seconds & 5,890\\
4th term & difference-arc length & 285,555.2\\
\bottomrule}{}\hss}
\PrWith{\ENset}{}{}{First find its sine: take this arc length as the first entry, written on the right. Next, taking the radius as the first term of the continued proportion and the first entry as the second term of the continued proportion, find the third term of the continued proportion, 8,154, as the constant for repeated use in the proportion. Next, set out the first entry, multiply it by the third term, and divide by the first term to obtain the value of the fourth term; dividing by 6 gives 38 (.8) as the second entry, written on the left (since the result of the second entry has only two digits and drops four places below the first entry, the third entry necessarily drops below the fractional remainder and need not be computed). Subtracting the left entry from the right entry gives 285,516 (.4) as the sine of the difference arc.}{81.78mm}{\TabPiece{81.78mm}{[Its sine]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{37.97mm}>{\raggedleft\arraybackslash}p{16.12mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.79mm}>{\raggedleft\arraybackslash}p{7.50mm}}{\toprule \TabHead{Right} &  & \TabHead{Left} & \\[2pt]\midrule
Entry 1 & 285,555.2 & Entry 2 & 38.8\\
 & 38.8 &  & \\
\midrule
sine of the difference arc & 285,516.4 &  & \\
\bottomrule}{}}
\PrWith{\ENset}{}{}{Next, find its versed sine: set out the value of the third term obtained above and divide it by 2, giving 4,077 as the first entry, written on the right. Next, set out the first entry, multiply it by the third term, and divide by the first term to obtain the value of the fifth term; dividing by 12 gives a fractional remainder (.2) as the second entry, written on the left. Subtracting the left entry from the right entry gives 4,076 (.8) as the versed sine of the difference arc.}{79.09mm}{\TabPiece{79.09mm}{[Its versed sine]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{44.75mm}>{\raggedleft\arraybackslash}p{11.35mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.89mm}>{\raggedleft\arraybackslash}p{5.20mm}}{\toprule 
Entry 1 & 4,077.0 & Entry 2 & 0.2\\
 & 0.2 &  & \\
\midrule
versed sine of the difference arc & 4,076.8 &  & \\
\bottomrule}{}}
\Pr{}{}{Next, taking the radius, 10,000,000, as the first term of the proportion, the sine of 45 degrees, 7,071,068, as the second term of the proportion, and the sum of the sine and versed sine of the difference arc (added because the given arc is smaller than the borrowed arc), 289,593 (.2), as the third term of the proportion, multiply and divide to obtain the fourth term of the proportion, 204,773, as the sine difference. Subtracting this from the sine of 45 degrees, 7,071,068, leaves 6,866,295 as the sine of the given arc, identical with the number obtained above.}
\TabRow{\TabPiece{164.00mm}{[The sine once more, from the sine of 45°; Book 2, leaf 3 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{23.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{88.07mm}>{\raggedleft\arraybackslash}p{27.04mm}}{\toprule 
1st term & radius & 10,000,000\\
2nd term & sine of the borrowed arc & 7,071,068\\
3rd term & sum of the sine and versed sine of the difference arc & 289,593.2\\
4th term & sine difference & 204,773\\
 &  & \\
 &  & 7,071,068\\
 &  & 204,773\\
\midrule
 &  & 6,866,295\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP026}}{\hyperlink{oP026}{\color{Ochre}26}}{Suppose the radius of a circle is 10,000,000; what is the cosine of 43 degrees 21 minutes 50 seconds? Method: Using the seconds of the full circle and the fixed rate for the circumference, apply proportion to obtain the arc length (both the procedure and the numbers appear in the preceding problem). Next, taking the radius of the circle as the first term of the continued proportion and the arc length as the second term of the continued proportion, find the third term (number given above), and divide it by 2 to obtain 2,864,053 (.5) as the first entry, written on the right. Next, set out the first entry, multiply it by the third term, and divide by the first term to obtain the value of the fifth term; dividing by 12 gives 136,713 (.3) as the second entry, written on the left.}
\Pr{}{}{Next, set out the second entry, multiply it by the third term, and divide by the first term to obtain the value of the seventh term; dividing by 30 gives 2,610 (.3) as the third entry, written on the right. Next, set out the third entry, multiply it by the third term, and divide by the first term to obtain the value of the ninth term; dividing by 56 gives 26 (.7) as the fourth entry, written on the left. Next, set out the fourth entry, multiply it by the third term, and divide by the first term to obtain the value of the eleventh term; dividing by 90 gives a fractional remainder (.1) as the fifth entry, written on the right.}
\PrWith{\ENset}{\AtKey{eP027}\Mk{mP027}{64}{66}{0}{0}}{\hyperlink{oP027}{\color{Ochre}27}}{Next, add together the three entries on the right to obtain a total of 2,866,664, and add together the two entries on the left to obtain a total of 136,740. Set out the total on the right and subtract from it the total on the left, giving 2,729,924 as the versed sine of 43 degrees 21 minutes 50 seconds; subtracting this from the radius gives 7,270,076, which is the required cosine.}{72.77mm}{\TabPiece{72.77mm}{[The versed sine and the cosine; Book 2, leaf 4 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{17.47mm}>{\raggedleft\arraybackslash}p{18.99mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.79mm}>{\raggedleft\arraybackslash}p{16.12mm}}{\toprule \TabHead{Right} &  & \TabHead{Left} & \\[2pt]\midrule
Entry 1 & 2,864,053.5 & Entry 2 & 136,713.3\\
Entry 3 & 2,610.3 & Entry 4 & 26.7\\
Entry 5 & 0.1 &  & \\
\midrule
 & 2,866,664.0 &  & 136,740.0\\
 &  &  & \\
 & 2,866,664 &  & \\
 & 136,740 &  & \\
\midrule
versed sine & 2,729,924 &  & \\
 & 10,000,000 &  & \\
\midrule
cosine & 7,270,076 &  & \\
\bottomrule}{}}
\Pr{}{}{Another rule: Borrow 45 degrees and subtract the given angle from it to obtain the degrees, minutes, and seconds of the difference arc; by proportion obtain the arc length of the difference arc, and find its sine and versed sine (all numbers appear in the preceding problem). Then take the radius as the first term of the proportion, the cosine of 45 degrees, 7,071,068, as the second term of the proportion, and the difference between the sine and versed sine of the difference arc, 281,439 (.6), as the third term of the proportion; multiplying and dividing gives the fourth term of the proportion, 199,007 (.8). Adding this to the cosine of 45 degrees gives 7,270,076, which is the cosine of the given arc, identical with the number obtained above.}
\TabRow{\TabPiece{164.00mm}{[The cosine once more, from the cosine of 45°; Book 2, leaf 5 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{23.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{106.57mm}>{\raggedleft\arraybackslash}p{27.99mm}}{\toprule 
1st term & radius & 10,000,000\\
2nd term & cosine of the borrowed arc & 7,071,068\\
3rd term & difference between the sine and versed sine of the difference arc & 281,439.6\\
4th term & cosine difference & 199,007.8\\
 &  & \\
 &  & 7,071,068\\
 &  & 199,007.8\\
 &  & 7,270,075.8\\
\bottomrule}{}\hss}
\Pr{}{}{Suppose the radius of a circle is 10,000,000; what is the sine of 46 degrees 38 minutes 10 seconds? Method: Subtract the degrees, minutes, and seconds of the given arc from the quadrant of 90 degrees, leaving 43 degrees 21 minutes 50 seconds as the complementary arc. From this complementary arc find its versed sine (both the procedure and the numbers appear in the preceding problem), and subtract it from the radius to obtain 7,270,076, which is the sine of the given arc.}
\Pr{}{}{Another rule: Borrow 45 degrees and subtract it from the given angle, leaving 1 degree 38 minutes 10 seconds as the difference arc; from this difference arc find its sine and versed sine.}
\Pr{\AtKey{eP028}}{\hyperlink{oP028}{\color{Ochre}28}}{Next, take the radius as the first term of the proportion, the sine of 45 degrees as the second term of the proportion, and the remainder when the versed sine of the difference arc is subtracted from the sine of the difference arc as the third term of the proportion; find the fourth term of the proportion as the sine difference, and add it to the sine of 45 degrees to obtain 7,270,076, which is the sine of the given arc (both the procedure and the numbers are the same as for finding the cosine in the preceding problem).}
\Pr{}{}{Suppose the radius of a circle is 10,000,000; what is the cosine of 46 degrees 38 minutes 10 seconds? Method: Subtract the given degrees, minutes, and seconds from the quadrant of 90 degrees, leaving 43 degrees 21 minutes 50 seconds as the complementary arc; from this complementary arc find its sine, 6,866,295, which is the cosine of the given arc (both the procedure and the numbers appear in the preceding problem).}
\Pr{\AtKey{eP029a}}{\hyperlink{oP029a}{\color{Ochre}29a}}{Another rule: Find the sine and versed sine of the difference arc between the given arc and 45 degrees. Next, take the radius as the first term of the proportion, the cosine of 45 degrees as the second term of the proportion, and the sum of the sine and versed sine of the difference arc as the third term of the proportion; multiply and divide to obtain the fourth term of the proportion, and subtract it from the cosine of 45 degrees to obtain 6,866,295, which is the cosine of the given arc (both the procedure and the numbers are the same as for finding the sine in the preceding problem).}
\HeadC{s9}{Two problems on a plane triangle}{Passages 29b–31}{Two problems on a plane triangle}{}{直線三角形邊角相求}
\OrigHead{\SA{直線三角形邊角相求}}
\Guide{First two angles and a side are given, then two sides and the angle between them. The second problem takes its numbers from the first, so that the answer can be checked.}
\Pr{\AtKey{eP029b}\Mk{mP029b}{67}{69}{0}{0}}{\hyperlink{oP029b}{\color{Ochre}29b}}{\textbf{Finding sides and angles of plane rectilinear triangles from one another.} Suppose there is a rectilinear triangle \emph{ABC}, with side \emph{AB} equal to 1 zhang 8 chi 7 cun 3 fen, angle \emph{A} equal to 74 degrees, and angle \emph{B} equal to 62 degrees; what are each of the remaining two sides and one angle?}
\FigWith{\ENset}{}{}{In the figure, the triangle \emph{ABC} has side \emph{AB} and the two angles \emph{A} and \emph{B}, and we seek the remaining two sides and one angle. First add together the two angles and subtract them from the half-circle to obtain angle \emph{C} equal to 44 degrees. Next, applying proportion with the degrees of the circumference and the doubled circumference rate gives the complementary arc length of angle \emph{B} as 48,869 (.2) and the arc length of angle \emph{C} as 76,794 (.5), setting the radius at 100,000.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (51.38,49.61) -- (77.76,0);
\draw[line width=0.45pt] (51.38,49.61) -- (0,0);
\draw[line width=0.45pt] (77.76,0) -- (0,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (51.38,49.61) -- (51.38,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (12.08,11.67) -- (12.08,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (69.87,14.83) -- (69.87,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (16.8,0) arc[start angle=0,end angle=44,radius=16.8];
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (69.87,14.83) arc[start angle=118,end angle=180,radius=16.8];
\node[inner sep=0pt] at (51.38,52.51) {\FE{A}};
\node[inner sep=0pt] at (79.81,-2.05) {\FE{B}};
\node[inner sep=0pt] at (-2.05,-2.05) {\FE{C}};
\node[inner sep=0pt] at (72.24,16.5) {\FE{D}};
\node[inner sep=0pt] at (69.87,-2.9) {\FE{E}};
\node[inner sep=0pt] at (9.86,13.53) {\FE{F}};
\node[inner sep=0pt] at (12.08,-2.9) {\FE{G}};
\node[inner sep=0pt] at (51.38,-2.9) {\FE{H}};
\end{tikzpicture}}{\textbf{Figure 1.} The plane triangle, with the sines of the angles \emph{B} and \emph{C}. The print repeats this figure beside the second problem.\enspace{\color{Faint}Book 2, leaf 7 front}}{75}
\TabRow{\TabPiece{164.00mm}{[The arcs of 28° and 44°, radius 100,000; Book 2, leaf 7 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{23.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{65.24mm}>{\raggedleft\arraybackslash}p{27.04mm}}{\toprule 
1st term & full circle in degrees & 360\\
2nd term & doubled circumference rate & 628,318.53\\
3rd term & complement of angle \emph{B} in degrees & 28\\
 & angle \emph{C} in degrees & 44\\
4th term & complementary arc length of angle \emph{B} & 48,869.2\\
 & arc length of angle \emph{C} & 76,794.5\\
\bottomrule}{}\hss}
\Pr{}{}{Find the versed sine of the complementary angle of \emph{B}, 11,705, and subtract it from the radius, leaving 88,295 as the sine of angle \emph{B} (\emph{DE}); and find the sine of angle \emph{C} (\emph{FG}), 69,465 (.8).}
\TabRow{\TabPiece{96.91mm}{[The sine of angle \emph{B}; Book 2, leaf 7 back]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{56.61mm}>{\raggedleft\arraybackslash}p{13.74mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.72mm}>{\raggedleft\arraybackslash}p{9.74mm}}{\toprule \TabHead{Right} &  & \TabHead{Left} & \\[2pt]\midrule
Entry 1 & 11,940.8 & Entry 2 & 237.6\\
Entry 3 & 1.8 &  & \\
\midrule
 & 11,942.6 &  & \\
 &  &  & \\
 & 11,942.6 &  & \\
 & 237.6 &  & \\
\midrule
versed sine of the complementary angle of \emph{B} & 11,705.0 &  & \\
 & 100,000 &  & \\
\midrule
sine of angle \emph{B} & 88,295 &  & \\
\bottomrule}{}\hfil \TabPiece{60.09mm}{[The sine of angle \emph{C}]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{19.35mm}>{\raggedleft\arraybackslash}p{13.09mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.06mm}>{\raggedleft\arraybackslash}p{11.49mm}}{\toprule 
Entry 1 & 76,794.5 & Entry 2 & 7,548.1\\
Entry 3 & 222.5 & Entry 4 & 3.1\\
\midrule
 & 77,017.0 &  & 7,551.2\\
 &  &  & \\
 & 77,017.0 &  & \\
 & 7,551.2 &  & \\
\midrule
sine of angle \emph{C} & 69,465.8 &  & \\
\bottomrule}{}}
\PrWith{\ENset}{}{}{Next, taking the radius (\emph{BD}) as the first term of the proportion, the sine of angle \emph{B} (\emph{DE}) as the second term, and side \emph{AB} as the third term, find the fourth term, 1 zhang 6 chi 5 cun 3 fen 7 li 6 hao, as the interior altitude (\emph{AH}).}{40.31mm}{\TabPiece{40.31mm}{[The altitude \emph{AH}]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{14.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{22.87mm}}{\toprule 
1st term & radius\\
2nd term & sine of angle \emph{B}\\
3rd term & {}\emph{AB}\\
4th term & {}\emph{AH}\\
\bottomrule}{}}
\PrWith{\ENset}{\AtKey{eP030}\Mk{mP030}{70}{71}{0}{0}}{\hyperlink{oP030}{\color{Ochre}30}}{Next, taking the sine of angle \emph{C} (\emph{FG}) as the first term of the proportion, the radius (\emph{FC}) as the second term, and the interior altitude (\emph{AH}) as the third term, find the fourth term, 2 zhang 3 chi 8 cun 0 fen 6 li 8 hao, as side \emph{AC}.}{40.41mm}{\TabPiece{40.41mm}{[The side \emph{AC}]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{14.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{22.97mm}}{\toprule 
1st term & sine of angle \emph{C}\\
2nd term & radius\\
3rd term & {}\emph{AH}\\
4th term & {}\emph{AC}\\
\bottomrule}{}}
\Pr{}{}{Next, taking the interior altitude (\emph{AH}) as altitude and side \emph{AB} as hypotenuse, find the base, 8 chi 7 cun 9 fen 3 li 2 hao, as the smaller base segment (\emph{BH}); and taking the interior altitude (\emph{AH}) as altitude and side \emph{AC} as hypotenuse, find the base, 1 zhang 7 chi 1 cun 2 fen 5 li 2 hao, as the larger base segment (\emph{CH}). Adding together the two base segments gives 2 zhang 5 chi 9 cun 1 fen 8 li 4 hao as side \emph{BC}.}
\Pr{}{}{Suppose there is a rectilinear triangle \emph{ABC}, with side \emph{AC} equal to 2 zhang 3 chi 8 cun 0 fen 6 li 8 hao, side \emph{BC} equal to 2 zhang 5 chi 9 cun 1 fen 8 li 4 hao, and angle \emph{C} equal to 44 degrees; what are each of the remaining two angles and one side?}
\PrWith{\ENset}{}{}{Method: First apply proportion to obtain the arc length of angle \emph{C} (see the preceding problem); find its versed sine, 28,066, and subtract it from the radius to obtain 71,934 as the cosine of angle \emph{C} (\emph{CG}).}{80.34mm}{\TabPiece{80.34mm}{[The cosine of angle \emph{C}; Book 2, leaf 8 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{33.65mm}>{\raggedleft\arraybackslash}p{14.21mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.79mm}>{\raggedleft\arraybackslash}p{12.29mm}}{\toprule \TabHead{Right} &  & \TabHead{Left} & \\[2pt]\midrule
Entry 1 & 29,487.0 & Entry 2 & 1,449.1\\
Entry 3 & 28.4 & Entry 4 & 0.3\\
\midrule
 & 29,515.4 &  & 1,449.4\\
 &  &  & \\
 & 29,515.4 &  & \\
 & 1,449.4 &  & \\
\midrule
versed sine of angle \emph{C} & 28,066.0 &  & \\
 & 100,000 &  & \\
\midrule
cosine of angle \emph{C} & 71,934.0 &  & \\
\bottomrule}{}}
\PrWith{\ENset}{}{}{Next, taking the radius (\emph{CF}) as the first term of the proportion, the cosine of angle \emph{C} (\emph{CG}) as the second term, and side \emph{AC} as the third term, find the fourth term, 1 zhang 7 chi 1 cun 2 fen 5 li 2 hao, as the larger base segment (\emph{CH}); subtracting this from side \emph{BC} leaves 8 chi 7 cun 9 fen 3 li 2 hao as the smaller base segment (\emph{BH}).}{52.69mm}{\TabPiece{52.69mm}{[The larger base segment \emph{CH}]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{14.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{26.36mm}}{\toprule 
1st term & radius\\
2nd term & cosine of angle \emph{C}\\
3rd term & {}\emph{AC}\\
4th term & {}\emph{CH}\\
\bottomrule}{}}
\Pr{\AtKey{eP031}\Mk{mP031}{72}{72}{0}{0}}{\hyperlink{oP031}{\color{Ochre}31}}{Next, multiply side \emph{AC} by itself, multiply together the sum and difference of the larger base segment (\emph{CH}) and the smaller base segment (\emph{BH}), subtract the latter area from the former, and extract the square root of the remainder to obtain 1 zhang 8 chi 7 cun 3 fen as side \emph{AB} (the product of the sum and difference of the two base segments equals the product of the sum and difference of the two lateral sides, which is also equal to the difference between the squares on the two lateral sides; therefore, subtracting the product of the sum and difference of the base segments from the square of the longer lateral side leaves a remainder that is the square of the shorter lateral side).}
\PrWith{\ENset}{}{}{Next, taking side \emph{AB} as the first term of the proportion, the smaller base segment (\emph{BH}) as the second term, and the radius (\emph{BD}) as the third term, find the fourth term, 46,947 (.1), as the cosine of angle \emph{B} (\emph{BE}).}{43.70mm}{\TabPiece{43.70mm}{[The cosine of angle \emph{B}]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{14.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{26.27mm}}{\toprule 
1st term & {}\emph{AB}\\
2nd term & {}\emph{BH}\\
3rd term & radius\\
4th term & cosine of angle \emph{B}\\
\bottomrule}{}}
\PrWith{\ENset}{}{}{Next, taking the cosine of angle \emph{B} as the sine of the complementary angle of \emph{B}, apply the method of finding the arc length from the sine to obtain the arc length 48,868 (.8); dividing this by the arc length of 1 degree, 17,453 (.3) [1,745.33], yields 28 degrees as the complementary angle of \emph{B}, and subtracting this from 90 degrees gives 62 degrees, which is angle \emph{B}.}{56.00mm}{\TabPiece{56.00mm}{[The arc from the sine 46,947.1; Book 2, leaf 9 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{11.79mm}>{\raggedleft\arraybackslash}p{14.21mm}}{\toprule 
Entry 1 & 46,947.1\\
Entry 2 & 1,724.5\\
Entry 3 & 171.0\\
Entry 4 & 22.4\\
Entry 5 & 3.3\\
Entry 6 & 0.5\\
\midrule
 & 48,868.8\\
\bottomrule}{}}
\Pr{}{}{Next, adding together angles \emph{B} and \emph{C} and subtracting from the half-circle gives 72 [74] degrees as angle \emph{A}.}
\HeadC{s10}{The place of the Sun on the equator}{Passages 32–34a}{The place of the Sun on the equator}{}{弧線三角形邊角相求（一）}
\OrigHead{\SA{弧線三角形邊角相求（一）}}
\Guide{From the place of the Sun in the ecliptic follow its distance from the equator and its place on it, by a right-angled triangle on the sphere.}
\Pr{\AtKey{eP032}\Mk{mP032}{73}{75}{0}{0}}{\hyperlink{oP032}{\color{Ochre}32}}{\textbf{Finding sides and angles of spherical triangles from one another.} Suppose the maximum obliquity between the ecliptic and the celestial equator is 23 degrees 29 minutes, and the Sun’s true motion along the ecliptic is at 10 degrees of palace You; what are its equatorial co-ascension and its declination?}
\FigWith{\ENset}{}{}{In the figure (which takes one-eighth of the sphere), in the right-angled spherical triangle \emph{ABC}, \emph{AD} is the ecliptic, \emph{AE} is the celestial equator, \emph{A} is the vernal equinox, and angle \emph{A} is the angle of intersection, namely the maximum obliquity \emph{DE}; \emph{DF} is the radius, \emph{DG} is the sine, \emph{B} is the Sun, \emph{AB} is the Sun’s ecliptic distance from the vernal equinox, 40 degrees, \emph{AC} is its equatorial distance from the vernal equinox, and \emph{BC} is its declination. \emph{BH} is the sine of the ecliptic arc, and \emph{BI} is the sine of the declination; joining the line \emph{HI} from \emph{I} to \emph{H} forms the right triangle \emph{BHI}, which is similar to the right triangle \emph{DFG}. \emph{CJ} is the sine of the equatorial arc, and \emph{CFJ} and \emph{IFH} are likewise similar right triangles.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] plot[smooth] coordinates {(36,0) (35.97,2.62) (35.86,5.23) (35.69,7.83) (35.45,10.42) (35.15,12.99) (34.77,15.53) (34.33,18.04) (33.83,20.52) (33.26,22.96) (32.63,25.36) (31.93,27.7) (31.18,30) (30.36,32.24) (29.49,34.41) (28.56,36.53) (27.58,38.57) (26.54,40.54) (25.46,42.43) (24.32,44.24) (23.14,45.96) (21.92,47.6) (20.65,49.15) (19.34,50.6) (18,51.96) (16.62,53.22) (15.21,54.38) (13.78,55.43) (12.31,56.38) (10.83,57.22) (9.32,57.96) (7.79,58.58) (6.25,59.09) (4.7,59.49) (3.14,59.77) (1.57,59.94) (0,60)};
\draw[line width=0.45pt] plot[smooth] coordinates {(0,60) (-1.74,59.94) (-3.49,59.77) (-5.22,59.49) (-6.95,59.09) (-8.66,58.58) (-10.35,57.96) (-12.03,57.22) (-13.68,56.38) (-15.31,55.43) (-16.9,54.38) (-18.47,53.22) (-20,51.96) (-21.49,50.6) (-22.94,49.15) (-24.35,47.6) (-25.71,45.96) (-27.02,44.24) (-28.28,42.43) (-29.49,40.54) (-30.64,38.57) (-31.73,36.53) (-32.77,34.41) (-33.74,32.24) (-34.64,30) (-35.48,27.7) (-36.25,25.36) (-36.96,22.96) (-37.59,20.52) (-38.15,18.04) (-38.64,15.53) (-39.05,12.99) (-39.39,10.42) (-39.66,7.83) (-39.85,5.23) (-39.96,2.62) (-40,0)};
\draw[line width=0.45pt] plot[smooth] coordinates {(36,0) (35.27,2.4) (34.47,4.8) (33.61,7.18) (32.69,9.56) (31.7,11.91) (30.65,14.24) (29.54,16.55) (28.38,18.82) (27.16,21.06) (25.89,23.26) (24.57,25.41) (23.21,27.52) (21.8,29.57) (20.35,31.56) (18.86,33.5) (17.33,35.37) (15.77,37.18) (14.19,38.91) (12.57,40.57) (10.93,42.16) (9.27,43.66) (7.59,45.08) (5.9,46.41) (4.2,47.66) (2.48,48.81) (0.77,49.87) (-0.95,50.84) (-2.67,51.71) (-4.38,52.48) (-6.08,53.16) (-7.77,53.73) (-9.45,54.19) (-11.1,54.56) (-12.74,54.82) (-14.35,54.98) (-15.94,55.03)};
\draw[line width=0.45pt] plot[smooth] coordinates {(28.53,36.59) (26.76,36.56) (24.93,36.45) (23.06,36.28) (21.15,36.04) (19.2,35.73) (17.2,35.35) (15.18,34.9) (13.13,34.39) (11.05,33.81) (8.95,33.17) (6.84,32.46) (4.71,31.69) (2.57,30.86) (0.43,29.98) (-1.72,29.03) (-3.86,28.03) (-5.99,26.98) (-8.11,25.88) (-10.22,24.72) (-12.3,23.52) (-14.37,22.28) (-16.4,20.99) (-18.41,19.66) (-20.38,18.3) (-22.31,16.9) (-24.2,15.47) (-26.04,14) (-27.83,12.52) (-29.57,11) (-31.25,9.47) (-32.88,7.92) (-34.44,6.35) (-35.93,4.78) (-37.36,3.19) (-38.72,1.6) (-40,0)};
\draw[line width=0.45pt] (-40,0) -- (36,0);
\draw[line width=0.45pt] (-15.94,55.03) -- (0,55.03);
\draw[line width=0.45pt] (-15.94,55.03) -- (0,0);
\draw[line width=0.45pt] (0,60) -- (0,0);
\draw[line width=0.45pt] (17.33,35.37) -- (0,0);
\draw[line width=0.45pt] (28.53,36.59) -- (0,0);
\draw[line width=0.45pt] (17.33,35.37) -- (27.58,0);
\draw[line width=0.45pt] (28.53,36.59) -- (28.53,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (17.33,35.37) -- (27.58,35.37);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (27.58,35.37) -- (27.58,0);
\node[inner sep=0pt] at (37.45,-2.51) {\FE{A}};
\node[inner sep=0pt] at (0,-2.9) {\FE{F}};
\node[inner sep=0pt] at (0,62.9) {\FE{E}};
\node[inner sep=0pt] at (-17.99,57.08) {\FE{D}};
\node[inner sep=0pt] at (2.9,55.03) {\FE{G}};
\node[inner sep=0pt] at (16.58,38.17) {\FE{B}};
\node[inner sep=0pt] at (31.25,37.59) {\FE{C}};
\node[inner sep=0pt] at (25.91,-2.38) {\FE{H}};
\node[inner sep=0pt] at (29.98,-2.51) {\FE{J}};
\node[inner sep=0pt] at (30.25,32.96) {\FE{I}};
\end{tikzpicture}}{\textbf{Figure 2.} An eighth of the sphere. \emph{A} is the spring equinox, \emph{B} the Sun on the ecliptic \emph{AD}, \emph{C} the point of the equator \emph{AE} below it.\enspace{\color{Faint}Book 2, leaf 9 back}}{85}
\Pr{}{}{Method: First apply proportion to obtain the arc length of the maximum obliquity (\emph{DE}), 4,098,614 (.8), and the arc length of the ecliptic arc (\emph{AB}), 6,981,317; then find the sine of the maximum obliquity (\emph{DG}), 3,984,823, and the sine of the ecliptic arc (\emph{BH}), 6,427,876.}
\TabRow{\TabPiece{66.01mm}{[Two proportions for the arcs of 23°29′ and 40°; Book 2, leaf 10 front]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedleft\arraybackslash}p{14.92mm}>{\raggedright\arraybackslash\hangindent=2mm}p{49.38mm}}{\toprule 
1st term & full circle in minutes\\
2nd term & doubled circumference rate\\
3rd term & maximum obliquity in minutes\\
4th term & arc length of the maximum obliquity\\
 & \\
1st term & full circle in degrees\\
2nd term & doubled circumference rate\\
3rd term & ecliptic arc in degrees\\
4th term & arc length of the ecliptic arc\\
\bottomrule}{}\hfil \TabPiece{90.99mm}{[The sine of 23°29′; Book 2, leaf 10 back]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{39.24mm}>{\raggedleft\arraybackslash}p{18.36mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.33mm}>{\raggedleft\arraybackslash}p{15.96mm}}{\toprule \TabHead{Right} &  & \TabHead{Left} & \\[2pt]\midrule
Entry 1 & 4,098,614.8 & Entry 2 & 114,751.9\\
Entry 3 & 963.8 & Entry 4 & 3.8\\
\midrule
 & 4,099,578.6 &  & 114,755.7\\
 &  &  & \\
 & 4,099,578.6 &  & \\
 & 114,755.7 &  & \\
\midrule
sine of the maximum obliquity & 3,984,822.9 &  & \\
\bottomrule}{}}
\TabRow{\TabPiece{164.00mm}{[The sine of 40°]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{33.68mm}>{\raggedleft\arraybackslash}p{27.99mm}>{\raggedright\arraybackslash\hangindent=2mm}p{20.79mm}>{\raggedleft\arraybackslash}p{25.12mm}}{\toprule 
Entry 1 & 6,981,317.0 & Entry 2 & 567,101.5\\
Entry 3 & 13,819.9 & Entry 4 & 160.3\\
Entry 5 & 1.0 &  & \\
\midrule
 & 6,995,137.9 &  & 567,261.8\\
 &  &  & \\
 & 6,995,137.9 &  & \\
 & 567,261.8 &  & \\
\midrule
sine of the ecliptic arc & 6,427,876.1 &  & \\
\bottomrule}{}\hss}
\PrWith{\ENset}{\AtKey{eP033}\Mk{mP033}{76}{78}{0}{0}}{\hyperlink{oP033}{\color{Ochre}33}}{Next, taking the radius (\emph{DF}) as the first term of the proportion, the sine of the maximum obliquity (\emph{DG}) as the second term, and the sine of the ecliptic arc (\emph{BH}) as the third term, find the fourth term, 2,561,395, as the sine of the declination (\emph{BI}).}{64.18mm}{\TabPiece{64.18mm}{[The sine of the declination]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{14.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{46.74mm}}{\toprule 
1st term & radius\\
2nd term & sine of the maximum obliquity\\
3rd term & sine of the ecliptic arc\\
4th term & sine of the declination\\
\bottomrule}{}}
\PrWith{\ENset}{}{}{Next, applying the method of finding the arc length from the sine gives 2,590,262 (.9) as the arc length of the declination; dividing this by the arc length of 1 second, 48 (.481368), gives 53,428 as the number of seconds of declination, and converting successively by 60 gives 14 degrees 50 minutes 28 seconds, which is the Sun’s declination north of the celestial equator.}{79.83mm}{\TabPiece{79.83mm}{[The arc of the declination; Book 2, leaf 11 front]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{39.77mm}>{\raggedleft\arraybackslash}p{37.76mm}}{\toprule 
Entry 1 & 3,561,394.8 [2,561,394.8]\\
Entry 2 & 28,007.7\\
Entry 3 & 826.8\\
Entry 4 & 32.2\\
Entry 5 & 1.4\\
\midrule
arc length of the declination & 2,590,262.9\\
\bottomrule}{}}
\PrWith{\ENset}{}{}{Next, taking the radius (\emph{BF}) as hypotenuse and the sine of the declination (\emph{BI}) as altitude, find the base, 9,666,398, as the cosine of the declination (\emph{FI}); and taking the sine of the ecliptic arc (\emph{BH}) as hypotenuse and the sine of the declination (\emph{BI}) as altitude, find the base, 58,954,936 [5,895,493.6], as the line \emph{IH}. Next, taking the cosine of the declination (\emph{FI}) as the first term of the proportion, the line \emph{IH} as the second term, and the radius (\emph{CF}) as the third term, find the fourth term, 6,098,955 (.9), as the sine of the equatorial arc (\emph{CJ}; alternatively, take the product of the sum and difference of the radius and the sine of the declination as the first term, the product of the sum and difference of the sine of the ecliptic arc and the sine of the declination as the second term, and the square of the radius as the third term; find the fourth term, which is the square of the sine of the equatorial arc, and extract its square root to obtain the sine of the equatorial arc).}{55.64mm}{\TabPiece{55.64mm}{[The sine of the equatorial arc]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{14.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{38.20mm}}{\toprule 
1st term & cosine of the declination\\
2nd term & line \emph{IH}\\
3rd term & radius\\
4th term & sine of the equatorial arc\\
\bottomrule}{}}
\PrWith{\ENset}{\AtKey{eP034a}\Mk{mP034a}{79}{80}{0}{0}}{\hyperlink{oP034a}{\color{Ochre}34a}}{Next, apply the method of finding the arc length by borrowing a chord: subtract the sine of the equatorial arc from the sine of 45 degrees, leaving 971,111 (.9) [972,111.9] as altitude; find the cosine of the equatorial arc (\emph{FJ}), 7,924,817 (.7), and subtract the cosine of 45 degrees from it, leaving 853,749 (.9) as base; and find the hypotenuse, 1,293,789 (.3), as the full chord of the difference arc.}{69.99mm}{\TabPiece{69.99mm}{[The differences from the sine and cosine of 45°; Book 2, leaf 11 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{26.15mm}>{\raggedleft\arraybackslash}p{41.05mm}}{\toprule 
 & 7,071,067.8\\
 & 6,099,955.9 [6,098,955.9]\\
\midrule
sine difference & 971,111.9 [972,111.9]\\
 & \\
 & 7,924,817.7\\
 & 7,071,067.8\\
\midrule
cosine difference & 853,749.9\\
\bottomrule}{}}
\PrWith{\ENset}{}{}{Applying the method of finding the arc length from the full chord gives 1,294,693 (.2) as the difference-arc length; dividing this by the arc length of 1 second and converting the result successively by 60 gives 7 degrees 25 minutes 05 seconds as the difference arc in degrees.}{53.77mm}{\TabPiece{53.77mm}{[The arc from its chord]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{31.97mm}>{\raggedleft\arraybackslash}p{18.99mm}}{\toprule 
Entry 1 & 1,293,789.3\\
Entry 2 & 902.3\\
Entry 3 & 1.6\\
\midrule
difference-arc length & 1,294,693.2\\
\bottomrule}{}}
\Pr{}{}{Subtracting this from 45 degrees gives 37 degrees 34 minutes 55 seconds as the equatorial degrees from the equinox; adding the 90 degrees by which the vernal equinox is distant from the winter solstice, and advancing by one palace for each full 30 degrees, gives palace You, 07 degrees 54 [34] minutes 55 seconds, which is the Sun’s equatorial co-ascension.}
\HeadC{s11}{The place of Venus, by a perpendicular arc}{Passages 34b–38}{The place of Venus, by a perpendicular arc}{}{弧線三角形邊角相求（二）}
\OrigHead{\SA{弧線三角形邊角相求（二）}}
\Guide{An oblique triangle on the sphere is cut into two right-angled ones. One root in the calculation is wrong, and the longitude comes out ten seconds too small.}
\Pr{\AtKey{eP034b}\Mk{mP034b}{81}{81}{0}{0}}{\hyperlink{oP034b}{\color{Ochre}34b}}{Suppose Venus is at ecliptic longitude palace Wu, 10 degrees 55 minutes, and latitude 6 degrees 44 minutes north, with the maximum obliquity between ecliptic and equator equal to 23 degrees 29 minutes; what are its equatorial longitude and latitude?}
\FigWith{\ENset}{\AtKey{eP035}\Mk{mP035}{82}{83}{0}{0}}{\hyperlink{oP035}{\color{Ochre}35}}{In the figure, \emph{A} is the celestial pole, \emph{BC} is the celestial equator, \emph{D} is the ecliptic pole, \emph{EF} is the ecliptic, \emph{F} is the winter solstice, \emph{E} is the summer solstice, \emph{G} is the autumnal equinox, and \emph{H} is Venus, forming the oblique spherical triangle \emph{ADH}. \emph{AD} is the distance between the two poles, \emph{DH} is the planet’s distance from the ecliptic pole, \emph{AH} is the planet’s distance from the celestial pole, angle \emph{D} is the planet’s ecliptic longitude from the summer solstice, subtending arc \emph{EI}, and angle \emph{A} is the planet’s equatorial longitude from the winter solstice, subtending arc \emph{CJ}. In this triangle we have the two sides \emph{AD} and \emph{DH} together with angle \emph{D}, and we seek side \emph{AH} and angle \emph{A}. Through the autumnal equinox point \emph{G} and the planet point \emph{H} draw the quadrant arc \emph{GK}, so that \emph{HK} is an exterior perpendicular great-circle arc, and calculate by means of the two right-angled spherical triangles \emph{DHK} and \emph{AHK}.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (47,0) arc[start angle=0,end angle=360,radius=47];
\draw[line width=0.45pt] (28.29,37.54) -- (-28.29,-37.54);
\draw[line width=0.45pt] (10.99,45.7) -- (-10.99,-45.7);
\draw[line width=0.45pt] plot[smooth] coordinates {(-45.7,10.99) (-45.29,12.48) (-44.8,13.95) (-44.22,15.4) (-43.56,16.81) (-42.82,18.2) (-41.99,19.55) (-41.09,20.86) (-40.1,22.13) (-39.04,23.36) (-37.91,24.55) (-36.7,25.69) (-35.43,26.78) (-34.08,27.82) (-32.67,28.81) (-31.2,29.74) (-29.67,30.61) (-28.08,31.43) (-26.44,32.19) (-24.75,32.88) (-23.02,33.51) (-21.23,34.08) (-19.41,34.59) (-17.55,35.03) (-15.66,35.4) (-13.74,35.7) (-11.79,35.94) (-9.82,36.11) (-7.83,36.21) (-5.82,36.24) (-3.81,36.2) (-1.79,36.09) (0.24,35.92) (2.27,35.67) (4.29,35.36) (6.3,34.98) (8.3,34.53)};
\draw[line width=0.45pt] plot[smooth] coordinates {(-37.54,28.29) (-36.63,29.41) (-35.66,30.48) (-34.62,31.48) (-33.52,32.43) (-32.35,33.32) (-31.12,34.14) (-29.83,34.9) (-28.48,35.59) (-27.08,36.22) (-25.62,36.78) (-24.12,37.26) (-22.58,37.68) (-20.99,38.02) (-19.35,38.29) (-17.69,38.49) (-15.99,38.61) (-14.26,38.66) (-12.5,38.64) (-10.71,38.54) (-8.91,38.37) (-7.09,38.13) (-5.26,37.82) (-3.42,37.43) (-1.57,36.97) (0.29,36.44) (2.14,35.84) (3.99,35.18) (5.83,34.44) (7.66,33.64) (9.47,32.78) (11.27,31.86) (13.04,30.87) (14.79,29.83) (16.52,28.72) (18.21,27.57) (19.86,26.36)};
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,0) -- (3.8,46.85);
\node[inner sep=0pt] at (2.22,-1.86) {\FE{G}};
\node[inner sep=0pt] at (-39.85,30.03) {\FE{A}};
\node[inner sep=0pt] at (30.03,39.85) {\FE{B}};
\node[inner sep=0pt] at (-30.03,-39.85) {\FE{C}};
\node[inner sep=0pt] at (-48.51,11.69) {\FE{D}};
\node[inner sep=0pt] at (11.69,48.51) {\FE{E}};
\node[inner sep=0pt] at (-11.69,-48.51) {\FE{F}};
\node[inner sep=0pt] at (-0.12,34.49) {\FE{H}};
\node[inner sep=0pt] at (10.93,35.49) {\FE{I}};
\node[inner sep=0pt] at (22.86,26.36) {\FE{J}};
\node[inner sep=0pt] at (3.3,49.7) {\FE{K}};
\end{tikzpicture}}{\textbf{Figure 3.} The sphere, seen from the side of the autumn equinox \emph{G}. \emph{A} is the pole of the equator \emph{BC}, \emph{D} the pole of the ecliptic \emph{EF}, \emph{H} is Venus.\enspace{\color{Faint}Book 2, leaf 12 back}}{117}
\FigWith{\ENset}{}{}{First use triangle \emph{DHK}, as in the second figure: applying proportion gives the complementary arc length of the planet’s ecliptic polar distance \emph{DH} (that is, the arc length of \emph{HI}, the planet’s latitude north of the ecliptic) as 11,751,883 (.3) [1,175,188.33]; finding its versed sine, 68,974, and subtracting it from the radius gives 9,931,026 as the sine of the planet’s ecliptic polar distance \emph{DH} (\emph{HL}).}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-35.37,32.98) -- (33.55,-31.29);
\draw[line width=0.45pt] plot[smooth] coordinates {(-35.37,32.98) (-33.45,34.97) (-31.47,36.89) (-29.44,38.74) (-27.34,40.51) (-25.19,42.21) (-23,43.83) (-20.76,45.36) (-18.48,46.81) (-16.17,48.17) (-13.83,49.44) (-11.46,50.61) (-9.07,51.69) (-6.66,52.67) (-4.23,53.55) (-1.8,54.32) (0.63,54.99) (3.06,55.56) (5.49,56.03) (7.9,56.38) (10.3,56.63) (12.69,56.77) (15.04,56.8) (17.37,56.73) (19.67,56.55) (21.93,56.25) (24.14,55.86) (26.31,55.35) (28.43,54.74) (30.5,54.03) (32.51,53.21) (34.45,52.29) (36.33,51.28) (38.14,50.16) (39.88,48.95) (41.55,47.65) (43.13,46.25)};
\draw[line width=0.45pt] plot[smooth] coordinates {(43.13,46.25) (44.55,44.84) (45.89,43.35) (47.14,41.77) (48.3,40.11) (49.37,38.38) (50.34,36.58) (51.22,34.7) (52,32.76) (52.69,30.76) (53.27,28.69) (53.75,26.58) (54.13,24.41) (54.4,22.2) (54.58,19.94) (54.64,17.65) (54.61,15.32) (54.47,12.96) (54.22,10.58) (53.88,8.18) (53.43,5.76) (52.88,3.33) (52.22,0.9) (51.47,-1.54) (50.62,-3.97) (49.68,-6.4) (48.64,-8.81) (47.51,-11.21) (46.28,-13.58) (44.97,-15.93) (43.57,-18.25) (42.09,-20.54) (40.53,-22.78) (38.9,-24.99) (37.19,-27.14) (35.4,-29.24) (33.55,-31.29)};
\draw[line width=0.45pt] plot[smooth] coordinates {(-35.37,32.98) (-32.95,33.58) (-30.48,34.12) (-27.94,34.59) (-25.36,34.99) (-22.72,35.33) (-20.04,35.6) (-17.32,35.8) (-14.57,35.94) (-11.79,36) (-8.99,36) (-6.18,35.93) (-3.35,35.79) (-0.51,35.58) (2.33,35.31) (5.16,34.97) (7.98,34.56) (10.79,34.08) (13.58,33.54) (16.34,32.94) (19.07,32.27) (21.76,31.55) (24.41,30.76) (27.02,29.91) (29.57,29.01) (32.07,28.05) (34.51,27.04) (36.88,25.98) (39.18,24.86) (41.41,23.7) (43.55,22.5) (45.62,21.25) (47.6,19.96) (49.48,18.64) (51.28,17.28) (52.97,15.88) (54.57,14.46)};
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] plot[smooth] coordinates {(37.15,50.79) (38.58,49.37) (39.94,47.87) (41.21,46.27) (42.42,44.58) (43.53,42.81) (44.57,40.96) (45.52,39.03) (46.39,37.02) (47.17,34.95) (47.85,32.81) (48.45,30.6) (48.95,28.34) (49.36,26.02) (49.68,23.66) (49.9,21.24) (50.03,18.79) (50.06,16.31) (50,13.79) (49.84,11.24) (49.59,8.68) (49.24,6.09) (48.8,3.5) (48.26,0.9) (47.64,-1.7) (46.92,-4.3) (46.11,-6.89) (45.22,-9.47) (44.24,-12.03) (43.17,-14.57) (42.03,-17.08) (40.8,-19.56) (39.5,-22) (38.12,-24.39) (36.66,-26.74) (35.14,-29.04) (33.55,-31.29)};
\draw[line width=0.45pt] (37.15,50.79) -- (0,0);
\draw[line width=0.45pt] (43.13,46.25) -- (0,0);
\draw[line width=0.45pt] (54.57,14.46) -- (0,0);
\draw[line width=0.45pt] (54.57,14.46) -- (32.59,34.95);
\draw[line width=0.45pt] (50.05,18.22) -- (-4.15,3.87);
\draw[line width=0.45pt] (50.05,18.22) -- (28.22,38.58);
\draw[line width=0.45pt] (37.15,50.79) -- (-5.46,5.09);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-4.15,3.87) -- (28.22,38.58);
\node[inner sep=0pt] at (-2.05,-2.05) {\FE{N}};
\node[inner sep=0pt] at (-37.88,34.43) {\FE{D}};
\node[inner sep=0pt] at (44.58,48.76) {\FE{E}};
\node[inner sep=0pt] at (57.42,14.96) {\FE{I}};
\node[inner sep=0pt] at (51.18,22.47) {\FE{H}};
\node[inner sep=0pt] at (36.4,53.59) {\FE{K}};
\node[inner sep=0pt] at (-4.41,0.88) {\FE{L}};
\node[inner sep=0pt] at (35.2,35.65) {\FE{M}};
\node[inner sep=0pt] at (25.62,40.08) {\FE{O}};
\node[inner sep=0pt] at (-8.41,4.57) {\FE{P}};
\end{tikzpicture}}{\textbf{Figure 4.} The first right-angled triangle, \emph{DHK}, on the eighth of the sphere with the corners \emph{D}, \emph{E}, and the equinox. \emph{N} is the center of the sphere.\enspace{\color{Faint}Book 2, leaf 13 front}}{104}
\TabRow{\TabPiece{164.00mm}{[The cosine of 6°44′; Book 2, leaf 13 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{22.15mm}>{\raggedleft\arraybackslash}p{53.88mm}>{\raggedright\arraybackslash\hangindent=2mm}p{20.79mm}>{\raggedleft\arraybackslash}p{30.90mm}}{\toprule \TabHead{Right} &  & \TabHead{Left} & \\[2pt]\midrule
Entry 1 & 69,053.37 & Entry 2 & 79.72 [79.47]\\
Entry 3 & 0.03 &  & \\
\midrule
 & 69,053.40 &  & \\
 &  &  & \\
 & 69,053.40 &  & \\
 & 79.72 [79.47] &  & \\
\midrule
 & 68,973.68 [68,973.93] &  & \\
 & 10,000,000.00 &  & \\
\midrule
sine of arc \emph{DH} & 9,931,026.32 [9,931,026.07] &  & \\
\bottomrule}{}\hss}
\Pr{}{}{Applying proportion again gives the ecliptic arc length of angle \emph{D}, the planet’s distance from the summer solstice, as 7,141,305 (.5), and finding its sine (\emph{IM}) gives 6,549,605.}
\TabRow{\TabPiece{164.00mm}{[The sine of 40°55′; Book 2, leaf 13 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{23.18mm}>{\raggedleft\arraybackslash}p{50.05mm}>{\raggedright\arraybackslash\hangindent=2mm}p{20.79mm}>{\raggedleft\arraybackslash}p{25.12mm}}{\toprule \TabHead{Right} &  & \TabHead{Left} & \\[2pt]\midrule
Entry 1 & 7,141,305.5 & Entry 2 & 606,989.9\\
Entry 3 & 15,475.7 [15,477.7] & Entry 4 & 187.9\\
Entry 5 & 1.3 &  & \\
\midrule
 & 7,156,782.5 [7,156,784.5] &  & 607,177.8\\
 &  &  & \\
 & 7,156,782.5 [7,156,784.5] &  & \\
 & 607,177.8 &  & \\
\midrule
sine of angle \emph{D} & 6,549,604.7 [6,549,606.7] &  & \\
\bottomrule}{}\hss}
\PrWith{\ENset}{\AtKey{eP036}\Mk{mP036}{84}{85}{0}{0}}{\hyperlink{oP036}{\color{Ochre}36}}{Next, taking the radius (\emph{IN}) as the first term of the proportion, the sine of angle \emph{D} (\emph{IM}) as the second term, and the sine of \emph{DH} (\emph{HL}) as the third term, find the fourth term, 6,504,430, as the sine of the perpendicular arc (\emph{HO}).}{56.00mm}{\TabPiece{56.00mm}{[The sine of the perpendicular arc]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{14.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{31.11mm}}{\toprule 
1st term & radius (\emph{IN})\\
2nd term & sine of angle \emph{D} (\emph{IM})\\
3rd term & sine of \emph{DH} (\emph{HL})\\
4th term & sine of \emph{HK} (\emph{HO})\\
\bottomrule}{}}
\PrWith{\ENset}{}{}{Next, using the right triangle \emph{HLO}, which has hypotenuse \emph{HL} and altitude \emph{HO}, find the base \emph{LO}, 7,504,510. Next, taking the cosine of the perpendicular arc (\emph{NO}) as the first term of the proportion, \emph{LO} as the second term, and the radius (\emph{KN}) as the third term, find the fourth term, 9,880,139, as the sine (\emph{KP}) of the perpendicular arc’s distance from the ecliptic pole (\emph{DK}).}{42.38mm}{\TabPiece{42.38mm}{[The sine of the arc \emph{DK}]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{14.64mm}>{\raggedleft\arraybackslash}p{5.77mm}}{\toprule 
1st term & {}\emph{NO}\\
2nd term & {}\emph{LO}\\
3rd term & {}\emph{KN}\\
4th term & {}\emph{KP}\\
\bottomrule}{}}
\PrWith{\ENset}{}{}{Next, subtracting the sine of the perpendicular arc’s distance from the ecliptic pole from the radius leaves 119,861 as its coversed sine; applying the method of finding the arc length from the versed sine gives the arc length 1,549,846.}{69.41mm}{\TabPiece{69.41mm}{[The arc from the versed sine 119,861; Book 2, leaf 14 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{48.57mm}>{\raggedleft\arraybackslash}p{18.04mm}}{\toprule 
 & 10,000,000\\
 & 9,880,139\\
\midrule
coversed sine & 119,861\\
{}[multiply] & 2\\
\midrule
Entry 1 & 239,722.0\\
Entry 2 & 478.9\\
Entry 3 & 1.5\\
\midrule
3rd term & 240,202.4\\
 & \\
2nd term, that is, the arc length & 1,549,846\\
\bottomrule}{}}
\Pr{}{}{Dividing this by the arc length of 1 second gives 31,968, and converting successively for each full 60 gives 8 degrees 52 minutes 48 seconds as the complementary arc; subtracting this from 90 degrees gives 81 degrees 07 minutes 12 seconds as the perpendicular arc’s distance from the ecliptic pole (\emph{DK}), and subtracting the distance between the two poles (\emph{AD}) from it gives 57 degrees 38 minutes 12 seconds as the perpendicular arc’s distance from the celestial pole (\emph{AK}).}
\Pr{\AtKey{eP037}\Mk{mP037}{86}{86}{0}{0}}{\hyperlink{oP037}{\color{Ochre}37}}{As in the third figure, taking the complement of \emph{AK}, 32 degrees 21 minutes 48 seconds, apply proportion to obtain its arc length, 5,648,467 (.2); find its versed sine, 1,553,293 (.3), and subtract it from the radius to obtain 8,446,706 (.7) as the sine of the perpendicular arc’s distance from the celestial pole (\emph{KQ}).}
\Figure{112}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-35.37,32.98) -- (33.55,-31.29);
\draw[line width=0.45pt] plot[smooth] coordinates {(-35.37,32.98) (-33.45,34.97) (-31.47,36.89) (-29.44,38.74) (-27.34,40.51) (-25.19,42.21) (-23,43.83) (-20.76,45.36) (-18.48,46.81) (-16.17,48.17) (-13.83,49.44) (-11.46,50.61) (-9.07,51.69) (-6.66,52.67) (-4.23,53.55) (-1.8,54.32) (0.63,54.99) (3.06,55.56) (5.49,56.03) (7.9,56.38) (10.3,56.63) (12.69,56.77) (15.04,56.8) (17.37,56.73) (19.67,56.55) (21.93,56.25) (24.14,55.86) (26.31,55.35) (28.43,54.74) (30.5,54.03) (32.51,53.21) (34.45,52.29) (36.33,51.28) (38.14,50.16) (39.88,48.95) (41.55,47.65) (43.13,46.25)};
\draw[line width=0.45pt] plot[smooth] coordinates {(43.13,46.25) (44.55,44.84) (45.89,43.35) (47.14,41.77) (48.3,40.11) (49.37,38.38) (50.34,36.58) (51.22,34.7) (52,32.76) (52.69,30.76) (53.27,28.69) (53.75,26.58) (54.13,24.41) (54.4,22.2) (54.58,19.94) (54.64,17.65) (54.61,15.32) (54.47,12.96) (54.22,10.58) (53.88,8.18) (53.43,5.76) (52.88,3.33) (52.22,0.9) (51.47,-1.54) (50.62,-3.97) (49.68,-6.4) (48.64,-8.81) (47.51,-11.21) (46.28,-13.58) (44.97,-15.93) (43.57,-18.25) (42.09,-20.54) (40.53,-22.78) (38.9,-24.99) (37.19,-27.14) (35.4,-29.24) (33.55,-31.29)};
\draw[line width=0.45pt] plot[smooth] coordinates {(-35.37,32.98) (-32.97,33.4) (-30.51,33.75) (-27.99,34.03) (-25.42,34.25) (-22.8,34.41) (-20.14,34.5) (-17.44,34.52) (-14.71,34.48) (-11.94,34.38) (-9.16,34.2) (-6.36,33.97) (-3.54,33.66) (-0.72,33.3) (2.1,32.87) (4.92,32.38) (7.73,31.82) (10.52,31.21) (13.3,30.54) (16.05,29.8) (18.77,29.02) (21.45,28.17) (24.09,27.27) (26.69,26.33) (29.23,25.33) (31.72,24.28) (34.15,23.18) (36.52,22.05) (38.81,20.87) (41.03,19.65) (43.18,18.39) (45.24,17.1) (47.21,15.77) (49.1,14.42) (50.89,13.04) (52.58,11.63) (54.18,10.2)};
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] plot[smooth] coordinates {(17.5,56.72) (18.95,55.3) (20.36,53.78) (21.73,52.15) (23.06,50.43) (24.35,48.6) (25.59,46.69) (26.78,44.69) (27.92,42.6) (29.01,40.43) (30.04,38.18) (31.01,35.86) (31.93,33.48) (32.79,31.03) (33.58,28.52) (34.31,25.95) (34.97,23.34) (35.57,20.68) (36.1,17.98) (36.56,15.25) (36.95,12.49) (37.27,9.71) (37.52,6.9) (37.7,4.09) (37.81,1.26) (37.84,-1.56) (37.81,-4.39) (37.7,-7.2) (37.52,-10) (37.26,-12.79) (36.94,-15.54) (36.55,-18.27) (36.08,-20.97) (35.55,-23.62) (34.95,-26.23) (34.29,-28.79) (33.55,-31.29)};
\draw[line width=0.45pt] (17.5,56.72) -- (0,0);
\draw[line width=0.45pt] (43.13,46.25) -- (0,0);
\draw[line width=0.45pt] (54.18,10.2) -- (0,0);
\draw[line width=0.45pt] (54.18,10.2) -- (30.29,32.48);
\draw[line width=0.45pt] (35.12,22.73) -- (-14.38,13.41);
\draw[line width=0.45pt] (35.12,22.73) -- (13.29,43.08);
\draw[line width=0.45pt] (17.5,56.72) -- (-18.93,17.65);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (13.29,43.08) -- (-14.38,13.41);
\node[inner sep=0pt] at (-2.05,-2.05) {\FE{N}};
\node[inner sep=0pt] at (-37.88,34.43) {\FE{A}};
\node[inner sep=0pt] at (44.58,48.76) {\FE{B}};
\node[inner sep=0pt] at (35.78,-33.15) {\FE{G}};
\node[inner sep=0pt] at (57.03,10.71) {\FE{J}};
\node[inner sep=0pt] at (38.12,22.73) {\FE{H}};
\node[inner sep=0pt] at (17.25,59.61) {\FE{K}};
\node[inner sep=0pt] at (-20.98,15.6) {\FE{Q}};
\node[inner sep=0pt] at (-16.43,11.36) {\FE{R}};
\node[inner sep=0pt] at (10.66,44.04) {\FE{O}};
\node[inner sep=0pt] at (32.71,31.08) {\FE{S}};
\end{tikzpicture}}{\textbf{Figure 5.} The second right-angled triangle, \emph{AHK}, on the eighth of the sphere with the corners \emph{A}, \emph{B}, and \emph{G}.\enspace{\color{Faint}Book 2, leaf 14 front}}
\TabRow{\TabPiece{164.00mm}{[The cosine of 32°21′48″; Book 2, leaf 14 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{56.98mm}>{\raggedleft\arraybackslash}p{27.99mm}>{\raggedright\arraybackslash\hangindent=2mm}p{20.79mm}>{\raggedleft\arraybackslash}p{23.21mm}}{\toprule \TabHead{Right} &  & \TabHead{Left} & \\[2pt]\midrule
Entry 1 & 1,595,259.0 & Entry 2 & 42,414.2\\
Entry 3 & 451.1 & Entry 4 & 2.6\\
\midrule
 & 1,595,710.1 &  & 42,416.8\\
 &  &  & \\
 & 1,595,710.1 &  & \\
 & 42,416.8 &  & \\
\midrule
versed sine of the complementary arc & 1,553,293.3 &  & \\
 & 10,000,000 &  & \\
\midrule
sine of arc \emph{AK} & 8,446,706.7 &  & \\
\bottomrule}{}\hss}
\Pr{}{}{Next, taking the radius (\emph{KN}) as the first term of the proportion, the sine of the perpendicular arc’s distance from the celestial pole (\emph{KQ}) as the second term, and the cosine of the perpendicular arc (\emph{NO}) as the third term, find the fourth term, 6,415,739, as the line \emph{OR}.}
\TabRow{\TabPiece{164.00mm}{[The line \emph{OR}]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{23.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{111.03mm}}{\toprule 
1st term & radius (\emph{KN})\\
2nd term & sine of the perpendicular arc’s distance from the celestial pole (\emph{KQ})\\
3rd term & cosine of the perpendicular arc (\emph{NO})\\
4th term & line \emph{OR}\\
\bottomrule}{}\hss}
\Pr{}{}{Next, taking \emph{OR} as base and \emph{HO} as altitude, find the hypotenuse \emph{HR}, 9,136,154, as the sine of the planet’s distance from the celestial pole. Subtracting this sine from the radius leaves 863,846 as the coversed sine of the planet’s distance from the celestial pole; applying the method of finding the arc length from the versed sine gives the arc length 4,187,070.}
\TabRow{\TabPiece{164.00mm}{[The arc from the versed sine 863,846; Book 2, leaf 15 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{90.61mm}>{\raggedleft\arraybackslash}p{29.91mm}}{\toprule 
coversed sine of the planet’s distance from the celestial pole & 863,846\\
{}[multiply] & 2\\
\midrule
Entry 1 & 1,727,692.00\\
Entry 2 & 24,874.33\\
Entry 3 & 573.00\\
Entry 4 & 15.91\\
Entry 5 & 0.49\\
\midrule
3rd term & 1,753,155.73\\
 & \\
2nd term, that is, the arc length & 4,187,070\\
\bottomrule}{}\hss}
\Pr{}{}{Dividing this by the arc length of 1 second gives 86,364 (.5) as the number of seconds, and converting successively by 60 gives 23 degrees 59 minutes 24 and a half seconds as the complement of the planet’s distance from the celestial pole, which is the planet’s declination north of the celestial equator (\emph{HJ}); subtracting this from the quadrant of 90 degrees gives 66 degrees 0 minutes 35 and a half seconds as the planet’s distance from the celestial pole (\emph{AH}).}
\Pr{\AtKey{eP038}\Mk{mP038}{87}{88}{0}{0}}{\hyperlink{oP038}{\color{Ochre}38}}{Next, taking the sine of the planet’s distance from the celestial pole (\emph{HR}) as the first term of the proportion, the sine of the perpendicular arc (\emph{HO}) as the second term, and the radius (\emph{JN}) as the third term, find the fourth term, 7,119,440, as the sine of the planet’s equatorial distance from the summer solstice (\emph{JS}), and accordingly find its cosine (\emph{NS}), 7,023,074.}
\TabRow{\TabPiece{164.00mm}{[The sine of the equatorial distance]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{23.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{113.56mm}}{\toprule 
1st term & sine of the planet’s distance from the celestial pole (\emph{HR})\\
2nd term & sine of the perpendicular arc (\emph{HO})\\
3rd term & radius (\emph{JN})\\
4th term & sine of the planet’s equatorial distance from the summer solstice (\emph{JS})\\
\bottomrule}{}\hss}
\PrWith{\ENset}{}{}{Applying the method of finding the arc length by borrowing a chord, borrow the sine and cosine of 45 degrees and subtract to obtain the sine difference, 48,372, and the cosine difference, 47,994, from which find the full chord of the difference arc, 68,141 (.6).}{77.60mm}{\TabPiece{77.60mm}{[The differences from the sine and cosine of 45°; Book 2, leaf 15 back]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{42.81mm}>{\raggedleft\arraybackslash}p{32.49mm}}{\toprule 
 & 7,119,440\\
 & 7,071,068\\
\midrule
sine difference & 48,372\\
 & \\
 & 7,071,068\\
 & 7,023,074 [7,022,362]\\
\midrule
cosine difference & 47,994 [48,706]\\
 & \\
full chord of the difference arc & 68,141.6 [68,644.9]\\
\bottomrule}{}}
\PrWith{\ENset}{}{}{Next, applying the method of finding the arc length from the full chord gives the difference-arc length, 68,141 (.7); dividing this by the arc length of 1 second gives 1,405 (.5) as the number of seconds, and advancing for each full 60 gives 23 minutes 25 and a half seconds.}{66.25mm}{\TabPiece{66.25mm}{[The arc from its chord]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{31.97mm}>{\raggedleft\arraybackslash}p{31.47mm}}{\toprule 
Entry 1 & 68,141.6 [68,644.9]\\
Entry 2 & 0.1\\
\midrule
difference-arc length & 68,141.7 [68,645.0]\\
\bottomrule}{}}
\Pr{}{}{Adding this to the borrowed arc of 45 degrees, and advancing by one palace for each full 30 degrees, gives 1 palace 15 degrees 23 minutes 25 and a half seconds as the planet’s equatorial palace and degrees from the summer solstice; adding the 6 palaces by which the summer solstice is distant from the winter solstice gives 7 palaces, namely palace Wu, 15 degrees 23 minutes 25 and a half seconds, which is Venus’s equatorial longitude.}
\HeadC{s12}{The place of Venus, from three sides}{Passages 39–41}{The place of Venus, from three sides}{}{弧線三角形邊角相求（三）}
\OrigHead{\SA{弧線三角形邊角相求（三）}}
\Guide{The same triangle once more, now with its three sides given. The angle follows from a rule that is today called the law of cosines.}
\Pr{\AtKey{eP039}\Mk{mP039}{89}{91}{0}{0}}{\hyperlink{oP039}{\color{Ochre}39}}{Suppose Venus has north ecliptic latitude 6 degrees 44 minutes and north equatorial declination 23 degrees 59 minutes 24 seconds 30 thirds, with the maximum obliquity between ecliptic and equator equal to 23 degrees 29 minutes; what are its ecliptic longitude and its equatorial longitude?}
\FigWith{\ENset}{}{}{In the figure, adding together the planet’s distance from the ecliptic pole (\emph{DH}) and the distance between the two poles (\emph{AD}) gives 106 degrees 45 minutes as the sum arc (\emph{AK}), while subtracting them gives 59 degrees 47 minutes as the difference arc (\emph{AL}). Applying proportion gives the arc length of \emph{CK} (the sum arc minus a quadrant) as 2,923,426 (.5), and finding its sine (\emph{KM}) gives 2,881,963 as the cosine of the sum arc; applying proportion gives the arc length of \emph{BL} (the complement of \emph{AL}) as 5,273,803 (.2), and finding its sine (\emph{LN}) gives 5,032,713 as the cosine of the difference arc.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (47,0) arc[start angle=0,end angle=360,radius=47];
\draw[line width=0.45pt] (28.29,37.54) -- (-28.29,-37.54);
\draw[line width=0.45pt] (10.99,45.7) -- (-10.99,-45.7);
\draw[line width=0.45pt] plot[smooth] coordinates {(-45.7,10.99) (-45.29,12.48) (-44.8,13.95) (-44.22,15.4) (-43.56,16.81) (-42.82,18.2) (-41.99,19.55) (-41.09,20.86) (-40.1,22.13) (-39.04,23.36) (-37.91,24.55) (-36.7,25.69) (-35.43,26.78) (-34.08,27.82) (-32.67,28.81) (-31.2,29.74) (-29.67,30.61) (-28.08,31.43) (-26.44,32.19) (-24.75,32.88) (-23.02,33.51) (-21.23,34.08) (-19.41,34.59) (-17.55,35.03) (-15.66,35.4) (-13.74,35.7) (-11.79,35.94) (-9.82,36.11) (-7.83,36.21) (-5.82,36.24) (-3.81,36.2) (-1.79,36.09) (0.24,35.92) (2.27,35.67) (4.29,35.36) (6.3,34.98) (8.3,34.53)};
\draw[line width=0.45pt] plot[smooth] coordinates {(-37.54,28.29) (-36.63,29.41) (-35.66,30.48) (-34.62,31.48) (-33.52,32.43) (-32.35,33.32) (-31.12,34.14) (-29.83,34.9) (-28.48,35.59) (-27.08,36.22) (-25.62,36.78) (-24.12,37.26) (-22.58,37.68) (-20.99,38.02) (-19.35,38.29) (-17.69,38.49) (-15.99,38.61) (-14.26,38.66) (-12.5,38.64) (-10.71,38.54) (-8.91,38.37) (-7.09,38.13) (-5.26,37.82) (-3.42,37.43) (-1.57,36.97) (0.29,36.44) (2.14,35.84) (3.99,35.18) (5.83,34.44) (7.66,33.64) (9.47,32.78) (11.27,31.86) (13.04,30.87) (14.79,29.83) (16.52,28.72) (18.21,27.57) (19.86,26.36)};
\draw[line width=0.45pt] (5.55,46.67) -- (-16.27,-44.09);
\draw[line width=0.45pt] (-37.54,28.29) -- (0,0);
\draw[line width=0.45pt] (-45.7,10.99) -- (0,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (5.55,46.67) -- (-45.98,-21.71);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-45.98,-21.71) -- (-16.27,-44.09);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-31.12,-32.9) -- (-5.36,1.29);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-20.21,12.48) -- (-5.36,1.29);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (5.55,46.67) -- (24.44,32.44);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (2.89,35.58) -- (18.15,24.08);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (2.89,35.58) -- (-0.74,38.32);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (2.89,35.58) -- (9.18,43.94);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-16.27,-44.09) -- (-27.09,-35.94);
\node[inner sep=0pt] at (3.19,-1.16) {\FE{G}};
\node[inner sep=0pt] at (-39.85,30.03) {\FE{A}};
\node[inner sep=0pt] at (30.03,39.85) {\FE{B}};
\node[inner sep=0pt] at (-30.8,-38.99) {\FE{C}};
\node[inner sep=0pt] at (-48.55,11.49) {\FE{D}};
\node[inner sep=0pt] at (12.07,48.39) {\FE{E}};
\node[inner sep=0pt] at (-11.39,-48.57) {\FE{F}};
\node[inner sep=0pt] at (0.67,34.03) {\FE{H}};
\node[inner sep=0pt] at (11.06,34.05) {\FE{I}};
\node[inner sep=0pt] at (22.52,26.83) {\FE{J}};
\node[inner sep=0pt] at (-17.72,-46.61) {\FE{K}};
\node[inner sep=0pt] at (4.8,49.47) {\FE{L}};
\node[inner sep=0pt] at (-26.67,-33.58) {\FE{M}};
\node[inner sep=0pt] at (27.1,31.97) {\FE{N}};
\node[inner sep=0pt] at (-48.88,-21.71) {\FE{O}};
\node[inner sep=0pt] at (-33.19,-31.17) {\FE{P}};
\node[inner sep=0pt] at (-21.46,14.65) {\FE{Q}};
\node[inner sep=0pt] at (-5.83,-1.37) {\FE{R}};
\node[inner sep=0pt] at (19.5,21.74) {\FE{S}};
\node[inner sep=0pt] at (6.62,43.48) {\FE{T}};
\node[inner sep=0pt] at (-2.44,40.01) {\FE{U}};
\end{tikzpicture}}{\textbf{Figure 6.} The same view for the second problem on Venus. \emph{AK} is the sum of the arcs \emph{DH} and \emph{AD}, \emph{AL} their difference.\enspace{\color{Faint}Book 2, leaf 16 back}}{117}
\TabRow{\TabPiece{76.42mm}{[The sine of 16°45′; Book 2, leaf 17 front]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{27.41mm}>{\raggedleft\arraybackslash}p{21.20mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.34mm}>{\raggedleft\arraybackslash}p{12.37mm}}{\toprule  & \TabHead{Right} &  & \TabHead{Left}\\[2pt]\midrule
Entry 1 & 2,923,426.5 & Entry 2 & 41,641.3\\
Entry 3 & 3,177.9 [177.9] & Entry 4 & 0.3\\
\midrule
 & 2,923,604.4 &  & 41,641.6\\
 &  &  & \\
 & 2,923,604.4 &  & \\
 & 41,641.6 &  & \\
\midrule
cosine of the sum arc & 2,881,962.8 &  & \\
\bottomrule}{}\hfil \TabPiece{80.58mm}{[The sine of 30°13′]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{34.74mm}>{\raggedleft\arraybackslash}p{16.39mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.36mm}>{\raggedleft\arraybackslash}p{13.99mm}}{\toprule 
Entry 1 & 5,273,803.2 & Entry 2 & 244,467.1\\
Entry 3 & 3,399.6 & Entry 4 & 22.5\\
\midrule
 & 5,277,202.8 &  & 244,489.6\\
 &  &  & \\
 & 5,277,202.8 &  & \\
 & 244,489.6 &  & \\
\midrule
cosine of the difference arc & 5,032,713.2 &  & \\
\bottomrule}{}}
\PrWith{\ENset}{}{}{Adding the two cosines together gives 7,914,676 (\emph{KO}), and halving this gives 3,957,338 (\emph{OP}, equal to \emph{QR}) as the mean value, taken as the first term of the proportion.}{63.16mm}{\TabPiece{63.16mm}{[The mean value; Book 2, leaf 17 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{41.36mm}>{\raggedleft\arraybackslash}p{18.99mm}}{\toprule 
cosine of the sum arc & 2,881,962.8\\
cosine of the difference arc & 5,032,713.2\\
\midrule
 & 7,914,676.0\\
\midrule
mean value & 3,957,338\\
\bottomrule}{}}
\Pr{}{}{Applying proportion gives the arc length of \emph{HJ} (the complement of \emph{AH}) as 4,187,069 (.1), and finding its sine (\emph{HS}) gives 4,065,794 as the cosine of the planet’s distance from the celestial pole; subtracting this from the cosine of the difference arc (\emph{LN}) leaves 966,919 as the versed-sine difference (\emph{LT}, equal to \emph{UH}), taken as the second term of the proportion, while the radius (\emph{EG}) is taken as the third term of the proportion.}
\TabRow{\TabPiece{164.00mm}{[The sine of 23°59′24½″]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{79.93mm}>{\raggedleft\arraybackslash}p{27.99mm}>{\raggedright\arraybackslash\hangindent=2mm}p{20.79mm}>{\raggedleft\arraybackslash}p{25.12mm}}{\toprule  & \TabHead{Right} &  & \TabHead{Left}\\[2pt]\midrule
Entry 1 & 4,187,069.1 & Entry 2 & 122,342.9\\
Entry 3 & 1,072.4 & Entry 4 & 4.4\\
\midrule
 & 4,188,141.5 &  & 122,347.3\\
 &  &  & \\
 & 4,188,141.5 &  & \\
 & 122,347.3 &  & \\
\midrule
cosine of the planet’s distance from the celestial pole & 4,065,794.2 &  & \\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The versed-sine difference]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{79.93mm}>{\raggedleft\arraybackslash}p{27.99mm}}{\toprule 
cosine of the difference arc & 5,032,713.2\\
cosine of the planet’s distance from the celestial pole & 4,065,794.2\\
\midrule
versed-sine difference & 966,919.0\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP040}\Mk{mP040}{92}{93}{0}{0}}{\hyperlink{oP040}{\color{Ochre}40}}{Finding the fourth term gives 2,443,357 (.12) as the versed sine of the planet’s ecliptic distance from the summer solstice (\emph{EI}), from which the arc length is found to be 7,141,285 (.5); dividing this by the arc length of 1 second gives 147,300 as the number of seconds, which converts to 1 palace 10 degrees 55 minutes as the planet’s ecliptic distance from the summer solstice.}
\TabRow{\TabPiece{81.06mm}{[Proportion for the versed sine of angle \emph{D}; Book 2, leaf 18 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{23.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{51.34mm}}{\toprule 
1st term & mean value (\emph{QR})\\
2nd term & versed-sine difference (\emph{UH})\\
3rd term & radius (\emph{EG})\\
4th term & versed sine of angle \emph{D} (\emph{EI})\\
\bottomrule}{}\hfil \TabPiece{75.94mm}{[The arc from the versed sine 2,443,357.12]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{17.47mm}>{\raggedleft\arraybackslash}p{29.91mm}}{\toprule 
versed sine & 2,443,357.12\\
{}[multiply] & 2\\
\midrule
Entry 1 & 4,886,714.24\\
Entry 2 & 198,999.80\\
Entry 3 & 12,966.06\\
Entry 4 & 1,018.31\\
Entry 5 & 88.46\\
Entry 6 & 8.19\\
Entry 7 & 0.79\\
\midrule
3rd term & 5,099,795.85\\
 & \\
arc length & 7,141,285.5\\
\bottomrule}{}}
\PrWith{\ENset}{}{}{Adding 6 palaces gives 7 palaces, namely palace Wu, 10 degrees 55 minutes, as Venus’s ecliptic longitude (for a detailed explanation of the principle of proportion by versed-sine differences, see Part 1 of the \emph{Thorough Investigation of Calendrical Phenomena}). Next, taking the sine of the planet’s distance from the celestial pole (\emph{AH}) as the first term of the proportion, the sine of the planet’s ecliptic longitude from the summer solstice (angle \emph{D}) as the second term, and the sine of the planet’s distance from the ecliptic pole (\emph{DH}) as the third term, find the fourth term, 7,119,439, as the sine of the planet’s equatorial longitude from the summer solstice (the exterior angle at \emph{A}); finding the arc length and converting the number of seconds gives 1 palace 15 degrees 23 minutes 25 and a half seconds (all intermediate numbers appear in the preceding problem).}{56.00mm}{\TabPiece{56.00mm}{[Proportion for the sine of angle \emph{A}]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{14.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{23.18mm}}{\toprule 
1st term & sine of \emph{AH}\\
2nd term & sine of angle \emph{D}\\
3rd term & sine of \emph{DH}\\
4th term & sine of angle \emph{A}\\
\bottomrule}{}}
\Pr{}{}{Adding 6 palaces gives 7 palaces, namely palace Wu, 15 degrees 23 minutes 25 and a half seconds, which is Venus’s equatorial longitude.}
\Pr{\AtKey{eP041}}{\hyperlink{oP041}{\color{Ochre}41}}{End of Book 2 of \emph{Swift Methods for Circle-Division and Precise Rates}.}
\HeadB{p4}{Book 3: the chord}{Book 3: the chord}{}{卷三　法解上}{}
\HeadC{s13}{How the explanation was found}{Passage 42}{How the explanation was found}{}{弧矢弦相求圖解}
\OrigHead{\SA{弧矢弦相求圖解}}
\Guide{Chen Jixin tells the way of thirty years: from arcs of two and three parts to arcs of ten thousand parts, and from these to Jartoux’s rules.}
\Pr{\AtKey{eP042}\Mk{mP042}{94}{97}{0}{0}}{\hyperlink{oP042}{\color{Ochre}42}}{\textbf{Swift Methods for Circle-Division and Precise Rates, Book 3: Illustrated Explanations, Part 1. Illustrated explanations for finding arc, versed sine, and chord from one another.} Among mathematical explanations, some are obtained by following from an existing rule, and some are obtained without following from an existing rule. When an explanation is obtained by following from the rule, as the rule goes, so the explanation goes, and there it stops. When an explanation is obtained without following from the rule, the rule is as it is, yet the explanation does not stop there. If it is obtained without following from the rule, how does it come to serve as the explanation of that rule?}
\Pr{}{}{Because at the outset one was not trying to explain that rule at all, but rather sought to establish an independent method of one’s own to stand alongside the earlier rule; then, upon thinking deeply into it and arriving at the result, one found that it tallied seamlessly with the original author’s rule, and thereupon took it as the explanation of that rule. Hence, while the rule is thus, the winding reach and far-branching connections of the explanation go well beyond it. When the Master first heard of the methods of Jartoux of the Far West for finding the circumference from a circle’s diameter and for finding the chord and the versed sine from the arc length, he recognized that their underlying meaning lay deeply hidden and could not be left without seeking a thorough explanation, so he wished to establish a method of his own in order to observe wherein they agreed or differed.}
\Pr{}{}{Reflecting that ancient methods had a rule for bisecting an arc and Western methods also had a rule for trisecting an arc, he reasoned that upon further subdivision there must likewise be rules. Thinking along this line, he thereupon obtained the five-part arc and the seven-part arc. Next, setting out the three expressions for the three-part arc, the five-part arc, and the seven-part arc and examining them, he saw that their coefficients could be obtained successively by addition and subtraction, and so by adding and subtracting he carried them up to the ninety-nine-part arc; yet all of those numbers of parts were odd numbers.}
\Pr{}{}{Thinking further upon it, he obtained the two-part arc, and by pushing forward successively according to the preceding procedure to the four-part arc and six-part arc, and adding and subtracting up to the hundred-part arc, the even numbers were likewise complete; yet odd and even still stood apart and could not be united. Thinking further still, odd and even could be united; yet computing step by step grew cumbersome as the numbers multiplied, and accumulating up to thousands or tens of thousands of parts was still no easy matter. Thinking yet again, he saw that the expressions could be obtained by skipping ranks: thus from the two-part arc and the five-part arc he found the ten-part arc; from the ten-part arc he found the hundred-part arc; from the ten-part arc and the hundred-part arc he found the thousand-part arc; and from the ten-part arc and the thousand-part arc he found the ten-thousand-part arc.}
\Pr{}{}{Once he had obtained the three expressions for the hundred-part arc, the thousand-part arc, and the ten-thousand-part arc, he compared them proportionally against one another, and thus the swift methods of precise rates for finding arc, versed sine, and chord from one another were brought to completion. And when they were completed, they differed in no respect from the rules of Jartoux of the Far West, so he adopted them as the explanation thereof; is this not indeed obtaining an explanation without following from the rule? Reckoning from his step-by-step investigations until the completion of the book, more than thirty years elapsed. Looking at his explanation today, at the beginning it seems utterly unlike the original rules; yet as one advances step by step in proper order, that those rules must necessarily arise from this foundation becomes certain beyond all doubt.}
\Pr{}{}{Moreover, once a procedure is set up and a number taken, working back and forth establishes all the further rules without exhausting its utility. That is truly what is meant by saying that the rule is thus, yet the explanation does not stop there. (I, Jixin,) personally received his instruction, and not daring to disobey his dying charge, have now compiled his explanations and set forth their purport as follows.}
\HeadC{s14}{The chord of two parts, first way}{Passages 43–50a}{The chord of two parts, first way}{}{二分全弧通弦率數}
\OrigHead{\SA{二分全弧通弦率數}}
\Guide{The chord of the double arc is written as a series in the chord of the single arc. For this a quadratic equation is solved by a series, and the numbers 1, 1, 2, 5, 14, 42, 132 appear.}
\Pr{\AtKey{eP043}\Mk{mP043}{98}{101}{0}{0}}{\hyperlink{oP043}{\color{Ochre}43}}{\textbf{Finding the term-expressions of the full chord of a whole arc from the term-expressions of the full chord of a sub-arc.} Note: Finding the full chord of a whole arc from the full chord of a sub-arc is the foundation from which finding the full chord from the arc length arises. If one sought it through particular numerical values, the labor would be overwhelmingly cumbersome; here we use the borrowed-root-and-powers method solely to extract its proportional term-coefficients, for once the term-coefficients are fixed, any numerical value can be found from them.}
\Pr{}{}{Suppose an arc of a circumference is divided into two equal parts; setting the radius of the circle as the first term of a continued proportion and the full chord of one sub-arc as the second term of the continued proportion, what is the term-expression for the full chord of the whole arc? (This problem is very easy to solve by the right-triangle base-and-altitude method, yet that cannot connect systematically with all the subsequent methods; hence this problem is posed here, and the reader who follows the derivation in order will see why it cannot be altered.)}
\FigWith{\ENset}{}{}{In the figure, \emph{A} is the center of the circle, lines such as \emph{AB} are radii, \emph{BCD} is an arc of the circumference, arc \emph{BC} and arc \emph{CD} are each half of the two-part arc, that is, one sub-arc, \emph{BD} is the full chord of the whole arc, and \emph{BC} and \emph{CD} are each the full chord of one sub-arc. Now we set lines such as \emph{AB} as the first term of the continued proportion and lines such as \emph{BC} as the second term of the continued proportion, and we seek the term-expression corresponding to \emph{BD} in the continued proportion. These three lines do not of themselves form a single continued proportion, so we wish to devise a construction to extract it. Let us bisect the one-part arc \emph{BC} at \emph{E}, draw the radius \emph{AE} and the half-sub-arc full chords \emph{BE} and \emph{CE}, and draw the line \emph{BF} equal to \emph{BE}, forming the continued-proportion triangles \emph{ABE} and \emph{BEF} (see \emph{Essential Principles of Mathematical Pattern}).}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (47.49,39.85) arc[start angle=40,end angle=140,radius=62];
\draw[line width=0.45pt] (0,0) -- (47.49,39.85);
\draw[line width=0.45pt] (0,0) -- (-47.49,39.85);
\draw[line width=0.45pt] (0,0) -- (0,62);
\draw[line width=0.45pt] (47.49,39.85) -- (0,62);
\draw[line width=0.45pt] (0,62) -- (-47.49,39.85);
\draw[line width=0.45pt] (47.49,39.85) -- (-47.49,39.85);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,0) -- (26.2,56.19);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (47.49,39.85) -- (4.91,72.53);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (4.91,72.53) -- (0,62);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (47.49,39.85) -- (-4.91,51.47);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (26.2,56.19) -- (26.2,44.57);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (21.29,45.66) -- (26.2,46.75);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,62) -- (-4.91,51.47);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-4.91,51.47) -- (-4.91,28.23);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-4.91,28.23) -- (0,17.71);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (47.49,39.85) -- (0,17.71);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (47.49,39.85) -- (-4.91,28.23);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-4.91,51.47) -- (0,50.38);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-4.91,51.47) -- (0,52.56);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-4.91,28.23) -- (0,29.32);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-4.91,28.23) -- (0,27.15);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,62) -- (-4.91,39.85);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,62) -- (4.91,39.85);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,62) -- (26.2,56.19);
\node[inner sep=0pt] at (0,-2.9) {\FE{A}};
\node[inner sep=0pt] at (50.39,39.85) {\FE{B}};
\node[inner sep=0pt] at (-2.05,64.05) {\FE{C}};
\node[inner sep=0pt] at (-50.39,39.85) {\FE{D}};
\node[inner sep=0pt] at (28.42,58.06) {\FE{E}};
\node[inner sep=0pt] at (19,44.06) {\FE{F}};
\node[inner sep=0pt] at (-7.63,38.58) {\FE{G}};
\node[inner sep=0pt] at (6.36,37.34) {\FE{H}};
\node[inner sep=0pt] at (-2.05,15.66) {\FE{I}};
\node[inner sep=0pt] at (26.93,41.87) {\FE{J}};
\node[inner sep=0pt] at (27.64,48.8) {\FE{K}};
\node[inner sep=0pt] at (5.41,75.39) {\FE{L}};
\node[inner sep=0pt] at (-7.42,52.92) {\FE{M}};
\node[inner sep=0pt] at (-7.64,27.24) {\FE{N}};
\node[inner sep=0pt] at (1.99,48.71) {\FE{O}};
\node[inner sep=0pt] at (2.27,53.62) {\FE{P}};
\node[inner sep=0pt] at (2.25,30.62) {\FE{Q}};
\node[inner sep=0pt] at (2.36,26.05) {\FE{R}};
\end{tikzpicture}}{\textbf{Figure 7.} The chord \emph{BD} of two parts, first way.\enspace{\color{Faint}Book 3, leaf 3 front}}{97}
\Pr{}{}{Next, from the two points \emph{B} and \emph{D}, take the length of \emph{BC} and \emph{CD} to cut off the line \emph{BD} at \emph{G} and at \emph{H}, and draw the two lines \emph{CG} and \emph{CH}, forming the continued-proportion triangles \emph{BCG} and \emph{CGH} (and likewise \emph{DCH} and \emph{CHG}), which are similar to the continued-proportion triangles \emph{ABE} and \emph{BEF} (whenever a central angle and an inscribed angle subtend equal arcs, the central angle is double the inscribed angle; since the central angle at \emph{A} subtending the one-part arc \emph{BC} or \emph{CD} is double the two inscribed angles at \emph{B} and \emph{D}, the central angle at \emph{A} subtending the half-sub-arc \emph{BE} must equal the two inscribed angles at \emph{B} and \emph{D} subtending the one-part arcs \emph{BC} and \emph{CD}; and in isosceles triangles, when one angle is equal, the remaining two angles are necessarily equal, so the triangles are similar). Thus, just as \emph{AB} is to \emph{BE} as \emph{BE} is to \emph{EF}, so also \emph{AB} is to \emph{EF} as \emph{BC} or \emph{CD} is to \emph{GH} (since the proportions of the two sides are similar, the ratio of the first and third terms in this figure is necessarily the same as the ratio of the first and third terms in that figure).}
\Pr{\AtKey{eP044}\Mk{mP044}{102}{104}{0}{0}}{\hyperlink{oP044}{\color{Ochre}44}}{Once \emph{GH} is obtained, doubling the full chord \emph{BC} of the one-part arc or \emph{CD} gives \emph{BD} plus one \emph{GH}; subtracting \emph{GH} immediately gives \emph{BD} as the full chord of the whole arc. If one could compute directly in this way, it would certainly be very easy; however, the problem does not give the half-sub-arc full chord \emph{BE}, and moreover triangle \emph{ABE} and triangle \emph{BCG} do not form a single continued proportion. We therefore devise a further construction: first take the half-sub-arc full chord \emph{BE} as a second term to find the expression for the third term generated by \emph{BC}, and then invert that expression for the third term generated by \emph{BC} to obtain the expression for \emph{EF} as a third term, whereupon the two figures can be united into a single continued proportion.}
\Pr{}{}{From point \emph{B} take the length of \emph{BC} and draw the line \emph{BI}, forming the continued-proportion triangles \emph{ABC} and \emph{BCI}, in which \emph{BC} is the second term and \emph{CI} is the third term. Again, from point \emph{E} take the length of \emph{EF} and draw the line \emph{EJ}, and from point \emph{F} take the length of \emph{FJ} and draw the line \emph{FK}, forming the continued-proportion triangles \emph{BEF}, \emph{EFJ}, and \emph{FJK}, in which \emph{BE} is the second term, \emph{EF} is the third term, \emph{FJ} is the fourth term, and \emph{JK} is the fifth term. Next, prolong \emph{BE} and \emph{BF} to double their lengths, forming the similar triangle \emph{BLM}; fold triangle \emph{BLM} over \emph{BM} as axis to form triangle \emph{BMN}, whereupon \emph{BC} coincides with \emph{BG} (since angles \emph{CBM} and \emph{GBM} are bisected equal angles); and fold triangle \emph{BNG} over \emph{BN} as axis to form triangle \emph{BIN}, whereupon \emph{BG} coincides with \emph{BI} (since angles \emph{GBN} and \emph{IBN} are likewise bisected equal angles).}
\Pr{}{}{Again, from point \emph{M} take the length of \emph{MO} and draw the line \emph{MP}; then the continued-proportion triangles \emph{CMO} and \emph{MOP} are equal to the continued-proportion triangles \emph{EFJ} and \emph{FJK} (the two figures are triangles lying between the two parallel lines \emph{EC} and \emph{BM}, so their angles are necessarily equal, and since their respective sides are parallel and equal, they are equal).}
\Pr{}{}{Thus, taking \emph{AB} as the first term of the continued proportion, doubling \emph{BE} gives \emph{BL}, equal to the sum of \emph{BE} and \emph{EC}, as a counterpart second term, from which the counterpart third term is found to be the sum of \emph{LM} and \emph{MN} (since quadrilateral \emph{ABEC} and quadrilateral \emph{BLMN} are similar figures), which equals the sum of \emph{CM}, \emph{MN}, and \emph{NI} (since the five right triangles at \emph{B} across \emph{L}, \emph{C}, \emph{M}, \emph{G}, \emph{N}, and \emph{I} all have equal angles at \emph{B} and pairwise share a common side, all five right triangles are equal); this is four times \emph{EF}, and exceeds the third term \emph{CI} by one \emph{OP}, which is \Fr{1}{16} of the counterpart fifth term (\emph{CM} or \emph{IN} equals \emph{CO} or \emph{IQ}, and \emph{MN} equals \emph{OR} or \emph{PQ}, so the counterpart third term formed by the sum of \emph{CM}, \emph{MN}, and \emph{NI} exceeds the third term \emph{CI} by one \emph{OP} or \emph{QR}; now \emph{CM} equals \emph{EF} and \emph{OP} equals \emph{JK}, and since the counterpart third term formed by the sum of \emph{CM}, \emph{MN}, and \emph{NI} is four times \emph{EF}, the fifth term found from it must be sixteen times \emph{JK}, so \emph{OP}, being equal to \emph{JK}, is \Fr{1}{16} of the counterpart fifth term). Accordingly, taking 1 counterpart third term minus \Fr{1}{16} of the counterpart fifth term as equal to the third term \emph{CI}, we invert the relation to find the expression for the sum of \emph{CM}, \emph{MN}, and \emph{NI}, and divide it by 4 to obtain \emph{CM}, which equals \emph{EF}.}
\Pr{}{}{In this way, the value of \emph{EF} is generated not from \emph{BE}, but from \emph{BC} (since \emph{CI} is originally generated from \emph{BC}). Although the two figures \emph{ABE} and \emph{BCG} do not of themselves form a single continued proportion, their numerical expressions have now been united into a single continued proportion.}
\Pr{\AtKey{eP045}\Mk{mP045}{105}{108}{0}{0}}{\hyperlink{oP045}{\color{Ochre}45}}{Thereafter, using the proportion that \emph{AB} is to \emph{EF} as \emph{BC} is to \emph{GH}, we obtain \emph{GH} as the difference between twice the full chord of one sub-arc and the full chord of the whole arc.}
\PrWith{\ENset}{}{}{Method: Borrow 1 root as the radius (\emph{AB}) for the first term of the continued proportion, and again borrow 1 root (in the borrowed-root-and-powers method one may freely borrow any number of roots; thus ancient methods had setting up 1 celestial element, 1 earthly element, and 1 human element, and the \emph{Jade Mirror of the Four Elements} further had what it called the four elements, all of which are of this same kind) as the full chord of one sub-arc (\emph{BC}) for the second term of the continued proportion. Multiplying the second term by itself and dividing by the first term gives 1 root as the third term of the continued proportion (\emph{CI}).}{56.00mm}{\TabPiece{56.00mm}{[The third term; Book 3, leaf 5 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{13.26mm}>{\raggedleft\arraybackslash}p{14.64mm}>{\raggedleft\arraybackslash}p{14.00mm}}{\toprule \TabHead{1st term} &  & \\[2pt]\midrule
1 (\emph{AB}) &  & \\
 &  & \\
 & 2nd term & \\
 & 1 (\emph{BC}) & \\
 &  & \\
1st term & 2nd term & 3rd term\\
0 & 1 & \\
0 & 1 & \\
\midrule
0 & 0 & 1 (\emph{CI})\\
\bottomrule}{}}
\Pr{}{}{In the written layout, first set out the term ranks above (setting out as many as are to be used), and next align them as in multiplication, multiplying the upper row by the lower row: the first term has no count, so write 0 below it; 1 in the second term multiplying 0 in the first term gives 0 written below, and multiplying 1 in the second term gives 1, which is written beneath the third term, shifting down one rank in place of dividing by the first term (Jiankong notes: First term 0 and second term 1 are laid out horizontally side by side and set out in duplicate in upper and lower positions; the lower position multiplies throughout the upper position from right to left, so 1 in the lower position of the second term multiplying 1 in the upper position of the second term still gives 1, which becomes the third term. All multiplications hereafter follow this pattern).}
\Pr{}{}{Next, separately borrow 1 root as double the half-sub-arc full chord (\emph{BL}) for the counterpart second term of the continued proportion; multiplying this counterpart second term by itself and dividing by the first term (in the same layout as above) gives 1 root as the counterpart third term (the sum of \emph{LM} and \emph{MN}, that is, the sum of \emph{CM}, \emph{MN}, and \emph{NI}). Dividing it by 4 (writing the denominator 4 above the third term in place of dividing by 4) gives \Fr{1}{4} of the counterpart third term (\emph{CM}). Again, multiplying \Fr{1}{4} of the counterpart third term (\emph{CM}, equal to \emph{EF}) by itself and dividing by the first term (shifting down in rank in place of dividing by the first term, and the same applies hereafter) gives \Fr{1}{16} (the denominator 4 multiplied by itself gives denominator 16, written above the term in place of dividing, and the same applies hereafter) of the counterpart fifth term (\emph{OP}, equal to \emph{JK}).}
\Pr{}{}{Setting out the counterpart third term and subtracting \Fr{1}{16} of the counterpart fifth term gives 1 counterpart third term minus \Fr{1}{16} of the counterpart fifth term as equal to the value of 1 primary third term (\emph{CI}) (its written sign is the double line). (Jiankong notes: The counterpart third term 1 and the counterpart fifth term \Fr{1}{16} are laid out horizontally side by side and subtracted, giving the counterpart third term 1 minus \Fr{1}{16} of the counterpart fifth term, each written in the lower row beneath its respective term and arrayed on the right as equal to the primary third term 1 on the left; for all equal quantities, the convention in borrowed-root algebra is always to separate the two expressions in the middle with a double line.)}
\TabRow{\TabPiece{164.00mm}{[The third term, written in the terms of the half arc; Book 3, leaf 6 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{32.53mm}>{\raggedleft\arraybackslash}p{49.72mm}>{\raggedleft\arraybackslash}p{49.72mm}>{\raggedleft\arraybackslash}p{23.00mm}}{\toprule \TabHead{counterpart 2nd term} &  &  & \\[2pt]\midrule
1 (\emph{BL}) &  &  & \\
 &  &  & \\
1st term & counterpart 2nd term & $1/4$ counterpart 3rd term & \\
0 & 1 &  & \\
0 & 1 &  & \\
\midrule
0 & 0 & 1 (\emph{CM}) & \\
 &  &  & \\
1st term & $1/4$ counterpart 3rd term & $1/16$ counterpart 5th term & \\
0 & 1 &  & \\
0 & 1 &  & \\
\midrule
0 & 0 & 1 (\emph{OP}) & \\
 &  &  & \\
counterpart 3rd term & $1/16$ counterpart 5th term & = & 3rd term\\
1 & 0 &  & \\
subtract & 1 &  & \\
\midrule
1 & −1 & = & 1\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP046}\Mk{mP046}{109}{111}{0}{0}}{\hyperlink{oP046}{\color{Ochre}46}}{Next, to find the equal quantities for each term of the continued proportion, lay out horizontally the ranks of the counterpart first term, counterpart third term, counterpart fifth term, and so on at the right, and the ranks of the primary first term, third term, fifth term, and so on at the left (continuing them as needed up to the fifteenth term and stopping there). On the right, write 1 third term minus \Fr{1}{16} of the fifth term and multiply it by itself: the first term has no count, so write 0 below it; multiplying 0 in the upper first term by 1 in the lower third term still writes 0 below the third term (and the same hereafter); multiplying 1 in the upper third term gives 1 as a whole unit of the fifth term (a whole unit times a whole unit still gives a whole unit), and since the denominator of the fifth term is 16, write 16 beneath the fifth term (the denominator being the whole unit); multiplying minus \Fr{1}{16} of the upper fifth term gives minus \Fr{1}{16} of the seventh term (write denominator 16 above the seventh term, write 1 below the seventh term, and mark the minus sign beside it; the same applies hereafter).}
\Pr{}{}{Next, multiplying 1 upper third term by minus \Fr{1}{16} of the lower fifth term gives minus \Fr{1}{16} of the seventh term, and multiplying minus \Fr{1}{16} of the upper fifth term gives plus $\tfrac{1}{16^{2}}$ of the ninth term (because the denominator 16 of the fifth term is multiplied by itself, it becomes 16², that is, two 16s are written above the ninth term; 16³, 16⁴ and 16⁵ all follow this pattern). When the multiplication is finished, adding the partial products together gives \Fr{16}{16} of the fifth term minus \Fr{2}{16} of the seventh term plus $\tfrac{1}{16^{2}}$ of the ninth term; on the left, writing 1 third term and multiplying it by itself gives 1 fifth term, and the two results are equal.}
\TabRow{\TabPiece{164.00mm}{[The equation for the third term, squared: the fifth term; Book 3, leaf 6 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{14.92mm}>{\raggedleft\arraybackslash}p{18.59mm}>{\raggedleft\arraybackslash}p{18.44mm}>{\raggedleft\arraybackslash}p{18.44mm}>{\raggedleft\arraybackslash}p{18.44mm}>{\centering\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{14.92mm}>{\raggedleft\arraybackslash}p{15.56mm}>{\raggedleft\arraybackslash}p{15.42mm}}{\toprule \TabHead{1st term} & \TabHead{c. 3rd term} & \TabHead{$\HFr{1}{16}$\unskip\break\ignorespaces c. 5th term} & \TabHead{$\HFr{1}{16}$\unskip\break\ignorespaces c. 7th term} & \TabHead{$\HFr{1}{16^2}$\unskip\break\ignorespaces c. 9th term} & \TabHead{=} & \TabHead{1st term} & \TabHead{3rd term} & \TabHead{5th term}\\[2pt]\midrule
0 & 1 & −1 &  &  &  &  &  & \\
0 & 1 & −1 &  &  &  &  &  & \\
\midrule
0 & 0 & 16 & −1 &  &  & 0 & 1 & \\
 &  & 0 & −1 & +1 &  & 0 & 1 & \\
\midrule
0 & 0 & 16 & −2 & +1 & = & 0 & 0 & 1\\
\bottomrule}{c. = counterpart}\hss}
\Pr{}{}{Taking the numerator 16 of the fifth term on the right as divisor, divide the result on the right (taking \Fr{1}{16} of the expression, and the same hereafter): 16 in the fifth term gives 1, while 2 in the seventh term falls short of the divisor, so add one more denominator 16 above the seventh term and write the original number 2 below, doing the same for the ninth term, which gives \Fr{1}{16} of the fifth term minus $\tfrac{2}{16^{2}}$ of the seventh term plus $\tfrac{1}{16^{3}}$ of the ninth term; dividing the result on the left gives \Fr{1}{16} of the fifth term, so the two results are equal with common denominator.}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{37.50mm}>{\raggedleft\arraybackslash}p{37.50mm}>{\raggedleft\arraybackslash}p{37.50mm}>{\centering\arraybackslash}p{12.67mm}>{\raggedleft\arraybackslash}p{21.23mm}}{\toprule \TabHead{$\HFr{1}{16}$\unskip\break\ignorespaces counterpart 5th term} & \TabHead{$\HFr{1}{16^2}$\unskip\break\ignorespaces counterpart 7th term} & \TabHead{$\HFr{1}{16^3}$\unskip\break\ignorespaces counterpart 9th term} & \TabHead{=} & \TabHead{$\HFr{1}{16}$\unskip\break\ignorespaces 5th term}\\[2pt]\midrule
1 & −2 & +1 & = & 1\\
\bottomrule}{}\hss}
\Pr{}{}{Next, write separately the common-denominator equal expression for the fifth term above and the equal expression for the third term below, and multiply each side: on the right, multiplying the upper expression throughout by 1 lower third term gives $\tfrac{16}{16^{2}}$ of the seventh term (that is, \Fr{1}{16} of the seventh term, so dividing by 16 below makes it $\tfrac{1}{16^{2}}$ of the seventh term, and the rest follow this pattern) minus $\tfrac{32}{16^{3}}$ of the ninth term plus $\tfrac{1}{16^{3}}$ of the eleventh term; multiplying the upper expression throughout by minus \Fr{1}{16} of the lower fifth term gives minus $\tfrac{16}{16^{3}}$ of the ninth term plus $\tfrac{2}{16^{3}}$ of the eleventh term minus $\tfrac{1}{16^{4}}$ of the thirteenth term; adding them together gives $\tfrac{16}{16^{2}}$ of the seventh term minus $\tfrac{48}{16^{3}}$ of the ninth term plus $\tfrac{3}{16^{3}}$ of the eleventh term minus $\tfrac{1}{16^{4}}$ of the thirteenth term.}
\Pr{\AtKey{eP047}\Mk{mP047}{112}{113}{0}{0}}{\hyperlink{oP047}{\color{Ochre}47}}{On the left, multiplying \Fr{1}{16} of the upper fifth term by 1 lower third term gives \Fr{1}{16} of the seventh term, and the two results are equal.}
\TabRow{\hss \TabPiece{164.00mm}{[The seventh term; Book 3, leaf 8 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\centering\arraybackslash}p{9.92mm}>{\centering\arraybackslash}p{12.72mm}>{\centering\arraybackslash}p{12.57mm}>{\centering\arraybackslash}p{12.57mm}>{\centering\arraybackslash}p{12.57mm}>{\centering\arraybackslash}p{14.25mm}>{\centering\arraybackslash}p{14.25mm}>{\centering\arraybackslash}p{3.67mm}>{\centering\arraybackslash}p{9.92mm}>{\centering\arraybackslash}p{10.32mm}>{\centering\arraybackslash}p{10.23mm}>{\centering\arraybackslash}p{10.23mm}}{\toprule \TabHead{1st term} & \TabHead{c. 3rd term} & \TabHead{$\HFr{1}{16}$\unskip\break\ignorespaces c. 5th term} & \TabHead{$\HFr{1}{16^2}$\unskip\break\ignorespaces c. 7th term} & \TabHead{$\HFr{1}{16^3}$\unskip\break\ignorespaces c. 9th term} & \TabHead{$\HFr{1}{16^3}$\unskip\break\ignorespaces c. 11th term} & \TabHead{$\HFr{1}{16^4}$\unskip\break\ignorespaces c. 13th term} & \TabHead{=} & \TabHead{1st term} & \TabHead{3rd term} & \TabHead{$\HFr{1}{16}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{16}$\unskip\break\ignorespaces 7th term}\\[2pt]\midrule
0 & 0 & 1 & −2 & +1 &  &  &  & 0 & 0 & 1 & \\
0 & 1 & −1 &  &  &  &  &  & 0 & 1 &  & \\
\midrule
0 & 0 & 0 & 16 & −32 & +1 &  &  &  &  &  & \\
 &  & 0 & 0 & −16 & +2 & −1 &  &  &  &  & \\
\midrule
0 & 0 & 0 & 16 & −48 & +3 & −1 & = & 0 & 0 & 0 & 1\\
\bottomrule}{c. = counterpart}\hss}
\Pr{}{}{Taking the numerator 16 of the seventh term on the right as divisor to divide the result on the right, 16 in the seventh term gives 1, and 48 in the ninth term gives 3, whereas the eleventh term and thirteenth term both fall short of the divisor, so add one more denominator 16 above each of those terms and write the original numbers below, obtaining $\tfrac{1}{16^{2}}$ of the seventh term minus $\tfrac{3}{16^{3}}$ of the ninth term plus $\tfrac{3}{16^{4}}$ of the eleventh term minus $\tfrac{1}{16^{5}}$ of the thirteenth term; dividing the result on the left gives $\tfrac{1}{16^{2}}$ of the seventh term, so the two results are equal with common denominator.}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{31.29mm}>{\raggedleft\arraybackslash}p{31.29mm}>{\raggedleft\arraybackslash}p{32.97mm}>{\raggedleft\arraybackslash}p{32.97mm}>{\centering\arraybackslash}p{6.46mm}>{\raggedleft\arraybackslash}p{15.02mm}}{\toprule \TabHead{$\HFr{1}{16^2}$\unskip\break\ignorespaces counterpart 7th term} & \TabHead{$\HFr{1}{16^3}$\unskip\break\ignorespaces counterpart 9th term} & \TabHead{$\HFr{1}{16^4}$\unskip\break\ignorespaces counterpart 11th term} & \TabHead{$\HFr{1}{16^5}$\unskip\break\ignorespaces counterpart 13th term} & \TabHead{=} & \TabHead{$\HFr{1}{16^2}$\unskip\break\ignorespaces 7th term}\\[2pt]\midrule
1 & −3 & +3 & −1 & = & 1\\
\bottomrule}{}\hss}
\Pr{}{}{Next, write separately the common-denominator equal expression for the seventh term above and the equal expression for the third term below, and multiply each side: on the right, multiplying the upper expression throughout by 1 third term gives $\tfrac{16}{16^{3}}$ of the ninth term minus $\tfrac{48}{16^{4}}$ of the eleventh term plus $\tfrac{48}{16^{5}}$ of the thirteenth term minus $\tfrac{1}{16^{5}}$ of the fifteenth term; multiplying the upper expression throughout by minus \Fr{1}{16} of the fifth term gives minus $\tfrac{16}{16^{4}}$ of the eleventh term plus $\tfrac{48}{16^{5}}$ of the thirteenth term minus $\tfrac{3}{16^{5}}$ of the fifteenth term (terms beyond the fifteenth term are truncated and unused, so the calculation stops at the fifteenth term; for by the fifteenth term of the continued proportion the values are already sufficiently precise, and when we come to the rules for finding arc length, chord, and versed sine from one another, the coefficients can be determined in regular order without computing endlessly); adding them together gives $\tfrac{16}{16^{3}}$ of the ninth term minus $\tfrac{64}{16^{4}}$ of the eleventh term plus $\tfrac{96}{16^{5}}$ of the thirteenth term minus $\tfrac{4}{16^{5}}$ of the fifteenth term. On the left, multiplying $\tfrac{1}{16^{2}}$ of the upper seventh term by 1 third term gives $\tfrac{1}{16^{2}}$ of the ninth term, and the two results are equal.}
\TabRow{\hss \TabPiece{164.00mm}{[The ninth term; Book 3, leaf 9 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\centering\arraybackslash}p{8.14mm}>{\centering\arraybackslash}p{10.06mm}>{\centering\arraybackslash}p{9.92mm}>{\centering\arraybackslash}p{9.92mm}>{\centering\arraybackslash}p{9.92mm}>{\centering\arraybackslash}p{11.60mm}>{\centering\arraybackslash}p{11.60mm}>{\centering\arraybackslash}p{11.60mm}>{\centering\arraybackslash}p{3.67mm}>{\centering\arraybackslash}p{8.14mm}>{\centering\arraybackslash}p{8.29mm}>{\centering\arraybackslash}p{8.26mm}>{\centering\arraybackslash}p{8.26mm}>{\centering\arraybackslash}p{8.26mm}}{\toprule \TabHead{1st term} & \TabHead{c. 3rd term} & \TabHead{$\HFr{1}{16}$\unskip\break\ignorespaces c. 5th term} & \TabHead{$\HFr{1}{16^2}$\unskip\break\ignorespaces c. 7th term} & \TabHead{$\HFr{1}{16^3}$\unskip\break\ignorespaces c. 9th term} & \TabHead{$\HFr{1}{16^4}$\unskip\break\ignorespaces c. 11th term} & \TabHead{$\HFr{1}{16^5}$\unskip\break\ignorespaces c. 13th term} & \TabHead{$\HFr{1}{16^5}$\unskip\break\ignorespaces c. 15th term} & \TabHead{=} & \TabHead{1st term} & \TabHead{3rd term} & \TabHead{5th term} & \TabHead{$\HFr{1}{16^2}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{16^2}$\unskip\break\ignorespaces 9th term}\\[2pt]\midrule
0 & 0 & 0 & 1 & −3 & +3 & −1 &  &  & 0 & 0 & 0 & 1 & \\
0 & 1 & −1 &  &  &  &  &  &  & 0 & 1 &  &  & \\
\midrule
0 & 0 & 0 & 0 & 16 & −48 & +48 & −1 &  &  &  &  &  & \\
 &  & 0 & 0 & 0 & −16 & +48 & −3 &  &  &  &  &  & \\
\midrule
0 & 0 & 0 & 0 & 16 & −64 & +96 & −4 & = & 0 & 0 & 0 & 0 & 1\\
\bottomrule}{c. = counterpart}\hss}
\Pr{}{}{Taking the numerator 16 of the ninth term on the right as divisor to divide the result on the right, 16 in the ninth term gives 1, 64 in the eleventh term gives 4, and 96 in the thirteenth term gives 6, whereas 4 in the fifteenth term falls short of the divisor, so add one more denominator 16 above and write the original number below, obtaining $\tfrac{1}{16^{3}}$ of the ninth term minus $\tfrac{4}{16^{4}}$ of the eleventh term plus $\tfrac{6}{16^{5}}$ of the thirteenth term minus $\tfrac{4}{16^{6}}$ of the fifteenth term; dividing the result on the left gives $\tfrac{1}{16^{3}}$ of the ninth term, so the two results are equal with common denominator (and all following steps follow this pattern).}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{31.01mm}>{\raggedleft\arraybackslash}p{32.69mm}>{\raggedleft\arraybackslash}p{32.69mm}>{\raggedleft\arraybackslash}p{32.69mm}>{\centering\arraybackslash}p{6.18mm}>{\raggedleft\arraybackslash}p{14.74mm}}{\toprule \TabHead{$\HFr{1}{16^3}$\unskip\break\ignorespaces counterpart 9th term} & \TabHead{$\HFr{1}{16^4}$\unskip\break\ignorespaces counterpart 11th term} & \TabHead{$\HFr{1}{16^5}$\unskip\break\ignorespaces counterpart 13th term} & \TabHead{$\HFr{1}{16^6}$\unskip\break\ignorespaces counterpart 15th term} & \TabHead{=} & \TabHead{$\HFr{1}{16^3}$\unskip\break\ignorespaces 9th term}\\[2pt]\midrule
1 & −4 & +6 & −4 & = & 1\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP048}\Mk{mP048}{114}{115}{0}{0}}{\hyperlink{oP048}{\color{Ochre}48}}{Next, write separately the common-denominator equal expression for the ninth term above and the equal expression for the third term below; multiplying and dividing by the preceding procedure gives $\tfrac{1}{16^{4}}$ of the eleventh term minus $\tfrac{5}{16^{5}}$ of the thirteenth term plus $\tfrac{10}{16^{6}}$ of the fifteenth term as equal with common denominator to $\tfrac{1}{16^{4}}$ of the eleventh term. Next, write separately the common-denominator equal expression for the eleventh term above and the equal expression for the third term below; multiplying and dividing gives $\tfrac{1}{16^{5}}$ of the thirteenth term minus $\tfrac{6}{16^{6}}$ of the fifteenth term as equal with common denominator to $\tfrac{1}{16^{5}}$ of the thirteenth term.}
\Pr{}{}{Next, write separately the common-denominator equal expression for the thirteenth term above and the equal expression for the third term below; multiplying and dividing gives $\tfrac{1}{16^{6}}$ of the fifteenth term as equal to the same quantity (identical because terms beyond the fifteenth on the right are not used).}
\TabRow{\hss \TabPiece{164.00mm}{[The eleventh, thirteenth, and fifteenth terms; Book 3, leaf 10 front]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\centering\arraybackslash}p{6.86mm}>{\centering\arraybackslash}p{8.25mm}>{\centering\arraybackslash}p{8.11mm}>{\centering\arraybackslash}p{8.11mm}>{\centering\arraybackslash}p{8.11mm}>{\centering\arraybackslash}p{9.71mm}>{\centering\arraybackslash}p{9.71mm}>{\centering\arraybackslash}p{9.71mm}>{\centering\arraybackslash}p{3.44mm}>{\centering\arraybackslash}p{6.86mm}>{\centering\arraybackslash}p{6.88mm}>{\centering\arraybackslash}p{6.88mm}>{\centering\arraybackslash}p{6.88mm}>{\centering\arraybackslash}p{6.88mm}>{\centering\arraybackslash}p{6.93mm}>{\centering\arraybackslash}p{6.93mm}>{\centering\arraybackslash}p{6.93mm}}{\toprule \TabHead{1st term} & \TabHead{c. 3rd term} & \TabHead{$\HFr{1}{16}$\unskip\break\ignorespaces c. 5th term} & \TabHead{$\HFr{1}{16^2}$\unskip\break\ignorespaces c. 7th term} & \TabHead{$\HFr{1}{16^3}$\unskip\break\ignorespaces c. 9th term} & \TabHead{$\HFr{1}{16^4}$\unskip\break\ignorespaces c. 11th term} & \TabHead{$\HFr{1}{16^5}$\unskip\break\ignorespaces c. 13th term} & \TabHead{$\HFr{1}{16^6}$\unskip\break\ignorespaces c. 15th term} & \TabHead{=} & \TabHead{1st term} & \TabHead{3rd term} & \TabHead{$\HFr{1}{16}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{16^2}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{16^3}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{16^4}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{16^5}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{16^6}$\unskip\break\ignorespaces 15th term}\\[2pt]\midrule
0 & 0 & 0 & 0 & 1 & −4 & +6 & −4 &  & 0 & 0 & 0 & 0 & 1 &  &  & \\
0 & 1 & −1 &  &  &  &  &  &  & 0 & 1 &  &  &  &  &  & \\
\midrule
0 & 0 & 0 & 0 & 0 & 16 & −64 & +96 &  &  &  &  &  &  &  &  & \\
 &  & 0 & 0 & 0 & 0 & −16 & +64 &  &  &  &  &  &  &  &  & \\
\midrule
0 & 0 & 0 & 0 & 0 & 16 & −80 & +160 &  & 0 & 0 & 0 & 0 & 0 & 16 &  & \\
\midrule
 &  &  &  &  & 1 & −5 & +10 & = &  &  &  &  &  & 1 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
0 & 0 & 0 & 0 & 0 & 1 & −5 & +10 &  & 0 & 0 & 0 & 0 & 0 & 1 &  & \\
0 & 1 & −1 &  &  &  &  &  &  & 0 & 1 &  &  &  &  &  & \\
\midrule
0 & 0 & 0 & 0 & 0 & 0 & 16 & −80 &  &  &  &  &  &  &  &  & \\
 &  & 0 & 0 & 0 & 0 & 0 & −16 &  &  &  &  &  &  &  &  & \\
\midrule
0 & 0 & 0 & 0 & 0 & 0 & 16 & −96 &  & 0 & 0 & 0 & 0 & 0 & 0 & 16 & \\
\midrule
 &  &  &  &  &  & 1 & −6 & = &  &  &  &  &  &  & 1 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
0 & 0 & 0 & 0 & 0 & 0 & 1 & −6 &  & 0 & 0 & 0 & 0 & 0 & 0 & 1 & \\
0 & 1 & −1 &  &  &  &  &  &  & 0 & 1 &  &  &  &  &  & \\
\midrule
0 & 0 & 0 & 0 & 0 & 0 & 0 & 16 &  & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 16\\
\midrule
 &  &  &  &  &  &  & 1 & = &  &  &  &  &  &  &  & 1\\
\bottomrule}{c. = counterpart}\hss}
\Pr{}{}{Having obtained the equal expressions for all the terms, set out the equal expression for the third term at the top, and in accordance with each deficient term on the right, take the corresponding left-and-right equal expressions and add them in successively; where plus and minus have unlike signs, take their difference instead of their sum, following the plus sign when the plus number is larger and the minus sign when the minus number is larger. Adding 1 part of the fifth-term equal expression gives, on the right, 1 third term minus 2 parts of the seventh term (all denominators being as above) plus 1 part of the ninth term, equal to, on the left, 1 third term plus 1 part of the fifth term.}
\Pr{}{}{Next, adding 2 parts of the seventh-term equal expression gives, on the right, 1 third term minus 5 parts of the ninth term plus 6 parts of the eleventh term minus 2 parts of the thirteenth term, equal to, on the left, 1 third term plus 1 part of the fifth term plus 2 parts of the seventh term. Next, adding 5 parts of the ninth-term equal expression gives, on the right, 1 third term minus 14 parts of the eleventh term plus 28 parts of the thirteenth term minus 20 parts of the fifteenth term, equal to, on the left, 1 third term plus 1 part of the fifth term plus 2 parts of the seventh term plus 5 parts of the ninth term.}
\Pr{\AtKey{eP049}\Mk{mP049}{116}{118}{0}{0}}{\hyperlink{oP049}{\color{Ochre}49}}{Next, adding 14 parts of the eleventh-term equal expression gives, on the right, 1 third term minus 42 parts of the thirteenth term plus 120 parts of the fifteenth term, equal to, on the left, 1 third term plus 1 part of the fifth term plus 2 parts of the seventh term plus 5 parts of the ninth term plus 14 parts of the eleventh term. Next, adding 42 parts of the thirteenth-term equal expression gives, on the right, 1 third term minus 132 parts of the fifteenth term, equal to, on the left, 1 third term plus 1 part of the fifth term plus 2 parts of the seventh term plus 5 parts of the ninth term plus 14 parts of the eleventh term plus 42 parts of the thirteenth term.}
\Pr{}{}{Next, adding 132 parts of the fifteenth-term equal expression gives, on the right, 1 third term, equal to, on the left, 1 third term plus 1 part of the fifth term plus 2 parts of the seventh term plus 5 parts of the ninth term plus 14 parts of the eleventh term plus 42 parts of the thirteenth term plus 132 parts of the fifteenth term.}
\TabRow{\hss \TabPiece{164.00mm}{[One term after another is removed from the left side; Book 3, leaf 10 back]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\centering\arraybackslash}p{8.80mm}>{\centering\arraybackslash}p{8.66mm}>{\centering\arraybackslash}p{8.66mm}>{\centering\arraybackslash}p{8.66mm}>{\centering\arraybackslash}p{10.27mm}>{\centering\arraybackslash}p{10.27mm}>{\centering\arraybackslash}p{10.27mm}>{\centering\arraybackslash}p{3.44mm}>{\centering\arraybackslash}p{7.31mm}>{\centering\arraybackslash}p{7.29mm}>{\centering\arraybackslash}p{7.29mm}>{\centering\arraybackslash}p{7.29mm}>{\centering\arraybackslash}p{7.69mm}>{\centering\arraybackslash}p{16.65mm}>{\centering\arraybackslash}p{9.25mm}}{\toprule \TabHead{c. 3rd term} & \TabHead{$\HFr{1}{16}$\unskip\break\ignorespaces c. 5th term} & \TabHead{$\HFr{1}{16^2}$\unskip\break\ignorespaces c. 7th term} & \TabHead{$\HFr{1}{16^3}$\unskip\break\ignorespaces c. 9th term} & \TabHead{$\HFr{1}{16^4}$\unskip\break\ignorespaces c. 11th term} & \TabHead{$\HFr{1}{16^5}$\unskip\break\ignorespaces c. 13th term} & \TabHead{$\HFr{1}{16^6}$\unskip\break\ignorespaces c. 15th term} & \TabHead{=} & \TabHead{3rd term} & \TabHead{$\HFr{1}{16}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{16^2}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{16^3}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{16^4}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{16^5}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{16^6}$\unskip\break\ignorespaces 15th term}\\[2pt]\midrule
1 & −1 & 0 & 0 & 0 & 0 & 0 & = & 1 & 0 & 0 & 0 & 0 & 0 & 0\\
 & 1 & −2 & +1 &  &  &  &  &  & 1 &  &  &  &  & \\
\midrule
1 & 0 & −2 & +1 & 0 & 0 & 0 & = & 1 & +1 & 0 & 0 & 0 & 0 & 0\\
 &  & 2 & −6 & +6 & −2 &  &  &  &  & 2 &  &  &  & \\
\midrule
1 & 0 & 0 & −5 & +6 & −2 & 0 & = & 1 & +1 & +2 & 0 & 0 & 0 & 0\\
 &  &  & 5 & −20 & +30 & −20 &  &  &  &  & 5 &  &  & \\
\midrule
1 & 0 & 0 & 0 & −14 & +28 & −20 & = & 1 & +1 & +2 & +5 & 0 & 0 & 0\\
 &  &  &  & 14 & −70 & +140 &  &  &  &  &  & 14 &  & \\
\midrule
1 & 0 & 0 & 0 & 0 & −42 & +120 & = & 1 & +1 & +2 & +5 & +14 & 0 & 0\\
 &  &  &  &  & 42 & −252 &  &  &  &  &  &  & 42 & \\
\midrule
1 & 0 & 0 & 0 & 0 & 0 & −132 & = & 1 & +1 & +2 & +5 & +14 & −42 [+42] & 0\\
 &  &  &  &  &  & 132 &  &  &  &  &  &  &  & 132\\
\midrule
1 & 0 & 0 & 0 & 0 & 0 & 0 & = & 1 & +1 & +2 & +5 & +14 & +42 & +132\\
\bottomrule}{c. = counterpart}\hss}
\Pr{}{}{The result on the left is the aggregate term-expression for finding the counterpart third term (the sum of \emph{CM}, \emph{MN}, and \emph{NI}) from the primary third term (\emph{CI}). Dividing it by 4 (by adding one denominator 4 above each term in place of division) gives \Fr{1}{4} of the third term together with the fractional parts of each subsequent term (\emph{CM}), which is the needed third term (\emph{EF}). Multiplying this by the second term (\emph{BC}) and dividing by the first term (\emph{AB}) (shifting down by one rank in place of division) gives \Fr{1}{4} of the fourth term together with the fractional parts of the sixth, eighth, and subsequent terms (all denominators and numerators remaining the same, only shifting each term down by one rank) as the difference (\emph{GH}) between twice the full chord of one sub-arc (the sum of \emph{BC} and \emph{DC}) and the full chord of the whole arc (\emph{BD}).}
\TabRow{\hss \TabPiece{164.00mm}{[The third term times the second; Book 3, leaf 12 front]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{6.89mm}>{\centering\arraybackslash}p{7.03mm}>{\centering\arraybackslash}p{6.97mm}>{\centering\arraybackslash}p{6.95mm}>{\centering\arraybackslash}p{8.02mm}>{\centering\arraybackslash}p{8.02mm}>{\centering\arraybackslash}p{9.33mm}>{\centering\arraybackslash}p{9.33mm}>{\centering\arraybackslash}p{9.33mm}>{\centering\arraybackslash}p{9.52mm}>{\centering\arraybackslash}p{9.52mm}>{\centering\arraybackslash}p{9.52mm}>{\centering\arraybackslash}p{9.52mm}>{\centering\arraybackslash}p{9.52mm}>{\centering\arraybackslash}p{9.52mm}>{\centering\arraybackslash}p{9.52mm}}{\toprule \TabHead{1st term} & \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
0 & 0 & 1 & 0 & +1 & 0 & +2 & 0 & +5 & 0 & +14 & 0 & +42 & 0 & +132 & \\
0 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
0 & 0 & 0 & 1 & 0 & +1 & 0 & +2 & 0 & +5 & 0 & +14 & 0 & +42 & 0 & +132\\
\bottomrule}{}\hss}
\Pr{}{}{Now set out 1 second term for the full chord of one sub-arc and multiply it by 2, obtaining 2 second terms (the sum of \emph{BG} and \emph{DH}); subtracting \Fr{1}{4} of the fourth term together with the fractional parts of each subsequent term (\emph{GH}; where a given rank has no number above it, meeting a number below turns addition into subtraction, so plus changes into minus) gives 2 second terms minus \Fr{1}{4} of the fourth term, minus $\tfrac{1}{4\cdot 16}$ of the sixth term, minus $\tfrac{2}{4\cdot 16^{2}}$ of the eighth term, minus $\tfrac{5}{4\cdot 16^{3}}$ of the tenth term, minus $\tfrac{14}{4\cdot 16^{4}}$ of the twelfth term, minus $\tfrac{42}{4\cdot 16^{5}}$ of the fourteenth term, and minus $\tfrac{132}{4\cdot 16^{6}}$ of the sixteenth term, which is the term-expression for finding the full chord of a two-part whole arc from the full chord of one sub-arc.}
\TabRow{\TabPiece{164.00mm}{[The chord of two parts; Book 3, leaf 12 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.94mm}>{\raggedleft\arraybackslash}p{17.82mm}>{\raggedleft\arraybackslash}p{17.82mm}>{\raggedleft\arraybackslash}p{17.82mm}>{\raggedleft\arraybackslash}p{19.50mm}>{\raggedleft\arraybackslash}p{19.50mm}>{\raggedleft\arraybackslash}p{19.50mm}>{\raggedleft\arraybackslash}p{19.50mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
2 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
subtract & 1 & +1 & +2 & +5 & +14 & +42 & +132\\
\midrule
2 & −1 & −1 & −2 & −5 & −14 & −42 & −132\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP050a}\Mk{mP050a}{119}{119}{0}{0}}{\hyperlink{oP050a}{\color{Ochre}50a}}{Whenever one has the numerical values of the radius of a circle and the full chord of one sub-arc and seeks the value of the full chord of the two-part whole arc, take the radius of the circle as the first term of the continued proportion and the full chord of one sub-arc as the second term of the continued proportion, find the values of the fourth term, sixth term, eighth term, and subsequent terms of the continued proportion, take their respective fractional parts and add them together, and subtract that sum from twice the full chord of one sub-arc; the result is the numerical value of the full chord of the two-part whole arc.}
\HeadC{s15}{The chord of two parts, second way}{Passages 50b–53a}{The chord of two parts, second way}{}{二分全弧通弦率數又法}
\OrigHead{\SA{二分全弧通弦率數又法}}
\Guide{Another figure leads to another equation of the same form, and to the same numbers.}
\Pr{\AtKey{eP050b}\Mk{mP050b}{120}{120}{0}{0}}{\hyperlink{oP050b}{\color{Ochre}50b}}{Another rule: Referring to the preceding figure, inside triangle \emph{BCI} draw from point \emph{C} to line \emph{BI} a line \emph{CS} equal to \emph{CI}, so that the segment \emph{IS} cut off by it is the fourth term of the continued proportion; and from point \emph{C} draw \emph{CT} at right angles to line \emph{BI}, so that \emph{IT} equals \emph{ST} (since the two lateral sides are equal, the two base segments are necessarily equal), being \Fr{1}{2} of the fourth term. Again, from point \emph{U} draw \emph{UV} parallel to \emph{IT}, which is \Fr{1}{4} of the fourth term (since \emph{CU} is \Fr{1}{2} of \emph{CI}, \emph{UV} is necessarily \Fr{1}{2} of \emph{IT}, and hence \Fr{1}{4} of \emph{IS}). First use the continued-proportion triangles \emph{BCG} and \emph{CGH} to express \emph{UV} in terms of \emph{GH}: from point \emph{H} draw \emph{Hα} parallel to \emph{UV}, which equals both \emph{HU} and \emph{GU} (angle \emph{UCα} equals angle \emph{CBU}, which also equals angle \emph{GCH}; angle \emph{HCU} being the half-angle, angles \emph{GCU} and \emph{HCα} are both half-angles; since the three right-angled triangles each have an acute angle equal and pairwise share a common side, their remaining sides and angles cannot fail to be equal).}
\FigWith{\ENset}{}{}{Again, from \emph{H} draw \emph{Hζ} at right angles to \emph{UV}, equal to \emph{Vα}, so that \emph{ζV} equals \emph{Hα}; and \emph{Uη} equals \emph{UH} (angle \emph{IBU} equals angle \emph{CDU}, so \emph{CD} and \emph{BI} are necessarily parallel; since \emph{Uη} is parallel to \emph{BI}, it is parallel to \emph{CD}, making triangle \emph{UHη} a similar isosceles triangle cut off inside triangle \emph{DCH}, so \emph{Uη} equals \emph{UH}), while \emph{UHη} forms continued-proportion triangles together with \emph{CGH} and \emph{BCG}. Now set \emph{CG} as \Fr{1}{2} of a counterpart third term of a continued proportion with \emph{BC} as second term, finding \emph{GH} (since \emph{BC} is to \emph{CG} as \emph{CG} is to \emph{GH}), equal to the sum of \emph{UH} and \emph{Hα}, as \Fr{1}{4} of the counterpart fourth term; halving it gives \emph{UH} as $\tfrac{1}{2\cdot 4}$ of the counterpart fourth term (that is, \Fr{1}{8}), which with \emph{BC} as second term gives \emph{ζη} (since \emph{DC} is to \emph{UH} as \emph{UH} is to \emph{ζη}) as $\tfrac{1}{4\cdot 16}$ of the counterpart sixth term.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (32.17,27) arc[start angle=40,end angle=140,radius=42];
\draw[line width=0.45pt] (0,0) -- (32.17,27);
\draw[line width=0.45pt] (0,0) -- (-32.17,27);
\draw[line width=0.45pt] (0,0) -- (0,42);
\draw[line width=0.45pt] (32.17,27) -- (0,42);
\draw[line width=0.45pt] (0,42) -- (-32.17,27);
\draw[line width=0.45pt] (32.17,27) -- (-32.17,27);
\draw[line width=0.35pt] (32.17,27) -- (0,11.99);
\draw[line width=0.35pt] (0,42) -- (22.99,22.71);
\draw[line width=0.35pt] (0,42) -- (11.49,17.35);
\draw[line width=0.35pt] (0,42) -- (-3.33,27);
\draw[line width=0.35pt] (0,42) -- (3.33,27);
\draw[line width=0.35pt] (0,27) -- (5.75,29.68);
\draw[line width=0.35pt] (3.33,27) -- (6.34,28.4);
\draw[line width=0.35pt] (3.33,27) -- (2.73,28.27);
\draw[line width=.3pt,black!45] (2.73,27.4) circle[radius=4.6];
\draw[line width=0.45pt] (44,14) -- (63.96,14);
\draw[line width=0.45pt] (63.96,14) -- (70.96,14);
\draw[line width=0.45pt] (44,14) -- (39,14);
\draw[line width=0.45pt] (44,14) -- (78.48,30.08);
\draw[line width=0.45pt] (63.96,14) -- (82.04,22.43);
\draw[line width=0.45pt] (63.96,14) -- (60.39,21.64);
\draw[line width=0.45pt] (82.04,22.43) -- (74.86,37.84);
\draw[line width=0.45pt] (82.04,22.43) -- (84.58,17);
\draw[line width=0.45pt] (63.96,14) -- (57.68,42.31);
\draw[line width=0.45pt] (44,14) -- (44,42);
\draw[line width=0.45pt] (44,14) -- (44,8);
\node[inner sep=0pt] at (0,-2.9) {\FE{A}};
\node[inner sep=0pt] at (35.07,27) {\FE{B}};
\node[inner sep=0pt] at (0,44.9) {\FE{C}};
\node[inner sep=0pt] at (-35.07,27) {\FE{D}};
\node[inner sep=0pt] at (-2.73,11) {\FE{I}};
\node[inner sep=0pt] at (24.44,20.2) {\FE{S}};
\node[inner sep=0pt] at (12.48,14.63) {\FE{T}};
\node[inner sep=0pt] at (-4.99,24.62) {\FE{G}};
\node[inner sep=0pt] at (-2.05,24.95) {\FE{U}};
\node[inner sep=0pt] at (41.88,11.88) {\FE{U}};
\node[inner sep=0pt] at (65.46,11.4) {\FE{H}};
\node[inner sep=0pt] at (79.88,32.5) {\FE{V}};
\node[inner sep=0pt] at (84.86,21.41) {\FE{$\alpha$}};
\node[inner sep=0pt] at (59.08,24.12) {\FE{$\zeta$}};
\node[inner sep=0pt] at (62.57,25.19) {\FE{$\eta$}};
\end{tikzpicture}}{\textbf{Figure 8.} The chord of two parts, second way. The small part in the gray circle is drawn once more at the right, six times as large. The enlargement is ours.\enspace{\color{Faint}Book 3, leaf 13 back}}{67}
\Pr{}{}{From the sum of \emph{UH} and \emph{Hα}, namely \Fr{1}{4} of the counterpart fourth term, subtract \emph{ζη}, namely $\tfrac{1}{4\cdot 16}$ of the counterpart sixth term, obtaining \Fr{1}{4} of the counterpart fourth term minus $\tfrac{1}{4\cdot 16}$ of the counterpart sixth term as the expression for \emph{UV} in terms of \emph{GH}; and from this expression we then invert to find \emph{GH} in terms of \emph{UV}, which is the fourth-term expression required.}
\PrWith{\ENset}{\AtKey{eP051}\Mk{mP051}{121}{122}{0}{0}}{\hyperlink{oP051}{\color{Ochre}51}}{Method: Borrow 1 root as the radius (\emph{AB}) for the first term of the continued proportion, and borrow 1 root as the full chord of one sub-arc (\emph{BC}) for the second term; multiplying the second term by itself and dividing by the first term gives 1 root, \emph{CI}, as the third term, and dividing by 2 gives \Fr{1}{2} of the third term (\emph{CU}); multiplying \Fr{1}{2} of the third term by itself and dividing by the second term gives \Fr{1}{4} of the fourth term (\emph{UV}).}{60.95mm}{\TabPiece{60.95mm}{[The third and the fourth term; Book 3, leaf 14 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{14.64mm}>{\raggedleft\arraybackslash}p{20.44mm}>{\raggedleft\arraybackslash}p{20.27mm}}{\toprule \TabHead{1st term} &  & \\[2pt]\midrule
1 (\emph{AB}) &  & \\
 &  & \\
1st term & 2nd term & 3rd term\\
0 & 1 & \\
0 & 1 & \\
\midrule
0 & 0 & 1\\
 &  & \\
2nd term &  & \\
1 (\emph{BC}) &  & \\
 &  & \\
2nd term & $1/2$ 3rd term & $1/4$ 4th term\\
0 & 1 & \\
0 & 1 & \\
\midrule
0 & 0 & 1\\
\bottomrule}{}}
\Pr{}{}{Separately borrow \Fr{1}{2} of a root as \Fr{1}{2} of the counterpart third term (\emph{CG}); multiplying it by itself and dividing by the second term gives \Fr{1}{4} of the counterpart fourth term (\emph{GH}); dividing by 2 gives $\tfrac{1}{2\cdot 4}$ (that is, \Fr{1}{8}) of the counterpart fourth term (\emph{UH}); and multiplying $\tfrac{1}{2\cdot 4}$ of the counterpart fourth term by itself and dividing by the second term gives $\tfrac{1}{4\cdot 16}$ of the counterpart sixth term (\emph{ζη}). Setting out \Fr{1}{4} of the counterpart fourth term (\emph{GH}, equal to the sum of \emph{UH} and \emph{Hα}, and hence also equal to the sum of \emph{Uη} and \emph{Vζ}) and subtracting $\tfrac{1}{4\cdot 16}$ of the counterpart sixth term (\emph{ζη}) gives \Fr{1}{4} of the counterpart fourth term minus $\tfrac{1}{4\cdot 16}$ of the counterpart sixth term (\emph{UV}) as equal to \Fr{1}{4} of the primary fourth term (\emph{UV}), forming the fourth-term equation.}
\TabRow{\TabPiece{164.00mm}{[The equation for the fourth term; Book 3, leaf 15 front]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedleft\arraybackslash}p{43.97mm}>{\raggedleft\arraybackslash}p{45.73mm}>{\raggedleft\arraybackslash}p{45.73mm}>{\raggedleft\arraybackslash}p{21.67mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces counterpart 3rd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces counterpart 4th term} & \\[2pt]\midrule
0 & 1 &  & \\
0 & 1 &  & \\
\midrule
0 & 0 & 1 & \\
 &  &  & \\
$1/(2\cdot4)$ counterpart 4th term &  &  & \\
1 &  &  & \\
 &  &  & \\
2nd term & $1/(2\cdot4)$ counterpart 4th term & $1/(4\cdot16)$ counterpart 6th term & \\
0 & 1 &  & \\
0 & 1 &  & \\
\midrule
0 & 0 & 1 & \\
 &  &  & \\
$1/4$ counterpart 4th term & $1/(4\cdot16)$ counterpart 6th term & = & $1/4$ 4th term\\
1 & 0 &  & \\
0 & 1 &  & \\
\midrule
1 & −1 & = & 1\\
\bottomrule}{}\hss}
\Pr{}{}{Next, find the equal expressions for each higher term: on the right, write \Fr{1}{4} of the counterpart fourth term minus $\tfrac{1}{4\cdot 16}$ of the counterpart sixth term, multiply it by itself, and divide by the second term (shifting down by one rank in place of division), obtaining $\tfrac{1}{4\cdot 16}$ [$\tfrac{4}{4\cdot 16}$] of the sixth term minus $\tfrac{2}{16^{2}}$ of the eighth term plus $\tfrac{1}{16^{3}}$ of the tenth term; on the left, write \Fr{1}{4} of the fourth term, multiply it by itself, and divide by the second term, obtaining \Fr{1}{16} of the sixth term; the two results are equal.}
\TabRow{\TabPiece{164.00mm}{[The sixth term; Book 3, leaf 15 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{15.70mm}>{\raggedleft\arraybackslash}p{18.02mm}>{\raggedleft\arraybackslash}p{18.02mm}>{\raggedleft\arraybackslash}p{18.02mm}>{\raggedleft\arraybackslash}p{19.70mm}>{\centering\arraybackslash}p{6.43mm}>{\raggedleft\arraybackslash}p{15.70mm}>{\raggedleft\arraybackslash}p{14.99mm}>{\raggedleft\arraybackslash}p{14.99mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces c. 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces c. 6th term} & \TabHead{$\HFr{1}{16^2}$\unskip\break\ignorespaces c. 8th term} & \TabHead{$\HFr{1}{16^3}$\unskip\break\ignorespaces c. 10th term} & \TabHead{=} & \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{16}$\unskip\break\ignorespaces 6th term}\\[2pt]\midrule
0 & 1 & −1 &  &  &  &  &  & \\
0 & 1 & −1 &  &  &  &  &  & \\
\midrule
0 & 0 & 4 & −1 &  &  & 0 & 1 & \\
 &  & 0 & −1 & +1 &  & 0 & 1 & \\
\midrule
0 & 0 & 4 & −2 & +1 & = & 0 & 0 & 1\\
\bottomrule}{c. = counterpart}\hss}
\Pr{}{}{Taking the numerator 4 of the sixth term on the right as divisor to divide the result on the right gives $\tfrac{1}{4\cdot 16}$ of the sixth term minus $\tfrac{2}{4\cdot 16^{2}}$ of the eighth term plus $\tfrac{1}{4\cdot 16^{3}}$ of the tenth term, and dividing the result on the left gives $\tfrac{1}{4\cdot 16}$ of the sixth term, so the two results are equal with common denominator (all multiplications and divisions on the right are the same as in the first method, except that denominator 4 has already been prefixed at the start so the numbers differ slightly; details are not repeated below).}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{33.00mm}>{\raggedleft\arraybackslash}p{33.00mm}>{\raggedleft\arraybackslash}p{34.68mm}>{\centering\arraybackslash}p{8.17mm}>{\raggedleft\arraybackslash}p{43.93mm}}{\toprule \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces counterpart 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces counterpart 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces counterpart 10th term} & \TabHead{=} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 4th term [$1/(4\cdot16)$ 6th term]}\\[2pt]\midrule
1 & −2 & +1 & = & 1\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP052}}{\hyperlink{oP052}{\color{Ochre}52}}{Next, write separately the sixth-term equation above and the fourth-term equation below; multiplying and dividing gives $\tfrac{1}{4\cdot 16^{2}}$ of the eighth term minus $\tfrac{3}{4\cdot 16^{3}}$ of the tenth term plus $\tfrac{3}{4\cdot 16^{4}}$ of the twelfth term minus $\tfrac{1}{4\cdot 16^{5}}$ of the fourteenth term as equal to $\tfrac{1}{4\cdot 16^{2}}$ of the eighth term.}
\TabRow{\hss \TabPiece{164.00mm}{[The eighth term; Book 3, leaf 16 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\centering\arraybackslash}p{10.28mm}>{\centering\arraybackslash}p{12.12mm}>{\centering\arraybackslash}p{12.18mm}>{\centering\arraybackslash}p{12.93mm}>{\centering\arraybackslash}p{13.86mm}>{\centering\arraybackslash}p{13.80mm}>{\centering\arraybackslash}p{13.80mm}>{\centering\arraybackslash}p{3.67mm}>{\centering\arraybackslash}p{10.28mm}>{\centering\arraybackslash}p{9.89mm}>{\centering\arraybackslash}p{10.50mm}>{\centering\arraybackslash}p{9.89mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces c. 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces c. 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces c. 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces c. 10th term} & \TabHead{$\HFr{1}{16^4}$\unskip\break\ignorespaces c. 12th term} & \TabHead{$\HFr{1}{16^5}$\unskip\break\ignorespaces c. 14th term} & \TabHead{=} & \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{16^2}$\unskip\break\ignorespaces 8th term}\\[2pt]\midrule
0 & 0 & 1 & −2 & +1 &  &  &  & 0 & 0 & 1 & \\
0 & 1 & −1 &  &  &  &  &  & 0 & 1 &  & \\
\midrule
0 & 0 & 0 & 4 & −8 & +1 &  &  &  &  &  & \\
 &  & 0 & 0 & −4 & +2 & −1 &  &  &  &  & \\
\midrule
0 & 0 & 0 & 4 & −12 & +3 & −1 & = & 0 & 0 & 0 & 1\\
\bottomrule}{c. = counterpart}\hss}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{31.01mm}>{\raggedleft\arraybackslash}p{32.69mm}>{\raggedleft\arraybackslash}p{32.69mm}>{\raggedleft\arraybackslash}p{32.69mm}>{\centering\arraybackslash}p{6.18mm}>{\raggedleft\arraybackslash}p{14.74mm}}{\toprule \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces counterpart 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces counterpart 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces counterpart 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces counterpart 14th term} & \TabHead{=} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term}\\[2pt]\midrule
1 & −3 & +3 & −1 & = & 1\\
\bottomrule}{}\hss}
\Pr{}{}{Next, write separately the eighth-term equation above and the fourth-term equation below; multiplying and dividing gives $\tfrac{1}{4\cdot 16^{3}}$ of the tenth term minus $\tfrac{4}{4\cdot 16^{4}}$ of the twelfth term plus $\tfrac{6}{4\cdot 16^{5}}$ of the fourteenth term minus $\tfrac{4}{4\cdot 16^{6}}$ of the sixteenth term as equal to $\tfrac{1}{4\cdot 16^{3}}$ of the tenth term.}
\TabRow{\hss \TabPiece{164.00mm}{[The tenth term; Book 3, leaf 16 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\centering\arraybackslash}p{7.84mm}>{\centering\arraybackslash}p{9.22mm}>{\centering\arraybackslash}p{9.34mm}>{\centering\arraybackslash}p{10.78mm}>{\centering\arraybackslash}p{11.02mm}>{\centering\arraybackslash}p{11.02mm}>{\centering\arraybackslash}p{11.02mm}>{\centering\arraybackslash}p{10.90mm}>{\centering\arraybackslash}p{3.67mm}>{\centering\arraybackslash}p{7.84mm}>{\centering\arraybackslash}p{7.74mm}>{\centering\arraybackslash}p{8.91mm}>{\centering\arraybackslash}p{10.35mm}>{\centering\arraybackslash}p{7.97mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces c. 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces c. 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces c. 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces c. 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces c. 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces c. 14th term} & \TabHead{$\HFr{1}{16^6}$\unskip\break\ignorespaces c. 16th term} & \TabHead{=} & \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{16^3}$\unskip\break\ignorespaces 10th term}\\[2pt]\midrule
0 & 0 & 0 & 1 & −3 & +3 & −1 &  &  & 0 & 0 & 0 & 1 & \\
0 & 1 & −1 &  &  &  &  &  &  & 0 & 1 &  &  & \\
\midrule
0 & 0 & 0 & 0 & 4 & −12 & +12 & −1 &  &  &  &  &  & \\
 &  & 0 & 0 & 0 & −4 & +12 & −3 &  &  &  &  &  & \\
\midrule
0 & 0 & 0 & 0 & 4 & −16 & +24 & −4 & = & 0 & 0 & 0 & 0 & 1\\
\bottomrule}{c. = counterpart}\hss}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{32.13mm}>{\raggedleft\arraybackslash}p{32.13mm}>{\raggedleft\arraybackslash}p{32.13mm}>{\raggedleft\arraybackslash}p{32.13mm}>{\centering\arraybackslash}p{5.62mm}>{\raggedleft\arraybackslash}p{15.86mm}}{\toprule \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces counterpart 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces counterpart 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces counterpart 14th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces counterpart 16th term} & \TabHead{=} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term}\\[2pt]\midrule
1 & −4 & +6 & −4 & = & 1\\
\bottomrule}{}\hss}
\Pr{}{}{Next, write separately the tenth-term equation above and the fourth-term equation below; multiplying and dividing gives 1 part of the twelfth term (denominators being as above) minus 5 parts of the fourteenth term plus 10 parts of the sixteenth term as equal to 1 part of the twelfth term. Next, write separately the twelfth-term equation above and the fourth-term equation below; multiplying and dividing gives 1 part of the fourteenth term minus 6 parts of the sixteenth term as equal to 1 part of the fourteenth term. Next, write separately the fourteenth-term equation above and the fourth-term equation below; multiplying and dividing gives 1 part of the sixteenth term as equal to 1 part of the sixteenth term.}
\TabRow{\hss \TabPiece{164.00mm}{[The twelfth, fourteenth, and sixteenth terms; Book 3, leaf 17 front]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{6.43mm}>{\centering\arraybackslash}p{7.55mm}>{\centering\arraybackslash}p{7.67mm}>{\centering\arraybackslash}p{9.15mm}>{\centering\arraybackslash}p{9.17mm}>{\centering\arraybackslash}p{9.17mm}>{\centering\arraybackslash}p{9.17mm}>{\centering\arraybackslash}p{9.17mm}>{\centering\arraybackslash}p{3.20mm}>{\centering\arraybackslash}p{6.43mm}>{\centering\arraybackslash}p{6.42mm}>{\centering\arraybackslash}p{7.63mm}>{\centering\arraybackslash}p{9.11mm}>{\centering\arraybackslash}p{9.13mm}>{\centering\arraybackslash}p{9.13mm}>{\centering\arraybackslash}p{9.13mm}>{\centering\arraybackslash}p{9.13mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces c. 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces c. 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces c. 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces c. 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces c. 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces c. 14th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces c. 16th term} & \TabHead{=} & \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
0 & 0 & 0 & 0 & 1 & −4 & +6 & −4 &  & 0 & 0 & 0 & 0 & 1 &  &  & \\
0 & 1 & −1 &  &  &  &  &  &  & 0 & 1 &  &  &  &  &  & \\
\midrule
0 & 0 & 0 & 0 & 0 & 4 & −16 & +24 &  &  &  &  &  &  &  &  & \\
 &  & 0 & 0 & 0 & 0 & −4 & +16 &  &  &  &  &  &  &  &  & \\
\midrule
0 & 0 & 0 & 0 & 0 & 4 & −20 & +40 &  & 0 & 0 & 0 & 0 & 0 & 4 &  & \\
\midrule
 &  &  &  &  & 1 & −5 & +10 & = &  &  &  &  &  & 1 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
0 & 0 & 0 & 0 & 0 & 1 & −5 & +10 &  & 0 & 0 & 0 & 0 & 0 & 1 &  & \\
0 & 1 & −1 &  &  &  &  &  &  & 0 & 1 &  &  &  &  &  & \\
\midrule
0 & 0 & 0 & 0 & 0 & 0 & 4 & −20 &  &  &  &  &  &  &  &  & \\
 &  & 0 & 0 & 0 & 0 & 0 & −4 &  &  &  &  &  &  &  &  & \\
\midrule
0 & 0 & 0 & 0 & 0 & 0 & 4 & −24 &  & 0 & 0 & 0 & 0 & 0 & 0 & 4 & \\
\midrule
 &  &  &  &  &  & 1 & −6 & = &  &  &  &  &  &  & 1 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
0 & 0 & 0 & 0 & 0 & 0 & 1 & −6 &  & 0 & 0 & 0 & 0 & 0 & 0 & 1 & \\
0 & 1 & −1 &  &  &  &  &  &  & 0 & 1 &  &  &  &  &  & \\
\midrule
0 & 0 & 0 & 0 & 0 & 0 & 0 & 4 &  & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 4\\
\midrule
 &  &  &  &  &  &  & 1 & = &  &  &  &  &  &  &  & 1\\
\bottomrule}{c. = counterpart}\hss}
\Pr{\AtKey{eP053a}\Mk{mP053a}{123}{124}{0}{0}}{\hyperlink{oP053a}{\color{Ochre}53a}}{Having obtained the equal expressions for all the terms, set out the fourth-term equation at the top, and in accordance with each deficient term on the right, take the left-and-right equal expressions and add them in successively (all following the preceding method), obtaining, on the right, 1 part of the fourth term as equal to, on the left, 1 part of the fourth term plus 1 part of the sixth term plus 2 parts of the eighth term plus 5 parts of the tenth term plus 14 parts of the twelfth term plus 42 parts of the fourteenth term plus 132 parts of the sixteenth term.}
\TabRow{\hss \TabPiece{164.00mm}{[One term after another is removed from the left side; Book 3, leaf 17 back]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\centering\arraybackslash}p{8.03mm}>{\centering\arraybackslash}p{8.16mm}>{\centering\arraybackslash}p{9.73mm}>{\centering\arraybackslash}p{9.77mm}>{\centering\arraybackslash}p{9.77mm}>{\centering\arraybackslash}p{9.77mm}>{\centering\arraybackslash}p{9.77mm}>{\centering\arraybackslash}p{3.44mm}>{\centering\arraybackslash}p{6.82mm}>{\centering\arraybackslash}p{8.10mm}>{\centering\arraybackslash}p{9.66mm}>{\centering\arraybackslash}p{9.70mm}>{\centering\arraybackslash}p{9.70mm}>{\centering\arraybackslash}p{9.70mm}>{\centering\arraybackslash}p{9.70mm}}{\toprule \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces c. 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces c. 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces c. 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces c. 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces c. 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces c. 14th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces c. 16th term} & \TabHead{=} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
1 & −1 & 0 & 0 & 0 & 0 & 0 & = & 1 & 0 & 0 & 0 & 0 & 0 & 0\\
 & 1 & −2 & +1 &  &  &  &  &  & 1 &  &  &  &  & \\
\midrule
1 & 0 & −2 & +1 & 0 & 0 & 0 & = & 1 & +1 & 0 & 0 & 0 & 0 & 0\\
 &  & 2 & −6 & +6 & −2 &  &  &  &  & 2 &  &  &  & \\
\midrule
1 & 0 & 0 & −5 & +6 & −2 & 0 & = & 1 & +1 & +2 & 0 & 0 & 0 & 0\\
 &  &  & 5 & −20 & +30 & −20 &  &  &  &  & 5 &  &  & \\
\midrule
1 & 0 & 0 & 0 & −14 & +28 & −20 & = & 1 & +1 & +2 & +5 & 0 & 0 & 0\\
 &  &  &  & 14 & −70 & +140 &  &  &  &  &  & 14 &  & \\
\midrule
1 & 0 & 0 & 0 & 0 & −42 & +120 & = & 1 & +1 & +2 & +5 & +14 & 0 & 0\\
 &  &  &  &  & 42 & −252 &  &  &  &  &  &  & 42 & \\
\midrule
1 & 0 & 0 & 0 & 0 & 0 & −132 & = & 1 & +1 & +2 & +5 & +14 & +42 & 0\\
 &  &  &  &  &  & 132 &  &  &  &  &  &  &  & 132\\
\midrule
1 & 0 & 0 & 0 & 0 & 0 & 0 & = & 1 & +1 & +2 & +5 & +14 & +42 & +132\\
\bottomrule}{c. = counterpart}\hss}
\Pr{}{}{The result on the left is the aggregate term-expression for finding \Fr{1}{4} of the counterpart fourth term (\emph{GH}, that is, the sum of \emph{UH} and \emph{Hα}) from \Fr{1}{4} of the primary fourth term (\emph{UV}). Doubling the second term and subtracting (in the same layout as above) \Fr{1}{4} of the fourth term together with the fractional parts of each subsequent term (\emph{GH}) gives 2 second terms minus \Fr{1}{4} of the fourth term, minus $\tfrac{1}{4\cdot 16}$ of the sixth term, minus $\tfrac{2}{4\cdot 16^{2}}$ of the eighth term, minus $\tfrac{5}{4\cdot 16^{3}}$ of the tenth term, minus $\tfrac{14}{4\cdot 16^{4}}$ of the twelfth term, minus $\tfrac{42}{4\cdot 16^{5}}$ of the fourteenth term, and minus $\tfrac{132}{4\cdot 16^{6}}$ of the sixteenth term as the term-expression for the full chord of the two-part whole arc, agreeing completely with the preceding result.}
\HeadC{s16}{The chord of two parts, third way}{Passages 53b–57a}{The chord of two parts, third way}{}{二分全弧通弦率數三法}
\OrigHead{\SA{二分全弧通弦率數三法}}
\Guide{A square root is extracted from an expression with an unknown, in the way in which one extracts it from a number.}
\Pr{\AtKey{eP053b}\Mk{mP053b}{125}{125}{0}{0}}{\hyperlink{oP053b}{\color{Ochre}53b}}{Third method: Referring to the preceding figure, prolong line \emph{BC} to \emph{δ} so that it is double \emph{BC}, and from point \emph{D} draw a line parallel and equal to \emph{CI} meeting its end at \emph{δ}; then angle \emph{D} is a right angle, forming the right triangle \emph{BDδ}, in which \emph{Bδ}, twice the second term, is the hypotenuse, \emph{Dδ}, the third term, is the base, and \emph{BD}, the full chord of the two-part whole arc, is the altitude. Prolong line \emph{BD} to \emph{ε} by the length of \emph{Bδ} and draw line \emph{δε}, forming the isosceles triangle \emph{Bδε}, in which \emph{Dε} is the difference between altitude and hypotenuse. Finding the term-expression for the altitude-hypotenuse difference \emph{Dε} and subtracting it from twice the second term, \emph{Bδ}, immediately gives the term-expression for the altitude \emph{BD}.}
\Figure{97}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (41.45,27.96) arc[start angle=34,end angle=146,radius=50];
\draw[line width=0.45pt] (0,0) -- (41.45,27.96);
\draw[line width=0.45pt] (0,0) -- (-41.45,27.96);
\draw[line width=0.45pt] (0,0) -- (0,50);
\draw[line width=0.45pt] (41.45,27.96) -- (0,50);
\draw[line width=0.45pt] (0,50) -- (-41.45,27.96);
\draw[line width=0.45pt] (41.45,27.96) -- (-41.45,27.96);
\draw[line width=0.45pt] (41.45,27.96) -- (0,5.92);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,50) -- (-41.45,72.04);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-41.45,27.96) -- (-41.45,72.04);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-41.45,27.96) -- (-52.44,27.96);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-41.45,72.04) -- (-52.44,27.96);
\node[inner sep=0pt] at (0,-2.9) {\FE{A}};
\node[inner sep=0pt] at (44.35,27.96) {\FE{B}};
\node[inner sep=0pt] at (1.45,52.51) {\FE{C}};
\node[inner sep=0pt] at (-40.46,25.23) {\FE{D}};
\node[inner sep=0pt] at (-2.9,5.92) {\FE{I}};
\node[inner sep=0pt] at (-41.45,74.94) {\FE{$\delta$}};
\node[inner sep=0pt] at (-55.34,27.96) {\FE{$\varepsilon$}};
\end{tikzpicture}}{\textbf{Figure 9.} The chord of two parts, third way.\enspace{\color{Faint}Book 3, leaf 18 back}}
\Pr{\AtKey{eP054}\Mk{mP054}{126}{127}{0}{0}}{\hyperlink{oP054}{\color{Ochre}54}}{Method for finding the term-expression of the altitude-hypotenuse difference \emph{Dε}: As in the further figure (Jiankong notes: This figure is the square area on the hypotenuse \emph{Bδ} of the preceding figure), \emph{Bδγθ} is the square area on the hypotenuse (drawn for visual clarity without adhering to exact scale), \emph{βabθ} is the square area on the altitude, and the gnomon area \emph{Bβabγδ}, which equals the rectangular area formed by multiplying together the sum and difference of altitude and hypotenuse, is the square area on the base. If one divided the square area on the base by the sum of altitude and hypotenuse (the sum of \emph{Bδ} and \emph{βa}), one would immediately obtain the difference between altitude and hypotenuse (such as \emph{Bβ}); however, the value of the altitude is not yet known. Only because the hypotenuse is twice the second term of the continued proportion and the base is the third term of the continued proportion can they be compared proportionally to extract the term-expression for the difference between altitude and hypotenuse. Accordingly, take the square of the base, one third term, as dividend, and double the hypotenuse to obtain 4 second terms as divisor; dividing gives segments such as \emph{Bc}, equal to \Fr{1}{4} of the fourth term, which is smaller than the altitude-hypotenuse difference (\emph{Bβ}) by one \emph{cβ}.}
\FigWith{\ENset}{}{}{Now 4 times the second term is the sum of \emph{Bδ} and \emph{δγ}; dividing the gnomon area \emph{Baγδ} by it to obtain segments such as \emph{Bc} means that the gnomon area \emph{Baγδ} equals the sum of the rectangular areas \emph{Bδdc} and \emph{eδγf}, which also equals the sum of the gnomon area \emph{Bgγδ} and the square area \emph{δg}; hence the square area \emph{δg} must equal the gnomon area \emph{cafg} (since the gnomon area \emph{Bgγδ} plus the square area \emph{δg} equals the gnomon area \emph{Baγδ}, subtracting the common gnomon area \emph{Bgγδ} from both leaves the remaining gnomon area \emph{cafg} and square area \emph{δg} necessarily equal). Next, to find the residual difference \emph{cβ}, multiplying \Fr{1}{4} of the fourth term by itself gives the square area \emph{δg}, equal to the gnomon area \emph{cafg}; if one divided it by the sum of the two sides \emph{cg} and \emph{βa}, one would obtain the residual difference such as \emph{cβ}, yet the value of \emph{βa} is likewise unknown. Only because the fourth-term square area \emph{δg} can be compared with the second term do we take the square area \emph{δg} as dividend and again divide by 4 second terms as divisor, obtaining segments such as \emph{cj}, equal to $\tfrac{1}{4\cdot 16}$ of the sixth term, which is still smaller than the altitude-hypotenuse difference (\emph{Bβ}) by one \emph{jβ}.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (74,74) -- (0,74) -- (0,0) -- (74,0) -- (74,74);
\draw[line width=0.4pt] (74,52.54) -- (0,52.54);
\draw[line width=0.4pt] (21.46,74) -- (21.46,0);
\draw[line width=0.4pt] (74,46.62) -- (0,46.62);
\draw[line width=0.4pt] (27.38,74) -- (27.38,0);
\draw[line width=0.4pt] (74,42.18) -- (0,42.18);
\draw[line width=0.4pt] (31.82,74) -- (31.82,0);
\draw[line width=0.4pt] (74,37.74) -- (36.26,37.74) -- (36.26,0);
\node[inner sep=0pt] at (76.05,76.05) {\FE{B}};
\node[inner sep=0pt] at (-2.05,76.05) {\FE{$\delta$}};
\node[inner sep=0pt] at (-2.05,-2.05) {\FE{$\gamma$}};
\node[inner sep=0pt] at (76.05,-2.05) {\FE{$\theta$}};
\node[inner sep=0pt] at (21.46,76.9) {\FE{e}};
\node[inner sep=0pt] at (27.38,76.9) {\FE{h}};
\node[inner sep=0pt] at (31.82,76.9) {\FE{m}};
\node[inner sep=0pt] at (-2.9,52.54) {\FE{d}};
\node[inner sep=0pt] at (-2.9,46.62) {\FE{k}};
\node[inner sep=0pt] at (-2.9,42.18) {\FE{q}};
\node[inner sep=0pt] at (76.9,52.54) {\FE{c}};
\node[inner sep=0pt] at (76.9,46.62) {\FE{j}};
\node[inner sep=0pt] at (76.9,42.18) {\FE{n}};
\node[inner sep=0pt] at (76.9,37.74) {\FE{$\beta$}};
\node[inner sep=0pt] at (21.46,-2.9) {\FE{f}};
\node[inner sep=0pt] at (27.38,-2.9) {\FE{i}};
\node[inner sep=0pt] at (31.82,-2.9) {\FE{o}};
\node[inner sep=0pt] at (36.26,-2.9) {\FE{b}};
\node[inner sep=0pt] at (19.83,54.17) {\FE{g}};
\node[inner sep=0pt] at (25.75,48.25) {\FE{l}};
\node[inner sep=0pt] at (30.19,43.81) {\FE{p}};
\node[inner sep=0pt] at (38.1,35.9) {\FE{a}};
\end{tikzpicture}}{\textbf{Figure 10.} The square on the hypotenuse \emph{B}δ. The square on the long leg stands in its corner, with the side β\emph{a}.\enspace{\color{Faint}Book 3, leaf 19 front}}{99}
\Pr{}{}{Now 4 second terms is the sum of \emph{cd} and \emph{ef}; dividing the gnomon area \emph{cafg} by it to obtain segments such as \emph{cj} means that the gnomon area \emph{cafg} equals the sum of the two rectangular areas \emph{ck} and \emph{hf}, which also equals the sum of the two gnomon areas \emph{jgfl} and \emph{elkg}; therefore the gnomon area \emph{elkg} must equal the gnomon area \emph{jail} (since the gnomon area \emph{clfg} plus the gnomon area \emph{elkg} equals the gnomon area \emph{cafg}, subtracting the common gnomon area \emph{clfg} from both leaves the remaining gnomon areas \emph{elkg} and \emph{jail} necessarily equal).}
\Pr{\AtKey{eP055}\Mk{mP055}{128}{129}{0}{0}}{\hyperlink{oP055}{\color{Ochre}55}}{Now the strip length of each side arm of the gnomon surface \emph{elkg} is \Fr{1}{4} of the fourth term, and its corner side is the sixth-term value; accordingly, double the fourth-term value as edge divisor, take the sixth-term value as corner divisor, add them together to obtain the combined edge-and-corner divisor, multiply by the corner divisor to obtain the gnomon area \emph{elkg} equal to the gnomon area \emph{jail}, and divide by 4 second terms, obtaining segments such as \emph{jn}, equal to $\tfrac{2}{4\cdot 16^{2}}$ of the eighth term plus $\tfrac{1}{4\cdot 16^{3}}$ of the tenth term, which is still smaller than the altitude-hypotenuse difference (\emph{Bβ}) by one \emph{nβ}. Reasoning further by the same principle, the gnomon area \emph{naop} must equal the gnomon area \emph{hpql}; finding the combined edge-and-corner area by the preceding rule and dividing by 4 second terms gives a tenth-term quantity beyond \emph{jn} that is still smaller than \emph{nβ}, while the gnomon area bordering the outside of the square \emph{mpqδ} can in turn be used to find the residual discrepancy of \emph{nβ}.}
\Pr{}{}{Thus, in extracting the altitude-hypotenuse difference from the square, the fourth-term value obtained is like the first quotient, while the sixth-term and eighth-term contributions are like the second quotient and third quotient: inferring by means of the continued-proportion terms, one first finds the first quotient and then uses the square area of the first quotient to find the second quotient; having obtained the second quotient, one uses the edge-and-corner gnomon area of the second quotient to find the third quotient; and pushing forward successively according to this rule yields the term-expression of the altitude-hypotenuse difference to full precision. The detailed calculation steps are set forth below so that text and figure illuminate each other.}
\Pr{}{}{Method: Set out 1 root of the second term (\emph{BC}) and double it to obtain 2 second terms as hypotenuse (\emph{Bδ}), and take 1 root of the third term (\emph{Dδ}) as base; multiply the base by itself, and divide by double the hypotenuse, namely 4 second terms, to obtain \Fr{1}{4} of the fourth term (since 4 second terms is the divisor, write 4 above the second term; multiplying the third term by itself shifts down in rank in place of dividing by the second term, and writing denominator 4 above the term replaces dividing by 4; the rest is as above) as the first quotient of the altitude-hypotenuse difference (\emph{eg}).}
\TabRow{\TabPiece{69.45mm}{[The hypotenuse and the base; Book 3, leaf 21 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{23.00mm}}{\toprule \TabHead{2nd term}\\[2pt]\midrule
1 (\emph{BC})\\
2\\
\midrule
2 (\emph{Bδ})\\
\\
3rd term\\
1 (\emph{Dδ})\\
\bottomrule}{}\hfil \TabPiece{87.55mm}{[The first quotient; Book 3, leaf 21 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{18.76mm}>{\raggedleft\arraybackslash}p{24.47mm}>{\raggedleft\arraybackslash}p{18.03mm}>{\raggedleft\arraybackslash}p{17.88mm}}{\toprule  & \TabHead{4 × 2nd term} & \TabHead{3rd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term}\\[2pt]\midrule
 & 0 & 1 & \\
 & 0 & 1 & \\
\midrule
1st quotient & 0 & 0 & 1\\
\bottomrule}{}}
\PrWith{\ENset}{}{}{Next, multiply the first quotient, \Fr{1}{4} of the fourth term, by itself and divide by 4 second terms to obtain $\tfrac{1}{4\cdot 16}$ of the sixth term (\Fr{1}{4} multiplied by itself gives \Fr{1}{16}, and dividing further by 4 gives $\tfrac{1}{4\cdot 16}$) as the second quotient of the altitude-hypotenuse difference (\emph{he}).}{71.82mm}{\TabPiece{71.82mm}{[The second quotient]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{20.14mm}>{\raggedleft\arraybackslash}p{18.82mm}>{\raggedleft\arraybackslash}p{12.23mm}>{\raggedleft\arraybackslash}p{12.23mm}}{\toprule  & \TabHead{4 × 2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term}\\[2pt]\midrule
 & 0 & 1 & \\
 & 0 & 1 & \\
\midrule
2nd quotient & 0 & 0 & 1\\
\bottomrule}{}}
\Pr{}{}{Next, double the first quotient to obtain \Fr{2}{4} of the fourth term as edge divisor, take $\tfrac{1}{4\cdot 16}$ of the sixth term as corner divisor, add them together to obtain \Fr{2}{4} of the fourth term plus $\tfrac{1}{4\cdot 16}$ of the sixth term as the combined edge-and-corner divisor, multiply by the corner divisor, $\tfrac{1}{4\cdot 16}$ of the sixth term (obtaining the gnomon area \emph{hlkg}), and divide by 4 times the second term to obtain $\tfrac{2}{4\cdot 16^{2}}$ of the eighth term (multiplying \Fr{1}{4} by $\tfrac{1}{4\cdot 16}$ gives $\tfrac{1}{16^{2}}$, and dividing further by 4 gives $\tfrac{1}{4\cdot 16^{2}}$) plus $\tfrac{1}{4\cdot 16^{3}}$ of the tenth term (multiplying $\tfrac{1}{4\cdot 16}$ by itself gives $\tfrac{1}{16^{3}}$, and dividing further by 4 gives $\tfrac{1}{4\cdot 16^{3}}$; the same applies hereafter) as the third quotient (\emph{hm}).}
\TabRow{\hss \TabPiece{164.00mm}{[The third quotient]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{81.29mm}>{\raggedleft\arraybackslash}p{18.50mm}>{\raggedleft\arraybackslash}p{12.09mm}>{\raggedleft\arraybackslash}p{12.13mm}>{\raggedleft\arraybackslash}p{12.17mm}>{\raggedleft\arraybackslash}p{13.81mm}}{\toprule  & \TabHead{4 × 2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term}\\[2pt]\midrule
2nd quotient: twice the earlier part, and the new part & 0 & 2 & +1 &  & \\
 & 0 & 0 & 1 &  & \\
\midrule
3rd quotient & 0 & 0 & 0 & 2 & +1\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP056}\Mk{mP056}{130}{130}{0}{0}}{\hyperlink{oP056}{\color{Ochre}56}}{Next, double the sum of the first quotient and second quotient as edge divisor, take the third quotient as corner divisor, add them together, multiply by the corner divisor, and divide by 4 times the second term, obtaining $\tfrac{4}{4\cdot 16^{3}}$ of the tenth term plus $\tfrac{6}{4\cdot 16^{4}}$ of the twelfth term plus $\tfrac{6}{4\cdot 16^{5}}$ of the fourteenth term plus $\tfrac{4}{4\cdot 16^{6}}$ of the sixteenth term as the fourth quotient.}
\TabRow{\hss \TabPiece{164.00mm}{[The fourth quotient; Book 3, leaf 22 front]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{74.13mm}>{\raggedleft\arraybackslash}p{7.31mm}>{\raggedleft\arraybackslash}p{6.98mm}>{\raggedleft\arraybackslash}p{8.21mm}>{\raggedleft\arraybackslash}p{9.73mm}>{\raggedleft\arraybackslash}p{9.81mm}>{\raggedleft\arraybackslash}p{9.81mm}>{\raggedleft\arraybackslash}p{9.81mm}>{\raggedleft\arraybackslash}p{9.81mm}}{\toprule  & \TabHead{4 × 2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
3rd quotient: twice the earlier part, and the new part & 0 & 2 & +2 & +2 & +1 &  &  & \\
 & 0 & 0 & 0 & 2 & +1 &  &  & \\
\midrule
 & 0 & 0 & 0 & 0 & 4 & +4 & +4 & +2\\
 &  &  &  &  & 0 & 2 & +2 & +2\\
\midrule
4th quotient & 0 & 0 & 0 & 0 & 4 & +6 & +6 & +4\\
\bottomrule}{}\hss}
\Pr{}{}{Next, double the sum of the preceding three quotients as edge divisor, take the fourth quotient as corner divisor, add them together (for this step the combined edge-and-corner divisor up to the eighth term already suffices, though it is written out up to the sixteenth term for completeness, and likewise below), multiply by the corner divisor, and divide by 4 times the second term, obtaining 8 parts of the twelfth term (all denominators being as above) plus 20 parts of the fourteenth term plus 40 parts of the sixteenth term as the fifth quotient.}
\TabRow{\hss \TabPiece{164.00mm}{[The fifth quotient; Book 3, leaf 22 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{54.22mm}>{\raggedleft\arraybackslash}p{9.31mm}>{\raggedleft\arraybackslash}p{8.02mm}>{\raggedleft\arraybackslash}p{9.12mm}>{\raggedleft\arraybackslash}p{10.47mm}>{\raggedleft\arraybackslash}p{10.80mm}>{\raggedleft\arraybackslash}p{10.80mm}>{\raggedleft\arraybackslash}p{10.80mm}>{\raggedleft\arraybackslash}p{18.06mm}}{\toprule  & \TabHead{4 × 2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
4th quotient: twice the earlier parts & 0 & 2 & +2 & +4 & +2 &  &  & \\
4th quotient: the new part &  &  &  &  & 4 & +6 & +6 & +4\\
\midrule
 & 0 & 2 & +2 & +4 & +6 & +6 & +6 & +4\\
 &  &  &  &  & 4 & +6 & +6 & +4\\
\midrule
 & 0 & 0 & 0 & 0 & 0 & 8 & +8 & +16\\
 &  &  &  &  &  & 0 & +12 & +16 [+12]\\
 &  &  &  &  &  &  & 0 & +16 [+12]\\
\midrule
5th quotient & 0 & 0 & 0 & 0 & 0 & 8 & +20 & +40\\
\bottomrule}{}\hss}
\Pr{}{}{Next, double the sum of the preceding four quotients as edge divisor, take the fifth quotient as corner divisor, add them together, multiply by the corner divisor, and divide by 4 times the second term, obtaining 16 parts of the fourteenth term plus 56 parts of the sixteenth term as the sixth quotient.}
\TabRow{\hss \TabPiece{164.00mm}{[The sixth quotient]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{54.22mm}>{\raggedleft\arraybackslash}p{11.53mm}>{\raggedleft\arraybackslash}p{9.00mm}>{\raggedleft\arraybackslash}p{9.85mm}>{\raggedleft\arraybackslash}p{10.88mm}>{\raggedleft\arraybackslash}p{11.53mm}>{\raggedleft\arraybackslash}p{11.53mm}>{\raggedleft\arraybackslash}p{11.53mm}>{\raggedleft\arraybackslash}p{11.53mm}}{\toprule  & \TabHead{4 × 2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
5th quotient: twice the earlier parts & 0 & 2 & +2 & +4 & +10 & +12 & +12 & +8\\
5th quotient: the new part &  &  &  &  &  & 8 & +20 & +40\\
\midrule
 & 0 & 2 & +2 & +4 & +10 & +20 & +32 & +48\\
 &  &  &  &  &  & 8 & +20 & +40\\
\midrule
 & 0 & 0 & 0 & 0 & 0 & 0 & 16 & +16\\
 &  &  &  &  &  &  & 0 & +40\\
\midrule
6th quotient & 0 & 0 & 0 & 0 & 0 & 0 & 16 & +56\\
\bottomrule}{}\hss}
\Pr{}{}{Next, double the sum of the preceding five quotients as edge divisor, take the sixth quotient as corner divisor, add them together, multiply by the corner divisor, and divide by 4 times the second term, obtaining 32 parts of the sixteenth term as the seventh quotient.}
\TabRow{\TabPiece{164.00mm}{[The seventh quotient; Book 3, leaf 23 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{19.33mm}>{\raggedleft\arraybackslash}p{20.21mm}>{\raggedleft\arraybackslash}p{13.62mm}>{\raggedleft\arraybackslash}p{13.62mm}>{\raggedleft\arraybackslash}p{13.62mm}>{\raggedleft\arraybackslash}p{15.30mm}>{\raggedleft\arraybackslash}p{15.30mm}>{\raggedleft\arraybackslash}p{15.30mm}>{\raggedleft\arraybackslash}p{15.30mm}}{\toprule  & \TabHead{4 × 2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
 & 0 & 2 & +2 & +4 & +10 & +28 & +52 & +88\\
 &  &  &  &  &  &  & 16 & +56\\
\midrule
 & 0 & 2 & +2 & +4 & +10 & +28 & +68 & +144\\
 &  &  &  &  &  &  & 16 & +56\\
\midrule
7th quotient & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 32\\
\bottomrule}{}\hss}
\Pr{}{}{Adding all the quotients together gives 1 part of the fourth term plus 1 part of the sixth term plus 2 parts of the eighth term plus 5 parts of the tenth term plus 14 parts of the twelfth term plus 42 parts of the fourteenth term plus 132 parts of the sixteenth term as the term-expression for the altitude-hypotenuse difference.}
\Pr{\AtKey{eP057a}\Mk{mP057a}{131}{132}{0}{0}}{\hyperlink{oP057a}{\color{Ochre}57a}}{Setting out the hypotenuse, 2 second terms, and subtracting the term-expression for the altitude-hypotenuse difference gives the term-expression for the altitude, which is the term-expression for the full chord of the two-part whole arc, identical once again with the preceding result.}
\TabRow{\TabPiece{164.00mm}{[The sum of the seven quotients, and the chord of two parts]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{20.14mm}>{\raggedleft\arraybackslash}p{14.96mm}>{\raggedleft\arraybackslash}p{14.25mm}>{\raggedleft\arraybackslash}p{14.25mm}>{\raggedleft\arraybackslash}p{14.25mm}>{\raggedleft\arraybackslash}p{15.93mm}>{\raggedleft\arraybackslash}p{15.93mm}>{\raggedleft\arraybackslash}p{15.93mm}>{\raggedleft\arraybackslash}p{15.93mm}}{\toprule  & \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
1st quotient &  & 1 & 0 & 0 & 0 & 0 & 0 & 0\\
2nd quotient &  &  & 1 & 0 & 0 & 0 & 0 & 0\\
3rd quotient &  &  &  & 2 & +1 & 0 & 0 & 0\\
4th quotient &  &  &  &  & 4 & +6 & +6 & +4\\
5th quotient &  &  &  &  &  & 8 & +20 & +40\\
6th quotient &  &  &  &  &  &  & 16 & +56\\
7th quotient &  &  &  &  &  &  &  & 32\\
\midrule
 &  & 1 & +1 & +2 & +5 & +14 & +42 & +132\\
 & 2 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
 &  & 1 & +1 & +2 & +5 & +14 & +42 & +132\\
\midrule
 & 2 & −1 & −1 & −2 & −5 & −14 & −42 & −132\\
\bottomrule}{}\hss}
\Pr{}{}{Whenever one has the term-expression for the full chord of a given arc and seeks the term-expression for the full chord of the doubled arc, the rule is the same as above, the full chord of the given arc matching the full chord of the one-part arc and the full chord of the doubled arc matching the full chord of the two-part whole arc; the same applies hereafter.}
\HeadC{s17}{Three, four, and five parts}{Passages 57b–61a}{Three, four, and five parts}{}{三分　四分　五分全弧通弦率數}
\OrigHead{\SA{三分　四分　五分全弧通弦率數}}
\Guide{From the chords of fewer parts follow those of more. For three and five parts the endless series disappear, and an exact expression with two or three terms is left.}
\Pr{\AtKey{eP057b}\Mk{mP057b}{133}{134}{0}{0}}{\hyperlink{oP057b}{\color{Ochre}57b}}{Suppose an arc of a circumference is divided into three equal parts; setting the radius of the circle as the first term of a continued proportion, the full chord of one sub-arc as the second term of the continued proportion, and the term-expression for the full chord of the two-part arc as obtained in the preceding problem, what is the term-expression for the full chord of the whole arc?}
\FigWith{\ENset}{}{}{In the figure, \emph{A} is the center of the circle, lines such as \emph{AB} are radii, \emph{BCDE} is an arc of the circumference, \emph{BE} is the full chord of the whole arc, arcs such as \emph{BC} are one-third of the arc, straight lines such as \emph{BC} are the full chord of one-third of the arc, the two-part arcs \emph{BCD} or \emph{CDE} are two-thirds of the arc, \emph{BD} or \emph{CE} is the full chord of two-thirds of the arc, and \emph{FG} or \emph{HI} is the difference between twice the full chord of one-third of the arc (such as \emph{BC} and \emph{CD}) and the full chord of two-thirds of the arc (such as \emph{BD}). From the two points \emph{B} and \emph{E} take the length of \emph{BD} or \emph{EC} to cut off the full chord \emph{BE} of the whole arc at \emph{J} and at \emph{K}; from the two points \emph{C} and \emph{D} draw to the two points \emph{J} and \emph{K} the two lines \emph{DJ} and \emph{CK}, and draw the two lines \emph{DL} and \emph{CM} equal respectively to \emph{DJ} and \emph{CK}, forming two equal pairs of continued-proportion triangles, \emph{BDJ} with \emph{DJL} and \emph{ECK} with \emph{CKM}, which are similar to the continued-proportion triangles such as \emph{BCG} and \emph{CGF} (the three figures \emph{DCF}, \emph{CDI}, and \emph{EDH} are all equal to them) (since the two arcs \emph{CD} and \emph{DE} that face the two angles at \emph{B}, and the two arcs \emph{BC} and \emph{CD} that face the two angles at \emph{E}, are each one-third of the arc, the angles are necessarily equal and hence the figures are similar; the rest has already been explained above).}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (53.53,59.45) arc[start angle=48,end angle=132,radius=80];
\draw[line width=0.45pt] (0,0) -- (53.53,59.45);
\draw[line width=0.45pt] (0,0) -- (19.35,77.62);
\draw[line width=0.45pt] (0,0) -- (-19.35,77.62);
\draw[line width=0.45pt] (0,0) -- (-53.53,59.45);
\draw[line width=0.45pt] (53.53,59.45) -- (19.35,77.62);
\draw[line width=0.45pt] (19.35,77.62) -- (-19.35,77.62);
\draw[line width=0.45pt] (-19.35,77.62) -- (-53.53,59.45);
\draw[line width=0.45pt] (53.53,59.45) -- (-53.53,59.45);
\draw[line width=0.45pt] (53.53,59.45) -- (-19.35,77.62);
\draw[line width=0.45pt] (19.35,77.62) -- (-53.53,59.45);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-19.35,77.62) -- (-21.59,59.45);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-19.35,77.62) -- (-17.12,59.45);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (19.35,77.62) -- (21.59,59.45);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (19.35,77.62) -- (17.12,59.45);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (19.35,77.62) -- (15.97,68.82);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (19.35,77.62) -- (18.2,68.26);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-19.35,77.62) -- (-18.2,68.26);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-19.35,77.62) -- (-15.97,68.82);
\node[inner sep=0pt] at (0,-2.9) {\FE{A}};
\node[inner sep=0pt] at (56.43,59.45) {\FE{B}};
\node[inner sep=0pt] at (20.35,80.35) {\FE{C}};
\node[inner sep=0pt] at (-20.35,80.35) {\FE{D}};
\node[inner sep=0pt] at (-56.43,59.45) {\FE{E}};
\node[inner sep=0pt] at (21.49,69.46) {\FE{F}};
\node[inner sep=0pt] at (13.68,67.21) {\FE{G}};
\node[inner sep=0pt] at (-13.68,67.21) {\FE{H}};
\node[inner sep=0pt] at (-21.49,69.46) {\FE{I}};
\node[inner sep=0pt] at (-22.58,56.73) {\FE{J}};
\node[inner sep=0pt] at (-18.72,56.68) {\FE{L}};
\node[inner sep=0pt] at (18.72,56.68) {\FE{M}};
\node[inner sep=0pt] at (22.58,56.73) {\FE{K}};
\end{tikzpicture}}{\textbf{Figure 11.} The chord \emph{BE} of three parts, by the general way.\enspace{\color{Faint}Book 3, leaf 24 front}}{102}
\Pr{}{}{Taking radii such as \emph{AB} as the first term of the continued proportion and full chords of one-third of the arc such as \emph{BC} as the second term of the continued proportion, lines such as \emph{CG} are the third term and lines such as \emph{FG} are the fourth term; by the proportion that \emph{BC} is to \emph{FG} as \emph{BD} or \emph{EC} is to \emph{JL} or \emph{KM}, we obtain \emph{JL} or \emph{KM}. Next, doubling \emph{BD} or \emph{CE} gives \emph{BE} plus one \emph{JK}; subtracting \emph{JL} or \emph{KM} still leaves an excess of one \emph{LK} or \emph{MJ}, which equals \emph{CD} (since the four sides of each of the two quadrilaterals \emph{CDJM} and \emph{CDLK} are pairwise parallel, opposite sides are necessarily equal); subtracting one further \emph{CD} gives \emph{BE}, which is the full chord of the whole arc.}
\Pr{\AtKey{eP058}\Mk{mP058}{135}{136}{0}{0}}{\hyperlink{oP058}{\color{Ochre}58}}{Method for finding the term-expression: Borrow 1 root as the full chord of one-third of the arc (such as \emph{BC}) for the second term, double it to obtain 2 second terms, and subtract the term-expression for the full chord of two-thirds of the arc (such as \emph{BD}) (obtained in the preceding problem), obtaining 1 part of the fourth term (all denominators being the same as above) plus 1 part of the sixth term plus 2 parts of the eighth term plus 5 parts of the tenth term plus 14 parts of the twelfth term plus 42 parts of the fourteenth term plus 132 parts of the sixteenth term as the difference (such as \emph{GF}) between the term-expression for twice the full chord of one sub-arc and the term-expression for the full chord of the two-part arc.}
\Pr{}{}{Then multiply this difference of term-expressions by the term-expression for the full chord of the two-part arc and divide by the second term (multiplying the upper row by the number in each place of the lower row in turn, and adding the products together when this is done, subtracting where plus and minus have unlike signs, and following the minus sign when the minus quantity is larger, all the rest being as above), obtaining 2 parts of the fourth term minus 2 parts of the sixth term, minus 4 parts of the eighth term, minus 10 parts of the tenth term, minus 28 parts of the twelfth term, minus 84 parts of the fourteenth term, and minus 264 parts of the sixteenth term as the fourth-term expression to be subtracted.}
\TabRow{\TabPiece{164.00mm}{[The fourth-term expression to be subtracted; Book 3, leaf 25 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{17.83mm}>{\raggedleft\arraybackslash}p{17.12mm}>{\raggedleft\arraybackslash}p{17.12mm}>{\raggedleft\arraybackslash}p{17.12mm}>{\raggedleft\arraybackslash}p{18.80mm}>{\raggedleft\arraybackslash}p{18.80mm}>{\raggedleft\arraybackslash}p{18.80mm}>{\raggedleft\arraybackslash}p{18.80mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
2 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
2 & −1 & −1 & −2 & −5 & −14 & −42 & −132\\
\midrule
0 & +1 & +1 & +2 & +5 & +14 & +42 & +132\\
2 & −1 & −1 & −2 & −5 & −14 & −42 & −132\\
 & 1 & +1 & +2 & +5 & +14 & +42 & +132\\
\midrule
 & 2 & −4 & −4 & −8 & −20 & −56 & −168\\
 &  & +2 & −4 & −4 & −8 & −20 & −56\\
 &  &  & +4 & −8 & −8 & −16 & −40\\
 &  &  &  & +10 & −20 & −20 & −40\\
 &  &  &  &  & +28 & −56 & −56\\
 &  &  &  &  &  & +84 & −168\\
 &  &  &  &  &  &  & +264\\
\midrule
 & 2 & −2 & −4 & −10 & −28 & −84 & −264\\
\bottomrule}{}\hss}
\Pr{}{}{Doubling the term-expression for the full chord of the two-part arc, subtracting this fourth-term expression just obtained, and further subtracting 1 second term for the full chord of one sub-arc gives 3 second terms minus \Fr{4}{4} of the fourth term, that is, 3 second terms minus 1 fourth term, as the term-expression for the full chord of the three-part whole arc.}
\TabRow{\TabPiece{164.00mm}{[The chord of three parts; Book 3, leaf 25 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.32mm}>{\raggedleft\arraybackslash}p{17.10mm}>{\raggedleft\arraybackslash}p{16.29mm}>{\raggedleft\arraybackslash}p{14.69mm}>{\raggedleft\arraybackslash}p{14.69mm}>{\raggedleft\arraybackslash}p{16.37mm}>{\raggedleft\arraybackslash}p{16.37mm}>{\raggedleft\arraybackslash}p{16.37mm}>{\raggedleft\arraybackslash}p{16.37mm}}{\toprule  & \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
 & 2 & −1 & −1 & −2 & −5 & −14 & −42 & −132\\
multiply & 2 &  &  &  &  &  &  & \\
\midrule
 & 4 & −2 & −2 & −4 & −10 & −28 & −84 & −264\\
subtract &  & +2 & −2 & −4 & −10 & −28 & −84 & −264\\
\midrule
 & 4 & −4 & 0 & 0 & 0 & 0 & 0 & 0\\
subtract & 1 &  &  &  &  &  &  & \\
\midrule
 & 3 & −4 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & \\
 & 2nd term & 4th term &  &  &  &  &  & \\
 & 3 & −1 &  &  &  &  &  & \\
\bottomrule}{}\hss}
\PrWith{\ENset}{}{}{Another rule: Borrow 1 root as the radius for the first term of the continued proportion, and borrow 1 root as the full chord of one sub-arc for the second term; multiplying the second term by itself and dividing by the first term gives the third term, and multiplying together the second and third terms and dividing by the first term gives the fourth term; then multiplying the second term by 3 and subtracting 1 fourth term gives 3 second terms minus 1 fourth term, which is the term-expression for the full chord of the whole arc.}{73.39mm}{\TabPiece{73.39mm}{[The chord of three parts, second way; Book 3, leaf 26 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.89mm}>{\raggedleft\arraybackslash}p{11.74mm}>{\raggedleft\arraybackslash}p{12.94mm}>{\raggedleft\arraybackslash}p{12.38mm}>{\raggedleft\arraybackslash}p{12.23mm}}{\toprule  & \TabHead{1st term} & \TabHead{2nd term} & \TabHead{3rd term} & \TabHead{4th term}\\[2pt]\midrule
 & 0 & 1 &  & \\
 & 0 & 1 &  & \\
\midrule
 & 0 & 0 & 1 & \\
 & 0 & 1 &  & \\
\midrule
 & 0 & 0 & 0 & 1\\
 &  &  &  & \\
 &  & 3 & 0 & 0\\
subtract &  &  & 0 & 1\\
\midrule
 &  & 3 & 0 & −1\\
\bottomrule}{}}
\FigWith{\ENset}{}{}{In the figure, \emph{A} is the center of the circle, lines such as \emph{AB} are radii, \emph{BCDE} is the whole arc, \emph{BE} is the full chord of the whole arc, arcs such as \emph{BC} are one sub-arc, and straight lines such as \emph{BC} are the full chord of one sub-arc.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (39.92,42.07) arc[start angle=46.5,end angle=133.5,radius=58];
\draw[line width=0.45pt] (0,0) -- (39.92,42.07);
\draw[line width=0.45pt] (0,0) -- (14.52,56.15);
\draw[line width=0.45pt] (0,0) -- (-14.52,56.15);
\draw[line width=0.45pt] (0,0) -- (-39.92,42.07);
\draw[line width=0.45pt] (39.92,42.07) -- (14.52,56.15);
\draw[line width=0.45pt] (14.52,56.15) -- (-14.52,56.15);
\draw[line width=0.45pt] (-14.52,56.15) -- (-39.92,42.07);
\draw[line width=0.45pt] (39.92,42.07) -- (-39.92,42.07);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-14.52,56.15) -- (-18.16,42.07);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (14.52,56.15) -- (18.16,42.07);
\node[inner sep=0pt] at (0,-2.9) {\FE{A}};
\node[inner sep=0pt] at (42.82,42.07) {\FE{B}};
\node[inner sep=0pt] at (15.51,58.88) {\FE{C}};
\node[inner sep=0pt] at (-15.51,58.88) {\FE{D}};
\node[inner sep=0pt] at (-42.82,42.07) {\FE{E}};
\node[inner sep=0pt] at (-18.42,39.18) {\FE{F}};
\node[inner sep=0pt] at (-12.95,39.77) {\FE{H}};
\node[inner sep=0pt] at (12.95,39.77) {\FE{I}};
\node[inner sep=0pt] at (18.42,39.18) {\FE{G}};
\end{tikzpicture}}{\textbf{Figure 12.} The chord \emph{BE} of three parts, by the easy way.\enspace{\color{Faint}Book 3, leaf 26 back}}{81}
\Pr{\AtKey{eP059}\Mk{mP059}{137}{137}{0}{0}}{\hyperlink{oP059}{\color{Ochre}59}}{From the two points \emph{C} and \emph{D} draw the two lines \emph{DF} and \emph{CG} equal respectively to \emph{DH} and \emph{CI}, forming two equal chains of continued-proportion triangles, \emph{ABC}, \emph{BCI}, \emph{CIG} and \emph{AED}, \emph{EDH}, \emph{DHF}, in which lines such as \emph{AB} are the first term, lines such as \emph{BC} are the second term, lines such as \emph{CI} are the third term, and lines such as \emph{GI} are the fourth term; \emph{BC} equals \emph{BI}, \emph{ED} equals \emph{EH}, and \emph{CD} likewise equals \emph{FI} or \emph{GH} (since the two angles \emph{GCI} and \emph{FDH} equal the central angle \emph{CAD}, \emph{CG} is parallel to \emph{DH} and \emph{DF} is parallel to \emph{CI}, while \emph{CD} is also parallel to \emph{FI} or \emph{GH}, so they are necessarily equal). Therefore multiplying lines such as \emph{BC} by 3 gives \emph{BE} plus one \emph{FH} or \emph{GI}; subtracting one \emph{FH} or \emph{GI} gives \emph{BE} as 3 second terms minus 1 fourth term, which is the term-expression for the full chord of the whole arc. This derivation is very easy, yet it cannot connect systematically with the general method above, and so it is placed here as an alternative rule.}
\Pr{}{}{If one seeks each multi-part chord successively by the general method, it can be extended without end; however, multiplying and dividing layer by layer inevitably makes the arithmetic heavy, so we now set forth below a skip-one-part addition-and-subtraction method.}
\Pr{}{}{Suppose an arc of a circumference is divided into four equal parts; setting the radius of the circle as the first term of a continued proportion, the full chord of one sub-arc as the second term of the continued proportion, and the term-expression for the full chord of the two-part arc as obtained in the earlier problem, what is the term-expression for the full chord of the whole arc?}
\FigWith{\ENset}{}{}{In the figure, \emph{A} is the center of the circle, lines such as \emph{AB} are radii, \emph{BCDEF} is an arc of the circumference, \emph{BF} is the full chord of the whole arc, arcs such as \emph{BC} are one-fourth of the arc, straight lines such as \emph{BC} are the full chord of one-fourth of the arc, \emph{BCD} or \emph{DEF} is a two-part arc, and \emph{BD} or \emph{DF} is the full chord of the two-part arc. From point \emph{B} draw line \emph{BG} equal to \emph{BC}, so that \emph{ABC} and \emph{BCG} are continued-proportion triangles; and from the two vertices \emph{B} and \emph{F} take the length of \emph{BD} and \emph{DF} to cut off line \emph{BF} at \emph{H} and at \emph{I}, and draw the two lines \emph{DH} and \emph{DI}, so that \emph{BDH} or \emph{FDI} together with \emph{DHI} are likewise continued-proportion triangles, similar to the continued-proportion triangles \emph{ABC} and \emph{BCG} (see the explanation in the first problem above).}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (45.28,39.36) arc[start angle=41,end angle=139,radius=60];
\draw[line width=0.45pt] (0,0) -- (45.28,39.36);
\draw[line width=0.45pt] (0,0) -- (24.88,54.6);
\draw[line width=0.45pt] (0,0) -- (0,60);
\draw[line width=0.45pt] (0,0) -- (-45.28,39.36);
\draw[line width=0.45pt] (45.28,39.36) -- (24.88,54.6);
\draw[line width=0.45pt] (24.88,54.6) -- (0,60);
\draw[line width=0.45pt] (0,60) -- (-24.88,54.6);
\draw[line width=0.45pt] (-24.88,54.6) -- (-45.28,39.36);
\draw[line width=0.45pt] (45.28,39.36) -- (-45.28,39.36);
\draw[line width=0.45pt] (45.28,39.36) -- (0,60);
\draw[line width=0.45pt] (0,60) -- (-45.28,39.36);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (45.28,39.36) -- (20.4,44.77);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,60) -- (-4.48,39.36);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,60) -- (4.48,39.36);
\node[inner sep=0pt] at (0,-2.9) {\FE{A}};
\node[inner sep=0pt] at (48.18,39.36) {\FE{B}};
\node[inner sep=0pt] at (26.75,56.82) {\FE{C}};
\node[inner sep=0pt] at (0,62.9) {\FE{D}};
\node[inner sep=0pt] at (-26.75,56.82) {\FE{E}};
\node[inner sep=0pt] at (-48.18,39.36) {\FE{F}};
\node[inner sep=0pt] at (17.55,44.26) {\FE{G}};
\node[inner sep=0pt] at (-5.23,36.56) {\FE{H}};
\node[inner sep=0pt] at (5.23,36.56) {\FE{I}};
\end{tikzpicture}}{\textbf{Figure 13.} The chord \emph{BF} of four parts.\enspace{\color{Faint}Book 3, leaf 27 back}}{85}
\Pr{\AtKey{eP060}\Mk{mP060}{138}{139}{0}{0}}{\hyperlink{oP060}{\color{Ochre}60}}{By the proportion that radius \emph{AB} is to \emph{CG} as \emph{BD} or \emph{DF} is to \emph{HI}, we obtain \emph{HI}; then doubling \emph{BD} or \emph{DF} gives \emph{BF} plus one \emph{HI}, and subtracting one \emph{HI} gives \emph{BF}, the full chord of the whole arc. Now the term-expression for the full chord \emph{BD} is the earlier term-expression for the full chord of the two-part arc, and since \emph{AB} to \emph{CG} is the ratio of the first term to the third term, shifting the term-expression of \emph{BD} or \emph{FD} down by two ranks (shifting the second term down to the fourth term and the fourth term down to the sixth term, which is the same as multiplying by the third term and dividing by the first term; the same applies hereafter) immediately gives the term-expression for \emph{HI}. Accordingly, shifting the term-expression for the full chord of the two-part arc (see above) down by two ranks gives 8 parts of the fourth term minus 16 parts of the sixth term, minus 16 parts of the eighth term, minus 32 parts of the tenth term, minus 80 parts of the twelfth term, minus 224 parts of the fourteenth term, and minus 672 parts of the sixteenth term as the fourth-term fractional expression to be subtracted.}
\Pr{}{}{Next, set out the term-expression for the two-part arc and multiply it by 2, obtaining 4 second terms minus 2 parts of the fourth term, minus 2 parts of the sixth term, minus 4 parts of the eighth term, minus 10 parts of the tenth term, minus 28 parts of the twelfth term, minus 84 parts of the fourteenth term, and minus 264 parts of the sixteenth term; subtracting the fourth-term fractional expression obtained just above (subtracting minus from minus leaves the result minus, while when the lower number is larger, subtracting in reverse changes the result to plus; subtracting plus from minus adds them together and the result remains minus) gives 4 second terms minus 10 parts of the fourth term plus 14 parts of the sixth term, plus 12 parts of the eighth term, plus 22 parts of the tenth term, plus 52 parts of the twelfth term, plus 140 parts of the fourteenth term, and plus 408 parts of the sixteenth term as the term-expression for the full chord of the four-part whole arc.}
\TabRow{\TabPiece{164.00mm}{[The chord of four parts; Book 3, leaf 28 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.32mm}>{\raggedleft\arraybackslash}p{15.82mm}>{\raggedleft\arraybackslash}p{15.11mm}>{\raggedleft\arraybackslash}p{15.11mm}>{\raggedleft\arraybackslash}p{15.11mm}>{\raggedleft\arraybackslash}p{16.79mm}>{\raggedleft\arraybackslash}p{16.79mm}>{\raggedleft\arraybackslash}p{16.79mm}>{\raggedleft\arraybackslash}p{16.79mm}}{\toprule  & \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
 & 2 & −1 & −1 & −2 & −5 & −14 & −42 & −132\\
 &  & 8 & −16 & −16 & −32 & −80 & −224 & −672\\
 &  &  &  &  &  &  &  & \\
 & 2 & −1 & −1 & −2 & −5 & −14 & −42 & −132\\
multiply & 2 &  &  &  &  &  &  & \\
\midrule
 & 4 & −2 & −2 & −4 & −10 & −28 & −84 & −264\\
subtract &  & +8 & −16 & −16 & −32 & −80 & −224 & −672\\
\midrule
 & 4 & −10 & +14 & +12 & +22 & +52 & +140 & +408\\
\bottomrule}{}\hss}
\Pr{}{}{Suppose an arc of a circumference is divided into five equal parts; setting the radius as the first term of a continued proportion, the full chord of one sub-arc as the second term of the continued proportion, and the term-expression for the full chord of the three-part arc as obtained in the preceding problem, find that of the whole arc.}
\FigWith{\ENset}{}{}{In the figure, \emph{A} is the center of the circle, lines such as \emph{AB} are radii, \emph{BCDEFG} is an arc of the circumference, \emph{BG} is the full chord of the whole arc, arcs such as \emph{BC} are one-fifth of the arc, straight lines such as \emph{BC} are the full chord of one-fifth of the arc, and \emph{BCE} or \emph{DEG} is a three-part arc, with \emph{BE} and \emph{DG} as full chords of the three-part arc.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (47.49,39.85) arc[start angle=40,end angle=140,radius=62];
\draw[line width=0.45pt] (0,0) -- (47.49,39.85);
\draw[line width=0.45pt] (0,0) -- (10.77,61.06);
\draw[line width=0.45pt] (0,0) -- (-10.77,61.06);
\draw[line width=0.45pt] (0,0) -- (-47.49,39.85);
\draw[line width=0.45pt] (47.49,39.85) -- (31,53.69);
\draw[line width=0.45pt] (31,53.69) -- (10.77,61.06);
\draw[line width=0.45pt] (10.77,61.06) -- (-10.77,61.06);
\draw[line width=0.45pt] (-10.77,61.06) -- (-31,53.69);
\draw[line width=0.45pt] (-31,53.69) -- (-47.49,39.85);
\draw[line width=0.45pt] (47.49,39.85) -- (-47.49,39.85);
\draw[line width=0.45pt] (47.49,39.85) -- (-10.77,61.06);
\draw[line width=0.45pt] (10.77,61.06) -- (-47.49,39.85);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-10.77,61.06) -- (-14.51,39.85);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (10.77,61.06) -- (14.51,39.85);
\node[inner sep=0pt] at (0,-2.9) {\FE{A}};
\node[inner sep=0pt] at (50.39,39.85) {\FE{B}};
\node[inner sep=0pt] at (32.86,55.92) {\FE{C}};
\node[inner sep=0pt] at (11.52,63.86) {\FE{D}};
\node[inner sep=0pt] at (-11.52,63.86) {\FE{E}};
\node[inner sep=0pt] at (-32.86,55.92) {\FE{F}};
\node[inner sep=0pt] at (-50.39,39.85) {\FE{G}};
\node[inner sep=0pt] at (-15.26,37.05) {\FE{H}};
\node[inner sep=0pt] at (-8.72,37.14) {\FE{J}};
\node[inner sep=0pt] at (8.72,37.14) {\FE{K}};
\node[inner sep=0pt] at (15.26,37.05) {\FE{I}};
\node[inner sep=0pt] at (-6.87,52.19) {\FE{L}};
\node[inner sep=0pt] at (6.87,52.19) {\FE{M}};
\end{tikzpicture}}{\textbf{Figure 14.} The chord \emph{BG} of five parts.\enspace{\color{Faint}Book 3, leaf 29 front}}{86}
\Pr{\AtKey{eP061a}\Mk{mP061a}{140}{141}{0}{0}}{\hyperlink{oP061a}{\color{Ochre}61a}}{From the two points \emph{B} and \emph{G} take the length of \emph{BE} or \emph{DG} to cut off line \emph{BG} at \emph{H} and at \emph{I}, and draw the two lines \emph{EH} and \emph{DI} parallel respectively to the two radii \emph{AD} and \emph{AE} (by the earlier explanation, triangle \emph{BEH} is similar to triangle \emph{ADE}, so angle \emph{H} is necessarily equal to angle \emph{ADE}; in quadrilateral \emph{DEHK}, the two angles at \emph{D} and \emph{H} are equal and the two lines \emph{DE} and \emph{KH} are parallel, so the two angles at \emph{E} and \emph{K} are necessarily equal and the two lines \emph{EH} and \emph{DK} are necessarily parallel, and the same holds for figure \emph{DEJI}), forming two equal pairs of continued-proportion triangles, \emph{BEH} with \emph{EHJ} and \emph{GDI} with \emph{DIK}, which are similar to the continued-proportion triangles \emph{ADE} and \emph{DEL} or \emph{EDM} (explanation as above).}
\Pr{}{}{By the proportion that a radius such as \emph{AD} is to \emph{EL} or \emph{DM} as \emph{BE} or \emph{DG} is to \emph{HJ} or \emph{IK}, once \emph{HJ} or \emph{IK} is obtained, doubling \emph{BE} or \emph{DG} gives \emph{BG} plus one \emph{HI}; subtracting \emph{HJ} or \emph{IK} still leaves an excess of one \emph{HK} or \emph{IJ}, which equals \emph{DE} (explanation as above); subtracting one further \emph{ED} immediately gives \emph{BG} as the term-expression for the full chord of the whole arc.}
\PrWith{\ENset}{}{}{Method: Set out the term-expression for the full chord of the three-part arc (see above) and shift it down by two ranks, obtaining 3 fourth terms minus 1 sixth term. Next, set out the term-expression for the full chord of the three-part arc and multiply it by 2, obtaining 6 second terms minus 2 fourth terms; subtracting the fourth-term expression obtained just above gives 6 second terms minus 5 fourth terms plus 1 sixth term, and subtracting further the term-expression for the full chord of the one-part arc, 1 second term (one always goes back and subtracts the expression with three places in between: thus for a six-part arc one subtracts that of the two-part arc, and for a seven-part arc one subtracts that of the three-part arc), gives 5 second terms minus 5 fourth terms plus 1 sixth term as the term-expression for the full chord of the five-part whole arc.}{59.13mm}{\TabPiece{59.13mm}{[The chord of five parts; Book 3, leaf 30 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.32mm}>{\raggedleft\arraybackslash}p{12.94mm}>{\raggedleft\arraybackslash}p{12.23mm}>{\raggedleft\arraybackslash}p{12.23mm}}{\toprule  & \TabHead{2nd term} & \TabHead{4th term} & \TabHead{6th term}\\[2pt]\midrule
 & 3 & −1 & \\
\midrule
 &  & 3 & −1\\
 &  &  & \\
 & 3 & −1 & \\
multiply & 2 &  & \\
\midrule
 & 6 & −2 & \\
subtract &  & 3 & −1\\
\midrule
 & 6 & −5 & +1\\
subtract & 1 &  & \\
\midrule
 & 5 & −5 & +1\\
\bottomrule}{}}
\HeadC{s18}{Ten parts}{Passages 61b–63}{Ten parts}{}{十分全弧通弦率數}
\OrigHead{\SA{十分全弧通弦率數}}
\Guide{Five times two: one expression is put into the other. The chord of ten parts is the building stone of all that follow.}
\Pr{\AtKey{eP061b}\Mk{mP061b}{142}{142}{0}{0}}{\hyperlink{oP061b}{\color{Ochre}61b}}{Note: Although this skip-one-part addition-and-subtraction method is certainly easier than computing successively one part at a time, subdividing down to thousands or tens of thousands of parts would still be overwhelmingly cumbersome; we therefore set forth below a method by which, given the full-chord term-expressions for two numbers of parts, one finds the full-chord term-expression for the arc whose number of parts is the product of those two numbers.}
\Pr{}{}{Suppose the radius of a circle is the first term of a continued proportion, the full chord of one sub-arc is the second term of the continued proportion, and the term-expressions for the full chord of a two-part whole arc and the full chord of a five-part whole arc are both as obtained in the preceding problems; what is the term-expression for the full chord of the ten-part (the product of 2 and 5) whole arc?}
\FigWith{\ENset}{}{}{In the figure, \emph{A} is the center of the circle, lines such as \emph{AB} are radii, \emph{BCD} is the ten-part whole arc, \emph{BD} is the full chord of the whole arc, \emph{BC} is one sub-arc whose straight line is the full chord of one sub-arc, and \emph{BCE} is a two-part arc, namely one-fifth of the whole arc, with \emph{BE} as the full chord of the two-part arc.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (46.54,23.2) arc[start angle=26.5,end angle=153.5,radius=52];
\draw[line width=0.35pt] (46.54,23.2) -- (40.3,32.87) -- (32.09,40.92) -- (22.3,46.97) -- (11.43,50.73) -- (0,52) -- (-11.43,50.73) -- (-22.3,46.97) -- (-32.09,40.92) -- (-40.3,32.87) -- (-46.54,23.2);
\draw[line width=0.45pt] (46.54,23.2) -- (32.09,40.92) -- (11.43,50.73) -- (-11.43,50.73) -- (-32.09,40.92) -- (-46.54,23.2);
\draw[line width=0.45pt] (0,0) -- (46.54,23.2);
\draw[line width=0.45pt] (0,0) -- (-46.54,23.2);
\draw[line width=0.45pt] (46.54,23.2) -- (-46.54,23.2);
\node[inner sep=0pt] at (0,-2.9) {\FE{A}};
\node[inner sep=0pt] at (49.34,22.45) {\FE{B}};
\node[inner sep=0pt] at (42.52,34.73) {\FE{C}};
\node[inner sep=0pt] at (33.87,43.21) {\FE{E}};
\node[inner sep=0pt] at (-49.34,22.45) {\FE{D}};
\end{tikzpicture}}{\textbf{Figure 15.} Ten parts, taken as five times two.\enspace{\color{Faint}Book 3, leaf 31 front}}{72}
\Pr{\AtKey{eP062}\Mk{mP062}{143}{143}{0}{0}}{\hyperlink{oP062}{\color{Ochre}62}}{Method: Taking radius \emph{AB} as the first term of a continued proportion and the term-expression of the two-part-arc full chord \emph{BE} as the second term of that continued proportion, find the term-expressions for the fourth term and the sixth term of that continued proportion (stopping there because the term-expression of the five-part arc ends at the sixth term); next, multiply each of those resulting term-expressions by the corresponding coefficient of the five-part arc and add or subtract them entry by entry to obtain the term-expression for the full chord of the whole arc (if instead one takes the term-expression of the five-part-arc full chord as the second term, finds the expressions from the fourth term up to the sixteenth term, and multiplies each of the resulting expressions by the respective coefficients of the two-part-arc full chord, adding and subtracting them gives the same result), for this sets up the calculation by treating the two-part arc as a single sub-arc and the ten-part whole arc as a five-part whole arc.}
\Pr{}{}{In the written layout of the calculation, first set out the term-expression for the full chord of the two-part whole arc, multiply it by itself, and divide by the first term, obtaining 4 third terms minus \Fr{4}{4} of the fifth term, that is, 4 third terms minus 1 fifth term, as the third-term expression.}
\TabRow{\hss \TabPiece{164.00mm}{[The chord of two parts squared; Book 3, leaf 31 back]}{\TabType{\ENset}{7.4}{9.5}{7.2}{0.55mm}}{>{\centering\arraybackslash}p{7.45mm}>{\centering\arraybackslash}p{7.82mm}>{\centering\arraybackslash}p{10.76mm}>{\centering\arraybackslash}p{7.60mm}>{\centering\arraybackslash}p{10.64mm}>{\centering\arraybackslash}p{8.33mm}>{\centering\arraybackslash}p{8.33mm}>{\centering\arraybackslash}p{9.21mm}>{\centering\arraybackslash}p{9.21mm}>{\centering\arraybackslash}p{9.73mm}>{\centering\arraybackslash}p{9.73mm}>{\centering\arraybackslash}p{9.73mm}>{\centering\arraybackslash}p{9.73mm}>{\centering\arraybackslash}p{9.73mm}>{\centering\arraybackslash}p{9.73mm}>{\centering\arraybackslash}p{9.73mm}}{\toprule \TabHead{1st term} & \TabHead{2nd term} & \TabHead{3rd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
0 & 2 & 0 & −1 & 0 & −1 & 0 & −2 & 0 & −5 & 0 & −14 & 0 & −42 & 0 & −132\\
0 & 2 & 0 & −1 & 0 & −1 & 0 & −2 & 0 & −5 & 0 & −14 & 0 & −42 & 0 & −132\\
\midrule
0 & 0 & 4 & 0 & −2 & 0 & −2 & 0 & −4 & 0 & −10 & 0 & −28 & 0 & −84 & 0\\
 &  & 0 & 0 & −2 & 0 & +4 & 0 & +4 & 0 & +8 & 0 & +20 & 0 & +56 & 0\\
 &  &  &  & 0 & 0 & −2 & 0 & +4 & 0 & +4 & 0 & +8 & 0 & +20 & 0\\
 &  &  &  &  &  & 0 & 0 & −4 & 0 & +8 & 0 & +8 & 0 & +16 & 0\\
 &  &  &  &  &  &  &  & 0 & 0 & −10 & 0 & +20 & 0 & +20 & 0\\
 &  &  &  &  &  &  &  &  &  & 0 & 0 & −28 & 0 & +56 & 0\\
 &  &  &  &  &  &  &  &  &  &  &  & 0 & 0 & −84 & 0\\
0 & 0 & 4 & 0 & −4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
\midrule
 &  & 3rd term &  & 5th term &  &  &  &  &  &  &  &  &  &  & \\
 &  & 4 &  & −1 &  &  &  &  &  &  &  &  &  &  & \\
\bottomrule}{}\hss}
\Pr{}{}{Next, multiply this third-term expression by the second-term expression and divide by the first term, obtaining 32 parts of the fourth term minus 192 parts of the sixth term plus 192 parts of the eighth term, plus 128 parts of the tenth term, plus 192 parts of the twelfth term, plus 384 parts of the fourteenth term, and plus 896 parts of the sixteenth term as the fourth-term expression. Again, multiply the third-term expression by the fourth-term expression and divide by the first term, obtaining 2,048 parts of the sixth term minus 20,480 parts of the eighth term plus 61,440 parts of the tenth term minus 40,960 parts of the twelfth term, minus 20,480 parts of the fourteenth term, and minus 24,576 parts of the sixteenth term as the sixth-term expression.}
\TabRow{\hss \TabPiece{164.00mm}{[The third and the fifth power of the chord of two parts; Book 3, leaf 32 front]}{\TabType{\ENset}{7.4}{9.5}{7.2}{0.55mm}}{>{\centering\arraybackslash}p{10.64mm}>{\centering\arraybackslash}p{6.84mm}>{\centering\arraybackslash}p{7.06mm}>{\centering\arraybackslash}p{6.96mm}>{\centering\arraybackslash}p{9.12mm}>{\centering\arraybackslash}p{6.93mm}>{\centering\arraybackslash}p{7.97mm}>{\centering\arraybackslash}p{6.93mm}>{\centering\arraybackslash}p{10.92mm}>{\centering\arraybackslash}p{6.93mm}>{\centering\arraybackslash}p{11.11mm}>{\centering\arraybackslash}p{7.23mm}>{\centering\arraybackslash}p{11.11mm}>{\centering\arraybackslash}p{7.23mm}>{\centering\arraybackslash}p{11.11mm}>{\centering\arraybackslash}p{7.23mm}>{\centering\arraybackslash}p{11.11mm}}{\toprule  & \TabHead{1st term} & \TabHead{2nd term} & \TabHead{3rd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{5th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{7th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{9th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term} & \TabHead{11th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{13th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term} & \TabHead{15th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
 & 0 & 2 & 0 & 1 [−1] & 0 & −1 & 0 & −2 & 0 & −5 & 0 & −14 & 0 & −42 & 0 & −132\\
 & 0 & 0 & 4 & 0 & −1 &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 & 0 & 0 & 0 & 32 & 0 & −64 & 0 & −64 & 0 & −128 & 0 & −320 & 0 & −896 & 0 & −2,688\\
 &  &  &  &  & 0 & −128 & 0 & +256 & 0 & +256 & 0 & +512 & 0 & +1,280 & 0 & +3,584\\
\midrule
4th term &  &  &  & 32 & 0 & −192 & 0 & +192 & 0 & +128 & 0 & +192 & 0 & +384 & 0 & +896\\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & 0 & 0 & 0 & 32 & 0 & −192 & 0 & +192 & 0 & +128 & 0 & +192 & 0 & +384 & 0 & +896\\
 & 0 & 0 & 4 & 0 & −1 &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 & 0 & 0 & 0 & 0 & 0 & 2,048 & 0 & −12,288 & 0 & +12,288 & 0 & +8,192 & 0 & +12,288 & 0 & +24,576\\
 &  &  &  & 0 & 0 & 0 & 0 & −8,192 & 0 & +49,152 & 0 & −49,152 & 0 & −32,768 & 0 & −49,152\\
\midrule
6th term &  &  &  &  &  & 2,048 & 0 & −20,480 & 0 & +61,440 & 0 & −40,960 & 0 & −20,480 & 0 & −24,576\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP063}\Mk{mP063}{144}{144}{0}{0}}{\hyperlink{oP063}{\color{Ochre}63}}{Having obtained the fourth-term and sixth-term expressions, multiply the second-term expression (namely the term-expression for the full chord of the two-part whole arc) throughout by the second-term coefficient, 5, of the five-part whole-arc full chord, obtaining 10 times the second term minus 5 parts of the fourth term, minus 5 parts of the sixth term, minus 10 parts of the eighth term, minus 25 parts of the tenth term, minus 70 parts of the twelfth term, minus 210 parts of the fourteenth term, and minus 660 parts of the sixteenth term as the aggregate second-term expression, which is the first entry.}
\Pr{}{}{Again, multiply the fourth-term expression throughout by the subtractive fourth-term coefficient, 5, of the five-part whole-arc full chord, obtaining 160 parts of the fourth term minus 960 parts of the sixth term plus 960 parts of the eighth term, plus 640 parts of the tenth term, plus 960 parts of the twelfth term, plus 1,920 parts of the fourteenth term, and plus 4,480 parts of the sixteenth term as the aggregate fourth-term expression to be subtracted (Jiankong notes: The fourth-term expression is the expression found just above, namely 32 parts of the fourth term minus 192 parts of the sixth term plus 192 parts of the eighth term plus 128 parts of the tenth term plus 192 parts of the twelfth term plus 384 parts of the fourteenth term plus 896 parts of the sixteenth term; multiplying it throughout by the subtractive fourth-term coefficient 5 of the five-part whole-arc full chord gives this aggregate fourth-term expression to be subtracted). Subtracting this from the first entry gives 10 times the second term minus 165 parts of the fourth term plus 955 parts of the sixth term minus 970 parts of the eighth term minus 665 parts of the tenth term minus 1,030 parts of the twelfth term minus 2,130 parts of the fourteenth term minus 5,140 parts of the sixteenth term as the second entry.}
\Pr{}{}{Again, multiply the sixth-term expression throughout by the additive sixth-term coefficient, 1, of the five-part whole-arc full chord, which leaves the preceding expression unchanged, and add it to the second entry, obtaining 10 times the second term minus 165 parts of the fourth term plus 3,003 parts of the sixth term minus 21,450 parts of the eighth term plus 60,775 parts of the tenth term minus 41,990 parts of the twelfth term minus 22,610 parts of the fourteenth term minus 29,716 parts of the sixteenth term as the third entry, which is the term-expression for the full chord of the ten-part whole arc.}
\TabRow{\TabPiece{164.00mm}{[The chord of ten parts; Book 3, leaf 32 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.32mm}>{\centering\arraybackslash}p{13.74mm}>{\centering\arraybackslash}p{13.03mm}>{\centering\arraybackslash}p{13.08mm}>{\centering\arraybackslash}p{15.00mm}>{\centering\arraybackslash}p{15.00mm}>{\centering\arraybackslash}p{28.43mm}>{\centering\arraybackslash}p{15.00mm}>{\centering\arraybackslash}p{15.00mm}}{\toprule  & \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
 & 2 & −1 & −1 & −2 & −5 & −14 & −42 & −132\\
multiply & 5 &  &  &  &  &  &  & \\
\midrule
Entry 1 & 10 & −5 & −5 & −10 & −25 & −70 & −210 & −660\\
subtract &  & 160 & −960 & +960 & +640 & +960 & +1,920 & +4,480\\
\midrule
Entry 2 & 10 & −165 & +955 & −970 & −665 & +1,030 [−1,030] & −2,130 & −5,140\\
add &  &  & 2,048 & −20,480 & +61,440 & −40,960 & −20,480 & −24,576\\
\midrule
Entry 3 & 10 & −165 & +3,003 & −21,450 & +60,775 & −41,990 & −22,610 & −29,716\\
\bottomrule}{}\hss}
\HeadC{s19}{A hundred parts}{Passages 64–69}{A hundred parts}{}{百分全弧通弦率數}
\OrigHead{\SA{百分全弧通弦率數}}
\Guide{The chord of ten parts is put into itself. First its powers are calculated, then they are multiplied by its coefficients and added in eight steps.}
\Pr{\AtKey{eP064}\Mk{mP064}{145}{146}{0}{0}}{\hyperlink{oP064}{\color{Ochre}64}}{Suppose the radius of a circle is the first term of a continued proportion, the full chord of one sub-arc is the second term of the continued proportion, and the term-expression for the full chord of the ten-part whole arc is as obtained in the preceding problem; what is the term-expression for the full chord of the hundred-part (10 multiplied by itself) whole arc?}
\FigWith{\ENset}{}{}{In the figure, \emph{A} is the center of the circle, lines such as \emph{AB} are radii, \emph{BCD} is the hundred-part whole arc, \emph{BD} is the full chord of the whole arc, \emph{BC} is one sub-arc whose straight line is the full chord of one sub-arc, and \emph{BCE} is a ten-part arc, namely one-tenth of the whole arc, with \emph{BE} as the full chord of the ten-part arc.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (46.95,9.98) arc[start angle=12,end angle=168,radius=48];
\draw[line width=0.45pt] (46.95,9.98) -- (42.54,22.24) -- (34.99,32.86) -- (24.87,41.06) -- (12.91,46.23) -- (0,48) -- (-12.91,46.23) -- (-24.87,41.06) -- (-34.99,32.86) -- (-42.54,22.24) -- (-46.95,9.98);
\draw[line width=0.45pt] (0,0) -- (46.95,9.98);
\draw[line width=0.45pt] (0,0) -- (-46.95,9.98);
\draw[line width=0.45pt] (46.95,9.98) -- (-46.95,9.98);
\draw[line width=0.3pt] (45.88,11.07) -- (47.44,11.44);
\draw[line width=0.3pt] (45.57,12.31) -- (47.11,12.73);
\draw[line width=0.3pt] (45.21,13.55) -- (46.75,14.01);
\draw[line width=0.3pt] (44.83,14.77) -- (46.35,15.27);
\draw[line width=0.3pt] (44.41,15.99) -- (45.91,16.53);
\draw[line width=0.3pt] (43.96,17.19) -- (45.45,17.77);
\draw[line width=0.3pt] (43.47,18.38) -- (44.95,19);
\draw[line width=0.3pt] (42.96,19.56) -- (44.41,20.22);
\draw[line width=0.3pt] (42.41,20.72) -- (43.85,21.42);
\node[inner sep=0pt] at (0,-2.9) {\FE{A}};
\node[inner sep=0pt] at (49.46,8.53) {\FE{B}};
\node[inner sep=0pt] at (50.42,12.62) {\FE{C}};
\node[inner sep=0pt] at (45.1,23.6) {\FE{E}};
\node[inner sep=0pt] at (-49.68,8.99) {\FE{D}};
\end{tikzpicture}}{\textbf{Figure 16.} A hundred parts. \emph{BC} is one of them, \emph{BE} are ten.\enspace{\color{Faint}Book 3, leaf 34 front}}{68}
\Pr{}{}{Method: Taking radius \emph{AB} as the first term of a continued proportion and the term-expression of the ten-part-arc full chord \emph{BE} as the second term of that continued proportion, find the respective expressions for the fourth term and sixth term up to the sixteenth term; next, multiply each of the resulting expressions throughout by the respective aggregate coefficients of the ten-part-arc full chord and add or subtract them entry by entry to obtain the term-expression for the full chord of the whole arc, for this sets up the calculation by treating the ten-part arc as a single sub-arc and the hundred-part whole arc as a ten-part whole arc. First set out the full chord of the ten-part whole arc, multiply it by itself, and divide by the first term, obtaining 100 (from here on, as the number of digits grows large, only the positional numerals are written out, for ease of inspection) third terms minus 3,300 parts of the fifth term plus 168,960 parts of the seventh term minus 4,392,960 parts of the ninth term plus 65,601,536 parts of the eleventh term minus 596,377,600 parts of the thirteenth term plus 3,355,443,200 parts of the fifteenth term as the third-term expression.}
\TabRow{\TabPiece{76.52mm}{[The chord of ten parts squared; Book 3, leaf 34 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{15.29mm}>{\raggedleft\arraybackslash}p{15.12mm}>{\raggedleft\arraybackslash}p{17.42mm}>{\raggedleft\arraybackslash}p{20.29mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term}\\[2pt]\midrule
10 & −165 & +3,003 & −21,450\\
10 & −165 & +3,003 & −21,450\\
\midrule
100 & −1,650 & +30,030 & −214,500\\
 & −1,650 & +108,900 & −1,981,980\\
 &  & +30,030 & −1,981,980\\
 &  &  & −214,500\\
\midrule
3rd term & 5th term & 7th term & 9th term\\
100 & −3,300 & +168,960 & −4,392,960\\
\bottomrule}{}\hfil \TabPiece{80.48mm}{[The chord of ten parts squared, continued; Book 3, leaf 35 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{22.73mm}>{\raggedleft\arraybackslash}p{24.64mm}>{\raggedleft\arraybackslash}p{27.51mm}}{\toprule \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
+60,775 & −41,990 & −22,610\\
+60,775 & −41,990 & −22,610\\
\midrule
+607,750 & −419,900 & −226,100\\
+14,157,000 & −40,111,500 & +27,713,400\\
+36,072,036 & −257,657,400 & +730,029,300\\
+14,157,000 & −257,657,400 & +1,840,410,000\\
+607,750 & −40,111,500 & +730,029,300\\
 & −419,900 & +27,713,400\\
 &  & −226,100\\
\midrule
11th term & 13th term & 15th term\\
+65,601,536 & −596,377,600 & +3,355,443,200\\
\bottomrule}{}}
\Pr{}{}{Next, multiply the second-term expression by the third-term expression and divide by the first term, obtaining 1,000 fourth terms minus 49,500 parts of the sixth term plus 4,167,900 parts of the eighth term minus 197,227,800 parts of the tenth term, plus 5,874,133,980 parts of the twelfth term, minus 117,332,222,280 parts of the fourteenth term, plus 1,633,711,449,432 parts of the sixteenth term, which is the term-expression of the fourth term. (Because 10 times the second term is taken as a single second term, what is obtained is 100 times the third term as a single third term, and 1,000 times the fourth term as a single fourth term; the remaining terms follow this pattern.)}
\Pr{\AtKey{eP065}\Mk{mP065}{147}{147}{0}{0}}{\hyperlink{oP065}{\color{Ochre}65}}{Next, lay them out according to the original denominators of the respective terms as before: for the numerator of the fourth term write the original number, and multiply the numerators of the remaining terms by 4 (to the fourth term is attached the denominator 4, whereas to the remaining terms is attached the denominator 16; since 16 is 4 times 4, their numerators are multiplied by 4, and the rest follow this pattern), obtaining 1,000 parts of the fourth term, minus 198,000 parts of the sixth term, plus 16,671,600 parts of the eighth term, minus 788,911,200 parts of the tenth term, plus 23,496,535,920 parts of the twelfth term, minus 469,328,889,120 parts of the fourteenth term, plus 6,534,845,797,728 parts of the sixteenth term, which is the term-expression for \Fr{1}{4} of the fourth term, kept ready for subsequent multiplication with the aggregate term-expression of the fourths of the fourth term. (The sixth, eighth, and higher terms follow this same rule.)}
\TabRow{\TabPiece{164.00mm}{[The third power; Book 3, leaf 35 back]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedleft\arraybackslash}p{14.46mm}>{\raggedleft\arraybackslash}p{20.22mm}>{\raggedleft\arraybackslash}p{27.26mm}>{\raggedleft\arraybackslash}p{29.02mm}>{\raggedleft\arraybackslash}p{30.77mm}>{\raggedleft\arraybackslash}p{30.77mm}}{\toprule  & \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term}\\[2pt]\midrule
 & 10 & −165 & +3,003 & −21,450 & +60,775\\
3rd term & 100 & −3,300 & +168,960 & −4,392,960 & +65,601,536\\
\midrule
 & 1,000 & −16,500 & +300,300 & −2,145,000 & +6,077,500\\
 &  & −33,000 & +2,178,000 & −39,639,600 & +283,140,000\\
 &  &  & +1,689,600 & −111,513,600 & +2,029,547,520\\
 &  &  &  & −43,929,600 & +2,899,353,600\\
 &  &  &  &  & +656,015,360\\
\midrule
 & 4th term & 6th term & 8th term & 10th term & 12th term\\
 & 1,000 & −49,500 & +4,167,900 & −197,227,800 & +5,874,133,980\\
 &  &  &  &  & \\
 & $1/4$ 4th term & $1/(4\cdot16)$ 6th term & $1/(4\cdot16^2)$ 8th term & $1/(4\cdot16^3)$ 10th term & $1/(4\cdot16^4)$ 12th term\\
 & 1,000 & −198,000 & +16,671,600 & −788,911,200 & +23,496,535,920\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The third power, continued; Book 3, leaf 36 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{23.00mm}>{\raggedleft\arraybackslash}p{40.76mm}>{\raggedleft\arraybackslash}p{41.40mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
 & −41,990 & −22,610\\
3rd term & −596,377,600 & +3,355,443,200\\
\midrule
 & −4,199,000 & −2,261,000\\
 & −802,230,000 & +554,268,000\\
 & −14,496,768,000 & +41,074,176,000\\
 & −52,768,235,520 & +376,915,968,000\\
 & −43,297,013,760 & +788,005,650,432\\
 & −5,963,776,000 & +393,609,216,000\\
 &  & +33,554,432,000\\
\midrule
 & 14th term & 16th term\\
 & −117,332,222,280 & +1,633,711,449,432\\
 &  & \\
 & $1/(4\cdot16^5)$ 14th term & $1/(4\cdot16^6)$ 16th term\\
 & −469,328,889,120 & +6,534,845,797,728\\
\bottomrule}{}\hss}
\Pr{}{}{Again, multiply together the term-expression of the third term and the term-expression of the fourth term and divide by the first term, obtaining 100,000 of the sixth term, minus 8,250,000 parts of the eighth term, plus 1,239,150,000 parts of the tenth term, minus 112,586,100,000 parts of the twelfth term, plus 6,943,061,510,000 parts of the fourteenth term, minus 309,389,380,780,000 parts of the sixteenth term, which is the term-expression of the sixth term.}
\PrWith{\ENset}{\AtKey{eP066}\Mk{mP066}{148}{148}{0}{0}}{\hyperlink{oP066}{\color{Ochre}66}}{Laying it out according to the original denominators of the respective terms gives the term-expression for $\tfrac{1}{4\cdot 16}$ of the sixth term. (In this entry, to the sixth term is attached the denominator 4 once and 16 once, whereas to the remaining terms is attached the denominator 16 twice. Leaving aside the one factor of 16 common to both, in the remaining factor the sixth term has denominator 4 attached while the remaining terms have denominator 16 attached; therefore for the numerator of the sixth term one writes the original number, while the numerators of the remaining terms are multiplied by 4.)}{82.75mm}{\TabPiece{82.75mm}{[The fifth power]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedleft\arraybackslash}p{12.92mm}>{\raggedleft\arraybackslash}p{25.72mm}>{\raggedleft\arraybackslash}p{39.51mm}}{\toprule  & \TabHead{4th term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 6th term}\\[2pt]\midrule
 & 1,000 & −49,500\\
3rd term & 100 & −3,300\\
\midrule
 & 100,000 & −14,950,000 [−4,950,000]\\
 &  & −3,300,000\\
\midrule
 & 6th term & 8th term\\
 & 100,000 & −8,250,000\\
 &  & \\
 & $1/(4\cdot16)$ 6th term & $1/(4\cdot16^2)$ 8th term\\
 & 100,000 & −33,000,000\\
\bottomrule}{}}
\TabRow{\TabPiece{100.35mm}{[The fifth power, continued; Book 3, leaf 36 back]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedleft\arraybackslash}p{12.13mm}>{\raggedleft\arraybackslash}p{27.00mm}>{\raggedleft\arraybackslash}p{27.00mm}>{\raggedleft\arraybackslash}p{29.13mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 12th term}\\[2pt]\midrule
 & +4,167,900 & −197,227,800 & +5,874,133,980\\
3rd term & +168,960 & −4,392,960 & +65,601,536\\
\midrule
 & +416,790,000 & −19,722,780,000 & +587,413,398,000\\
 & +653,400,000 & −55,016,280,000 & +2,603,406,960,000\\
 & +168,960,000 & −33,454,080,000 & +2,816,833,536,000\\
 &  & −4,392,960,000 & +869,806,080,000\\
 &  &  & +65,601,536,000\\
\midrule
 & 10th term & 12th term & 14th term\\
 & +1,239,150,000 & −112,586,100,000 & +6,943,061,510,000\\
 &  &  & \\
 & $1/(4\cdot16^3)$ 10th term & $1/(4\cdot16^4)$ 12th term & $1/(4\cdot16^5)$ 14th term\\
 & +4,956,600,000 & −450,344,400,000 & +27,772,246,040,000\\
\bottomrule}{}\hfil \TabPiece{56.65mm}{[The fifth power, end; Book 3, leaf 37 front]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedleft\arraybackslash}p{16.97mm}>{\raggedleft\arraybackslash}p{37.98mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
 & −117,332,222,280\\
3rd term & −596,377,600\\
\midrule
 & −11,733,222,228,000\\
 & −77,538,568,536,000\\
 & −133,294,436,352,000\\
 & −73,237,671,936,000\\
 & −12,989,104,128,000\\
 & −596,377,600,000\\
\midrule
 & 16th term\\
 & −309,389,380,780,000\\
 & \\
 & $1/(4\cdot16^6)$ 16th term\\
 & −1,237,557,523,120,000\\
\bottomrule}{}}
\PrWith{\ENset}{}{}{Again, multiply together the term-expression of the third term and the term-expression of the sixth term and divide by the first term, obtaining 10,000,000 of the eighth term, minus 1,155,000,000 parts of the tenth term, plus 249,711,000,000 parts of the twelfth term, minus 33,630,366,000,000 parts of the fourteenth term, plus 3,169,437,640,600,000 parts of the sixteenth term, which is the term-expression of the eighth term. Laying it out according to the original denominators of the respective terms gives the term-expression for $\tfrac{1}{4\cdot 16^{2}}$ of the eighth term (by the same rule as before).}{81.21mm}{\TabPiece{81.21mm}{[The seventh power]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{14.00mm}>{\raggedleft\arraybackslash}p{29.85mm}>{\raggedleft\arraybackslash}p{31.76mm}}{\toprule  & \TabHead{6th term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 8th term}\\[2pt]\midrule
 & 100,000 & −8,250,000\\
3rd term & 100 & −3,300\\
\midrule
 & 10,000,000 & −825,000,000\\
 &  & −330,000,000\\
\midrule
 & 8th term & 10th term\\
 & 10,000,000 & −1,155,000,000\\
 &  & \\
 & $1/(4\cdot16^2)$ 8th term & $1/(4\cdot16^3)$ 10th term\\
 & 10,000,000 & −4,620,000,000\\
\bottomrule}{}}
\TabRow{\TabPiece{164.00mm}{[The seventh power, continued; Book 3, leaf 37 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\centering\arraybackslash}p{22.14mm}>{\centering\arraybackslash}p{39.91mm}>{\centering\arraybackslash}p{44.38mm}>{\centering\arraybackslash}p{49.17mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
 & +1,239,150,000 & −112,586,100,000 & +6,943,061,510,000\\
3rd term & +168,960 & −4,392,960 & +65,601,536\\
\midrule
 & +123,915,000,000 & −11,258,610,000,000 & +694,306,151,000,000\\
 & +108,900,000,000 & −16,356,780,000,000 & +1,486,136,520,000,000\\
 & +16,896,000,000 & −5,575,680,000,000 & +837,467,136,000,000\\
 &  & −439,296,000,000 & +144,967,680,000,000\\
 &  &  & +6,560,153,600,000\\
\midrule
 & 12th term & 14th term & 16th term\\
 & +249,711,000,000 & −33,630,366,000,000 & +3,169,437,640,600,000\\
 &  &  & \\
 & $1/(4\cdot16^4)$ 12th term & $1/(4\cdot16^5)$ 14th term & $1/(4\cdot16^6)$ 16th term\\
 & +998,844,000,000 & −134,521,464,000,000 & +12,677,750,562,400,000\\
\bottomrule}{}\hss}
\Pr{}{}{Again, multiply together the term-expression of the third term and the term-expression of the eighth term and divide by the first term, obtaining 1,000,000,000 of the tenth term, minus 148,500,000,000 parts of the twelfth term, plus 41,906,700,000,000 parts of the fourteenth term, minus 7,483,746,600,000,000 parts of the sixteenth term, which is the term-expression of the tenth term.}
\Pr{\AtKey{eP067}\Mk{mP067}{149}{149}{0}{0}}{\hyperlink{oP067}{\color{Ochre}67}}{Laying it out according to the original denominators of the respective terms gives the term-expression for $\tfrac{1}{4\cdot 16^{3}}$ of the tenth term.}
\TabRow{\TabPiece{100.93mm}{[The ninth power; Book 3, leaf 38 front]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedleft\arraybackslash}p{11.87mm}>{\raggedleft\arraybackslash}p{26.74mm}>{\raggedleft\arraybackslash}p{26.74mm}>{\raggedleft\arraybackslash}p{30.48mm}}{\toprule  & \TabHead{8th term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 12th term}\\[2pt]\midrule
 & 10,000,000 & −1,155,000,000 & +249,711,000,000\\
3rd term & 100 & −3,300 & +168,960\\
\midrule
 & 1,000,000,000 & −115,500,000,000 & +24,971,100,000,000\\
 &  & −33,000,000,000 & +15,246,000,000,000\\
 &  &  & +1,689,600,000,000\\
\midrule
 & 10th term & 12th term & 14th term\\
 & 1,000,000,000 & −148,500,000,000 & +41,906,700,000,000\\
 &  &  & \\
 & $1/(4\cdot16^3)$ 10th term & $1/(4\cdot16^4)$ 12th term & $1/(4\cdot16^5)$ 14th term\\
 & 1,000,000,000 & −594,000,000,000 & +167,626,800,000,000\\
\bottomrule}{}\hfil \TabPiece{56.07mm}{[The ninth power, end; Book 3, leaf 38 back]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedleft\arraybackslash}p{16.61mm}>{\raggedleft\arraybackslash}p{37.76mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
 & −33,630,366,000,000\\
 & −4,392,960\\
\midrule
 & −3,363,036,600,000,000\\
 & −3,296,185,200,000,000\\
 & −780,595,200,000,000\\
 & −43,929,600,000,000\\
\midrule
16th term & −7,483,746,600,000,000\\
 & \\
 & $1/(4\cdot16^6)$ 16th term\\
 & −29,934,986,400,000,000\\
\bottomrule}{}}
\Pr{}{}{Again, multiply together the term-expression of the third term and the term-expression of the tenth term and divide by the first term, obtaining 100,000,000,000 of the twelfth term, minus 18,150,000,000,000 parts of the fourteenth term, plus 6,319,830,000,000,000 parts of the sixteenth term, which is the term-expression of the twelfth term. Laying it out according to the original denominators of the respective terms gives the term-expression for $\tfrac{1}{4\cdot 16^{4}}$ of the twelfth term.}
\TabRow{\TabPiece{45.11mm}{[The eleventh power]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedleft\arraybackslash}p{15.00mm}>{\raggedleft\arraybackslash}p{28.41mm}}{\toprule  & \TabHead{10th term}\\[2pt]\midrule
 & 1,000,000,000\\
3rd term & 100\\
\midrule
12th term & 100,000,000,000\\
\midrule
12th term & 100,000,000,000\\
 & \\
 & $1/(4\cdot16^4)$ 12th term\\
 & 100,000,000,000\\
\bottomrule}{}\hfil \TabPiece{111.89mm}{[The eleventh power, continued; Book 3, leaf 39 front]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedleft\arraybackslash}p{33.05mm}>{\raggedleft\arraybackslash}p{77.14mm}}{\toprule \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
−148,500,000,000 & +41,906,700,000,000\\
−3,300 & +168,960\\
\midrule
−14,850,000,000,000 & +4,190,670,000,000,000\\
−3,300,000,000,000 & +1,960,200,000,000,000\\
 & +168,960,000,000,000\\
\midrule
14th term & 16th term\\
−18,150,000,000,000 & +63,198,300,000,000,000 [+6,319,830,000,000,000]\\
 & \\
$1/(4\cdot16^5)$ 14th term & $1/(4\cdot16^6)$ 16th term\\
−72,600,000,000,000 & +252,793,200,000,000,000 [+25,279,320,000,000,000]\\
\bottomrule}{}}
\Pr{}{}{Again, multiply together the term-expression of the third term and the term-expression of the twelfth term and divide by the first term, obtaining 10,000,000,000,000 of the fourteenth term, minus 2,145,000,000,000,000 parts of the sixteenth term, which is the term-expression of the fourteenth term. Laying it out according to the original denominators of the respective terms gives the term-expression for $\tfrac{1}{4\cdot 16^{5}}$ of the fourteenth term.}
\TabRow{\TabPiece{164.00mm}{[The thirteenth power; Book 3, leaf 39 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{24.74mm}>{\raggedleft\arraybackslash}p{40.76mm}>{\raggedleft\arraybackslash}p{48.10mm}}{\toprule  & \TabHead{12th term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
 & 100,000,000,000 & −18,150,000,000,000\\
3rd term & 100 & −3,300\\
\midrule
14th term & 10,000,000,000,000 & −1,815,000,000,000,000\\
 &  & −330,000,000,000,000\\
\midrule
 & 14th term & 16th term\\
 & 10,000,000,000,000 & −2,145,000,000,000,000\\
 &  & \\
 & $1/(4\cdot16^5)$ 14th term & $1/(4\cdot16^6)$ 16th term\\
 & 10,000,000,000,000 & −8,580,000,000,000,000\\
\bottomrule}{}\hss}
\PrWith{\ENset}{}{}{Again, multiply together the term-expression of the third term and the term-expression of the fourteenth term and divide by the first term, obtaining 10,000,000,000,000 [1,000,000,000,000,000] of the sixteenth term, which is the term-expression of the sixteenth term. Laying it out according to the original denominators gives the term-expression for $\tfrac{1}{4\cdot 16^{6}}$ of the sixteenth term.}{56.00mm}{\TabPiece{56.00mm}{[The fifteenth power; Book 3, leaf 40 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{15.74mm}>{\raggedleft\arraybackslash}p{36.23mm}}{\toprule  & \TabHead{14th term}\\[2pt]\midrule
 & 10,000,000,000,000\\
3rd term & 100\\
\midrule
16th term & 1,000,000,000,000,000\\
 & \\
 & $1/(4\cdot16^6)$ 16th term\\
 & 1,000,000,000,000,000\\
\bottomrule}{}}
\Pr{}{}{In this way, taking the term-expression for the full chord of the ten-part arc as the second-term value, one has found the term-expressions of all the respective terms, and has further extracted the unit-part term-expression of each according to the original denominators of the original terms. Now multiply throughout by the aggregate number of the second term in the term-expression for the full chord of the ten-part arc (10) upon the term-expression of the second term (namely the term-expression for the full chord of the ten-part arc), obtaining 100 of the second term, minus 1,650 parts of the fourth term, plus 30,030 parts of the sixth term, minus 214,500 parts of the eighth term, plus 607,750 parts of the tenth term, minus 419,900 parts of the twelfth term, minus 226,100 parts of the fourteenth term, minus 297,160 parts of the sixteenth term, which is the aggregate second-term value and forms the first entry.}
\Pr{\AtKey{eP068}\Mk{mP068}{150}{150}{0}{0}}{\hyperlink{oP068}{\color{Ochre}68}}{Again, take the aggregate fractional coefficient of the fourth term to be subtracted in the term-expression for the full chord of the ten-part arc and multiply the unit-part term-expression of the fourth term by it throughout, obtaining 165,000 parts of the fourth term, minus 32,670,000 parts of the sixth term, plus 2,750,814,000 parts of the eighth term, minus 130,170,348,000 parts of the tenth term, plus 3,876,928,426,800 parts of the twelfth term, minus 77,439,266,704,800 parts of the fourteenth term, plus 1,078,249,556,625,120 parts of the sixteenth term, which is the aggregate fourth-term value.}
\Pr{}{}{(Jiankong notes: Set out the term-expression for the full chord of the ten-part arc found earlier in the third entry, namely 10 times the second term, minus 165 parts of the fourth term, plus 3,003 parts of the sixth term, minus 21,450 parts of the eighth term, plus 60,775 parts of the tenth term, minus 41,990 parts of the twelfth term, minus 22,610 parts of the fourteenth term, minus 29,716 parts of the sixteenth term, and skip each up by one decimal place to serve as the term-expression for the full chord of the hundred-part arc, laid out horizontally as the first entry; on the side, take the fourth-term aggregate fractional coefficient, 165, of the term-expression for the full chord of the ten-part arc, and multiply throughout the previously found unit-part term-expression of the fourth term, that is, minus 198,000 parts of the sixth term, plus 16,671,600 parts of the eighth term, minus 788,911,200 parts of the tenth term, plus 23,496,535,920 parts of the twelfth term, minus 469,328,889,120 parts of the fourteenth term, plus 6,534,845,797,728 parts of the sixteenth term; this yields the exact quantity, set out beneath the first entry. Finding the full chord of the thousand-part arc and ten-thousand-part arc below follows this same pattern.)}
\Pr{\AtKey{eP069}\Mk{mP069}{151}{151}{0}{0}}{\hyperlink{oP069}{\color{Ochre}69}}{Subtracting this from the first entry gives 100 of the second term, minus 166,650 parts of the fourth term, plus 32,700,030 parts of the sixth term, minus 2,751,028,500 parts of the eighth term, plus 130,170,955,750 parts of the tenth term, minus 3,876,928,846,700 parts of the twelfth term, plus 77,439,266,478,700 parts of the fourteenth term, minus 1,078,249,556,922,280 parts of the sixteenth term, which forms the second entry.}
\Pr{}{}{Again, take the aggregate fractional coefficient of the sixth term to be added in the term-expression for the full chord of the ten-part arc (3,003) and multiply the unit-part term-expression of the sixth term by it throughout, obtaining the aggregate sixth-term value; adding this to the second entry gives 100 of the second term, minus 166,650 parts of the fourth term, plus 333,000,030 parts of the sixth term, minus 101,850,028,500 parts of the eighth term, plus 15,014,840,755,750 parts of the tenth term, minus 1,356,261,162,046,700 parts of the twelfth term, plus 83,477,494,124,598,700 parts of the fourteenth term, minus 3,717,463,491,486,282,280 parts of the sixteenth term, which forms the third entry. Compute successively term by term (Jiankong notes: Multiplying the sixth-term aggregate fractional coefficient, 3,003, throughout the previously found unit-part term-expression of the sixth term, that is, minus 33,000,000 parts of the eighth term, plus 4,956,600,000 parts of the tenth term, minus 450,344,400,000 parts of the twelfth term, plus 27,772,246,040,000 parts of the fourteenth term, minus 1,237,557,523,120,000 parts of the sixteenth term, directly yields the additive quantity beneath the second entry, which when added to the second entry gives the third entry.}
\Pr{}{}{Next, multiplying the eighth-term aggregate fractional coefficient, 21,450, throughout the previously found unit-part term-expression of the eighth term, that is, minus 4,620,000,000 parts of the tenth term, plus 998,844,000,000 parts of the twelfth term, minus 134,521,464,000,000 parts of the fourteenth term, plus 12,677,750,562,400,000 parts of the sixteenth term, directly yields the subtractive quantity beneath the third entry, which when subtracted from the third entry gives the fourth entry.}
\Pr{}{}{Computing successively term by term proceeds entirely by this rule; finding the full chord of the thousand-part arc and ten-thousand-part arc below follows this same pattern) down to the eighth entry (although the plus and minus signs of the respective term-expressions alternate, in executing the arithmetic one adds magnitudes in every step except when passing from the sixth entry to the seventh entry, where subtraction is used because in that entry the plus and minus signs of the term-expressions are like signs), obtaining 100 of the second term, minus 166,650 parts of the fourth term, plus 333,000,030 parts of the sixth term, minus 316,350,028,500 parts of the eighth term, plus 174,888,840,755,750 parts of the tenth term, minus 63,080,814,962,046,700 parts of the twelfth term, plus 15,978,855,666,924,598,700 parts of the fourteenth term, minus 2,992,154,858,314,966,282,280 parts of the sixteenth term: this is the term-expression for the full chord of the hundred-part whole arc.}
\TabRow{\TabPiece{59.03mm}{[The chord of a hundred parts: second and fourth terms]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{20.67mm}>{\raggedleft\arraybackslash}p{22.62mm}}{\toprule  & \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term}\\[2pt]\midrule
Entry 1 & 100 & −1,650\\
subtract &  & 165,000\\
\midrule
Entry 2 & 100 & −166,650\\
add &  & \\
\midrule
Entry 3 & 100 & −166,650\\
subtract &  & \\
\midrule
Entry 4 & 100 & −166,650\\
add &  & \\
\midrule
Entry 5 & 100 & −166,650\\
subtract &  & \\
\midrule
Entry 6 & 100 & −166,650\\
subtract &  & \\
\midrule
Entry 7 & 100 & −166,650\\
subtract &  & \\
\midrule
Entry 8 & 100 & −166,650\\
\bottomrule}{}\hfil \TabPiece{97.97mm}{[The chord of a hundred parts: sixth to tenth terms; Book 3, leaf 40 back]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.35mm}>{\raggedleft\arraybackslash}p{20.90mm}>{\raggedleft\arraybackslash}p{26.51mm}>{\raggedleft\arraybackslash}p{32.12mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term}\\[2pt]\midrule
{}[Entry 1] & +30,030 & −214,500 & +607,750\\
{}[subtract] & −32,670,000 & +2,750,814,000 & −130,170,348,000\\
\midrule
{}[Entry 2] & +32,700,030 & −2,751,028,500 & +130,170,955,750\\
{}[add] & 300,300,000 & −99,099,000,000 & +14,884,669,800,000\\
\midrule
{}[Entry 3] & +333,000,030 & −101,850,028,500 & +15,014,840,755,750\\
{}[subtract] &  & 214,500,000,000 & −99,099,000,000,000\\
\midrule
{}[Entry 4] & +333,000,030 & −316,350,028,500 & +114,113,840,755,750\\
{}[add] &  &  & 60,775,000,000,000\\
\midrule
{}[Entry 5] & +333,000,030 & −316,350,028,500 & +174,888,840,755,750\\
\midrule
{}[Entry 6] & +333,000,030 & −316,350,028,500 & +174,888,840,755,750\\
\midrule
{}[Entry 7] & +333,000,030 & −316,350,028,500 & +174,888,840,755,750\\
\midrule
{}[Entry 8] & +333,000,030 & −316,350,028,500 & +174,888,840,755,750\\
\bottomrule}{}}
\TabRow{\TabPiece{164.00mm}{[The chord of a hundred parts: twelfth and fourteenth terms; Book 3, leaf 41 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{15.79mm}>{\raggedleft\arraybackslash}p{50.02mm}>{\raggedleft\arraybackslash}p{56.72mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
{}[Entry 1] & −419,900 & −226,100\\
{}[subtract] & +3,876,928,426,800 & −77,439,266,704,800\\
\midrule
{}[Entry 2] & −3,876,928,846,700 & +77,439,266,478,700\\
{}[add] & −1,352,384,233,200,000 & +83,400,054,858,120,000\\
\midrule
{}[Entry 3] & −1,356,261,162,046,700 & +83,477,494,124,598,700\\
{}[subtract] & +21,425,203,800,000,000 & −2,885,485,402,800,000,000\\
\midrule
{}[Entry 4] & −22,781,464,962,046,700 & +2,968,962,896,924,598,700\\
{}[add] & −36,100,350,000,000,000 & +10,187,518,770,000,000,000\\
\midrule
{}[Entry 5] & −58,881,814,962,046,700 & +13,156,481,666,924,598,700\\
{}[subtract] & 4,199,000,000,000,000 & −3,048,474,000,000,000,000\\
\midrule
{}[Entry 6] & −63,080,814,962,046,700 & +16,204,955,666,924,598,700\\
{}[subtract] &  & 226,100,000,000,000,000\\
\midrule
{}[Entry 7] & −63,080,814,962,046,700 & +15,978,855,666,924,598,700\\
\midrule
{}[Entry 8] & −63,080,814,962,046,700 & +15,978,855,666,924,598,700\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The chord of a hundred parts: sixteenth term; Book 3, leaf 41 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{15.79mm}>{\raggedleft\arraybackslash}p{117.07mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
{}[Entry 1] & −297,160\\
{}[subtract] & +1,078,249,556,625,120\\
\midrule
{}[Entry 2] & −1,078,249,556,922,280\\
{}[add] & −3,716,385,241,929,360,000\\
\midrule
{}[Entry 3] & −3,717,463,491,486,282,280\\
{}[subtract] & +271,937,749,563,480,000,000\\
\midrule
{}[Entry 4] & −275,655,213,054,966,282,280\\
{}[add] & −1,819,298,798,460,000,000,000\\
\midrule
{}[Entry 5] & −2,094,954,011,514,966,282,280\\
{}[subtract] & −1,061,478,646,800,000,000,000 [+1,061,478,646,800,000,000,000]\\
\midrule
{}[Entry 6] & −3,156,432,658,314,966,282,280\\
{}[subtract] & −193,993,800,000,000,000,000\\
\midrule
{}[Entry 7] & −2,962,438,858,314,966,282,280\\
{}[subtract] & 29,716,000,000,000,000,000\\
\midrule
{}[Entry 8] & −2,992,154,858,314,966,282,280\\
\bottomrule}{}\hss}
\HeadC{s20}{A thousand and ten thousand parts}{Passages 70–73}{A thousand and ten thousand parts}{}{千分　萬分全弧通弦率數}
\OrigHead{\SA{千分　萬分全弧通弦率數}}
\Guide{The same calculation twice more, set out in tables. The numbers grow to fifty-two figures.}
\Pr{\AtKey{eP070}\Mk{mP070}{152}{153}{0}{0}}{\hyperlink{oP070}{\color{Ochre}70}}{Suppose the circle’s radius is the first term of a continued proportion and the full chord of a one-part arc is the second term of the continued proportion; given the term-expression for the full chord of the ten-part whole arc and the term-expression for the full chord of the hundred-part whole arc (both found in the preceding problems), what is the term-expression for the full chord of the thousand-part (the product of 10 parts and 100 parts) whole arc?}
\Pr{}{}{Method: Take the circle’s radius as the first term of the continued proportion and the term-expression for the full chord of the ten-part arc as the second term of the continued proportion, and find the term-expressions of the fourth, sixth, and successive terms up to the sixteenth term (as shown above). Next, multiply throughout all the quantities of the respective terms of the ten-part whole-arc full chord by the aggregate coefficients of the respective terms of the hundred-part whole-arc full chord (as above), and add and subtract them entry by entry: one obtains directly the term-expression for the full chord of the whole arc.}
\Pr{}{}{For the calculation is set up by taking the ten-part whole arc as the one-part arc, and the thousand-part whole arc as the hundred-part whole arc (if instead one took the hundred-part whole arc as the one-part arc and the thousand-part whole arc as the ten-part arc, the structural principle would be identical). Both the explanation by a figure and the calculation step by step are the same as before, so they are not repeated in detail here; only the entry-by-entry additive and subtractive quantities are recorded below for reference.}
\Pr{\AtKey{eP071}\Mk{mP071}{154}{154}{0}{0}}{\hyperlink{oP071}{\color{Ochre}71}}{(Jiankong notes: Earlier, in finding the hundred-part arc, each term of the third entry, the term-expression for the full chord of the ten-part arc, was skipped up by one decimal place to serve as the first entry of the term-expression for the full chord of the hundred-part arc; now, in finding the thousand-part arc, one again takes the term-expression for the full chord of the ten-part arc and skips each term up by two decimal places to serve as the term-expression for the full chord of the thousand-part arc laid out horizontally as the first entry; then one multiplies throughout the unit-part term-expression of the fourth term by the fourth-term aggregate fractional coefficient 166,650 from the eighth entry of the term-expression for the full chord of the hundred-part arc, found before, to obtain the subtractive quantity beneath the first entry, and multiplies throughout the unit-part term-expression of the sixth term by the sixth-term aggregate fractional coefficient 333,000,030 to obtain the additive quantity beneath the second entry, computing successively term by term in complete accordance with the preceding derivation of the hundred-part arc.)}
\TabRow{\TabPiece{164.00mm}{[The chord of a thousand parts: second to sixth terms; Book 3, leaf 43 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.89mm}>{\raggedleft\arraybackslash}p{21.94mm}>{\raggedleft\arraybackslash}p{31.82mm}>{\raggedleft\arraybackslash}p{67.28mm}}{\toprule  & \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term}\\[2pt]\midrule
Entry 1 & 1,000 & −16,500 & +300,300\\
subtract &  & 166,650,000 & +32,996,700,000 [−32,996,700,000]\\
\midrule
Entry 2 & 1,000 & −166,666,500 & +32,997,000,300\\
add &  &  & 33,300,003,000,000\\
\midrule
Entry 3 & 1,000 & −166,666,500 & +33,333,000,000,300\\
subtract &  &  & \\
\midrule
Entry 4 & 1,000 & −166,666,500 & +33,333,000,000,300\\
add &  &  & \\
\midrule
Entry 5 & 1,000 & −166,666,500 & +33,333,000,000,300\\
subtract &  &  & \\
\midrule
Entry 6 & 1,000 & −166,666,500 & +33,333,000,000,300\\
add &  &  & \\
\midrule
Entry 7 & 1,000 & −166,666,500 & +33,333,000,000,300\\
subtract &  &  & \\
\midrule
Entry 8 & 1,000 & −166,666,500 & +33,333,000,000,300\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The chord of a thousand parts: eighth and tenth terms; Book 3, leaf 44 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{15.79mm}>{\centering\arraybackslash}p{54.81mm}>{\centering\arraybackslash}p{65.34mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term}\\[2pt]\midrule
{}[Entry 1] & −2,145,000 & +6,077,500\\
{}[subtract] & +2,778,322,140,000 & −131,472,051,480,000\\
\midrule
{}[Entry 2] & −2,778,324,285,000 & +131,472,057,557,500\\
{}[add] & −10,989,000,990,000,000 & +1,650,547,948,698,000,000\\
\midrule
{}[Entry 3] & −10,991,779,314,285,000 & +1,650,679,420,755,557,500\\
{}[subtract] & 3,163,500,285,000,000,000 & −1,461,537,131,670,000,000,000\\
\midrule
{}[Entry 4] & −3,174,492,064,314,285,000 & +1,463,187,811,090,755,557,500\\
{}[add] &  & +174,888,840,755,750,000,000,000\\
\midrule
{}[Entry 5] & −3,174,492,064,314,285,000 & +176,352,028,566,840,755,557,500\\
\midrule
{}[Entry 6] & −3,174,492,064,314,285,000 & +176,352,028,566,840,755,557,500\\
\midrule
{}[Entry 7] & −3,174,492,064,314,285,000 & +176,352,028,566,840,755,557,500\\
\midrule
{}[Entry 8] & −3,174,492,064,314,285,000 & +176,352,028,566,840,755,557,500\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The chord of a thousand parts: twelfth term; Book 3, leaf 44 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{15.79mm}>{\raggedleft\arraybackslash}p{74.92mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term}\\[2pt]\midrule
{}[Entry 1] & −4,199,000\\
{}[subtract] & +3,915,697,711,068,000\\
\midrule
{}[Entry 2] & −3,915,697,715,267,000\\
{}[add] & −149,964,698,710,332,000,000\\
\midrule
{}[Entry 3] & −149,968,614,408,047,267,000\\
{}[subtract] & +315,984,327,867,054,000,000,000\\
\midrule
{}[Entry 4] & −316,134,296,481,462,047,267,000\\
{}[add] & −103,883,971,408,915,500,000,000,000\\
\midrule
{}[Entry 5] & −104,200,105,705,396,962,047,267,000\\
{}[subtract] & 6,308,081,496,204,670,000,000,000,000\\
\midrule
{}[Entry 6] & −6,412,281,601,910,066,962,047,267,000\\
\midrule
{}[Entry 7] & −6,412,281,601,910,066,962,047,267,000\\
\midrule
{}[Entry 8] & −6,412,281,601,910,066,962,047,267,000\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The chord of a thousand parts: fourteenth term; Book 3, leaf 45 front]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.57mm}>{\raggedleft\arraybackslash}p{145.25mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
{}[Entry 1] & −2,261,000\\
{}[subtract] & −78,213,659,371,848,000\\
\midrule
{}[Entry 2] & +78,213,659,369,587,000\\
{}[add] & +9,248,158,764,487,381,200,000\\
\midrule
{}[Entry 3] & +9,248,236,978,146,750,787,000\\
{}[subtract] & −42,555,868,970,261,724,000,000,000\\
\midrule
{}[Entry 4] & +42,565,117,207,239,870,750,787,000\\
{}[add] & +29,316,056,731,595,954,100,000,000,000\\
\midrule
{}[Entry 5] & +29,358,621,848,803,193,970,750,787,000\\
{}[subtract] & −4,579,667,166,244,590,420,000,000,000,000\\
\midrule
{}[Entry 6] & −4,609,025,788,093,393,613,970,750,787,000 [+4,609,025,788,093,393,613,970,750,787,000]\\
{}[add] & 159,788,556,669,245,987,000,000,000,000,000\\
\midrule
{}[Entry 7] & +164,397,582,457,339,380,613,970,750,787,000\\
\midrule
{}[Entry 8] & +164,397,582,457,339,380,613,970,750,787,000\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The chord of a thousand parts: sixteenth term; Book 3, leaf 45 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{15.79mm}>{\raggedleft\arraybackslash}p{95.03mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
{}[Entry 1] & −2,971,600\\
{}[subtract] & +1,089,032,052,191,371,200\\
\midrule
{}[Entry 2] & −1,089,032,052,194,342,800\\
{}[add] & −412,106,692,325,685,693,600,000\\
\midrule
{}[Entry 3] & −412,107,781,357,737,887,942,800\\
{}[subtract] & +4,010,606,751,731,131,028,400,000,000\\
\midrule
{}[Entry 4] & −4,011,018,859,512,488,766,287,942,800\\
{}[add] & −5,235,295,069,535,141,971,800,000,000,000\\
\midrule
{}[Entry 5] & −5,239,306,088,394,654,460,566,287,942,800\\
{}[subtract] & +1,594,640,107,286,366,384,244,000,000,000,000\\
\midrule
{}[Entry 6] & −1,599,879,413,374,761,038,704,566,287,942,800\\
{}[add] & −137,098,581,622,213,056,846,000,000,000,000,000\\
\midrule
{}[Entry 7] & −138,698,461,035,587,817,884,704,566,287,942,800\\
{}[subtract] & 2,992,154,858,314,966,282,280,000,000,000,000,000\\
\midrule
{}[Entry 8] & −3,130,853,319,350,554,100,164,704,566,287,942,800\\
\bottomrule}{}\hss}
\Pr{}{}{What is obtained in the eighth entry on the right is the term-expression for the full chord of the thousand-part whole arc.}
\Pr{\AtKey{eP072}\Mk{mP072}{155}{155}{0}{0}}{\hyperlink{oP072}{\color{Ochre}72}}{Suppose the circle’s radius is the first term of a continued proportion and the full chord of a one-part arc is the second term of the continued proportion; given the term-expression for the full chord of the ten-part whole arc and the term-expression for the full chord of the thousand-part whole arc (both found in the preceding problems), what is the term-expression for the full chord of the ten-thousand-part (the product of 10 parts and 1,000 parts) whole arc?}
\PrWith{\ENset}{}{}{Method: Set up the calculation by taking the ten-part arc as the one-part arc and the ten-thousand-part whole arc as the thousand-part whole arc; the tabular layout is set out on the left. (Jiankong notes: Take the term-expression for the full chord of the ten-part arc and skip each term up by three decimal places to serve as the term-expression for the full chord of the ten-thousand-part arc laid out horizontally as the first entry; then multiply throughout the unit-part term-expression of the fourth term by the fourth-term aggregate fractional coefficient 166,666,500 from the eighth entry of the term-expression for the full chord of the thousand-part arc, found before, to form the subtractive quantity beneath the first entry; all remaining steps are identical to the preceding.)}{60.96mm}{\TabPiece{60.96mm}{[The chord of ten thousand parts: second and fourth terms; Book 3, leaf 46 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.89mm}>{\raggedleft\arraybackslash}p{12.94mm}>{\raggedleft\arraybackslash}p{29.53mm}}{\toprule  & \TabHead{2nd term} & \TabHead{$\HFr{1}{4}$\unskip\break\ignorespaces 4th term}\\[2pt]\midrule
Entry 1 & 10,000 & −165,000\\
subtract &  & 166,666,500,000\\
\midrule
Entry 2 & 10,000 & −166,666,665,000\\
add &  & \\
\midrule
Entry 3 & 10,000 & −166,666,665,000\\
subtract &  & \\
\midrule
Entry 4 & 10,000 & −166,666,665,000\\
add &  & \\
\midrule
Entry 5 & 10,000 & −166,666,665,000\\
subtract &  & \\
\midrule
Entry 6 & 10,000 & −166,666,665,000\\
add &  & \\
\midrule
Entry 7 & 10,000 & −166,666,665,000\\
subtract &  & \\
\midrule
Entry 8 & 10,000 & −166,666,665,000\\
\bottomrule}{}}
\TabRow{\TabPiece{164.00mm}{[The chord of ten thousand parts: sixth and eighth terms; Book 3, leaf 46 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{15.79mm}>{\centering\arraybackslash}p{54.81mm}>{\centering\arraybackslash}p{70.13mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{4\cdot16^2}$\unskip\break\ignorespaces 8th term}\\[2pt]\midrule
{}[Entry 1] & +3,003,000 & −21,450,000\\
{}[subtract] & −32,999,967,000,000 & +2,778,597,221,400,000\\
\midrule
{}[Entry 2] & +32,999,970,003,000 & −2,778,597,242,850,000\\
{}[add] & 3,333,300,000,030,000,000 & −1,099,989,000,009,900,000,000\\
\midrule
{}[Entry 3] & +3,333,333,000,000,003,000 & −1,099,991,778,607,142,850,000\\
{}[subtract] &  & 31,744,920,643,142,850,000,000,000\\
\midrule
{}[Entry 4] & +3,333,333,000,000,003,000 & −31,746,020,634,921,457,142,850,000\\
\midrule
{}[Entry 5] & +3,333,333,000,000,003,000 & −31,746,020,634,921,457,142,850,000\\
\midrule
{}[Entry 6] & +3,333,333,000,000,003,000 & −31,746,020,634,921,457,142,850,000\\
\midrule
{}[Entry 7] & +3,333,333,000,000,003,000 & −31,746,020,634,921,457,142,850,000\\
\midrule
{}[Entry 8] & +3,333,333,000,000,003,000 & −31,746,020,634,921,457,142,850,000\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The chord of ten thousand parts: tenth term; Book 3, leaf 47 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{15.79mm}>{\raggedleft\arraybackslash}p{85.45mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16^3}$\unskip\break\ignorespaces 10th term}\\[2pt]\midrule
{}[Entry 1] & +60,775,000\\
{}[subtract] & −131,485,068,514,800,000\\
\midrule
{}[Entry 2] & +131,485,068,575,575,000\\
{}[add] & +165,218,347,801,486,980,000,000\\
\midrule
{}[Entry 3] & +165,218,479,286,555,555,575,000\\
{}[subtract] & −14,666,153,337,131,996,700,000,000,000\\
\midrule
{}[Entry 4] & +14,666,318,555,611,283,255,555,575,000\\
{}[add] & 176,352,028,566,840,755,557,500,000,000,000\\
\midrule
{}[Entry 5] & +176,366,694,885,396,366,840,755,555,575,000\\
\midrule
{}[Entry 6] & +176,366,694,885,396,366,840,755,555,575,000\\
\midrule
{}[Entry 7] & +176,366,694,885,396,366,840,755,555,575,000\\
\midrule
{}[Entry 8] & +176,366,694,885,396,366,840,755,555,575,000\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The chord of ten thousand parts: twelfth term; Book 3, leaf 47 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{15.79mm}>{\raggedleft\arraybackslash}p{98.86mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16^4}$\unskip\break\ignorespaces 12th term}\\[2pt]\midrule
{}[Entry 1] & −41,990,000\\
{}[subtract] & +3,916,085,403,910,680,000\\
\midrule
{}[Entry 2] & −3,916,085,403,952,670,000\\
{}[add] & −15,011,329,885,335,103,320,000,000\\
\midrule
{}[Entry 3] & −15,011,333,801,420,507,272,670,000\\
{}[subtract] & +3,170,822,351,487,937,686,540,000,000,000\\
\midrule
{}[Entry 4] & −3,170,837,362,821,739,107,047,272,670,000\\
{}[add] & −104,753,104,968,703,408,801,155,000,000,000,000\\
\midrule
{}[Entry 5] & −104,756,275,806,066,230,540,262,047,272,670,000\\
{}[subtract] & 641,228,160,191,006,696,204,726,700,000,000,000,000\\
\midrule
{}[Entry 6] & −641,332,916,466,812,762,435,266,962,047,272,670,000\\
\midrule
{}[Entry 7] & −641,332,916,466,812,762,435,266,962,047,272,670,000\\
\midrule
{}[Entry 8] & −641,332,916,466,812,762,435,266,962,047,272,670,000\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The chord of ten thousand parts: fourteenth term; Book 3, leaf 48 front]}{\TabType{\ENset}{7.4}{9.5}{7.2}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.12mm}>{\centering\arraybackslash}p{144.31mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16^5}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
{}[Entry 1] & −22,610,000\\
{}[subtract] & −78,221,403,298,518,480,000\\
\midrule
{}[Entry 2] & +78,221,403,298,495,870,000\\
{}[add] & +925,732,277,259,651,673,812,000,000\\
\midrule
{}[Entry 3] & +925,732,355,481,054,972,307,870,000\\
{}[subtract] & −427,037,319,947,939,774,313,240,000,000,000\\
\midrule
{}[Entry 4] & +427,038,245,680,295,255,368,212,307,870,000\\
{}[add] & −29,561,326,222,168,101,963,685,941,000,000,000,000 [+29,561,326,222,168,101,963,685,941,000,000,000,000]\\
\midrule
{}[Entry 5] & +29,561,753,260,413,782,258,941,309,212,307,870,000\\
{}[subtract] & −465,531,644,298,670,861,444,631,584,200,000,000,000,000\\
\midrule
{}[Entry 6] & +465,561,206,051,931,275,226,890,525,509,212,307,870,000\\
{}[add] & 1,643,975,824,573,393,806,139,707,507,870,000,000,000,000,000\\
\midrule
{}[Entry 7] & +1,644,441,385,779,445,737,414,934,398,395,509,212,307,870,000\\
\midrule
{}[Entry 8] & +1,644,441,385,779,445,737,414,934,398,395,509,212,307,870,000\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[The chord of ten thousand parts: sixteenth term; Book 3, leaf 48 back]}{\TabType{\ENset}{7.4}{9.5}{7.2}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.10mm}>{\centering\arraybackslash}p{150.80mm}}{\toprule  & \TabHead{$\HFr{1}{4\cdot16^6}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
{}[Entry 1] & −29,716,000\\
{}[subtract] & +1,089,139,877,147,033,712,000\\
\midrule
{}[Entry 2] & −1,089,139,877,147,063,428,000\\
{}[add] & −41,251,504,918,530,227,256,936,000,000\\
\midrule
{}[Entry 3] & −41,251,506,007,670,104,403,999,428,000\\
{}[subtract] & +40,245,418,553,694,763,629,103,884,000,000,000\\
\midrule
{}[Entry 4] & −40,245,459,805,200,771,299,208,287,999,428,000\\
{}[add] & −5,279,095,576,760,789,508,579,486,918,000,000,000,000\\
\midrule
{}[Entry 5] & −5,279,135,822,220,594,709,350,786,126,287,999,428,000\\
{}[subtract] & −162,098,118,544,797,193,955,020,717,618,440,000,000,000,000 [+162,098,118,544,797,193,955,020,717,618,440,000,000,000,000]\\
\midrule
{}[Entry 6] & −162,103,397,680,619,414,549,730,068,404,566,287,999,428,000\\
{}[add] & −1,410,531,257,483,971,885,667,869,041,752,460,000,000,000,000,000\\
\midrule
{}[Entry 7] & −1,410,693,360,881,652,505,082,418,771,820,864,566,287,999,428,000\\
{}[subtract] & 3,130,853,319,350,554,100,164,704,566,287,942,800,000,000,000,000,000\\
\midrule
{}[Entry 8] & −3,132,264,012,711,435,752,669,786,985,059,763,664,566,287,999,428,000\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP073}\Mk{mP073}{156}{156}{0}{0}}{\hyperlink{oP073}{\color{Ochre}73}}{What is obtained in the eighth entry on the right is the term-expression for the full chord of the ten-thousand-part whole arc.}
\HeadC{s21}{From the chords of many parts to the arc}{Passages 74–80}{From the chords of many parts to the arc}{}{弧背求通弦率數法解}
\OrigHead{\SA{弧背求通弦率數法解}}
\Guide{What becomes of the numbers when the parts grow smaller and smaller? In the chords of 100, 1,000, and 10,000 parts the same divisors 24, 80, 168 appear, with an ever smaller remainder. So the series for the chord is found.}
\Pr{\AtKey{eP074}\Mk{mP074}{157}{158}{0}{0}}{\hyperlink{oP074}{\color{Ochre}74}}{\textbf{Explanation of the method for finding the full-chord term-expressions from the arc length.} An arc is a circular line; a chord is a straight line. The two are not of the same kind. Because they are not of the same kind, even if one subdivides them to infinity, one cannot make them identical. Can they then never be found from one another? Not so. Although an arc and a chord cannot be made identical, if one subdivides them to infinity, the very reason why they cannot be made identical becomes manifest. Once one grasps the reason why they cannot be made identical, one can follow that structural principle to establish a method, and in that sense it is not so that they cannot be unified. Why, then, could they not be found from one another? Now, by taking the term-expressions for the full chord of the hundred-part, thousand-part, and ten-thousand-part arcs and comparing them proportionally against one another, we obtain the term-expressions for finding the full chord from the arc length. Not only is the method wholly certain and free of doubt, but its numbers, when compared with those for finding the term-expressions for the full chord of the arcs of so many parts, turn out instead to be all the simpler and easier.}
\Pr{}{}{In this one sees how the intrinsic spontaneous transformations of mathematical pattern truly surpass what human ingenuity alone could fathom. The method is set forth in full detail below.}
\Pr{}{}{Method: Take the aggregate second-term numbers of the hundred-part, thousand-part, and ten-thousand-part arcs as the second term (for the hundred-part arc taking 100 as the second term, and for the thousand-part and ten-thousand-part arcs taking 1,000 and 10,000 respectively as the second term) in order to find the fractional coefficients of the respective terms.}
\Pr{}{}{To find the fractional coefficient of the fourth term: Take the aggregate second-term number of the hundred-part arc, 100, and square it to get 10,000 as the third-term number (in a continued proportion, squaring the second term and dividing by the first term gives the third term; here the second term is 100 while the first term remains 1, and dividing a dividend by 1 leaves the original number unchanged, so squaring the second term directly gives the third-term number; the fourth term follows the same principle); multiply by it once more to get 1,000,000 as the fourth-term number, which serves as the dividend. Set out the fourth-term fractional coefficient of the hundred-part arc (166,650 fourths of the fourth term) and divide it by 4 (obtaining 41,662 with fractional tail .5) to get the fourth-term number to be subtracted, which serves as the divisor. Dividing the dividend by the divisor yields 24 (with decimal remainder .0024, inexact).}
\Pr{}{}{Thus the whole fourth term is slightly more than 24 times the fourth term to be subtracted, and the fourth term to be subtracted is slightly short of \Fr{1}{24} of the whole fourth term. Next, take the aggregate second-term number of the thousand-part arc, 1,000, and square it to get 1,000,000 as the third-term number; multiply by it once more to get 1,000,000,000 as the fourth-term number, which serves as the dividend. Set out the fourth-term fractional coefficient of the thousand-part arc (166,666,500 fourths of the fourth term) and divide it by 4 (obtaining 41,666,625.00) to get the fourth-term number to be subtracted, which serves as the divisor. Dividing the dividend by the divisor yields 24 parts (with decimal remainder .000024, inexact).}
\Pr{}{}{Thus the whole fourth term is again slightly more than 24 times the fourth term to be subtracted, and the fourth term to be subtracted is again slightly short of \Fr{1}{24} of the whole fourth term, save only that the discrepancy of excess or shortfall is far tinier than for the hundred-part arc. Next, take the aggregate second-term number of the ten-thousand-part arc, 10,000, and square it to get 100,000,000 as the third term; multiply by it once more to get 1,000,000,000,000 as the fourth-term number, which serves as the dividend. Set out the fourth-term fractional coefficient of the ten-thousand-part arc (166,666,665,000) and divide by 4 (obtaining 41,666,666,250) to get the fourth-term fractional value to be subtracted, which serves as the divisor. Dividing the dividend by the divisor yields 24 parts (with decimal remainder .00000024, inexact).}
\Pr{}{}{Thus the whole fourth term is still slightly more than 24 times the fourth term to be subtracted, and the fourth term to be subtracted is still slightly short of \Fr{1}{24} of the whole fourth term, yet the discrepancy is tinier still than for the thousand-part arc.}
\Pr{\AtKey{eP075}\Mk{mP075}{159}{160}{0}{0}}{\hyperlink{oP075}{\color{Ochre}75}}{Now the number of 24 parts never changes, whereas the discrepancy of the fractional remainder grows ever tinier the closer the chords approach the arc. If, therefore, one takes the arc length itself directly as the second term, that fractional remainder necessarily vanishes completely, leaving the exact integer 24 parts.}
\PrWith{\ENset}{}{}{Accordingly, we establish the fourth term to be subtracted in finding the full chord from the arc length as \Fr{1}{24}.}{56.00mm}{\TabPiece{56.00mm}{[The chord from the arc, as far as the fourth term; Book 3, leaf 50 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{12.94mm}>{\raggedleft\arraybackslash}p{12.23mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces 4th term}\\[2pt]\midrule
1 & −1\\
\bottomrule}{}}
\Pr{}{}{Indeed, that the fractional remainder is never used up however often one calculates is precisely why a curved line and a straight line cannot be made one; and dropping the fractional remainder and using the whole number of parts is how, out of the very reason they cannot be made identical, we grasp the principle by which they can be unified. Next, to find the fractional coefficient of the sixth term: Multiply the fourth-term number of the hundred-part arc (41,662 with fractional tail .5, obtained earlier by dividing the fourth-term fractional coefficient by 4) by the third term, 10,000, to obtain the sixth-term number (416,625,000), which serves as the dividend. Set out the sixth-term aggregate fractional coefficient of the hundred-part arc (333,000,030), divide it by the first denominator, 4, and divide it again by the second denominator, 16, obtaining the number (5,203,125, discarding the remaining fractional tail) as the sixth-term number to be added, which serves as the divisor. Dividing the dividend by the divisor yields 80 parts (with decimal remainder .07, inexact).}
\Pr{}{}{By a swifter shortcut: Set out the original fourth-term aggregate fractional coefficient (166,650) and multiply it by the third term, 10,000, to obtain the sixth-term fractional value (1,666,500,000) as the dividend; set out the sixth-term aggregate fractional coefficient and divide it only by the second denominator, 16, obtaining the number (20,812,501, discarding the remaining fractional tail) as the sixth-term fractional value to be added (sharing the same first denominator with the fourth term), which serves as the divisor; dividing the dividend by the divisor yields the exact same result as before (because the first denominator, 4, is common to both terms, saving one division in both divisor and dividend leaves the quotient unchanged; all subsequent steps use this shortcut, and where denominators are shared two or three times, or four or five times, all follow this pattern).}
\Pr{}{}{Thus the sixth-term fractional value derived from the subtractive fourth-term fractional value is slightly more than 80 times the additive sixth-term fractional value, while the additive sixth-term fractional value is slightly short of \Fr{1}{80} of the sixth-term fractional value derived from the subtractive fourth-term fractional value (and similarly hereafter). Next, set out the fourth-term aggregate fractional coefficient of the thousand-part arc (166,666,500) and multiply it by the third term, 1,000,000, to obtain the sixth-term fractional value (1,666,665 with 8 empty places) as the dividend; set out the sixth-term aggregate fractional coefficient (33,333,000,000,300) and divide it by the second denominator, 16, obtaining the number (2,083,312,500,018) as the additive sixth-term fractional value (sharing the same first denominator with the preceding term, and similarly hereafter) for the divisor; dividing the dividend by the divisor yields 80 parts (with decimal remainder .0007, inexact).}
\Pr{}{}{Next, set out the fourth-term aggregate fractional coefficient of the ten-thousand-part arc (166,666,665,000) and multiply it by the third term, 100,000,000, to obtain the sixth-term fractional value (166,666,665 with 11 empty places) as the dividend; set out the sixth-term aggregate fractional coefficient (3,333,333,000,000,003,000) and divide it by the second denominator, 16, obtaining the number (208,333,312,500,000,187) as the additive sixth-term fractional value for the divisor; dividing the dividend by the divisor yields 80 parts (with decimal remainder .000007, inexact).}
\Pr{\AtKey{eP076}\Mk{mP076}{161}{163}{0}{0}}{\hyperlink{oP076}{\color{Ochre}76}}{Thus the number of 80 parts does not change, while the discrepancy of the fractional remainder grows ever tinier the further one pushes the subdivision.}
\PrWith{\ENset}{}{}{Accordingly, we establish the sixth term to be added in finding the full chord from the arc length as \Fr{1}{24}, and \Fr{1}{80} of that: $\tfrac{1}{24\cdot 80}$ (the sixth-term fractional value derived from the fourth-term fractional value is already \Fr{1}{24}, and taking the additive fractional value from that sixth-term fractional value is a further \Fr{1}{80} of it; hence the sixth term to be added is \Fr{1}{24}, and \Fr{1}{80} of that: $\tfrac{1}{24\cdot 80}$ of the whole sixth term).}{56.00mm}{\TabPiece{56.00mm}{[As far as the sixth term; Book 3, leaf 52 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{12.94mm}>{\raggedleft\arraybackslash}p{12.23mm}>{\raggedleft\arraybackslash}p{12.23mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces 6th term}\\[2pt]\midrule
1 & −1 & +1\\
\bottomrule}{}}
\Pr{}{}{To find the fractional coefficient of the eighth term: Set out the sixth-term aggregate fractional coefficient of the hundred-part arc (see above) and multiply it by the third term, 10,000, to obtain the eighth-term fractional value (333,000,030, truncating the last 4 places to simplify calculation) as the dividend; set out the eighth-term aggregate fractional coefficient (3,163,502 [31,635,002], truncating the last 4 places) and divide it by the third denominator (the first and second denominators being common to both terms), 16, obtaining the number (1,977,188) as the subtractive eighth-term fractional value for the divisor; dividing the dividend by the divisor yields 168 parts (with decimal remainder .42, inexact).}
\Pr{}{}{Next, set out the sixth-term aggregate fractional coefficient of the thousand-part arc and multiply it by the third term, 1,000,000, to obtain the eighth-term fractional value (33,333,000,000,300, truncating the last 6 places) as the dividend; set out the eighth-term aggregate fractional coefficient (3,174,492,064,314, truncating the last 6 places) and divide it by the third denominator, 16, obtaining the number (198,405,754,019) as the subtractive eighth-term fractional value for the divisor; dividing the dividend by the divisor yields 168 parts (with decimal remainder .0042, inexact). Next, set out the sixth-term aggregate fractional coefficient of the ten-thousand-part arc and multiply it by the third term, 100,000,000, to obtain the eighth-term fractional value (333,333,300,000,000, truncating the last 12 places) as the dividend; set out the eighth-term aggregate fractional coefficient (31,746,020,634,921, truncating the last 12 places) and divide it by the third denominator, 16, obtaining the number (1,984,126,289,682) as the subtractive eighth-term fractional value for the divisor; dividing the dividend by the divisor yields 168 parts (with decimal remainder .000042, inexact).}
\Pr{}{}{Thus the number of 168 parts does not change, while the discrepancy of the fractional remainder grows ever tinier the further one pushes the subdivision.}
\PrWith{\ENset}{}{}{Accordingly, we establish the eighth term to be subtracted in finding the full chord from the arc length as \Fr{1}{24}, \Fr{1}{80} of that, and \Fr{1}{168} of that: $\tfrac{1}{24\cdot 80\cdot 168}$ (the eighth-term fractional value derived from the sixth-term fractional value is \Fr{1}{24}, and \Fr{1}{80} of that: $\tfrac{1}{24\cdot 80}$, and taking the subtractive fractional value from that eighth-term fractional value is a further \Fr{1}{168} of it; hence the subtractive eighth-term fractional value is \Fr{1}{24}, \Fr{1}{80} of that, and \Fr{1}{168} of that: $\tfrac{1}{24\cdot 80\cdot 168}$ of the whole eighth term; subsequent terms follow this pattern).}{63.42mm}{\TabPiece{63.42mm}{[As far as the eighth term; Book 3, leaf 53 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{12.94mm}>{\raggedleft\arraybackslash}p{12.23mm}>{\raggedleft\arraybackslash}p{12.23mm}>{\raggedleft\arraybackslash}p{17.61mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces 8th term}\\[2pt]\midrule
1 & −1 & +1 & −1\\
\bottomrule}{}}
\Pr{}{}{To find the fractional coefficient of the tenth term: Set out the eighth-term aggregate fractional coefficient of the hundred-part arc and multiply it by the third term, 10,000, to obtain the tenth-term fractional value (316,350,028,500, truncating the last 4 places) as the dividend; set out the tenth-term aggregate fractional coefficient (17,488,884,075, truncating the last 4 places) and divide it by the fourth denominator, 16, obtaining the number (1,093,055,254) as the additive tenth-term fractional value for the divisor; dividing the dividend by the divisor yields 289 parts (with decimal remainder .41, inexact; from the tenth term onward, the discrepancy of the fractional remainder in the hundred-part arc already reaches the units place, whereas in the thousand-part arc all discrepancies remain below the units place).}
\Pr{\AtKey{eP077}\Mk{mP077}{164}{164}{0}{0}}{\hyperlink{oP077}{\color{Ochre}77}}{Next, set out the eighth-term aggregate fractional coefficient of the thousand-part arc and multiply it by the third term, 1,000,000, to obtain the tenth-term fractional value (317,449,206,431, truncating the last 13 places) as the dividend; set out the tenth-term aggregate fractional coefficient (17,635,202,856, truncating the last 13 places) and divide it by the fourth denominator, 16, obtaining the number (1,102,200,178) as the additive tenth-term fractional value for the divisor; dividing the dividend by the divisor yields 288 parts (with decimal remainder .014, inexact). Next, set out the eighth-term aggregate fractional coefficient of the ten-thousand-part arc and multiply it by the third term, 100,000,000, to obtain the tenth-term fractional value (31,746,020,634,921, truncating the last 20 places) as the dividend; set out the tenth-term aggregate fractional coefficient (1,763,666,948,853, truncating the last 20 places) and divide it by the fourth denominator, 16, obtaining the number (110,229,184,303) as the additive tenth-term fractional value for the divisor; dividing the dividend by the divisor yields 288 parts (with decimal remainder .00014, inexact).}
\Pr{}{}{Thus the number of 288 parts does not change, while the discrepancy of the fractional remainder grows ever tinier the further one pushes the subdivision.}
\PrWith{\ENset}{}{}{Accordingly, we establish the tenth term to be added in finding the full chord from the arc length as \Fr{1}{24}, \Fr{1}{80} of that, \Fr{1}{168} of that, and \Fr{1}{288} of that: $\tfrac{1}{24\cdot 80\cdot 168\cdot 288}$.}{83.82mm}{\TabPiece{83.82mm}{[As far as the tenth term; Book 3, leaf 54 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{12.94mm}>{\raggedleft\arraybackslash}p{12.23mm}>{\raggedleft\arraybackslash}p{12.23mm}>{\raggedleft\arraybackslash}p{17.61mm}>{\raggedleft\arraybackslash}p{17.61mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term}\\[2pt]\midrule
1 & −1 & +1 & −1 & +1\\
\bottomrule}{}}
\Pr{}{}{To find the fractional coefficient of the twelfth term: Set out the tenth-term aggregate fractional coefficient of the hundred-part arc and multiply it by the third term, 10,000, to obtain the twelfth-term fractional value (17,488,884,075, truncating the last 8 places) as the dividend; set out the twelfth-term aggregate fractional coefficient (630,808,149, truncating the last 8 places) and divide it by the fifth denominator, 16, obtaining the number (39,425,509) as the subtractive twelfth-term fractional value for the divisor; dividing the dividend by the divisor yields 443 parts (with decimal remainder .59, inexact).}
\Pr{}{}{Next, set out the tenth-term aggregate fractional coefficient of the thousand-part arc and multiply it by the third term, 1,000,000, to obtain the twelfth-term fractional value (17,635,202,856,684, truncating the last 16 places) as the dividend; set out the twelfth-term aggregate fractional coefficient (641,228,160,191, truncating the last 16 places) and divide it by the fifth denominator, 16, obtaining the number (40,076,760,011) as the subtractive twelfth-term fractional value for the divisor; dividing the dividend by the divisor yields 440 parts (with decimal remainder .035, inexact). Next, set out the tenth-term aggregate fractional coefficient of the ten-thousand-part arc and multiply it by the third term, 100,000,000, to obtain the number (1,763,666,948,853,963, truncating the last 25 places) as the dividend; set out the twelfth-term aggregate fractional coefficient (64,133,291,646,681, truncating the last 25 places) and divide by the fifth denominator, 16, obtaining the number (4,008,330,727,917) as the subtractive twelfth-term fractional value for the divisor; dividing the dividend by the divisor yields 440 parts (with decimal remainder .00035, inexact).}
\Pr{\AtKey{eP078}\Mk{mP078}{165}{165}{0}{0}}{\hyperlink{oP078}{\color{Ochre}78}}{Thus the number of 440 parts does not change, while the discrepancy of the fractional remainder grows ever tinier the further one pushes the subdivision. Accordingly, we establish the twelfth term to be subtracted in finding the full chord from the arc length as \Fr{1}{24}, \Fr{1}{80} of that, \Fr{1}{168} of that, \Fr{1}{288} of that, and \Fr{1}{440} of that: $\tfrac{1}{24\cdot 80\cdot 168\cdot 288\cdot 440}$.}
\TabRow{\TabPiece{164.00mm}{[As far as the twelfth term; Book 3, leaf 55 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{21.94mm}>{\raggedleft\arraybackslash}p{21.23mm}>{\raggedleft\arraybackslash}p{21.23mm}>{\raggedleft\arraybackslash}p{26.61mm}>{\raggedleft\arraybackslash}p{26.61mm}>{\raggedleft\arraybackslash}p{26.61mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term}\\[2pt]\midrule
1 & −1 & +1 & −1 & +1 & −1\\
\bottomrule}{}\hss}
\Pr{}{}{To find the fractional coefficient of the fourteenth term: Set out the twelfth-term aggregate fractional coefficient of the hundred-part arc and multiply it by the third term, 10,000, to obtain the fourteenth-term fractional value (6,308,081,496,204, truncating the last 8 places) as the dividend; set out the fourteenth-term aggregate fractional coefficient (159,788,556,669, truncating the last 8 places) and divide it by the sixth denominator, 16, obtaining the number (9,986,784,791) as the additive fourteenth-term fractional value for the divisor; dividing the dividend by the divisor yields 631 parts (with decimal remainder .64, inexact).}
\Pr{}{}{Next, set out the twelfth-term aggregate coefficient of the thousand-part arc and multiply it by the third term, 1,000,000, to obtain the fourteenth-term fractional value (64,122,816,019,100, truncating the last 20 places) as the dividend; set out the fourteenth-term aggregate fractional coefficient (1,643,975,824,573, truncating the last 20 places) and divide it by the sixth denominator, 16, obtaining the number (102,748,489,035) as the additive fourteenth-term fractional value for the divisor; dividing the dividend by the divisor yields 624 parts (with decimal remainder .075, inexact). Next, set out the twelfth-term aggregate fractional coefficient of the ten-thousand-part arc and multiply it by the third term, 100,000,000, to obtain the number (64,133,291,646,681,276, truncating the last 30 places) as the dividend; set out the fourteenth-term aggregate fractional coefficient (1,644,441,385,779,445, truncating the last 30 places) and divide it by the sixth denominator, 16, obtaining the number (102,777,586,611,215) as the additive fourteenth-term fractional value for the divisor; dividing the dividend by the divisor yields 624 parts (with decimal remainder .00075, inexact).}
\Pr{}{}{Thus the number of 624 parts does not change, while the discrepancy of the fractional remainder grows ever tinier the further one pushes the subdivision.}
\Pr{}{}{Accordingly, we establish the fourteenth term to be added in finding the full chord from the arc length as \Fr{1}{24}, \Fr{1}{80} of that, \Fr{1}{168} of that, \Fr{1}{288} of that, \Fr{1}{440} of that, and \Fr{1}{624} of that: $\tfrac{1}{24\cdot 80\cdot 168\cdot 288\cdot 440\cdot 624}$.}
\TabRow{\TabPiece{164.00mm}{[As far as the fourteenth term; Book 3, leaf 56 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{17.73mm}>{\raggedleft\arraybackslash}p{17.02mm}>{\raggedleft\arraybackslash}p{17.02mm}>{\raggedleft\arraybackslash}p{22.39mm}>{\raggedleft\arraybackslash}p{22.39mm}>{\raggedleft\arraybackslash}p{22.39mm}>{\raggedleft\arraybackslash}p{28.27mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
1 & −1 & +1 & −1 & +1 & −1 & +1\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP079}\Mk{mP079}{166}{167}{0}{0}}{\hyperlink{oP079}{\color{Ochre}79}}{To find the fractional coefficient of the sixteenth term: Set out the fourteenth-term aggregate fractional coefficient of the hundred-part arc and multiply it by the third term, 10,000, to obtain the sixteenth-term fractional value (15,978,855,666,924, truncating the last 10 places) as the dividend; set out the sixteenth-term aggregate fractional coefficient (299,215,485,831, truncating the last 10 places) and divide it by the seventh denominator, 16, obtaining the number (18,700,967,864) as the subtractive sixteenth-term fractional value for the divisor; dividing the dividend by the divisor yields 854 parts (with decimal remainder .44, inexact).}
\Pr{}{}{Next, set out the fourteenth-term aggregate coefficient of the thousand-part arc and multiply it by the third term, 1,000,000, to obtain the sixteenth-term fractional value (16,439,758,245,733, truncating the last 25 places) as the dividend; set out the sixteenth-term aggregate fractional coefficient (313,085,331,935, truncating the last 25 places) and divide it by the seventh denominator, 16, obtaining the number (19,567,833,245) as the subtractive sixteenth-term fractional value for the divisor; dividing the dividend by the divisor yields 840 parts (with decimal remainder .14, inexact). Next, set out the fourteenth-term aggregate fractional coefficient of the ten-thousand-part arc and multiply it by the third term, 100,000,000, to obtain the sixteenth-term fractional value (1,644,441,385,779,445, truncating the last 38 places) as the dividend; set out the sixteenth-term aggregate fractional coefficient (31,322,640,127,114, truncating the last 38 places) and divide it by the seventh denominator, 16, obtaining the number (1,957,665,007,944) as the subtractive sixteenth-term fractional value for the divisor; dividing the dividend by the divisor yields 840 parts (with decimal remainder .0014, inexact).}
\Pr{}{}{Thus the number of 840 parts does not change, while the discrepancy of the fractional remainder grows ever tinier the further one pushes the subdivision.}
\Pr{}{}{Accordingly, we establish the sixteenth term to be subtracted in finding the full chord from the arc length as \Fr{1}{24}, \Fr{1}{80} of that, \Fr{1}{168} of that, \Fr{1}{288} of that, \Fr{1}{440} of that, \Fr{1}{624} of that, and \Fr{1}{840} of that: $\tfrac{1}{24\cdot 80\cdot 168\cdot 288\cdot 440\cdot 624\cdot 840}$.}
\TabRow{\TabPiece{164.00mm}{[The chord from the arc, as far as the sixteenth term; Book 3, leaf 57 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{13.84mm}>{\raggedleft\arraybackslash}p{13.13mm}>{\raggedleft\arraybackslash}p{13.13mm}>{\raggedleft\arraybackslash}p{18.51mm}>{\raggedleft\arraybackslash}p{18.51mm}>{\raggedleft\arraybackslash}p{18.51mm}>{\raggedleft\arraybackslash}p{24.39mm}>{\raggedleft\arraybackslash}p{24.39mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 840$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
1 & −1 & +1 & −1 & +1 & −1 & +1 & −1\\
\bottomrule}{}\hss}
\Pr{}{}{Once the fractional coefficients of all the terms have been determined, given the circle’s radius and the arc length, finding the full chord is effortless indeed. Yet if one first computed the full magnitude of each continued-proportion term and then divided by all the cumulative denominators, which from the sixth term onward accumulate one upon another, the calculation would become unbearably cumbersome. Now observe that each term’s fractional value is already the full magnitude of that term divided by its preceding denominators; therefore, if one uses that fractional value itself to compute the next term, one need only divide by the single newly adjoined denominator in order to obtain the next term’s fractional value, making the layout of the calculation exceedingly economical and convenient.}
\Pr{\AtKey{eP080}\Mk{mP080}{168}{169}{0}{0}}{\hyperlink{oP080}{\color{Ochre}80}}{We therefore formulate the rule for finding the full chord given the circle’s radius and the arc length: Take the radius as the first term of a continued proportion and the arc length as the second term of the continued proportion; find the fourth term and take \Fr{1}{24} of it as the fractional value to be subtracted; next, from that subtractive fourth-term fractional value find the sixth-term fractional value and take \Fr{1}{80} of it as the fractional value to be added; next, from that additive sixth-term fractional value find the eighth-term fractional value and take \Fr{1}{168} of it as the fractional value to be subtracted; next, from that subtractive eighth-term fractional value find the tenth-term fractional value and take \Fr{1}{288} of it as the fractional value to be added; next, from that additive tenth-term fractional value find the twelfth-term fractional value and take \Fr{1}{440} of it as the fractional value to be subtracted; next, from that subtractive twelfth-term fractional value find the fourteenth-term fractional value and take \Fr{1}{624} of it as the fractional value to be added; next, from that additive fourteenth-term fractional value find the sixteenth-term fractional value and take \Fr{1}{840} of it as the fractional value to be subtracted (note: for a circle radius of 10,000,000, in finding the full chord from the arc length going up to the eighth term is already sufficient for practical use; however, finding the arc length from the full chord requires going up to the sixteenth term, and because finding the arc length from the full chord is derived by inverting the coefficients for finding the full chord from the arc length, finding the full chord from the arc length is likewise carried out here up to the sixteenth term). Thereupon, add all the quantities to be added together with the arc length, add all the quantities to be subtracted together, and subtract the two totals from one another: one obtains directly the full chord.}
\Pr{}{}{Furthermore, as the successive denominators increase they grow rather large, so we resolve them further into smaller factors in natural consecutive order for convenient use. If we divide every denominator by 4, then 24 gives 6, 80 gives 20, 168 gives 42, 288 gives 72, 440 gives 110, 624 gives 156, and 840 gives 210. Now 6 is the product of 2 and 3; 20 is the product of 4 and 5; 42 is the product of 6 and 7; 72 is the product of 8 and 9; 110 is the product of 10 and 11; 156 is the product of 12 and 13; and 210 is the product of 14 and 15. Thus division by 4 is common to every term, while for the fourth term one adjoins division by 2 and division by 3 (dividing successively three times by three numbers is identical to multiplying the three numbers together and dividing once), for the sixth term one adjoins division by 4 and division by 5, for the eighth term one adjoins division by 6 and division by 7, for the tenth term one adjoins division by 8 and division by 9, for the twelfth term one adjoins division by 10 and division by 11, for the fourteenth term one adjoins division by 12 and division by 13, and for the sixteenth term one adjoins division by 14 and division by 15, advancing successively by 1 at each step to form the divisors. Nothing could surpass this in clarity or ease of memorization.}
\Pr{}{}{Moreover, extending by analogy from this, adjoining division by 16 and division by 17 for the eighteenth term, division by 18 and division by 19 for the twentieth term, and so on to infinity can all be known and established immediately.}
\HeadC{s22}{The series turned around: the arc from the chord}{Passages 81–89a}{The series turned around: the arc from the chord}{}{通弦求弧背法解}
\OrigHead{\SA{通弦求弧背法解}}
\Guide{The series is inverted term by term, with Cen Jiankong’s hints for the fractions. Out of large numerators come the squares of the odd numbers.}
\Pr{\AtKey{eP081}\Mk{mP081}{170}{173}{0}{0}}{\hyperlink{oP081}{\color{Ochre}81}}{\textbf{Explanation of the method for finding the arc length from the full chord.} Once the term-expressions for finding the full chord from the arc length have been established, by inverting those term-expressions one can directly obtain the term-expressions for finding the arc length from the full chord.}
\Pr{}{}{Method: Take the circle’s radius as the first term of a continued proportion and the aggregate term-expression for finding the full chord from the arc length as the second term of the continued proportion; find the fourth, sixth, and higher term-expressions, and successively add back the missing term-expressions that were subtracted inside the aggregate term-expression for finding the full chord from the arc length (detailed below) until one gets a single whole second term, and there one stops. Simultaneously, borrow one root separately to represent the full chord as a counterpart second term of the continued proportion, match it step by step against the preceding operations to find the corresponding terms, and add them successively up to the sixteenth term and stop: the resulting aggregate term-expression on the left is the term-expression series for finding the arc length from the full chord.}
\Pr{}{}{For just as the full-chord term-expressions were obtained from the arc length, so too the arc-length term-expressions are determined in turn from the full-chord term-expressions: a marvel of cyclical mutual generation quite like the principle of the first two methods for finding the term-expression for the full chord of the two-part arc. The rules for finding the successive terms and adding them step by step are all identical to those used earlier; we set out the calculation layouts below, while explaining in detail for reference those points where the internal fractions differ from before.}
\TabRow{\TabPiece{164.00mm}{[The third term from the second; Book 3, leaf 60 front]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedleft\arraybackslash}p{14.15mm}>{\raggedleft\arraybackslash}p{13.99mm}>{\raggedleft\arraybackslash}p{13.99mm}>{\raggedleft\arraybackslash}p{18.06mm}>{\raggedleft\arraybackslash}p{18.06mm}>{\raggedleft\arraybackslash}p{18.06mm}>{\raggedleft\arraybackslash}p{23.66mm}>{\centering\arraybackslash}p{4.67mm}>{\raggedleft\arraybackslash}p{20.97mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term} &  & \TabHead{c. 2nd term}\\[2pt]\midrule
1 & −1 & +1 & −1 & +1 & −1 & +1 &  & 1\\
1 & −1 & +1 & −1 & +1 & −1 & +1 &  & 1\\
\midrule
1 & −1 & +1 & −1 & +1 & −1 & +1 & = & c. 3rd term: 1\\
 & −1 & +3\,\Fr{1}{3} & −7 & +12 & −18\,\Fr{1}{3} & +26 &  & \\
 &  & +1 & −7 & +25\,\Fr{1}{5} & −66 & +143 &  & \\
 &  &  & −1 & +12 & −66 & +245\,\Fr{1}{7} &  & \\
 &  &  &  & +1 & −18\,\Fr{1}{3} & +143 &  & \\
 &  &  &  &  & −1 & +26 &  & \\
 &  &  &  &  &  & +1 &  & \\
\midrule
3rd term & 5th term & 7th term & 9th term & 11th term & 13th term & 15th term & = & c. 3rd term\\
1 & −2 & +5\,\Fr{1}{3} & −16 & +51\,\Fr{1}{5} & −170\,\Fr{2}{3} & +585\,\Fr{1}{7} &  & 1\\
\bottomrule}{c. = counterpart}\hss}
\Pr{}{}{Above is the layout for finding the third term from the second term. Multiplying together the whole values or fractional values of the respective terms yields the corresponding fractional values of the terms sought, by the exact same principle as before; earlier, however, the denominators were all the same, whereas here the various denominators differ widely in size, so the results often have fractions that do not come out even. We briefly cite several examples to make this clear. For instance, squaring \Fr{1}{24} of the fourth term and dividing by the first term yields $\tfrac{1}{24^{2}}$ of the seventh term. Now the original denominators above the seventh term are 24 parts and then 80 parts: leaving aside the first denominator, 24, which is common to both, if we compare the second denominator, 24, against 80, the ratio is 1 to 3 and \Fr{1}{3}; hence the converted fractional numerator for the seventh term is 3 and \Fr{1}{3} parts.}
\Pr{}{}{Again, for instance, squaring $\tfrac{1}{24\cdot 80}$ of the sixth term and dividing by the first term yields $\tfrac{1}{24\cdot 80\cdot 24\cdot 80}$ of the eleventh term. Now in the standard denominator assigned above the eleventh term, the first and second factors are identical to these, while the third factor is 168 parts and the fourth factor is 288 parts; comparing 24·80 against 168·288 (take the product of 24 and 80 as the first term of proportion, the product of 168 and 288 as the second term, and 1 part as the third term; multiply and divide to find the fourth term), the ratio is 1 to 25 and \Fr{1}{5}; hence the converted fractional numerator for the eleventh term is 25 and \Fr{1}{5} parts.}
\Pr{\AtKey{eP082}}{\hyperlink{oP082}{\color{Ochre}82}}{Again, for instance, multiplying $\tfrac{1}{24\cdot 80\cdot 168}$ of the eighth term by $\tfrac{1}{24\cdot 80}$ of the sixth term and dividing by the first term yields $\tfrac{1}{24\cdot 80\cdot 168\cdot 24\cdot 80}$ of the thirteenth term. Now in the standard denominator assigned above the thirteenth term, the first, second, and third factors are identical to these, while the fourth factor is 288 parts and the fifth factor is 440 parts; comparing 24·80 against 288·440 (as above), the ratio is 1 to 66; hence the converted fractional numerator for the thirteenth term is 66. Again, for instance, squaring 1 unit-part of the eighth term and dividing by the first term yields $\tfrac{1}{24\cdot 80\cdot 168\cdot 24\cdot 80\cdot 168}$ of the fifteenth term.}
\Pr{}{}{Now in the standard denominator assigned above the fifteenth term, the first three factors are identical to these, while the fourth factor is 288 parts, the fifth factor is 440 parts, and the sixth factor is 624 parts; comparing 24·80·168 against 288·440·624 (multiply together the three numbers 24, 80, and 168 as the first term of proportion, multiply together the three numbers 288, 440, and 624 as the second term, and take 1 part as the third term; multiply and divide to find the fourth term), the ratio is 1 to 245 and \Fr{1}{7}; hence the converted fractional numerator for the fifteenth term is 245 and \Fr{1}{7} parts. All remaining products are deduced in this same way.}
\Pr{\AtKey{eP083}\Mk{mP083}{174}{174}{0}{0}}{\hyperlink{oP083}{\color{Ochre}83}}{(Jiankong notes: Squaring the second term and dividing by the first term gives the third term. The procedure sets out the second term in duplicate in upper and lower positions, laying out the terms horizontally across seven columns from left to right with upper and lower columns aligned, and multiplies the upper position throughout column by column in order; the resulting numerical products and their corresponding continued-proportion term indices likewise step down in order, and once all multiplications are finished, adding together the partial products under each term gives the respective term-expressions of the third term sought. The algorithm is identical to that used earlier, save only that here each term carries denominators whose magnitudes differ widely. Let us spell out the denominators lodged in each column so that the rules for finding all the terms may be brought under a single uniform pattern.}
\Pr{}{}{Under the basic rule, 24 parts serves as the divisor for the second column, starting from the second because the first column is always 1 and has no denominator, while 80 parts, 168 parts, 288 parts, and 440 parts serve respectively as the target denominators when the second column multiplies the successive columns; the product of 24 parts and 80 parts serves as the divisor for the third column, while the product of 168 parts and 288 parts serves as the target denominator when the third column is squared, the product of 288 parts and 440 parts serves as the target denominator when the third and fourth columns are multiplied together, and the product of 440 parts and 624 parts serves as the target denominator when the third and fifth columns are multiplied together; the product of 24 parts, 80 parts, and 168 parts serves as the divisor for the fourth column, while the product of 288 parts, 440 parts, and 624 parts serves as the target denominator when the fourth column is squared.}
\Pr{}{}{For multiplying the second column and subsequent columns of the upper position by the second column of the lower position requires only one extra multiplication and one division; multiplying the third column and subsequent columns of the upper position by the third column of the lower position requires two multiplications and divisions; multiplying the fourth column of the upper position by the fourth column of the lower position requires three multiplications and divisions; and squaring the fourth column already reaches the seventh column, where the table stops, so no further columns need be sought. Yet the more multiplications and divisions accumulate, the more cumbersome the basic rule becomes.}
\Pr{}{}{By reducing the combined fraction ratios to lowest terms through combined multiplication and combined division, we convert this into a swift shortcut: when squaring the second column to get a third-column entry, besides squaring the base numbers themselves, multiply by 10 and divide by 3; when multiplying the second column by the third column to get a fourth-column entry, besides multiplying the base numbers together, multiply by 7; when multiplying the second column by the fourth column to get a fifth-column entry, multiply by 12; when multiplying the second column by the fifth column to get a sixth-column entry, multiply by 55 and divide by 3; when multiplying the second column by the sixth column to get a seventh-column entry, multiply by 26.}
\Pr{}{}{Likewise, when squaring the third column to get a fifth-column entry, multiply by 126 and divide by 5; when multiplying the third column by the fourth column to get a sixth-column entry, multiply by 66; when multiplying the third column by the fifth column to get a seventh-column entry, multiply by 143. And when squaring the fourth column to get a seventh-column entry, multiply by 1,716 and divide by 7. In every case, first multiply the base numbers themselves, and then multiply and divide, or multiply only, by these conversion factors, which directly yields all the required converted term-expressions. Because in squaring the second term the base numbers in both upper and lower positions are all 1, squaring the second column simply divides 10 by 3 to give 3 and \Fr{1}{3} in the third column, multiplying the second column by the third column simply gives 7 in the fourth column, and so on in the same manner for all the rest.)}
\Pr{\AtKey{eP084}\Mk{mP084}{175}{175}{0}{0}}{\hyperlink{oP084}{\color{Ochre}84}}{(When multiplying the second term and the third term together to obtain the fourth term, the conversion multipliers and divisors applied to each column are completely identical: first set out the third term in the upper position and the second term in the lower position. For example, in the second column, the upper position has minus 2 of the fifth term and the lower position has minus 1 of the fourth term; although the fifth term and the fourth term have different term indices, both stand in the second column, so their denominator conversion is treated just like squaring the second column: multiplying the two base numbers minus 2 and minus 1 together gives plus 2, and multiplying by 10 and dividing by 3 gives plus 6 and \Fr{2}{3} in the third column.}
\Pr{}{}{Similarly, when multiplying the third term and the fourth term together to obtain the sixth term, set out the third term in the upper position and the fourth term in the lower position: in the second column, the upper position has minus 2 of the fifth term and the lower position has minus 3 of the sixth term; multiplying the two base numbers minus 2 and minus 3 together gives plus 6, and multiplying by 10 and dividing by 3 gives plus 20 in the third column. Finding all the entries across the columns as well as finding all the values for the eighth, tenth, twelfth, fourteenth, and sixteenth terms follows this swift shortcut throughout, applying to each pair of columns its own reduced multiplier and divisor by direct analogy.)}
\TabRow{\TabPiece{164.00mm}{[The fourth term; Book 3, leaf 61 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{21.56mm}>{\raggedleft\arraybackslash}p{20.75mm}>{\raggedleft\arraybackslash}p{20.75mm}>{\raggedleft\arraybackslash}p{24.53mm}>{\raggedleft\arraybackslash}p{37.87mm}>{\raggedleft\arraybackslash}p{24.53mm}}{\toprule \TabHead{3rd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term}\\[2pt]\midrule
1 & −2 & +5\,\Fr{1}{3} & −16 & +51\,\Fr{1}{5} & −170\,\Fr{2}{3}\\
2nd term & 4th term & 6th term & 8th term & 10th term & 12th term\\
1 & −1 & +1 & −1 & +1 & −1\\
\midrule
4th term & 6th term & 8th term & 10th term & 12th term & 14th term\\
1 & −2 & +5\,\Fr{1}{3} & −16 & −51\,\Fr{1}{5} [+51\,\Fr{1}{5}] & −170\,\Fr{2}{3}\\
 & −1 & +6\,\Fr{2}{3} & −37\,\Fr{1}{3} & +192 & −938\,\Fr{2}{3}\\
 &  & +1 & −14 & +134\,\Fr{2}{5} & −1,056\\
 &  &  & −1 & +24 & −352\\
 &  &  &  & +1 & −36\,\Fr{2}{3}\\
 &  &  &  &  & −1\\
\midrule
4th term & 6th term & 8th term & 10th term & 12th term & 14th term\\
1 & −3 & +13 & −68\,\Fr{1}{3} & +402\,\Fr{3}{5} & −2,555\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{65.99mm}{[The fourth term, last column; Book 3, leaf 62 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{23.51mm}>{\centering\arraybackslash}p{3.69mm}>{\raggedleft\arraybackslash}p{33.19mm}}{\toprule \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} &  & \TabHead{counterpart 3rd term}\\[2pt]\midrule
+585\,\Fr{1}{7} &  & 1\\
14th term &  & counterpart 2nd term\\
+1 &  & 1\\
\midrule
16th term &  & counterpart 4th term\\
+585\,\Fr{1}{7} & = & 1\\
+4,437\,\Fr{1}{3} &  & \\
+7,321\,\Fr{3}{5} &  & \\
+3,922\,\Fr{2}{7} &  & \\
+762\,\Fr{2}{3} &  & \\
+52 &  & \\
+1 &  & \\
\midrule
16th term &  & counterpart 4th term\\
+17,082\,\Fr{1}{35} & = & 1\\
\bottomrule}{}\hfil \TabPiece{91.01mm}{[The sixth term; Book 3, leaf 62 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{13.84mm}>{\raggedleft\arraybackslash}p{13.84mm}>{\raggedleft\arraybackslash}p{15.76mm}>{\raggedleft\arraybackslash}p{17.62mm}>{\raggedleft\arraybackslash}p{18.75mm}}{\toprule \TabHead{3rd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term}\\[2pt]\midrule
1 & −2 & +5\,\Fr{1}{3} & −16 & +51\,\Fr{1}{5}\\
4th term & 6th term & 8th term & 10th term & 12th term\\
1 & −3 & +13 & −68\,\Fr{1}{3} & +402\,\Fr{3}{5}\\
\midrule
6th term & 8th term & 10th term & 12th term & 14th term\\
1 & −2 & +5\,\Fr{1}{3} & −16 & +51\,\Fr{1}{5}\\
 & −3 & +20 & −112 & +576\\
 &  & +13 & −182 & +1,747\,\Fr{1}{5}\\
 &  &  & −68\,\Fr{1}{3} & +1,640\\
 &  &  &  & +402\,\Fr{3}{5}\\
\midrule
6th term & 8th term & 10th term & 12th term & 14th term\\
1 & −5 & +38\,\Fr{1}{3} & −378\,\Fr{1}{3} & +4,417\\
\bottomrule}{}}
\TabRow{\TabPiece{62.28mm}{[The sixth term, last column; Book 3, leaf 63 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{20.65mm}>{\centering\arraybackslash}p{3.67mm}>{\raggedleft\arraybackslash}p{32.36mm}}{\toprule \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term} &  & \TabHead{counterpart 3rd term}\\[2pt]\midrule
−170\,\Fr{2}{3} &  & 1\\
14th term &  & counterpart 4th term\\
−2,555 &  & 1\\
\midrule
16th term &  & counterpart 6th term\\
−170\,\Fr{2}{3} & = & 1\\
−2,816 &  & \\
−13,728 &  & \\
−24,053\,\Fr{1}{3} &  & \\
−14,762 &  & \\
−2,555 &  & \\
\midrule
16th term &  & counterpart 6th term\\
−58,085 & = & 1\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The eighth term; Book 3, leaf 63 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{17.61mm}>{\raggedleft\arraybackslash}p{19.52mm}>{\raggedleft\arraybackslash}p{19.52mm}>{\raggedleft\arraybackslash}p{22.51mm}>{\raggedleft\arraybackslash}p{24.43mm}>{\centering\arraybackslash}p{7.45mm}>{\raggedleft\arraybackslash}p{36.15mm}}{\toprule \TabHead{3rd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term} &  & \TabHead{counterpart 3rd term}\\[2pt]\midrule
1 & −2 & +5\,\Fr{1}{3} & −16 & +51\,\Fr{1}{5} &  & 1\\
6th term & 8th term & 10th term & 12th term & 14th term &  & counterpart 6th term\\
1 & −5 & +38\,\Fr{1}{3} & −378\,\Fr{1}{3} & +4,417 &  & 1\\
\midrule
8th term & 10th term & 12th term & 14th term & 16th term &  & counterpart 8th term\\
1 & −2 & +5\,\Fr{1}{3} & −16 & +51\,\Fr{1}{5} & = & 1\\
 & −5 & +33\,\Fr{1}{3} & −186\,\Fr{2}{3} & +960 &  & \\
 &  & +38\,\Fr{1}{3} & −536\,\Fr{2}{3} & +5,152 &  & \\
 &  &  & −378\,\Fr{1}{3} & +9,080 &  & \\
 &  &  &  & +4,417 &  & \\
\midrule
8th term & 10th term & 12th term & 14th term & 16th term &  & counterpart 8th term\\
1 & −7 & +77 & −1,117\,\Fr{2}{3} & +19,660\,\Fr{1}{5} & = & 1\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The tenth term; Book 3, leaf 64 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{23.42mm}>{\raggedleft\arraybackslash}p{23.42mm}>{\raggedleft\arraybackslash}p{23.42mm}>{\raggedleft\arraybackslash}p{26.41mm}>{\centering\arraybackslash}p{11.35mm}>{\raggedleft\arraybackslash}p{41.96mm}}{\toprule \TabHead{3rd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces 9th term} &  & \TabHead{counterpart 3rd term}\\[2pt]\midrule
1 & −2 & +5\,\Fr{1}{3} & −16 &  & 1\\
8th term & 10th term & 12th term & 14th term &  & counterpart 8th term\\
1 & −7 & +77 & −1,117\,\Fr{2}{3} &  & 1\\
\midrule
10th term & 12th term & 14th term & 16th term &  & counterpart 10th term\\
1 & −2 & +5\,\Fr{1}{3} & −16 & = & 1\\
 & −7 & +46\,\Fr{2}{3} & −261\,\Fr{1}{3} &  & \\
 &  & +77 & −1,078 &  & \\
 &  &  & −1,117\,\Fr{2}{3} &  & \\
\midrule
10th term & 12th term & 14th term & 16th term &  & counterpart 10th term\\
1 & −9 & +129 & −2,473 & = & 1\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The twelfth term; Book 3, leaf 64 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{37.96mm}>{\raggedleft\arraybackslash}p{18.35mm}>{\raggedleft\arraybackslash}p{18.47mm}>{\centering\arraybackslash}p{6.28mm}>{\raggedleft\arraybackslash}p{71.74mm}}{\toprule \TabHead{3rd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces 7th term} &  & \TabHead{counterpart 3rd term}\\[2pt]\midrule
1 & −2 & +5\,\Fr{1}{3} &  & 1\\
10th term & 12th term & 14th term &  & counterpart 1st term [counterpart 10th term]\\
1 & −9 & +129 &  & 1\\
\midrule
72nd term [12th term] & 14th term & 16th term &  & counterpart 12th term\\
1 & −2 & +5\,\Fr{1}{3} & = & 1\\
 & −9 & +60 &  & \\
 &  & +129 &  & \\
\midrule
12th term & 14th term & 16th term &  & counterpart 12th term\\
1 & −11 & +194\,\Fr{1}{3} & = & 1\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The fourteenth and the sixteenth term; Book 3, leaf 65 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{28.71mm}>{\raggedleft\arraybackslash}p{38.03mm}>{\centering\arraybackslash}p{12.67mm}>{\raggedleft\arraybackslash}p{47.25mm}}{\toprule 
3rd term: 1 & $1/24$ 5th term: −2 &  & counterpart 3rd term: 1\\
12th term: 1 & 14th term: −11 &  & counterpart 12th term: 1\\
\midrule
14th term: 1 & 16th term: −2 & = & counterpart 14th term: 1\\
 & −11 &  & \\
\midrule
14th term: 1 & 16th term: −13 & = & counterpart 14th term: 1\\
 &  &  & \\
3rd term: 1 &  &  & counterpart 3rd term: 1\\
14th term: 1 &  &  & counterpart 14th term: 1\\
\midrule
16th term: 1 &  & = & counterpart 16th term: 1\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP085}\Mk{mP085}{176}{177}{0}{0}}{\hyperlink{oP085}{\color{Ochre}85}}{Method: Set out the aggregate term-expression for finding the full chord from the arc length (that is, the second-term series) and the counterpart second-term value on the right and left at the top as the first entry. Next, take the previously obtained aggregate term-expression of the fourth term (together with the denominators of its respective terms) and the counterpart fourth-term value, write them separately below, and attach an additional denominator of 24 above every term, which is equivalent to dividing by 24 (taking \Fr{1}{24} of the fourth term). Then write the target standard denominators beneath the respective terms on the right and convert the numerators so that they share the same common denominators (for example, 3 of the sixth term converts into 10, 13 of the eighth term converts into 91, and the like).}
\Pr{}{}{Because the first entry on the right lacks 1 fractional part of the fourth term, add this row on both the left and the right to obtain the second entry. (Jiankong notes: Set out the first entry at the top; seeing minus 1 of the fourth term in the first entry, take 1 part of the fourth term, minus 3 of the sixth term, plus 13 of the eighth term, minus 68 and \Fr{1}{3} of the tenth term, plus 402 and \Fr{3}{5} of the twelfth term, minus 2,555 of the fourteenth term, plus 17,082 and \Fr{1}{35} of the sixteenth term as the additive entry to add to the first entry in order to form the second entry. The rule for bringing them to the common denominator is identical to that used earlier in finding the respective terms: at the fourth term itself it involves only a single multiplication and division, with no difference in complexity, whereas from the eighth term onward repeated multiplications and divisions become somewhat cumbersome.}
\Pr{}{}{Converting again by our swift shortcut, for the sixth term multiply by 10 and divide by 3, for the eighth term multiply by 7, for the tenth term multiply by 12, for the twelfth term multiply by 55 and divide by 3, for the fourteenth term multiply by 26, and for the sixteenth term multiply by 35. Thus minus 3 of the sixth term, multiplied by 10 and divided by 3, gives 10; plus 13 of the eighth term, multiplied by 7, gives 91; minus 68 and \Fr{1}{3} of the tenth term, converted into thirds with the numerator added in, gives 205, which multiplied by 12 and divided by the denominator 3 gives 820; and the twelfth, fourteenth, and sixteenth terms all follow this pattern.)}
\TabRow{\TabPiece{164.00mm}{[From the first entry to the second; Book 3, leaf 65 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{11.79mm}>{\raggedleft\arraybackslash}p{15.64mm}>{\raggedleft\arraybackslash}p{14.93mm}>{\raggedleft\arraybackslash}p{14.93mm}>{\raggedleft\arraybackslash}p{20.31mm}>{\raggedleft\arraybackslash}p{20.31mm}>{\raggedleft\arraybackslash}p{20.31mm}>{\raggedleft\arraybackslash}p{26.19mm}}{\toprule  & \TabHead{2nd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
Entry 1 & 1 & −1 & +1 & −1 & +1 & −1 & +1\\
add &  & 1 & −10 & +91 & −820 & +7,381 & −66,430\\
\midrule
Entry 2 & 1 & 0 & −9 & +90 & −819 & +7,380 & −66,429\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The same, last column and left side; Book 3, leaf 66 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{32.49mm}>{\centering\arraybackslash}p{12.67mm}>{\raggedleft\arraybackslash}p{38.21mm}>{\raggedleft\arraybackslash}p{37.50mm}}{\toprule \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 840$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term} &  & \TabHead{counterpart 2nd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces counterpart 4th term}\\[2pt]\midrule
−1 & = & 1 & 0\\
+597,871 &  &  & 1\\
\midrule
+597,870 & = & 1 & +1\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[What is added]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedleft\arraybackslash}p{22.03mm}>{\raggedleft\arraybackslash}p{29.07mm}>{\raggedleft\arraybackslash}p{35.22mm}>{\raggedleft\arraybackslash}p{20.02mm}>{\raggedleft\arraybackslash}p{20.02mm}>{\raggedleft\arraybackslash}p{26.14mm}}{\toprule \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{24^2}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{24^2\cdot80}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{24^2\cdot80\cdot168}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24^2\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24^2\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
1 & −3 & +13 & −68\,\Fr{1}{3} & +402\,\Fr{3}{5} & −2,555\\
 &  &  &  &  & \\
$1/24$ 4th term & $1/(24\cdot80)$ 6th term & $1/(24\cdot80\cdot168)$ 8th term & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term\\
1 & −10 & +91 & −820 & +7,381 & −66,430\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[What is added]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{35.66mm}>{\centering\arraybackslash}p{12.67mm}>{\raggedleft\arraybackslash}p{49.72mm}}{\toprule \TabHead{$\HFr{1}{\mbox{\shortstack{$24^2\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term} &  & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces counterpart 4th term}\\[2pt]\midrule
+17,082\,\Fr{1}{35} & = & 1\\
 &  & \\
$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 840$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term &  & $1/24$ counterpart 4th term\\
+597,871 & = & 1\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP086}\Mk{mP086}{178}{178}{0}{0}}{\hyperlink{oP086}{\color{Ochre}86}}{Next, take the previously obtained aggregate term-expression of the sixth term and the counterpart sixth-term value, write them separately, and attach both denominators 24 and 80 above every term, which is equivalent to dividing by 24 and dividing again by 80. Then write the target standard denominators beneath the respective terms on the right and convert the numerators so that they share the same common denominators (for example, 5 of the eighth term converts into 35, and the like). Because the second entry on the right lacks 9 fractional parts of the sixth term, multiply by 9 and add on both the left and the right to obtain the third entry; all subsequent entries follow this pattern.}
\Pr{}{}{(Jiankong notes: Set out the second entry at the top; seeing minus 9 of the sixth term in the second entry, take 1 part of the sixth term, minus 5 of the eighth term, plus 38 and \Fr{1}{3} of the tenth term, minus 378 and \Fr{1}{3} of the twelfth term, plus 4,417 of the fourteenth term, minus 58,085 of the sixteenth term as the additive entry, and add 9 times it into the second entry to form the third entry. By the swift shortcut for bringing to the common denominator, for the eighth term multiply by 7, for the tenth term multiply by 126 and divide by 5, for the twelfth term multiply by 66, for the fourteenth term multiply by 143, and for the sixteenth term multiply by 273. Thus minus 5 of the eighth term multiplied by 7 gives 35, and 9 times that gives 315; plus 38 and \Fr{1}{3} of the tenth term, converted into thirds with the numerator added in, gives 115, which multiplied by 126, divided by 5, and divided by the denominator 3 gives 966, and 9 times that gives 8,694; the twelfth, fourteenth, and sixteenth terms proceed in the same way.)}
\Pr{\AtKey{eP087}\Mk{mP087}{179}{180}{0}{0}}{\hyperlink{oP087}{\color{Ochre}87}}{(Next, to the third entry one must add 225 times the eighth term to form the fourth entry; by the swift shortcut, for the tenth term multiply by 12, for the twelfth term multiply by 66, for the fourteenth term multiply by 1,716 and divide by 7, and for the sixteenth term multiply by 715. Next, to the fourth entry one must add 11,025 times the tenth term to form the fifth entry; by the swift shortcut, for the twelfth term multiply by 55 and divide by 3, for the fourteenth term multiply by 143, and for the sixteenth term multiply by 715. Next, to the fifth entry one must add 893,025 times the twelfth term to form the sixth entry; by the swift shortcut, for the fourteenth term multiply by 26 and for the sixteenth term multiply by 273.}
\Pr{}{}{Next, to the sixth entry one must add 108,056,025 times the fourteenth term to form the seventh entry; by the swift shortcut, for the sixteenth term multiply by 35. Next, to the seventh entry one must add 18,261,468,225 times the sixteenth term to form the eighth entry; since the sixteenth term is only 1 part and ends there, without a denominator, no further conversion need be sought.)}
\TabRow{\TabPiece{164.00mm}{[From the second entry to the third; Book 3, leaf 66 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{11.79mm}>{\raggedleft\arraybackslash}p{15.64mm}>{\raggedleft\arraybackslash}p{14.93mm}>{\raggedleft\arraybackslash}p{14.93mm}>{\raggedleft\arraybackslash}p{20.31mm}>{\raggedleft\arraybackslash}p{20.31mm}>{\raggedleft\arraybackslash}p{20.31mm}>{\raggedleft\arraybackslash}p{26.19mm}}{\toprule  & \TabHead{2nd term} & \TabHead{4th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
Entry 2 & 1 & 0 & −9 & +90 & −819 & +7,380 & −66,429\\
add &  &  & 9 & −315 & +8,694 & −224,730 & +5,684,679\\
\midrule
Entry 3 & 1 & 0 & 0 & −225 & +7,875 & −217,350 & +5,618,250\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The same, last column and left side; Book 3, leaf 67 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{31.38mm}>{\centering\arraybackslash}p{11.56mm}>{\raggedleft\arraybackslash}p{37.10mm}>{\raggedleft\arraybackslash}p{36.39mm}>{\raggedleft\arraybackslash}p{36.39mm}}{\toprule \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 840$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term} &  & \TabHead{counterpart 2nd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces counterpart 4th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces counterpart 6th term}\\[2pt]\midrule
+597,870 & = & 1 & +1 & 0\\
−142,714,845 &  &  &  & 9\\
\midrule
−142,116,975 & = & {}[1] & +1 & +9\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[What is added]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{33.82mm}>{\raggedleft\arraybackslash}p{40.52mm}>{\raggedleft\arraybackslash}p{23.92mm}>{\raggedleft\arraybackslash}p{23.92mm}>{\raggedleft\arraybackslash}p{30.62mm}}{\toprule \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{24\cdot80\cdot24}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 24$\\[1pt]$\cdot 80$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 24$\\[1pt]$\cdot 80\cdot 168$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 24$\\[1pt]$\cdot 80\cdot 168\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
1 & −5 & +38\,\Fr{1}{3} & −378\,\Fr{1}{3} & +4,417\\
 &  &  &  & \\
$1/(24\cdot80)$ 6th term & $1/(24\cdot80\cdot168)$ 8th term & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term\\
1 & −35 & +966 & −24,970 & +631,631\\
9 &  &  &  & \\
\midrule
9 & −315 & +8,694 & −224,730 & +5,684,679\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[What is added]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{35.66mm}>{\centering\arraybackslash}p{12.67mm}>{\raggedleft\arraybackslash}p{57.39mm}}{\toprule \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 24$\\[1pt]$\cdot 80\cdot 168\cdot 288$\\[1pt]$\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term} &  & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces counterpart 6th term}\\[2pt]\midrule
−58,085 & = & 1\\
 &  & \\
$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 840$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term &  & $1/(24\cdot80)$ counterpart 6th term\\
−15,857,205 & = & 1\\
 &  & 9\\
\midrule
−142,714,845 & = & 9\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[From the third entry to the fourth; Book 3, leaf 67 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{11.79mm}>{\raggedleft\arraybackslash}p{15.44mm}>{\raggedleft\arraybackslash}p{14.73mm}>{\raggedleft\arraybackslash}p{14.73mm}>{\raggedleft\arraybackslash}p{20.11mm}>{\raggedleft\arraybackslash}p{20.11mm}>{\raggedleft\arraybackslash}p{21.49mm}>{\raggedleft\arraybackslash}p{25.99mm}}{\toprule  & \TabHead{2nd term} & \TabHead{4th term} & \TabHead{6th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
Entry 3 & 1 & 0 & 0 & −225 & +7,875 & −217,350 & +5,618,250\\
add &  &  &  & 225 & −18,900 & +1,143,450 & −61,647,300\\
\midrule
Entry 4 & 1 & 0 & 0 & 0 & −11,025 & +926,100 & −56,029,050\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The same, last column and left side; Book 3, leaf 68 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{26.68mm}>{\centering\arraybackslash}p{4.66mm}>{\raggedleft\arraybackslash}p{30.20mm}>{\raggedleft\arraybackslash}p{29.49mm}>{\raggedleft\arraybackslash}p{29.49mm}>{\raggedleft\arraybackslash}p{29.49mm}}{\toprule \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 840$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term} &  & \TabHead{counterpart 2nd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces counterpart 4th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces counterpart 6th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces counterpart 8th term}\\[2pt]\midrule
−142,116,975 & = & 1 & +1 & +9 & 0\\
+3,162,834,675 &  &  &  &  & 225\\
\midrule
+3,020,717,700 & = & {}[1] & +1 & +9 & +225\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[What is added]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{45.55mm}>{\raggedleft\arraybackslash}p{28.95mm}>{\raggedleft\arraybackslash}p{28.95mm}>{\raggedleft\arraybackslash}p{35.66mm}}{\toprule \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 24$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 24\cdot 80$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 24\cdot 80\cdot 168$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
1 & −7 & +77 & −1,117\,\Fr{2}{3}\\
 &  &  & \\
$1/(24\cdot80\cdot168)$ 8th term & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term\\
1 & −84 & +5,082 & −273,988\\
225 &  &  & \\
\midrule
225 & −18,900 & +1,143,450 & −61,647,300\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[What is added]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{35.66mm}>{\centering\arraybackslash}p{12.67mm}>{\raggedleft\arraybackslash}p{80.97mm}}{\toprule \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term} &  & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces counterpart 8th term}\\[2pt]\midrule
+19,660\,\Fr{1}{5} & = & 1\\
 &  & \\
$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 840$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term &  & $\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces 8th term [$1/(24\cdot80\cdot168)$ counterpart 8th term]\\
+14,057,043 & = & 1\\
 &  & 225\\
\midrule
+3,162,834,675 & = & 225\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[From the fourth entry to the sixth; Book 3, leaf 68 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{11.79mm}>{\raggedleft\arraybackslash}p{16.21mm}>{\raggedleft\arraybackslash}p{15.50mm}>{\raggedleft\arraybackslash}p{15.50mm}>{\raggedleft\arraybackslash}p{15.50mm}>{\raggedleft\arraybackslash}p{20.88mm}>{\raggedleft\arraybackslash}p{22.26mm}>{\raggedleft\arraybackslash}p{26.76mm}}{\toprule  & \TabHead{2nd term} & \TabHead{4th term} & \TabHead{6th term} & \TabHead{8th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term}\\[2pt]\midrule
Entry 4 & 1 & 0 & 0 & 0 & −11,025 & +926,100 & −56,029,050\\
add &  &  &  &  & 11,025 & −1,819,125 & +203,378,175\\
\midrule
Entry 5 & 1 & 0 & 0 & 0 & 0 & −893,025 & +147,349,125\\
add &  &  &  &  &  & 893,025 & −255,405,150\\
\midrule
Entry 6 & 1 & 0 & 0 & 0 & 0 & 0 & −108,056,025\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[The same, last column and left side; Book 3, leaf 69 front]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{48.89mm}>{\centering\arraybackslash}p{3.20mm}>{\centering\arraybackslash}p{14.85mm}>{\centering\arraybackslash}p{14.84mm}>{\centering\arraybackslash}p{14.84mm}>{\centering\arraybackslash}p{16.05mm}>{\centering\arraybackslash}p{23.34mm}>{\centering\arraybackslash}p{16.08mm}}{\toprule \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 840$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term} &  & \TabHead{counterpart 2nd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces counterpart 4th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces counterpart 6th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces counterpart 8th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces counterpart 10th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces counterpart 12th term}\\[2pt]\midrule
+3,020,717,700 & = & 1 & +1 & +9 & +225 & 0 & 0\\
−19,494,349,875 &  &  &  &  &  & 111,025 [11,025] & \\
\midrule
−16,473,632,175 & = & 1 & +1 & +9 & +225 & +11,025 & 0\\
+47,377,655,325 &  &  &  &  &  &  & 893,025\\
\midrule
+30,905,023,150 [+30,904,023,150] & = & 1 & +1 & +9 & +225 & +11,025 & +893,025\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[What is added to the fourth entry]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{22.93mm}>{\raggedleft\arraybackslash}p{22.93mm}>{\raggedleft\arraybackslash}p{29.64mm}>{\raggedleft\arraybackslash}p{30.59mm}>{\centering\arraybackslash}p{6.65mm}>{\raggedleft\arraybackslash}p{37.26mm}}{\toprule \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 24$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 24\cdot 80$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 24\cdot 80$\\[1pt]$\cdot 168$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term} &  & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces counterpart 10th term}\\[2pt]\midrule
1 & −9 & +129 & −2,473 & = & 1\\
 &  &  &  &  & \\
$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 840$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term &  & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces counterpart 10th term\\
1 & −165 & +18,447 & −1,768,195 & = & 1\\
11,025 &  &  &  &  & 11,025\\
\midrule
11,025 & −1,819,125 & +203,378,175 & −19,494,349,875 & = & 11,025\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[What is added to the fifth entry]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{28.08mm}>{\raggedleft\arraybackslash}p{34.78mm}>{\raggedleft\arraybackslash}p{35.74mm}>{\centering\arraybackslash}p{11.80mm}>{\raggedleft\arraybackslash}p{42.41mm}}{\toprule \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 24$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 24$\\[1pt]$\cdot 80$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term} &  & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces counterpart 12th term}\\[2pt]\midrule
1 & −11 & +194\,\Fr{1}{3} & = & 1\\
 &  &  &  & \\
$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 840$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term &  & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces counterpart 12th term\\
1 & −286 & +53,053 & = & 1\\
893,025 &  &  &  & 893,025\\
\midrule
893,025 & −255,405,150 & +47,377,655,325 & = & 893,025\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[From the sixth entry to the eighth; Book 3, leaf 69 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{11.79mm}>{\raggedleft\arraybackslash}p{12.07mm}>{\raggedleft\arraybackslash}p{11.46mm}>{\raggedleft\arraybackslash}p{11.46mm}>{\raggedleft\arraybackslash}p{11.46mm}>{\raggedleft\arraybackslash}p{12.90mm}>{\raggedleft\arraybackslash}p{12.90mm}>{\raggedleft\arraybackslash}p{23.49mm}>{\raggedleft\arraybackslash}p{27.61mm}>{\centering\arraybackslash}p{3.67mm}}{\toprule  & \TabHead{2nd term} & \TabHead{4th term} & \TabHead{6th term} & \TabHead{8th term} & \TabHead{10th term} & \TabHead{12th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 840$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term} & \\[2pt]\midrule
Entry 6 & 1 & 0 & 0 & 0 & 0 & 0 & −108,056,025 & +30,904,023,150 & =\\
add &  &  &  &  &  &  & 108,056,025 & −49,165,491,375 & \\
\midrule
Entry 7 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & −18,261,468,225 & =\\
add &  &  &  &  &  &  &  & 18,261,468,225 & \\
\midrule
Entry 8 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & =\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[The same, left side; Book 3, leaf 70 front]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\centering\arraybackslash}p{3.44mm}>{\centering\arraybackslash}p{8.81mm}>{\centering\arraybackslash}p{8.13mm}>{\centering\arraybackslash}p{9.80mm}>{\centering\arraybackslash}p{16.83mm}>{\centering\arraybackslash}p{16.83mm}>{\centering\arraybackslash}p{16.83mm}>{\centering\arraybackslash}p{39.52mm}>{\centering\arraybackslash}p{25.42mm}}{\toprule  & \TabHead{c. 2nd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces c. 4th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces c. 6th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces c. 8th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces c. 10th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces c. 12th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces c. 14th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 840$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces c. 16th term}\\[2pt]\midrule
= & 1 & +1 & +9 & +225 & +11,025 & +893,025 & 0 & 0\\
 &  &  &  &  &  &  & 108,056,015 [108,056,025] & \\
\midrule
= & 1 & +1 & +9 & +225 & +11,025 & +893,025 & +108,056,025 & 0\\
 &  &  &  &  &  &  &  & 18,261,468,225\\
\midrule
= & 1 & +1 & +9 & +225 & +11,025 & +893,025 & +108,056,025 & +18,261,468,225\\
\bottomrule}{c. = counterpart}\hss}
\TabRow{\TabPiece{95.19mm}{[What is added to the sixth entry]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedleft\arraybackslash}p{25.38mm}>{\raggedleft\arraybackslash}p{26.26mm}>{\centering\arraybackslash}p{4.27mm}>{\raggedleft\arraybackslash}p{32.38mm}}{\toprule \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 24$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term} &  & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces counterpart 14th term}\\[2pt]\midrule
1 & −13 & = & 1\\
 &  &  & \\
$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 840$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term &  & $\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces counterpart 14th term\\
1 & −455 & = & 1\\
108,056,025 &  &  & 108,056,025\\
\midrule
108,056,025 & −49,165,491,375 & = & 108,056,025\\
\bottomrule}{}\hfil \TabPiece{61.81mm}{[What is added to the seventh entry]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedleft\arraybackslash}p{23.51mm}>{\centering\arraybackslash}p{4.16mm}>{\raggedleft\arraybackslash}p{29.54mm}}{\toprule \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 840$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term} &  & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 840$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces counterpart 16th term}\\[2pt]\midrule
1 & = & 1\\
18,261,468,225 & = & 18,261,468,225\\
\midrule
18,261,468,225 & = & 18,261,468,225\\
\bottomrule}{}}
\Pr{}{}{Adding successively in this order down to the eighth entry, on the right one obtains a single whole second term, which is the arc length, while on the left one obtains 1 of the second term, plus 1 part of the fourth term, 9 parts of the sixth term, 225 parts of the eighth term, 11,025 parts of the tenth term, 893,025 parts of the twelfth term, and 108,056,025 parts of the fourteenth term, and 18,261,468,215 [18,261,468,225] parts of the sixteenth term: these are the term-expressions for finding the arc length from the full chord.}
\Pr{\AtKey{eP088}\Mk{mP088}{181}{181}{0}{0}}{\hyperlink{oP088}{\color{Ochre}88}}{Now here the fractional numerators of the successive terms grow steadily larger, unlike finding the full chord from the arc length where every numerator is 1 part: at the sixth term one would have to apply multiplication (multiplying by 9), at the eighth term both multiplication and division (multiplying by 225 and dividing by 9), and further on, as the fractional numerators grow ever larger, laying out the calculation would become rather cumbersome.}
\Pr{}{}{Now if we successively divide each following term’s fractional numerator by the preceding term’s fractional numerator (Jiankong notes: This is a division layout. Take 1 part of the second term together with 1 part of the fourth term, 9 parts of the sixth term, 225 parts of the eighth term, 11,025 parts of the tenth term, 893,025 parts of the twelfth term, and 108,056,025 parts of the fourteenth term, and shift each down by two term indices so that the second term stands at the fourth term, the fourth term at the sixth term, and so on, laid out horizontally in the upper row as the preceding terms’ fractional numerators; on the side, set out 1 part of the fourth term, 9 parts of the sixth term, 225 parts of the eighth term, 11,025 parts of the tenth term, 893,025 parts of the twelfth term, 108,056,025 parts of the fourteenth term, and 18,261,468,225 of the sixteenth term laid out horizontally in the lower row so that the respective terms align column by column vertically, with the upper position serving as divisor and the lower position as dividend, and divide the dividend by the divisor.}
\Pr{}{}{For example, in the second column, the upper divisor is 1 and the lower dividend is 9: reducing the dividend by the divisor goes a full 9 times, so multiplying the divisor 1 by 9 gives 9, written beneath the dividend and subtracted from it with nothing left over, fixing the quotient at 9 written above the divisor. Again, in the third column, the upper divisor is 9 and the lower dividend is 225: reducing the dividend by the divisor goes a full 20 times, so multiplying the divisor 9 by 20 gives 180, written beneath the dividend and subtracted from it to leave a remainder dividend of 45, fixing the first quotient figure at 20 written above the divisor; next, reducing the remainder dividend by the divisor 9 goes a full 5 times, so multiplying the divisor 9 by 5 gives 45, written beneath the remainder dividend and subtracted from it with nothing left over, fixing the second quotient figure at 5 written next to the first quotient 20 to give the total quotient 25. All remaining columns follow this exact procedure), then the fourth term gives 1 part, the sixth term gives 9 parts, the eighth term gives 25 parts, the tenth term gives 49 parts, the twelfth term gives 81 parts, the fourteenth term gives 121 parts, and the sixteenth term gives 169 parts.}
\TabRow{\TabPiece{164.00mm}{[Each number divided by the one before it; Book 3, leaf 70 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\centering\arraybackslash}p{13.33mm}>{\centering\arraybackslash}p{12.62mm}>{\centering\arraybackslash}p{12.62mm}>{\centering\arraybackslash}p{17.99mm}>{\centering\arraybackslash}p{17.99mm}>{\centering\arraybackslash}p{17.99mm}>{\centering\arraybackslash}p{23.87mm}>{\centering\arraybackslash}p{27.99mm}}{\toprule \TabHead{2nd term} & \TabHead{$\HFr{1}{24}$\unskip\break\ignorespaces 4th term} & \TabHead{$\HFr{1}{24\cdot80}$\unskip\break\ignorespaces 6th term} & \TabHead{$\HFr{1}{24\cdot80\cdot168}$\unskip\break\ignorespaces 8th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 10th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 12th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 14th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$24\cdot 80\cdot 168$\\[1pt]$\cdot 288\cdot 440\cdot 624$\\[1pt]$\cdot 840$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 16th term}\\[2pt]\midrule
1 & +1 & +9 & +225 & +11,025 & +893,025 & +108,056,025 & +18,261,468,225\\
 & 1 & 9 & 25 & 49 & 81 & 121 & 169\\
\midrule
 & 1 & 1 & 9 & 225 & 11,025 & 893,025 & 108,056,025\\
 & 1 & 9 & 225 & 11,025 & 893,025 & 108,056,025 & 18,261,468,225\\
 & 1 & 9 & 18[0] & 900[0] & 88,200[0] & 893,025[00] & 108,056,025[00]\\
\midrule
 & 0 & 0 & 45 & 2,025 & 11,025 & 18,753,525 & 7,455,865,725\\
 &  &  & 45 & 2,025 & 11,025 & 1,786,050[0] & 64,833,615[00]\\
\midrule
 &  &  & 0 & 0 & 0 & 893,025 & 972,504,225\\
 &  &  &  &  &  & 893,025 & 972,504,225\\
\midrule
 &  &  &  &  &  & 0 & 0\\
 & 1 & 3 & 5 & 7 & 9 & 11 & 13\\
 & 1 & 3 & 5 & 7 & 9 & 11 & 13\\
\midrule
 & 1 & 9 & 25 & 49 & 81 & 11 & 39\\
 &  &  &  &  &  & 11[0] & 13[0]\\
\midrule
 &  &  &  &  &  & 121 & 169\\
\bottomrule}{The zeros in brackets are ours. In the print these partial products stand one or two places to the left.}\hss}
\Pr{\AtKey{eP089a}\Mk{mP089a}{182}{182}{0}{0}}{\hyperlink{oP089a}{\color{Ochre}89a}}{Now 1 is 1 squared, 9 is 3 squared, 25 is 5 squared, and 49 is 7 squared, 81 is 9 squared, 121 is 11 squared, and 169 is 13 squared: their square roots all increase successively by 2. Consequently, the proportional multiplications and divisions are entirely identical to the rule for finding the full chord from the arc length, save only that from the fourth term onward one first multiplies the preceding term’s fractional value by the square of the root increased each time by 2 (for example, to find the sixth-term fractional value, first add 2 to 1 to get 3, square it to get 9, multiply the fourth-term fractional value by 9, and then apply the continued-proportion step and divide by 4, divide by 4, and divide by 5 to obtain the sixth-term fractional value; to find the eighth-term fractional value, first add 2 to 3 to get 5, square it to get 25, multiply the sixth-term fractional value by 25, and then apply the continued-proportion step and divide by 4, divide by 6, and divide by 7 to obtain the eighth-term fractional value; subsequent terms follow this pattern).}
\Pr{}{}{Because the terms are deduced recursively in strict sequence and every incremental term is purely additive with no subtraction, the procedure is altogether simple and convenient; only, because the values step down in decimal place rather slowly, one must calculate several more times before the result is precise.}
\HeadC{s23}{From the chord to the sine}{Passages 89b–90}{From the chord to the sine}{}{弧背正弦相求法解}
\OrigHead{\SA{弧背正弦相求法解}}
\Guide{A circle of half the size shows why the rules for the sine are those for the chord without the division by 4.}
\Pr{\AtKey{eP089b}\Mk{mP089b}{183}{183}{0}{0}}{\hyperlink{oP089b}{\color{Ochre}89b}}{\textbf{Explanation of the method for finding the arc length and the sine from one another.} The eight trigonometric lines for triangles use the sine rather than the full chord. Now observe that omitting the common division by 4 in the rules for finding the arc length and the full chord from one another directly yields the rules for finding the arc length and the sine from one another, as the figure on the left explains.}
\FigWith{\ENset}{}{}{In the figure, \emph{A} is the center of the circle, \emph{AB} and \emph{AC} are both radii, \emph{BDC} is the arc length, and \emph{BE} is the sine. Bisect the radius \emph{AB} equally at \emph{F}, and draw the line \emph{FE} from \emph{F} to \emph{E}, which is equal to \emph{AF} and \emph{BF} (\emph{ABE} is a right triangle; doubling it forms a right-angled rectangle, inside which the two diagonal lines necessarily intersect at the center, and the segments from the center to all four corners are necessarily all equal; since \emph{FE}, \emph{AF}, and \emph{BF} are all segments from the center to the four corners inside that right-angled rectangle, they are all equal).}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-33.77,52) arc[start angle=123,end angle=180,radius=62];
\draw[line width=0.45pt] (0,0) -- (-33.77,52);
\draw[line width=0.45pt] (0,0) -- (-62,0);
\draw[line width=0.45pt] (-33.77,52) -- (-33.77,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-16.88,26) -- (-33.77,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-33.77,52) arc[start angle=123,end angle=237,radius=31];
\node[inner sep=0pt] at (1.45,-2.51) {\FE{A}};
\node[inner sep=0pt] at (-33.77,54.9) {\FE{B}};
\node[inner sep=0pt] at (-63.45,-2.51) {\FE{C}};
\node[inner sep=0pt] at (-56.74,31.51) {\FE{D}};
\node[inner sep=0pt] at (-33.77,-2.9) {\FE{E}};
\node[inner sep=0pt] at (-14.37,27.45) {\FE{F}};
\node[inner sep=0pt] at (-50.61,25.01) {\FE{G}};
\end{tikzpicture}}{\textbf{Figure 17.} The sine \emph{BE} of the arc \emph{BDC} is the full chord of the arc \emph{BGE} in the smaller circle, whose center is \emph{F}.\enspace{\color{Faint}Book 3, leaf 72 front}}{77}
\Pr{}{}{Now with \emph{F} as center and \emph{FB} as radius, draw the arc \emph{BGE}, which is equal in length to the arc \emph{BDC} (the radius \emph{FB} of the smaller circle is half the radius of the larger circle; if a central angle of the smaller circle were equal to a central angle of the larger circle, the arc length subtended by the smaller circle’s angle would necessarily be half the arc length subtended by the larger circle’s angle. Here, however, in triangle \emph{AFE} the two sides \emph{FA} and \emph{FE} are equal, so the two angles at \emph{A} and \emph{E} are also equal, and the sum of the two interior angles at \emph{A} and \emph{E} equals the single exterior angle at \emph{F}; thus angle \emph{BFE} of the smaller circle is double angle \emph{A} of the larger circle, so the arc \emph{BGE} subtended by angle \emph{F} of the smaller circle is beyond all doubt equal in length to the arc \emph{BC} subtended by angle \emph{A} of the larger circle).}
\Pr{}{}{Therefore, the sine \emph{BE} of the arc \emph{BDC} is itself the full chord of the arc \emph{BGE}. Hence taking the arc length of \emph{BDC} as the arc length of \emph{BGE} and finding the full chord \emph{BE} of the arc \emph{BGE} directly gives the sine of the arc \emph{BDC}; and taking the sine \emph{BE} of the arc \emph{BDC} as the full chord of the arc \emph{BGE} and finding the arc length of \emph{BGE} directly gives the arc length of \emph{BDC}.}
\Pr{\AtKey{eP090}\Mk{mP090}{184}{184}{0}{0}}{\hyperlink{oP090}{\color{Ochre}90}}{However, when using the arc \emph{BGE} and full chord \emph{BE} of the smaller circle, one ought properly to use the smaller circle’s radius \emph{BF}; since we instead continue to use the larger circle’s radius \emph{AB}, we are using double the smaller circle’s radius as the first term of proportion. Consequently, the third term found from it is necessarily halved; and when the first term is put in ratio with that third term at each step, the result is necessarily divided by 2 twice in succession, which means that a division by 4 is already tacitly embedded inside each successive proportional step. Therefore, omitting the division by 4 in the methods for finding the arc length and the full chord from one another directly gives the methods for finding the arc length and the sine from one another. End of Book 3 of \emph{Swift Methods for Circle-Division and Precise Rates}.}
\HeadB{p5}{Book 4: the versed sine}{Book 4: the versed sine}{}{卷四　法解下}{}
\HeadC{s24}{The versed sine of two parts}{Passages 91–92}{The versed sine of two parts}{}{二分全弧正矢率數}
\OrigHead{\SA{二分全弧正矢率數}}
\Guide{The work of Book 3 is done again for the versed sine. It is easier here, because no endless series occurs.}
\Pr{\AtKey{eP091}\Mk{mP091}{185}{186}{0}{0}}{\hyperlink{oP091}{\color{Ochre}91}}{\textbf{Swift Methods for Circle-Division and Precise Rates, Book 4: Illustrated Explanations, Part 2.} \textbf{Finding the versed-sine term-expression of a whole arc from the versed-sine term-expression of a sub-arc.} Note: Finding the versed sine of a whole arc from the versed sine of a sub-arc is the very foundation from which the method for finding the versed sine from the arc length arises.}
\Pr{}{}{Suppose an arc of a circle’s circumference is divided into 2 equal parts; name the circle’s radius the first term of a continued proportion, and the versed sine of a one-part arc \Fr{1}{2} of the third term of the continued proportion. What is the term-expression for the versed sine of the whole arc?}
\FigWith{\ENset}{}{}{In the figure, \emph{A} is the center of the circle, lines such as \emph{AB} are radii, \emph{BCD} is an arc of the circle’s circumference, \emph{BC} and \emph{CD} are each \Fr{1}{2} of the arc (each is a one-part arc); \emph{BC} is the full chord of the one-part arc, \emph{BE} is the sine of the one-part arc, \emph{CE} is the versed sine of the one-part arc, \emph{BD} is the full chord of the whole arc, \emph{BF} is the sine of the whole arc, and \emph{DF} is the versed sine of the whole arc. From \emph{B} draw the line \emph{BG} equal to \emph{BC}; from \emph{C} and from \emph{G} draw the two lines \emph{CH} and \emph{GI} parallel to \emph{AD}; and through point \emph{G} draw the line \emph{KJ} parallel to \emph{BF}. Then \emph{ABC}, \emph{BCG}, and \emph{CGL} are similar triangles in continued proportion (in isosceles triangles, when one corresponding angle is equal the remaining angles are necessarily equal, so they are similar; when the shorter side of the larger triangle equals the longer side of the smaller triangle, they stand in continued proportion; these three isosceles triangles pairwise share an angle and also share a side, so they are similar triangles in continued proportion).}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-40.27,64.45) arc[start angle=122,end angle=180,radius=76];
\draw[line width=0.45pt] (0,0) -- (-40.27,64.45);
\draw[line width=0.45pt] (0,0) -- (-66.47,36.85);
\draw[line width=0.45pt] (0,0) -- (-76,0);
\draw[line width=0.45pt] (-40.27,64.45) -- (-40.27,0);
\draw[line width=0.45pt] (-40.27,64.45) -- (-76,0);
\draw[line width=0.45pt] (-40.27,64.45) -- (-66.47,36.85);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-40.27,64.45) -- (-49.8,27.61);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-66.47,36.85) -- (-40.27,36.85);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-49.8,27.61) -- (-40.27,27.61);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-49.8,36.85) -- (-49.8,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-66.47,36.85) -- (-66.47,0);
\node[inner sep=0pt] at (1.86,-2.22) {\FE{A}};
\node[inner sep=0pt] at (-40.27,67.35) {\FE{B}};
\node[inner sep=0pt] at (-68.98,38.3) {\FE{C}};
\node[inner sep=0pt] at (-78.05,-2.05) {\FE{D}};
\node[inner sep=0pt] at (-59.69,30.01) {\FE{E}};
\node[inner sep=0pt] at (-40.27,-2.9) {\FE{F}};
\node[inner sep=0pt] at (-52.1,26) {\FE{G}};
\node[inner sep=0pt] at (-37.37,36.85) {\FE{H}};
\node[inner sep=0pt] at (-37.37,27.61) {\FE{I}};
\node[inner sep=0pt] at (-49.8,-2.9) {\FE{J}};
\node[inner sep=0pt] at (-51.05,39.01) {\FE{K}};
\node[inner sep=0pt] at (-45.87,38.68) {\FE{L}};
\node[inner sep=0pt] at (-66.47,-2.9) {\FE{M}};
\end{tikzpicture}}{\textbf{Figure 18.} The versed sine \emph{DF} of two parts.\enspace{\color{Faint}Book 4, leaf 1 back}}{89}
\Pr{}{}{Now if we name the radius \emph{AB} the first term and the versed sine \emph{CE} of the one-part arc \Fr{1}{2} of the third term, then the full chord \emph{BC} of the one-part arc is the second term, and \emph{CG} (double \emph{CE}) is the third term. Moreover, \emph{GKL} and \emph{BCE} are similar triangles (angle \emph{L} equals angle \emph{C}, and the two angles at \emph{K} and \emph{E} are both right angles, so the remaining angle is necessarily equal, making them similar), and \emph{GI} equals \emph{CE} (right triangles having one acute angle equal are similar, and if one corresponding side is also equal, the remaining two sides are necessarily equal: angle \emph{CBE} subtends the one-part arc \emph{CD}, while the arc subtended by angle \emph{EBI} equals the whole arc \emph{BCD}, so that angle is necessarily double angle \emph{CBE}; since angle \emph{EBG} is originally equal to angle \emph{CBE}, angle \emph{GBI} must likewise equal angle \emph{CBE}; thus all three right triangles are similar, and since \emph{BE} and \emph{BG} each serve pairwise as a shared side among the three triangles, \emph{GI} necessarily equals \emph{CE}).}
\Pr{}{}{Likewise \emph{FJ} equals \emph{GI}. Furthermore, draw the sine line \emph{CM} of the sub-arc \emph{CD}; then \emph{DM} is its versed sine, which also equals \emph{CE}, while \emph{JM} equals \emph{CK}.}
\Pr{}{}{Suppose now we are given the radius \emph{AB} and the versed sine \emph{CE}, and seek the whole-arc versed sine \emph{DF}: first double \emph{CE} to obtain \emph{CG}, which equals \emph{CL}; next, putting \emph{AB} to \emph{CE} in the same ratio as \emph{CG} to \emph{KL} yields \emph{KL}, and subtracting \emph{KL} from \emph{CL} leaves the remainder \emph{CK}, which equals \emph{JM}; doubling \emph{CE} gives the sum of \emph{DM} and \emph{FJ}, and adding \emph{CK}, which equals \emph{JM}, yields \emph{DF}, which is the versed sine of the whole arc \emph{BCD}.}
\Pr{\AtKey{eP092}\Mk{mP092}{187}{189}{0}{0}}{\hyperlink{oP092}{\color{Ochre}92}}{Evaluating this rule with concrete numerical values is very easy; now, however, we wish to apply it recursively so that it extends all the way to infinity, and therefore we must use borrowed-root-and-powers algebra.}
\Pr{}{}{Method: Borrow one root for the radius (\emph{AB}) as the first term of a continued proportion, and borrow another root for the full chord of the one-part arc (\emph{BC}) as the second term of the continued proportion. Squaring the second term and dividing by the first term gives the third term (\emph{CG}), and dividing that by 2 gives \Fr{1}{2} of the third term as the term-expression of the versed sine of the one-part arc (\emph{CE}). To find the term-expression of the whole-arc versed sine (\emph{DF}): Multiply the term-expression for the versed sine of the one-part arc by 2 to obtain \Fr{2}{2} of the third term (\emph{CG}, which equals \emph{CL}) as the first entry.}
\TabRow{\TabPiece{164.00mm}{[The third term, and its double; Book 4, leaf 2 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{20.27mm}>{\raggedleft\arraybackslash}p{21.48mm}>{\raggedleft\arraybackslash}p{20.92mm}>{\raggedright\arraybackslash\hangindent=2mm}p{21.86mm}>{\raggedleft\arraybackslash}p{20.27mm}>{\raggedleft\arraybackslash}p{21.48mm}>{\raggedleft\arraybackslash}p{20.92mm}}{\toprule \TabHead{1st term} & \TabHead{2nd term} & \TabHead{3rd term} &  & \TabHead{1st term} & \TabHead{2nd term} & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term}\\[2pt]\midrule
0 & 1 &  &  & 0 & 0 & 1\\
0 & 1 &  & multiply & 2 &  & \\
\midrule
0 & 0 & 1 & Entry 1 & 0 & 0 & 2\\
\bottomrule}{}\hss}
\PrWith{\ENset}{}{}{Next, taking the radius as the first term, the versed sine of the one-part arc (\Fr{1}{2} of the third term) as a third term, and the first entry (\Fr{2}{2} of the third term) also as a third term, multiply the two third-term values together and divide by the first term to obtain the fifth term, namely $\tfrac{2}{2^{2}}$ of the fifth term (\emph{KL}), as the quantity to be subtracted; subtracting this from the first entry gives \Fr{2}{2} of the third term minus $\tfrac{2}{2^{2}}$ of the fifth term as the second entry. Doubling the versed sine of the one-part arc gives \Fr{2}{2} of the third term (the sum of \emph{DM} and \emph{JF}) as the constant additive quantity (added in the exact same way whenever finding a whole-arc versed sine from any fractional sub-arc); adding this to the second entry gives \Fr{4}{2} of the third term minus $\tfrac{2}{2^{2}}$ of the fifth term, which forms the third entry and is the term-expression for the versed sine of the two-part whole arc.}{81.72mm}{\TabPiece{81.72mm}{[The versed sine of two parts; Book 4, leaf 3 front]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedleft\arraybackslash}p{11.23mm}>{\raggedleft\arraybackslash}p{11.84mm}>{\raggedleft\arraybackslash}p{11.70mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.91mm}>{\raggedleft\arraybackslash}p{11.84mm}>{\raggedleft\arraybackslash}p{11.70mm}}{\toprule \TabHead{1st term} & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2^2}$\unskip\break\ignorespaces 5th term} &  & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2^2}$\unskip\break\ignorespaces 5th term}\\[2pt]\midrule
0 & 1 &  & Entry 1 & 2 & 0\\
0 & 2 &  & subtract &  & 2\\
\midrule
0 & 0 & 2 & Entry 2 & 2 & −2\\
 &  &  & add & 2 & \\
\midrule
 &  &  & Entry 3 & 4 & −2\\
\bottomrule}{}}
\Pr{}{}{Another rule: Take the radius as the first term of a continued proportion and the term-expression for the full chord of the two-part arc (see the preceding book) as the second term; finding the third-term value gives 4 of the third term minus \Fr{4}{4} of the fifth term (see the derivation of the term-expression for the full chord of the ten-part arc), and dividing this by 2 gives \Fr{4}{2} of the third term minus $\tfrac{4}{2\cdot 4}$ of the fifth term (which equals $\tfrac{2}{2^{2}}$ of the fifth term). This yields the exact same value as the preceding method, save that the progression of denominators and numerators is altered, making it less convenient than our primary method for recursively finding the versed sines of higher multi-part arcs.}
\Pr{}{}{Suppose one is given the term-expression for the versed sine of a given arc and seeks the term-expression for the versed sine of the doubled arc: the method is identical to the preceding, with the versed sine of the given arc standing for the versed sine of the one-part arc, and the versed sine of the doubled arc standing for the whole arc’s versed sine; subsequent cases follow this pattern.}
\HeadC{s25}{Three, four, and five parts}{Passages 93–96}{Three, four, and five parts}{}{三分　四分　五分全弧正矢率數}
\OrigHead{\SA{三分　四分　五分全弧正矢率數}}
\Guide{Each figure is unfolded over a line, and each expression follows from the two before it in four steps.}
\Pr{\AtKey{eP093}\Mk{mP093}{190}{190}{0}{0}}{\hyperlink{oP093}{\color{Ochre}93}}{Suppose an arc of a circle’s circumference is divided into 3 equal parts; name the circle’s radius the first term of a continued proportion, the versed sine of a one-part arc \Fr{1}{2} of the third term of the continued proportion, and the term-expression for the versed sine of the two-part arc as found in the preceding problem. What is the term-expression for the versed sine of the three-part whole arc?}
\FigWith{\ENset}{}{}{In the figure, \emph{A} is the center of the circle, lines such as \emph{AB} are radii, \emph{BCDE} is an arc of the circle’s circumference, arcs such as \emph{BC} are each \Fr{1}{3} of the arc (each is a one-part arc); \emph{BCD} is the two-part arc, \emph{CF} and \emph{EG} are both versed sines of a one-part arc, \emph{DH} is the versed sine of the two-part arc, and \emph{EI} is the versed sine of the three-part whole arc. Taking \emph{BH} as axis, unfold the planar figure \emph{BCDH} to the right into the planar figure \emph{BJKH}; then the respective pairs of figures \emph{BDH} and \emph{BKH}, \emph{BFL} and \emph{BML}, and \emph{BCD} and \emph{BJK} are pairwise equal, and the two angles at \emph{B} on either side of the line \emph{BH} are equal (\emph{ALH} and \emph{BLF}, as well as \emph{AKI} and \emph{BKH}, are pairs of right triangles formed by two intersecting straight lines, so they are similar; the two angles at \emph{B} must equal the two angles at \emph{A}, and since the central angles at \emph{A} are equal to one another, the two angles at \emph{B} are automatically equal).}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-49.08,73.04) arc[start angle=123.9,end angle=180,radius=88];
\draw[line width=0.45pt] (0,0) -- (-49.08,73.04);
\draw[line width=0.45pt] (0,0) -- (-69.91,53.45);
\draw[line width=0.45pt] (0,0) -- (-83.35,28.21);
\draw[line width=0.45pt] (0,0) -- (-88,0);
\draw[line width=0.45pt] (-49.08,73.04) -- (-66.22,50.63);
\draw[line width=0.45pt] (-49.08,73.04) -- (-66.22,22.41);
\draw[line width=0.45pt] (-49.08,73.04) -- (-49.08,0);
\draw[line width=0.45pt] (-49.08,73.04) -- (-83.35,28.21);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-49.08,73.04) -- (-69.91,53.45);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-69.91,53.45) -- (-83.35,28.21);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-83.35,28.21) -- (-88,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-83.35,28.21) -- (-47.17,28.21);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-83.35,28.21) -- (-83.35,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-47.17,28.21) -- (-49.08,16.61);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-49.08,73.04) -- (-44.44,44.83);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-44.44,44.83) -- (-49.08,16.61);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-44.44,44.83) -- (-49.08,44.83);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-53.73,28.21) -- (-53.73,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] plot[smooth] coordinates {(-49.08,73.04) (-48.58,71.53) (-48.11,70) (-47.67,68.47) (-47.26,66.93) (-46.87,65.38) (-46.51,63.82) (-46.18,62.26) (-45.88,60.7) (-45.61,59.12) (-45.36,57.55) (-45.14,55.97) (-44.96,54.38) (-44.8,52.79) (-44.67,51.2) (-44.57,49.61) (-44.49,48.02) (-44.45,46.42) (-44.44,44.83) (-44.45,43.23) (-44.49,41.64) (-44.57,40.04) (-44.67,38.45) (-44.8,36.86) (-44.96,35.27) (-45.14,33.69) (-45.36,32.11) (-45.61,30.53) (-45.88,28.96) (-46.18,27.39) (-46.51,25.83) (-46.87,24.28) (-47.26,22.73) (-47.67,21.19) (-48.11,19.65) (-48.58,18.13) (-49.08,16.61)};
\node[inner sep=0pt] at (1.86,-2.22) {\FE{A}};
\node[inner sep=0pt] at (-49.08,75.94) {\FE{B}};
\node[inner sep=0pt] at (-72.42,54.9) {\FE{C}};
\node[inner sep=0pt] at (-86.16,28.96) {\FE{D}};
\node[inner sep=0pt] at (-89.86,-2.22) {\FE{E}};
\node[inner sep=0pt] at (-64.23,48.96) {\FE{F}};
\node[inner sep=0pt] at (-83.1,-2.89) {\FE{G}};
\node[inner sep=0pt] at (-67.21,19.69) {\FE{H}};
\node[inner sep=0pt] at (-48.33,-2.8) {\FE{I}};
\node[inner sep=0pt] at (-41.54,44.83) {\FE{J}};
\node[inner sep=0pt] at (-46.66,15.21) {\FE{K}};
\node[inner sep=0pt] at (-60.93,43.22) {\FE{L}};
\node[inner sep=0pt] at (-50.85,43.06) {\FE{M}};
\node[inner sep=0pt] at (-44.27,28.21) {\FE{N}};
\node[inner sep=0pt] at (-55.16,30.26) {\FE{O}};
\node[inner sep=0pt] at (-54.48,-2.8) {\FE{P}};
\node[inner sep=0pt] at (-47.7,30.18) {\FE{Q}};
\end{tikzpicture}}{\textbf{Figure 19.} The versed sine \emph{EI} of three parts. The part \emph{BCDH} is unfolded to the right over the line \emph{BH}.\enspace{\color{Faint}Book 4, leaf 4 front}}{98}
\Pr{}{}{Consequently, when the line \emph{BD} is unfolded to the right as the line \emph{BK}, it necessarily falls along the line \emph{BI}, and \emph{DK} is double the versed sine of the two-part arc. From point \emph{D} draw the line \emph{DN} parallel to \emph{AE}, and taking the length of the versed sine \emph{JM} of the one-part arc, draw the line \emph{OP} parallel to and at that distance from \emph{BI}. Then \emph{DKN} and \emph{ADE} are similar triangles (the two angles at \emph{A} and \emph{D} are angles that face each other between two parallel lines and so are necessarily equal; furthermore, figure \emph{JKM} is similar and equal to figure \emph{DEG}, so since \emph{MK} and \emph{DG} are parallel, \emph{JK} and \emph{DE} must also be parallel; hence angle \emph{DKN} and angle \emph{ADE} are likewise corresponding angles between two parallel lines and must be equal; with two angles equal, the remaining angle is necessarily equal, so the triangles are similar), and \emph{KNQ} and \emph{DEG} are likewise similar triangles (\emph{KNQ} is similar to \emph{JKM}, and therefore is also similar to \emph{DEG}).}
\Pr{}{}{Suppose now we have the radius (such as \emph{AB}) and the respective term-expressions of the versed sine of the one-part arc (such as \emph{CF}, \emph{EG}, and \emph{JM}) and the versed sine of the two-part arc (\emph{DH} and \emph{HK}), and seek the term-expression of the versed sine of the three-part arc (\emph{EI}).}
\PrWith{\ENset}{}{}{Method: Set out the term-expression for the versed sine of the two-part arc and multiply it by 2, obtaining \Fr{8}{2} of the third term minus $\tfrac{4}{2^{2}}$ of the fifth term (\emph{DK}, which equals \emph{DN}) as the first entry.}{56.00mm}{\TabPiece{56.00mm}{[The versed sine of two parts, doubled; Book 4, leaf 5 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.32mm}>{\raggedleft\arraybackslash}p{12.38mm}>{\raggedleft\arraybackslash}p{12.23mm}}{\toprule  & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2^2}$\unskip\break\ignorespaces 5th term}\\[2pt]\midrule
 & 4 & −2\\
multiply & 2 & \\
\midrule
Entry 1 & 8 & −4\\
\bottomrule}{}}
\Pr{\AtKey{eP094}\Mk{mP094}{191}{192}{0}{0}}{\hyperlink{oP094}{\color{Ochre}94}}{Next, taking the radius as the first term, the term-expression for the versed sine of the one-part arc (\Fr{1}{2} of the third term) as a third term, and the first entry also as a third term, multiply the third-term values together and divide by the first term to obtain the fifth term, namely $\tfrac{8}{2^{2}}$ of the fifth term minus $\tfrac{4}{2^{3}}$ of the seventh term (\emph{NQ}); or, equivalently, shift the term-expressions of the first entry down by two term indices (shifting the third term down to the fifth term and the fifth term down to the seventh term, which is equivalent to multiplying by the third term and dividing by the first term; subsequent cases follow this pattern), which yields the exact same result (for the explanation, see the earlier derivation of the term-expression for the full chord of the four-part whole arc). This is the quantity to be subtracted; subtracting it from the first entry gives \Fr{8}{2} of the third term, minus $\tfrac{12}{2^{2}}$ of the fifth term, plus $\tfrac{4}{2^{3}}$ of the seventh term (\emph{DQ}) as the second entry.}
\PrWith{\ENset}{}{}{Next, subtract the versed sine of the one-part arc, \Fr{1}{2} of the third term (\emph{JM}, which equals \emph{OQ}), obtaining \Fr{7}{2} of the third term, minus $\tfrac{12}{2^{2}}$ of the fifth term, plus $\tfrac{4}{2^{3}}$ of the seventh term (\emph{DO}, which equals \emph{GP}) as the third entry. Doubling the term-expression for the versed sine of the one-part arc gives \Fr{2}{2} of the third term (the sum of \emph{EG} and \emph{IP}); adding this gives \Fr{9}{2} of the third term, minus $\tfrac{12}{2^{2}}$ of the fifth term, plus $\tfrac{4}{2^{3}}$ of the seventh term (\emph{EI}) as the fourth entry, which is the term-expression for the versed sine of the three-part whole arc (in this problem, once \emph{DQ}, which equals \emph{GI}, is found, simply adding a single \emph{EG} would already give \emph{EI}; however, because that would differ from the uniform subtraction-and-addition pattern of the preceding and following problems, one first subtracts \emph{JM} and then adds the sum of \emph{EG} and \emph{IP} in order to preserve uniformity).}{72.68mm}{\TabPiece{72.68mm}{[The versed sine of three parts; Book 4, leaf 5 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.89mm}>{\raggedleft\arraybackslash}p{11.74mm}>{\raggedleft\arraybackslash}p{12.38mm}>{\raggedleft\arraybackslash}p{12.23mm}>{\raggedleft\arraybackslash}p{12.23mm}}{\toprule  & \TabHead{1st term} & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2^2}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2^3}$\unskip\break\ignorespaces 7th term}\\[2pt]\midrule
 & 0 & 1 &  & \\
 & 0 & 8 & −4 & \\
\midrule
 & 0 & 0 & 8 & \\
 & 0 & 0 & 0 & −4\\
\midrule
 & 0 & 0 & 8 & −4\\
 &  &  &  & \\
Entry 1 &  & 8 & −4 & \\
subtract &  &  & 8 & −4\\
\midrule
Entry 2 &  & 8 & −12 & +4\\
subtract &  & 1 &  & \\
\midrule
Entry 3 &  & 7 & −12 & +4\\
add &  & 2 &  & \\
\midrule
Entry 4 &  & 9 & −12 & +4\\
\bottomrule}{}}
\Pr{}{}{Suppose an arc of a circle’s circumference is divided into 4 equal parts; name the circle’s radius the first term of a continued proportion, the versed sine of a one-part arc \Fr{1}{2} of the third term of the continued proportion, and the term-expressions for the versed sine of the two-part arc and three-part arc as found in the preceding problems. What is the term-expression for the versed sine of the four-part whole arc?}
\FigWith{\ENset}{}{}{In the figure, \emph{A} is the center of the circle, lines such as \emph{AB} are radii, \emph{BCDEF} is an arc of the circle’s circumference, arcs such as \emph{BC} are each \Fr{1}{4} of the arc (each is a one-part arc); the arc \emph{BCD} is the two-part arc, the arc \emph{BCE} is the three-part arc, \emph{DG} and \emph{FH} are both versed sines of a one-part arc, \emph{DI} is the versed sine of the two-part arc, \emph{EJ} is the versed sine of the three-part arc, and \emph{FK} is the versed sine of the four-part whole arc. Taking \emph{BJ} as axis, unfold the planar figure \emph{BDEJ} to the right into the planar figure \emph{BLMJ}; then the respective pairs of figures \emph{BIN} and \emph{BNO}, \emph{BDI} and \emph{BLO}, \emph{NJEG} and \emph{NJMP}, and \emph{DEG} and \emph{LMP} are pairwise equal.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-40.87,86.86) arc[start angle=115.2,end angle=180,radius=96];
\draw[line width=0.45pt] (0,0) -- (-40.87,86.86);
\draw[line width=0.45pt] (0,0) -- (-63.49,72.01);
\draw[line width=0.45pt] (0,0) -- (-81.06,51.44);
\draw[line width=0.45pt] (0,0) -- (-92.19,26.78);
\draw[line width=0.45pt] (0,0) -- (-96,0);
\draw[line width=0.45pt] (-40.87,86.86) -- (-68.44,43.43);
\draw[line width=0.45pt] (-40.87,86.86) -- (-60.97,17.71);
\draw[line width=0.45pt] (-40.87,86.86) -- (-40.87,0);
\draw[line width=0.45pt] (-44.69,26.78) -- (-44.69,0);
\draw[line width=0.45pt] (-40.87,86.86) -- (-81.06,51.44);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-81.06,51.44) -- (-92.19,26.78);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-92.19,26.78) -- (-96,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-92.19,26.78) -- (-77.84,49.4);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-92.19,26.78) -- (-92.19,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-92.19,26.78) -- (-27.16,26.78);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-55.82,35.42) -- (-25.93,35.42);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-29.74,35.42) -- (-29.74,8.64);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-25.93,35.42) -- (-29.74,8.64);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-40.87,86.86) -- (-25.93,35.42);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-27.16,26.78) -- (-29.74,8.64);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] plot[smooth] coordinates {(-25.93,35.42) (-25.93,34.67) (-25.94,33.92) (-25.96,33.16) (-25.98,32.41) (-26,31.66) (-26.04,30.9) (-26.08,30.15) (-26.12,29.4) (-26.17,28.64) (-26.23,27.89) (-26.29,27.14) (-26.36,26.39) (-26.43,25.64) (-26.51,24.89) (-26.6,24.14) (-26.69,23.39) (-26.78,22.64) (-26.89,21.9) (-27,21.15) (-27.11,20.41) (-27.23,19.66) (-27.36,18.92) (-27.49,18.18) (-27.63,17.44) (-27.77,16.7) (-27.92,15.96) (-28.08,15.22) (-28.24,14.48) (-28.41,13.75) (-28.58,13.01) (-28.76,12.28) (-28.95,11.55) (-29.14,10.82) (-29.33,10.09) (-29.53,9.37) (-29.74,8.64)};
\node[inner sep=0pt] at (1.86,-2.22) {\FE{A}};
\node[inner sep=0pt] at (-40.87,89.76) {\FE{B}};
\node[inner sep=0pt] at (-65.71,73.87) {\FE{C}};
\node[inner sep=0pt] at (-83.68,52.66) {\FE{D}};
\node[inner sep=0pt] at (-95.04,27.29) {\FE{E}};
\node[inner sep=0pt] at (-98.05,-2.05) {\FE{F}};
\node[inner sep=0pt] at (-76.29,47.19) {\FE{G}};
\node[inner sep=0pt] at (-92.19,-2.9) {\FE{H}};
\node[inner sep=0pt] at (-70.51,41.7) {\FE{I}};
\node[inner sep=0pt] at (-61.72,14.91) {\FE{J}};
\node[inner sep=0pt] at (-39.88,-2.73) {\FE{K}};
\node[inner sep=0pt] at (-23.21,36.42) {\FE{L}};
\node[inner sep=0pt] at (-28.75,5.92) {\FE{M}};
\node[inner sep=0pt] at (-57.31,33.29) {\FE{N}};
\node[inner sep=0pt] at (-42.25,37.39) {\FE{O}};
\node[inner sep=0pt] at (-28.54,37.5) {\FE{P}};
\node[inner sep=0pt] at (-24.36,27.53) {\FE{Q}};
\node[inner sep=0pt] at (-46.82,25.29) {\FE{R}};
\node[inner sep=0pt] at (-45.44,-2.8) {\FE{S}};
\node[inner sep=0pt] at (-27.75,25.11) {\FE{T}};
\node[inner sep=0pt] at (-38.91,28.16) {\FE{U}};
\end{tikzpicture}}{\textbf{Figure 20.} The versed sine \emph{FK} of four parts. The part \emph{BDEJ} is unfolded over the line \emph{BJ}.\enspace{\color{Faint}Book 4, leaf 6 back}}{112}
\Pr{}{}{Furthermore, from point \emph{E} draw the line \emph{EQ} parallel to \emph{AF}, and taking the length of the versed sine \emph{LP} of the one-part arc, draw the line \emph{RS} parallel to and at that distance from \emph{BK}. Then \emph{EMQ} and \emph{EAF}, as well as \emph{MQT} and \emph{EFH}, are respectively similar triangles (for the explanation, see above), and \emph{RT} equals \emph{LO} (\emph{RU} equals \emph{LP}, and \emph{UT} equals \emph{OP}; hence the sum of \emph{RU} and \emph{UT} also equals the sum of \emph{LP} and \emph{OP}).}
\Pr{\AtKey{eP095}\Mk{mP095}{193}{193}{0}{0}}{\hyperlink{oP095}{\color{Ochre}95}}{Suppose now we have the radius (such as \emph{AB}) and the respective term-expressions of the versed sine of the one-part arc (such as \emph{FH}) and the versed sines of the two-part arc and the three-part arc (\emph{DI} and \emph{EJ}), and seek the term-expression of the four-part whole-arc versed sine (\emph{FK}).}
\Pr{}{}{Method: Set out the term-expression for the versed sine of the three-part arc and multiply it by 2, obtaining \Fr{18}{2} of the third term, minus $\tfrac{24}{2^{2}}$ of the fifth term, plus $\tfrac{8}{2^{3}}$ of the seventh term (\emph{EM}, which equals \emph{EQ}) as the first entry. Next, write out the term-expressions of the first entry shifted down by two term indices, obtaining $\tfrac{18}{2^{2}}$ of the fifth term, minus $\tfrac{24}{2^{3}}$ of the seventh term, plus $\tfrac{8}{2^{4}}$ of the ninth term (\emph{QT}) as the quantity to be subtracted; subtracting this from the first entry gives \Fr{18}{2} of the third term, minus $\tfrac{42}{2^{2}}$ of the fifth term, plus $\tfrac{32}{2^{3}}$ of the seventh term, minus $\tfrac{8}{2^{4}}$ of the ninth term (\emph{ET}) as the second entry.}
\PrWith{\ENset}{}{}{Next, subtract the preceding term-expression for the versed sine of the two-part arc (\emph{LO}, namely \emph{DI}, which equals \emph{RT}), \Fr{4}{2} of the third term minus $\tfrac{2}{2^{2}}$ of the fifth term, obtaining \Fr{14}{2} of the third term, minus $\tfrac{40}{2^{2}}$ of the fifth term, plus $\tfrac{32}{2^{3}}$ of the seventh term, minus $\tfrac{8}{2^{4}}$ of the ninth term (\emph{ER}, which equals \emph{HS}) as the third entry. Doubling the term-expression for the versed sine of the one-part arc gives \Fr{2}{2} of the third term (the sum of \emph{FH} and \emph{KS}); adding this gives \Fr{16}{2} of the third term, minus $\tfrac{40}{2^{2}}$ of the fifth term, plus $\tfrac{32}{2^{3}}$ of the seventh term, minus $\tfrac{8}{2^{4}}$ of the ninth term (\emph{FK}) as the fourth entry, which is the term-expression for the versed sine of the four-part whole arc.}{73.60mm}{\TabPiece{73.60mm}{[The versed sine of four parts; Book 4, leaf 7 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.32mm}>{\raggedleft\arraybackslash}p{12.38mm}>{\raggedleft\arraybackslash}p{12.23mm}>{\raggedleft\arraybackslash}p{12.23mm}>{\raggedleft\arraybackslash}p{12.23mm}}{\toprule  & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2^2}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2^3}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{2^4}$\unskip\break\ignorespaces 9th term}\\[2pt]\midrule
 & 9 & −12 & +4 & \\
multiply & 2 &  &  & \\
\midrule
Entry 1 & 18 & −24 & +8 & \\
subtract &  & 18 & −24 & +8\\
\midrule
Entry 2 & 18 & −42 & +32 & −8\\
subtract & 4 & −2 &  & \\
\midrule
Entry 3 & 14 & −40 & +32 & −8\\
add & 2 &  &  & \\
\midrule
Entry 4 & 16 & −40 & +32 & −8\\
\bottomrule}{}}
\Pr{}{}{Suppose an arc of a circle’s circumference is divided into 5 equal parts; name the circle’s radius the first term of a continued proportion, the versed sine of a one-part arc \Fr{1}{2} of the third term of the continued proportion, and the term-expressions for the versed sine of the three-part arc and four-part arc as found in the preceding problems. What is the term-expression for the versed sine of the five-part whole arc?}
\FigWith{\ENset}{}{}{In the figure, \emph{A} is the center of the circle, lines such as \emph{AB} are radii, \emph{BCDE} is an arc of the circle’s circumference, arcs such as \emph{BF} are each \Fr{1}{5} of it (each is a one-part arc); \emph{BFC} is the three-part arc, \emph{BCD} is the four-part arc, \emph{CG} and \emph{EH} are both versed sines of a one-part arc, \emph{CI} is the versed sine of the three-part arc, \emph{DJ} is the versed sine of the four-part arc, and \emph{EK} is the versed sine of the five-part whole arc. Taking \emph{BJ} as axis, unfold the planar figure \emph{BCDJ} to the right into the planar figure \emph{BLMJ}; all the triangles and irregular quadrilaterals inside the left and right figures are pairwise equal (see the preceding problems).}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-33.38,94.26) arc[start angle=109.5,end angle=180,radius=100];
\draw[line width=0.45pt] (0,0) -- (-33.38,94.26);
\draw[line width=0.45pt] (0,0) -- (-88.13,47.26);
\draw[line width=0.45pt] (0,0) -- (-96.99,24.36);
\draw[line width=0.45pt] (0,0) -- (-100,0);
\draw[line width=0.45pt] (-33.38,94.26) -- (-65.18,34.95);
\draw[line width=0.45pt] (-33.38,94.26) -- (-53.67,13.48);
\draw[line width=0.45pt] (-33.38,94.26) -- (-33.38,0);
\draw[line width=0.45pt] (-10.36,26.96) -- (-10.36,2.6);
\draw[line width=0.45pt] (-36.39,24.36) -- (-36.39,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-33.38,94.26) -- (-88.13,47.26);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-88.13,47.26) -- (-96.99,24.36);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-96.99,24.36) -- (-100,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-96.99,24.36) -- (-85.48,45.83);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-96.99,24.36) -- (-96.99,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-96.99,24.36) -- (-7.67,24.36);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-33.38,94.26) -- (-7.34,26.96);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-7.34,26.96) -- (-10.36,2.6);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-50.29,26.96) -- (-7.34,26.96);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] plot[smooth] coordinates {(-33.38,94.26) (-32.02,92.73) (-30.68,91.17) (-29.38,89.59) (-28.11,87.98) (-26.88,86.34) (-25.68,84.68) (-24.51,82.99) (-23.38,81.28) (-22.29,79.55) (-21.23,77.79) (-20.2,76.02) (-19.21,74.22) (-18.26,72.4) (-17.35,70.56) (-16.47,68.71) (-15.64,66.84) (-14.84,64.95) (-14.08,63.04) (-13.36,61.12) (-12.68,59.19) (-12.04,57.24) (-11.44,55.28) (-10.88,53.31) (-10.36,51.32) (-9.88,49.33) (-9.44,47.33) (-9.04,45.32) (-8.69,43.3) (-8.37,41.27) (-8.1,39.24) (-7.87,37.2) (-7.68,35.16) (-7.53,33.11) (-7.43,31.06) (-7.36,29.01) (-7.34,26.96)};
\node[inner sep=0pt] at (2.51,-1.45) {\FE{A}};
\node[inner sep=0pt] at (-33.38,97.16) {\FE{B}};
\node[inner sep=0pt] at (-57.2,85.51) {\FE{F}};
\node[inner sep=0pt] at (-90.76,48.48) {\FE{C}};
\node[inner sep=0pt] at (-99.84,24.87) {\FE{D}};
\node[inner sep=0pt] at (-102.05,-2.05) {\FE{E}};
\node[inner sep=0pt] at (-83.33,44.03) {\FE{G}};
\node[inner sep=0pt] at (-96.99,-2.9) {\FE{H}};
\node[inner sep=0pt] at (-66.58,32.53) {\FE{I}};
\node[inner sep=0pt] at (-54.66,10.76) {\FE{J}};
\node[inner sep=0pt] at (-32.63,-2.8) {\FE{K}};
\node[inner sep=0pt] at (-4.54,27.71) {\FE{L}};
\node[inner sep=0pt] at (-11.02,-2.15) {\FE{M}};
\node[inner sep=0pt] at (-4.91,23.88) {\FE{N}};
\node[inner sep=0pt] at (-9.16,29.04) {\FE{O}};
\node[inner sep=0pt] at (-8.23,22.87) {\FE{P}};
\node[inner sep=0pt] at (-38.52,22.87) {\FE{Q}};
\node[inner sep=0pt] at (-37.14,-2.8) {\FE{R}};
\node[inner sep=0pt] at (-34.92,28.8) {\FE{S}};
\end{tikzpicture}}{\textbf{Figure 21.} The versed sine \emph{EK} of five parts. The part \emph{BCDJ} is unfolded over the line \emph{BJ}.\enspace{\color{Faint}Book 4, leaf 8 back}}{119}
\Pr{\AtKey{eP096}\Mk{mP096}{194}{195}{0}{0}}{\hyperlink{oP096}{\color{Ochre}96}}{From \emph{D} draw a line parallel to \emph{AE}, cutting the line \emph{LM} at \emph{N} and cutting the line \emph{OM} at \emph{P}; then \emph{DMN} and \emph{ADE}, as well as \emph{MNP} and \emph{DEH}, are respectively similar triangles (see the preceding problems). Furthermore, taking the distance \emph{LO}, draw the line \emph{QR} parallel to and at that distance from \emph{BK}; then \emph{LS} equals \emph{PQ} (see the preceding problems).}
\Pr{}{}{Suppose now we have the radius (such as \emph{AB}) and the respective term-expressions of the versed sine of the one-part arc (such as \emph{EH}) and the versed sines of the three-part arc and the four-part arc (\emph{CI} and \emph{DJ}), and seek the term-expression of the five-part whole-arc versed sine (\emph{EK}).}
\Pr{}{}{Method: Set out the term-expression for the versed sine of the four-part arc and multiply it by 2, obtaining 32 parts of the third term (with denominators as before), minus 80 parts of the fifth term, plus 64 parts of the seventh term, minus 16 parts of the ninth term (\emph{DM}) as the first entry. Next, write out the term-expressions of the first entry shifted down by two term indices, obtaining 32 parts of the fifth term, minus 80 parts of the seventh term, plus 64 parts of the ninth term, minus 16 parts of the eleventh term (the denominator of the eleventh term is 2⁵, and for every subsequent term the denominator has one more factor 2) as the quantity to be subtracted (\emph{NP}); subtracting this from the first entry gives 32 parts of the third term, minus 112 parts of the fifth term, plus 144 parts of the seventh term, minus 80 parts of the ninth term, plus 16 parts of the eleventh term (\emph{DP}) as the second entry.}
\Pr{}{}{Next, subtract the term-expression for the versed sine of the three-part arc (\emph{CI}, which equals both \emph{LS} and \emph{PQ}), 9 parts of the third term, minus 12 parts of the fifth term, plus 4 parts of the seventh term, obtaining 23 parts of the third term, minus 100 parts of the fifth term, plus 140 parts of the seventh term, minus 80 parts of the ninth term, plus 16 parts of the eleventh term (\emph{DQ}, which equals \emph{HR}) as the third entry. Doubling the versed sine of the one-part arc gives 2 parts of the third term (the sum of \emph{EH} and \emph{KR}); adding this gives 25 parts of the third term, minus 100 parts of the fifth term, plus 140 parts of the seventh term, minus 80 parts of the ninth term, plus 16 parts of the eleventh term (\emph{EK}) as the fourth entry, which is the term-expression for the versed sine of the five-part whole arc.}
\TabRow{\TabPiece{164.00mm}{[The versed sine of five parts; Book 4, leaf 9 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.32mm}>{\raggedleft\arraybackslash}p{21.38mm}>{\raggedleft\arraybackslash}p{21.23mm}>{\raggedleft\arraybackslash}p{21.23mm}>{\raggedleft\arraybackslash}p{21.23mm}>{\raggedleft\arraybackslash}p{22.91mm}}{\toprule  & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2^2}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2^3}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{2^4}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{2^5}$\unskip\break\ignorespaces 11th term}\\[2pt]\midrule
 & 16 & −40 & +32 & −8 & \\
multiply & 2 &  &  &  & \\
\midrule
Entry 1 & 32 & −80 & +64 & −16 & \\
subtract &  & 32 & −80 & +64 & −16\\
\midrule
Entry 2 & 32 & −112 & +144 & −80 & +16\\
subtract & 9 & −12 & +4 &  & \\
\midrule
Entry 3 & 23 & −100 & +140 & −80 & +16\\
add & 2 &  &  &  & \\
\midrule
Entry 4 & 25 & −100 & +140 & −80 & +16\\
\bottomrule}{}\hss}
\Pr{}{}{Note: This recursive layer-by-layer addition-and-subtraction method closely parallels the recursive method for finding multi-part full-chord term-expressions by adding and subtracting across alternate sub-arcs. Next, we set forth the method by which, from the versed-sine term-expressions of two fractional-part arcs, one finds the product-part arc’s versed-sine term-expression.}
\HeadC{s26}{Ten parts}{Passage 97}{Ten parts}{}{十分全弧正矢率數}
\OrigHead{\SA{十分全弧正矢率數}}
\Guide{Twice five parts, calculated in two tables.}
\Pr{\AtKey{eP097}\Mk{mP097}{196}{197}{0}{0}}{\hyperlink{oP097}{\color{Ochre}97}}{Suppose the circle’s radius is the first term of a continued proportion, the versed sine of a one-part arc is \Fr{1}{2} of the third term of the continued proportion, and the term-expressions for the versed sine of the two-part whole arc and the five-part whole arc are both as found in the preceding problems. What is the term-expression for the versed sine of the ten-part (the product of 2 and 5) whole arc?}
\FigWith{\ENset}{}{}{In the figure, \emph{A} is the center of the circle, lines such as \emph{AB} are radii, \emph{BCD} is the ten-part whole arc, \emph{BC} is a one-part arc, \emph{BCE} is the five-part arc, which is \Fr{1}{2} of the whole arc, \emph{CF} is the versed sine of the one-part arc, \emph{EG} is the versed sine of the five-part arc, and \emph{DH} is the versed sine of the whole arc.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-22.79,66.19) arc[start angle=109,end angle=180,radius=70];
\draw[line width=0.45pt] (0,0) -- (-22.79,66.19);
\draw[line width=0.45pt] (0,0) -- (-30.8,62.86);
\draw[line width=0.45pt] (0,0) -- (-56.99,40.65);
\draw[line width=0.45pt] (0,0) -- (-70,0);
\draw[line width=0.45pt] (-22.79,66.19) -- (-30.56,62.38);
\draw[line width=0.45pt] (-22.79,66.19) -- (-46.39,33.09);
\draw[line width=0.45pt] (-22.79,66.19) -- (-22.79,0);
\node[inner sep=0pt] at (1.86,-2.22) {\FE{A}};
\node[inner sep=0pt] at (-22.04,68.99) {\FE{B}};
\node[inner sep=0pt] at (-32.02,65.49) {\FE{C}};
\node[inner sep=0pt] at (-59.36,42.31) {\FE{E}};
\node[inner sep=0pt] at (-72.05,-2.05) {\FE{D}};
\node[inner sep=0pt] at (-32.85,60.77) {\FE{F}};
\node[inner sep=0pt] at (-47.84,30.58) {\FE{G}};
\node[inner sep=0pt] at (-22.79,-2.9) {\FE{H}};
\end{tikzpicture}}{\textbf{Figure 22.} The versed sine \emph{DH} of ten parts, taken as twice five.\enspace{\color{Faint}Book 4, leaf 10 front}}{91}
\Pr{}{}{Method: Take the radius \emph{AB} as the first term of the continued proportion and the term-expression for the versed sine \emph{EG} of the five-part arc as the third term of the continued proportion, and find the fifth-term value of the continued proportion (since the two-part arc versed-sine formula stops at the fifth term, higher terms are not needed). Next, multiply the preceding third-term expression and the newly found fifth-term expression respectively by the third-term and fifth-term coefficients of the versed sine of the two-part arc and subtract one from the other: one obtains directly the term-expression for the versed sine of the whole arc (if instead one took the term-expression for the versed sine of the two-part arc as the third term, found the fifth through seventeenth term-expressions, and then multiplied those resulting term-expressions by the respective coefficients of the versed sine of the five-part arc and added and subtracted them, the exact same result would be obtained).}
\Pr{}{}{For the calculation is set up by taking the five-part arc as the one-part arc and the ten-part whole arc as the two-part whole arc. Since the procedure does not differ from finding the term-expression for the full chord of the ten-part arc, we do not repeat the detailed steps, setting out only the quantities for addition, subtraction, multiplication, and division for reference; what is obtained in the second entry is the term-expression for the versed sine of the ten-part whole arc.}
\TabRow{\hss \TabPiece{164.00mm}{[The versed sine of five parts squared; Book 4, leaf 11 front]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{35.87mm}>{\centering\arraybackslash}p{8.95mm}>{\centering\arraybackslash}p{9.25mm}>{\centering\arraybackslash}p{10.19mm}>{\centering\arraybackslash}p{13.11mm}>{\centering\arraybackslash}p{13.11mm}>{\centering\arraybackslash}p{13.21mm}>{\centering\arraybackslash}p{13.21mm}>{\centering\arraybackslash}p{13.21mm}>{\centering\arraybackslash}p{13.21mm}}{\toprule  & \TabHead{1st term} & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2^2}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2^3}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{2^4}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{2^5}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{2^6}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{2^7}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{2^8}$\unskip\break\ignorespaces 17th term}\\[2pt]\midrule
 & 0 & 25 & −100 & +140 & −80 & +16 &  &  & \\
 & 0 & 25 & −100 & +140 & −80 & +16 &  &  & \\
\midrule
 &  & 0 & 625 & −2,500 & +3,500 & −2,000 & +400 &  & \\
 &  &  & 0 & −2,500 & +10,000 & −14,000 & +8,000 & −1,600 & \\
 &  &  &  & 0 & +3,500 & −14,000 & +19,600 & −11,200 & +2,240\\
 &  &  &  &  & 0 & −2,000 & +8,000 & −11,200 & +6,400\\
 &  &  &  &  &  & 0 & +400 & −1,600 & +2,240\\
\midrule
5th term &  &  & 625 & −5,000 & +17,000 & −32,000 & +36,400 & −25,600 & +10,880\\
multiply &  &  & 2 &  &  &  &  &  & \\
\midrule
5th term to be subtracted &  &  & 1,250 & −10,000 & +34,000 & −64,000 & +72,800 & −51,200 & +21,760\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The versed sine of ten parts]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.00mm}>{\centering\arraybackslash}p{14.60mm}>{\centering\arraybackslash}p{14.50mm}>{\centering\arraybackslash}p{16.42mm}>{\centering\arraybackslash}p{16.42mm}>{\centering\arraybackslash}p{16.42mm}>{\centering\arraybackslash}p{16.42mm}>{\centering\arraybackslash}p{16.42mm}>{\centering\arraybackslash}p{16.42mm}}{\toprule  & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2^2}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2^3}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{2^4}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{2^5}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{2^6}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{2^7}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{2^8}$\unskip\break\ignorespaces 17th term}\\[2pt]\midrule
3rd term & 25 & −100 & +140 & −80 & +16 &  &  & \\
multiply & 4 &  &  &  &  &  &  & \\
\midrule
Entry 1 & 100 & −400 & +560 & −320 & +64 &  &  & \\
subtract &  & 1,250 & −10,000 & +34,000 & −64,000 & +72,800 & −51,200 & +21,760\\
\midrule
Entry 2 & 100 & −1,650 & +10,560 & −34,320 & +64,064 & −72,800 & +51,200 & −21,760\\
\bottomrule}{}\hss}
\HeadC{s27}{A hundred parts}{Passages 98–101}{A hundred parts}{}{百分全弧正矢率數}
\OrigHead{\SA{百分全弧正矢率數}}
\Guide{The powers of the versed sine of ten parts fill several pages; the addition in eight steps follows.}
\Pr{\AtKey{eP098}}{\hyperlink{oP098}{\color{Ochre}98}}{Suppose the circle’s radius is the first term of a continued proportion, the versed sine of a one-part arc is \Fr{1}{2} of the third term of the continued proportion, and the term-expression for the versed sine of the ten-part whole arc is as found in the preceding problem. What is the term-expression for the versed sine of the hundred-part whole arc?}
\FigWith{\ENset}{}{}{In the figure, \emph{A} is the center of the circle, lines such as \emph{AB} are radii, \emph{BCD} is the hundred-part whole arc, \emph{BC} is a one-part arc, \emph{BCE} is the ten-part arc, which is \Fr{1}{10} of the whole arc, the versed sine of the arc \emph{BC} is the versed sine of the one-part arc, \emph{EF} is the versed sine of the ten-part arc, and \emph{DG} is the versed sine of the hundred-part whole arc.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-12.16,68.94) arc[start angle=100,end angle=180,radius=70];
\draw[line width=0.3pt] (-12.97,67.97) -- (-13.27,69.55);
\draw[line width=0.3pt] (-13.91,67.79) -- (-14.24,69.35);
\draw[line width=0.3pt] (-14.86,67.59) -- (-15.2,69.15);
\draw[line width=0.3pt] (-15.8,67.37) -- (-16.17,68.93);
\draw[line width=0.3pt] (-16.74,67.14) -- (-17.13,68.7);
\draw[line width=0.3pt] (-17.68,66.9) -- (-18.09,68.45);
\draw[line width=0.3pt] (-18.61,66.65) -- (-19.04,68.19);
\draw[line width=0.3pt] (-19.54,66.38) -- (-19.99,67.92);
\draw[line width=0.3pt] (-20.46,66.11) -- (-20.94,67.63);
\draw[line width=0.45pt] (0,0) -- (-12.16,68.94);
\draw[line width=0.45pt] (0,0) -- (-21.63,66.57);
\draw[line width=0.45pt] (0,0) -- (-70,0);
\draw[line width=0.45pt] (-12.16,68.94) -- (-21.42,65.93);
\draw[line width=0.45pt] (-12.16,68.94) -- (-12.16,0);
\node[inner sep=0pt] at (1.86,-2.22) {\FE{A}};
\node[inner sep=0pt] at (-10.1,70.99) {\FE{B}};
\node[inner sep=0pt] at (-13.74,72.31) {\FE{C}};
\node[inner sep=0pt] at (-22.86,69.2) {\FE{E}};
\node[inner sep=0pt] at (-72.05,-2.05) {\FE{D}};
\node[inner sep=0pt] at (-22.82,63.5) {\FE{F}};
\node[inner sep=0pt] at (-12.16,-2.9) {\FE{G}};
\end{tikzpicture}}{\textbf{Figure 23.} The versed sine \emph{DG} of a hundred parts. \emph{BC} is one of them, \emph{BE} are ten.\enspace{\color{Faint}Book 4, leaf 11 back}}{94}
\Pr{\AtKey{eP099}\Mk{mP099}{198}{199}{0}{0}}{\hyperlink{oP099}{\color{Ochre}99}}{Method: Take the radius \emph{AB} as the first term of the continued proportion and the term-expression for the versed sine \emph{EF} of the ten-part arc as the third term of the continued proportion, and find the term-expressions of the fifth, seventh, and successive odd terms of the continued proportion up to the seventeenth term. Next, multiply throughout all the quantities of the resulting terms by the aggregate coefficients of the respective terms of the versed sine of the ten-part arc, and add and subtract them entry by entry: one obtains directly the term-expression for the versed sine of the whole arc. For the calculation is set up by taking the ten-part arc as the one-part arc and the hundred-part whole arc as the ten-part whole arc.}
\PrWith{\ENset}{}{}{Because the procedure does not differ from finding the full chord of the hundred-part arc, we do not spell out the steps in prose but record their numerical tables; and for the thousand-part and ten-thousand-part arcs, even the figure is omitted.}{77.55mm}{\TabPiece{77.55mm}{[The versed sine of ten parts squared; Book 4, leaf 11 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{13.83mm}>{\raggedleft\arraybackslash}p{11.74mm}>{\raggedleft\arraybackslash}p{12.38mm}>{\raggedleft\arraybackslash}p{12.29mm}>{\raggedleft\arraybackslash}p{16.12mm}}{\toprule  & \TabHead{1st term} & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2^2}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2^3}$\unskip\break\ignorespaces 7th term}\\[2pt]\midrule
 & 0 & 100 & −1,650 & +10,560\\
 & 0 & 100 & −1,650 & +10,560\\
\midrule
 & 0 & 0 & 10,000 & −165,000\\
 &  &  &  & −165,000\\
\midrule
5th term &  &  & 10,000 & −330,000\\
\bottomrule}{}}
\TabRow{\TabPiece{164.00mm}{[The versed sine of ten parts squared, continued; Book 4, leaf 12 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\centering\arraybackslash}p{27.30mm}>{\centering\arraybackslash}p{29.22mm}>{\centering\arraybackslash}p{31.13mm}>{\centering\arraybackslash}p{31.13mm}>{\centering\arraybackslash}p{34.01mm}}{\toprule \TabHead{$\HFr{1}{2^4}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{2^5}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{2^6}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{2^7}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{2^8}$\unskip\break\ignorespaces 17th term}\\[2pt]\midrule
−34,320 & +64,064 & −72,800 & +51,200 & \\
−34,320 & +64,064 & −72,800 & +51,200 & \\
\midrule
+1,056,000 & −3,432,000 & +6,406,400 & −7,280,000 & +5,120,000\\
+2,722,500 & −17,424,000 & +56,628,000 & −105,705,600 & +120,120,000\\
+1,056,000 & −17,424,000 & +111,513,600 & −362,419,200 & +676,515,840\\
 & −3,432,000 & +56,628,000 & −362,419,200 & +1,177,862,400\\
 &  & +6,406,400 & −105,705,600 & +676,515,840\\
 &  &  & −7,280,000 & +120,120,000\\
 &  &  &  & +5,120,000\\
\midrule
+4,834,500 & −41,712,000 & +237,582,400 & −950,809,600 & +2,781,374,080\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The third, fourth, and fifth power; Book 4, leaf 12 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{19.96mm}>{\raggedleft\arraybackslash}p{20.60mm}>{\raggedleft\arraybackslash}p{22.05mm}>{\raggedleft\arraybackslash}p{24.34mm}>{\raggedleft\arraybackslash}p{29.13mm}>{\raggedleft\arraybackslash}p{33.92mm}}{\toprule \TabHead{1st term} & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2^2}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2^3}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{2^4}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{2^5}$\unskip\break\ignorespaces 11th term}\\[2pt]\midrule
0 & 100 & −1,650 & +10,560 & −34,320 & +64,064\\
0 & 0 & 10,000 & −330,000 & +4,834,500 & −41,712,000\\
\midrule
0 & 0 & 0 & 1,000,000 & −16,500,000 & +105,600,000\\
 &  &  &  & −33,000,000 & +544,500,000\\
 &  &  &  &  & +483,450,000\\
 &  & 7th term & 1,000,000 & −49,500,000 & +1,133,550,000\\
 &  &  &  &  & \\
0 & 100 & −1,650 & +10,560 & −34,320 & +64,064\\
0 & 0 & 0 & 1,000,000 & −49,500,000 & +1,133,550,000\\
\midrule
0 & 0 & 0 & 0 & 100,000,000 & −1,650,000,000\\
 &  &  &  &  & −4,950,000,000\\
 &  &  & 9th term & 100,000,000 & −6,600,000,000\\
 &  &  &  &  & \\
0 & 100 & −1,650 & +10,560 & −34,320 & +64,064\\
 & 0 & 0 & 0 & 100,000,000 & −6,600,000,000\\
\midrule
0 & 0 & 0 & 0 & 0 & 10,000,000,000\\
 &  &  &  & 11th term & 10,000,000,000\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The third, fourth, and fifth power, continued; Book 4, leaf 13 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{35.87mm}>{\raggedleft\arraybackslash}p{40.66mm}>{\raggedleft\arraybackslash}p{81.86mm}}{\toprule \TabHead{$\HFr{1}{2^6}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{2^7}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{2^8}$\unskip\break\ignorespaces 17th term}\\[2pt]\midrule
−72,800 & +51,200 & \\
+237,582,400 & −950,809,600 & \\
\midrule
−343,200,000 & +640,640,000 & −728,000,000\\
−3,484,800,000 & +11,325,600,000 & −21,141,120,000\\
−7,976,925,000 & +51,052,320,000 & −165,920,040,000\\
−4,171,200,000 & +68,824,800,000 & −440,478,720,000\\
 & +23,758,240,000 & −392,010,960,000\\
 &  & −95,080,960,000\\
−15,976,125,000 & +155,601,600,000 & −1,115,359,800,000\\
 &  & \\
−72,800 & +51,200 & \\
−15,976,125,000 & +155,601,600,000 & \\
\midrule
+10,560,000,000 & −34,320,000,000 & +64,064,000,000\\
+81,675,000,000 & −522,720,000,000 & +1,698,840,000,000\\
+113,355,000,000 & −1,870,357,500,000 & +11,970,288,000,000\\
 & −1,597,612,500,000 & +26,360,606,250,000\\
 &  & +15,560,160,000,000\\
+205,590,000,000 & −4,025,010,000,000 & +55,653,958,250,000\\
 &  & \\
−72,800 & +51,200 & \\
+205,590,000,000 & −4,025,010,000,000 & \\
\midrule
−165,000,000,000 & +1,056,000,000,000 & −3,432,000,000,000\\
−660,000,000,000 & +10,890,000,000,000 & −69,696,000,000,000\\
 & +20,559,000,000,000 & −339,223,300,000,000 [−339,223,500,000,000]\\
 &  & −402,501,000,000,000\\
−825,000,000,000 & +32,505,000,000,000 & −814,852,500,000,000\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The fourth and fifth power, a second time; Book 4, leaf 13 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{20.22mm}>{\raggedleft\arraybackslash}p{20.86mm}>{\raggedleft\arraybackslash}p{20.77mm}>{\raggedleft\arraybackslash}p{24.60mm}>{\raggedleft\arraybackslash}p{29.39mm}>{\raggedleft\arraybackslash}p{34.17mm}}{\toprule \TabHead{1st term} & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2^2}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2^3}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{2^4}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{2^5}$\unskip\break\ignorespaces 11th term}\\[2pt]\midrule
0 & 100 & −1,650 & +10,560 & −34,320 & +64,064\\
0 & 0 & 0 & 1,000,000 & −49,500,000 & +1,133,550,000\\
\midrule
0 & 0 & 0 & 0 & 100,000,000 & −1,650,000,000\\
 &  &  &  &  & −4,950,000,000\\
 &  &  & 9th term & 100,000,000 & −6,600,000,000\\
 &  &  &  &  & \\
0 & 100 & −1,650 & +10,560 & −34,320 & +64,064\\
0 & 0 & 0 & 0 & 100,000,000 & −6,600,000,000\\
\midrule
0 & 0 & 0 & 0 & 0 & 10,000,000,000\\
 &  &  &  & 11th term & 10,000,000,000\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The fourth and fifth power, a second time, continued; Book 4, leaf 14 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{38.53mm}>{\raggedleft\arraybackslash}p{43.31mm}>{\raggedleft\arraybackslash}p{45.23mm}}{\toprule \TabHead{$\HFr{1}{2^6}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{2^7}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{2^8}$\unskip\break\ignorespaces 17th term}\\[2pt]\midrule
−72,800 & +51,200 & \\
−15,976,125,000 & +155,601,600,000 & \\
\midrule
+10,560,000,000 & −34,320,000,000 & +64,064,000,000\\
+81,675,000,000 & −522,720,000,000 & +1,698,840,000,000\\
+113,355,000,000 & −1,870,357,500,000 & +11,970,288,000,000\\
 & −1,597,612,500,000 & +26,360,606,250,000\\
 &  & +15,560,160,000,000\\
+205,590,000,000 & −4,025,010,000,000 & +55,653,958,250,000\\
 &  & \\
−72,800 & +51,200 & \\
+205,590,000,000 & −4,025,010,000,000 & \\
\midrule
−165,000,000,000 & +1,056,000,000,000 & −3,432,000,000,000\\
−660,000,000,000 & +10,890,000,000,000 & −69,696,000,000,000\\
 & +20,559,000,000,000 & −339,223,500,000,000\\
 &  & −402,501,000,000,000\\
−825,000,000,000 & +32,505,000,000,000 & −814,852,500,000,000\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The sixth, seventh, and eighth power; Book 4, leaf 14 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{16.86mm}>{\raggedleft\arraybackslash}p{17.50mm}>{\raggedleft\arraybackslash}p{29.88mm}>{\raggedleft\arraybackslash}p{36.58mm}>{\raggedleft\arraybackslash}p{19.32mm}>{\raggedleft\arraybackslash}p{29.86mm}}{\toprule \TabHead{1st term} & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2^2}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2^3}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{2^4}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{2^5}$\unskip\break\ignorespaces 11th term}\\[2pt]\midrule
0 & 100 & −1,650 & −10,560 [+10,560] & −34,320 & +64,064\\
0 & 0 & 0 & 0 & 0 & 10,000,000,000\\
\midrule
0 & 0 & 0 & 0 & 0 & 0\\
 &  &  &  &  & 13th term\\
 &  &  &  &  & \\
0 & 100 & −165 [−1,650] & +10,560 & −34,320 & +64,064\\
0 & 0 & 0 & 0 & 0 & 0\\
\midrule
0 & 0 &  & 0 & 0 & 0\\
 &  &  &  &  & \\
0 & 100 & −165 [−1,650] & +10,560 & −34,320 & +64,064\\
0 & 0 & 0 & 0 & 0 & 0\\
\midrule
0 & 0 & 0 & 0 & 0 & 0\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The sixth, seventh, and eighth power, continued; Book 4, leaf 15 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{38.53mm}>{\raggedleft\arraybackslash}p{43.31mm}>{\raggedleft\arraybackslash}p{50.02mm}}{\toprule \TabHead{$\HFr{1}{2^6}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{2^7}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{2^8}$\unskip\break\ignorespaces 17th term}\\[2pt]\midrule
−72,800 & +51,200 & \\
−825,000,000,000 & +32,505,000,000,000 & \\
\midrule
1,000,000,000,000 & −16,500,000,000,000 & +105,600,000,000,000\\
 & −82,500,000,000,000 & +1,361,250,000,000,000\\
 &  & +3,250,500,000,000,000\\
1,000,000,000,000 & −99,000,000,000,000 & +4,717,350,000,000,000\\
 &  & \\
−72,800 & +51,200 & \\
1,000,000,000,000 & −99,000,000,000,000 & \\
\midrule
0 & 100,000,000,000,000 & −1,650,000,000,000,000\\
 &  & −9,900,000,000,000,000\\
15th term & 100,000,000,000,000 & −11,550,000,000,000,000\\
 &  & \\
−72,800 & 51,200 [+51,200] & \\
0 & 100,000,000,000,000 & \\
\midrule
0 & 0; 17th term: & 10,000,000,000,000,000\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP100}\Mk{mP100}{200}{200}{0}{0}}{\hyperlink{oP100}{\color{Ochre}100}}{Shown on the right is the tabular layout for squaring the third-term value and dividing by the first term to obtain the fifth-term value, multiplying the third-term value and the fifth-term value together and dividing by the first term to obtain the seventh-term value, and continuing successively up to the seventeenth-term value. Multiplying throughout all the quantities of the resulting terms by the aggregate coefficients of the respective terms of the versed sine of the ten-part arc to obtain the additive and subtractive quantities does not differ from the method for finding the full-chord term-expressions; we do not repeat those details here, setting out only the entry-by-entry addition-and-subtraction table.}
\TabRow{\TabPiece{164.00mm}{[The versed sine of a hundred parts: third to ninth terms; Book 4, leaf 15 back]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{11.91mm}>{\raggedleft\arraybackslash}p{14.53mm}>{\raggedleft\arraybackslash}p{35.17mm}>{\raggedleft\arraybackslash}p{28.11mm}>{\raggedleft\arraybackslash}p{65.07mm}}{\toprule  & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2^2}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2^3}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{2^4}$\unskip\break\ignorespaces 9th term}\\[2pt]\midrule
Entry 1 & 10,000 & +165,000 [−165,000] & +1,056,000 & −3,432,000\\
subtract &  & 16,500,000 & −544,500,000 & +7,976,925,000\\
\midrule
Entry 2 & 10,000 & −16,665,000 & +545,556,000 & −7,980,357,000\\
add &  &  & 10,560,000,000 & −522,720,000,000\\
\midrule
Entry 3 & 10,000 & −16,665,000 & +11,105,556,000 & −530,700,357,000\\
subtract &  &  &  & 3,432,000,000,000\\
\midrule
Entry 4 & 10,000 & −16,665,000 & +11,105,556,000 & −3,962,700,357,000\\
add &  &  &  & \\
\midrule
Entry 5 & 10,000 & −16,665,000 & +11,105,556,000 & −3,962,700,357,000\\
subtract &  &  &  & \\
\midrule
Entry 6 & 10,000 & −16,665,000 & +11,105,556,000 & −5,962,700,357,000 [−3,962,700,357,000]\\
add &  &  &  & \\
\midrule
Entry 7 & 10,000 & −16,665,000 & +11,105,556,000 & −3,962,700,357,000\\
subtract &  &  &  & \\
\midrule
Entry 8 & 10,000 & −16,665,000 & +11,105,556,000 & −3,962,700,357,000\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The versed sine of a hundred parts: eleventh and thirteenth terms; Book 4, leaf 16 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{15.79mm}>{\raggedleft\arraybackslash}p{45.23mm}>{\raggedleft\arraybackslash}p{51.93mm}}{\toprule  & \TabHead{$\HFr{1}{2^5}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{2^6}$\unskip\break\ignorespaces 13th term}\\[2pt]\midrule
{}[Entry 1] & +6,406,400 & +7,280,000 [−7,280,000]\\
{}[subtract] & −68,824,800,000 & +392,010,960,000\\
\midrule
{}[Entry 2] & +68,831,206,400 & −392,018,240,000\\
{}[add] & +11,970,288,000,000 & −168,707,880,000,000\\
\midrule
{}[Entry 3] & +12,039,119,206,400 & −169,099,898,240,000\\
{}[subtract] & −226,512,000,000,000 & +7,055,848,800,000,000\\
\midrule
{}[Entry 4] & +238,551,119,206,400 & −7,224,948,698,240,000\\
{}[add] & 640,640,000,000,000 & −52,852,800,000,000,000\\
\midrule
{}[Entry 5] & +879,191,119,206,400 & −60,077,748,698,240,000\\
{}[subtract] &  & 72,800,000,000,000,000\\
\midrule
{}[Entry 6] & +879,191,119,206,400 & −132,877,748,698,240,000\\
\midrule
{}[Entry 7] & +879,191,119,206,400 & −132,877,748,698,240,000\\
\midrule
{}[Entry 8] & +879,191,119,206,400 & −132,877,748,698,240,000\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The versed sine of a hundred parts: fifteenth and seventeenth terms; Book 4, leaf 16 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{15.79mm}>{\centering\arraybackslash}p{56.72mm}>{\centering\arraybackslash}p{61.51mm}}{\toprule  & \TabHead{$\HFr{1}{2^7}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{2^8}$\unskip\break\ignorespaces 17th term}\\[2pt]\midrule
{}[Entry 1] & +5,120,000 & −2,176,000\\
{}[subtract] & −1,568,835,840,000 & +4,589,267,232,000\\
\midrule
{}[Entry 2] & +1,568,840,960,000 & −4,589,269,408,000\\
{}[add] & +1,643,152,896,000,000 & −11,778,199,488,000,000\\
\midrule
{}[Entry 3] & +1,644,721,736,960,000 & −11,782,788,757,408,000\\
{}[subtract] & −138,138,343,200,000,000 & +1,910,043,847,140,000,000\\
\midrule
{}[Entry 4] & +139,783,064,936,960,000 & −1,921,826,635,897,408,000\\
{}[add] & +2,082,400,320,000,000,000 & −52,202,710,560,000,000,000\\
\midrule
{}[Entry 5] & +2,222,183,384,936,960,000 & −54,124,537,195,897,408,000\\
{}[subtract] & −7,207,200,000,000,000,000 & +343,423,080,000,000,000,000\\
\midrule
{}[Entry 6] & +9,429,383,384,936,960,000 & −397,547,617,195,897,408,000\\
{}[add] & 5,120,000,000,000,000,000 & −591,360,000,000,000,000,000\\
\midrule
{}[Entry 7] & +14,549,383,384,936,960,000 & −988,907,617,195,897,408,000\\
{}[subtract] &  & 217,600,000,000,000,000,000\\
\midrule
{}[Entry 8] & +14,549,383,384,936,960,000 & −1,206,507,617,195,897,408,000\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP101}\Mk{mP101}{201}{201}{0}{0}}{\hyperlink{oP101}{\color{Ochre}101}}{What is obtained in the eighth entry on the right is the term-expression for the versed sine of the hundred-part whole arc.}
\HeadC{s28}{A thousand and ten thousand parts}{Passages 102–105}{A thousand and ten thousand parts}{}{千分　萬分全弧正矢率數}
\OrigHead{\SA{千分　萬分全弧正矢率數}}
\Guide{Tables with numbers of up to fifty-four figures. A zero that is lost in the print runs through several of them.}
\Pr{\AtKey{eP102}\Mk{mP102}{202}{202}{0}{0}}{\hyperlink{oP102}{\color{Ochre}102}}{Suppose the circle’s radius is the first term of a continued proportion and the versed sine of a one-part arc is \Fr{1}{2} of the third term of the continued proportion; given the term-expression for the versed sine of the ten-part whole arc and the term-expression for the versed sine of the hundred-part whole arc (both found in the preceding problems), what is the term-expression for the versed sine of the thousand-part (the product of 10 parts and 100 parts) whole arc?}
\Pr{}{}{Method: Set up the calculation by taking the ten-part arc as the one-part arc and the thousand-part whole arc as the hundred-part whole arc. Taking the term-expression for the versed sine of the ten-part arc as the third term of the continued proportion to find the fifth, seventh, and successive odd term-expressions up to the seventeenth term has already been shown in the preceding problem, and multiplying throughout all the quantities of the resulting terms by the aggregate coefficients of the respective terms of the versed sine of the hundred-part arc does not differ from the method for finding the term-expression for the full chord of the thousand-part arc; neither is repeated in detail here, and only the entry-by-entry addition-and-subtraction table is set out below. Finding the term-expression for the versed sine of the ten-thousand-part arc follows this exact same rule.}
\TabRow{\TabPiece{164.00mm}{[The versed sine of a thousand parts: third to seventh terms; Book 4, leaf 17 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.89mm}>{\raggedleft\arraybackslash}p{41.43mm}>{\raggedleft\arraybackslash}p{38.53mm}>{\raggedleft\arraybackslash}p{50.02mm}}{\toprule  & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2^2}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2^3}$\unskip\break\ignorespaces 7th term}\\[2pt]\midrule
Entry 1 & 100,000 [1,000,000] & −16,500,000 & +105,600,000\\
subtract &  & 166,650,000,000 & −5,499,450,000,000\\
\midrule
Entry 2 & 100,000 [1,000,000] & −166,666,500,000 & +5,499,555,600,000\\
add &  &  & +11,105,556,000,000,000\\
\midrule
Entry 3 & 100,000 [1,000,000] & −166,666,500,000 & +11,111,055,555,600,000\\
subtract &  &  & \\
\midrule
Entry 4 & 100,000 [1,000,000] & −166,666,500,000 & +11,111,055,555,600,000\\
add &  &  & \\
\midrule
Entry 5 & 100,000 [1,000,000] & −166,666,500,000 & +11,111,055,555,600,000\\
subtract &  &  & \\
\midrule
Entry 6 & 100,000 [1,000,000] & −166,666,500,000 & +11,111,055,555,600,000\\
add &  &  & \\
\midrule
Entry 7 & 100,000 [1,000,000] & −166,666,500,000 & +11,111,055,555,600,000\\
subtract &  &  & \\
\midrule
Entry 8 & 100,000 [1,000,000] & −166,666,500,000 & +11,111,055,555,600,000\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The versed sine of a thousand parts: ninth and eleventh terms; Book 4, leaf 18 front]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.35mm}>{\centering\arraybackslash}p{43.57mm}>{\centering\arraybackslash}p{103.68mm}}{\toprule  & \TabHead{$\HFr{1}{2^4}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{2^5}$\unskip\break\ignorespaces 11th term}\\[2pt]\midrule
{}[Entry 1] & −343,200,000 & +640,640,000\\
{}[subtract] & +80,566,942,500,000 & −69,513,048,000,000 [−695,130,480,000,000]\\
\midrule
{}[Entry 2] & −80,567,285,700,000 & +69,513,688,640,000 [+695,131,120,640,000]\\
{}[add] & −549,725,022,000,000,000 & +12,588,703,003,800,000,000\\
\midrule
{}[Entry 3] & −549,805,589,285,700,000 & +12,588,772,517,488,640,000 [+12,589,398,134,920,640,000]\\
{}[subtract] & 396,270,035,700,000,000,000 & −26,153,822,356,200,000,000,000\\
\midrule
{}[Entry 4] & −396,819,841,289,285,700,000 & +26,166,411,128,717,488,640,000 [+26,166,411,754,334,920,640,000]\\
{}[add] &  & +8,791,911,192,064,000,000,000,000\\
\midrule
{}[Entry 5] & −396,819,841,289,285,700,000 & +8,818,077,603,192,717,488,640,000 [+8,818,077,603,818,334,920,640,000]\\
\midrule
{}[Entry 6] & −396,819,841,289,285,700,000 & +8,818,077,603,192,717,488,640,000 [+8,818,077,603,818,334,920,640,000]\\
\midrule
{}[Entry 7] & −396,819,841,289,285,700,000 & +8,818,077,603,192,717,488,640,000 [+8,818,077,603,818,334,920,640,000]\\
\midrule
{}[Entry 8] & −396,819,841,289,285,700,000 & +8,818,077,603,192,717,488,640,000 [+8,818,077,603,818,334,920,640,000]\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{74.44mm}{[The versed sine of a thousand parts: thirteenth term; Book 4, leaf 18 back]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.35mm}>{\raggedleft\arraybackslash}p{59.40mm}}{\toprule  & \TabHead{$\HFr{1}{2^6}$\unskip\break\ignorespaces 13th term}\\[2pt]\midrule
{}[Entry 1] & −728,000,000\\
{}[subtract] & +3,959,310,696,000,000\\
\midrule
{}[Entry 2] & −3,959,311,424,000,000\\
{}[add] & −177,423,750,850,500,000,000\\
\midrule
{}[Entry 3] & −177,427,710,161,924,000,000\\
{}[subtract] & +814,691,566,395,630,000,000,000\\
\midrule
{}[Entry 4] & −814,868,994,105,791,924,000,000\\
{}[add] & −725,332,673,345,280,000,000,000,000\\
\midrule
{}[Entry 5] & −726,147,542,339,385,791,924,000,000\\
{}[subtract] & 132,877,748,698,240,000,000,000,000,000\\
\midrule
{}[Entry 6] & −133,603,896,240,579,385,791,924,000,000\\
\midrule
{}[Entry 7] & −133,603,896,240,579,385,791,924,000,000\\
\midrule
{}[Entry 8] & −133,603,896,240,579,385,791,924,000,000\\
\bottomrule}{}\hfil \TabPiece{82.56mm}{[The versed sine of a thousand parts: fifteenth term; Book 4, leaf 19 front]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.35mm}>{\raggedleft\arraybackslash}p{67.51mm}}{\toprule  & \TabHead{$\HFr{1}{2^7}$\unskip\break\ignorespaces 15th term}\\[2pt]\midrule
{}[Entry 1] & +512,000,000\\
{}[subtract] & −15,845,241,984,000,000\\
\midrule
{}[Entry 2] & +15,845,242,496,000,000\\
{}[add] & +1,728,042,282,489,600,000,000\\
\midrule
{}[Entry 3] & +1,728,058,127,732,096,000,000\\
{}[subtract] & −15,949,908,563,928,570,000,000,000\\
\midrule
{}[Entry 4] & +15,951,636,622,056,302,096,000,000\\
{}[add] & +28,578,107,329,804,032,000,000,000,000\\
\midrule
{}[Entry 5] & +28,594,058,966,426,088,302,096,000,000\\
{}[subtract] & −13,154,897,121,125,760,000,000,000,000,000\\
\midrule
{}[Entry 6] & +13,183,491,180,092,186,088,302,096,000,000\\
{}[add] & 1,454,938,338,493,696,000,000,000,000,000,000\\
\midrule
{}[Entry 7] & +1,468,121,829,673,788,186,088,302,096,000,000\\
\midrule
{}[Entry 8] & +1,468,121,829,673,788,186,088,302,096,000,000\\
\bottomrule}{}}
\TabRow{\TabPiece{164.00mm}{[The versed sine of a thousand parts: seventeenth term; Book 4, leaf 19 back]}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.57mm}>{\raggedleft\arraybackslash}p{147.13mm}}{\toprule  & \TabHead{$\HFr{1}{2^8}$\unskip\break\ignorespaces 17th term}\\[2pt]\midrule
{}[Entry 1] & −217,600,000\\
{}[subtract] & +46,351,599,043,200,000\\
\midrule
{}[Entry 2] & −46,351,599,260,800,000\\
{}[add] & −12,386,690,719,048,800,000,000\\
\midrule
{}[Entry 3] & −12,386,737,070,648,060,800,000\\
{}[subtract] & +220,539,960,225,738,095,250,000,000\\
\midrule
{}[Entry 4] & −220,552,346,962,808,743,310,800,000\\
{}[add] & −716,411,081,463,133,056,000,000,000,000\\
\midrule
{}[Entry 5] & −716,631,633,810,095,864,743,310,800,000\\
{}[subtract] & +626,830,847,821,642,464,000,000,000,000,000\\
\midrule
{}[Entry 6] & +627,547,479,455,452,559,864,743,310,800,000 [−627,547,479,455,452,559,864,743,310,800,000]\\
{}[add] & −168,045,378,096,021,888,000,000,000,000,000,000\\
\midrule
{}[Entry 7] & −168,672,925,575,477,340,559,864,743,310,800,000\\
{}[subtract] & 12,065,076,171,958,974,080,000,000,000,000,000,000\\
\midrule
{}[Entry 8] & −12,233,749,097,534,451,420,559,864,743,310,800,000\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP103}\Mk{mP103}{203}{203}{0}{0}}{\hyperlink{oP103}{\color{Ochre}103}}{What is obtained in the eighth entry on the right is the term-expression for the versed sine of the thousand-part whole arc.}
\PrWith{\ENset}{\AtKey{eP104}\Mk{mP104}{204}{204}{0}{0}}{\hyperlink{oP104}{\color{Ochre}104}}{Suppose the circle’s radius is the first term of a continued proportion and the versed sine of a one-part arc is \Fr{1}{2} of the third term of the continued proportion; given the term-expression for the versed sine of the ten-part whole arc and the term-expression for the versed sine of the thousand-part whole arc (both found in the preceding problems), what is the term-expression for the versed sine of the ten-thousand-part (the product of 10 parts and 1,000 parts) whole arc?}{56.00mm}{\TabPiece{56.00mm}{[The versed sine of ten thousand parts: third term; Book 4, leaf 20 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.89mm}>{\raggedleft\arraybackslash}p{19.95mm}}{\toprule  & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term}\\[2pt]\midrule
Entry 1 & 100,000,000\\
subtract & \\
\midrule
Entry 2 & 100,000,000\\
add & \\
\midrule
Entry 3 & 100,000,000\\
subtract & \\
\midrule
Entry 4 & 100,000,000\\
add & \\
\midrule
Entry 5 & 100,000,000\\
subtract & \\
\midrule
Entry 6 & 100,000,000\\
add & \\
\midrule
Entry 7 & 100,000,000\\
subtract & \\
\midrule
Entry 8 & 100,000,000\\
\bottomrule}{}}
\TabRow{\TabPiece{164.00mm}{[The versed sine of ten thousand parts: fifth and seventh terms; Book 4, leaf 20 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{15.79mm}>{\raggedleft\arraybackslash}p{84.72mm}>{\raggedleft\arraybackslash}p{57.88mm}}{\toprule  & \TabHead{$\HFr{1}{2^2}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2^3}$\unskip\break\ignorespaces 7th term}\\[2pt]\midrule
{}[Entry 1] & −1,650,000,000 & +10,560,000,000\\
{}[subtract] & −1,666,665,000,000,000 [+1,666,665,000,000,000] & −54,999,945,000,000,000\\
\midrule
{}[Entry 2] & −1,666,666,650,000,000 & +54,999,955,560,000,000\\
{}[add] &  & 11,111,055,555,600,000,000,000\\
\midrule
{}[Entry 3] & −1,666,666,650,000,000 & +11,111,110,555,555,560,000,000\\
\midrule
{}[Entry 4] & −1,666,666,650,000,000 & +11,111,110,555,555,560,000,000\\
\midrule
{}[Entry 5] & −1,666,666,650,000,000 & +11,111,110,555,555,560,000,000\\
\midrule
{}[Entry 6] & −1,666,666,650,000,000 & +11,111,110,555,555,560,000,000\\
\midrule
{}[Entry 7] & −1,666,666,650,000,000 & +11,111,110,555,555,560,000,000\\
\midrule
{}[Entry 8] & −1,666,666,650,000,000 & +11,111,110,555,555,560,000,000\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The versed sine of ten thousand parts: ninth term; Book 4, leaf 21 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{15.79mm}>{\raggedleft\arraybackslash}p{76.83mm}}{\toprule  & \TabHead{$\HFr{1}{2^4}$\unskip\break\ignorespaces 9th term}\\[2pt]\midrule
{}[Entry 1] & −34,320,000,000\\
{}[subtract] & +805,749,194,250,000,000\\
\midrule
{}[Entry 2] & −805,749,228,570,000,000\\
{}[add] & −549,997,250,002,200,000,000,000\\
\midrule
{}[Entry 3] & −549,998,055,751,428,570,000,000\\
{}[subtract] & 39,681,984,128,928,570,000,000,000,000\\
\midrule
{}[Entry 4] & −39,682,534,126,984,321,428,570,000,000\\
\midrule
{}[Entry 5] & −39,682,534,126,984,321,428,570,000,000\\
\midrule
{}[Entry 6] & −39,682,534,126,984,321,428,570,000,000\\
\midrule
{}[Entry 7] & −39,682,534,126,984,321,428,570,000,000\\
\midrule
{}[Entry 8] & −39,682,534,126,984,321,428,570,000,000\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The versed sine of ten thousand parts: eleventh term; Book 4, leaf 21 back]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.35mm}>{\raggedleft\arraybackslash}p{147.64mm}}{\toprule  & \TabHead{$\HFr{1}{2^5}$\unskip\break\ignorespaces 11th term}\\[2pt]\midrule
{}[Entry 1] & +64,064,000,000\\
{}[subtract] & −6,951,993,048,000,000,000\\
\midrule
{}[Entry 2] & +6,951,993,112,064,000,000\\
{}[add] & +12,594,937,025,050,380,000,000,000\\
\midrule
{}[Entry 3] & +12,594,943,977,043,492,064,000,000\\
{}[subtract] & −2,619,010,952,509,285,620,000,000,000,000\\
\midrule
{}[Entry 4] & +2,619,023,547,453,262,663,492,064,000,000\\
{}[add] & +88,180,776,031,927,174,886,400,000,000,000,000 [+88,180,776,038,183,349,206,400,000,000,000,000]\\
\midrule
{}[Entry 5] & +88,183,395,055,474,628,149,063,492,064,000,000 [+88,183,395,061,730,802,469,063,492,064,000,000]\\
\midrule
{}[Entry 6] & +88,183,395,055,474,628,149,063,492,064,000,000 [+88,183,395,061,730,802,469,063,492,064,000,000]\\
\midrule
{}[Entry 7] & +88,183,395,055,474,628,149,063,492,064,000,000 [+88,183,395,061,730,802,469,063,492,064,000,000]\\
\midrule
{}[Entry 8] & +88,183,395,055,474,628,149,063,492,064,000,000 [+88,183,395,061,730,802,469,063,492,064,000,000]\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The versed sine of ten thousand parts: thirteenth term; Book 4, leaf 22 front]}{\TabType{\ENset}{7.4}{9.5}{7.2}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.12mm}>{\centering\arraybackslash}p{150.78mm}}{\toprule  & \TabHead{$\HFr{1}{2^6}$\unskip\break\ignorespaces 13th term}\\[2pt]\midrule
{}[Entry 1] & −72,800,000,000\\
{}[subtract] & +39,597,027,069,600,000,000\\
\midrule
{}[Entry 2] & −39,597,027,142,400,000,000\\
{}[add] & −177,511,612,438,210,050,000,000,000\\
\midrule
{}[Entry 3] & −177,511,652,035,237,192,400,000,000\\
{}[subtract] & +81,582,191,170,664,247,063,000,000,000,000\\
\midrule
{}[Entry 4] & −81,582,368,682,316,282,300,192,400,000,000\\
{}[add] & −7,274,914,022,633,991,928,128,000,000,000,000,000 [−7,274,914,023,150,126,309,528,000,000,000,000,000]\\
\midrule
{}[Entry 5] & −7,274,995,605,002,674,244,410,300,192,400,000,000 [−7,274,995,605,518,808,625,810,300,192,400,000,000]\\
{}[subtract] & +136,603,896,240,579,385,791,924,000,000,000,000,000,000 [+133,603,896,240,579,385,791,924,000,000,000,000,000,000]\\
\midrule
{}[Entry 6] & −133,611,171,236,184,388,466,168,410,300,192,400,000,000 [−133,611,171,236,184,904,600,549,810,300,192,400,000,000]\\
\midrule
{}[Entry 7] & −133,611,171,236,184,388,466,168,410,300,192,400,000,000 [−133,611,171,236,184,904,600,549,810,300,192,400,000,000]\\
\midrule
{}[Entry 8] & −133,611,171,236,184,388,466,168,410,300,192,400,000,000 [−133,611,171,236,184,904,600,549,810,300,192,400,000,000]\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[The versed sine of ten thousand parts: fifteenth term; Book 4, leaf 22 back]}{\TabType{\ENset}{7.4}{9.5}{7.2}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.08mm}>{\centering\arraybackslash}p{150.82mm}}{\toprule  & \TabHead{$\HFr{1}{2^7}$\unskip\break\ignorespaces 15th term}\\[2pt]\midrule
{}[Entry 1] & +51,200,000,000\\
{}[subtract] & −158,468,108,198,400,000,000\\
\midrule
{}[Entry 2] & +158,468,108,249,600,000,000\\
{}[add] & +1,728,898,022,140,248,960,000,000,000\\
\midrule
{}[Entry 3] & +1,728,898,180,608,357,209,600,000,000\\
{}[subtract] & −1,597,203,829,387,787,835,357,000,000,000,000\\
\midrule
{}[Entry 4] & +1,597,205,558,285,968,443,714,209,600,000,000\\
{}[add] & +286,631,612,491,779,281,968,243,200,000,000,000,000 [+286,631,612,512,114,976,595,403,200,000,000,000,000]\\
\midrule
{}[Entry 5] & +286,633,209,697,337,567,936,686,914,209,600,000,000 [+286,633,209,717,673,262,563,846,914,209,600,000,000]\\
{}[subtract] & −13,226,785,727,817,359,193,400,476,000,000,000,000,000,000\\
\midrule
{}[Entry 6] & +13,227,072,361,027,056,530,968,412,686,914,209,600,000,000 [+13,227,072,361,027,076,866,663,039,846,914,209,600,000,000]\\
{}[add] & +146,812,182,967,378,818,608,830,209,600,000,000,000,000,000,000\\
\midrule
{}[Entry 7] & +146,825,410,039,739,845,665,361,178,012,686,914,209,600,000,000 [+146,825,410,039,739,845,685,696,872,639,846,914,209,600,000,000]\\
\midrule
{}[Entry 8] & +146,825,410,039,739,845,665,361,178,012,686,914,209,600,000,000 [+146,825,410,039,739,845,685,696,872,639,846,914,209,600,000,000]\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[The versed sine of ten thousand parts: seventeenth term; Book 4, leaf 23 front]}{\TabType{\ENset}{7.4}{9.5}{7.2}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.04mm}>{\centering\arraybackslash}p{150.86mm}}{\toprule  & \TabHead{$\HFr{1}{2^8}$\unskip\break\ignorespaces 17th term}\\[2pt]\midrule
{}[Entry 1] & −21,760,000,000\\
{}[subtract] & +463,561,883,104,320,000,000\\
\midrule
{}[Entry 2] & −463,561,883,126,080,000,000\\
{}[add] & −12,392,824,702,282,904,880,000,000,000\\
\midrule
{}[Entry 3] & −12,392,825,165,844,788,006,080,000,000\\
{}[subtract] & +22,084,594,879,885,532,520,122,025,000,000,000\\
\midrule
{}[Entry 4] & −22,084,607,272,710,698,364,910,031,080,000,000\\
{}[add] & −7,185,432,580,155,593,827,412,025,600,000,000,000,000 [−7,185,432,580,665,379,755,920,805,600,000,000,000,000]\\
\midrule
{}[Entry 5] & −7,185,454,664,762,866,538,110,390,510,031,080,000,000 [−7,185,454,665,272,652,466,619,170,510,031,080,000,000]\\
{}[subtract] & +630,256,339,930,497,165,565,532,681,400,000,000,000,000,000\\
\midrule
{}[Entry 6] & −630,263,525,385,161,928,432,070,791,790,510,031,080,000,000 [−630,263,525,385,162,438,217,999,300,570,510,031,080,000,000]\\
{}[add] & −16,956,807,132,732,253,549,319,889,208,800,000,000,000,000,000,000\\
\midrule
{}[Entry 7] & −16,957,437,396,257,638,711,248,321,279,591,790,510,031,080,000,000 [−16,957,437,396,257,638,711,758,107,208,100,570,510,031,080,000,000]\\
{}[subtract] & +122,337,490,975,344,514,205,598,647,433,108,000,000,000,000,000,000,000\\
\midrule
{}[Entry 8] & −122,354,448,412,740,771,844,309,895,754,387,591,790,510,031,080,000,000 [−122,354,448,412,740,771,844,310,405,540,316,100,570,510,031,080,000,000]\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP105}\Mk{mP105}{205}{205}{0}{0}}{\hyperlink{oP105}{\color{Ochre}105}}{What is obtained in the eighth entry on the right is the term-expression for the versed sine of the ten-thousand-part whole arc.}
\HeadC{s29}{From the versed sines of many parts to the arc}{Passages 106–110}{From the versed sines of many parts to the arc}{}{弧背求正矢率數法解}
\OrigHead{\SA{弧背求正矢率數法解}}
\Guide{The same passage to the limit as in Book 3. The divisors are now 12, 30, 56, 90, and so on, the products of two neighboring numbers.}
\Pr{\AtKey{eP106}\Mk{mP106}{206}{208}{0}{0}}{\hyperlink{oP106}{\color{Ochre}106}}{\textbf{Explanation of the method for finding the versed-sine term-expressions from the arc length.} The term-expressions for finding the versed sine from the arc length are likewise obtained by taking the term-expressions for the versed sine of the hundred-part, thousand-part, and ten-thousand-part arcs and comparing them proportionally in succession, by the exact same method as for finding the full-chord term-expressions from the arc length; the proportional calculations are set out on the left.}
\Pr{}{}{Method: Take the third-term aggregate fractional coefficients of the hundred-part, thousand-part, and ten-thousand-part arcs as \Fr{1}{2} of the third term, and double them (removing the denominator 2 is equivalent to doubling) to serve as the full third term (taking 10,000 parts as the third term for the hundred-part arc, 1,000,000 parts as the third term for the thousand-part arc, and 100,000,000 parts as the third term for the ten-thousand-part arc) in order to find the fractional coefficients of the respective terms.}
\Pr{}{}{To find the fractional coefficient of the fifth term: Set out the third-term aggregate fractional coefficient of the hundred-part arc (10,000/2) and multiply it by the third term (10,000) to obtain the fifth-term fractional value (100,000,000/2) as the dividend; set out the fifth-term aggregate fractional coefficient of the hundred-part arc (16,665,000) and divide it by 2 to obtain the number (8,332,500) as the divisor; dividing the dividend by the divisor yields 12 parts (with decimal remainder .0012, inexact), for the explanation (see before). Next, set out the third-term aggregate fractional coefficient of the thousand-part arc (1,000,000/2) and multiply it by the third term (1,000,000) to obtain the fifth-term fractional value (1,000,000,000,000/2) as the dividend; set out the fifth-term aggregate fractional coefficient of the thousand-part arc (1,666,665 with 5 empty places) and divide it by 2 to obtain the number (8,333,325 with 4 empty places) as the divisor; dividing the dividend by the divisor yields 12 parts (with decimal remainder .000012, inexact).}
\Pr{}{}{Next, set out the third-term aggregate fractional coefficient of the ten-thousand-part arc (100,000,000/2) and multiply it by the third term (100,000,000) to obtain the fifth-term fractional value (10,000,000,000,000,000/2) as the dividend (truncating the last 6 places upon entering the calculation); set out the fifth-term aggregate fractional coefficient of the ten-thousand-part arc (1,666,666,650, truncating the last 6 places) and divide it by 2 to obtain the number (833,333,325) as the divisor; dividing the dividend by the divisor yields 12 parts (with decimal remainder .00000012, inexact).}
\PrWith{\ENset}{}{}{Accordingly, we establish the fifth term to be subtracted in finding the versed sine from the arc length as \Fr{1}{2}, and \Fr{1}{12} of that: $\tfrac{1}{2\cdot 12}$.}{56.00mm}{\TabPiece{56.00mm}{[The versed sine from the arc, as far as the fifth term; Book 4, leaf 24 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{12.38mm}>{\raggedleft\arraybackslash}p{12.23mm}}{\toprule \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2\cdot12}$\unskip\break\ignorespaces 5th term}\\[2pt]\midrule
1 & −1\\
\bottomrule}{}}
\Pr{}{}{To find the fractional coefficient of the seventh term: Set out the fifth-term aggregate fractional coefficient of the hundred-part arc (16,665,000) and multiply it by the third term to obtain the seventh-term fractional value (16,665 with 7 empty places) as the dividend; set out the seventh-term aggregate fractional coefficient of the hundred-part arc (11,105,556,000) and divide it by 2 to obtain the number (5,552,778,000) as the divisor; dividing the dividend by the divisor yields 30 parts (with decimal remainder .012, inexact). Next, set out the fifth-term aggregate fractional coefficient of the thousand-part arc (1,666,665 with 5 empty places) and multiply it by the third term to obtain the seventh-term fractional value (16,666,650,000, truncating the last 7 places) as the dividend; set out the seventh-term aggregate fractional coefficient of the thousand-part arc (1,111,105,555, truncating the last 7 places) and divide it by 2 to obtain the number (555,552,778) as the divisor; dividing the dividend by the divisor yields 30 parts (with decimal remainder .00012, inexact).}
\Pr{}{}{Next, set out the fifth-term aggregate fractional coefficient of the ten-thousand-part arc (166,666,665 with 7 empty places) and multiply it by the third term to obtain the seventh-term fractional value (16,666,666,500, truncating the last 13 places) as the dividend; set out the seventh-term aggregate fractional coefficient of the ten-thousand-part arc (1,111,111,055, truncating the last 13 places) and divide it by 2 to obtain the number (555,555,527) as the divisor; dividing the dividend by the divisor yields 30 parts (with decimal remainder .0000012, inexact).}
\PrWith{\ENset}{\AtKey{eP107}\Mk{mP107}{209}{209}{0}{0}}{\hyperlink{oP107}{\color{Ochre}107}}{Accordingly, we establish the seventh term to be added in finding the versed sine from the arc length as \Fr{1}{2}, \Fr{1}{12} of that, and \Fr{1}{30} of that: $\tfrac{1}{2\cdot 12\cdot 30}$.}{56.00mm}{\TabPiece{56.00mm}{[As far as the seventh term; Book 4, leaf 25 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{12.38mm}>{\raggedleft\arraybackslash}p{12.23mm}>{\raggedleft\arraybackslash}p{14.25mm}}{\toprule \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2\cdot12}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2\cdot12\cdot30}$\unskip\break\ignorespaces 7th term}\\[2pt]\midrule
1 & −1 & +1\\
\bottomrule}{}}
\Pr{}{}{To find the fractional coefficient of the ninth term: Set out the seventh-term aggregate fractional coefficient of the hundred-part arc (11,105,556,000) and multiply it by the third term to obtain the ninth-term fractional value (11,105,556,000, truncating the last 4 places) as the dividend; set out the ninth-term aggregate fractional coefficient of the hundred-part arc (396,270,035, truncating the last 4 places) and divide it by 2 to obtain the number (198,135,017) as the divisor; dividing the dividend by the divisor yields 56 parts (with decimal remainder .05, inexact). Next, set out the seventh-term aggregate fractional coefficient of the thousand-part arc (11,111,055,555, truncating the last 6 places) and multiply it by the third term to obtain the ninth-term fractional value (11,111,055,555, truncating the last 12 places) as the dividend; set out the ninth-term aggregate fractional coefficient of the thousand-part arc (396,819,841, truncating the last 12 places) and divide it by 2 to obtain the number (198,409,920) as the divisor; dividing the dividend by the divisor yields 56 parts (with decimal remainder .0005, inexact).}
\Pr{}{}{Next, set out the seventh-term aggregate fractional coefficient of the ten-thousand-part arc (11,111,110,555, truncating the last 12 places) and multiply it by the third term to obtain the ninth-term fractional value (11,111,110,555, truncating the last 20 places) as the dividend; set out the ninth-term aggregate fractional coefficient of the ten-thousand-part arc (396,825,341, truncating the last 20 places) and divide it by 2 to obtain the number (198,412,670) as the divisor; dividing the dividend by the divisor yields 56 parts (with decimal remainder .000005, inexact).}
\PrWith{\ENset}{}{}{Accordingly, we establish the ninth term to be subtracted in finding the versed sine from the arc length as \Fr{1}{2}, \Fr{1}{12} of that, \Fr{1}{30} of that, and \Fr{1}{56} of that: $\tfrac{1}{2\cdot 12\cdot 30\cdot 56}$.}{61.51mm}{\TabPiece{61.51mm}{[As far as the ninth term; Book 4, leaf 25 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{12.38mm}>{\raggedleft\arraybackslash}p{12.23mm}>{\raggedleft\arraybackslash}p{14.25mm}>{\raggedleft\arraybackslash}p{14.25mm}}{\toprule \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2\cdot12}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2\cdot12\cdot30}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 9th term}\\[2pt]\midrule
1 & −1 & +1 & −1\\
\bottomrule}{}}
\Pr{}{}{To find the fractional coefficient of the eleventh term: Set out the ninth-term aggregate fractional coefficient of the hundred-part arc (39,627,003,570, truncating the last 2 places) and multiply it by the third term to obtain the eleventh-term fractional value (39,627,003,570, truncating the last 6 places) as the dividend; set out the eleventh-term aggregate fractional coefficient of the hundred-part arc (879,191,119, truncating the last 6 places) and divide it by 2 to obtain the number (439,595,559) as the divisor; dividing the dividend by the divisor yields 90 parts (with decimal remainder .14, inexact). Next, set out the ninth-term aggregate fractional coefficient of the thousand-part arc (39,681,984,128, truncating the last 10 places) and multiply it by the third term to obtain the eleventh-term fractional value (39,681,984,128, truncating the last 16 places) as the dividend; set out the eleventh-term aggregate fractional coefficient of the thousand-part arc (881,807,760, truncating the last 16 places) and divide it by 2 to obtain the number (440,903,880) as the divisor; dividing the dividend by the divisor yields 90 parts (with decimal remainder .0014, inexact).}
\Pr{}{}{Next, set out the ninth-term aggregate fractional coefficient of the ten-thousand-part arc (39,682,534,126, truncating the last 18 places) and multiply it by the third term to obtain the eleventh-term fractional value (39,682,534,126, truncating the last 26 places) as the dividend; set out the eleventh-term aggregate fractional coefficient of the ten-thousand-part arc (881,833,950, truncating the last 26 places) and divide it by 2 to obtain the number (440,916,975) as the divisor; dividing the dividend by the divisor yields 90 parts (with decimal remainder .000014, inexact).}
\PrWith{\ENset}{\AtKey{eP108}\Mk{mP108}{210}{210}{0}{0}}{\hyperlink{oP108}{\color{Ochre}108}}{Accordingly, we establish the eleventh term to be added in finding the versed sine from the arc length as \Fr{1}{2}, \Fr{1}{12} of that, \Fr{1}{30} of that, \Fr{1}{56} of that, and \Fr{1}{90} of that: $\tfrac{1}{2\cdot 12\cdot 30\cdot 56\cdot 90}$.}{78.55mm}{\TabPiece{78.55mm}{[As far as the eleventh term; Book 4, leaf 27 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{12.38mm}>{\raggedleft\arraybackslash}p{12.23mm}>{\raggedleft\arraybackslash}p{14.25mm}>{\raggedleft\arraybackslash}p{14.25mm}>{\raggedleft\arraybackslash}p{14.25mm}}{\toprule \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2\cdot12}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2\cdot12\cdot30}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term}\\[2pt]\midrule
1 & −1 & +1 & −1 & +1\\
\bottomrule}{}}
\Pr{}{}{To find the fractional coefficient of the thirteenth term: Set out the eleventh-term aggregate fractional coefficient of the hundred-part arc (8,971,911,192 [8,791,911,192], truncating 5 places) and multiply it by the third term to obtain the thirteenth-term fractional value (8,791,911,192, truncating the last 9 places) as the dividend; set out the thirteenth-term aggregate fractional coefficient of the hundred-part arc (132,877,748, truncating the last 9 places) and divide it by 2 to obtain the number (66,438,874) as the divisor; dividing the dividend by the divisor yields 132 parts (with decimal remainder .33, inexact).}
\Pr{}{}{Next, set out the eleventh-term aggregate fractional coefficient of the thousand-part arc (8,818,077,603, truncating the last 15 places) and multiply it by the third term to obtain the thirteenth-term fractional value (8,818,077,603, truncating the last 21 places) as the dividend; set out the thirteenth-term aggregate fractional coefficient of the thousand-part arc (133,603,896, truncating the last 21 places) and divide it by 2 to obtain the number (66,801,948) as the divisor; dividing the dividend by the divisor yields 132 parts (with decimal remainder .0033, inexact). Next, set out the eleventh-term aggregate fractional coefficient of the ten-thousand-part arc (88,183,395,055 [88,183,395,061], truncating the last 24 places) and multiply it by the third term to obtain the thirteenth-term fractional value (88,183,395,055 [88,183,395,061], truncating the last 32 places) as the dividend; set out the thirteenth-term aggregate fractional coefficient of the ten-thousand-part arc (1,336,111,712, truncating the last 32 places) and divide it by 2 to obtain the number (668,055,856) as the divisor; dividing the dividend by the divisor yields 132 parts (with decimal remainder .000033, inexact).}
\Pr{}{}{Accordingly, we establish the thirteenth term to be subtracted in finding the versed sine from the arc length as \Fr{1}{2}, \Fr{1}{12} of that, \Fr{1}{30} of that, \Fr{1}{56} of that, \Fr{1}{90} of that, and \Fr{1}{132} of that: $\tfrac{1}{2\cdot 12\cdot 30\cdot 56\cdot 90\cdot 132}$.}
\TabRow{\TabPiece{164.00mm}{[As far as the thirteenth term; Book 4, leaf 27 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{21.38mm}>{\raggedleft\arraybackslash}p{21.23mm}>{\raggedleft\arraybackslash}p{23.25mm}>{\raggedleft\arraybackslash}p{23.25mm}>{\raggedleft\arraybackslash}p{23.25mm}>{\raggedleft\arraybackslash}p{29.13mm}}{\toprule \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2\cdot12}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2\cdot12\cdot30}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term}\\[2pt]\midrule
1 & −1 & +1 & −1 & +1 & −1\\
\bottomrule}{}\hss}
\Pr{}{}{To find the fractional coefficient of the fifteenth term: Set out the thirteenth-term aggregate fractional coefficient of the hundred-part arc (13,287,774,869, truncating the last 7 places) and multiply it by the third term to obtain the fifteenth-term fractional value (13,287,774,869, truncating the last 11 places) as the dividend; set out the fifteenth-term aggregate fractional coefficient of the hundred-part arc (145,493,833, truncating the last 11 places) and divide it by 2 to obtain the number (72,746,916) as the divisor; dividing the dividend by the divisor yields 182 parts (with decimal remainder .65, inexact).}
\Pr{\AtKey{eP109}\Mk{mP109}{211}{211}{0}{0}}{\hyperlink{oP109}{\color{Ochre}109}}{Next, set out the thirteenth-term aggregate fractional coefficient of the thousand-part arc (133,603,896,240, truncating the last 18 places) and multiply it by the third term to obtain the fifteenth-term fractional value (133,603,896,240, truncating the last 24 places) as the dividend; set out the fifteenth-term aggregate fractional coefficient of the thousand-part arc (1,468,121,829, truncating the last 24 places) and divide it by 2 to obtain the number (734,060,914) as the divisor; dividing the dividend by the divisor yields 182 parts (with decimal remainder .0065, inexact). Next, set out the thirteenth-term aggregate fractional coefficient of the ten-thousand-part arc (13,361,117,123,618, truncating the last 28 places) and multiply it by the third term to obtain the fifteenth-term fractional value (13,361,117,123,618, truncating the last 36 places) as the dividend; set out the fifteenth-term aggregate fractional coefficient of the ten-thousand-part arc (146,825,410,039, truncating the last 36 places) and divide it by 2 to obtain the number (73,412,705,019) as the divisor; dividing the dividend by the divisor yields 182 parts (with decimal remainder .000065, inexact).}
\Pr{}{}{Accordingly, we establish the fifteenth term to be added in finding the versed sine from the arc length as \Fr{1}{2}, \Fr{1}{12} of that, \Fr{1}{30} of that, \Fr{1}{56} of that, \Fr{1}{90} of that, \Fr{1}{132} of that, and \Fr{1}{182} of that: $\tfrac{1}{2\cdot 12\cdot 30\cdot 56\cdot 90\cdot 132\cdot 182}$.}
\TabRow{\TabPiece{164.00mm}{[As far as the fifteenth term; Book 4, leaf 28 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{18.04mm}>{\raggedleft\arraybackslash}p{17.89mm}>{\raggedleft\arraybackslash}p{19.90mm}>{\raggedleft\arraybackslash}p{19.90mm}>{\raggedleft\arraybackslash}p{19.90mm}>{\raggedleft\arraybackslash}p{25.78mm}>{\raggedleft\arraybackslash}p{25.78mm}}{\toprule \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2\cdot12}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2\cdot12\cdot30}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56\cdot 90\cdot 132$\\[1pt]$\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term}\\[2pt]\midrule
1 & −1 & +1 & −1 & +1 & −1 & +1\\
\bottomrule}{}\hss}
\Pr{}{}{To find the fractional coefficient of the seventeenth term: Set out the fifteenth-term aggregate fractional coefficient of the hundred-part arc (145,493,833,849, truncating the last 8 places) and multiply it by the third term to obtain the seventeenth-term fractional value (145,493,833,849, truncating the last 12 places) as the dividend; set out the seventeenth-term aggregate fractional coefficient of the hundred-part arc (1,206,507,617, truncating the last 12 places) and divide it by 2 to obtain the number (603,253,808) as the divisor; dividing the dividend by the divisor yields 241 parts (with decimal remainder .1, inexact).}
\Pr{}{}{Next, set out the fifteenth-term aggregate fractional coefficient of the thousand-part arc (146,812,182,967, truncating the last 22 places) and multiply it by the third term to obtain the seventeenth-term fractional value (146,812,182,967, truncating the last 28 places) as the dividend; set out the seventeenth-term aggregate fractional coefficient of the thousand-part arc (1,223,374,909, truncating the last 28 places) and divide it by 2 to obtain the number (611,687,454) as the divisor; dividing the dividend by the divisor yields 240 parts (with decimal remainder .011, inexact). Next, set out the fifteenth-term aggregate fractional coefficient of the ten-thousand-part arc (146,825,410,039, truncating the last 36 places) and multiply it by the third term to obtain the seventeenth-term fractional value (146,825,410,039, truncating the last 44 places) as the dividend; set out the seventeenth-term aggregate fractional coefficient of the ten-thousand-part arc (1,223,544,484, truncating the last 44 places) and divide it by 2 to obtain the number (611,772,242) as the divisor; dividing the dividend by the divisor yields 240 parts (with decimal remainder .00011, inexact).}
\Pr{}{}{Accordingly, we establish the subtractive seventeenth term in finding the versed sine from the arc length as \Fr{1}{2}, \Fr{1}{12} of that, \Fr{1}{30} of that, \Fr{1}{56} of that, \Fr{1}{90} of that, \Fr{1}{132} of that, \Fr{1}{182} of that, and \Fr{1}{240} of that: $\tfrac{1}{2\cdot 12\cdot 30\cdot 56\cdot 90\cdot 132\cdot 182\cdot 240}$.}
\TabRow{\TabPiece{164.00mm}{[The versed sine from the arc, as far as the seventeenth term; Book 4, leaf 29 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{14.46mm}>{\raggedleft\arraybackslash}p{14.32mm}>{\raggedleft\arraybackslash}p{16.33mm}>{\raggedleft\arraybackslash}p{16.33mm}>{\raggedleft\arraybackslash}p{16.33mm}>{\raggedleft\arraybackslash}p{22.21mm}>{\raggedleft\arraybackslash}p{22.21mm}>{\raggedleft\arraybackslash}p{22.21mm}}{\toprule \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2\cdot12}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2\cdot12\cdot30}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56\cdot 90\cdot 132$\\[1pt]$\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56\cdot 90\cdot 132$\\[1pt]$\cdot 182\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term}\\[2pt]\midrule
1 & −1 & +1 & −1 & +1 & −1 & +1 & −1\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP110}\Mk{mP110}{212}{214}{0}{0}}{\hyperlink{oP110}{\color{Ochre}110}}{Once the fractional coefficients of all the terms have been obtained, we formulate the rule just as we did earlier for finding the full chord from the arc length: Take the radius as the first term of a continued proportion and the arc length as the second term of the continued proportion; find the third term and take \Fr{1}{2} of it as the initial value of the versed sine; next, from that initial value find the fifth-term fractional value and take \Fr{1}{12} of it as the fractional value to be subtracted; next, from that subtractive fifth-term fractional value find the seventh-term fractional value and take \Fr{1}{30} of it as the fractional value to be added; next, from that additive seventh-term fractional value find the ninth-term fractional value and take \Fr{1}{56} of it as the fractional value to be subtracted; next, from that subtractive ninth-term fractional value find the eleventh-term fractional value and take \Fr{1}{90} of it as the fractional value to be added; next, from that additive eleventh-term fractional value find the thirteenth-term fractional value and take \Fr{1}{132} of it as the fractional value to be subtracted; next, from that subtractive thirteenth-term fractional value find the fifteenth-term fractional value and take \Fr{1}{182} of it as the fractional value to be added; next, from that additive fifteenth-term fractional value find the seventeenth-term fractional value and take \Fr{1}{240} of it as the fractional value to be subtracted. Thereupon, add all the quantities to be added together with the initial value, add all the quantities to be subtracted together, and subtract the two totals from one another: one obtains directly the versed sine.}
\Pr{}{}{Furthermore, the denominator 2 is the product of 1 and 2; 12 is the product of 3 and 4; 30 is the product of 5 and 6; 56 is the product of 7 and 8; 90 is the product of 9 and 10; 132 is the product of 11 and 12; 182 is the product of 13 and 14; and 240 is the product of 15 and 16. Thus the third term divides by 1 and divides by 2, the fifth term divides by 3 and divides by 4, the seventh term divides by 5 and divides by 6, the ninth term divides by 7 and divides by 8, the eleventh term divides by 9 and divides by 10, the thirteenth term divides by 11 and divides by 12, the fifteenth term divides by 13 and divides by 14, and the seventeenth term divides by 15 and divides by 16, advancing successively by 1 at each step to form the divisors, by which standard one may extend the series to infinity, completely identical to finding from the arc length the full chord.}
\HeadC{s30}{The series turned around: the arc from the versed sine}{Passages 111–116a}{The series turned around: the arc from the versed sine}{}{正矢求弧背法解}
\OrigHead{\SA{正矢求弧背法解}}
\Guide{Twice the versed sine is a series of the square of the arc. It is inverted in tables, and a square root at the end gives the arc. The large numerators give way to the squares 1, 4, 9, and so on.}
\Pr{\AtKey{eP111}\Mk{mP111}{215}{217}{0}{0}}{\hyperlink{oP111}{\color{Ochre}111}}{\textbf{Explanation of the method for finding the arc length from the versed sine.} Method: Take the circle’s radius as the first term of a continued proportion, and double the aggregate term-expression for finding the versed sine from the arc length (removing throughout from above each term the shared denominator 2 is equivalent to doubling) to serve as the third-term value of the continued proportion; find the fifth, seventh, and higher odd term-expressions, and successively add back the missing term-expressions that were subtracted inside the third-term aggregate expression until a single whole third term remains on the right and one stops; this is the third term whose second term is the arc length.}
\Pr{}{}{Simultaneously, borrow one root separately to represent double the versed sine as a counterpart third term of the continued proportion, match it step by step against the preceding operations to find the corresponding terms, and add them successively up to the seventeenth term and stop: the resulting aggregate term-expression on the left is the aggregate term-expression of the third term whose second term is the arc length sought from the versed sine. Once that third term has been obtained, multiplying it by the first term and extracting the square root yields the second term, which is the arc length itself. Its structural principle is wholly identical to finding the arc length from the full chord, save only for one extra square-root extraction at the end. Since the procedures for finding the successive term-expressions and converting fractions to common denominators have all been detailed earlier, here we set out only the tabular layouts of the calculation on the left.}
\TabRow{\hss \TabPiece{164.00mm}{[Twice the versed sine as the third term; Book 4, leaf 31 back]}{\TabType{\ENset}{7.4}{9.5}{7.2}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.94mm}>{\raggedleft\arraybackslash}p{8.59mm}>{\raggedleft\arraybackslash}p{12.44mm}>{\raggedleft\arraybackslash}p{17.89mm}>{\raggedleft\arraybackslash}p{21.51mm}>{\raggedleft\arraybackslash}p{13.73mm}>{\raggedleft\arraybackslash}p{16.89mm}>{\raggedleft\arraybackslash}p{18.79mm}>{\raggedleft\arraybackslash}p{18.79mm}>{\centering\arraybackslash}p{2.88mm}>{\raggedleft\arraybackslash}p{10.56mm}}{\toprule  & \TabHead{$\HFr{1}{2}$\unskip\break\ignorespaces 3rd term} & \TabHead{$\HFr{1}{2\cdot12}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{2\cdot12\cdot30}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56\cdot 90\cdot 132$\\[1pt]$\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$2\cdot 12\cdot 30$\\[1pt]$\cdot 56\cdot 90\cdot 132$\\[1pt]$\cdot 182\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term} &  & \\[2pt]\midrule
versed sine & 1 & −1 & +1 & −1 & +1 & −1 & +1 & −1 &  & \\
\midrule
 & 3rd term & $1/12$ 5th term & $1/(12\cdot30)$ 7th term & $1/(12\cdot30\cdot56)$ 9th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term &  & c. 3rd term\\
3rd term & 1 & −1 & +1 & −1 & +1 & −1 & +1 & −1 & = & 1\\
\bottomrule}{c. = counterpart}\hss}
\Pr{}{}{Above is the layout taking double the versed sine as the third term: removing the denominator 2 above each term is identical to multiplying the numerator of each term by 2.}
\TabRow{\TabPiece{164.00mm}{[The fifth, seventh, and ninth terms; Book 4, leaf 32 front]}{\TabType{\ENset}{7.4}{9.5}{7.2}{0.55mm}}{>{\centering\arraybackslash}p{13.15mm}>{\centering\arraybackslash}p{19.34mm}>{\centering\arraybackslash}p{25.12mm}>{\centering\arraybackslash}p{28.74mm}>{\centering\arraybackslash}p{15.37mm}>{\centering\arraybackslash}p{15.37mm}>{\centering\arraybackslash}p{20.43mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{13.15mm}}{\toprule 
3rd term:\unskip\break\ignorespaces 1 & $1/12$ 5th term:\unskip\break\ignorespaces −1 & $1/(12\cdot30)$ 7th term:\unskip\break\ignorespaces +1 & $1/(12\cdot30\cdot56)$ 9th term:\unskip\break\ignorespaces −1 & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term:\unskip\break\ignorespaces +1 & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term:\unskip\break\ignorespaces −1 & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term:\unskip\break\ignorespaces +1 &  & 3rd term:\unskip\break\ignorespaces 1\\
3rd term:\unskip\break\ignorespaces 1 & 5th term:\unskip\break\ignorespaces −1 & 7th term:\unskip\break\ignorespaces +1 & 9th term:\unskip\break\ignorespaces −1 & 11th term:\unskip\break\ignorespaces +1 & 13th term:\unskip\break\ignorespaces −1 & 15th term:\unskip\break\ignorespaces +1 &  & 3rd term:\unskip\break\ignorespaces 1\\
\midrule
1 & −1 & +1 & −1 & +1 & −1 & +1 & = & 5th term:\unskip\break\ignorespaces 1\\
 & −1 & +2\,\Fr{1}{2} & −4\,\Fr{2}{3} & +7\,\Fr{1}{2} & −11 & +15\,\Fr{1}{6} &  & \\
 &  & +1 & −4\,\Fr{2}{3} & +14 & −33 & +66\,\Fr{11}{15} &  & \\
 &  &  & −1 & +7\,\Fr{1}{2} & −33 & +107\,\Fr{1}{4} &  & \\
 &  &  &  & +1 & −11 & +66\,\Fr{11}{15} &  & \\
 &  &  &  &  & −1 & +15\,\Fr{1}{6} &  & \\
 &  &  &  &  &  & +1 &  & \\
\midrule
5th term:\unskip\break\ignorespaces 1 & 7th term:\unskip\break\ignorespaces −2 & 9th term:\unskip\break\ignorespaces +4\,\Fr{1}{2} & 11th term:\unskip\break\ignorespaces −11\,\Fr{1}{3} & 13th term:\unskip\break\ignorespaces +31 & 15th term:\unskip\break\ignorespaces −90 & 17th term:\unskip\break\ignorespaces +273\,\Fr{1}{20} & = & 5th term:\unskip\break\ignorespaces 1\\
3rd term:\unskip\break\ignorespaces 1 & 5th term:\unskip\break\ignorespaces −1 & 7th term:\unskip\break\ignorespaces +1 & 9th term:\unskip\break\ignorespaces −1 & 11th term:\unskip\break\ignorespaces +1 & 13th term:\unskip\break\ignorespaces −1 &  &  & 3rd term:\unskip\break\ignorespaces 1\\
5th term:\unskip\break\ignorespaces 1 & 7th term:\unskip\break\ignorespaces −2 & 9th term:\unskip\break\ignorespaces +4\,\Fr{1}{2} & 11th term:\unskip\break\ignorespaces −11\,\Fr{1}{3} & 13th term:\unskip\break\ignorespaces +31 & 15th term:\unskip\break\ignorespaces −90 &  &  & 5th term:\unskip\break\ignorespaces 1\\
\midrule
1 & −1 & +1 & −1 & +1 & −1 &  & = & 7th term:\unskip\break\ignorespaces 1\\
 & −2 & +5 & −9\,\Fr{1}{3} & +15 & −22 &  &  & \\
 &  & +4\,\Fr{1}{2} & −21 & +63 & −148\,\Fr{1}{2} &  &  & \\
 &  &  & −11\,\Fr{1}{3} & +85 & −374 &  &  & \\
 &  &  &  & +31 & −341 &  &  & \\
 &  &  &  &  & −90 &  &  & \\
\midrule
7th term:\unskip\break\ignorespaces 1 & 9th term:\unskip\break\ignorespaces −3 & 11th term:\unskip\break\ignorespaces +10\,\Fr{1}{2} & 13th term:\unskip\break\ignorespaces −42\,\Fr{2}{3} & 15th term:\unskip\break\ignorespaces +195 & 17th term:\unskip\break\ignorespaces −976\,\Fr{1}{2} &  & = & 7th term:\unskip\break\ignorespaces 1\\
3rd term:\unskip\break\ignorespaces 1 & 5th term:\unskip\break\ignorespaces −1 & 7th term:\unskip\break\ignorespaces +1 & 9th term:\unskip\break\ignorespaces −1 & 11th term:\unskip\break\ignorespaces +1 &  &  &  & 3rd term:\unskip\break\ignorespaces 1\\
7th term:\unskip\break\ignorespaces 1 & 9th term:\unskip\break\ignorespaces −3 & 11th term:\unskip\break\ignorespaces +10\,\Fr{1}{2} & 13th term:\unskip\break\ignorespaces −42\,\Fr{2}{3} & 15th term:\unskip\break\ignorespaces +195 &  &  &  & 7th term:\unskip\break\ignorespaces 1\\
\midrule
1 & −1 & +1 & −1 & +1 &  &  & = & 9th term:\unskip\break\ignorespaces 1\\
 & −3 & +7\,\Fr{1}{2} & −14 & +22\,\Fr{1}{2} &  &  &  & \\
 &  & +10\,\Fr{1}{2} & −49 & +147 &  &  &  & \\
 &  &  & −42\,\Fr{2}{3} & +320 &  &  &  & \\
 &  &  &  & +195 &  &  &  & \\
\midrule
9th term:\unskip\break\ignorespaces 1 & 11th term:\unskip\break\ignorespaces −4 & 13th term:\unskip\break\ignorespaces +19 & 15th term:\unskip\break\ignorespaces −106\,\Fr{2}{3} & 17th term:\unskip\break\ignorespaces +685\,\Fr{1}{2} &  &  & = & 9th term:\unskip\break\ignorespaces 1\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The eleventh to the seventeenth terms; Book 4, leaf 32 back]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedleft\arraybackslash}p{18.54mm}>{\raggedleft\arraybackslash}p{26.34mm}>{\raggedleft\arraybackslash}p{32.75mm}>{\raggedleft\arraybackslash}p{36.75mm}>{\centering\arraybackslash}p{5.12mm}>{\raggedleft\arraybackslash}p{36.00mm}}{\toprule 
3rd term: 1 & $1/12$ 5th term: −1 & $1/(12\cdot30)$ 7th term: +1 & $1/(12\cdot30\cdot56)$ 9th term: −1 &  & 3rd term: 1\\
9th term: 1 & 11th term: −4 & 13th term: +19 & 15th term: −106\,\Fr{2}{3} &  & 9th term: 1\\
\midrule
1 & −1 & +1 & −1 & = & 11th term: 1\\
 & −4 & +10 & −18\,\Fr{2}{3} &  & \\
 &  & +19 & −88\,\Fr{2}{3} &  & \\
 &  &  & −106\,\Fr{2}{3} &  & \\
\midrule
11th term: 1 & 13th term: −5 & 15th term: +30 & 17th term: −215 & = & 11th term: 1\\
 &  &  &  &  & \\
3rd term: 1 & 5th term: −1 & 7th term: +1 &  &  & 3rd term: 1\\
11th term: 1 & 13th term: −5 & 15th term: +30 &  &  & 7th term: 1 [11th term: 1]\\
\midrule
1 & −1 & +1 &  & = & 13th term: 1\\
 & −5 & +12\,\Fr{1}{2} &  &  & \\
 &  & +30 &  &  & \\
\midrule
13th term: 1 & 15th term: −6 & 17th term: +43\,\Fr{1}{2} &  & = & 13th term: 1\\
 &  &  &  &  & \\
3rd term: 1 & 5th term: −1 &  &  &  & 3rd term: 1\\
13th term: 1 & 15th term: −6 &  &  &  & 13th term: 1\\
\midrule
1 & −1 &  &  & = & 15th term: 1\\
 & −6 &  &  &  & \\
15th term: 1 & 17th term: −7 &  &  & = & 15th term: 1\\
 &  &  &  &  & \\
3rd term: 1 &  &  &  &  & 3rd term: 1\\
15th term: 1 &  &  &  &  & 15th term: 1\\
17th term: 1 &  &  &  & = & 17th term: 1\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP112}\Mk{mP112}{218}{218}{0}{0}}{\hyperlink{oP112}{\color{Ochre}112}}{Shown on the right, finding the fifth, seventh, ninth, and higher odd term-expressions from the third-term value proceeds identically to finding the arc length from the full chord. (Jiankong notes: Squaring the third term and dividing by the first term to obtain the fifth term follows the exact same procedure as squaring the second term earlier to obtain the third term, except that the denominators here differ from the earlier ones. Because the basic common-denominator procedure is likewise very cumbersome, we convert it into a swift shortcut: when squaring the second column, multiply by 5 and divide by 2; when multiplying the second column by the third column, multiply by 14 and divide by 3; when multiplying the second column by the fourth column, multiply by 15 and divide by 2; when multiplying the second column by the fifth column, multiply by 11; when multiplying the second column by the sixth column, multiply by 91 and divide by 6.)}
\Pr{\AtKey{eP113}\Mk{mP113}{219}{220}{0}{0}}{\hyperlink{oP113}{\color{Ochre}113}}{(When squaring the third column, multiply by 14; when multiplying the third column by the fourth column, multiply by 33; when multiplying the third column by the fifth column, multiply by 1,001 and divide by 5 [15]. When squaring the fourth column, multiply by 429 and divide by 4. All remaining steps are identical to the preceding recursive derivation of the terms for finding the arc length from the full chord.)}
\TabRow{\hss \TabPiece{164.00mm}{[From the first entry to the second; Book 4, leaf 33 front]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{9.99mm}>{\centering\arraybackslash}p{8.84mm}>{\centering\arraybackslash}p{8.77mm}>{\centering\arraybackslash}p{10.09mm}>{\centering\arraybackslash}p{15.24mm}>{\centering\arraybackslash}p{14.34mm}>{\centering\arraybackslash}p{14.34mm}>{\centering\arraybackslash}p{23.25mm}>{\centering\arraybackslash}p{19.61mm}>{\centering\arraybackslash}p{3.20mm}>{\centering\arraybackslash}p{8.84mm}>{\centering\arraybackslash}p{8.77mm}}{\toprule  & \TabHead{3rd term} & \TabHead{$\HFr{1}{12}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{12\cdot30}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{12\cdot30\cdot56}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term} &  & \TabHead{3rd term} & \TabHead{$\HFr{1}{12}$\unskip\break\ignorespaces 5th term}\\[2pt]\midrule
Entry 1 & 1 & −1 & +1 & −1 & +1 & −1 & +1 & −1 & = & 1 & \\
add &  & 1 & −5 & −21 [+21] & −85 & +341 & −1,365 & +5,461 &  &  & 1\\
\midrule
Entry 2 & 1 & 0 & −4 & −20 [+20] & −84 & +340 & −1,564 [−1,364] & +5,460 & = & 1 & +1\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[What is added]}{\TabType{\ENset}{7.4}{9.5}{7.2}{0.55mm}}{>{\raggedleft\arraybackslash}p{17.38mm}>{\raggedleft\arraybackslash}p{23.16mm}>{\raggedleft\arraybackslash}p{26.78mm}>{\raggedleft\arraybackslash}p{14.24mm}>{\raggedleft\arraybackslash}p{14.24mm}>{\raggedleft\arraybackslash}p{19.31mm}>{\raggedleft\arraybackslash}p{19.31mm}>{\centering\arraybackslash}p{3.40mm}>{\raggedleft\arraybackslash}p{17.38mm}}{\toprule \TabHead{$\HFr{1}{12}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{12^2}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{12\cdot30\cdot12}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 12$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 12$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 12$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 12$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term} &  & \TabHead{$\HFr{1}{12}$\unskip\break\ignorespaces 5th term}\\[2pt]\midrule
1 & −2 & +4\,\Fr{1}{2} & −11\,\Fr{1}{3} & +31 & −90 & +273\,\Fr{1}{20} & = & 1\\
 &  &  &  &  &  &  &  & \\
$1/12$ 5th term & $1/(12\cdot30)$ 7th term & $1/(12\cdot30\cdot56)$ 9th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term &  & $1/12$ 5th term\\
1 & −5 & +21 & −85 & +341 & −1,365 & +5,461 & = & 1\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[From the second entry to the third; Book 4, leaf 33 back]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{9.99mm}>{\centering\arraybackslash}p{7.32mm}>{\centering\arraybackslash}p{7.29mm}>{\centering\arraybackslash}p{9.47mm}>{\centering\arraybackslash}p{14.34mm}>{\centering\arraybackslash}p{14.34mm}>{\centering\arraybackslash}p{14.34mm}>{\centering\arraybackslash}p{19.61mm}>{\centering\arraybackslash}p{19.61mm}>{\centering\arraybackslash}p{3.20mm}>{\centering\arraybackslash}p{7.32mm}>{\centering\arraybackslash}p{7.29mm}>{\centering\arraybackslash}p{9.47mm}}{\toprule  & \TabHead{3rd term} & \TabHead{5th term} & \TabHead{$\HFr{1}{12\cdot30}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{12\cdot30\cdot56}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term} & \TabHead{=} & \TabHead{3rd term} & \TabHead{$\HFr{1}{12}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{12\cdot30}$\unskip\break\ignorespaces 7th term}\\[2pt]\midrule
Entry 2 & 1 & 0 & −4 & +20 & −84 & +340 & −1,364 & +5,460 & = & 1 & +1 & \\
add &  &  & 4 & −56 & +588 & −5,632 & +52,052 & −473,928 &  &  &  & 4\\
\midrule
Entry 3 & 1 & 0 & 0 & −36 & +504 & −5,292 & +50,688 & −468,468 & = & 1 & +1 & +4\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[What is added]}{\TabType{\ENset}{7.4}{9.5}{7.2}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.26mm}>{\raggedleft\arraybackslash}p{23.33mm}>{\raggedleft\arraybackslash}p{26.95mm}>{\raggedleft\arraybackslash}p{14.41mm}>{\raggedleft\arraybackslash}p{14.41mm}>{\raggedleft\arraybackslash}p{19.47mm}>{\raggedleft\arraybackslash}p{19.47mm}>{\centering\arraybackslash}p{3.56mm}>{\raggedleft\arraybackslash}p{23.33mm}}{\toprule  & \TabHead{$\HFr{1}{12\cdot30}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{12^2\cdot30}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 12$\\[1pt]$\cdot 30$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 12\cdot 30$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 12\cdot 30$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 12$\\[1pt]$\cdot 30$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term} & \TabHead{=} & \TabHead{$\HFr{1}{12\cdot30}$\unskip\break\ignorespaces 7th term}\\[2pt]\midrule
 & 1 & −3 & +10\,\Fr{1}{2} & −42\,\Fr{2}{3} & +195 & −976\,\Fr{1}{2} & = & 1\\
 &  &  &  &  &  &  &  & \\
 & $1/(12\cdot30)$ 7th term & $1/(12\cdot30\cdot56)$ 9th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term & = & $1/(12\cdot30)$ 7th term\\
 & 1 & −14 & +147 & −1,408 & +13,013 & −118,482 & = & 1\\
multiply & 4 &  &  &  &  &  &  & 4\\
\midrule
 & 4 & −56 & +588 & −5,632 & +52,052 & −473,928 & = & 4\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[From the third entry to the fourth; Book 4, leaf 34 front]}{\TabType{\ENset}{7.4}{9.5}{7.2}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{9.09mm}>{\centering\arraybackslash}p{7.59mm}>{\centering\arraybackslash}p{7.55mm}>{\centering\arraybackslash}p{7.55mm}>{\centering\arraybackslash}p{13.46mm}>{\centering\arraybackslash}p{13.46mm}>{\centering\arraybackslash}p{13.46mm}>{\centering\arraybackslash}p{18.39mm}>{\centering\arraybackslash}p{18.39mm}>{\centering\arraybackslash}p{2.97mm}>{\centering\arraybackslash}p{7.59mm}>{\centering\arraybackslash}p{7.55mm}>{\centering\arraybackslash}p{9.19mm}>{\centering\arraybackslash}p{13.46mm}}{\toprule  & \TabHead{3rd term} & \TabHead{5th term} & \TabHead{7th term} & \TabHead{$\HFr{1}{12\cdot30\cdot56}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term} & \TabHead{=} & \TabHead{3rd term} & \TabHead{$\HFr{1}{12}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{12\cdot30}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{12\cdot30\cdot56}$\unskip\break\ignorespaces 9th term}\\[2pt]\midrule
Entry 3 & 1 & 0 & 0 & −36 & +504 & −5,292 & +50,688 & −468,468 & = & 1 & +1 & +4 & \\
add &  &  &  & 36 & −1,080 & +22,572 & −411,840 & +7,057,908 &  &  &  &  & 36\\
\midrule
Entry 4 & 1 & 0 & 0 & 0 & −576 & +17,280 & −361,152 & +6,589,440 & = & 1 & +1 & +4 & +36\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[What is added]}{\TabType{\ENset}{7.4}{9.5}{7.2}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.26mm}>{\raggedleft\arraybackslash}p{28.69mm}>{\raggedleft\arraybackslash}p{17.21mm}>{\raggedleft\arraybackslash}p{16.15mm}>{\raggedleft\arraybackslash}p{21.21mm}>{\raggedleft\arraybackslash}p{28.79mm}>{\centering\arraybackslash}p{5.30mm}>{\raggedleft\arraybackslash}p{28.69mm}}{\toprule  & \TabHead{$\HFr{1}{12\cdot30\cdot56}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{12^2\cdot30\cdot56}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 12$\\[1pt]$\cdot 30\cdot 56$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 12\cdot 30\cdot 56$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 12\cdot 30$\\[1pt]$\cdot 56$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term} & \TabHead{=} & \TabHead{$\HFr{1}{12\cdot30\cdot56}$\unskip\break\ignorespaces 9th term}\\[2pt]\midrule
 & 1 & −4 & +19 & −106\,\Fr{2}{3} & +985\,\Fr{1}{2} [+685\,\Fr{1}{2}] & = & 1\\
 &  &  &  &  &  &  & \\
 & $1/(12\cdot30\cdot56)$ 9th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term & = & $1/(12\cdot30\cdot56)$ 9th term\\
 & 1 & −30 & +627 & −11,440 & +196,053 & = & 1\\
multiply & 36 &  &  &  &  &  & 36\\
\midrule
 & 36 & −1,080 & +22,572 & −411,840 & +7,057,908 & = & 36\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[From the fourth entry to the sixth; Book 4, leaf 34 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{11.79mm}>{\raggedleft\arraybackslash}p{16.21mm}>{\raggedleft\arraybackslash}p{16.06mm}>{\raggedleft\arraybackslash}p{16.06mm}>{\raggedleft\arraybackslash}p{16.06mm}>{\raggedleft\arraybackslash}p{22.84mm}>{\raggedleft\arraybackslash}p{19.75mm}>{\raggedleft\arraybackslash}p{25.64mm}}{\toprule  & \TabHead{3rd term} & \TabHead{5th term} & \TabHead{7th term} & \TabHead{9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term}\\[2pt]\midrule
Entry 4 & 1 & 0 & 0 & 0 & 576 [−576] & +17,280 & −361,152\\
add &  &  &  &  & 576 & −31,680 & +1,153,152\\
\midrule
Entry 5 & 1 & 0 & 0 & 0 & 0 & −14,400 & +792,000\\
add &  &  &  &  &  & 14,400 & −1,310,400\\
\midrule
Entry 6 & 1 & 0 & 0 & 0 & 0 & 0 & −518,400\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The same, last column and left side; Book 4, leaf 35 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{26.10mm}>{\centering\arraybackslash}p{7.96mm}>{\raggedleft\arraybackslash}p{16.67mm}>{\raggedleft\arraybackslash}p{16.52mm}>{\raggedleft\arraybackslash}p{16.52mm}>{\raggedleft\arraybackslash}p{20.21mm}>{\raggedleft\arraybackslash}p{20.21mm}>{\raggedleft\arraybackslash}p{20.21mm}}{\toprule \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term} & \TabHead{=} & \TabHead{3rd term} & \TabHead{$\HFr{1}{12}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{12\cdot30}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{12\cdot30\cdot56}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term}\\[2pt]\midrule
+6,589,440 & = & 1 & +1 & +4 & +36 &  & \\
−35,418,240 &  &  &  &  &  & 576 & \\
\midrule
−28,828,800 & = & 1 & +1 & +4 & +36 & +576 & \\
+76,003,200 &  &  &  &  &  &  & 14,400\\
\midrule
+47,174,400 & = & 1 & +1 & +4 & +36 & +576 & +14,400\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[What is added to the fourth entry]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.32mm}>{\raggedleft\arraybackslash}p{22.47mm}>{\raggedleft\arraybackslash}p{22.47mm}>{\raggedleft\arraybackslash}p{29.18mm}>{\raggedleft\arraybackslash}p{29.18mm}>{\centering\arraybackslash}p{8.10mm}>{\raggedleft\arraybackslash}p{22.47mm}}{\toprule  & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12^2\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 12$\\[1pt]$\cdot 30\cdot 56\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term} & \TabHead{=} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term}\\[2pt]\midrule
 & 1 & −5 & +30 & −215 & = & 1\\
 &  &  &  &  &  & \\
 & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term & = & $\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term\\
 & 1 & −55 & +2,002 & −61,490 & = & 1\\
multiply & 576 &  &  &  &  & 576\\
\midrule
 & 576 & −31,680 & +1,153,152 & −35,418,240 & = & 576\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[What is added to the fifth entry]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{24.93mm}>{\raggedleft\arraybackslash}p{26.61mm}>{\raggedleft\arraybackslash}p{27.45mm}>{\centering\arraybackslash}p{12.67mm}>{\raggedleft\arraybackslash}p{24.93mm}}{\toprule \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12^2\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 12$\\[1pt]$\cdot 30\cdot 56\cdot 90$\\[1pt]$\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term} & \TabHead{=} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term}\\[2pt]\midrule
1 & −6 & +43\,\Fr{1}{2} & = & 1\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.32mm}>{\raggedleft\arraybackslash}p{24.93mm}>{\raggedleft\arraybackslash}p{30.81mm}>{\raggedleft\arraybackslash}p{30.81mm}>{\centering\arraybackslash}p{12.67mm}>{\raggedleft\arraybackslash}p{24.93mm}}{\toprule  & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term} & \TabHead{=} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term}\\[2pt]\midrule
 & 1 & −91 & +5,278 & = & 1\\
multiply & 14,400 &  &  &  & 14,400\\
\midrule
 & 14,400 & −1,310,400 & +76,003,200 & = & 14,400\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[From the sixth entry to the eighth; Book 4, leaf 35 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{11.79mm}>{\raggedleft\arraybackslash}p{12.69mm}>{\raggedleft\arraybackslash}p{12.55mm}>{\raggedleft\arraybackslash}p{12.55mm}>{\raggedleft\arraybackslash}p{12.55mm}>{\raggedleft\arraybackslash}p{14.23mm}>{\raggedleft\arraybackslash}p{14.23mm}>{\raggedleft\arraybackslash}p{22.12mm}>{\raggedleft\arraybackslash}p{22.12mm}>{\centering\arraybackslash}p{3.98mm}}{\toprule  & \TabHead{3rd term} & \TabHead{5th term} & \TabHead{7th term} & \TabHead{9th term} & \TabHead{11th term} & \TabHead{13th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term} & \TabHead{=}\\[2pt]\midrule
Entry 6 & 1 & 0 & 0 & 0 & 0 & 0 & −518,400 & +47,174,400 & =\\
add &  &  &  &  &  &  & 518,400 & −72,576,000 & \\
\midrule
Entry 7 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & −25,401,600 & =\\
add &  &  &  &  &  &  &  & 25,401,600 & \\
\midrule
Entry 8 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & =\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[The same, left side; Book 4, leaf 36 front]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\centering\arraybackslash}p{3.67mm}>{\centering\arraybackslash}p{11.49mm}>{\centering\arraybackslash}p{11.37mm}>{\centering\arraybackslash}p{11.87mm}>{\centering\arraybackslash}p{15.93mm}>{\centering\arraybackslash}p{21.89mm}>{\centering\arraybackslash}p{15.93mm}>{\centering\arraybackslash}p{27.64mm}>{\centering\arraybackslash}p{21.81mm}}{\toprule \TabHead{=} & \TabHead{3rd term} & \TabHead{$\HFr{1}{12}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{12\cdot30}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{12\cdot30\cdot56}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term}\\[2pt]\midrule
= & 1 & +1 & +4 & +36 & +567 [+576] & +14,400 &  & \\
 & 1 &  &  &  &  &  & 51,840 [518,400] & \\
\midrule
= & 1 & +1 & +4 & +36 & +567 [+576] & +14,400 & +518,400 & \\
 &  &  &  &  &  &  &  & 25,401,600\\
\midrule
= & 1 & +1 & +4 & +36 & +567 [+576] & +14,400 & +518,400 & +25,401,600\\
\bottomrule}{The 1 in the second line belongs to nothing; it is one too many.}\hss}
\TabRow{\TabPiece{71.58mm}{[What is added to the sixth entry]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedleft\arraybackslash}p{20.72mm}>{\raggedleft\arraybackslash}p{20.72mm}>{\centering\arraybackslash}p{4.31mm}>{\raggedleft\arraybackslash}p{20.72mm}}{\toprule \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12^2\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term} & \TabHead{=} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term}\\[2pt]\midrule
1 & −7 & = & 1\\
\bottomrule}{}\hfil \TabPiece{85.42mm}{}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{11.28mm}>{\raggedleft\arraybackslash}p{20.94mm}>{\raggedleft\arraybackslash}p{20.94mm}>{\centering\arraybackslash}p{4.53mm}>{\raggedleft\arraybackslash}p{20.94mm}}{\toprule  & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term} & \TabHead{=} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term}\\[2pt]\midrule
 & 1 & −140 & = & 1\\
multiply & 518,400 &  &  & 518,400\\
\midrule
 & 518,400 & −72,576,000 & = & 518,400\\
\bottomrule}{}}
\TabRow{\TabPiece{164.00mm}{[What is added to the seventh entry]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.32mm}>{\raggedleft\arraybackslash}p{30.81mm}>{\centering\arraybackslash}p{12.67mm}>{\raggedleft\arraybackslash}p{30.81mm}}{\toprule  & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term} & \TabHead{=} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term}\\[2pt]\midrule
 & 1 & = & 1\\
multiply & 25,401,600 &  & 25,401,600\\
\midrule
 & 25,401,600 & = & 25,401,600\\
\bottomrule}{The 1 in the second line belongs to nothing; it is one too many.}\hss}
\Pr{\AtKey{eP114}\Mk{mP114}{221}{221}{0}{0}}{\hyperlink{oP114}{\color{Ochre}114}}{Adding successively in this order down to the eighth entry, on the right one obtains a single whole third term, namely the third term whose second term is the arc length, while on the left one obtains 1 of the third term, plus 1 part of the fifth term, 4 parts of the seventh term, 36 parts of the ninth term, 576 parts of the eleventh term, 14,400 parts of the thirteenth term, 518,400 parts of the fifteenth term, and 25,401,600 parts of the seventeenth term: this is, taking double the versed sine as the third term, the aggregate term-expression of the third term whose second term is the arc length.}
\Pr{\AtKey{eP115}\Mk{mP115}{222}{222}{0}{0}}{\hyperlink{oP115}{\color{Ochre}115}}{(Jiankong notes: This procedure is identical to finding the arc length from the full chord, save that each column carries its own distinct denominators. Thus, to the first entry one adds the fifth term to form the second entry: for its seventh term multiply by 5 and divide by 2, for its ninth term multiply by 14 and divide by 3, for its eleventh term multiply by 15 and divide by 2, for its thirteenth term multiply by 11, for its fifteenth term multiply by 91 and divide by 6, and for its seventeenth term multiply by 20. Next, to the second entry one adds the seventh term to form the third entry: for its ninth term multiply by 14 and divide by 3, for its eleventh term multiply by 14, for its thirteenth term multiply by 33, for its fifteenth term multiply by 1,001 and divide by 15, and for its seventeenth term multiply by 364 and divide by 3.}
\Pr{}{}{Next, to the third entry one adds the ninth term to form the fourth entry: for its eleventh term multiply by 15 and divide by 2, for its thirteenth term multiply by 33, for its fifteenth term multiply by 429 and divide by 4, and for its seventeenth term multiply by 286. Next, to the fourth entry one adds the eleventh term to form the fifth entry: for its thirteenth term multiply by 11, for its fifteenth term multiply by 1,001 and divide by 15, and for its seventeenth term multiply by 286. Next, to the fifth entry one adds the thirteenth term to form the sixth entry: for its fifteenth term multiply by 91 and divide by 6, and for its seventeenth term multiply by 364 and divide by 3.}
\Pr{}{}{Next, to the sixth entry one adds the fifteenth term to form the seventh entry: for its seventeenth term multiply by 20. Next, to the seventh entry one adds the seventeenth term to form the eighth entry; since its seventeenth term stops at a single unit part without any further denominators beyond it, no further conversion need be sought.)}
\Pr{\AtKey{eP116a}\Mk{mP116a}{223}{223}{0}{0}}{\hyperlink{oP116a}{\color{Ochre}116a}}{Next, we successively divide each following term’s fractional numerator by the preceding term’s fractional numerator (Jiankong notes: This is a division; it is the same as earlier, in finding the arc length from the full chord, where one sets the preceding term’s fractional numerator above and the following term’s below, takes the upper as divisor and the lower as dividend, and divides the dividend by the divisor.) The fifth term of the continued proportion takes 1 part, the seventh term 4 parts, the ninth term 9 parts, the eleventh term 16 parts, the thirteenth term 25 parts, the fifteenth term 36 parts, and the seventeenth term 49 parts: 1 is 1 squared, 4 is 2 squared, 9 is 3 squared, 16 is 4 squared, 25 is 5 squared, 36 is 6 squared, and 49 is 7 squared.}
\TabRow{\TabPiece{164.00mm}{[Each number divided by the one before it; Book 4, leaf 36 back]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{12.88mm}>{\raggedleft\arraybackslash}p{16.61mm}>{\raggedleft\arraybackslash}p{16.61mm}>{\raggedleft\arraybackslash}p{16.61mm}>{\raggedleft\arraybackslash}p{18.53mm}>{\raggedleft\arraybackslash}p{18.53mm}>{\raggedleft\arraybackslash}p{22.31mm}>{\raggedleft\arraybackslash}p{22.31mm}}{\toprule \TabHead{3rd term} & \TabHead{$\HFr{1}{12}$\unskip\break\ignorespaces 5th term} & \TabHead{$\HFr{1}{12\cdot30}$\unskip\break\ignorespaces 7th term} & \TabHead{$\HFr{1}{12\cdot30\cdot56}$\unskip\break\ignorespaces 9th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 11th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 13th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 15th term} & \TabHead{$\HFr{1}{\mbox{\shortstack{$12\cdot 30\cdot 56$\\[1pt]$\cdot 90\cdot 132\cdot 182$\\[1pt]$\cdot 240$\rule[-2.4pt]{0pt}{2pt}}}}$\unskip\break\ignorespaces 17th term}\\[2pt]\midrule
1 & +1 & +4 & +36 & +576 & +14,400 & +518,400 & +25,401,600\\
 &  &  &  &  &  &  & \\
 & 1 & 4 & 9 & 16 & 25 & 36 & 49\\
 &  & 1 & 4 & 36 & 576 & 14,400 & 518,400\\
\midrule
 & 1 & 4 & 36 & 576 & 14,400 & 518,400 & 25,401,600\\
 & 1 & 4 & 36 & 36[0] & 1,152[0] & 43,200[0] & 2,073,600[0]\\
\midrule
 & 0 & 0 & 0 & 216 & 2,880 & 86,400 & 4,665,600\\
 &  &  &  & 216 & 2,880 & 86,400 & 4,665,600\\
\midrule
 &  &  &  & 0 & 0 & 0 & 0\\
 &  &  &  &  &  &  & \\
 & 1 × 1 = 1 & 2 × 2 = 4 & 3 × 3 = 9 & 4 × 4 = 16 & 5 × 5 = 25 & 6 × 6 = 36 & 7 × 7 = 49\\
\bottomrule}{The zeros in brackets are ours. In the print these partial products stand one place to the left.}\hss}
\Pr{}{}{Thus from the fifth term onward one takes numbers increasing by 1 in turn and squares each to multiply the fractional value of the preceding term; all the remaining rules of proportional multiplication, division, and stepwise increment are the same as in finding the arc length from the full chord.}
\HeadC{s31}{From the versed sine to the sagitta}{Passage 116b}{From the versed sine to the sagitta}{}{弧背矢相求法解}
\OrigHead{\SA{弧背矢相求法解}}
\Guide{The sagitta is the versed sine of half the arc. One more division by 4 in the rules takes this into account.}
\Pr{\AtKey{eP116b}\Mk{mP116b}{224}{225}{0}{0}}{\hyperlink{oP116b}{\color{Ochre}116b}}{\textbf{Explanation of the methods for finding the arc length and the sagitta from each other:} Ancient methods used the sagitta, which meets the full chord at a right angle and stands midway between the arc and its chord; trigonometric calculations with the eight lines of triangles use the versed sine instead of the sagitta, yet the method for the sagitta cannot be left unprovided. Taking the methods for finding the arc length and the versed sine from each other and adding a division by 4 yields the methods for finding the arc length and the sagitta from each other, as the figure below explains.}
\FigWith{\ENset}{}{}{In the figure, let \emph{A} be the center of the circle, lines like \emph{AB} be the radius, \emph{BCD} be the arc length, \emph{BD} be the full chord, and \emph{CE} be the sagitta. If one takes the half-arc \emph{BC} or \emph{CD} and finds its versed sine by the method for finding the versed sine from the arc length, the versed sine \emph{CE} obtained is the very sagitta of the whole arc \emph{BCD} (and likewise, if from the sagitta \emph{CE} one finds the arc \emph{BC} or \emph{CD} by the method for finding the arc length from the versed sine and doubles it, one obtains the arc \emph{BCD}). Now, when instead of using the half-arc one directly takes the whole arc as the second term of the continued proportion, the second term is doubled, and the third term obtained by proportion is four times the third term of the half-arc.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-27.24,53.46) arc[start angle=117,end angle=180,radius=60];
\draw[line width=0.45pt] (0,0) -- (-27.24,53.46);
\draw[line width=0.45pt] (0,0) -- (-51.16,31.35);
\draw[line width=0.45pt] (0,0) -- (-60,0);
\draw[line width=0.45pt] (-27.24,53.46) -- (-60,0);
\node[inner sep=0pt] at (1.86,-2.22) {\FE{A}};
\node[inner sep=0pt] at (-27.24,56.36) {\FE{B}};
\node[inner sep=0pt] at (-53.67,32.8) {\FE{C}};
\node[inner sep=0pt] at (-61.86,-2.22) {\FE{D}};
\node[inner sep=0pt] at (-43.12,23.87) {\FE{E}};
\end{tikzpicture}}{\textbf{Figure 24.} The sagitta \emph{CE} of the arc \emph{BCD}.\enspace{\color{Faint}Book 4, leaf 38 front}}{78}
\Pr{}{}{Because the third term serves as the constant multiplier applied repeatedly in the continued proportion, every successive step would be multiplied fourfold, and for that reason a division by 4 is added at every step (and conversely, when seeking the arc \emph{BCD} from the sagitta \emph{CE}, doubling it and adding a multiplication by 4 gives the value of the third term of the continued proportion, while every subsequent proportional step taking fractional parts adds a division by 4). Just as omitting the division by 4 from the methods for finding the arc length and the full chord from each other yields the methods for finding the arc length and the sine from each other, so adding a division by 4 to the methods for finding the arc length and the versed sine from each other yields the methods for finding the arc length and the sagitta from each other: their principles illuminate one another reciprocally.}
\HeadC{s32}{The complementary arc}{Passages 117–118a}{The complementary arc}{}{弧矢弦正餘互用法解}
\OrigHead{\SA{弧矢弦正餘互用法解}}
\Guide{A figure of the quarter circle shows how the lines of an arc and of its complement exchange places.}
\Pr{\AtKey{eP117}\Mk{mP117}{226}{226}{0}{0}}{\hyperlink{oP117}{\color{Ochre}117}}{\textbf{Explanation of the mutual use of direct and complementary arcs, sagittas, and sines:}}
\FigWith{\ENset}{}{}{In the figure, let \emph{A} be the center of the circle, lines like \emph{AB} be the radius, and \emph{BCD} be the quadrant arc. Let \emph{CD} be the given arc and \emph{BC} be the complementary arc; then \emph{CE} is the sine, \emph{DE} is the versed sine, \emph{CF} is the cosine, and \emph{BF} is the coversed sine. The coversed sine \emph{BF} is the difference between the radius \emph{AB} and the sine \emph{CE}, while the cosine \emph{FC} is the difference between the radius \emph{AD} and the versed sine \emph{DE}.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (0,56) arc[start angle=90,end angle=180,radius=56];
\draw[line width=0.45pt] (0,0) -- (0,56);
\draw[line width=0.45pt] (0,0) -- (-56,0);
\draw[line width=0.45pt] (0,0) -- (-25.42,49.9);
\draw[line width=0.45pt] (-25.42,49.9) -- (-25.42,0);
\draw[line width=0.45pt] (-25.42,49.9) -- (0,49.9);
\node[inner sep=0pt] at (1.86,-2.22) {\FE{A}};
\node[inner sep=0pt] at (1.45,58.51) {\FE{B}};
\node[inner sep=0pt] at (-27.09,52.27) {\FE{C}};
\node[inner sep=0pt] at (-57.86,-2.22) {\FE{D}};
\node[inner sep=0pt] at (-25.42,-2.9) {\FE{E}};
\node[inner sep=0pt] at (2.9,49.9) {\FE{F}};
\end{tikzpicture}}{\textbf{Figure 25.} The arc \emph{CD} and its complement \emph{BC}.\enspace{\color{Faint}Book 4, leaf 39 front}}{81}
\Pr{}{}{Given the arc \emph{CD} to find the sine \emph{CE} and the versed sine \emph{DE}: first subtract the arc \emph{CD} from the quadrant arc \emph{BCD} to obtain the arc \emph{BC} as the complementary arc. Next, using the arc \emph{BC} according to the method for finding the versed sine from the arc length, find the versed sine \emph{BF}, which is the coversed sine of the given arc \emph{CD}; subtracting it from the radius \emph{AB} leaves \emph{AF}, equal to \emph{CE}, which is the sine line of the given arc \emph{CD}. Likewise, according to the method for finding the sine from the arc length, find the sine \emph{CF}, which is the cosine of the given arc \emph{CD}; subtracting it from the radius \emph{AD} leaves \emph{DE}, which is the versed sine of the given arc \emph{CD}.}
\Pr{\AtKey{eP118a}\Mk{mP118a}{227}{227}{0}{0}}{\hyperlink{oP118a}{\color{Ochre}118a}}{Given the sine \emph{CE} to find the arc length \emph{CD}: first subtract the sine \emph{CE} from the radius \emph{AB} to obtain the coversed sine \emph{BF}; next, using the coversed sine \emph{BF} according to the method for finding the arc length from the versed sine, find the arc \emph{BC} as the complementary arc of the arc \emph{CD}, and subtract it from the quadrant arc \emph{BD} to obtain the arc \emph{CD}, which is the arc length belonging to the sine \emph{CE}.}
\Pr{}{}{Given the versed sine \emph{DE} to find the arc length \emph{CD}: first subtract the versed sine \emph{DE} from the radius \emph{AD} to obtain the cosine \emph{CF}; next, using the cosine \emph{CF} according to the method for finding the arc length from the sine, find the arc \emph{BC} as the complementary arc of the arc \emph{CD}, and subtract it from the quadrant arc \emph{BD} to obtain the arc \emph{CD}, which is the arc length belonging to the versed sine \emph{DE}. Because when the arc, sine, and versed sine in the figure \emph{CDE} are very large, applying the basic direct methods requires many recursive proportional additions and subtractions, using the complementary figure saves a great deal of labor.}
\HeadC{s33}{Borrowing an arc of 45 degrees}{Passages 118b–119}{Borrowing an arc of 45 degrees}{}{借弧求正弦餘弦法解}
\OrigHead{\SA{借弧求正弦餘弦法解}}
\Guide{Two arcs, one above and one below 45 degrees, are treated in a single figure of squares and half squares.}
\Pr{\AtKey{eP118b}\Mk{mP118b}{228}{228}{0}{0}}{\hyperlink{oP118b}{\color{Ochre}118b}}{\textbf{Explanation of the method for finding the sine and cosine by borrowing an arc:} In the figure, let \emph{A} be the center of the circle, lines like \emph{AB} be the radius, and \emph{BC} be the quadrant arc. Let \emph{BD} and \emph{CD} be the half-quadrant arcs of 45 degrees each, serving as the borrowed arc. The two sines \emph{DE} and \emph{DF} are equal, and the two cosines \emph{AE} and \emph{AF} are likewise equal, so the four trigonometric lines join to form the square \emph{AEDF}. Let \emph{CG} be a proposed arc greater than the borrowed arc \emph{CD}, so that its difference arc is \emph{DG}; and let \emph{CH} be a proposed arc smaller than the borrowed arc \emph{CD}, so that its difference arc is \emph{DH} (supposing the two difference arcs to be equal). Then \emph{GI} is the sine of the larger arc, \emph{GJ} is the cosine of the larger arc, \emph{GK} is the sine of the difference arc, and \emph{DK} is the versed sine of the difference arc; \emph{HL} is the sine of the smaller arc, \emph{HM} is the cosine of the smaller arc, \emph{HK} is the sine of the difference arc (equal to \emph{GK}), and \emph{DK} is the versed sine of the difference arc (shared by both difference arcs).}
\Figure{113}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (0,88) arc[start angle=90,end angle=180,radius=88];
\draw[line width=0.45pt] (0,0) -- (0,88);
\draw[line width=0.45pt] (0,0) -- (-88,0);
\draw[line width=0.45pt] (0,0) -- (-62.23,62.23);
\draw[line width=0.45pt] (-41.31,77.7) -- (-77.7,41.31);
\draw[line width=0.45pt] (-41.31,77.7) -- (-41.31,0);
\draw[line width=0.45pt] (-41.31,77.7) -- (0,77.7);
\draw[line width=0.45pt] (-62.23,62.23) -- (-62.23,0);
\draw[line width=0.45pt] (-62.23,62.23) -- (0,62.23);
\draw[line width=0.45pt] (-77.7,41.31) -- (-77.7,0);
\draw[line width=0.45pt] (-77.7,41.31) -- (0,41.31);
\draw[line width=0.35pt] (-56.79,62.23) -- (-56.79,41.31);
\draw[line width=0.35pt] (-62.23,56.79) -- (-41.31,56.79);
\node[inner sep=0pt] at (1.86,-2.22) {\FE{A}};
\node[inner sep=0pt] at (1.45,90.51) {\FE{B}};
\node[inner sep=0pt] at (-89.86,-2.22) {\FE{C}};
\node[inner sep=0pt] at (-64.28,64.28) {\FE{D}};
\node[inner sep=0pt] at (-42.31,80.42) {\FE{G}};
\node[inner sep=0pt] at (-80.42,42.31) {\FE{H}};
\node[inner sep=0pt] at (-62.23,-2.9) {\FE{E}};
\node[inner sep=0pt] at (2.9,62.23) {\FE{F}};
\node[inner sep=0pt] at (-41.31,-2.9) {\FE{I}};
\node[inner sep=0pt] at (2.9,77.7) {\FE{J}};
\node[inner sep=0pt] at (-77.7,-2.9) {\FE{L}};
\node[inner sep=0pt] at (2.9,41.31) {\FE{M}};
\node[inner sep=0pt] at (-57.61,59.51) {\FE{K}};
\node[inner sep=0pt] at (-39.06,63.53) {\FE{N}};
\node[inner sep=0pt] at (-63.72,39.18) {\FE{O}};
\node[inner sep=0pt] at (-39.18,39.82) {\FE{P}};
\node[inner sep=0pt] at (-55.93,64.57) {\FE{Q}};
\node[inner sep=0pt] at (-64.74,56.11) {\FE{R}};
\node[inner sep=0pt] at (-56.04,38.51) {\FE{S}};
\node[inner sep=0pt] at (-38.71,56.79) {\FE{T}};
\node[inner sep=0pt] at (-55.02,55.02) {\FE{U}};
\end{tikzpicture}}{\textbf{Figure 26.} Two arcs at the same distance \emph{d} above and below 45 degrees: \emph{CG} and \emph{CH}, with the borrowed arc \emph{CD}.\enspace{\color{Faint}Book 4, leaf 40 front}}
\Pr{\AtKey{eP119}\Mk{mP119}{229}{229}{0}{0}}{\hyperlink{oP119}{\color{Ochre}119}}{Furthermore, \emph{GN} is the sine difference between the larger arc and the borrowed arc, \emph{DN} is the cosine difference between the larger arc and the borrowed arc, \emph{DO} is the sine difference between the smaller arc and the borrowed arc, and \emph{HO} is the cosine difference between the smaller arc and the borrowed arc. Here \emph{GHP} forms a half-square, and \emph{DNPO} cut off from the square \emph{AEDF} is likewise a square; the chord \emph{GH} of the doubled difference arc (that is, the sum of the sines of the two difference arcs) cuts off from the square \emph{AEDF} the figure \emph{DQR}, which is a half-square, within which the radius \emph{AD} divides off \emph{DKQ} and \emph{DKR}, which are likewise two half-squares, so that \emph{DK} equals \emph{KQ} and also equals \emph{KR}.}
\Pr{}{}{Now through the point \emph{Q} draw the line \emph{QS} parallel to \emph{GI}, and through the point \emph{R} draw the line \emph{RT} parallel to \emph{HM}, dividing the region into the two squares \emph{DQUR} and \emph{PSUT}, while \emph{GQN}, \emph{GRT}, \emph{HRO}, and \emph{HQS} are all half-squares. Adding the sine and the versed sine of the difference arc gives \emph{GR} or \emph{HQ}; subtracting them gives \emph{GQ} or \emph{HR}. Since the ratio of the radius to the sine or cosine of 45 degrees is the same as the ratio of \emph{GR} to \emph{RT}, or of \emph{HQ} to \emph{QS}, and is also the same as the ratio of \emph{GQ} to \emph{GN}, or of \emph{HR} to \emph{HO}, one obtains \emph{GN} as the sine difference of the larger arc, which added to the borrowed arc’s sine \emph{DE} gives \emph{GI}, the sine of the larger arc; one obtains \emph{RT} as the cosine difference of the larger arc, which subtracted from the borrowed arc’s cosine \emph{DF} leaves \emph{FN}, equal to \emph{GJ}, the cosine of the larger arc; one obtains \emph{QS} as the sine difference of the smaller arc, which subtracted from the borrowed arc’s sine \emph{DE} leaves \emph{OE}, equal to \emph{HL}, the sine of the smaller arc; and one obtains \emph{HO} as the cosine difference of the smaller arc, which added to the borrowed arc’s cosine \emph{DF} gives \emph{HM}, the cosine of the smaller arc.}
\HeadC{s34}{The arc from a borrowed sine and cosine}{Passages 120–121}{The arc from a borrowed sine and cosine}{}{借正弦餘弦求弧背法解}
\OrigHead{\SA{借正弦餘弦求弧背法解}}
\Guide{The differences of the sines and of the cosines are the legs of a right triangle; its hypotenuse is the chord of the arc between.}
\Pr{\AtKey{eP120}\Mk{mP120}{230}{231}{0}{0}}{\hyperlink{oP120}{\color{Ochre}120}}{\textbf{Explanation of the method for finding the arc length by borrowing a sine and cosine:}}
\FigWith{\ENset}{}{}{In the figure, let \emph{A} be the center of the circle, lines like \emph{AB} be the radius, and \emph{BCDE} be the quadrant arc. Given the proposed sine \emph{DF} and the proposed cosine \emph{DG} to find the arc length \emph{DE}, borrow a nearby reference arc \emph{CE} (the sines and cosines of 30 degrees, 45 degrees, and 60 degrees are manifest and readily known; choose whichever fits the proposed arc), with \emph{CH} as the sine of the borrowed arc and \emph{CI} as the cosine of the borrowed arc. Subtract the proposed sine \emph{DF} from the borrowed arc’s sine \emph{CH}, leaving \emph{CJ} as the sine difference; subtract the borrowed arc’s cosine \emph{CI} from the proposed cosine \emph{DG}, leaving \emph{DJ} as the cosine difference.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (0,58) arc[start angle=90,end angle=180,radius=58];
\draw[line width=0.45pt] (0,0) -- (0,58);
\draw[line width=0.45pt] (0,0) -- (-58,0);
\draw[line width=0.45pt] (0,0) -- (-27.23,51.21);
\draw[line width=0.45pt] (0,0) -- (-42.42,39.56);
\draw[line width=0.45pt] (-27.23,51.21) -- (-42.42,39.56);
\draw[line width=0.45pt] (-27.23,51.21) -- (-27.23,0);
\draw[line width=0.45pt] (-27.23,51.21) -- (0,51.21);
\draw[line width=0.45pt] (-42.42,39.56) -- (-42.42,0);
\draw[line width=0.45pt] (-42.42,39.56) -- (0,39.56);
\node[inner sep=0pt] at (1.86,-2.22) {\FE{A}};
\node[inner sep=0pt] at (1.45,60.51) {\FE{B}};
\node[inner sep=0pt] at (-59.86,-2.22) {\FE{E}};
\node[inner sep=0pt] at (-28.22,53.94) {\FE{C}};
\node[inner sep=0pt] at (-44.79,41.22) {\FE{D}};
\node[inner sep=0pt] at (-42.42,-2.9) {\FE{F}};
\node[inner sep=0pt] at (-27.23,-2.9) {\FE{H}};
\node[inner sep=0pt] at (2.9,39.56) {\FE{G}};
\node[inner sep=0pt] at (2.9,51.21) {\FE{I}};
\node[inner sep=0pt] at (-25.01,37.69) {\FE{J}};
\node[inner sep=0pt] at (-37.09,48.3) {\FE{K}};
\end{tikzpicture}}{\textbf{Figure 27.} The arc \emph{DE} is found from the borrowed arc \emph{CE}, which is larger.\enspace{\color{Faint}Book 4, leaf 41 back}}{83}
\Pr{}{}{Next, taking the sine difference \emph{CJ} as altitude and the cosine difference \emph{DJ} as base, find the hypotenuse \emph{CD}, which is the full chord of the arc \emph{CKD}. Next, using the full chord \emph{CD} according to the method for finding the arc length from the full chord, find the arc \emph{CKD} as the difference arc, and subtract it from the borrowed arc \emph{CE} to obtain the arc \emph{DE}, which is the arc length sought from the sine \emph{DF} and cosine \emph{DG}.}
\Pr{\AtKey{eP121}\Mk{mP121}{232}{232}{0}{0}}{\hyperlink{oP121}{\color{Ochre}121}}{This covers the case where the borrowed arc is greater than the sought arc; if the borrowed arc is smaller than the sought arc, as in the second figure, the procedure for finding the difference arc is in every respect the same as before, except that once the difference arc \emph{CD} is found, it is added to the borrowed arc \emph{CE} to obtain the arc \emph{DE}, which is the arc length sought from the sine \emph{DF} and cosine \emph{DG}. End of Book 4 of \emph{Swift Methods for Circle-Division and Precise Rates}.}
\Figure{83}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (0,58) arc[start angle=90,end angle=180,radius=58];
\draw[line width=0.45pt] (0,0) -- (0,58);
\draw[line width=0.45pt] (0,0) -- (-58,0);
\draw[line width=0.45pt] (0,0) -- (-52.13,25.43);
\draw[line width=0.45pt] (0,0) -- (-41.72,40.29);
\draw[line width=0.45pt] (-52.13,25.43) -- (-41.72,40.29);
\draw[line width=0.45pt] (-52.13,25.43) -- (-52.13,0);
\draw[line width=0.45pt] (-52.13,25.43) -- (0,25.43);
\draw[line width=0.45pt] (-41.72,40.29) -- (-41.72,0);
\draw[line width=0.45pt] (-41.72,40.29) -- (0,40.29);
\node[inner sep=0pt] at (1.86,-2.22) {\FE{A}};
\node[inner sep=0pt] at (1.45,60.51) {\FE{B}};
\node[inner sep=0pt] at (-59.86,-2.22) {\FE{E}};
\node[inner sep=0pt] at (-54.76,26.65) {\FE{C}};
\node[inner sep=0pt] at (-43.77,42.34) {\FE{D}};
\node[inner sep=0pt] at (-41.72,-2.9) {\FE{F}};
\node[inner sep=0pt] at (-52.13,-2.9) {\FE{H}};
\node[inner sep=0pt] at (2.9,40.29) {\FE{G}};
\node[inner sep=0pt] at (2.9,25.43) {\FE{I}};
\end{tikzpicture}}{\textbf{Figure 28.} The borrowed arc \emph{CE} is smaller than the arc \emph{DE}.\enspace{\color{Faint}Book 4, leaf 42 front}}
\HeadB{p6}{The postscript}{The postscript}{}{跋}{}
\HeadC{s35}{Luo Shilin\9040\031s postscript, 1839}{Passages 122–125}{Luo Shilin’s postscript, 1839}{}{羅士琳跋}
\OrigHead{\SA{羅士琳跋}}
\Guide{The mathematician who arranged the calculations for the print tells of the author and his circle, weighs European and Chinese methods, and reports five errors that the book helped him to find in the printed tables of logarithms.}
\Pr{\AtKey{eP122}\Mk{mP122}{233}{235}{0}{0}}{\hyperlink{oP122}{\color{Ochre}122}}{Of the four books of \emph{Swift Methods for Circle-Division and Precise Rates}, the first book gives the computational procedures, the second book gives the applications, and the third and fourth books give the explanations of the methods, divided into Parts 1 and 2. This work was begun during the Qianlong reign by Director Ming Jing’an, who left the thread unfinished, and was carried to completion by his disciple Master Chen Shunwu. Chen’s preface states that when Master Jing’an’s illness grew critical, he handed over his posthumous manuscript, and further states that whenever doubtful points arose, he discussed them together with the Master’s youngest son Jingzhen and his disciple Zhang Liangting, while Liangting and Jingzhen also regularly joined in calculating, collating, and transcribing, until after several years, in the jiawu year, the book was completed.}
\Pr{}{}{Note that Master Jing’an’s personal name was Minggatu, a licentiate of the Plain White Banner of Fengtian; his youngest son Jingzhen had the personal name Mingxin; his disciple Zhang Liangting had the personal name Gong, a native of Baoying in our prefecture of Yangzhou who later served as a Secretary in the Ministry of Revenue; and Chen was a licentiate of Wanping whose ancestral home was in Fujian and who later served as an Astral Observer at the Imperial Observatory, Shunwu being his literary name. The jiawu year was the thirty-ninth year of Qianlong. Chen also remarks that counting from when the rules were sought step by step up to the completion of the book took more than thirty years (see “Explanation of the Methods for Finding Arcs, Sagittas, and Chords from One Another” in Book 3 of the present work). Accordingly, this book was begun early in the Qianlong reign; around the renwu and guiwei years of Qianlong, barely ten years before the jiawu year, the Master still held office as Director, Zhang had just become an Erudite, and both Chen and Jingzhen were stipendiary students.}
\Pr{}{}{At that time seasoned masters were gathered together at the Directorate: Master Qi Dongye, personal name Kechang, of Xincheng in Shandong, was retained as Vice-Director with the rank of Vice-Director of a Ministry Bureau, while three outer-foreign officials holding metropolitan-graduate rank, namely Master Liu Qiaonian, personal name Songling, of Germany, serving as Director with a third-rank stipend; Master Bao Yiren, personal name Youguan, of the same country, serving as Left Vice-Director; and Master Fu Qingchen, personal name Zuolin, of Portugal, serving as Right Vice-Director with a third-rank stipend, were joined by many other eminent talents from all quarters enrolled on the Directorate register. Truly it was the height of a flourishing age, and small wonder that worthy scholars in junior posts were able to inherit their master’s mantle, producing a work as deep and subtle as this!}
\Pr{\AtKey{eP123}\Mk{mP123}{236}{242}{0}{0}}{\hyperlink{oP123}{\color{Ochre}123}}{Earlier, in reading \emph{Mathematical Studies from the Studio of Equilibrium} and hearing the words of my late friend Dong Fangli, I, Shilin, had long known that this book existed. At the beginning of the Daoguang reign, when I held a humble post at the Imperial Observatory, I inquired everywhere among my colleagues, yet none knew of it; only later did I obtain a traced copy of the original manuscript from the family of my teacher Master Dai Jianke, enabling me to clear away all my lingering perplexities. Reflecting humbly on the history of the subject: circle-division originated in the \emph{Nine Chapters}, while \emph{Great Measurement} grew out of the eight trigonometric lines. Old traditions for finding the sagitta from the arc length went back a long way, yet none was a precise rate; only after Western scholars entered the Central Lands and established the methods of the Six Fundamental Inscriptions and the Three Essential Theorems as the starting point for circle-division and the eight trigonometric lines did the art become comprehensive. The Six Fundamental Inscriptions are the regular polygons of 3, 4, 5, 6, 10, and 15 sides inscribed in a circle; the Three Essential Theorems are finding the cosine from the sine, and finding the sines and cosines of the doubled arc and the half-arc from the sine and cosine of a given arc.}
\Pr{}{}{Extending these further, they used root-extraction division with augmented dividend and root-extraction division with both augmented and diminished dividend to find in addition the regular polygons of 14 and 18 sides inscribed in a circle together with the full chord of one-third of an arc; from this the smallest directly computed chord was the chord of 5 arcminutes, while the chords from 1 to 4 arcminutes were found by mean proportional interpolation. Yet obtaining numbers in that way was roundabout and could not yield the sine or sagitta directly for any desired angle, so that without tables calculation was helpless. Jartoux’s original rules were indeed swift, yet he transmitted only the rules without unfolding their guiding principle, and moreover could only find chords and sagittas from the arc. This book not only supplies the inverse methods for finding the arc from chords and sagittas, but further provides illustrated discussions and explanations of the methods to clarify the source from which the procedures are established.}
\Pr{}{}{When my late friend Master Dong first obtained the nine rules, noticing that their multiplicative and divisive denominators agreed with pile summation and finite-difference interpolation, he composed \emph{Illustrated Explanations of the Method of Circle-Division Continued Proportions} in three books, upper, middle, and lower, interpreting through pile summation that the rules work so in fact, while leaving untouched why they are necessarily so. How can that compare with this book, in which lifting one corner reveals the other three and a single thread runs through the whole: the numbers need not be tied to the Six Fundamental Inscriptions, the methods need not rely on the Three Essential Theorems, and arcs, chords, and sagittas are found reciprocally from one another in an instant: truly ever more precise and ever simpler!}
\Pr{\AtKey{eP124}\Mk{mP124}{243}{248}{0}{0}}{\hyperlink{oP124}{\color{Ochre}124}}{Some claim that Western methods are far inferior to Chinese methods, basing themselves no doubt on the remark of Grand Guardian and Grand Secretary Ruan of our home region, in his comment on Matteo Ricci in \emph{Biographies of Mathematical Astronomers}, that the methods of our Central Lands have a subtlety and depth that Westerners cannot attain, in truth because Chinese methods obtain numbers from principle, which pertains to what is above physical form, whereas Western methods obtain numbers from instruments, which pertains to what is within physical form. From the late Ming onward, mathematical learning gradually grew neglectful, and when ritual knowledge was lost at court it had to be sought afar, drawing even upon men from distant lands.}
\Pr{}{}{In recent years Chinese methods have flourished anew, and the mathematical books from the Tang and Song onward, which had been lost, have all come to light again. From them it has been proved that their mean proportional is our ancient “Suppose there is” method, that their root-extraction division with augmented dividend and with both augmented and diminished dividend is our ancient method of extracting roots with positive and negative coefficients, and that their borrowed-root-and-powers algebra is our ancient method of setting up the celestial element unity, differing in name while identical in substance, and by no means uniquely invented by Westerners; moreover, their circle-division itself still amounts to repeatedly applying base-and-altitude calculations and ultimately rests on Chinese methods as well, which is why as Chinese learning rose again, Westerners receded.}
\Pr{}{}{Nevertheless, Western methods also contain contributions that cannot be effaced: first, using the precise rate of the circle’s circumference for arcs, sagittas, and the eight trigonometric lines makes compiling tables convenient and measuring circles exact; second, because the multi-digit products of the eight trigonometric lines are laborious to multiply and divide, setting up continued proportions to find logarithms, which replaces multiplication and division with addition and subtraction, is extraordinarily swift in application.}
\Pr{}{}{These two are the most admirable of methods, and for that reason both are prized throughout the world to this day. The present book casts aside the old method of repeatedly extracting base-and-altitude square roots and likewise sets up continued proportions, chords taking the even-numbered terms and sagittas taking the odd-numbered terms, while creating anew the multiplicative and divisive denominators, embedding the principles of Chinese methods within the framework of Western methods.}
\Pr{}{}{I, Shilin, once worked through calculations according to its procedures: the values obtained agreed completely with the tables, and by cross-checking the logarithmic tables of the eight trigonometric lines against them I discovered five printing errors among the numbers tabulated there: for 1 degree 13 minutes 20 seconds, the logarithmic tangent ought to be 83,290,934,249 (the printed table has 83,291,934,249); for 6 degrees 41 minutes 10 seconds, the logarithmic sine ought to be 90,660,648,312 (the printed table has 90,666,648,312); for 12 degrees 50 minutes, the logarithmic sine ought to be 93,465,794,117 (in the printed table the preceding page is correct, while the following page has 93,465,594,117); for 16 degrees 32 minutes 10 seconds, the logarithmic tangent ought to be 94,726,090,000 (the printed table has 94,726,000,000); and for 42 degrees 32 minutes 40 seconds, the logarithmic tangent ought to be 99,627,287,560 (the printed table has 99,627,287,460).}
\Pr{\AtKey{eP125}\Mk{mP125}{249}{251}{0}{0}}{\hyperlink{oP125}{\color{Ochre}125}}{Thus this book not only enables one to dispense with tables in finding the eight trigonometric lines, but can also be used to audit printing errors in the tables of the eight lines. Complementing each other in turn and lending mutual support, it is truly an unalterable golden needle for circle-division, and compared with the \emph{Tables of the Eight Trigonometric Lines} it deserves to be treasured even more; how could anyone look on it as a Western method and neglect it? When Master Cen of Shiliang asked to print and circulate it, because the laid-out calculations in the original manuscript copy had fallen into scribal disorder, I arranged them in proper order, asked Master Cen to recalculate, proofread, and add editorial notes, and once the cutting of the blocks was complete, investigated and recorded these details at length to supply what was missing from \emph{Biographies of Mathematical Astronomers}. Postscript by Luo Shilin, Mingxiang, of Ganquan, in mid-autumn of the jihai year of Daoguang.}

\WideText
\Ptitle{notes}{Notes}{AFTER THE TEXT}{Notes}{}{注}
\Full{All numbers of the book were calculated again. Formulas in today’s notation are ours; $R$ is the radius, $s$ the arc, $c$ its chord, $v$ the versed sine. A click on the number of a page leads back to the passage.}
\NtHead{s0}{Passage 1}{Chen Jixin’s preface, 1774}
\Nt{1}{eP001}{1: Director of the Directorate of Astronomy}{The author of the book, Minggatu. His pupils speak of him as Jing’an; his personal name is given by Luo Shilin in the postscript. The Directorate was the office of the court for the calendar and the observation of the sky.}
\Nt{2}{eP001}{1: Emperor Shengzu Ren}{The Kangxi Emperor, who reigned from 1661 to 1722, under the name that he was given after his death. Minggatu learned mathematics at his court as a boy.}
\Nt{3}{eP001}{1: Master Du Demei of the Far West}{Pierre Jartoux (1669–1720), a French Jesuit and mathematician who came to Beijing in 1701. He made known three infinite series, for the circumference, the sine, and the versed sine, and gave no proof of them.}
\Nt{4}{eP001}{1: the golden needle has been withheld}{A picture from a poem of Yuan Haowen (1190–1257): someone shows the finished embroidery and keeps the golden needle to himself. Here the embroidery is the bare rule, and the needle is the reason why it is true.}
\Nt{5}{eP001}{1: meeting the original author of the rules}{Chen means that Minggatu did not start from the rules and look for a reason afterward. He built a theory of his own, and at its end stood the rules that he had been told. The opening of Book 3 describes this way step by step.}
\Nt{6}{eP001}{1: the jiawu year of Qianlong}{The years are counted by sixty pairs of signs, which then begin again. The \emph{jiawu} year in the reign of the Qianlong Emperor is 1774. The first month of summer is the fourth month of the calendar, about May.}
\NtHead{s1}{Passage 2}{Ruan Yuan’s preface, 1840}
\Nt{7}{eP002}{2: it was not recorded in}{The \emph{Biographies of Mathematical Astronomers} is Ruan Yuan’s own work, as the postscript at the end of this book says. He explains here why Minggatu is missing from it.}
\Nt{8}{eP002}{2: Manchu bannerman}{The Manchus and those who fought with them were registered, with their families, under eight banners. Ruan Yuan uses “Manchu” loosely. The registers of the time enter Minggatu under the Plain White Banner of the Mongols, as a member of the Sharaid clan; the postscript names only the Plain White Banner.}
\Nt{9}{eP002}{2: Eight Trigonometric Lines}{Sine, cosine, tangent, cotangent, secant, cosecant, versed sine, and coversed sine. Each is a line drawn in or at a circle of radius $R$, and therefore a length: the sine of an angle $\theta$ is $R\sin\theta$ in today’s writing.}
\Nt{10}{eP002}{2: one or two double-hours}{The day was divided into twelve parts, so that each has two of our hours. A few series, worked out by hand to seven or eight figures, are finished in two to four hours.}
\Nt{11}{eP002}{2: Qin, Li, Zhu, and Zhao}{Qin Jiushao (1208–1268), Li Ye (1192–1279), Zhu Shijie (active around 1300), and Zhao Youqin (active around 1320), four mathematicians of the Song and Yuan dynasties.}
\Nt{12}{eP002}{2: heterodox teaching of the Lord of Heaven}{Catholicism. “Lord of Heaven” is the Chinese Catholic word for God, and “heterodox teaching” is the official language of the dynasty after it had forbidden the mission. In the same sentence Ruan Yuan credits the missionaries with their services to astronomy.}
\Nt{13}{eP002}{2: first month of the twentieth year of Daoguang}{February 1840.}
\NtHead{s2}{Passages 3–5}{Cen Jiankong’s preface, 1839}
\Nt{14}{eP003}{3: base-and-altitude method}{The theorem of Pythagoras. In a right triangle the shorter leg is called the base, the longer the altitude. From the side of an inscribed polygon the theorem gives the side of the polygon with twice as many sides, and so, step by step, an ever better value of the circumference.}
\Nt{15}{eP003}{3: identical to the method of the problem}{For a circle of diameter $d$ the square around it has the perimeter $4d$. From $C^2:(4d)^2=5:8$ follows $C^2=10d^2$, so that $\pi$ is taken as $\sqrt{10}\approx3.1623$. Qin Jiushao does the same when he multiplies the square of the diameter by 10 and takes the root.}
\Nt{16}{eP003}{3: rate of diameter 1,250 to circumference}{The ratio is 3.1416. The commentary gives it where it speaks of a bronze measure of the year 9 of our era; the dimensions of that measure themselves lead to about 3.1547.}
\Nt{17}{eP003}{3: 3 zhang 1 chi 4 cun}{The units go down by tens: 1 \emph{zhang} has 10 \emph{chi}, then follow \emph{cun}, \emph{fen}, \emph{li}, \emph{hao}, \emph{miao}, and \emph{hu}. For the diameter 1 the two bounds are 3.1415927 and 3.1415926. The precise rate \Fr{355}{113} is 3.1415929 and lies a little above both.}
\Nt{18}{eP003}{3: Three Powers wondrous rate}{The number is 3.12132034. It is $1+\tfrac32\sqrt2=3.121320343\ldots$; that is our observation, the book does not say where the number comes from.}
\Nt{19}{eP004}{4: falls short of 3 times the diameter}{In today’s notation $3\tfrac{10}{71}<\pi<3\tfrac{10}{70}$, the result of Archimedes. The bound with 70 is $\tfrac{22}{7}$, the simple rate of Zu Chongzhi, as the next sentence says.}
\Nt{20}{eP004}{4: by 6 parts in 8,023}{The precise rate is \Fr{355}{113}, and three diameters with ten seventy-first parts make \Fr{223}{71}. The difference is $\frac{355}{113}-\frac{223}{71}=\frac{6}{8023}$.}
\Nt{21}{eP004}{4: 3.1415926535897932384}{All nineteen decimals are right.}
\Nt{22}{eP004}{4: Master Mei Wenmu}{Mei Juecheng (1681–1763). His book, of 1759, was the first to print Jartoux’s three series, without a reason for them.}
\Nt{23}{eP004}{4: further supplied six complementary methods}{Book 1 has nine series. Jartoux’s three are those for the circumference, the sine, and the versed sine. The six others are the full chord and the sagitta from the arc, and the arc from the full chord, the sine, the versed sine, and the sagitta. So four of the six, not all of them, lead back to the arc.}
\Nt{24}{eP004}{4: Instructor Wang Xiaoying at first}{Wang Lai (1768–1813), author of the \emph{Mathematical Studies from the Studio of Equilibrium}. “Provincial graduate Dong” in the next sentence is Dong Youcheng (1791–1823), who found an explanation of the nine series of his own before he could see this book.}
\Nt{25}{eP005}{5: with a further remainder of 71519}{Of the forty places the first twenty-four decimals are right: 3.141592653589793238462643. The circumference goes on with 38327950\ldots{}, where Zhu Xiaoliang has 186367472\ldots{}. His value is smaller than the true one by about $2\cdot10^{-25}$. One wrong figure in one term of the rule of passage 9 does not explain this; we tried every term.}
\Nt{26}{eP005}{5: denominators 24, 80, and 168}{These are the divisors that lead from each entry of a series to the next. In the series for the chord they are $24=4\cdot2\cdot3$, $80=4\cdot4\cdot5$, $168=4\cdot6\cdot7$; in the series for the versed sine $12=3\cdot4$, $30=5\cdot6$, $56=7\cdot8$. Books 3 and 4 show how they are found.}
\Nt{27}{eP005}{5: odd-numbered and even-numbered terms}{With the radius as first and the arc as second term of a continued proportion, the series for the chord uses only the second, fourth, sixth term and so on, and the series for the versed sine only the third, fifth, seventh. In today’s words: odd powers of the arc for the one, even powers for the other.}
\Nt{28}{eP005}{5: sixteenth day of the first month of autumn}{24 August 1839.}
\NtHead{s3}{Passages 6–8}{Table of contents}
\Nt{29}{eP006}{6: Computational Procedures}{Nine series come first: the circumference from the diameter; the sine, the versed sine, the full chord, and the sagitta from the arc; and the arc from each of these four lines. The last four titles are ways to save work when the arc is large.}
\Nt{30}{eP007}{7: eight problems in all}{The eight are arcs of 2, 3, 4, 5, 10, 100, 1,000, and 10,000 equal parts: first for the chord, in Book 3, and then for the versed sine, in Book 4.}
\NtHead{s4}{Passages 9–10}{The circumference from the diameter}
\Nt{31}{eP009}{9: Method for finding the circumference}{For a circle of diameter $d$, in today’s notation, $C=3d\Bigl(1+\frac{1^2}{4\cdot3!}+\frac{1^2\cdot3^2}{4^2\cdot5!}+\frac{1^2\cdot3^2\cdot5^2}{4^3\cdot7!}+\cdots\Bigr).$ The book writes no formula. It says of every entry by what the entry before it is multiplied and divided. For $d=1$ the first three entries make 3.1390625, and forty entries together would make $\pi$ correct to twenty-five decimals.}
\Nt{32}{eP010}{10: the method given below for finding the arc}{A sixth of the circle has a chord as long as the radius. The rule for the arc from its chord then has the ratio 1 between chord and radius, so that only the divisors remain. Six such arcs make the circumference; hence the first entry, six radii or three diameters.}
\Nt{33}{eP010}{10: the recursion is carried to the eleventh entry}{Calculated again: for the diameter 100,000,000 the eleven entries make 314,159,264.69, and the circumference is 314,159,265.36. Each further entry is about a quarter of the one before it. The first one left out is 0.52, and all that are left out together make 0.67.}
\NtHead{s5}{Passages 11–14}{The sine, versed sine, chord, and sagitta from the arc}
\Nt{34}{eP011}{11: the first term of a continued proportion}{The numbers of a continued proportion stand each in the same ratio to the next. With the radius $R$ as first and the arc $s$ as second term they are $R,\quad s,\quad \frac{s^2}{R},\quad \frac{s^3}{R^2},\quad \frac{s^4}{R^3},\ \ldots$ so that the $n$th term is $s^{n-1}/R^{n-2}$. This is how the book writes powers of the arc. Every term is a length again. The word for “term” is \emph{lü} \SA{率}.}
\Nt{35}{eP011}{11: the value of the fourth term}{The third term divided by the first is $s^2/R^2$. To multiply by the third term and divide by the first moves any number of this series two terms further, here from the second term to the fourth.}
\Nt{36}{eP011}{11: to be subtracted and is written separately}{The entries to be added stand in one column and those to be subtracted in another. Each column is added up, and one total is taken from the other. A single subtraction at the end replaces the change between adding and taking away.}
\Nt{37}{eP011}{11: the result obtained is the sine}{In today’s notation, for the arc $s$ of a circle of radius $R$, $R\sin\frac sR=s-\frac{s^3}{3!\,R^2}+\frac{s^5}{5!\,R^4}-\frac{s^7}{7!\,R^6}+\cdots$. Check with the radius 1 and the arc of 30 degrees, $\pi/6$: the four entries make 0.49999999, and the sine is 0.5.}
\Nt{38}{eP011}{11: marking the second, fourth, sixth, eighth, and further}{Cen Jiankong proposes signed numbers. In the old Chinese way of extracting roots a slanting stroke through a number shows that it is negative. Then all entries could stand in one column. He keeps the author’s two columns.}
\Nt{39}{eP012}{12: the result obtained is the versed sine}{The versed sine is what the cosine lacks of the radius. In today’s notation $R-R\cos\frac sR=\frac{s^2}{2!\,R}-\frac{s^4}{4!\,R^3}+\frac{s^6}{6!\,R^5}-\frac{s^8}{8!\,R^7}+\cdots$. Check with the radius 1 and 30 degrees: the four entries make 0.13397460, as they should.}
\Nt{40}{eP013}{13: the result obtained is the full chord}{The full chord joins the two ends of the arc. In today’s notation $2R\sin\frac{s}{2R}=s-\frac{s^3}{4\cdot3!\,R^2}+\frac{s^5}{4^2\cdot5!\,R^4}-\frac{s^7}{4^3\cdot7!\,R^6}+\cdots$. Check with the radius 1 and 30 degrees: the four entries make 0.51763809, as they should.}
\Nt{41}{eP013}{13: divides the third term by 4 beforehand}{With $\frac{s^2}{4R}$ in place of $\frac{s^2}{R}$ every step has its division by 4 already in it. The chord then needs exactly the same work as the sine.}
\Nt{42}{eP014}{14: the result obtained is the sagitta}{The sagitta, in Chinese the arrow, is the height of the arc over the middle of its chord. It is the versed sine of half the arc: $R-R\cos\frac{s}{2R}=\frac{s^2}{4\cdot2!\,R}-\frac{s^4}{4^2\cdot4!\,R^3}+\frac{s^6}{4^3\cdot6!\,R^5}-\cdots$. Check with the radius 1 and 30 degrees: the four entries make 0.03407417, as they should.}
\NtHead{s6}{Passages 15–19}{The arc from the chord, sine, versed sine, and sagitta}
\Nt{43}{eP015}{15: finding the arc length from the full chord}{In today’s notation, for the chord $c$, $s=c+\frac{1^2\,c^3}{4\cdot3!\,R^2}+\frac{1^2\cdot3^2\,c^5}{4^2\cdot5!\,R^4}+\frac{1^2\cdot3^2\cdot5^2\,c^7}{4^3\cdot7!\,R^6}+\cdots$. All entries are added. Check with the radius 1 and the chord of 30 degrees, 0.51763809: eight entries make 0.52359878, and that is $\pi/6$.}
\Nt{44}{eP015}{15: multiply it by 9}{The factors 9, 25, 49, 81, 121, 169 are the squares of 3, 5, 7, 9, 11, 13. They distinguish the way back, from the line to the arc, from the way there. How they were found stands at the end of Book 3.}
\Nt{45}{eP016}{16: the leading nonzero digit of an entry falls}{The rule when to stop: as soon as an entry is smaller than one unit of the last place. Where the signs change from entry to entry, this is safe. Where all entries are added, what is left out can come to more than the last entry shows, as with the eleven entries for the circumference.}
\Nt{46}{eP016}{16: finding the arc length from the sine}{In today’s notation, for the sine $x$, $s=x+\frac{1^2\,x^3}{3!\,R^2}+\frac{1^2\cdot3^2\,x^5}{5!\,R^4}+\frac{1^2\cdot3^2\cdot5^2\,x^7}{7!\,R^6}+\cdots$. This is the series of the arcsine. Check with the radius 1 and the sine 0.5: eight entries make 0.52359866, and the arc is 0.52359878.}
\Nt{47}{eP017}{17: finding the arc length from the versed sine}{In today’s notation, for the versed sine $v$, $s^2=R\Bigl(2v+\frac{1^2\,(2v)^2}{3\cdot4\,R}+\frac{1^2\cdot2^2\,(2v)^3}{3\cdot4\cdot5\cdot6\,R^2}+\frac{1^2\cdot2^2\cdot3^2\,(2v)^4}{3\cdot4\cdots8\,R^3}+\cdots\Bigr).$ The series gives the square of the arc; the root comes at the end. Check with the radius 1 and the versed sine of 30 degrees: eight entries give the arc 0.52359878, as they should.}
\Nt{48}{eP018}{18: the sagitta and multiply it by 8}{In today’s notation, for the sagitta $b$, $s^2=R\Bigl(8b+\frac{1^2\,(8b)^2}{4\cdot3\cdot4\,R}+\frac{1^2\cdot2^2\,(8b)^3}{4^2\cdot3\cdot4\cdot5\cdot6\,R^2}+\cdots\Bigr).$ The 8 comes from the fact that the sagitta of a small arc is close to $\frac{s^2}{8R}$. Check with the radius 1 and the sagitta of 30 degrees: eight entries give the arc 0.52359878, as they should.}
\Nt{49}{eP019}{19: extract the square root}{The sum of the entries is the third term $s^2/R$ of a continued proportion with the radius as first term. The first and the third term multiplied together make the square of the second, $s^2$, and the second is the arc.}
\Nt{50}{eP019}{19: an extra multiplication by 4}{The sagitta is the versed sine of half the arc. The rule for the versed sine would give the square of the half arc; for the whole arc the square is four times as large. In the later entries this factor is too often there, once more at every step, and is divided out again.}
\NtHead{s7}{Passages 20–22}{Shorter ways for large arcs}
\Nt{51}{eP020}{20: the number of recursive steps required grows considerable}{The size of the arc decides how fast the entries become small. For seven decimals the sine of 15 degrees needs four entries, that of 90 degrees eight. The way back is slower: from the sine to the arc it takes 17 entries at 45 degrees and 122 at 75 degrees. (Our count.)}
\Nt{52}{eP020}{20: the coversed sine of the given arc}{Two arcs that together make a quarter of the circle exchange their lines: the sine of the one is the cosine of the other. So an arc above 45 degrees is replaced by its complement, which is smaller and needs fewer entries.}
\Nt{53}{eP021}{21: which is the trigonometric increment}{With the radius 1 and a difference arc $d$, in today’s notation: $\sin(45^\circ\pm d)=\sin45^\circ\pm\sin45^\circ\,\bigl(\sin d\mp(1-\cos d)\bigr),$ $\cos(45^\circ\pm d)=\cos45^\circ\mp\sin45^\circ\,\bigl(\sin d\pm(1-\cos d)\bigr).$ The difference arc is at most 15 degrees, so that few entries suffice. Book 4 proves the rule with a figure of squares.}
\Nt{54}{eP021}{21: within 3 tenths of the radius}{The sines 0.3, 0.6, 0.8, and 0.9 belong to 17.5, 36.9, 53.1, and 64.2 degrees. With this division the arc that has to be calculated from its chord is never larger than 12.6 degrees, and every entry is less than an eightieth of the one before it. (Our calculation.)}
\Nt{55}{eP021}{21: to obtain the sine difference as altitude}{The two arcs end at two points of the circle. The difference of the sines and the difference of the cosines are the two legs of a right triangle whose hypotenuse joins these points. That is the chord of the difference arc, and the series for the arc from the chord can be used.}
\NtHead{s8}{Passages 23–29a}{Sine and cosine of a given angle}
\Nt{56}{eP023}{23: without the tables of the eight trigonometric lines}{This book of examples means it literally. Beside the ratio of the circumference and a few square roots, every number in it comes from the series of Book 1. For this edition all of them were calculated again. The book agrees with the right values, but for a few units in the last place; one mistake that goes further is mentioned at its place.}
\Nt{57}{eP023}{23: 1,296,000 seconds}{$360\cdot60\cdot60$. The given angle is $43\cdot3600+21\cdot60+50=156{,}110$ seconds.}
\Nt{58}{eP023}{23: double the fixed rate for the circumference}{A mathematical encyclopedia printed for the court in 1723 sets the diameter 10,000,000 and the circumference 31,415,926.5\ldots{} Here the radius is 10,000,000 and the diameter twice the fixed one, so that the circumference is 62,831,853, in today’s writing $2\pi R$.}
\Nt{59}{eP023}{23: an angular measure is the abstract count}{Degrees, minutes, and seconds say which part of a full turn is meant and hold for every circle. The series need the arc as a length on a circle of given radius. For the radius 1 that is what is called today the radian measure of the angle.}
\Nt{60}{eP024}{24: 6,866,295}{Calculated again: the entries are 7,568,426.38, 722,546.03, 20,694.11, 282.23, and 2.25, and with their signs they make 6,866,294.45. The book is half a unit too high, because it cuts off the ends of the numbers at each step.}
\Nt{61}{eP025}{25: Borrow 45 degrees}{The difference arc is 1 degree 38 minutes 10 seconds. Its third term is 8,154, where that of the whole arc was 5,728,107. So two entries are enough here for the sine and two for the versed sine; without the borrowed arc it took five.}
\Nt{62}{eP025}{25: as the constant for repeated use}{The third term, $s^2/R=5{,}728{,}107$, is needed at every step. Each step multiplies by it, divides by the radius, that is, moves the number seven places, and then divides by 6, 20, 42, and 72.}
\Nt{63}{eP025}{25: 289,593 (.2), as the third term}{In today’s notation, for the radius 1 and the difference arc $d$: $\sin(45^\circ-d)=\sin45^\circ-\sin45^\circ\,(\sin d+1-\cos d)$. Calculated again, the fourth term is 204,773.4 and the sine 6,866,294.45. The small number in brackets is the tenth part of the unit.}
\Nt{64}{eP027}{27: 2,729,924 as the versed sine}{Calculated again: the versed sine is 2,729,924.31 and the cosine 7,270,075.69. The book has 7,270,076, which is right.}
\Nt{65}{eP027}{27: 281,439 (.6), as the third term}{In today’s notation, for the radius 1 and the difference arc $d$: $\cos(45^\circ-d)=\cos45^\circ+\sin45^\circ\,(\sin d-1+\cos d)$. For an arc below 45 degrees the cosine is larger than that of 45 degrees, so the fourth term is added here.}
\Nt{66}{eP027}{27: sine of 46 degrees 38 minutes 10 seconds}{This angle and the one before make 90 degrees together. The sine of the one is the cosine of the other; nothing new has to be calculated. The two examples show the rule of the complementary arc.}
\NtHead{s9}{Passages 29b–31}{Two problems on a plane triangle}
\Nt{67}{eP029b}{29b: side \emph{AB} equal to 1 zhang}{In the Chinese text the points of the figures carry the signs of an old series that is used for counting: \SA{甲}, \SA{乙}, \SA{丙}, \SA{丁}, and so on. Here they are \emph{A}, \emph{B}, \emph{C}, \emph{D}. Lengths go by tens: 1 \emph{zhang} is 10 \emph{chi}, and then follow \emph{cun}, \emph{fen}, \emph{li}, and \emph{hao}. The side is 18.73 \emph{chi}.}
\Nt{68}{eP029b}{29b: the versed sine of the complementary angle}{The sine of 62 degrees is the cosine of 28 degrees, and that is the radius less the versed sine of 28 degrees. The smaller angle needs fewer entries. With the radius 100,000 the right values are 88,294.8 and, for the sine of 44 degrees, 69,465.8.}
\Nt{69}{eP029b}{29b: as the interior altitude (\emph{AH})}{The altitude cuts the triangle into two right triangles. In today’s notation it is $h=18.73\cdot\sin62^\circ=16.5376$, and the side \emph{AC} is $h/\sin44^\circ=23.8068$. Both steps together are the law of sines. The two pieces of the base follow from the theorem of Pythagoras.}
\Nt{70}{eP030}{30: as side \emph{BC}}{Calculated again, in \emph{chi}: the pieces of the base are 8.7932 and 17.1252, and together 25.9184. The book has all four decimals right.}
\Nt{71}{eP030}{30: find its versed sine, 28,066}{The second problem takes two sides and the angle between them, as they came out of the first. So the answer is known beforehand: the third side must be 18.73 \emph{chi} and the two other angles 62 and 74 degrees.}
\Nt{72}{eP031}{31: sum and difference of the larger base segment}{Let $h$ be the altitude and $p$, $q$ the two pieces of the base. The squares of the two sides are $h^2+p^2$ and $h^2+q^2$, and their difference is $p^2-q^2=(p+q)(p-q)$. So the third side is $\sqrt{23.8068^2-(p+q)(p-q)}=18.73$.}
\NtHead{s10}{Passages 32–34a}{The place of the Sun on the equator}
\Nt{73}{eP032}{32: the maximum obliquity between the ecliptic}{The angle between the yearly path of the Sun, the ecliptic, and the celestial equator. The book takes 23 degrees 29 minutes.}
\Nt{74}{eP032}{32: at 10 degrees of palace You}{The circle of the sky is divided into twelve palaces of 30 degrees each, named after twelve signs and counted from the winter solstice. Palace \emph{You} begins 30 degrees after the spring equinox. The Sun stands therefore 40 degrees after the equinox.}
\Nt{75}{eP032}{32: in the right-angled spherical triangle}{Its sides are arcs on the sphere: the Sun’s way on the ecliptic, 40 degrees, its distance from the equator, and the piece of the equator between. The book draws plane right triangles inside the sphere, whose sides are the sines of these arcs, and compares similar ones.}
\Nt{76}{eP033}{33: as the sine of the declination}{In today’s notation, with the obliquity $\varepsilon$ and the Sun’s longitude $\lambda$, the declination $\delta$ follows from $\sin\delta=\sin\varepsilon\sin\lambda$. Calculated again: $\delta$ is 14 degrees 50 minutes 28 seconds, as in the book.}
\Nt{77}{eP033}{33: taking the cosine of the declination}{In today’s notation, for the radius 1 and the arc $\alpha$ of the equator between the equinox and the point below the Sun: $\sin\alpha=\frac{\sqrt{\sin^2\lambda-\sin^2\delta}}{\cos\delta}$. The root is the line \emph{IH}.}
\Nt{78}{eP033}{33: alternatively, take the product}{The same formula without the first root: $\sin^2\alpha=\frac{\sin^2\lambda-\sin^2\delta}{1-\sin^2\delta}$. The differences of squares are written as sum times difference, which saves two squarings of seven-figure numbers.}
\Nt{79}{eP034a}{34a: 37 degrees 34 minutes 55 seconds}{Calculated again: 37 degrees 34 minutes 55.0 seconds. Between the equinox and the Sun lie 40 degrees on the ecliptic and only these 37.6 degrees on the equator.}
\Nt{80}{eP034a}{34a: equatorial co-ascension}{The place of the Sun measured on the equator, today called right ascension. The word speaks of the point of the equator that rises together with the Sun where the equator stands upright on the horizon.}
\NtHead{s11}{Passages 34b–38}{The place of Venus, by a perpendicular arc}
\Nt{81}{eP034b}{34b: ecliptic longitude palace Wu, 10 degrees 55 minutes}{Palace \emph{Wu} begins 30 degrees after the summer solstice, so that Venus stands 40 degrees 55 minutes after it. This is the angle \emph{D} of the next figure.}
\Nt{82}{eP035}{35: forming the oblique spherical triangle \emph{ADH}}{Its corners are the pole of the equator, the pole of the ecliptic, and Venus. Known are the distance of the poles, 23 degrees 29 minutes, the distance of Venus from the ecliptic pole, $90^\circ-6^\circ44'=83^\circ16'$, and the angle between them, 40 degrees 55 minutes. The third side gives the declination.}
\Nt{83}{eP035}{35: draw the quadrant arc \emph{GK}}{The equinox \emph{G} is 90 degrees away from both poles. Every great circle through it therefore meets the circle through the two poles at a right angle. So the arc through Venus splits the oblique triangle into two right-angled ones.}
\Nt{84}{eP036}{36: 6,504,430, as the sine of the perpendicular arc}{In today’s notation $\sin(\text{perpendicular})=\sin40^\circ55'\cdot\sin83^\circ16'$. Calculated again: 6,504,431.}
\Nt{85}{eP036}{36: 81 degrees 07 minutes 12 seconds}{Calculated again: 81 degrees 7 minutes 12.2 seconds. This is the piece between the ecliptic pole and the foot of the perpendicular. The distance of the two poles is taken from it, and what remains belongs to the second right-angled triangle.}
\Nt{86}{eP037}{37: find the hypotenuse \emph{HR}, 9,136,154}{The two legs lie inside the sphere: the sine of the perpendicular arc, and the piece \emph{OR} in the plane at right angles to it. Calculated again the hypotenuse is 9,136,157, and the declination that follows is 23 degrees 59 minutes 24.4 seconds. The book has 24.5.}
\Nt{87}{eP038}{38: accordingly find its cosine}{Here is a mistake in the calculation. From the sine 7,119,440 the cosine follows as $\sqrt{10{,}000{,}000^2-7{,}119{,}440^2}\approx7{,}022{,}362$; the book has 7,023,074. The difference arc becomes too small by ten seconds: 23 minutes 25.5 seconds, where the right value is 23 minutes 36 seconds.}
\Nt{88}{eP038}{38: palace Wu, 15 degrees 23 minutes 25}{In this one place the print has 35 and a half seconds, in two others 25 and a half. The right result, calculated from the given places of Venus, is 15 degrees 23 minutes 35.9 seconds. Whether the 35 is a slip of the cutter or the trace of a better calculation cannot be told.}
\NtHead{s12}{Passages 39–41}{The place of Venus, from three sides}
\Nt{89}{eP039}{39: 24 seconds 30 thirds}{A third is the sixtieth part of a second, as the second is of the minute. Thirty thirds are the half second of the problem before.}
\Nt{90}{eP039}{39: as the mean value}{Three sides of the oblique triangle are known now, and an angle is sought. With the sides $a=83^\circ16'$ and $b=23^\circ29'$ the mean value is $\tfrac12\bigl(\cos(a-b)-\cos(a+b)\bigr)=\sin a\sin b$. The sum arc is more than 90 degrees and its cosine negative; therefore the book adds the two numbers.}
\Nt{91}{eP039}{39: as the versed-sine difference}{In today’s notation, for the radius 1 and with the third side $c$, the angle $D$ at the ecliptic pole follows from $1-\cos D=\frac{\cos(a-b)-\cos c}{\sin a\sin b}.$ This is the law of cosines, written with the versed sine. The result, 40 degrees 55 minutes, is the longitude from which the problem before started.}
\Nt{92}{eP040}{40: see Part 1 of the}{The \emph{Thorough Investigation of Calendrical Phenomena} is an astronomical handbook of the court, printed in 1723.}
\Nt{93}{eP040}{40: 7,119,439, as the sine of the planet}{In today’s words the law of sines on the sphere: the sines of the sides are to each other as the sines of the opposite angles. The seconds that follow are taken over from the problem before, together with its mistake; the right value is 15 degrees 23 minutes 36 seconds.}
\NtHead{s13}{Passage 42}{How the explanation was found}
\Nt{94}{eP042}{42: obtained without following from an existing rule}{Two kinds of explanation are set against each other. One starts from a rule and ends when the rule is justified. The other builds something for its own sake and finds the rule on the way; it then explains more than the rule. The chords of an arc in many parts are such a thing, whatever they are used for.}
\Nt{95}{eP042}{42: the three expressions for the three-part arc}{With the radius 1 and the chord $c$ of one part, the chords of three, five, and seven parts are, in today’s notation, $3c-c^3$, $5c-5c^3+c^5$, and $7c-14c^3+7c^5-c^7$. The third is $(2-c^2)$ times the second less the first. This is the adding and subtracting of which the text speaks; it goes on without end.}
\Nt{96}{eP042}{42: expressions could be obtained by skipping ranks}{A tenth part of the arc is itself divided into ten, and so hundredths arise. In today’s words: to find the chord of $mn$ parts, one puts the expression for $n$ parts into that for $m$ parts. Three such steps lead from 10 to 10,000.}
\Nt{97}{eP042}{42: he compared them proportionally against one another}{In the chords of 100, 1,000, and 10,000 parts the same numbers appear, 24, 80, 168, and so on, each time with a smaller remainder. He reads the series for the arc from them. The calculation stands in the second half of this Book.}
\NtHead{s14}{Passages 43–50a}{The chord of two parts, first way}
\Nt{98}{eP043}{43: for once the term-coefficients are fixed}{A chord of two parts could be found from each given number anew. He wants the rule itself: which multiples of the second, fourth, sixth term and so on make up the chord, whatever the numbers are. This is what is called today a calculation with a power series in $c$.}
\Nt{99}{eP043}{43: very easy to solve by the right-triangle}{In today’s notation the chord of the double arc is $c_2=c\,\sqrt{4-c^2/R^2}$. This has a root in it. For the later steps, in which one expression is put into another, he needs it as a sum of terms of the continued proportion. That is why he takes the longer way.}
\Nt{100}{eP043}{43: forming the continued-proportion triangles}{Isosceles triangles, one inside the other. The two radii and the chord $c$ form the first. A second one, whose equal sides are $c$, has the same angle at its point; its base is $c^2/R$, the third term. The next has the base $c^3/R^2$, the fourth term, and so on. Every term becomes a line that one can see.}
\Nt{101}{eP043}{43: see \emph{Essential Principles of Mathematical Pattern}}{The court’s encyclopedia of mathematics, printed in 1723. It treats these triangles in its part on geometry.}
\Nt{102}{eP044}{44: generated by \emph{BC}, and then invert}{The first way to the chord of two parts goes through the half of one part. Let $c$ be the chord of one part and $u$ twice the chord of half a part. First the third term of $c$ is written by means of $u$; then this relation is turned around, so that $u$ disappears from the result.}
\Nt{103}{eP044}{44: a counterpart second term}{“Counterpart” stands for the Chinese \emph{you} \SA{又}, “again, another.” Beside the proportion $R,\,c,\,c^2/R,\ldots$ a second one is used, $R,\,u,\,u^2/R,\ldots$, with $u$ for twice the chord of half a part. Its terms carry this word to keep the two apart.}
\Nt{104}{eP044}{44: exceeds the third term \emph{CI} by one \emph{OP}}{Let $x=c^2/R$ be the third term of the one proportion and $y=u^2/R$ that of the other. The figure shows $x=y-\frac{y^2}{16R}.$ The proof lies in five equal right triangles around the point \emph{B}. This equation is the whole foundation of what follows; the letters $x$ and $y$ are ours.}
\Nt{105}{eP045}{45: Borrow 1 root as the radius}{To “borrow a root” is to say “let one unknown be given.” The method is the algebra that the Jesuits brought to China. The book uses it with several unknowns at once, and the small note compares this with the four unknowns of the older Chinese algebra: heaven, earth, human being, and thing.}
\Nt{106}{eP045}{45: \emph{Jade Mirror of the Four Elements}}{The work of Zhu Shijie, of 1303, which calculates with up to four unknowns.}
\Nt{107}{eP045}{45: shifting down one rank in place of dividing}{Terms with their numbers are written side by side, and only the numbers are multiplied, as in the multiplication of two many-figured numbers. The third term times the third, divided by the first, is the fifth: $\frac{T_mT_n}{T_1}=T_{m+n-1}.$ So a division by the radius is done by writing the result one place lower.}
\Nt{108}{eP045}{45: the double line}{An equals sign. Two long parallel strokes stand between the two sides of an equation.}
\Nt{109}{eP046}{46: and mark the minus}{Plus and minus are the words \emph{duo} \SA{多}, “more,” and \emph{shao} \SA{少}, “less.” In the calculations they stand as small signs beside the number. A number without a sign is positive.}
\Nt{110}{eP046}{46: $\tfrac{1}{16^{2}}$ of the ninth term}{In the print the denominators stand above the name of the term, one above the other: 16 and 16 again. The words of the text are “twice sixteen parts,” and later “three times” and “four times.” The small figures 2, 3, 4 at the 16 are our way of writing.}
\Nt{111}{eP046}{46: the two results are equal with common denominator}{He forms the powers of the equation $x=y-\frac{y^2}{16R}$, one after the other, up to the seventh. Each has $x$ alone on the left and a row of powers of $y$ on the right. The order of the terms in the print is from right to left.}
\Nt{112}{eP047}{47: 48 in the ninth term gives 3}{In today’s notation this is the third power, $\bigl(y-\frac{y^2}{16R}\bigr)^3$, with the numbers 1, −3, 3, −1. The next lines give 1, −4, 6, −4 for the fourth power, then 1, −5, 10 and 1, −6. They are the binomial coefficients; the book does not point this out.}
\Nt{113}{eP047}{47: truncated and unused}{From here on everything beyond a certain term is left out: the fifteenth in this calculation, the sixteenth for the chords, and the seventeenth for the versed sines. The first terms of a series do not depend on the later ones, so that all numbers that are kept are exact.}
\Nt{114}{eP048}{48: take the corresponding left-and-right equal expressions}{A series is inverted here. On the right the higher powers of $y$ are removed one after another, by adding suitable multiples of the higher equations: once the second power, then 2, 5, 14, 42, and 132 times the following ones. In the end $y$ stands alone. The table of Book 3, leaf 10 back, shows all steps.}
\Nt{115}{eP048}{48: (all denominators being as above)}{A “part” is a fraction with the denominator that belongs to its term: for the fifth term a sixteenth, for the seventh $\frac{1}{16^2}$, for the ninth $\frac{1}{16^3}$, and so on. “5 parts of the ninth term” are $\frac{5}{16^3}$ of it. In the chords that follow a 4 stands before these sixteens.}
\Nt{116}{eP049}{49: 5 parts of the ninth term plus 14}{The numbers 1, 1, 2, 5, 14, 42, 132 are called today the Catalan numbers, $\frac{1}{k+1}\binom{2k}{k}$. They stand in the last row of the table on leaf 10 back of Book 3, in both tables on leaf 12, and in the text of leaves 11 and 12. The book has no name and no formula for them.}
\Nt{117}{eP049}{49: The result on the left is the aggregate}{In today’s notation, with $x=c^2/R$, $y=x+\frac{x^2}{16R}+\frac{2x^3}{16^2R^2}+\frac{5x^4}{16^3R^3}+\frac{14x^5}{16^4R^4}+\frac{42x^6}{16^5R^5}+\frac{132x^7}{16^6R^6}+\cdots$. This is the inverse of $x=y-\frac{y^2}{16R}$.}
\Nt{118}{eP049}{49: 2 second terms minus \Fr{1}{4} of the fourth}{The chord of two parts, in today’s notation: $c_2=2c-\frac14\Bigl(\frac{c^3}{R^2}+\frac{c^5}{16R^4}+\frac{2c^7}{16^2R^6}+\frac{5c^9}{16^3R^8}+\cdots\Bigr).$ It is the series of $c\,\sqrt{4-c^2/R^2}$ and has no end; the book stops at the sixteenth term.}
\Nt{119}{eP050a}{50a: take their respective fractional parts and add them}{An example of ours: for the radius 1 and one part of 60 degrees the chord is 1 and all terms are 1. The rule gives 1.7320513 with the terms up to the sixteenth. The chord of 120 degrees is $\sqrt3=1.7320508$.}
\NtHead{s15}{Passages 50b–53a}{The chord of two parts, second way}
\Nt{120}{eP050b}{50b: Another rule: Referring to the preceding figure}{The second way to the same chord. It looks for the piece $w$ by which the chord of two parts is shorter than twice the chord $c$ of one part. The figure gives, in today’s notation, $\frac{c^3}{4R^2}=w-\frac{w^2}{4c}$, an equation of the same form as before, now between fourth terms.}
\Nt{121}{eP051}{51: that is, \Fr{1}{8}}{The piece $w$ by which the chord of two parts is too short is cut into two equal halves, \emph{UH} and \emph{Hα}. A quarter of a term halved is an eighth.}
\Nt{122}{eP051}{51: so the two results are equal}{The powers of the equation have the same numbers as in the first way: 1, −2, 1, then 1, −3, 3, −1, and so on. Only one denominator 4 more stands before them.}
\Nt{123}{eP053a}{53a: is the aggregate term-expression for finding \Fr{1}{4}}{The numbers 1, 1, 2, 5, 14, 42, 132 come out a second time, now for the fourth, sixth, eighth term and so on. They stand in the last row of the table of Book 3, leaf 17 back, and in the text beside it.}
\Nt{124}{eP053a}{53a: agreeing completely with the preceding result}{Both ways solve an equation of the form $x=y-\frac{y^2}{a}$ by a series, and such an equation has always the same solution, $y=x+\frac{x^2}{a}+\frac{2x^3}{a^2}+\frac{5x^4}{a^3}+\cdots$. This remark is ours; the book compares the numbers.}
\NtHead{s16}{Passages 53b–57a}{The chord of two parts, third way}
\Nt{125}{eP053b}{53b: forming the right triangle \emph{BDδ}}{The third way starts from the theorem of Pythagoras. The hypotenuse is $2c$, the short leg is the third term $c^2/R$, and the long leg is the chord of two parts, so that $c_2=\sqrt{4c^2-c^4/R^2}$. The root is then extracted, term by term.}
\Nt{126}{eP054}{54: the gnomon area \emph{Bβabγδ}}{The square on the long leg is drawn in the corner of the square on the hypotenuse. What remains is a strip with a bend, called after the carpenter’s square or the bent sounding stone. Its area is the square on the short leg. The figure has so many points that the signs of other old series, the trigrams and the lunar mansions, serve as letters.}
\Nt{127}{eP054}{54: value of the altitude is not yet known}{Let $D$ be the difference between the hypotenuse $2c$ and the long leg. The gnomon has the area $D(4c-D)=\frac{c^4}{R^2}$. If $D$ were known, one could divide by $4c-D$. He divides by $4c$, gets a value that is a little too small, and corrects it again and again.}
\Nt{128}{eP055}{55: is like the first quotient}{In the extraction of a square root by hand the figures of the root are found one after another. From the first figure and the remainder follows the second, from both the third. He does the same with terms in place of figures. “Edge” and “corner” are the names for the parts of the gnomon in that rule.}
\Nt{129}{eP055}{55: double the first quotient to obtain \Fr{2}{4}}{In today’s notation, for the difference $D$ and the pieces $q_1,q_2,\ldots$ of which it is made up: $q_1=\frac{c^3}{4R^2}$, and every further piece is $q_{k+1}=\frac{\bigl(2(q_1+\cdots+q_{k-1})+q_k\bigr)\,q_k}{4c}.$ The rule improves the solution of $4c\,D=\frac{c^4}{R^2}+D^2$ step by step.}
\Nt{130}{eP056}{56: Adding all the quotients together gives}{The numbers for the tenth term are $1+4=5$, for the twelfth $6+8=14$, for the fourteenth $6+20+16=42$, and for the sixteenth $4+40+56+32=132$. So the Catalan numbers come out a third time, now each as a sum. The addition is the second table of Book 3, leaf 23 front.}
\Nt{131}{eP057a}{57a: identical once again with the preceding result}{Three ways have led to the same numbers: by the half of one part, by the piece that is missing, and by the root.}
\Nt{132}{eP057a}{57a: matching the full chord of the one-part arc}{The rule means: whatever the arc is, the chord of its double is found from its own chord in this way.}
\NtHead{s17}{Passages 57b–61a}{Three, four, and five parts}
\Nt{133}{eP057b}{57b: setting the radius of the circle}{From the two ends of the whole arc the chord of two parts is laid off on its chord. The two pieces overlap. In today’s notation, with $c$, $c_2$, $c_3$ for the chords of one, two, and three parts: $c_3=2c_2-\frac{c_2\,(2c-c_2)}{c}-c$.}
\Nt{134}{eP057b}{57b: still leaves an excess of one}{Of the doubled chord of two parts first the small piece \emph{JL} is taken away, which was found by proportion, and then a piece as long as the chord of one part. The four-sided figure \emph{CDLK} is a parallelogram; so its lower side is as long as \emph{CD}.}
\Nt{135}{eP058}{58: Then multiply this difference of term-expressions}{Two endless series are multiplied, and all terms after the fourth cancel. In today’s words this holds because the Catalan numbers satisfy $C_n=C_0C_{n-1}+C_1C_{n-2}+\cdots+C_{n-1}C_0$; for instance $14=5+2+2+5$. The book sees it in the numbers.}
\Nt{136}{eP058}{58: that is, 3 second terms minus 1 fourth}{In today’s notation $c_3=3c-\frac{c^3}{R^2}$, exact and with two terms only. For the radius 1 and the angle $2\theta$ of one part it is the formula $\sin3\theta=3\sin\theta-4\sin^3\theta$.}
\Nt{137}{eP059}{59: it can be extended without end}{The easy proof, which lays the chord of one part three times along the chord of the whole arc, does not carry over to more parts. The method of the book works from any number of parts to the next but one, and so for all.}
\Nt{138}{eP060}{60: shifting the term-expression of \emph{BD} or \emph{FD} down}{To go down two ranks is to multiply by the third term and divide by the first, that is, by $c^2/R^2$. In today’s notation the chord of four parts is $c_4=2c_2-\frac{c^2}{R^2}\,c_2$.}
\Nt{139}{eP060}{60: subtracting minus from minus leaves the result minus}{The rule for signed numbers, in the words “more” and “less.” The fourth term has $-2-8=-10$. In the sixth, $-2$ less $-16$ is $+14$: the number to be taken away is the larger, and the sign turns over.}
\Nt{140}{eP061a}{61a: with three places in between}{The general rule of this method, in today’s notation, is $c_{n+2}=\Bigl(2-\frac{c^2}{R^2}\Bigr)c_n-c_{n-2}.$ From $n+2$ one goes back over $n+1$, $n$, and $n-1$ to $n-2$. The expressions that arise in this way are closely related to what are called today the Chebyshev polynomials.}
\Nt{141}{eP061a}{61a: 5 second terms minus 5 fourth terms}{In today’s notation $c_5=5c-\frac{5c^3}{R^2}+\frac{c^5}{R^4}$. Like the chord of three parts it is exact and has an end. This holds for every odd number of parts. For an even number a root is involved, and the series goes on without end.}
\NtHead{s18}{Passages 61b–63}{Ten parts}
\Nt{142}{eP061b}{61b: would still be overwhelmingly cumbersome}{By steps of two, ten thousand parts would take five thousand steps. By multiplication, $10\cdot10\cdot100$ or $10\cdot1{,}000$, it takes three more steps after ten.}
\Nt{143}{eP062}{62: treating the two-part arc as a single sub-arc}{Five parts, each of which consists of two. In today’s words the expression $c_2$ is put in place of $c$ in $5c-\frac{5c^3}{R^2}+\frac{c^5}{R^4}$. For this he needs the third and the fifth power of the series $c_2$.}
\Nt{144}{eP063}{63: 10 times the second term minus 165 parts}{The chord of ten parts. The parts have the denominators $4$, $4\cdot16$, $4\cdot16^2$ and so on; so the result is $c_{10}=10c-\frac{165}{4}\frac{c^3}{R^2}+\frac{3{,}003}{4\cdot16}\frac{c^5}{R^4}-\frac{21{,}450}{4\cdot16^2}\frac{c^7}{R^6}+\cdots$. All eight numbers of the book are right.}
\NtHead{s19}{Passages 64–69}{A hundred parts}
\Nt{145}{eP064}{64: for this sets up the calculation by treating}{A tenth of the hundred-part arc is taken as one part. In today’s words the expression $c_{10}$ is put into itself. First the powers of $c_{10}$ are needed, from the second to the fifteenth; the tables that follow give them.}
\Nt{146}{eP064}{64: only the positional numerals are written out}{Until now numbers were written in words, “four hundred eight.” From here on the nine figures and a circle for zero stand one after another, as in our way of writing, because the numbers grow to more than fifty places.}
\Nt{147}{eP065}{65: the numerators of the remaining terms by 4}{Every term has its own denominators, first 4 and then one 16 more at each step. If a fourth of the whole expression is taken, the first term already has its 4, and the others get a new 4 beside the old one: $4\cdot4=16$. So their numerators are multiplied by 4 to fit the standard denominators.}
\Nt{148}{eP066}{66: Leaving aside the one factor of 16}{The powers get higher denominators each time. The book writes every power twice, once as it comes out of the multiplication and once over the standard denominators, so that later only the numerators have to be added.}
\Nt{149}{eP067}{67: the aggregate number of the second term}{Now the powers of $c_{10}$ are multiplied by the coefficients of $c_{10}$ itself, 10, −165, 3,003 and so on, and added up in eight steps, the eight “entries.” The last entry is the chord of a hundred parts.}
\Nt{150}{eP068}{68: skip each up by one decimal place}{To multiply by 10. The first step is ten times the chord of ten parts, and the numbers of that chord are known; only a zero is added to each.}
\Nt{151}{eP069}{69: the plus and minus signs of the respective}{In the chord of ten parts the signs change up to the tenth term; from the twelfth on all are minus. The reason, not given in the book: for an even number of parts the chord contains the root $\sqrt{4-c^2/R^2}$, whose series has only minus signs after its beginning.}
\NtHead{s20}{Passages 70–73}{A thousand and ten thousand parts}
\Nt{152}{eP070}{70: the term-expression for the full chord of the hundred-part whole arc}{All eight numbers are right. A formula of today gives them at once: $c_n=nc-\frac{n(n^2-1)}{4\cdot3!}\frac{c^3}{R^2}+\frac{n(n^2-1)(n^2-9)}{4^2\cdot5!}\frac{c^5}{R^4}-\frac{n(n^2-1)(n^2-9)(n^2-25)}{4^3\cdot7!}\frac{c^7}{R^6}+\cdots$. The book has only the numbers, found by multiplication.}
\Nt{153}{eP070}{70: the structural principle would be identical}{In today’s words: whether $c_{10}$ is put into $c_{100}$ or $c_{100}$ into $c_{10}$, the chord of a thousand parts comes out. He chooses the first, because the powers of $c_{10}$ are already there.}
\Nt{154}{eP071}{71: What is obtained in the eighth entry}{Each of the tables follows one, two, or three terms through the eight steps. The numbers that are added or taken away are products of a coefficient of the hundred-part chord with a power of the ten-part chord. The names of the steps in square brackets are ours; the print has them only beside the first terms. The last lines belong to the chord of a thousand parts, and all of them are right.}
\Nt{155}{eP072}{72: what is the term-expression for the full chord of the ten-thousand-part}{The last step of the ladder. The tables for the sixth to the sixteenth term of this chord fill the leaves 46 back to 48 back of Book 3.}
\Nt{156}{eP073}{73: for the full chord of the ten-thousand-part whole arc}{The last table ends with the largest number of Book 3, with fifty-two figures. It was calculated again with the formula of today for the chord of $n$ parts and is right. So are all the other last lines for the chords of 100, 1,000, and 10,000 parts.}
\NtHead{s21}{Passages 74–80}{From the chords of many parts to the arc}
\Nt{157}{eP074}{74: reason why they cannot be made identical}{The thought of the whole work in a few lines. However small the parts are, a chord never becomes an arc. But the finer the division, the more clearly the remainder shows its law; and if one knows the law, one knows what is left when the remainder is gone. Today this is called passing to a limit.}
\Nt{158}{eP074}{74: the whole fourth term is slightly more than}{The question is which part of the fourth term is taken away when the \emph{whole arc} counts as second term. For 100 parts of the size $c$ the second term is $100c$ and the fourth $1{,}000{,}000$ times $c^3/R^2$. Taken away are $41{,}662.5$ times $c^3/R^2$. The ratio is 24.0024.}
\Nt{159}{eP075}{75: that fractional remainder necessarily vanishes completely}{In today’s notation the three quotients 24.0024, 24.000024, and 24.00000024 are the values of $\frac{24}{1-1/n^2}$ for $n=100$, 1,000, and 10,000. For $n$ growing without end the limit is 24. The formula is ours; the book reads the 24 from the three numbers.}
\Nt{160}{eP075}{75: yields 80 parts (with decimal remainder .07, inexact)}{The sixth term is compared with the part of the fourth that was found before. In today’s notation the quotient is $\frac{80}{1-9/n^2}$; for $n=100$ that is 80.072, then 80.00072 and 80.0000072.}
\Nt{161}{eP076}{76: the full chord from the arc length as}{What this means is $\frac{1}{24\cdot80}=\frac{1}{1{,}920}$: the eightieth part of the twenty-fourth part. Every new divisor belongs to the entry before it, not to the arc.}
\Nt{162}{eP076}{76: yields 168 parts (with decimal remainder .42, inexact)}{In today’s notation the quotient is $\frac{168}{1-25/n^2}$: 168.42 for $n=100$, 168.0042 for 1,000, and 168.000042 for 10,000.}
\Nt{163}{eP076}{76: already reaches the units place}{For the tenth term the hundred-part arc gives 289.42 in place of 288. In today’s notation the quotient is $\frac{288}{1-49/n^2}$, and the disturbance grows from term to term: 1, 9, 25, 49 and so on stand over $n^2$. With 1,000 and 10,000 parts it is small enough.}
\Nt{164}{eP077}{77: yields 443 parts (with decimal remainder .59, inexact)}{Calculated again, the quotients for the twelfth term are 443.593, 440.0356, and 440.000356. The whole number that remains is 440.}
\Nt{165}{eP078}{78: yields 631 parts (with decimal remainder .64, inexact)}{Calculated again, the quotients for the fourteenth term are 631.643, 624.0755, and 624.000755. The whole number that remains is 624.}
\Nt{166}{eP079}{79: yields 840 parts (with decimal remainder .0014, inexact)}{The table of the quotients in today’s notation: the $(2k+2)$th term has $\frac{4\cdot2k(2k+1)}{1-(2k-1)^2/n^2}$. With ten times as many parts the remainder is a hundred times smaller. This explains why the zeros in the book grow by two at each step.}
\Nt{167}{eP079}{79: divide by the single newly adjoined denominator}{To calculate $\frac{s^5}{1{,}920R^4}$ one does not need $s^5$. The entry before, $\frac{s^3}{24R^2}$, is multiplied by $\frac{s^2}{R^2}$ and divided by 80. This is the form in which Book 1 gives all rules.}
\Nt{168}{eP080}{80: division by 4 is common to every term}{$24=4\cdot2\cdot3$, $80=4\cdot4\cdot5$, $168=4\cdot6\cdot7$, and so on. The products of all divisors up to an entry are in today’s notation $4\cdot3!$, $4^2\cdot5!$, $4^3\cdot7!$. So the series is the one that Book 1 gives for the full chord.}
\Nt{169}{eP080}{80: on to infinity can all be known}{Seven divisors were calculated, from 24 to 840. That the eighth is $4\cdot16\cdot17$, and so on without end, is concluded from their regular form. The book does not prove it. The formula for the chord of $n$ parts, given in our note to the hundred-part chord, shows that the conclusion is right.}
\NtHead{s22}{Passages 81–89a}{The series turned around: the arc from the chord}
\Nt{170}{eP081}{81: by inverting those term-expressions}{The chord is known as a series of the arc. Now the arc is wanted as a series of the chord. In today’s words the series $c=s-\frac{s^3}{24R^2}+\frac{s^5}{1{,}920R^4}-\cdots$ is inverted, by the same means as the equation for the chord of two parts at the beginning of Book 3.}
\Nt{171}{eP081}{81: to represent the full chord as a counterpart}{Two rows are carried along. On the right stands the chord as a series of the arc; on the left the chord as one unknown. Whatever is done on the right is done on the left. When on the right only the arc is left, the left row says how it is made up from the chord.}
\Nt{172}{eP081}{81: the ratio is 1 to 3 and \Fr{1}{3}}{The product has the denominator $24\cdot24$, but the place has $24\cdot80$. To write it over the second, its numerator must be multiplied by $\frac{80}{24}=3\tfrac13$.}
\Nt{173}{eP081}{81: the ratio is 1 to 25 and \Fr{1}{5}}{$\frac{168\cdot288}{24\cdot80}=25\tfrac15$. The two other examples, a little further on, are $\frac{288\cdot440}{24\cdot80}=66$ and $\frac{288\cdot440\cdot624}{24\cdot80\cdot168}=245\tfrac17$.}
\Nt{174}{eP083}{83: squaring the base numbers themselves, multiply by 10}{Cen Jiankong replaces the long multiplications by fixed factors. The factor for two columns depends on their places only: second with second $\frac{10}{3}$, second with third 7, second with fourth 12. All factors in his notes to this Book were calculated again and are right.}
\Nt{175}{eP084}{84: the two base numbers minus 2 and minus}{The fifth term has −2 because the square of the chord begins with $s^2-\frac{2s^4}{24R^2}$; the fourth has −1. The product, $+2$, is multiplied by $\frac{10}{3}$ and gives $6\tfrac23$ in the third column. In our way of writing this is one step in forming $c^3$.}
\Nt{176}{eP085}{85: Because the first entry on the right lacks}{The first step of the inversion. The chord is $s-\frac{s^3}{24R^2}+\cdots$. To remove the second member he adds a twenty-fourth part of the fourth term of the chord, $\frac{c^3}{24R^2}$. On the left stands then $c+\frac{c^3}{24R^2}$, and on the right $s$ and terms from the sixth on.}
\Nt{177}{eP085}{85: 402 and \Fr{3}{5}}{Cen Jiankong’s numbers are the numerators of the fourth term $c^3/R^2$, written as a series of the arc: 1, −3, 13, $-68\tfrac13$, $402\tfrac35$, −2,555, $17{,}082\tfrac{1}{35}$, with the denominators 1, 24, $24\cdot80$, and so on. Calculated again; all are right.}
\Nt{178}{eP086}{86: the second entry on the right lacks 9}{The sixth term had $+1$ at the beginning, and the first step has brought $-10$. So $-9$ is left, and the next step must add nine times the sixth term of the chord. This is how the numerator 9 of the result comes in; the later ones, 225, 11,025 and so on, arise in the same way.}
\Nt{179}{eP087}{87: single whole second term, which is the arc}{After seven steps all higher terms have gone from the right side, as far as the sixteenth. The factors by which the rows had to be multiplied, 1, 9, 225, 11,025, 893,025, 108,056,025, and 18,261,468,225, stand now on the left as numerators.}
\Nt{180}{eP087}{87: the term-expressions for finding the arc length from}{In today’s notation $s=c+\frac{1}{24}\frac{c^3}{R^2}+\frac{9}{24\cdot80}\frac{c^5}{R^4}+\frac{225}{24\cdot80\cdot168}\frac{c^7}{R^6}+\cdots$. The numerators are the squares of 1, 3, 15, 105, 945, 10,395, and 135,135, that is, of the products $1\cdot3$, $1\cdot3\cdot5$, $1\cdot3\cdot5\cdot7$ and so on of the odd numbers.}
\Nt{181}{eP088}{88: successively divide each following term}{The large numerators need not be kept. Divided one by the other they give 1, 9, 25, 49, 81, 121, 169, the squares of the odd numbers. The rule of Book 1 uses these small factors: each entry comes from the entry before it.}
\Nt{182}{eP089a}{89a: square roots all increase successively by 2}{In our way of writing, the entry with $c^{2k+1}$ comes from the one before it by the factor $\frac{(2k-1)^2}{4\cdot2k(2k+1)}\frac{c^2}{R^2}$. The book has calculated seven factors and takes the rule from their regular form. The rule is right for all $k$.}
\NtHead{s23}{Passages 89b–90}{From the chord to the sine}
\Nt{183}{eP089b}{89b: itself the full chord of the arc \emph{BGE}}{The key to the sine. In a circle of half the size, drawn over the radius as diameter, the angle at the center is twice as large and the radius half as large; so the arc is as long as before. The sine in the large circle is a full chord in the small one.}
\Nt{184}{eP090}{90: a division by 4 is already tacitly embedded}{In our way of writing: in the rule for the chord, $\frac{s^2}{4R^2}$, the radius $R$ is replaced by $\frac R2$, and $\frac{s^2}{4(R/2)^2}=\frac{s^2}{R^2}$. So the rule for the sine is the rule for the chord without the 4. The same holds for the way back.}
\NtHead{s24}{Passages 91–92}{The versed sine of two parts}
\Nt{185}{eP091}{91: of a one-part arc \Fr{1}{2} of the third}{The versed sine $v$ of an arc and its full chord $c$ are connected by $c^2=2Rv$. So $v=\frac{c^2}{2R}$, the half of the third term when the chord is the second. This is why Book 4 uses the third, fifth, seventh term and so on, where Book 3 used the even ones.}
\Nt{186}{eP091}{91: leaves the remainder \emph{CK}, which equals \emph{JM}}{The versed sine of the double arc is put together from three pieces that lie one after another on the radius: twice the versed sine of the single arc, and between them one piece that is a little shorter than twice that. In today’s notation $v_2=2v+\bigl(2v-\frac{2v^2}{R}\bigr)$.}
\Nt{187}{eP092}{92: it extends all the way to infinity}{For a single number the figure is enough. To go on to 10,000 parts he needs the rule in general form, and for that the “borrowed root,” the calculation with unknowns.}
\Nt{188}{eP092}{92: $\tfrac{2}{2^{2}}$ of the fifth term}{The denominators of this Book are powers of 2: the third term has 2, the fifth $2^2$, the seventh $2^3$. Written in this way every term is a pure power of the versed sine, $\frac{T_{2k+1}}{2^k}=\frac{v^k}{R^{k-1}}$, with $T_{2k+1}$ for the term of that number. The numerators are then the coefficients of the powers of $v$.}
\Nt{189}{eP092}{92: the term-expression for the versed sine of the two-part whole arc}{In today’s notation $v_2=4v-\frac{2v^2}{R}$. This is exact and has only two terms; for the radius 1 it is the formula $1-\cos2\alpha=4(1-\cos\alpha)-2(1-\cos\alpha)^2$. The way through the versed sine needs none of the endless series that the chord of two parts brought with it.}
\NtHead{s25}{Passages 93–96}{Three, four, and five parts}
\Nt{190}{eP093}{93: unfold the planar figure \emph{BCDH} to the right}{The figure is turned over the line \emph{BH}, like a sheet of paper over a fold. The line from \emph{B} to the end of the second arc then falls on the line from \emph{B} that belongs to the third arc. Lengths that were far apart lie side by side and can be compared.}
\Nt{191}{eP094}{94: the term-expression for the versed sine of the three-part whole arc}{In today’s notation $v_3=9v-\frac{12v^2}{R}+\frac{4v^3}{R^2}$. For the radius 1 this is the formula for the cosine of the triple angle, $\cos3\alpha=4\cos^3\alpha-3\cos\alpha$, written with $v=1-\cos\alpha$.}
\Nt{192}{eP094}{94: in order to preserve uniformity}{For three parts a shorter way would do. He takes the same four steps as for all later numbers of parts: double the last versed sine; take away its product with $\frac vR$; take away the versed sine of the arc that has two parts less than the new one; add twice the versed sine of one part.}
\Nt{193}{eP095}{95: the term-expression for the versed sine of the four-part whole arc}{In today’s notation $v_4=16v-\frac{40v^2}{R}+\frac{32v^3}{R^2}-\frac{8v^4}{R^3}$. The same comes out if the rule for the double arc is used twice, a check that the book does not make.}
\Nt{194}{eP096}{96: the term-expression for the versed sine of the five-part whole arc}{In today’s notation $v_5=25v-\frac{100v^2}{R}+\frac{140v^3}{R^2}-\frac{80v^4}{R^3}+\frac{16v^5}{R^4}$. The first number is always the square of the number of parts: 4, 9, 16, 25.}
\Nt{195}{eP096}{96: recursive layer-by-layer addition-and-subtraction method}{The general rule, in today’s notation, with $v$ for the versed sine of one part and $v_n$ for that of $n$ parts: $v_{n+1}=2v_n-\frac{2v\,v_n}{R}-v_{n-1}+2v.$ It leads, as for the chords, to what are called today the Chebyshev polynomials. Here all of them have an end, for even and for odd numbers of parts.}
\NtHead{s26}{Passage 97}{Ten parts}
\Nt{196}{eP097}{97: multiply the preceding third-term expression}{Ten parts are twice five parts. In today’s notation $v_{10}=4v_5-\frac{2v_5^2}{R}$, the rule for the double arc with $v_5$ in place of $v$. The tables show first the square of $v_5$, then its double, and last the subtraction.}
\Nt{197}{eP097}{97: what is obtained in the second entry}{The versed sine of ten parts: $100v-\frac{1{,}650v^2}{R}+\frac{10{,}560v^3}{R^2}-\cdots$. The table stops at the seventeenth term. The full expression has two members more, $+5{,}120$ of the nineteenth term and $-512$ of the twenty-first; they have no influence on what is kept.}
\NtHead{s27}{Passages 98–101}{A hundred parts}
\Nt{198}{eP099}{99: find the term-expressions of the fifth, seventh}{The powers of the versed sine of ten parts are needed, from the second to the eighth. Each block of the tables multiplies the last power once more by the first: the upper row is the multiplicand, the rows between the strokes are the partial products, and the lowest row is their sum.}
\Nt{199}{eP099}{99: record their numerical tables}{The blocks for the fourth and the fifth power stand twice in the print, once on leaves 12 and 13 and again on leaves 13 and 14 of Book 4. The numbers agree, except for one figure that was cut wrongly the first time: a 3 for a 5 in the seventeenth term, leaf 13 front.}
\Nt{200}{eP100}{100: setting out only the entry-by-entry addition-and-subtraction table}{Now the powers are multiplied by the coefficients 100, −1,650, 10,560 and so on of the ten-part versed sine and added up in eight steps. The result is the versed sine of a hundred parts, on the next leaves.}
\Nt{201}{eP101}{101: term-expression for the versed sine of the hundred-part whole arc}{A formula of today gives all numbers at once: $v_n=n^2v-\frac{n^2(n^2-1)}{6}\frac{v^2}{R}+\frac{n^2(n^2-1)(n^2-4)}{90}\frac{v^3}{R^2}-\cdots$. Apart from the sign, the coefficient of $v^k$ is $\frac{2^k}{(2k)!}\,n^2(n^2-1)(n^2-4)\cdots\bigl(n^2-(k-1)^2\bigr)$. For 100 parts all eight numbers of the book are right.}
\NtHead{s28}{Passages 102–105}{A thousand and ten thousand parts}
\Nt{202}{eP102}{102: only the entry-by-entry addition-and-subtraction table is set out below}{In the eleventh term of these tables, Book 4, leaf 18 front, a zero is missing in the second line, and unlike most slips this one went into the calculation. The print ends therefore with 8,818,077,603,192\ldots{} and takes the wrong number over into the tables for 10,000 parts. The right numbers stand in square brackets beside those of the print.}
\Nt{203}{eP103}{103: term-expression for the versed sine of the thousand-part whole arc}{All last lines were calculated again with the formula of today for the versed sine of $n$ parts. In the print only the eleventh term is wrong, by its lost zero, and the first has one zero too few.}
\Nt{204}{eP104}{104: what is the term-expression for the versed sine of the ten-thousand-part}{For the eleventh term the print has 88,183,395,055,\ldots{}, because of the zero that is missing in the table for a thousand parts. The first nine figures are those of the right number. The quotients for which the number is needed later do not change.}
\Nt{205}{eP105}{105: term-expression for the versed sine of the ten-thousand-part whole arc}{The last table ends with the largest number of the book, with fifty-four figures. In the print it is a little different, because of the lost zero in the table for a thousand parts, but its first twenty-two figures are right. The thirteenth and fifteenth terms are touched in the same way.}
\NtHead{s29}{Passages 106–110}{From the versed sines of many parts to the arc}
\Nt{206}{eP106}{106: comparing them proportionally in succession}{The passage to the limit for the versed sine, done like that for the chord. For the arc $s=nc$ the third term is $n^2$ times that of one part. Each number of the table is multiplied by $n^2$ and divided by the next; what comes out is the divisor that leads from one entry to the next.}
\Nt{207}{eP106}{106: yields 12 parts (with decimal remainder .0012, inexact)}{In today’s notation this quotient is $\frac{12}{1-1/n^2}$: 12.0012 for $n=100$, 12.000012 for 1,000, and 12.00000012 for 10,000. The limit is 12.}
\Nt{208}{eP106}{106: yields 30 parts (with decimal remainder .012, inexact)}{In today’s notation $\frac{30}{1-4/n^2}$, with the values 30.012, 30.00012, and 30.0000012 for 100, 1,000, and 10,000 parts.}
\Nt{209}{eP107}{107: yields 56 parts (with decimal remainder .05, inexact)}{In today’s notation $\frac{56}{1-9/n^2}$, with the values 56.0504, 56.000504, and 56.00000504. For the next divisor, 90, the 9 is replaced by 16.}
\Nt{210}{eP108}{108: yields 132 parts (with decimal remainder .33, inexact)}{Calculated again, the quotients are 132.3308, 132.0033, and 132.000033, in today’s notation $\frac{132}{1-25/n^2}$.}
\Nt{211}{eP109}{109: 241 parts (with decimal remainder .1, inexact)}{Calculated again: 241.18, 240.0118, and 240.000118. In general, in today’s notation, the quotient is $\frac{(2k+1)(2k+2)}{1-k^2/n^2}$, so that a hundred parts serve less and less as $k$ grows.}
\Nt{212}{eP110}{110: take \Fr{1}{2} of it as the initial value}{The rule of Book 1 for the versed sine is now derived as far as the seventeenth term: $\frac{s^2}{2R}-\frac{s^4}{2\cdot12\,R^3}+\frac{s^6}{2\cdot12\cdot30\,R^5}-\cdots$.}
\Nt{213}{eP110}{110: 2 is the product of 1 and 2}{So the products of the divisors are $1\cdot2$, $1\cdot2\cdot3\cdot4$, $1\cdot2\cdots6$, in today’s writing $2!$, $4!$, $6!$ and so on.}
\Nt{214}{eP110}{110: one may extend the series to infinity}{Eight divisors were calculated. That it goes on in the same way is taken from their form, as in Book 3, and is not proved in the book. It is right, as the formula for $n$ parts shows that is given in our note to the hundred-part versed sine.}
\NtHead{s30}{Passages 111–116a}{The series turned around: the arc from the versed sine}
\Nt{215}{eP111}{111: to serve as the third-term value}{Let $y=2v$ be twice the versed sine and $x=\frac{s^2}{R}$ the third term of the arc. Then, in today’s notation, $y=x-\frac{x^2}{12R}+\frac{x^3}{12\cdot30\,R^2}-\cdots$, a series that begins with $x$ itself. This series is inverted, so that $x$ is found from $y$.}
\Nt{216}{eP111}{111: one extra square-root extraction at the end}{The versed sine is the same for an arc and its negative, so its series contains only even powers of the arc. The square of the arc is what one gets from it; the arc itself needs the root.}
\Nt{217}{eP111}{111: is identical to multiplying the numerator of each term by 2}{The next tables form the powers of this series. For the square, $y^2/R$, the numerators are 1, −2, 4½, −11⅓, 31, −90, and 273\,\Fr{1}{20}, over the denominators 1, 12, $12\cdot30$, and so on. The third to the eighth power follow in the same way. All were calculated again and are right.}
\Nt{218}{eP112}{112: when squaring the second column, multiply by 5}{The factor is $\frac{30}{12}=\frac52$, because the product has the denominator $12\cdot12$ and the place has $12\cdot30$. It is the same device as in Book 3, with the divisors 12, 30, 56, 90 in place of 24, 80, 168, 288.}
\Nt{219}{eP113}{113: When squaring the fourth column, multiply by 429}{Each step of the tables that follow has three parts: the last entry and what is added to it; the power of the series with its own denominators; and the same with the denominators of the first entry, multiplied by the number that is needed to make one more term vanish.}
\Nt{220}{eP113}{113: the preceding recursive derivation of the terms}{In the tables that follow, the first number of every entry that is not zero, after the 1, says what has to be added next: in Entry 2 four times the seventh term, in the entries after it 36, 576, 14,400 times the next term, and so on. These numbers become the numerators of the result.}
\Nt{221}{eP114}{114: and 25,401,600 parts of the seventeenth term}{The numerators 1, 4, 36, 576, 14,400, 518,400, 25,401,600 are the squares of $1!, 2!, 3!,\ldots,7!$. In today’s notation $s^2=R\sum_{k\ge0}\frac{2\,(k!)^2\,(2v)^{k+1}}{(2k+2)!\,R^k}.$ For the radius 1 this is the series for the square of the arccosine of $1-v$.}
\Nt{222}{eP115}{115: for its ninth term multiply by 14}{Cen Jiankong gives the fixed factor for every place of the table. All of them were calculated again and are right: for the ninth term, for instance, $\frac{30\cdot56}{12\cdot30}=\frac{14}{3}$.}
\Nt{223}{eP116a}{116a: 1 is 1 squared, 4 is 2 squared}{Divided one by the other, the numerators give 1, 4, 9, 16, 25, 36, 49. So each entry comes from the one before by the factor $\frac{k^2}{(2k+1)(2k+2)}\cdot\frac{2v}{R}$ in today’s notation. This is the rule of Book 1. For the arc from the chord it was the squares of the odd numbers.}
\NtHead{s31}{Passage 116b}{From the versed sine to the sagitta}
\Nt{224}{eP116b}{116b: Ancient methods used the sagitta}{The names come from a bow: the arc is the bow, the chord the string, and the sagittthe arrow, from the middle of the string to the middle of the bow. The versed sine has the same name in Chinese, with the word \emph{zheng} \SA{正}, “straight,” before it, and the sine is in the same way the “straight chord.”}
\Nt{225}{eP116b}{116b: division by 4 is added at every step}{The versed sine of the half arc is the sagitta of the whole. If the whole arc $s$ takes the place of the half, $\bigl(\frac s2\bigr)^2=\frac{s^2}{4}$ stands at every step. In the other direction the first entry must be four times as large.}
\NtHead{s32}{Passages 117–118a}{The complementary arc}
\Nt{226}{eP117}{117: \emph{FC} is the difference between the radius}{With $\alpha$ for the arc, in today’s notation: sine $R\sin\alpha$, cosine $R\cos\alpha$, versed sine $R-R\cos\alpha$, coversed sine $R-R\sin\alpha$. The complementary arc exchanges the first with the second and the third with the fourth.}
\Nt{227}{eP118a}{118a: using the complementary figure saves a great deal}{The series for the arc become slow when the line is long. A versed sine near to the radius belongs to an arc near to 90 degrees; its complement is small, and its sine, which is the cosine of the given arc, is short.}
\NtHead{s33}{Passages 118b–119}{Borrowing an arc of 45 degrees}
\Nt{228}{eP118b}{118b: supposing the two difference arcs to be equal}{One figure serves for two arcs at once, one as much above 45 degrees as the other is below. The four lines of 45 degrees form a square, and all small triangles in it are halves of squares. So every line has to its projection the ratio of the radius to the sine of 45 degrees.}
\Nt{229}{eP119}{119: Adding the sine and the versed sine}{The proof of the rule of Book 1. With the radius 1, the difference arc $d$, and $p=\sin d+(1-\cos d)$, $q=\sin d-(1-\cos d)$, the lines cut off are $p\sin45^\circ$ and $q\sin45^\circ$. The larger arc has the sine $\sin45^\circ(1+q)$ and the cosine $\sin45^\circ(1-p)$; the smaller has them the other way round.}
\NtHead{s34}{Passages 120–121}{The arc from a borrowed sine and cosine}
\Nt{230}{eP120}{120: choose whichever fits the proposed arc}{The sine of 30 degrees is half the radius, that of 45 degrees $\frac{1}{\sqrt2}$, and that of 60 degrees $\frac{\sqrt3}{2}$ of it. They need no series, only one square root.}
\Nt{231}{eP120}{120: which is the full chord of the arc}{The two points \emph{C} and \emph{D} on the circle are joined. In today’s notation the square of their distance is $(\sin\alpha-\sin\beta)^2+(\cos\alpha-\cos\beta)^2$ for the radius 1. The series for the arc from the chord then gives the piece between them.}
\Nt{232}{eP121}{121: it is added to the borrowed arc}{Whether the difference arc is added or taken away depends only on which of the two arcs is larger. The chord between the two points is the same in both cases.}
\NtHead{s35}{Passages 122–125}{Luo Shilin’s postscript, 1839}
\Nt{233}{eP122}{122: licentiate of the Plain White Banner}{A licentiate had passed the first of the state examinations. The postscript names only the Plain White Banner; Ruan Yuan’s preface calls Minggatu a Manchu, and the registers of the time have him among the Mongols of this banner.}
\Nt{234}{eP122}{122: the thirty-ninth year of Qianlong}{1774, the year in which the pupils finished the book. The \emph{renwu} and \emph{guiwei} years that are named below are 1762 and 1763.}
\Nt{235}{eP122}{122: three outer-foreign officials holding metropolitan-graduate rank}{Three Jesuits in the service of the Directorate, under their Chinese names: Augustin von Hallerstein (1703–1774), Anton Gogeisl (1701–1771), and Félix da Rocha (1713–1781). Hallerstein was director from 1746 to his death. So the book was written in an office in which Mongol, Chinese, and European astronomers worked together.}
\Nt{236}{eP123}{123: my late friend Dong Fangli}{Dong Youcheng (1791–1823), the “provincial graduate Dong” of Cen Jiankong’s preface. The \emph{Mathematical Studies from the Studio of Equilibrium}, named just before, are by Wang Lai (1768–1813).}
\Nt{237}{eP123}{123: The Six Fundamental Inscriptions are the regular polygons}{The older European way to a table of sines. The sides of these six polygons are found with square roots only. From them the three theorems and their extensions lead to smaller and smaller arcs, each step again with roots.}
\Nt{238}{eP123}{123: root-extraction division with augmented dividend}{Two methods for equations that are not solved by a square root alone. The sides of the polygons with fourteen and eighteen sides and the chord of a third part of an arc all lead to equations of the third degree. For the third part, in our notation, the equation is $3c-\frac{c^3}{R^2}=c_3$.}
\Nt{239}{eP123}{123: were found by mean proportional interpolation}{The smallest chord that this way reaches is that of five minutes of arc. Between it and zero the table assumes that chord and arc grow in the same proportion. Minggatu’s series give every arc directly.}
\Nt{240}{eP123}{123: agreed with pile summation}{“Piles” are sums like those of balls stacked in layers: 1, 3, 6, 10 and so on, and the sums of these again. The coefficients in the chords and versed sines of many parts can be read as such sums. That is how Dong explained the nine series.}
\Nt{241}{eP123}{123: leaving untouched why they are necessarily so}{Luo Shilin separates two things: that a rule holds, which the numbers show, and why it must hold, which the figure shows. For him the first is Dong’s book and the second is this one.}
\Nt{242}{eP123}{123: lifting one corner reveals the other three}{Two sayings of Confucius in one breath: the good pupil is shown one corner of a square and finds the three others, and a single thread runs through the whole teaching.}
\Nt{243}{eP124}{124: when ritual knowledge was lost at court}{An old saying: when the rites are lost, one looks for them in the countryside. Luo Shilin means that China learned from Europeans what it had once possessed itself and forgotten.}
\Nt{244}{eP124}{124: Suppose there is}{The rule of three. It has this name because the problems of the \emph{Nine Chapters} begin with these words.}
\Nt{245}{eP124}{124: differing in name while identical in substance}{The algebra that the Jesuits brought and the Chinese algebra of the thirteenth century both write an equation for an unknown as a row of coefficients. Luo Shilin’s generation had just found the old Chinese books again and saw the likeness.}
\Nt{246}{eP124}{124: chords taking the even-numbered terms and sagittas taking}{With the radius as first and the arc as second term, the chord is a sum of the second, fourth, sixth terms, the versed sine of the third, fifth, seventh. In today’s words: the sine has only odd powers of the arc, the cosine only even ones.}
\Nt{247}{eP124}{124: I discovered five printing errors among the numbers}{The table gives $10^{10}\,(10+\log_{10}x)$ for the sine or tangent $x$. Calculated again: all five places are wrong in the table. Two of Luo Shilin’s corrections agree to the last figure, two differ by one unit, and one, for the sine of 6 degrees 41 minutes 10 seconds, should end in 315 and not in 312.}
\Nt{248}{eP124}{124: the preceding page is correct}{The value for 12 degrees 50 minutes stands in the table twice, at the end of one page and at the head of the next. The error is only in the second place.}
\Nt{249}{eP125}{125: an unalterable golden needle for circle-division}{Here the postscript answers the preface of 1774. Minggatu had feared that people would think he kept the golden needle to himself; now the needle has been handed on.}
\Nt{250}{eP125}{125: Master Cen of Shiliang}{Cen Jiankong. Shiliang is an older literary name of his home, the county of Tianchang.}
\Nt{251}{eP125}{125: mid-autumn of the jihai year of Daoguang}{September 1839.}

\Ptitle{words}{Glossary}{AFTER THE TEXT}{Glossary}{}{詞彙}
\Full{The words of the book, with the English of this edition. Numbers in brackets are those of passages.}
\GGroup{The parts of the circle}
\GRow{圜周}{yuánzhōu}{circumference}{The circle’s way around, and the number for its length. The first rule of the book finds it from the diameter (9).}
\GRow{通徑}{tōngjìng}{full diameter}{Twice the radius; for the working example of the first rule it is taken as 100,000,000 (10).}
\GRow{半徑}{bànjìng}{radius}{Always the first term of the continued proportion (11).}
\GRow{弧背}{húbèi}{arc length}{The arc measured as a line, on a circle of given radius; distinguished from the angle in degrees (23).}
\GRow{象限}{xiàngxiàn}{quadrant}{A quarter of the circle, 90 degrees (20).}
\GRow{本弧}{běnhú}{given arc}{The arc whose lines are sought (20).}
\GRow{餘弧}{yúhú}{complementary arc}{What the given arc lacks of a quarter of the circle (20).}
\GRow{借弧}{jièhú}{borrowed arc}{An arc of 30, 45, or 60 degrees near the given one, whose lines are known (21).}
\GRow{較弧}{jiàohú}{difference arc}{The difference between the given and the borrowed arc (21).}
\GRow{全弧}{quánhú}{whole arc}{The arc that is divided into equal parts in Books 3 and 4 (43).}
\GRow{分弧}{fēnhú}{sub-arc}{One or several of the equal parts of the whole arc (43).}
\GRow{圜心}{yuánxīn}{center of the circle}{In the figures the point \emph{A}, in Chinese \SA{甲} (43).}
\GGroup{The lines of an arc}
\GRow{八線}{bāxiàn}{eight trigonometric lines}{Sine, cosine, tangent, cotangent, secant, cosecant, versed and coversed sine, drawn as lengths at a circle (23).}
\GRow{通弦}{tōngxián}{full chord}{The straight line that joins the two ends of the arc (13).}
\GRow{正弦}{zhèngxián}{sine}{The perpendicular from one end of the arc to the radius of the other; half the chord of the double arc (11).}
\GRow{餘弦}{yúxián}{cosine}{The sine of the complementary arc; the radius less the versed sine (20).}
\GRow{正矢}{zhèngshǐ}{versed sine}{The radius less the cosine. Book 4 is about it (12).}
\GRow{餘矢}{yúshǐ}{coversed sine}{The versed sine of the complementary arc; the radius less the sine (20).}
\GRow{矢}{shǐ}{sagitta}{“Arrow”: the height of the arc over the middle of its chord; the versed sine of half the arc (14, 116b).}
\GRow{正弦較}{zhèngxiánjiào}{sine difference}{The difference between the sine of the given and that of the borrowed arc (21, 25).}
\GGroup{Right triangles and figures}
\GRow{勾股}{gōugǔ}{base-and-altitude}{The two legs of a right triangle, and the theorem of Pythagoras (3).}
\GRow{勾}{gōu}{base}{The shorter leg of a right triangle (21).}
\GRow{股}{gǔ}{altitude}{The longer leg of a right triangle (21).}
\GRow{弦}{xián}{hypotenuse}{The long side of a right triangle. The same word means the chord of an arc (21).}
\GRow{中垂線}{zhōngchuíxiàn}{interior altitude}{The perpendicular that cuts a triangle into two right triangles (30).}
\GRow{同式形}{tóngshìxíng}{similar}{Said of figures with equal angles, whose sides are in proportion (43).}
\GRow{連比例三角形}{liánbǐlì sānjiǎoxíng}{continued-proportion triangles}{Isosceles triangles, one inside the other, whose sides are the terms of a continued proportion (43).}
\GRow{磬折積}{qìngzhéjī}{gnomon area}{What remains of a square when a smaller square is taken from its corner (54).}
\GRow{廉}{lián}{edge}{One of the two arms of the gnomon, in the extraction of a root (55).}
\GRow{隅}{yú}{corner}{The small square in which the two arms of the gnomon meet (55).}
\GGroup{The continued proportion}
\GRow{連比例}{liánbǐlì}{continued proportion}{A row of numbers, each in the same ratio to the next. With radius and arc at its head it carries the powers of the arc (11).}
\GRow{率}{lǜ}{term}{A number that stands in proportion to others; here the first, second, third \ldots{} of a continued proportion (11).}
\GRow{率}{lǜ}{rate}{The same word for the ratio of circumference and diameter (3).}
\GRow{率數}{lǜshù}{term-expression}{How many of each term make up a line: the coefficients of a series (43).}
\GRow{共率數}{gònglǜshù}{aggregate term-expression}{The whole expression, with all its terms (49).}
\GRow{降位}{jiàngwèi}{shifting down}{Writing a product some places lower in the row of terms, in place of dividing by the first term (45).}
\GRow{相等數}{xiāngděngshù}{equal expression}{One side of an equation between terms; the two sides stand left and right of a double line (46).}
\GRow{又}{yòu}{counterpart}{“Again, another”: marks the terms of a second proportion beside the first (44).}
\GRow{常用之數}{chángyòng zhī shù}{constant for repeated use}{The third term, by which every entry is multiplied (25).}
\GGroup{Known ratios of the circle}
\GRow{密率}{mìlǜ}{precise rate}{First the ratio 355 to 113 of Zu Chongzhi (3); in the title of the book the exact series.}
\GRow{約率}{yuēlǜ}{simple rate}{The ratio 22 to 7 (3).}
\GRow{定率}{dìnglǜ}{fixed rate}{The circumference 31,415,926\ldots{} for the diameter 10,000,000 (23).}
\GGroup{Words of calculation}
\GRow{法}{fǎ}{method}{The rule for a calculation; it opens the instructions (9).}
\GRow{法}{fǎ}{divisor}{The number by which one divides (9, 74).}
\GRow{實}{shí}{dividend}{The number that is divided (74).}
\GRow{條}{tiáo}{entry}{One member of a series, or one line of a long addition (9).}
\GRow{置}{zhì}{set out}{Write down a number to calculate with it (9).}
\GRow{徧乘}{biànchéng}{multiply throughout}{Multiply every member of an expression (70).}
\GRow{自乘}{zìchéng}{squared}{Multiplied by itself (89a).}
\GRow{開平方}{kāi píngfāng}{extract the square root}{The last step of the rules for the versed sine and the sagitta (19).}
\GRow{歸}{guī}{division}{Division by one figure; for larger divisors the word is \emph{chu} \SA{除} (80).}
\GRow{多}{duō}{plus}{“More”: the sign for what is added (46).}
\GRow{少}{shǎo}{minus}{“Less”: the sign for what is taken away (46).}
\GRow{分母}{fēnmǔ}{denominator}{“Mother of the parts”; written above the name of the term (45).}
\GRow{小餘}{xiǎoyú}{fractional}{What stands behind the unit; one decimal is kept in small figures (23).}
\GRow{截去}{jiéqù}{truncating}{Leaving off the last places of a long number (76).}
\GRow{借根方}{jiègēnfāng}{borrowed-root-and-powers}{The algebra brought by the Jesuits: to “borrow a root” is to take an unknown (43).}
\GRow{天元}{tiānyuán}{celestial element}{The unknown in the older Chinese algebra (3, 45).}
\GRow{初商}{chūshāng}{first quotient}{The first figure of a root; here the first term of an expression that is found step by step (55).}
\GRow{按}{àn}{Note}{Opens a remark of the author or his pupils (10).}
\GRow{案}{àn}{notes}{Opens a remark of the editor Cen Jiankong, with his name (11).}
\GGroup{The way to the limit}
\GRow{不同類}{bù tónglèi}{not of the same kind}{Said of the curved and the straight line, of arc and chord (74).}
\GRow{析之至于無窮}{xī zhī zhìyú wúqióng}{subdivides them to infinity}{To make the parts smaller and smaller without end (74).}
\GRow{無窮}{wúqióng}{infinity}{Without end: of the steps of a series and of the number of parts (10, 74).}
\GRow{奇零}{jīlíng}{fractional remainder}{What is left beside the whole number in a quotient; it vanishes when the parts become infinitely small (75).}
\GRow{不盡}{bùjìn}{inexact}{Said of a division that leaves a remainder (74).}
\GRow{法解}{fǎjiě}{Explanation}{The reason for a rule, in contrast to the rule (7, 74).}
\GGroup{The sky}
\GRow{黃道}{huángdào}{ecliptic}{The yearly path of the Sun among the stars (32).}
\GRow{赤道}{chìdào}{celestial equator}{The circle midway between the poles of the sky (32).}
\GRow{黃赤大距}{huángchì dàjù}{maximum obliquity}{The angle between ecliptic and equator, here 23 degrees 29 minutes (32).}
\GRow{距緯}{jùwěi}{declination}{The distance of a body from the equator (32).}
\GRow{赤道同升}{chìdào tóngshēng}{equatorial co-ascension}{The place on the equator that belongs to the Sun; right ascension (34a).}
\GRow{宮}{gōng}{palace}{A twelfth of the circle, 30 degrees, counted from the winter solstice (32).}
\GRow{微}{wēi}{thirds}{The sixtieth part of a second (39).}
\GGroup{The history of the subject}
\GRow{六宗}{liùzōng}{Six Fundamental Inscriptions}{The inscribed polygons of 3, 4, 5, 6, 10, and 15 sides, from which the European tables start (123).}
\GRow{三要}{sānyào}{Three Essential Theorems}{The rules for the cosine and for the double and the half arc (123).}
\GRow{垛積}{duòjī}{pile summation}{Sums of sums, as of balls piled in layers; Dong’s way of explaining the nine rules (123).}
\GRow{對數}{duìshù}{logarithms}{Numbers that turn multiplication into addition (124).}

\Ptitle{original}{The Chinese text}{THE ORIGINAL}{The Chinese text}{}{原文}\Full{The numbers are those of the passages. A click on one leads to the English. Small characters are small in the print too: remarks of the author, and those of the editor Cen Jiankong, which begin with \SA{建功案}.}\Or{\AtKey{oP001}}{\hyperlink{eP001}{\color{Ochre}1}}{割圜密率捷法序欽天監監正明靜庵先生自童年親受數學於聖祖仁皇帝至老不倦病革時以遺稿一帙囑其季子景臻命{\small 際新}續而成之曰此割圜密率捷法也內圜徑求周弧背求弦求矢三法本泰西杜氏德美所著實古今所未有也亟欲公諸同志惜僅有其法而未詳其義恐人有金針不度之疑予積解有年未能卒業汝與同學者務續而成之則予志也　先生沒{\small 際新}尋緒推究質以平日所聞面授之言遇有疑義則與　先生之季子景臻及門人張良亭相與討論而良亭景臻亦時同推步校錄越數年甲午始克成書嗚呼　先生往矣弟子所繼續者旣以未得正於　先生爲歉而又以　先生未得親見是書之成爲痛也　先生之爲是解也殆發其自得之義不期而與作者相遇耳非因其法而得其義者所可比也故卽謂爲先生之遺法也可然　先生之心惟期千古之疑釋於天下後世而已矣至於法之立於人立於己皆所弗計也乾隆甲午孟夏受業陳際新謹序}
\Or{\AtKey{oP002}}{\hyperlink{eP002}{\color{Ochre}2}}{割圜密率捷法序昔元家藏鈔本割圜捷法一帙不知爲何人之書故疇人傳未載今致仕歸揚州讀天長岑氏紹周所校刻割圜密率捷法四卷及甘泉羅氏茗香跋始知是書爲滿洲明靜庵先生撰于乾隆之時蓋自八綫表成推算有成數而未發其理墨守者誰復推其所以然此書則以己意悟明其法任求何邊之數不過幾次乘除一二時卽可得之眞步天捷法也羅氏又欲補撰疇人傳敘述宋元以來精心求大圜而實事求是之人於秦李朱趙及本朝明陳諸公接補爲傳使四元諸法學者得而習之不其偉歟夫大西洋人來於明末乘諸古法失傳之時所以有功於天學迨及末流多習天主邪教惑誘爲害所以命其囘國若使今之人益明古法不但有所接續且使西法不得擅爲秘術庶幾中土之書明明布列步天之士藹藹周行是所望也道光二十年正月節性齋老人阮元序}
\Or{\AtKey{oP003}}{\hyperlink{eP003}{\color{Ochre}3}}{割圜古法也圜不割則無由知圜之周自魏劉徽注九章算術以勾股術用圜內六邊形起算從其六觚之環卽爲徑一周三之古率由是而弧矢之術生焉元趙友欽革象新書用圜內四邊形起算由是而西人之六宗三要二簡法生焉元郭邢臺授時草立天元一求弧矢猶仍古率徑一周三不知周三者舉成數約而言之也九章少廣注載漢張衡率圜周羃五方周冪八此與宋秦九韶數學九章環田三積術謂以徑羃進位爲實開方爲圜周率同又九章方田注載劉歆率徑一千二百五十周三千九百二十七{\small 注載王莽銅斛云云未詳誰氏之率兹據隋志定此爲歆率}劉徽率徑五十周一百五十七吳王蕃率徑四十五周一百四十二迨劉宋南徐州從事祖沖之更開密率以圜徑一億爲一丈圜周盈數三丈一尺四寸一分五釐九毫二秒七忽朒數三丈一尺四寸一分五釐九毫二秒六忽正數在盈朒之間於是定徑一百一十三周三百五十五爲密率又定徑七周二十二爲約率後世因之斯爲最密外此如明陳藎謨太極率徑一周三一五二五邢雲路率徑一周三一二六又三才奇率徑一周三一二一三二〇三四{\small 邢氏二率前率見疇人傳後三才奇率見古今律秝考}方以智通雅載徑十七周五十二康熙朝袁士龍智術與顧長發率同爲徑一周三一二五或失之少或失之多皆不逮祖氏率}
\Or{\AtKey{oP004}}{\hyperlink{eP004}{\color{Ochre}4}}{厥後西士亞奇默德作圜書三題其第二題定周三倍徑又七十之十則朒周三倍徑又七十一之十則盈以數考之朒率卽祖氏之約率約率本大於密率而盈率更小於密率八千二十三分之六唯利瑪竇等用內容外切諸術屢求勾股割之又割內外相課定爲徑一周三一四一五九二六五三五八九七九三二三八四以之立表求八線理密數繁然入算必資乎表曩讀梅文穆公赤水遺珍載杜氏德美有不須開方秪立乘除之數求周徑密率及正弦正矢捷法特未詳立法之根學者恒苦莫抉其旨監正明靜庵先生旣其弟子陳舜五先生因杜氏圜徑求周及弧求弦矢三術推廣引伸更補成弦矢求弧六術使環轉相生術無賸義詳加圖解著爲是書聞爲某氏所秘未經刋布汪孝嬰廣文初甚詆斥杜術爲巧合繼見是書始翻然改悔見衡齋算學第三冊洎第六冊中陽湖董孝廉亦因未見是書用垜積釋連比例爲割圜圖解載在方立遺書}
\Or{\AtKey{oP005}}{\hyperlink{eP005}{\color{Ochre}5}}{建功竊以爲方今算學昌明凡天元四元以及大衍求一諸術皆次第復彰於世何可使是書復湮閒與吾友羅子茗香述及此事茗香以舊鈔本見示據云係從戴大寇簡恪公家藏原本影鈔因亟假錄其副算校付梓以公同好伏思是書于割圜之理推闡無遺尤可舍表徑求八線朱小梁觀察曾據術求得四十位周徑率爲徑一周三一四一五九二六五三五八九七九三二三八四六二六四三一八六三六七四七二二七九五一四{\small 小餘七一五一九}與割圜本法所求者合葢推其原先設十百千萬諸分弧如本法乘除之以求合於弦之二十四分八十分百六十八分矢之十二分三十分五十六分諸數俾弧矢奇耦率可互通向之莫抉其旨者一旦豁然是誠術之至精且捷者也其謄寫魯魚算式舛錯悉爲校正閒有隱晦難於布算亦各加案詳釋刻旣竣爲述其緣起如此時道光己亥孟秋旣望天長岑建功紹周氏識}
\Or{\AtKey{oP006}}{\hyperlink{eP006}{\color{Ochre}6}}{割圜密率捷法目錄卷一步法圜徑求周弧背求正弦弧背求正矢弧背求通弦弧背求矢通弦求弧背正弦求弧背正矢求弧背矢求弧背餘弧求正弦正矢餘矢餘弦求本弧借弧背求正弦餘弦借正弦餘弦求弧背}
\Or{\AtKey{oP007}}{\hyperlink{eP007}{\color{Ochre}7}}{卷二用法角度求八線{\small 二題}直線三角形邊角相求{\small 二題}弧線三角形邊角相求{\small 三題}卷三法解上分弧通弦率數求全弧通弦率數法解{\small 共八題}弧背求通弦法解通弦求弧背法解弧背正弦相求法解卷四法解下分弧正矢率數求全弧正矢率數法解{\small 共八題}弧背求正矢法解正矢求弧背法解}
\Or{\AtKey{oP008}}{\hyperlink{eP008}{\color{Ochre}8}}{弧矢相求法解弧矢弦正餘互用法解借弧背求正弦餘弦法解借正弦餘弦求弧背法解}
\Or{\AtKey{oP009}}{\hyperlink{eP009}{\color{Ochre}9}}{割圜密率捷法卷一步法圜徑求周法置通徑三因之爲第一條次置第一條四除之又二除之又三除之{\small 或三數連乘得二十四爲法除之亦可後仿此}得數爲第二條次置第二條九因之四除之又四除之又五除之得數爲第三條次置第三條二十五乘之四除之又六除之又七除之得數爲第四條次置第四條四十九乘之四除之又八除之又九除之得數爲第五條次置第五條八十一乘之四除之又十除之又十一除之得數爲第六條次置第六條一百二十一乘之四除之又十二除之又十三除之得數爲第七條次置第七條一百六十九乘之四除之又十四除之又十五除之得數爲第八條次置第八條二百二十五乘之四除之又十六除之又十七除之得數爲第九條次置第九條二百八十九乘之四除之又十八除之又十九除之得數爲第十條次置第十條以三百六十一乘之四除之又二十除之又二十一除之得數爲第十一條併十一條之數得總數卽圜周}
\Or{\AtKey{oP010}}{\hyperlink{eP010}{\color{Ochre}10}}{按此卽後通弦求弧背法也三因通徑卽圜內容六等邊之周數也圓內容六等邊每邊與半徑等故省比例乘除之數其四除各次所通用也初次加二除三除二次加四除五除皆依次遞加一數以爲法也初次用九乘二次用二十五乘皆依次遞加二數自乘以爲法也{\small 三自乘爲九三加二得五五自乘爲二十五下仿此}此以通徑數至億者爲例故遞求至十一條遇通徑數小者次數可省若依各數遞加爲法求至無窮皆能得其密數也}
\Or{\AtKey{oP011}}{\hyperlink{eP011}{\color{Ochre}11}}{弧背求正弦法以弧背本數爲第一條次以半徑爲連比例第一率弧背爲連比例第二率求得連比例第三率次置第一條以三率乘之一率除之得第四率數二除之又三除之得數爲第二條應減另書之次置第二條以三率乘之一率除之得第六率數四除之又五除之得數爲第三條應加書於第一條之下次置第三條以三率乘之一率除之得第八率數六除之又七除之得數爲第四條應減書于第二條之下第一條第三　相併第二條第四條相併兩總數相減得數卽正弦按此以連比例遞求四六八率以加減二率也四率用二除三除六率用四除五除皆依次遞加一數以爲法也四率爲減六率爲加八率又爲減相間以爲消息也數小者尙可省數大者依次求之{\small 建功案此加減乃西法通例也若援古開方例以正負別加減于二四六八等應減之條爲負數用斜畫作誌似較另書之例甚便且無混淆之慮}}
\Or{\AtKey{oP012}}{\hyperlink{eP012}{\color{Ochre}12}}{弧背求正矢法以半徑爲連比例第一率弧背爲連比例第二率求得連比例第三率二除之得數爲第一條次置第一條以三率乘之一率除之得第五率數三除之又四除之得數爲第二條應減另書之次置第二條以三率乘之一率除之得第七率數五除之又六除之得數爲第三條應加書于第一條之下次置第三條以三率乘之一率除之得第九率數七除之又八除之得數爲第四條應減書于第二條之下第一條第三條相併第二條第四條相併兩總數相減得數卽正矢按此以連比例遞求五七九率以加減三率也三率用二除五率用三除四除亦依次遞加一數以爲法也加減亦相間爲消息也其法大槪與求正弦同}
\Or{\AtKey{oP013}}{\hyperlink{eP013}{\color{Ochre}13}}{弧背求通弦法以弧背本數爲第一條次以半徑爲連比例第一率弧背爲連比例第二率求得連比例第三率次置第一條以三率乘之一率除之得第四率數四除之又二除之又三除之得數爲第二條應減另書之次置第二條以三率乘之一率除之得第六率數四除之又四除之又五除之得數爲第三條應加書于第一條之下次置第三條以三率乘之一率除之得第八率數四除之又六除之又七除之得數爲第四條應減書于第二條之下第一條第三條相併第二條第四條相併兩總數相減得數卽通弦按此法與求正弦法同但通加一四除耳若四除第三率爲常用之數則每次之四除可省通弦求弧背同此}
\Or{\AtKey{oP014}}{\hyperlink{eP014}{\color{Ochre}14}}{弧背求矢法以半徑爲連比例第一率弧背爲連比例第二率求得連比例第三率四除之又二除之得數爲第一條次置第一條以三率乘之一率除之得第五率數四除之又三除之又四除之得數爲第二條應減另書之次置第二條以三率乘之一率除之得第七率數四除之又五除之又六除之得數爲第三條應加書于第一條之下次置第三條以三率乘之一率除之得第九率數四除之又七除之又八除之得第四條應減書于第二條之下第一條第三條相併第二條第四條相併兩總數相減得數卽矢按此法與弧背求正矢同但通加一四除耳若四除第三率爲常用之數則每次之四除可省矢求弧背亦同}
\Or{\AtKey{oP015}}{\hyperlink{eP015}{\color{Ochre}15}}{通弦求弧背法以通弦本數爲第一條次以半徑爲連比例第一率通弦爲連比例第二率求得連比例第三率次置第一條以三率乘之一率除之得第四率數四除之又二除之又三除之得數爲第二條次置第二條九乘之又以三率乘之一率除之得第六率數四除之又四除之又五除之得數爲第三條次置第三條二十五乘之又以三率乘之一率除之得第八率數四除之又六除之又七除之得數爲第四條次置第四條四十九乘之又以三率乘之一率除之得第十率數四除之又八除之又九除之得數爲第五條次置第五條八十一乘之又以三率乘之一率除之得第十二率數四除之又十除之又十一除之得數爲第六條次置第六條一百二十一乘之又以三率乘之一率除之得第十四率數四除之又十二除之又十三除之得數爲第七條次置第七條一百六十九乘之又以三率乘之一率除之得第十六率數四除之又十四除之又十五除之得數爲第八條併諸條得總數卽弧背}
\Or{\AtKey{oP016}}{\hyperlink{eP016}{\color{Ochre}16}}{按此卽前圜徑求周所用之法也若二率與一率等則比例可省諸法不論求弧線求直線但視第幾條得數首位已在單位下便可住若首位尙在單位前者須依次再推方密正弦求弧背法以正弦本數爲第一條次以半徑爲連比例第一率正弦爲連比例第二率求得連比例第三率次置第一條以三率乘之一率除之得第四率數二除之又三除之得數爲第二條次置第二條九因之又以三率乘之一率除之得第六率數四除之又五除之得數爲第三條次置第三條二十五乘之又以三率乘之一率除之得第八率數六除之又七除之得數爲第四條次置第四條四十九乘之又以三率乘之一率除之得第十率數八除之又九除之得數爲第五條次置第五條八十一乘之又以三率乘之一率除之得第十二率數十除之又十一除之得數爲第六條次置第六條一百二十一乘之又以三率乘之一率除之得第十四率數十二除之又十三除之得數爲第七條次置第七條一百六十九乘之又以三率乘之一率除之得第十六率數十四除之又十五除之得數爲第八條併諸條得總數卽弧背}
\Or{\AtKey{oP017}}{\hyperlink{eP017}{\color{Ochre}17}}{按此法與通弦求弧背法同但通省一四除耳正矢求弧背法倍正矢爲第一條次以半徑爲連比例第一率倍正矢爲連比例第三率三率自乘一率除之得第五率數三除之又四除之得數爲第二條次置第二條四因之又以三率乘之一率除之得第七率數五除之又六除之得數爲第三條次置第三條九因之又以三率乘之一率除之得第九率數七除之又八除之得數爲第四條次置第四條十六乘之又以三率乘之一率除之得第十一率數九除之又十除之得數爲第五條次置第五條二十五乘之又以三率乘之一率除之得第十三率數十一除之又十二除之得數爲第六條次置第六條三十六乘之又以三率乘之一率除之得第十五率數十三除之又十四除之得數爲第七條次置第七條四十九乘之又以三率乘之一率除之得第十七率數十五除之又十六除之得數爲第八條併諸條得總數又爲連比例第三率與連比例第一率半徑相乘開平方得連比例第二率卽弧背}
\Or{\AtKey{oP018}}{\hyperlink{eP018}{\color{Ochre}18}}{按此法與通弦正弦求弧背之理同惟多一開平方耳除法始于三四乘法遞加一數以自乘用數小異焉矢求弧背法置矢八乘之{\small 卽四乘又二乘}得數爲第一條次以半徑爲連比例第一率第一條爲連比例第三率三率自乘一率除之得第五率數四除之又三除之又四除之得數爲第二條次置第二條四乘之又以三率乘之一率除之得第七率數四除之又五除之又六除之得數爲第三條次置第三條九乘之又以三率乘之一率除之得第九率數四除之又七除之又八除之得數爲第四條次置第四條十六乘之又以三率乘之一率除之得第十一率數四除之又九除之又十除之得數爲第五條次置第五條二十五乘之又以三率乘之一率除之得第十三率數四除之又十一除之又十二除之得數爲第六條}
\Or{\AtKey{oP019}}{\hyperlink{eP019}{\color{Ochre}19}}{次置第六條三十六乘之又以三率乘之一率除之得第十五率數四除之又十三除之又十四除之得數爲第七條次置第七條四十九乘之又以三率乘之一率除之得第十七率數四除之又十五除之又十六除之得數爲第八條併諸條得總數又爲連比例第三率與連比例第一率半徑相乘開平方得連比例第二率卽弧背按此法與正矢求弧背同但第一條加一四因餘加一四除耳}
\Or{\AtKey{oP020}}{\hyperlink{eP020}{\color{Ochre}20}}{以上九法皆至精至密任有圜線求直線有直線求圜線雖推至無窮靡不合也但遇設數大者推算次數較多故增後法餘弧求正弦正矢視所設之弧過四十五度者與象限弧相減得餘弧次用餘弧按弧背求正矢正弦法求得餘弧正矢爲本弧餘矢與半徑相減卽得本弧正弦求得餘弧正弦爲本弧餘弦與半徑相減卽得本弧正矢餘矢餘弦求本弧視所設正弦正矢數大于四十五度者與半徑相減得餘矢餘弦次用餘矢餘弦按正矢正弦求弧背法求得弧背爲餘弧與象限弧相減卽得本弧以上二法施之弧背求正弦正矢已爲省便施之正矢正弦求弧背尙有不能省便者故又設後法}
\Or{\AtKey{oP021}}{\hyperlink{eP021}{\color{Ochre}21}}{借弧求正弦餘弦{\small 餘弦卽半徑正矢之較三角形用正矢甚少故借弧求餘弦}視設弧過三十度至六十度內者借四十五度之弧背與所設弧背相減得較弧背按前法求得較弧之正弦正矢次以半徑爲一率借弧之弦線{\small 正弦餘弦數同}爲二率較弧之正弦正矢相加減{\small 設弧小于借弧求正弦則加求餘弦則減設弧大于借弧求正弦則減求餘弦則加}爲三率求得四率爲弦較與借弧弦線相加減{\small 設弧小于借弧求正弦則減求餘弦則加設弧大于借弧求正弦則加求餘弦則減}得數爲設弧正弦餘弦借正弦餘弦求弧背有正弦求弧背視正弦在十分半徑之三之內者用本法求之過十分半徑之九者用餘矢求本弧法求之若過十分半徑之三至十分半徑之六者借三十度之正弦餘弦用之若過十分半徑之六至十分半徑之八者借四十五度之正弦餘弦用之若過十分半徑之八至十分半徑之九者借六十度之正弦餘弦用之法先求得本弧餘弦然後以本弧正弦與借弧正弦相減得正弦較爲股以本弧餘弦與借弧餘弦相減得餘弦較爲勾求得弦爲較弧通弦次按前通弦求弧背法求得弧背爲較弧與借弧相加減{\small 本弧正弦大于借弧正弦爲加小于借弧正弦爲減}卽得本弧}
\Or{\AtKey{oP022}}{\hyperlink{eP022}{\color{Ochre}22}}{有餘弦求弧背以餘弦爲餘弧正弦如前求得弧背爲本弧之餘弦與象限弧相減卽得本弧割圜密率捷法卷一終}
\PrWith{\SAset}{\AtKey{oP023}}{\hyperlink{eP023}{\color{Ochre}23}}{割圜密率捷法卷二用法今之法所以密於古者以其能用三角形也然三角形非八線表不能相求若一時不得其表雖精于其法者亦無從措手惟用此法以之立表則甚易以之推三角形則不用表而得數與用表者同其用可謂溥矣爰著法數條如左角度求八線設圜半徑一千萬求四十三度二十一分五十秒之正弦幾何法以周天度化爲一百二十九萬六千秒爲一率倍圜周定率{\small 通徑設爲二千萬倍于定率故圜周定率亦倍之}得六千二百八十三萬一千八百五十三爲二率設度化爲一十五萬六千一百一十秒爲三率乘除得四率七百五十六萬八千四百二十六{\small 小餘三帶小餘一位單位數方密後仿此}爲弧背{\small 角度爲旋轉一周之虛數弧背爲半徑上圜周之曲線}爲第一條書右}{59.10mm}{\TabPiece{59.10mm}{[卷二，第一葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{17.67mm}>{\raggedleft\arraybackslash}p{29.48mm}}{\toprule 
一率 & 周天秒 & 一二九六〇〇〇\\
二率 & 倍圜周定率 & 六二八三一八五三\\
三率 & 角度化秒 & 一五六一一〇\\
四率 & 弧背 & 七五六八四二六|三\\
\bottomrule}{}}
\Or{}{}{次以半徑一千萬爲連比例第一率第一條{\small 卽弧背}爲連比例第二率乘除得連比例第三率五百七十二萬八千一百零七爲比例常用之數}
\PrWith{\SAset}{\AtKey{oP024}}{\hyperlink{eP024}{\color{Ochre}24}}{次置第一條以三率乘之一率除之得四率數六除之{\small 與二除之又三除之同}得七十二萬二千五百四十五{\small 八}爲第二條書左次置第二條以三率乘之一率除之得六率數二十除之{\small 與四除之又五除之同餘仿此}得二萬零六百九十四爲第三條書右次置第三條以三率乘之一率除之得八率數四十二除之得二百八十二爲第四條書左{\small 每次得數降二位第四條數尙有三位須求第五條數}次置第四條以三率乘之一率除之得十率數七十二除之得二{\small 二}爲第五條書右{\small 第五條數止一位第六條數必在小餘下故可省求}次併右三條得總數七百五十八萬九千一百二十二{\small 五}併左二條得總數七十二萬二千八百二十七{\small 八}置右總數減左總數得六百八十六萬六千二百九十五{\small 小餘七進爲一在舊法當一減一加累求之今以應加者書右應減者書左只用加二次減一次較爲省便}卽四十三度二十一分五十秒之正弦線也}{76.65mm}{\TabPiece{76.65mm}{[卷二，第二葉前]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.08mm}>{\raggedleft\arraybackslash}p{27.09mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.08mm}>{\raggedleft\arraybackslash}p{24.00mm}}{\toprule \TabHead{右} &  & \TabHead{左} & \\[2pt]\midrule
第一條 & 七五六八四二六|三 & 第二條 & 七二二五四五|八\\
第三條 & 二〇六九四|〇 & 第四條 & 二八二|〇\\
第五條 & 二|二 &  & \\
\midrule
 & 七五八九一二二|五 &  & 七二二八二七|八\\
 &  &  & \\
 & 七五八九一二二|五 &  & \\
 & 七二二八二七|八 &  & \\
\midrule
 & 六八六六二九四|七 &  & \\
\bottomrule}{}}
\PrWith{\SAset}{\AtKey{oP025}}{\hyperlink{eP025}{\color{Ochre}25}}{又法借四十五度與所設弧度相減餘一度三十八分十秒爲較度化秒比例得較弧背二八五五五五{\small 二}}{57.42mm}{\TabPiece{57.42mm}{[卷二，第三葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{17.67mm}>{\raggedleft\arraybackslash}p{27.80mm}}{\toprule 
一率 & 周天秒 & 一二九六〇〇〇\\
二率 & 倍圓周定率 & 六二八三一八五三\\
三率 & 較度化秒 & 五八九〇\\
四率 & 較弧背 & 二八五五五五|二\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{先求正弦以弧背爲第一條書右次以半徑爲連比例第一率第一條爲連比例第二率求得連比例第三率八一五四爲比例常用之數次置第一條以三率乘之一率除之得四率數六除之得三八{\small 八}爲第二條書左{\small 第二條得數僅二位而比第一條數降四位則第三條數必降至奇零下卽無庸求}左右二條相減得二八五五一六{\small 四}爲較弧正弦}{70.54mm}{\TabPiece{70.54mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}>{\raggedleft\arraybackslash}p{26.11mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{12.61mm}}{\toprule \TabHead{右} &  & \TabHead{左} & \\[2pt]\midrule
第一條 & 二八五五五五|二 & 第二條 & 三八|八\\
 & 三八|八 &  & \\
\midrule
較弧正弦 & 二八五五一六|四 &  & \\
\bottomrule}{}}
\PrWith{\SAset}{}{}{次求正矢置前所得第三率之數二除之得四〇七七爲第一條書右次置第一條以三率乘之一率除之得五率數十二除之得小餘{\small 二}爲第二條書左左右二條相減得四〇七六{\small 八}爲較弧正矢}{60.42mm}{\TabPiece{60.42mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}>{\raggedleft\arraybackslash}p{19.36mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{9.24mm}}{\toprule 
第一條 & 四〇七七|〇 & 第二條 & 〇|二\\
 & 〇|二 &  & \\
\midrule
較弧正矢 & 四〇七六|八 &  & \\
\bottomrule}{}}
\PrWith{\SAset}{}{}{次以半徑一〇〇〇〇〇〇〇爲一率四十五度正弦七〇七一〇六八爲二率較弧正弦正矢相加{\small 設弧小于借弧故加}得二八九五九三{\small 二}爲三率乘除得四率二〇四七七三爲正弦較與四十五度正弦七〇七一〇六八相減餘六八六六二九五爲設弧正弦與前得數相同}{64.16mm}{\TabPiece{64.16mm}{[卷二，第三葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{24.42mm}>{\raggedleft\arraybackslash}p{27.80mm}}{\toprule 
一率 & 半徑 & 一〇〇〇〇〇〇〇\\
二率 & 借弧正弦 & 七〇七一〇六八\\
三率 & 較弧正弦正矢和 & 二八九五九三|二\\
四率 & 正弦較 & 二〇四七七三\\
 &  & \\
 &  & 七〇七一〇六八\\
 &  & 二〇四七七三\\
\midrule
 &  & 六八六六二九五\\
\bottomrule}{}}
\Or{\AtKey{oP026}}{\hyperlink{eP026}{\color{Ochre}26}}{設圜半徑一千萬求四十三度二十一分五十秒之餘弦幾何法用周天秒及圜周定率比例得弧背{\small 法數俱見前題}次以圜半徑爲連比例第一率弧背爲連比例第二率求得第三率{\small 數見前}二除之得二八六四〇五三{\small 五}爲第一條書右次置第一條以三率乘之一率除之得五率數十二除之得一三六七一三{\small 三}爲第二條書左次置第二條以三率乘之一率除之得七率數三十除之得二六一〇{\small 三}爲第三條書右次置第三條以三率乘之一率除之得九率數五十六除之得二六{\small 七}爲第四條書左次置第四條以三率乘之一率除之得十一率數九十除之得小餘{\small 一}爲第五條書右}
\PrWith{\SAset}{\AtKey{oP027}}{\hyperlink{eP027}{\color{Ochre}27}}{次併右三條得總數二八六六六六四併左二條得總數一三六七四〇置右總數減左總數得二七二九九二四爲四十三度二十一分五十秒之正矢與半徑相減得七二七〇〇七六卽所求之餘弦也}{76.65mm}{\TabPiece{76.65mm}{[卷二，第四葉後]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.08mm}>{\raggedleft\arraybackslash}p{27.09mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.08mm}>{\raggedleft\arraybackslash}p{24.00mm}}{\toprule \TabHead{右} &  & \TabHead{左} & \\[2pt]\midrule
第一條 & 二八六四〇五三|五 & 第二條 & 一三六七一三|三\\
第三條 & 二六一〇|三 & 第四條 & 二六|七\\
第五條 & |一 &  & \\
\midrule
 & 二八六六六六四|〇 &  & 一三六七四〇|〇\\
 &  &  & \\
 & 二八六六六六四 &  & \\
 & 一三六七四〇 &  & \\
\midrule
正矢 & 二七二九九二四 &  & \\
 & 一〇〇〇〇〇〇〇 &  & \\
\midrule
餘弦 & 七二七〇〇七六 &  & \\
\bottomrule}{}}
\PrWith{\SAset}{}{}{又法借四十五度與所設度相減得較弧度分秒比例得較弧弧背求得正弦及正矢{\small 數俱見前題}乃以半徑爲一率四十五度餘弦七〇七一〇六八爲二率較弧正弦正矢相減得二八一四三九{\small 六}爲三率乘除得四率一九九〇〇七{\small 八}與四十五度餘弦相加得七二七〇〇七六卽設弧餘弦與前得數同}{65.85mm}{\TabPiece{65.85mm}{[卷二，第五葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{24.42mm}>{\raggedleft\arraybackslash}p{29.48mm}}{\toprule 
一率 & 半徑 & 一〇〇〇〇〇〇〇\\
二率 & 借弧餘弦 & 七〇七一〇六八\\
三率 & 較弧正弦正矢較 & 二八一四三九|六\\
四率 & 餘弦較 & 一九九〇〇七|八\\
 &  & \\
 &  & 七〇七一〇六八|\\
 &  & 一九九〇〇七|八\\
 &  & 七二七〇〇七五|八\\
\bottomrule}{}}
\Or{}{}{設圜半徑一千萬求四十六度三十八分十秒之正弦幾何法以所設弧度分秒與象限九十度相減餘四十三度二十一分五十秒爲餘弧以餘弧求得正矢{\small 法數俱見前題}與半徑相減得七二七〇〇七六卽設弧之正弦也又法借四十五度與所設度相減餘一度三十八分十秒爲較弧以較弦求得正弦正矢}
\Or{\AtKey{oP028}}{\hyperlink{eP028}{\color{Ochre}28}}{次以半徑爲一率四十五度正弦爲二率較弧正弦正矢相減餘爲三率求得四率爲正弦較與四十五度正弦相加得七二七〇〇七六卽設弧之正弦也{\small 法數俱與前題求餘弦同}設圜半徑一千萬求四十六度三十八分十秒之餘弦幾何法以所設度分秒與象限九十度相減餘四十三度二十一分五十秒爲餘弧以餘弧求得正弦六八六六二九五卽設弧之餘弦也{\small 法數俱見前題}}
\Or{\AtKey{oP029a}}{\hyperlink{eP029a}{\color{Ochre}29a}}{又法求得設弧與四十五度較弧之正弦正矢次以半徑爲一率四十五度餘弦爲二率較弧正弦正矢相加爲三率乘除得四率與四十五度餘弦相減得六八六六二九五卽設弧之餘弦也{\small 法數俱與前題求正弦同}}
\Or{\AtKey{oP029b}}{\hyperlink{eP029b}{\color{Ochre}29b}}{直線三角形邊角相求設甲乙丙直線三角形甲乙邊一丈八尺七寸三分甲角七十四度乙角六十二度求餘二邊一角各幾何}
\FigWith{\SAset}{}{}{如圖甲乙丙形有甲乙邊及甲乙二角求餘二邊一角先併二角與半周相減得丙角四十四度次以圜周度與倍圜周率比例得乙角餘弧背四八八六九{\small 二}丙角弧背七六七九四{\small 五}命半徑爲十萬}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (51.38,49.61) -- (77.76,0);
\draw[line width=0.45pt] (51.38,49.61) -- (0,0);
\draw[line width=0.45pt] (77.76,0) -- (0,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (51.38,49.61) -- (51.38,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (12.08,11.67) -- (12.08,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (69.87,14.83) -- (69.87,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (16.8,0) arc[start angle=0,end angle=44,radius=16.8];
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (69.87,14.83) arc[start angle=118,end angle=180,radius=16.8];
\node[inner sep=0pt] at (51.38,52.51) {\FZ{甲}};
\node[inner sep=0pt] at (79.81,-2.05) {\FZ{乙}};
\node[inner sep=0pt] at (-2.05,-2.05) {\FZ{丙}};
\node[inner sep=0pt] at (72.24,16.5) {\FZ{丁}};
\node[inner sep=0pt] at (69.87,-2.9) {\FZ{戊}};
\node[inner sep=0pt] at (9.86,13.53) {\FZ{己}};
\node[inner sep=0pt] at (12.08,-2.9) {\FZ{庚}};
\node[inner sep=0pt] at (51.38,-2.9) {\FZ{辛}};
\end{tikzpicture}}{\SA{[卷二，第七葉前]}}{75}
\TabRow{\TabPiece{59.10mm}{[卷二，第七葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{17.67mm}>{\raggedleft\arraybackslash}p{29.48mm}}{\toprule 
一率 & 周天度 & 三六〇\\
二率 & 倍圜周率 & 六二八三一八|五三\\
三率 & 乙角餘度 & 二八\\
 & 丙角度 & 四四\\
四率 & 乙角餘弧背 & 四八八六九|二\\
 & 丙角弧背 & 七六七九四|五\\
\bottomrule}{}\hss}
\Or{}{}{求得乙餘角正矢一一七〇五與半徑相減餘八八二九五爲乙角正弦{\small 丁戊}求得丙角正弦{\small 己庚}六九四六五{\small 八}}
\TabRow{\TabPiece{78.50mm}{[卷二，第七葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{17.67mm}>{\raggedleft\arraybackslash}p{24.26mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.45mm}>{\raggedleft\arraybackslash}p{17.51mm}}{\toprule \TabHead{右} &  & \TabHead{左} & \\[2pt]\midrule
第一條 & 一一九四〇|八 & 第二條 & 二三七|六\\
第三條 & 一|八 &  & \\
\midrule
 & 一一九四二|六 &  & \\
 &  &  & \\
 & 一一九四二|六 &  & \\
 & 二三七|六 &  & \\
\midrule
乙餘角正矢 & 一一七〇五|〇 &  & \\
 & 一〇〇〇〇〇 &  & \\
\midrule
乙角正弦 & 八八二九五 &  & \\
\bottomrule}{}\hfil \TabPiece{78.50mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}>{\raggedleft\arraybackslash}p{24.26mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.45mm}>{\raggedleft\arraybackslash}p{20.89mm}}{\toprule 
第一條 & 七六七九四|五 & 第二條 & 七五四八|一\\
第三條 & 二二二|五 & 第四條 & 三|一\\
\midrule
 & 七七〇一七|〇 &  & 七五五一|二\\
 &  &  & \\
 & 七七〇一七|〇 &  & \\
 & 七五五一|二 &  & \\
\midrule
丙角正弦 & 六九四六五|八 &  & \\
\bottomrule}{}}
\PrWith{\SAset}{}{}{次以半徑{\small 乙丁}爲一率乙角正弦{\small 丁戊}爲二率甲乙邊爲三率求得四率一丈六尺五寸三分七釐六毫爲中垂線{\small 甲辛}}{24.05mm}{\TabPiece{24.05mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}}{\toprule 
一率 & 半徑\\
二率 & 乙角正弦\\
三率 & 甲乙\\
四率 & 甲辛\\
\bottomrule}{}}
\PrWith{\SAset}{\AtKey{oP030}}{\hyperlink{eP030}{\color{Ochre}30}}{次以丙角正弦{\small 己庚}爲一率半徑{\small 己丙}爲二率中垂線{\small 甲辛}爲三率求得四率二丈三尺八寸零六釐八毫爲甲丙邊}{24.05mm}{\TabPiece{24.05mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}}{\toprule 
一率 & 丙角正弦\\
二率 & 半徑\\
三率 & 甲辛\\
四率 & 甲丙\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{次以中垂線{\small 甲辛}爲股甲乙邊爲弦求得勾八尺七寸九分三釐二毫爲小分底{\small 乙辛}又以中垂線{\small 甲辛}爲股甲丙邊爲弦求得勾一丈七尺一寸二分五釐二毫爲大分底{\small 丙辛}併二分底得二丈五尺九寸一分八釐四毫爲乙丙邊設甲乙丙直線三角形甲丙邊二丈三尺八寸零六釐八毫乙丙邊二丈五尺九寸一分八釐四毫丙角四十四度求餘二角一邊各幾何法先比例得丙角弧背{\small 見前題}求得正矢二八〇六六與半徑相減得七一九三四爲丙角餘弦{\small 丙庚}}{73.91mm}{\TabPiece{73.91mm}{[卷二，第八葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}>{\raggedleft\arraybackslash}p{22.73mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{19.36mm}}{\toprule \TabHead{右} &  & \TabHead{左} & \\[2pt]\midrule
第一條 & 二九四八七|〇 & 第二條 & 一四四九|一\\
第三條 & 二八|四 & 第四條 & |三\\
\midrule
 & 二九五一五|四 &  & 一四四九|四\\
 &  &  & \\
 & 二九五一五|四 &  & \\
 & 一四四九|四 &  & \\
\midrule
丙角正矢 & 二八〇六六|〇 &  & \\
 & 一〇〇〇〇〇 &  & \\
\midrule
丙角餘弦 & 七一九三四|〇 &  & \\
\bottomrule}{}}
\PrWith{\SAset}{}{}{次以半徑{\small 丙己}爲一率丙角餘弦{\small 丙庚}爲二率甲丙邊爲三率求得四率一丈七尺一寸二分五釐二毫爲大分底{\small 丙辛}與乙丙邊相減餘八尺七寸九分三釐二毫爲小分底{\small 乙辛}}{24.05mm}{\TabPiece{24.05mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}}{\toprule 
一率 & 半徑\\
二率 & 丙角餘弦\\
三率 & 甲丙\\
四率 & 丙辛\\
\bottomrule}{}}
\PrWith{\SAset}{\AtKey{oP031}}{\hyperlink{eP031}{\color{Ochre}31}}{次以甲丙邊自乘大分底{\small 丙辛}小分底{\small 乙辛}和較相乘二積相減餘數開平方得一丈八尺七寸三分爲甲乙邊{\small 兩分底和較相乘之積與兩腰和較相乘之積等亦卽與兩腰方相較之積等故大腰自乘之積內減分底和較相乘之積餘卽小腰自乘之積也}次以甲乙邊爲一率小分底{\small 乙辛}爲二率半徑{\small 乙丁}爲三率求得四率四六九四七{\small 一}爲乙角餘弦{\small 乙戊}}{24.05mm}{\TabPiece{24.05mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}}{\toprule 
一率 & 甲乙\\
二率 & 乙辛\\
三率 & 半徑\\
四率 & 乙角餘弦\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{次按以乙角餘弦爲乙餘角正弦用正弦求弧背法求得弧背四八八六八{\small 八}以一度之弧背數一七四五三{\small 三}除之餘得二十八度爲乙餘角度與九十度相減得六十二度卽乙角度}{35.86mm}{\TabPiece{35.86mm}{[卷二，第九葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{22.73mm}}{\toprule 
第一條 & 四六九四七|一\\
第二條 & 一七二四|五\\
第三條 & 一七一|〇\\
第四條 & 二二|四\\
第五條 & 三|三\\
第六條 & |五\\
\midrule
 & 四八八六八|八\\
\bottomrule}{}}
\Or{}{}{次併乙丙二角與半周相減得七十二度爲甲角度}
\Or{\AtKey{oP032}}{\hyperlink{eP032}{\color{Ochre}32}}{弧線三角形邊角相求設黃赤大距二十三度二十九分太陽黃道實行酉宮十度問赤道同升度及距緯度各幾何}
\FigWith{\SAset}{}{}{如圖{\small 取渾圜八分之一}甲乙丙正弧三角形甲丁爲黃道甲戊爲赤道甲爲春分甲角爲交角卽丁戊大距度丁己爲半徑丁庚爲正弦乙爲太陽甲乙爲太陽距春分黃道度四十度甲丙爲距春分赤道度乙丙爲距緯乙辛爲黃道正弦乙壬爲距緯正弦自壬至辛聯辛壬線成乙辛壬勾股形與丁己庚勾股形爲同式形丙癸爲赤道正弦丙己癸與壬己辛亦爲同式勾股形法先比例得大距弧背{\small 丁戊}四〇九八六一四{\small 八}黃道弧背{\small 甲乙}六九八一三一七求得大距正弦{\small 丁庚}三九八四八二三黃道正弦{\small 乙辛}六四二七八七六}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] plot[smooth] coordinates {(36,0) (35.97,2.62) (35.86,5.23) (35.69,7.83) (35.45,10.42) (35.15,12.99) (34.77,15.53) (34.33,18.04) (33.83,20.52) (33.26,22.96) (32.63,25.36) (31.93,27.7) (31.18,30) (30.36,32.24) (29.49,34.41) (28.56,36.53) (27.58,38.57) (26.54,40.54) (25.46,42.43) (24.32,44.24) (23.14,45.96) (21.92,47.6) (20.65,49.15) (19.34,50.6) (18,51.96) (16.62,53.22) (15.21,54.38) (13.78,55.43) (12.31,56.38) (10.83,57.22) (9.32,57.96) (7.79,58.58) (6.25,59.09) (4.7,59.49) (3.14,59.77) (1.57,59.94) (0,60)};
\draw[line width=0.45pt] plot[smooth] coordinates {(0,60) (-1.74,59.94) (-3.49,59.77) (-5.22,59.49) (-6.95,59.09) (-8.66,58.58) (-10.35,57.96) (-12.03,57.22) (-13.68,56.38) (-15.31,55.43) (-16.9,54.38) (-18.47,53.22) (-20,51.96) (-21.49,50.6) (-22.94,49.15) (-24.35,47.6) (-25.71,45.96) (-27.02,44.24) (-28.28,42.43) (-29.49,40.54) (-30.64,38.57) (-31.73,36.53) (-32.77,34.41) (-33.74,32.24) (-34.64,30) (-35.48,27.7) (-36.25,25.36) (-36.96,22.96) (-37.59,20.52) (-38.15,18.04) (-38.64,15.53) (-39.05,12.99) (-39.39,10.42) (-39.66,7.83) (-39.85,5.23) (-39.96,2.62) (-40,0)};
\draw[line width=0.45pt] plot[smooth] coordinates {(36,0) (35.27,2.4) (34.47,4.8) (33.61,7.18) (32.69,9.56) (31.7,11.91) (30.65,14.24) (29.54,16.55) (28.38,18.82) (27.16,21.06) (25.89,23.26) (24.57,25.41) (23.21,27.52) (21.8,29.57) (20.35,31.56) (18.86,33.5) (17.33,35.37) (15.77,37.18) (14.19,38.91) (12.57,40.57) (10.93,42.16) (9.27,43.66) (7.59,45.08) (5.9,46.41) (4.2,47.66) (2.48,48.81) (0.77,49.87) (-0.95,50.84) (-2.67,51.71) (-4.38,52.48) (-6.08,53.16) (-7.77,53.73) (-9.45,54.19) (-11.1,54.56) (-12.74,54.82) (-14.35,54.98) (-15.94,55.03)};
\draw[line width=0.45pt] plot[smooth] coordinates {(28.53,36.59) (26.76,36.56) (24.93,36.45) (23.06,36.28) (21.15,36.04) (19.2,35.73) (17.2,35.35) (15.18,34.9) (13.13,34.39) (11.05,33.81) (8.95,33.17) (6.84,32.46) (4.71,31.69) (2.57,30.86) (0.43,29.98) (-1.72,29.03) (-3.86,28.03) (-5.99,26.98) (-8.11,25.88) (-10.22,24.72) (-12.3,23.52) (-14.37,22.28) (-16.4,20.99) (-18.41,19.66) (-20.38,18.3) (-22.31,16.9) (-24.2,15.47) (-26.04,14) (-27.83,12.52) (-29.57,11) (-31.25,9.47) (-32.88,7.92) (-34.44,6.35) (-35.93,4.78) (-37.36,3.19) (-38.72,1.6) (-40,0)};
\draw[line width=0.45pt] (-40,0) -- (36,0);
\draw[line width=0.45pt] (-15.94,55.03) -- (0,55.03);
\draw[line width=0.45pt] (-15.94,55.03) -- (0,0);
\draw[line width=0.45pt] (0,60) -- (0,0);
\draw[line width=0.45pt] (17.33,35.37) -- (0,0);
\draw[line width=0.45pt] (28.53,36.59) -- (0,0);
\draw[line width=0.45pt] (17.33,35.37) -- (27.58,0);
\draw[line width=0.45pt] (28.53,36.59) -- (28.53,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (17.33,35.37) -- (27.58,35.37);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (27.58,35.37) -- (27.58,0);
\node[inner sep=0pt] at (37.45,-2.51) {\FZ{甲}};
\node[inner sep=0pt] at (0,-2.9) {\FZ{己}};
\node[inner sep=0pt] at (0,62.9) {\FZ{戊}};
\node[inner sep=0pt] at (-17.99,57.08) {\FZ{丁}};
\node[inner sep=0pt] at (2.9,55.03) {\FZ{庚}};
\node[inner sep=0pt] at (16.58,38.17) {\FZ{乙}};
\node[inner sep=0pt] at (31.25,37.59) {\FZ{丙}};
\node[inner sep=0pt] at (25.91,-2.38) {\FZ{辛}};
\node[inner sep=0pt] at (29.98,-2.51) {\FZ{癸}};
\node[inner sep=0pt] at (30.25,32.96) {\FZ{壬}};
\end{tikzpicture}}{\SA{[卷二，第九葉後]}}{85}
\TabRow{\TabPiece{41.95mm}{[卷二，第十葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{16.50mm}>{\raggedright\arraybackslash\hangindent=2mm}p{23.25mm}}{\toprule 
一率 & 周天分\\
二率 & 倍圜周率\\
三率 & 大距分\\
四率 & 大距弧背\\
 & \\
一率 & 周天度\\
二率 & 倍圜周率\\
三率 & 黃道度\\
四率 & 黃道弧背\\
\bottomrule}{}\hfil \TabPiece{115.05mm}{[卷二，第十葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}>{\raggedleft\arraybackslash}p{38.48mm}>{\raggedright\arraybackslash\hangindent=2mm}p{19.92mm}>{\raggedleft\arraybackslash}p{35.11mm}}{\toprule \TabHead{右} &  & \TabHead{左} & \\[2pt]\midrule
第一條 & 四〇九八六一四|八 & 第二條 & 一一四七五一|九\\
第三條 & 九六三|八 & 第四條 & 三|八\\
\midrule
 & 四〇九九五七八|六 &  & 一一四七五五|七\\
 &  &  & \\
 & 四〇九九五七八|六 &  & \\
 & 一一四七五五|七 &  & \\
\midrule
大距正弦 & 三九八四八二二|九 &  & \\
\bottomrule}{}}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}>{\raggedleft\arraybackslash}p{38.48mm}>{\raggedright\arraybackslash\hangindent=2mm}p{19.92mm}>{\raggedleft\arraybackslash}p{35.11mm}}{\toprule 
第一條 & 六九八一三一七|〇 & 第二條 & 五六七一〇一|五\\
第三條 & 一三八一九|九 & 第四條 & 一六〇|三\\
第五條 & 一|〇 &  & \\
\midrule
 & 六九九五一三七|九 &  & 五六七二六一|八\\
 &  &  & \\
 & 六九九五一三七|九 &  & \\
 & 五六七二六一|八 &  & \\
\midrule
黃道正弦 & 六四二七八七六|一 &  & \\
\bottomrule}{}\hss}
\PrWith{\SAset}{\AtKey{oP033}}{\hyperlink{eP033}{\color{Ochre}33}}{次以半徑{\small 丁己}爲一率大距正弦{\small 丁庚}爲二率黃道正弦{\small 乙辛}爲三率求得四率二五六一三九五爲距緯正弦{\small 乙壬}}{24.05mm}{\TabPiece{24.05mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}}{\toprule 
一率 & 半徑\\
二率 & 大距正弦\\
三率 & 黃道正弦\\
四率 & 距緯正弦\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{次按正弦求弧背法求得二五九〇二六二{\small 九}爲距緯弧背以一秒之弧背四八{\small 四八一三六八}除之得五三四二八爲距緯秒數遞以六十進之得十四度五十分二十八秒卽太陽距赤道北之緯度}{78.44mm}{\TabPiece{78.44mm}{[卷二，第十一葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}>{\raggedleft\arraybackslash}p{61.94mm}}{\toprule 
第一條 & 三五六一三九四|八 [二五六一三九四|八]\\
第二條 & 二八〇〇七|七\\
第三條 & 八二六|八\\
第四條 & 三二|二\\
第五條 & 一|四\\
\midrule
距緯弧背 & 二五九〇二六二|九\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{次以半徑{\small 乙己}爲弦距緯正弦{\small 乙壬}爲股求得勾九六六六三九八爲距緯餘弦{\small 己壬}又以黃道正弦{\small 乙辛}爲弦距緯正弦{\small 乙壬}爲股求得勾五八九五四九三六爲壬辛線次以距緯餘弦{\small 己壬}爲一率壬辛線爲二率半徑{\small 丙己}爲三率求得四率六〇九八九五五{\small 九}爲赤道正弦{\small 丙癸或以半徑距緯正弦和較相乘爲一率黃道正弦距緯正弦和較相乘爲二率半徑自乘爲三率求得四率爲赤道正弦自乘方開平方得赤道正弦}}{24.05mm}{\TabPiece{24.05mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}}{\toprule 
一率 & 距緯餘弦\\
二率 & 壬辛線\\
三率 & 半徑\\
四率 & 赤道正弦\\
\bottomrule}{}}
\PrWith{\SAset}{\AtKey{oP034a}}{\hyperlink{eP034a}{\color{Ochre}34a}}{次用借弦求弧背法以赤道正弦與四十五度正弦相減餘九七一一一一{\small 九}爲股求得赤道餘弦{\small 己癸}七九二四八一七{\small 七}與四十五度餘弦相減餘八五三七四九{\small 九}爲勾求得弦一二九三七八九{\small 三}爲較弧通弦}{75.07mm}{\TabPiece{75.07mm}{[卷二，第十一葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{61.94mm}}{\toprule 
 & 七〇七一〇六七|八\\
 & 六〇九九九五五|九 [六〇九八九五五|九]\\
\midrule
正弦較 & 〇九七一一一一|九 [〇九七二一一一|九]\\
 & \\
 & 七九二四八一七|七\\
 & 七〇七一〇六七|八\\
\midrule
餘弦較 & 〇八五三七四九|九\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{用通弦求弧背法求得一二九四六九三{\small 二}爲較弧背以一秒之弧背數除之得數以六十遞進之得七度二十五分零五秒爲較弧度}{42.61mm}{\TabPiece{42.61mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{29.48mm}}{\toprule 
第一條 & 一二九三七八九|三\\
第二條 & 九〇二|三\\
第三條 & 一|六\\
\midrule
較弧背 & 一二九四六九三|二\\
\bottomrule}{}}
\Or{}{}{與四十五度相減得三十七度三十四分五十五秒爲距分赤道度加春分距冬至九十度滿三十度進一宮爲酉宮零七度五十四分五十五秒卽太陽赤道同升也}
\Or{\AtKey{oP034b}}{\hyperlink{eP034b}{\color{Ochre}34b}}{設金星黃道經度午宮十度五十五分緯北六度四十四分黃赤大距二十三度二十九分問赤道經緯度各幾何}
\FigWith{\SAset}{\AtKey{oP035}}{\hyperlink{eP035}{\color{Ochre}35}}{如圖甲爲赤極乙丙爲赤道丁爲黃極戊己爲黃道己爲冬至戊爲夏至庚爲秋分辛爲金星成甲丁辛斜弧三角形甲丁爲二極相距丁辛爲星距黃極甲辛爲星距赤極丁角爲星距夏至黃道經度當戊壬弧甲角爲星距冬至赤道經度當丙癸弧此形有甲丁丁辛二邊及丁角求甲辛邊及甲角自秋分庚點星辛點作庚子象限弧辛子爲形外垂弧用丁辛子甲辛子二正弧三角形算之}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (47,0) arc[start angle=0,end angle=360,radius=47];
\draw[line width=0.45pt] (28.29,37.54) -- (-28.29,-37.54);
\draw[line width=0.45pt] (10.99,45.7) -- (-10.99,-45.7);
\draw[line width=0.45pt] plot[smooth] coordinates {(-45.7,10.99) (-45.29,12.48) (-44.8,13.95) (-44.22,15.4) (-43.56,16.81) (-42.82,18.2) (-41.99,19.55) (-41.09,20.86) (-40.1,22.13) (-39.04,23.36) (-37.91,24.55) (-36.7,25.69) (-35.43,26.78) (-34.08,27.82) (-32.67,28.81) (-31.2,29.74) (-29.67,30.61) (-28.08,31.43) (-26.44,32.19) (-24.75,32.88) (-23.02,33.51) (-21.23,34.08) (-19.41,34.59) (-17.55,35.03) (-15.66,35.4) (-13.74,35.7) (-11.79,35.94) (-9.82,36.11) (-7.83,36.21) (-5.82,36.24) (-3.81,36.2) (-1.79,36.09) (0.24,35.92) (2.27,35.67) (4.29,35.36) (6.3,34.98) (8.3,34.53)};
\draw[line width=0.45pt] plot[smooth] coordinates {(-37.54,28.29) (-36.63,29.41) (-35.66,30.48) (-34.62,31.48) (-33.52,32.43) (-32.35,33.32) (-31.12,34.14) (-29.83,34.9) (-28.48,35.59) (-27.08,36.22) (-25.62,36.78) (-24.12,37.26) (-22.58,37.68) (-20.99,38.02) (-19.35,38.29) (-17.69,38.49) (-15.99,38.61) (-14.26,38.66) (-12.5,38.64) (-10.71,38.54) (-8.91,38.37) (-7.09,38.13) (-5.26,37.82) (-3.42,37.43) (-1.57,36.97) (0.29,36.44) (2.14,35.84) (3.99,35.18) (5.83,34.44) (7.66,33.64) (9.47,32.78) (11.27,31.86) (13.04,30.87) (14.79,29.83) (16.52,28.72) (18.21,27.57) (19.86,26.36)};
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,0) -- (3.8,46.85);
\node[inner sep=0pt] at (2.22,-1.86) {\FZ{庚}};
\node[inner sep=0pt] at (-39.85,30.03) {\FZ{甲}};
\node[inner sep=0pt] at (30.03,39.85) {\FZ{乙}};
\node[inner sep=0pt] at (-30.03,-39.85) {\FZ{丙}};
\node[inner sep=0pt] at (-48.51,11.69) {\FZ{丁}};
\node[inner sep=0pt] at (11.69,48.51) {\FZ{戊}};
\node[inner sep=0pt] at (-11.69,-48.51) {\FZ{己}};
\node[inner sep=0pt] at (-0.12,34.49) {\FZ{辛}};
\node[inner sep=0pt] at (10.93,35.49) {\FZ{壬}};
\node[inner sep=0pt] at (22.86,26.36) {\FZ{癸}};
\node[inner sep=0pt] at (3.3,49.7) {\FZ{子}};
\end{tikzpicture}}{\SA{[卷二，第十二葉後]}}{117}
\FigWith{\SAset}{}{}{先用丁辛子形如第二圖比例得丁辛星距黃極之餘弧背{\small 卽辛壬星距黃道北緯度之弧背}一一七五一八八三{\small 三}求得正矢六八九七四與半徑相減得九九三一〇二六爲丁辛星距黃極之正弦{\small 辛丑}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-35.37,32.98) -- (33.55,-31.29);
\draw[line width=0.45pt] plot[smooth] coordinates {(-35.37,32.98) (-33.45,34.97) (-31.47,36.89) (-29.44,38.74) (-27.34,40.51) (-25.19,42.21) (-23,43.83) (-20.76,45.36) (-18.48,46.81) (-16.17,48.17) (-13.83,49.44) (-11.46,50.61) (-9.07,51.69) (-6.66,52.67) (-4.23,53.55) (-1.8,54.32) (0.63,54.99) (3.06,55.56) (5.49,56.03) (7.9,56.38) (10.3,56.63) (12.69,56.77) (15.04,56.8) (17.37,56.73) (19.67,56.55) (21.93,56.25) (24.14,55.86) (26.31,55.35) (28.43,54.74) (30.5,54.03) (32.51,53.21) (34.45,52.29) (36.33,51.28) (38.14,50.16) (39.88,48.95) (41.55,47.65) (43.13,46.25)};
\draw[line width=0.45pt] plot[smooth] coordinates {(43.13,46.25) (44.55,44.84) (45.89,43.35) (47.14,41.77) (48.3,40.11) (49.37,38.38) (50.34,36.58) (51.22,34.7) (52,32.76) (52.69,30.76) (53.27,28.69) (53.75,26.58) (54.13,24.41) (54.4,22.2) (54.58,19.94) (54.64,17.65) (54.61,15.32) (54.47,12.96) (54.22,10.58) (53.88,8.18) (53.43,5.76) (52.88,3.33) (52.22,0.9) (51.47,-1.54) (50.62,-3.97) (49.68,-6.4) (48.64,-8.81) (47.51,-11.21) (46.28,-13.58) (44.97,-15.93) (43.57,-18.25) (42.09,-20.54) (40.53,-22.78) (38.9,-24.99) (37.19,-27.14) (35.4,-29.24) (33.55,-31.29)};
\draw[line width=0.45pt] plot[smooth] coordinates {(-35.37,32.98) (-32.95,33.58) (-30.48,34.12) (-27.94,34.59) (-25.36,34.99) (-22.72,35.33) (-20.04,35.6) (-17.32,35.8) (-14.57,35.94) (-11.79,36) (-8.99,36) (-6.18,35.93) (-3.35,35.79) (-0.51,35.58) (2.33,35.31) (5.16,34.97) (7.98,34.56) (10.79,34.08) (13.58,33.54) (16.34,32.94) (19.07,32.27) (21.76,31.55) (24.41,30.76) (27.02,29.91) (29.57,29.01) (32.07,28.05) (34.51,27.04) (36.88,25.98) (39.18,24.86) (41.41,23.7) (43.55,22.5) (45.62,21.25) (47.6,19.96) (49.48,18.64) (51.28,17.28) (52.97,15.88) (54.57,14.46)};
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] plot[smooth] coordinates {(37.15,50.79) (38.58,49.37) (39.94,47.87) (41.21,46.27) (42.42,44.58) (43.53,42.81) (44.57,40.96) (45.52,39.03) (46.39,37.02) (47.17,34.95) (47.85,32.81) (48.45,30.6) (48.95,28.34) (49.36,26.02) (49.68,23.66) (49.9,21.24) (50.03,18.79) (50.06,16.31) (50,13.79) (49.84,11.24) (49.59,8.68) (49.24,6.09) (48.8,3.5) (48.26,0.9) (47.64,-1.7) (46.92,-4.3) (46.11,-6.89) (45.22,-9.47) (44.24,-12.03) (43.17,-14.57) (42.03,-17.08) (40.8,-19.56) (39.5,-22) (38.12,-24.39) (36.66,-26.74) (35.14,-29.04) (33.55,-31.29)};
\draw[line width=0.45pt] (37.15,50.79) -- (0,0);
\draw[line width=0.45pt] (43.13,46.25) -- (0,0);
\draw[line width=0.45pt] (54.57,14.46) -- (0,0);
\draw[line width=0.45pt] (54.57,14.46) -- (32.59,34.95);
\draw[line width=0.45pt] (50.05,18.22) -- (-4.15,3.87);
\draw[line width=0.45pt] (50.05,18.22) -- (28.22,38.58);
\draw[line width=0.45pt] (37.15,50.79) -- (-5.46,5.09);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-4.15,3.87) -- (28.22,38.58);
\node[inner sep=0pt] at (-2.05,-2.05) {\FZ{卯}};
\node[inner sep=0pt] at (-37.88,34.43) {\FZ{丁}};
\node[inner sep=0pt] at (44.58,48.76) {\FZ{戊}};
\node[inner sep=0pt] at (57.42,14.96) {\FZ{壬}};
\node[inner sep=0pt] at (51.18,22.47) {\FZ{辛}};
\node[inner sep=0pt] at (36.4,53.59) {\FZ{子}};
\node[inner sep=0pt] at (-4.41,0.88) {\FZ{丑}};
\node[inner sep=0pt] at (35.2,35.65) {\FZ{寅}};
\node[inner sep=0pt] at (25.62,40.08) {\FZ{辰}};
\node[inner sep=0pt] at (-8.41,4.57) {\FZ{巳}};
\end{tikzpicture}}{\SA{[卷二，第十三葉前]}}{104}
\TabRow{\TabPiece{164.00mm}{[卷二，第十三葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{17.67mm}>{\raggedleft\arraybackslash}p{77.08mm}>{\raggedright\arraybackslash\hangindent=2mm}p{19.31mm}>{\raggedleft\arraybackslash}p{43.34mm}}{\toprule \TabHead{右} &  & \TabHead{左} & \\[2pt]\midrule
第一條 & 六九〇五三|三七 & 第二條 & 七九|七二 [七九|四七]\\
第三條 & |〇三 &  & \\
\midrule
 & 六九〇五三|四〇 &  & \\
 &  &  & \\
 & 六九〇五三|四〇 &  & \\
 & 七九|七二 [七九|四七] &  & \\
\midrule
 & 六八九七三|六八 [六八九七三|九三] &  & \\
 & 一〇〇〇〇〇〇〇|〇〇 &  & \\
\midrule
丁辛弧正弦 & 九九三一〇二六|三二 [九九三一〇二六|〇七] &  & \\
\bottomrule}{}\hss}
\Or{}{}{又比例得丁角星距夏至黃道弧背七一四一三〇五{\small 五}求得正弦{\small 壬寅}六五四九六〇五}
\TabRow{\TabPiece{164.00mm}{[卷二，第十三葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}>{\raggedleft\arraybackslash}p{70.94mm}>{\raggedright\arraybackslash\hangindent=2mm}p{19.92mm}>{\raggedleft\arraybackslash}p{35.11mm}}{\toprule \TabHead{右} &  & \TabHead{左} & \\[2pt]\midrule
第一條 & 七一四一三〇五|五 & 第二條 & 六〇六九八九|九\\
第三條 & 一五四七五|七 [一五四七七|七] & 第四條 & 一八七|九\\
第五條 & 一|三 &  & \\
\midrule
 & 七一五六七八二|五 [七一五六七八四|五] &  & 六〇七一七七|八\\
 &  &  & \\
 & 七一五六七八二|五 [七一五六七八四|五] &  & \\
 & 六〇七一七七|八 &  & \\
\midrule
丁角正弦 & 六五四九六〇四|七 [六五四九六〇六|七] &  & \\
\bottomrule}{}\hss}
\PrWith{\SAset}{\AtKey{oP036}}{\hyperlink{eP036}{\color{Ochre}36}}{次以半徑{\small 壬卯}爲一率丁角正弦{\small 壬寅}爲二率丁辛正弦{\small 辛丑}爲三率求得四率六五〇四四三〇爲垂弧正弦{\small 辛辰}}{33.61mm}{\TabPiece{33.61mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{23.86mm}}{\toprule 
一率 & 半徑(壬卯)\\
二率 & 丁角正弦(壬寅)\\
三率 & 丁辛正弦(辛丑)\\
四率 & 辛子正弦(辛辰)\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{次用辛丑辰勾股形有辛丑弦辛辰股求得丑辰勾七五〇四五一〇次以垂弧餘弦{\small 卯辰}爲一率丑辰爲二率半徑{\small 子卯}爲三率求得四率九八八〇一三九爲垂弧距黃極{\small 丁子}之正弦{\small 子巳}}{17.30mm}{\TabPiece{17.30mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedleft\arraybackslash}p{7.55mm}}{\toprule 
一率 & 卯辰\\
二率 & 丑辰\\
三率 & 子卯\\
四率 & 子巳\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{次以垂弧距黃極之正弦與半徑相減餘一一九八六一爲餘矢按正矢求弧背法求得弧背一五四九八四六}{47.67mm}{\TabPiece{47.67mm}{[卷二，第十四葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{17.67mm}>{\raggedleft\arraybackslash}p{27.80mm}}{\toprule 
 & 一〇〇〇〇〇〇〇\\
 & 九八八〇一三九\\
\midrule
餘矢 & 〇〇一一九八六一\\
{}[乘] & 二\\
\midrule
第一條 & 二三九七二二|〇\\
第二條 & 四七八|九\\
第三條 & 一|五\\
\midrule
三率 & 二四〇二〇二|四\\
 & \\
二率卽弧背 & 一五四九八四六\\
\bottomrule}{}}
\Or{}{}{以一秒之弧背除之得三一九六八滿六十遞進之得八度五十二分四十八秒爲餘弧與九十度相減得八十一度零七分一十二秒爲垂弧距黃極{\small 丁子}與二極相距度{\small 甲丁}相減得五十七度三十八分一十二秒爲垂弧距赤極{\small 甲子}}
\Or{\AtKey{oP037}}{\hyperlink{eP037}{\color{Ochre}37}}{如第三圖以甲子之餘度三十二度二十一分四十八秒比例得弧背五六四八四六七{\small 二}求得正矢一五五三二九三{\small 三}與半徑相減得八四四六七〇六{\small 七}爲垂弧距赤極之正弦{\small 子午}}
\Figure{112}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-35.37,32.98) -- (33.55,-31.29);
\draw[line width=0.45pt] plot[smooth] coordinates {(-35.37,32.98) (-33.45,34.97) (-31.47,36.89) (-29.44,38.74) (-27.34,40.51) (-25.19,42.21) (-23,43.83) (-20.76,45.36) (-18.48,46.81) (-16.17,48.17) (-13.83,49.44) (-11.46,50.61) (-9.07,51.69) (-6.66,52.67) (-4.23,53.55) (-1.8,54.32) (0.63,54.99) (3.06,55.56) (5.49,56.03) (7.9,56.38) (10.3,56.63) (12.69,56.77) (15.04,56.8) (17.37,56.73) (19.67,56.55) (21.93,56.25) (24.14,55.86) (26.31,55.35) (28.43,54.74) (30.5,54.03) (32.51,53.21) (34.45,52.29) (36.33,51.28) (38.14,50.16) (39.88,48.95) (41.55,47.65) (43.13,46.25)};
\draw[line width=0.45pt] plot[smooth] coordinates {(43.13,46.25) (44.55,44.84) (45.89,43.35) (47.14,41.77) (48.3,40.11) (49.37,38.38) (50.34,36.58) (51.22,34.7) (52,32.76) (52.69,30.76) (53.27,28.69) (53.75,26.58) (54.13,24.41) (54.4,22.2) (54.58,19.94) (54.64,17.65) (54.61,15.32) (54.47,12.96) (54.22,10.58) (53.88,8.18) (53.43,5.76) (52.88,3.33) (52.22,0.9) (51.47,-1.54) (50.62,-3.97) (49.68,-6.4) (48.64,-8.81) (47.51,-11.21) (46.28,-13.58) (44.97,-15.93) (43.57,-18.25) (42.09,-20.54) (40.53,-22.78) (38.9,-24.99) (37.19,-27.14) (35.4,-29.24) (33.55,-31.29)};
\draw[line width=0.45pt] plot[smooth] coordinates {(-35.37,32.98) (-32.97,33.4) (-30.51,33.75) (-27.99,34.03) (-25.42,34.25) (-22.8,34.41) (-20.14,34.5) (-17.44,34.52) (-14.71,34.48) (-11.94,34.38) (-9.16,34.2) (-6.36,33.97) (-3.54,33.66) (-0.72,33.3) (2.1,32.87) (4.92,32.38) (7.73,31.82) (10.52,31.21) (13.3,30.54) (16.05,29.8) (18.77,29.02) (21.45,28.17) (24.09,27.27) (26.69,26.33) (29.23,25.33) (31.72,24.28) (34.15,23.18) (36.52,22.05) (38.81,20.87) (41.03,19.65) (43.18,18.39) (45.24,17.1) (47.21,15.77) (49.1,14.42) (50.89,13.04) (52.58,11.63) (54.18,10.2)};
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] plot[smooth] coordinates {(17.5,56.72) (18.95,55.3) (20.36,53.78) (21.73,52.15) (23.06,50.43) (24.35,48.6) (25.59,46.69) (26.78,44.69) (27.92,42.6) (29.01,40.43) (30.04,38.18) (31.01,35.86) (31.93,33.48) (32.79,31.03) (33.58,28.52) (34.31,25.95) (34.97,23.34) (35.57,20.68) (36.1,17.98) (36.56,15.25) (36.95,12.49) (37.27,9.71) (37.52,6.9) (37.7,4.09) (37.81,1.26) (37.84,-1.56) (37.81,-4.39) (37.7,-7.2) (37.52,-10) (37.26,-12.79) (36.94,-15.54) (36.55,-18.27) (36.08,-20.97) (35.55,-23.62) (34.95,-26.23) (34.29,-28.79) (33.55,-31.29)};
\draw[line width=0.45pt] (17.5,56.72) -- (0,0);
\draw[line width=0.45pt] (43.13,46.25) -- (0,0);
\draw[line width=0.45pt] (54.18,10.2) -- (0,0);
\draw[line width=0.45pt] (54.18,10.2) -- (30.29,32.48);
\draw[line width=0.45pt] (35.12,22.73) -- (-14.38,13.41);
\draw[line width=0.45pt] (35.12,22.73) -- (13.29,43.08);
\draw[line width=0.45pt] (17.5,56.72) -- (-18.93,17.65);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (13.29,43.08) -- (-14.38,13.41);
\node[inner sep=0pt] at (-2.05,-2.05) {\FZ{卯}};
\node[inner sep=0pt] at (-37.88,34.43) {\FZ{甲}};
\node[inner sep=0pt] at (44.58,48.76) {\FZ{乙}};
\node[inner sep=0pt] at (35.78,-33.15) {\FZ{庚}};
\node[inner sep=0pt] at (57.03,10.71) {\FZ{癸}};
\node[inner sep=0pt] at (38.12,22.73) {\FZ{辛}};
\node[inner sep=0pt] at (17.25,59.61) {\FZ{子}};
\node[inner sep=0pt] at (-20.98,15.6) {\FZ{午}};
\node[inner sep=0pt] at (-16.43,11.36) {\FZ{未}};
\node[inner sep=0pt] at (10.66,44.04) {\FZ{辰}};
\node[inner sep=0pt] at (32.71,31.08) {\FZ{申}};
\end{tikzpicture}}{\SA{[卷二，第十四葉前]}}
\TabRow{\TabPiece{164.00mm}{[卷二，第十四葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{17.67mm}>{\raggedleft\arraybackslash}p{38.48mm}>{\raggedright\arraybackslash\hangindent=2mm}p{19.92mm}>{\raggedleft\arraybackslash}p{31.73mm}}{\toprule \TabHead{右} &  & \TabHead{左} & \\[2pt]\midrule
第一條 & 一五九五二五九|〇 & 第二條 & 四二四一四|二\\
第三條 & 四五一|一 & 第四條 & 二|六\\
\midrule
 & 一五九五七一〇|一 &  & 四二四一六|八\\
 &  &  & \\
 & 一五九五七一〇|一 &  & \\
 & 四二四一六|八 &  & \\
\midrule
餘弧正矢 & 一五五三二九三|三 &  & \\
 & 一〇〇〇〇〇〇〇| &  & \\
\midrule
甲子弧正弦 & 八四四六七〇六|七 &  & \\
\bottomrule}{}\hss}
\PrWith{\SAset}{}{}{次以半徑{\small 子卯}爲一率垂弧距赤極正弦{\small 子午}爲二率垂弧餘弦{\small 卯辰}爲三率求得四率六四一五七三九爲辰未線}{43.73mm}{\TabPiece{43.73mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{33.98mm}}{\toprule 
一率 & 半徑(子卯)\\
二率 & 垂弧距赤極正弦(子午)\\
三率 & 垂弧餘弦(卯辰)\\
四率 & 辰未線\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{次以辰未爲勾辛辰爲股求得辛未弦九一三六一五四爲星距赤極正弦以正弦與半徑相減餘八六三八四六爲星距赤極餘矢按正矢求弧背法求得弧背四一八七〇七〇}{56.10mm}{\TabPiece{56.10mm}{[卷二，第十五葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{21.05mm}>{\raggedleft\arraybackslash}p{32.86mm}}{\toprule 
星距赤極餘矢 & 八六三八四六\\
{}[乘] & 二\\
\midrule
第一條 & 一七二七六九二|〇〇\\
第二條 & 二四八七四|三三\\
第三條 & 五七三|〇〇\\
第四條 & 一五|九一\\
第五條 & |四九\\
\midrule
三率 & 一七五三一五五|七三\\
 & \\
二率卽弧背 & 四一八七〇七〇\\
\bottomrule}{}}
\Or{}{}{以一秒之弧背除之得八六三六四{\small 五}爲秒數遞以六十進之得二十三度五十九分二十四秒半爲星距赤極餘度卽星距赤道北緯度{\small 辛癸}與象限九十度相減得六十六度零三十五秒半爲星距赤極{\small 甲辛}}
\PrWith{\SAset}{\AtKey{oP038}}{\hyperlink{eP038}{\color{Ochre}38}}{次以星距赤極正弦{\small 辛未}爲一率垂弧正弦{\small 辛辰}爲二率半徑{\small 癸卯}爲三率求得四率七一一九四四〇爲星距夏至赤道正弦{\small 癸申}隨求得餘弦{\small 卯申}七〇二三〇七四}{47.11mm}{\TabPiece{47.11mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{37.36mm}}{\toprule 
一率 & 星距赤極正弦(辛未)\\
二率 & 垂弧正弦(辛辰)\\
三率 & 半徑(癸卯)\\
四率 & 星距夏至赤道正弦(癸申)\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{用借弦求弧背法借四十五度之正弦餘弦減得正弦較四八三七二餘弦較四七九九四求得較弧通弦六八一四一{\small 六}}{68.32mm}{\TabPiece{68.32mm}{[卷二，第十五葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}>{\raggedleft\arraybackslash}p{51.82mm}}{\toprule 
 & 七一一九四四〇\\
 & 七〇七一〇六八\\
\midrule
正弦較 & 〇〇四八三七二\\
 & \\
 & 七〇七一〇六八\\
 & 七〇二三〇七四 [七〇二二三六二]\\
\midrule
餘弦較 & 四七九九四 [四八七〇六]\\
 & \\
較弧通弦 & 六八一四一|六 [六八六四四|九]\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{次按通弦求弧背法求得較弧背六八一四一{\small 七}以一秒之弧背除之得一四〇五{\small 五}爲秒數滿六十進之得二十三分二十五秒半}{61.57mm}{\TabPiece{61.57mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{48.45mm}}{\toprule 
第一條 & 六八一四一|六 [六八六四四|九]\\
第二條 & |一\\
\midrule
較弧背 & 六八一四一|七 [六八六四五|〇]\\
\bottomrule}{}}
\Or{}{}{與借弧四十五度相加滿三十度進一宮得一宮十五度二十三分二十五秒半爲星距夏至赤道宮度加夏至距冬至六宮得七宮爲午宮十五度二十三分三十五秒半卽金星赤道經度也}
\Or{\AtKey{oP039}}{\hyperlink{eP039}{\color{Ochre}39}}{設金星黃道北緯度六度四十四分赤道北緯度二十三度五十九分二十四秒三十微黃赤大距二十三度二十九分問黃道經度赤道經度各幾何}
\FigWith{\SAset}{}{}{如圖以星距黃極{\small 丁辛}與二極相距{\small 甲丁}相加得一百零六度四十五分爲總弧{\small 甲子}相減得五十九度四十七分爲較弧{\small 甲丑}比例得丙子{\small 總弧減去象限}弧背二九二三四二六{\small 五}求得正弦{\small 子寅}二八八一九六三爲總弧餘弦比例得乙丑{\small 甲丑之餘}弧背五二七三八〇三{\small 二}求得正弦{\small 丑卯}五〇三二七一三爲較弧餘弦}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (47,0) arc[start angle=0,end angle=360,radius=47];
\draw[line width=0.45pt] (28.29,37.54) -- (-28.29,-37.54);
\draw[line width=0.45pt] (10.99,45.7) -- (-10.99,-45.7);
\draw[line width=0.45pt] plot[smooth] coordinates {(-45.7,10.99) (-45.29,12.48) (-44.8,13.95) (-44.22,15.4) (-43.56,16.81) (-42.82,18.2) (-41.99,19.55) (-41.09,20.86) (-40.1,22.13) (-39.04,23.36) (-37.91,24.55) (-36.7,25.69) (-35.43,26.78) (-34.08,27.82) (-32.67,28.81) (-31.2,29.74) (-29.67,30.61) (-28.08,31.43) (-26.44,32.19) (-24.75,32.88) (-23.02,33.51) (-21.23,34.08) (-19.41,34.59) (-17.55,35.03) (-15.66,35.4) (-13.74,35.7) (-11.79,35.94) (-9.82,36.11) (-7.83,36.21) (-5.82,36.24) (-3.81,36.2) (-1.79,36.09) (0.24,35.92) (2.27,35.67) (4.29,35.36) (6.3,34.98) (8.3,34.53)};
\draw[line width=0.45pt] plot[smooth] coordinates {(-37.54,28.29) (-36.63,29.41) (-35.66,30.48) (-34.62,31.48) (-33.52,32.43) (-32.35,33.32) (-31.12,34.14) (-29.83,34.9) (-28.48,35.59) (-27.08,36.22) (-25.62,36.78) (-24.12,37.26) (-22.58,37.68) (-20.99,38.02) (-19.35,38.29) (-17.69,38.49) (-15.99,38.61) (-14.26,38.66) (-12.5,38.64) (-10.71,38.54) (-8.91,38.37) (-7.09,38.13) (-5.26,37.82) (-3.42,37.43) (-1.57,36.97) (0.29,36.44) (2.14,35.84) (3.99,35.18) (5.83,34.44) (7.66,33.64) (9.47,32.78) (11.27,31.86) (13.04,30.87) (14.79,29.83) (16.52,28.72) (18.21,27.57) (19.86,26.36)};
\draw[line width=0.45pt] (5.55,46.67) -- (-16.27,-44.09);
\draw[line width=0.45pt] (-37.54,28.29) -- (0,0);
\draw[line width=0.45pt] (-45.7,10.99) -- (0,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (5.55,46.67) -- (-45.98,-21.71);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-45.98,-21.71) -- (-16.27,-44.09);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-31.12,-32.9) -- (-5.36,1.29);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-20.21,12.48) -- (-5.36,1.29);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (5.55,46.67) -- (24.44,32.44);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (2.89,35.58) -- (18.15,24.08);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (2.89,35.58) -- (-0.74,38.32);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (2.89,35.58) -- (9.18,43.94);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-16.27,-44.09) -- (-27.09,-35.94);
\node[inner sep=0pt] at (3.19,-1.16) {\FZ{庚}};
\node[inner sep=0pt] at (-39.85,30.03) {\FZ{甲}};
\node[inner sep=0pt] at (30.03,39.85) {\FZ{乙}};
\node[inner sep=0pt] at (-30.8,-38.99) {\FZ{丙}};
\node[inner sep=0pt] at (-48.55,11.49) {\FZ{丁}};
\node[inner sep=0pt] at (12.07,48.39) {\FZ{戊}};
\node[inner sep=0pt] at (-11.39,-48.57) {\FZ{己}};
\node[inner sep=0pt] at (0.67,34.03) {\FZ{辛}};
\node[inner sep=0pt] at (11.06,34.05) {\FZ{壬}};
\node[inner sep=0pt] at (22.52,26.83) {\FZ{癸}};
\node[inner sep=0pt] at (-17.72,-46.61) {\FZ{子}};
\node[inner sep=0pt] at (4.8,49.47) {\FZ{丑}};
\node[inner sep=0pt] at (-26.67,-33.58) {\FZ{寅}};
\node[inner sep=0pt] at (27.1,31.97) {\FZ{卯}};
\node[inner sep=0pt] at (-48.88,-21.71) {\FZ{辰}};
\node[inner sep=0pt] at (-33.19,-31.17) {\FZ{巳}};
\node[inner sep=0pt] at (-21.46,14.65) {\FZ{午}};
\node[inner sep=0pt] at (-5.83,-1.37) {\FZ{未}};
\node[inner sep=0pt] at (19.5,21.74) {\FZ{申}};
\node[inner sep=0pt] at (6.62,43.48) {\FZ{酉}};
\node[inner sep=0pt] at (-2.44,40.01) {\FZ{戌}};
\end{tikzpicture}}{\SA{[卷二，第十六葉後]}}{117}
\TabRow{\TabPiece{80.90mm}{[卷二，第十七葉前]}{\TabType{\SAset}{8.0}{11.4}{7.3}{0.7mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.05mm}>{\raggedleft\arraybackslash}p{33.49mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.66mm}>{\raggedleft\arraybackslash}p{20.50mm}}{\toprule  & \TabHead{右} &  & \TabHead{左}\\[2pt]\midrule
第一條 & 二九二三四二六|五 & 第二條 & 四一六四一|三\\
第三條 & 三一七七|九 [一七七|九] & 第四條 & |三\\
\midrule
 & 二九二三六〇四|四 &  & 四一六四一|六\\
 &  &  & \\
 & 二九二三六〇四|四 &  & \\
 & 四一六四一|六 &  & \\
\midrule
總弧餘弦 & 二八八一九六二|八 &  & \\
\bottomrule}{}\hfil \TabPiece{76.10mm}{}{\TabType{\SAset}{8.0}{11.4}{7.3}{0.7mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.05mm}>{\raggedleft\arraybackslash}p{26.04mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.58mm}>{\raggedleft\arraybackslash}p{23.23mm}}{\toprule 
第一條 & 五二七三八〇三|二 & 第二條 & 二四四四六七|一\\
第三條 & 三三九九|六 & 第四條 & 二二|五\\
\midrule
 & 五二七七二〇二|八 &  & 二四四四八九|六\\
 &  &  & \\
 & 五二七七二〇二|八 &  & \\
 & 二四四四八九|六 &  & \\
\midrule
較弧餘弦 & 五〇三二七一三|二 &  & \\
\bottomrule}{}}
\PrWith{\SAset}{}{}{以兩餘弦相加得七九一四六七六{\small 子辰}折半得三九五七三三八{\small 辰巳與午未等}爲中數爲一率}{45.98mm}{\TabPiece{45.98mm}{[卷二，第十七葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}>{\raggedleft\arraybackslash}p{29.48mm}}{\toprule 
總弧餘弦 & 二八八一九六二|八\\
較弧餘弦 & 五〇三二七一三|二\\
\midrule
 & 七九一四六七六|〇\\
\midrule
中數 & 三九五七三三八\\
\bottomrule}{}}
\Or{}{}{比例得辛癸{\small 甲辛之餘}弧背四一八七〇六九{\small 一}求得正弦{\small 辛申}四〇六五七九四爲星距赤極餘弦與較弧餘弦{\small 丑卯}相減餘九六六九一九爲矢較{\small 丑酉與戌辛等}爲二率半徑{\small 戊庚}爲三率}
\TabRow{\TabPiece{100.64mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{21.05mm}>{\raggedleft\arraybackslash}p{31.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{13.08mm}>{\raggedleft\arraybackslash}p{28.27mm}}{\toprule  & \TabHead{右} &  & \TabHead{左}\\[2pt]\midrule
第一條 & 四一八七〇六九|一 & 第二條 & 一二二三四二|九\\
第三條 & 一〇七二|四 & 第四條 & 四|四\\
\midrule
 & 四一八八一四一|五 &  & 一二二三四七|三\\
 &  &  & \\
 & 四一八八一四一|五 &  & \\
 & 一二二三四七|三 &  & \\
\midrule
星距赤極餘弦 & 四〇六五七九四|二 &  & \\
\bottomrule}{}\hfil \TabPiece{56.36mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{21.05mm}>{\raggedleft\arraybackslash}p{33.11mm}}{\toprule 
較弧餘弦 & 五〇三二七一三|二\\
星距赤極餘弦 & 四〇六五七九四|二\\
\midrule
矢較 & 〇九六六九一九|〇\\
\bottomrule}{}}
\Or{\AtKey{oP040}}{\hyperlink{eP040}{\color{Ochre}40}}{求得四率二四四三三五七{\small 一二}爲星距夏至黃道正矢{\small 戊壬}求得弧背七一四一二八五{\small 五}以一秒之弧背除之得一四七三〇〇爲秒數收作一宮十度五十五分爲星距夏至黃道度}
\TabRow{\TabPiece{68.74mm}{[卷二，第十八葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{16.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{32.86mm}}{\toprule 
一率 & 中數(午未)\\
二率 & 矢較(戌辛)\\
三率 & 半徑(戊庚)\\
四率 & 丁角正矢(戊壬)\\
\bottomrule}{}\hfil \TabPiece{88.26mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{41.86mm}}{\toprule 
正矢 & 二四四三三五七|一二\\
{}[乘] & 二\\
\midrule
第一條 & 四八八六七一四|二四\\
第二條 & 一九八九九九|八〇\\
第三條 & 一二九六六|〇六\\
第四條 & 一〇一八|三一\\
第五條 & 八八|四六\\
第六條 & 八|一九\\
第七條 & |七九\\
\midrule
三率 & 五〇九九七九五|八五\\
 & \\
弧背 & 七一四一二八五|五\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{加六宮得七宮爲午宮十度五十五分爲金星黃道經度{\small 矢較比例之理詳見考成上編}次以星距赤極{\small 甲辛}正弦爲一率星距夏至黃道經度{\small 丁角}正弦爲二率星距黃極{\small 丁辛}正弦爲三率求得四率七一一九四三九爲星距夏至赤道經度{\small 甲外角}正弦求得弧背秒數收作一宮十五度二十三分二十五秒半{\small 各數俱見前題}}{24.05mm}{\TabPiece{24.05mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}}{\toprule 
一率 & 甲辛正弦\\
二率 & 丁角正弦\\
三率 & 丁辛正弦\\
四率 & 甲角正弦\\
\bottomrule}{}}
\Or{}{}{加六宮得七宮爲午宮十五度二十三分二十五秒半卽金星赤道經度也}
\Or{\AtKey{oP041}}{\hyperlink{eP041}{\color{Ochre}41}}{割圜密率捷法卷二終}
\Or{\AtKey{oP042}}{\hyperlink{eP042}{\color{Ochre}42}}{割圜密率捷法卷三圖解上弧矢弦相求圖解凡解有因法而得者有不因法而得者因法而得者法如是解如是止也不因法而得者法如是解不止于如是也不因法而得何以有是解乎葢其初非爲法解也亦欲自立一法與前法並行及深思而得之乃與作者脗合遂以爲是法之解故法如是而解之曲暢旁通不止于如是也　先生初聞杜泰西圜徑求周弧背求弦求矢之法知其義深藏而不可不求甚解欲自立一法以觀其同異因思古法有二分弧法西法又有三分弧法則遞分之亦必有法也由是思之遂得五分弧及七分弧次列三分弧五分弧七分弧三數觀之見其數可依次加減而得遂加減至九十九分弧然其分數皆奇數也又思之遂得二分弧依前法遞推至四分弧六分弧加減至百分弧則偶數亦備矣然猶分而不能合也又思之奇偶可合矣然逐層求之數多則繁若累至千萬分猶未易也又思之其數可超位而得則以二分弧五分弧求得十分弧以十分弧求得百分弧以十分弧百分弧求得千分弧以十分弧千分弧求得萬分弧旣得百分弧千分弧萬分弧三數然後比例相較而弧矢弦相求之密率捷法于是乎成及其成也與杜泰西之法無異遂以是爲解焉豈非不因法而得者乎計其次第相求以至成書約三十餘年今觀其解初若與本法絕不相侔及循序而進而其法之必由乎此又有確然無可疑者至于設一術取一數反覆求之諸法皆立而其用未盡誠所謂法如是解不止于如是也{\small 際新}親承指授且不敢違遺命今輯其解並述其意云}
\Or{\AtKey{oP043}}{\hyperlink{eP043}{\color{Ochre}43}}{分弧通弦率數求全弧通弦率數按分弧通弦求全弧通弦卽弧背求通弦所由起也若以數求之不勝其繁今用借根方法專取其率數率數定則數可得而求矣設有圜周一弧二分之命圜半徑爲連比例第一率一分弧通弦爲連比例第二率求全弧通弦率數幾何{\small 此題用勾股法求之甚易然不能與諸法相通故設此問觀者依次求之則知其不可易矣}}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙類爲半徑乙丙丁爲圜周之一弧乙丙弧丙丁弧俱爲二分弧之一爲一分弧乙丁爲全弧通弦乙丙丙丁俱爲一分弧通弦今命甲乙類爲連比例第一率乙丙類爲連比例第二率求乙丁當連比例之率數是三線本非一連比例欲設法以取之也試任平分一分弧乙丙于戊作甲戊半徑乙戊丙戊半分弧通弦又與乙戊相等作乙己線成甲乙戊乙戊己連比例三角形{\small 見數理精蘊}次自乙丁二點取乙丙丙丁之分截乙丁線于庚于辛作丙庚丙辛二線成乙丙庚丙庚辛{\small 丁丙辛丙辛庚亦同}連比例三角形與甲乙戊乙戊己連比例三角形爲同式形{\small 凡心角邊角對弧等則心角比邊角大一倍對乙丙丙丁一分弧之甲心角倍大于乙丁二邊角則對乙戊半分弧之甲心角必與對乙丙丙丁一分弧之乙丁二邊角等兩等邊三角形一角等餘二角必等故爲同式形}如以甲乙與乙戊之比同于乙戊與戊己之比又以甲乙與戊己之比同于乙丙或丙丁與庚辛之比{\small 兩邊比例同式則此形一三率相比必同于彼形一三率相比}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (47.49,39.85) arc[start angle=40,end angle=140,radius=62];
\draw[line width=0.45pt] (0,0) -- (47.49,39.85);
\draw[line width=0.45pt] (0,0) -- (-47.49,39.85);
\draw[line width=0.45pt] (0,0) -- (0,62);
\draw[line width=0.45pt] (47.49,39.85) -- (0,62);
\draw[line width=0.45pt] (0,62) -- (-47.49,39.85);
\draw[line width=0.45pt] (47.49,39.85) -- (-47.49,39.85);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,0) -- (26.2,56.19);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (47.49,39.85) -- (4.91,72.53);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (4.91,72.53) -- (0,62);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (47.49,39.85) -- (-4.91,51.47);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (26.2,56.19) -- (26.2,44.57);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (21.29,45.66) -- (26.2,46.75);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,62) -- (-4.91,51.47);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-4.91,51.47) -- (-4.91,28.23);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-4.91,28.23) -- (0,17.71);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (47.49,39.85) -- (0,17.71);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (47.49,39.85) -- (-4.91,28.23);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-4.91,51.47) -- (0,50.38);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-4.91,51.47) -- (0,52.56);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-4.91,28.23) -- (0,29.32);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-4.91,28.23) -- (0,27.15);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,62) -- (-4.91,39.85);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,62) -- (4.91,39.85);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,62) -- (26.2,56.19);
\node[inner sep=0pt] at (0,-2.9) {\FZ{甲}};
\node[inner sep=0pt] at (50.39,39.85) {\FZ{乙}};
\node[inner sep=0pt] at (-2.05,64.05) {\FZ{丙}};
\node[inner sep=0pt] at (-50.39,39.85) {\FZ{丁}};
\node[inner sep=0pt] at (28.42,58.06) {\FZ{戊}};
\node[inner sep=0pt] at (19,44.06) {\FZ{己}};
\node[inner sep=0pt] at (-7.63,38.58) {\FZ{庚}};
\node[inner sep=0pt] at (6.36,37.34) {\FZ{辛}};
\node[inner sep=0pt] at (-2.05,15.66) {\FZ{壬}};
\node[inner sep=0pt] at (26.93,41.87) {\FZ{癸}};
\node[inner sep=0pt] at (27.64,48.8) {\FZ{子}};
\node[inner sep=0pt] at (5.41,75.39) {\FZ{丑}};
\node[inner sep=0pt] at (-7.42,52.92) {\FZ{寅}};
\node[inner sep=0pt] at (-7.64,27.24) {\FZ{卯}};
\node[inner sep=0pt] at (1.99,48.71) {\FZ{辰}};
\node[inner sep=0pt] at (2.27,53.62) {\FZ{巳}};
\node[inner sep=0pt] at (2.25,30.62) {\FZ{午}};
\node[inner sep=0pt] at (2.36,26.05) {\FZ{未}};
\end{tikzpicture}}{\SA{[卷三，第三葉前]}}{97}
\Or{\AtKey{oP044}}{\hyperlink{eP044}{\color{Ochre}44}}{旣得庚辛則以乙丙或丙丁一分弧通弦倍之得乙丁多一庚辛減去庚辛卽得乙丁爲全弧通弦若依此求之固易易也然題無乙戊半分弧通弦又甲乙戊形與乙丙庚形非一連比例今又設法先以乙戊半分弧通弦爲二率求得乙丙所生三率之數然後以乙丙所生三率之數轉求得戊己之數爲三率則二形可合爲一連比例矣試自乙點取乙丙之分作乙壬線成甲乙丙乙丙壬連比例三角形乙丙爲二率丙壬爲三率又自戊點取戊己之分作戊癸線自己點取己癸之分作己子線成乙戊己戊己癸己癸子連比例三角形乙戊爲二率戊己爲三率己癸爲四率癸子爲五率次將乙戊乙己引而倍之成乙丑寅同式形又將乙丑寅形以乙寅爲軸展爲乙寅卯形則乙丙與乙庚合{\small 丙乙寅角庚乙寅角爲平分角}又將乙卯庚形以乙卯爲軸展爲乙壬卯形則乙庚與乙壬合{\small 庚乙卯角壬乙卯角亦爲平分角}又自寅點取寅辰之分作寅巳線則丙寅辰寅辰巳連比例形與戊己癸己癸子連比例形相等{\small 二形爲戊丙乙寅二平行線內兩三角形其角必等各邊又相平行故爲相等}如以甲乙爲連比例第一率倍乙戊得乙丑與乙戊戊丙併等爲又二率求得又三率爲丑寅寅卯併{\small 甲乙戊丙四邊形與乙丑寅卯四邊形爲同式形}與丙寅寅卯卯壬併等{\small 乙丑丙寅庚卯壬五句股形之乙角俱等又兩兩同用一邊故五形俱相等}爲戊己之四倍比丙壬三率多一辰巳十六分又五率之一{\small 丙寅或壬卯與丙辰或壬午等寅卯與辰未或巳午等是丙寅寅卯卯壬併之三率比丙壬三率多一辰巳或午未丙寅與戊己等辰巳與癸子等丙寅寅卯卯壬併之三率爲戊己之四倍求得五率必爲癸子之十六倍故與癸子等之辰巳爲十六分五率之一也}乃以一又三率少十六分又五率之一爲丙壬三率之數轉求得丙寅寅卯卯壬併之數四歸之得丙寅與戊己等是戊己之數不生于乙戊而生于乙丙{\small 丙壬原生于乙丙}甲乙戊乙丙庚二形雖非一連比例而其數已合爲一連比例矣}
\PrWith{\SAset}{\AtKey{oP045}}{\hyperlink{eP045}{\color{Ochre}45}}{然後以甲乙與戊己之比同于乙丙與庚辛之比而得庚辛爲二倍一分弧通弦與全弧通弦之較也法借一根爲半徑{\small 甲乙}爲連比例第一率又借一根{\small 借根方法任借數根俱可故古法有立天元一地元一人元一者四元玉鑑又有所謂四元者皆此類也}爲一分弧通弦{\small 乙丙}爲連比例第二率二率自乘一率除之得一根爲連比例第三率{\small 丙壬}}{45.61mm}{\TabPiece{45.61mm}{[卷三，第五葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{13.74mm}>{\raggedleft\arraybackslash}p{13.74mm}>{\raggedleft\arraybackslash}p{13.74mm}}{\toprule \TabHead{第一率} &  & \\[2pt]\midrule
一(甲乙) &  & \\
 &  & \\
 & 第二率 & \\
 & 一(乙丙) & \\
 &  & \\
第一率 & 第二率 & 第三率\\
〇 & 一 & \\
〇 & 一 & \\
\midrule
〇 & 〇 & 一(丙壬)\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{其式先列率數于上{\small 隨所用列之}次如乘法列之以下條乘上條一率無數下書〇二率一乘一率〇下書〇乘二率一得一書三率下降位代一率除{\small 建功案一率〇二率一左右平列副置上下二位以下位由右而左徧乘上位故二率之下位一乘二率之上位一仍得一卽爲三率也下凡乘法悉仿此}又另借一根爲倍半分弧通弦{\small 乙丑}爲連比例又二率又二率自乘一率除之{\small 式同上}得一根爲又三率{\small 丑寅寅卯併亦卽丙寅寅卯卯壬併}四歸之{\small 書分母四于三率上以代四歸}得四分又三率之一{\small 丙寅}又以四分又三率之一{\small 丙寅與戊己等}自乘一率除之{\small 降位代一率除後倣此}得十六分{\small 分母四自乘得十六分母書于率上代除後仿此}又五率之一{\small 辰巳與癸子等}置又三率減去十六分又五率之一得一又三率少十六分又五率之一與一第三率{\small 丙壬}之數等{\small 其式爲二〇建功案又三率一又五率十六分之一左右平列相減得又三率一少十六分又五率之一各書于各率之下層列于右與左第三率一爲相等凡相等之數借根方例悉于兩式之中以雙線別之}}{68.48mm}{\TabPiece{68.48mm}{[卷三，第六葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.74mm}>{\raggedleft\arraybackslash}p{18.61mm}>{\raggedleft\arraybackslash}p{18.61mm}>{\raggedleft\arraybackslash}p{10.92mm}}{\toprule \TabHead{又二率} &  &  & \\[2pt]\midrule
一(乙丑) &  &  & \\
 &  &  & \\
第一率 & 又二率 & 四 又三率 & \\
〇 & 一 &  & \\
〇 & 一 &  & \\
\midrule
〇 & 〇 & 一(丙寅) & \\
 &  &  & \\
第一率 & 四 又三率 & 一六 又五率 & \\
〇 & 一 &  & \\
〇 & 一 &  & \\
\midrule
〇 & 〇 & 一(辰巳) & \\
 &  &  & \\
又三率 & 一六 又五率 & = & 第三率\\
一 & 〇 &  & \\
減 & 一 &  & \\
\midrule
一 & 一少 & = & 一\\
\bottomrule}{}}
\Or{\AtKey{oP046}}{\hyperlink{eP046}{\color{Ochre}46}}{次求連比例各率相等數橫列又一率又三率又五率等各率數于右第一率第三率第五率等各率數于左{\small 以後隨所用續書之至十五率止}右書一三率少十六分五率之一自乘一率無數書〇于下以下三率一乘上一率〇仍書〇于三率下{\small 下仿此}乘上三率一得一爲五率全數{\small 全數乘全數仍得全數}五率分母爲十六卽書十六于五率下{\small 分母卽全數}乘上少十六分五率之一得少十六分七率之一{\small 書分母十六于七率上書一于七率下旁記少號下仿此}次以下少十六分五率之一乘上一三率得少十六分七率之一又乘上少十六分五率之一得多二次十六分九率之一{\small 五率分母十六分自乘故爲二次十六分卽書兩十六分于九率上三四五次者並仿此}乘訖併之得十六分五率之十六少十六分七率之二多二次十六分九率之一左書一三率自乘得一五率二得數爲相等}
\TabRow{\TabPiece{164.00mm}{[卷三，第六葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{13.90mm}>{\raggedleft\arraybackslash}p{13.90mm}>{\raggedleft\arraybackslash}p{20.79mm}>{\raggedleft\arraybackslash}p{20.79mm}>{\raggedleft\arraybackslash}p{27.67mm}>{\centering\arraybackslash}p{7.64mm}>{\raggedleft\arraybackslash}p{13.90mm}>{\raggedleft\arraybackslash}p{13.90mm}>{\raggedleft\arraybackslash}p{13.90mm}}{\toprule \TabHead{第一率} & \TabHead{又三率} & \TabHead{一六 又五率} & \TabHead{一六 又七率} & \TabHead{一六 一六 又九率} & \TabHead{=} & \TabHead{第一率} & \TabHead{第三率} & \TabHead{第五率}\\[2pt]\midrule
〇 & 一 & 一少 &  &  &  &  &  & \\
〇 & 一 & 一少 &  &  &  &  &  & \\
\midrule
〇 & 〇 & 一六 & 一少 &  &  & 〇 & 一 & \\
 &  & 〇 & 一少 & 一多 &  & 〇 & 一 & \\
\midrule
〇 & 〇 & 一六 & 二少 & 一多 & = & 〇 & 〇 & 一\\
\bottomrule}{}\hss}
\Or{}{}{以右五率分子十六爲法除右得數{\small 取十六分之一之數後同}五率十六得一七率二不足法于七率上加一分母十六書原數二于下九率亦如之得十六分五率之一少二次十六分七率之二多三次十六分九率之一除左得數得十六分五率之一二得數爲同母相等}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{25.75mm}>{\raggedleft\arraybackslash}p{32.64mm}>{\raggedleft\arraybackslash}p{39.53mm}>{\centering\arraybackslash}p{12.61mm}>{\raggedleft\arraybackslash}p{25.75mm}}{\toprule \TabHead{一六 又五率} & \TabHead{一六 一六 又七率} & \TabHead{一六 一六 一六 又九率} & \TabHead{=} & \TabHead{一六 第五率}\\[2pt]\midrule
一 & 二少 & 一多 & = & 一\\
\bottomrule}{}\hss}
\Or{}{}{次另書五率同母相等數于上三率相等數于下各相乘以右下三率一徧乘上數得二次十六分七率之十六{\small 卽十六分七率之一故下以十六除之爲二次十六分七率之一餘仿此}少三次十六分九率之三十二多三次十六分十一率之一以下少十六分五率之一徧乘上數得少三次十六分九率之十六多三次十六分十一率之二少四次十六分十三率之一併之得二次十六分七率之十六少三次十六分九率之四十八多三次十六分十一率之三少四次十六分十三率之一}
\Or{\AtKey{oP047}}{\hyperlink{eP047}{\color{Ochre}47}}{以左下三率一乘上十六分五率之一得十六分七率之一二得數相等}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第八葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\centering\arraybackslash}p{9.87mm}>{\centering\arraybackslash}p{9.87mm}>{\centering\arraybackslash}p{11.25mm}>{\centering\arraybackslash}p{12.63mm}>{\centering\arraybackslash}p{14.86mm}>{\centering\arraybackslash}p{17.04mm}>{\centering\arraybackslash}p{18.42mm}>{\centering\arraybackslash}p{3.61mm}>{\centering\arraybackslash}p{9.87mm}>{\centering\arraybackslash}p{9.87mm}>{\centering\arraybackslash}p{11.25mm}>{\centering\arraybackslash}p{11.25mm}}{\toprule \TabHead{第一率} & \TabHead{又三率} & \TabHead{一六 又五率} & \TabHead{一六 一六 又七率} & \TabHead{一六 一六 一六 又九率} & \TabHead{一六 一六 一六 又十一率} & \TabHead{一六 一六 一六 一六 又十三率} & \TabHead{=} & \TabHead{第一率} & \TabHead{第三率} & \TabHead{一六 第五率} & \TabHead{一六 第七率}\\[2pt]\midrule
〇 & 〇 & 一 & 二少 & 一多 &  &  &  & 〇 & 〇 & 一 & \\
〇 & 一 & 一少 &  &  &  &  &  & 〇 & 一 &  & \\
\midrule
〇 & 〇 & 〇 & 一六 & 三二少 & 一多 &  &  &  &  &  & \\
 &  & 〇 & 〇 & 一六少 & 二多 & 一少 &  &  &  &  & \\
\midrule
〇 & 〇 & 〇 & 一六 & 四八少 & 三多 & 一少 & = & 〇 & 〇 & 〇 & 一\\
\bottomrule}{}\hss}
\Or{}{}{以右七率分子十六爲法除右得數七率十六得一九率四十八得三十一率十三率皆不足法于各率上加一分母十六書原數于下得二次十六分七率之一少三次十六分九率之三多四次十六分十一率之三少五次十六分十三率之一除左得數得二次十六分七率之一二得數爲同母相等}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{21.62mm}>{\raggedleft\arraybackslash}p{27.49mm}>{\raggedleft\arraybackslash}p{36.39mm}>{\raggedleft\arraybackslash}p{42.27mm}>{\centering\arraybackslash}p{3.61mm}>{\raggedleft\arraybackslash}p{21.62mm}}{\toprule \TabHead{一六 一六 又七率} & \TabHead{一六 一六 一六 又九率} & \TabHead{一六 一六 一六 一六 又十一率} & \TabHead{一六 一六 一六 一六 一六 又十三率} & \TabHead{=} & \TabHead{一六 一六 第七率}\\[2pt]\midrule
一 & 三少 & 三多 & 一少 & = & 一\\
\bottomrule}{}\hss}
\Or{}{}{次另書七率同母相等數于上三率相等數于下各相乘以右三率一徧乘上數得三次十六分九率之十六少四次十六分十一率之四十八多五次十六分十三率之四十八少五次十六分十五率之一以少十六分五率之一徧乘上數得少四次十六分十一率之十六多五次十六分十三率之四十八少五次十六分十五率之三{\small 十五率後截去不用故求至十五率止葢連比例至十五率爲數已密至弧背弦矢相求法則又可依次而定不待盡求也}併之得三次十六分九率之十六少四次十六分十一率之六十四多五次十六分十三率之九十六少五次十六分十五率之四以左三率一乘上二次十六分七率之一得二次十六分九率之一二得數相等}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第九葉前]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\centering\arraybackslash}p{9.24mm}>{\centering\arraybackslash}p{9.24mm}>{\centering\arraybackslash}p{9.60mm}>{\centering\arraybackslash}p{9.96mm}>{\centering\arraybackslash}p{10.33mm}>{\centering\arraybackslash}p{13.50mm}>{\centering\arraybackslash}p{13.86mm}>{\centering\arraybackslash}p{13.86mm}>{\centering\arraybackslash}p{3.38mm}>{\centering\arraybackslash}p{9.24mm}>{\centering\arraybackslash}p{9.24mm}>{\centering\arraybackslash}p{9.24mm}>{\centering\arraybackslash}p{9.96mm}>{\centering\arraybackslash}p{9.96mm}}{\toprule \TabHead{第一率} & \TabHead{又三率} & \TabHead{一六 又五率} & \TabHead{一六 一六 又七率} & \TabHead{一六 一六 一六 又九率} & \TabHead{一六 一六 一六 一六 又十一率} & \TabHead{一六 一六 一六 一六 一六 又十三率} & \TabHead{一六 一六 一六 一六 一六 又十五率} & \TabHead{=} & \TabHead{第一率} & \TabHead{第三率} & \TabHead{第五率} & \TabHead{一六 一六 第七率} & \TabHead{一六 一六 第九率}\\[2pt]\midrule
〇 & 〇 & 〇 & 一 & 三少 & 三多 & 一少 &  &  & 〇 & 〇 & 〇 & 一 & \\
〇 & 一 & 一少 &  &  &  &  &  &  & 〇 & 一 &  &  & \\
\midrule
〇 & 〇 & 〇 & 〇 & 一六 & 四八少 & 四八多 & 一少 &  &  &  &  &  & \\
 &  & 〇 & 〇 & 〇 & 一六少 & 四八多 & 三少 &  &  &  &  &  & \\
\midrule
〇 & 〇 & 〇 & 〇 & 一六 & 六四少 & 九六多 & 四少 & = & 〇 & 〇 & 〇 & 〇 & 一\\
\bottomrule}{}\hss}
\Or{}{}{以右九率分子十六爲法除右得數九率十六得一十一率六十四得四十三率九十六得六十五率四不足法于上加一分母十六書原數于下得三次十六分九率之一少四次十六分十一率之四多五次十六分十三率之六少六次十六分十五率之四除左得數得三次十六分九率之一二得數爲同母相等{\small 下俱仿此}}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{22.87mm}>{\raggedleft\arraybackslash}p{30.22mm}>{\raggedleft\arraybackslash}p{34.55mm}>{\raggedleft\arraybackslash}p{38.89mm}>{\centering\arraybackslash}p{3.61mm}>{\raggedleft\arraybackslash}p{22.87mm}}{\toprule \TabHead{一六 一六 一六 又九率} & \TabHead{一六 一六 一六 一六 又十一率} & \TabHead{一六 一六 一六 一六 一六 又十三率} & \TabHead{一六 一六 一六 一六 一六 一六 又十五率} & \TabHead{=} & \TabHead{一六 一六 一六 第九率}\\[2pt]\midrule
一 & 四少 & 六多 & 四少 & = & 一\\
\bottomrule}{}\hss}
\Or{\AtKey{oP048}}{\hyperlink{eP048}{\color{Ochre}48}}{次另書九率同母相等數于上三率相等數于下依前法乘除得四次十六分十一率之一少五次十六分十三率之五多六次十六分十五率之十與四次十六分十一率之一二得數爲同母相等次另書十一率同母相等數于上三率相等數于下乘除得五次十六分十三率之一少六次十六分十五率之六與五次十六分十三率之一二得數爲同母相等次另書十三率同母相等數于上三率相等數于下乘除得六次十六分十五率之一同數{\small 右不用後率數故同}相等}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第十葉前]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\centering\arraybackslash}p{7.76mm}>{\centering\arraybackslash}p{7.76mm}>{\centering\arraybackslash}p{7.86mm}>{\centering\arraybackslash}p{7.96mm}>{\centering\arraybackslash}p{8.06mm}>{\centering\arraybackslash}p{10.48mm}>{\centering\arraybackslash}p{10.59mm}>{\centering\arraybackslash}p{11.79mm}>{\centering\arraybackslash}p{2.97mm}>{\centering\arraybackslash}p{7.76mm}>{\centering\arraybackslash}p{7.76mm}>{\centering\arraybackslash}p{7.86mm}>{\centering\arraybackslash}p{7.96mm}>{\centering\arraybackslash}p{8.06mm}>{\centering\arraybackslash}p{10.48mm}>{\centering\arraybackslash}p{10.59mm}>{\centering\arraybackslash}p{10.69mm}}{\toprule \TabHead{第一率} & \TabHead{又三率} & \TabHead{一六 又五率} & \TabHead{一六 一六 又七率} & \TabHead{一六 一六 一六 又九率} & \TabHead{一六 一六 一六 一六 又十一率} & \TabHead{一六 一六 一六 一六 一六 又十三率} & \TabHead{一六 一六 一六 一六 一六 一六 又十五率} & \TabHead{=} & \TabHead{第一率} & \TabHead{第三率} & \TabHead{一六 第五率} & \TabHead{一六 一六 第七率} & \TabHead{一六 一六 一六 第九率} & \TabHead{一六 一六 一六 一六 第十一率} & \TabHead{一六 一六 一六 一六 一六 第十三率} & \TabHead{一六 一六 一六 一六 一六 一六 第十五率}\\[2pt]\midrule
〇 & 〇 & 〇 & 〇 & 一 & 四少 & 六多 & 四少 &  & 〇 & 〇 & 〇 & 〇 & 一 &  &  & \\
〇 & 一 & 一少 &  &  &  &  &  &  & 〇 & 一 &  &  &  &  &  & \\
\midrule
〇 & 〇 & 〇 & 〇 & 〇 & 一六 & 六四少 & 九六多 &  &  &  &  &  &  &  &  & \\
 &  & 〇 & 〇 & 〇 & 〇 & 一六少 & 六四多 &  &  &  &  &  &  &  &  & \\
\midrule
〇 & 〇 & 〇 & 〇 & 〇 & 一六 & 八〇少 & 一六〇多 &  & 〇 & 〇 & 〇 & 〇 & 〇 & 一六 &  & \\
\midrule
 &  &  &  &  & 一 & 五少 & 一〇多 & = &  &  &  &  &  & 一 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
〇 & 〇 & 〇 & 〇 & 〇 & 一 & 五少 & 一〇多 &  & 〇 & 〇 & 〇 & 〇 & 〇 & 一 &  & \\
〇 & 一 & 一少 &  &  &  &  &  &  & 〇 & 一 &  &  &  &  &  & \\
\midrule
〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 一六 & 八〇少 &  &  &  &  &  &  &  &  & \\
 &  & 〇 & 〇 & 〇 & 〇 & 〇 & 一六少 &  &  &  &  &  &  &  &  & \\
\midrule
〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 一六 & 九六少 &  & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 一六 & \\
\midrule
 &  &  &  &  &  & 一 & 六少 & = &  &  &  &  &  &  & 一 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 一 & 六少 &  & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 一 & \\
〇 & 一 & 一少 &  &  &  &  &  &  & 〇 & 一 &  &  &  &  &  & \\
\midrule
〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 一六 &  & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 一六\\
\midrule
 &  &  &  &  &  &  & 一 & = &  &  &  &  &  &  &  & 一\\
\bottomrule}{}\hss}
\Or{}{}{旣得各率相等數乃置三率相等數于上依右所少數取左右相等數累加之多少異號者以減爲加多數大從多號少數大從少號加五率一分相等數得右一三率少七率二分{\small 分母俱如前}多九率一分與左一三率多五率一分等次加七率二分相等數得右一三率少九率五分多十一率六分少十三率二分與左一三率多五率一分七率二分等次加九率五分相等數得右一三率少十一率十四分多十三率二十八分少十五率二十分與左一三率多五率一分七率二分九率五分等}
\Or{\AtKey{oP049}}{\hyperlink{eP049}{\color{Ochre}49}}{次加十一率十四分相等數得右一三率少十三率四十二分多十五率一百二十分與左一三率多五率一分七率二分九率五分十一率十四分等次加十三率四十二分相等數得右一三率少十五率一百三十二分與左一三率多五率一分七率二分九率五分十一率十四分十三率四十二分等次加十五率一百三十二分相等數得右一三率與左一三率多五率一分七率二分九率五分十一率十四分十三率四十二分十五率一百三十二分等}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第十葉後]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\centering\arraybackslash}p{7.76mm}>{\centering\arraybackslash}p{8.05mm}>{\centering\arraybackslash}p{8.34mm}>{\centering\arraybackslash}p{8.63mm}>{\centering\arraybackslash}p{11.24mm}>{\centering\arraybackslash}p{11.53mm}>{\centering\arraybackslash}p{12.89mm}>{\centering\arraybackslash}p{2.97mm}>{\centering\arraybackslash}p{7.76mm}>{\centering\arraybackslash}p{8.05mm}>{\centering\arraybackslash}p{8.34mm}>{\centering\arraybackslash}p{8.63mm}>{\centering\arraybackslash}p{11.24mm}>{\centering\arraybackslash}p{20.27mm}>{\centering\arraybackslash}p{12.89mm}}{\toprule \TabHead{又三率} & \TabHead{一六 又五率} & \TabHead{一六 一六 又七率} & \TabHead{一六 一六 一六 又九率} & \TabHead{一六 一六 一六 一六 又十一率} & \TabHead{一六 一六 一六 一六 一六 又十三率} & \TabHead{一六 一六 一六 一六 一六 一六 又十五率} & \TabHead{=} & \TabHead{第三率} & \TabHead{一六 第五率} & \TabHead{一六 一六 第七率} & \TabHead{一六 一六 一六 第九率} & \TabHead{一六 一六 一六 一六 第十一率} & \TabHead{一六 一六 一六 一六 一六 第十三率} & \TabHead{一六 一六 一六 一六 一六 一六 第十五率}\\[2pt]\midrule
一 & 一少 & 〇 & 〇 & 〇 & 〇 & 〇 & = & 一 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇\\
 & 一 & 二少 & 一多 &  &  &  &  &  & 一 &  &  &  &  & \\
\midrule
一 & 〇 & 二少 & 一多 & 〇 & 〇 & 〇 & = & 一 & 一多 & 〇 & 〇 & 〇 & 〇 & 〇\\
 &  & 二 & 六少 & 六多 & 二少 &  &  &  &  & 二 &  &  &  & \\
\midrule
一 & 〇 & 〇 & 五少 & 六多 & 二少 & 〇 & = & 一 & 一多 & 二多 & 〇 & 〇 & 〇 & 〇\\
 &  &  & 五 & 二〇少 & 三〇多 & 二〇少 &  &  &  &  & 五 &  &  & \\
\midrule
一 & 〇 & 〇 & 〇 & 一四少 & 二八多 & 二〇少 & = & 一 & 一多 & 二多 & 五多 & 〇 & 〇 & 〇\\
 &  &  &  & 一四 & 七〇少 & 一四〇多 &  &  &  &  &  & 一四 &  & \\
\midrule
一 & 〇 & 〇 & 〇 & 〇 & 四二少 & 一二〇多 & = & 一 & 一多 & 二多 & 五多 & 一四多 & 〇 & 〇\\
 &  &  &  &  & 四二 & 二五二少 &  &  &  &  &  &  & 四二 & \\
\midrule
一 & 〇 & 〇 & 〇 & 〇 & 〇 & 一三二少 & = & 一 & 一多 & 二多 & 五多 & 一四多 & 四二少 [四二多] & 〇\\
 &  &  &  &  &  & 一三二 &  &  &  &  &  &  &  & 一三二\\
\midrule
一 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & = & 一 & 一多 & 二多 & 五多 & 一四多 & 四二多 & 一三二多\\
\bottomrule}{}\hss}
\Or{}{}{左得數卽第三率{\small 丙壬}求又三率{\small 丙寅寅卯卯壬併}之共率數也四歸之{\small 於各率上加一分母四代之}得四分三率及各率分數之一{\small 丙寅}又爲三率{\small 戊己}以二率{\small 乙丙}乘之一率{\small 甲乙}除之{\small 降一位代除}得四分四率之一及六八等各率分數{\small 分母分子皆同惟各降率數一位}爲倍一分弧通弦{\small 乙丙丁丙併}與全弧通弦{\small 乙丁}之較{\small 庚辛}}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第十二葉前]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\centering\arraybackslash}p{7.76mm}>{\centering\arraybackslash}p{7.76mm}>{\centering\arraybackslash}p{7.84mm}>{\centering\arraybackslash}p{7.84mm}>{\centering\arraybackslash}p{7.99mm}>{\centering\arraybackslash}p{7.99mm}>{\centering\arraybackslash}p{8.13mm}>{\centering\arraybackslash}p{8.13mm}>{\centering\arraybackslash}p{8.28mm}>{\centering\arraybackslash}p{8.28mm}>{\centering\arraybackslash}p{10.74mm}>{\centering\arraybackslash}p{10.74mm}>{\centering\arraybackslash}p{10.89mm}>{\centering\arraybackslash}p{10.89mm}>{\centering\arraybackslash}p{12.13mm}>{\centering\arraybackslash}p{12.13mm}}{\toprule \TabHead{第一率} & \TabHead{第二率} & \TabHead{四 第三率} & \TabHead{四 第四率} & \TabHead{四 一六 第五率} & \TabHead{四 一六 第六率} & \TabHead{四 一六 一六 第七率} & \TabHead{四 一六 一六 第八率} & \TabHead{四 一六 一六 一六 第九率} & \TabHead{四 一六 一六 一六 第十率} & \TabHead{四 一六 一六 一六 一六 第十一率} & \TabHead{四 一六 一六 一六 一六 第十二率} & \TabHead{四 一六 一六 一六 一六 一六 第十三率} & \TabHead{四 一六 一六 一六 一六 一六 第十四率} & \TabHead{四 一六 一六 一六 一六 一六 一六 第十五率} & \TabHead{四 一六 一六 一六 一六 一六 一六 第十六率}\\[2pt]\midrule
〇 & 〇 & 一 & 〇 & 一多 & 〇 & 二多 & 〇 & 五多 & 〇 & 一四多 & 〇 & 四二多 & 〇 & 一三二多 & \\
〇 & 一 &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
〇 & 〇 & 〇 & 一 & 〇 & 一多 & 〇 & 二多 & 〇 & 五多 & 〇 & 一四多 & 〇 & 四二多 & 〇 & 一三二多\\
\bottomrule}{}\hss}
\Or{}{}{乃置一分弧通弦一二率二因之得二二率{\small 乙庚丁辛併}減去四分四率之一及各率分數{\small 庚辛　本位無數遇下數則以加爲減多變爲少}得二二率少四分四率之一四分又十六分六率之一四分又二次十六分八率之二四分又三次十六分十率之五四分又四次十六分十二率之十四四分又五次十六分十四率之四十二四分又六次十六分十六率之一百三十二卽一分弧通弦求二分全弧通弦之率數也}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第十二葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{9.87mm}>{\raggedleft\arraybackslash}p{11.21mm}>{\raggedleft\arraybackslash}p{13.61mm}>{\raggedleft\arraybackslash}p{16.00mm}>{\raggedleft\arraybackslash}p{18.39mm}>{\raggedleft\arraybackslash}p{23.81mm}>{\raggedleft\arraybackslash}p{26.20mm}>{\raggedleft\arraybackslash}p{29.51mm}}{\toprule \TabHead{第二率} & \TabHead{四 第四率} & \TabHead{四 一六 第六率} & \TabHead{四 一六 一六 第八率} & \TabHead{四 一六 一六 一六 第十率} & \TabHead{四 一六 一六 一六 一六 第十二率} & \TabHead{四 一六 一六 一六 一六 一六 第十四率} & \TabHead{四 一六 一六 一六 一六 一六 一六 第十六率}\\[2pt]\midrule
二 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇\\
減 & 一 & 一多 & 二多 & 五多 & 一四多 & 四二多 & 一三二多\\
\midrule
二 & 一少 & 一少 & 二少 & 五少 & 一四少 & 四二少 & 一三二少\\
\bottomrule}{}\hss}
\Or{\AtKey{oP050a}}{\hyperlink{eP050a}{\color{Ochre}50a}}{如有圜半徑及一分弧通弦之數求二分全弧通弦之數以圜半徑爲連比例第一率一分弧通弦爲連比例第二率求得連比例第四率及第六第八等各率數次按分數取而併之與倍一分弧通弦相減卽二分全弧通弦之數也}
\Or{\AtKey{oP050b}}{\hyperlink{eP050b}{\color{Ochre}50b}}{又法按前圖于乙丙壬形內自丙點至乙壬線與丙壬相等作丙申線其所截壬申爲連比例第四率又自丙點與乙壬線取直角作丙酉線壬酉與申酉等{\small 兩腰等兩分底必等}爲二分四率之一又自戌點與壬酉平行作戌亥線爲四分四率之一{\small 丙戌爲丙壬二分之一戌亥必爲壬酉二分之一爲壬申四分之一}先用乙丙庚丙庚辛連比例形取戌亥所當庚辛之數試自辛點與戌亥平行作辛乾線與辛戌及庚戌俱等{\small 戌丙乾角與丙乙戌角等亦卽與庚丙辛角等辛丙戌爲辛角則庚丙戌辛丙乾俱爲辛角三直角三角形一銳角俱等又兩兩同用一邊則餘邊角自無不等}又自辛與戌亥取直角作辛坎線與亥乾等則坎亥與辛乾等又戌艮與戌辛等{\small 壬乙戌角與丙丁戌角等丙丁與乙壬必平行戌艮與乙壬平行卽與丙丁平行戌辛艮形爲丁丙辛形內所截之同式兩等邊三角形故戌艮與戌辛等}戌辛艮與丙庚辛乙丙庚爲連比例三角形乃命丙庚爲連比例又三率二分之一與乙丙二率求得庚辛{\small 乙丙比丙庚同于丙庚比庚辛}與戌辛辛乾併等爲四分又四率之一折半得戌辛二分又四分又四率之一{\small 卽八分之一}與乙丙二率求得坎艮{\small 丁丙比戌辛同于戌辛比坎艮}爲四分又十六分又六率之一于戌辛辛乾併四分又四率之一內減去坎艮又四分又十六分又六率之一得四分又四率之一少四分又十六分又六率之一爲戌亥所當庚辛之數然後以此數轉求得庚辛之數爲庚辛所當戌亥之數卽所用之四率數也}
\Figure{67}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (32.17,27) arc[start angle=40,end angle=140,radius=42];
\draw[line width=0.45pt] (0,0) -- (32.17,27);
\draw[line width=0.45pt] (0,0) -- (-32.17,27);
\draw[line width=0.45pt] (0,0) -- (0,42);
\draw[line width=0.45pt] (32.17,27) -- (0,42);
\draw[line width=0.45pt] (0,42) -- (-32.17,27);
\draw[line width=0.45pt] (32.17,27) -- (-32.17,27);
\draw[line width=0.35pt] (32.17,27) -- (0,11.99);
\draw[line width=0.35pt] (0,42) -- (22.99,22.71);
\draw[line width=0.35pt] (0,42) -- (11.49,17.35);
\draw[line width=0.35pt] (0,42) -- (-3.33,27);
\draw[line width=0.35pt] (0,42) -- (3.33,27);
\draw[line width=0.35pt] (0,27) -- (5.75,29.68);
\draw[line width=0.35pt] (3.33,27) -- (6.34,28.4);
\draw[line width=0.35pt] (3.33,27) -- (2.73,28.27);
\draw[line width=.3pt,black!45] (2.73,27.4) circle[radius=4.6];
\draw[line width=0.45pt] (44,14) -- (63.96,14);
\draw[line width=0.45pt] (63.96,14) -- (70.96,14);
\draw[line width=0.45pt] (44,14) -- (39,14);
\draw[line width=0.45pt] (44,14) -- (78.48,30.08);
\draw[line width=0.45pt] (63.96,14) -- (82.04,22.43);
\draw[line width=0.45pt] (63.96,14) -- (60.39,21.64);
\draw[line width=0.45pt] (82.04,22.43) -- (74.86,37.84);
\draw[line width=0.45pt] (82.04,22.43) -- (84.58,17);
\draw[line width=0.45pt] (63.96,14) -- (57.68,42.31);
\draw[line width=0.45pt] (44,14) -- (44,42);
\draw[line width=0.45pt] (44,14) -- (44,8);
\node[inner sep=0pt] at (0,-2.9) {\FZ{甲}};
\node[inner sep=0pt] at (35.07,27) {\FZ{乙}};
\node[inner sep=0pt] at (0,44.9) {\FZ{丙}};
\node[inner sep=0pt] at (-35.07,27) {\FZ{丁}};
\node[inner sep=0pt] at (-2.73,11) {\FZ{壬}};
\node[inner sep=0pt] at (24.44,20.2) {\FZ{申}};
\node[inner sep=0pt] at (12.48,14.63) {\FZ{酉}};
\node[inner sep=0pt] at (-4.99,24.62) {\FZ{庚}};
\node[inner sep=0pt] at (-2.05,24.95) {\FZ{戌}};
\node[inner sep=0pt] at (41.88,11.88) {\FZ{戌}};
\node[inner sep=0pt] at (65.46,11.4) {\FZ{辛}};
\node[inner sep=0pt] at (79.88,32.5) {\FZ{亥}};
\node[inner sep=0pt] at (84.86,21.41) {\FZ{乾}};
\node[inner sep=0pt] at (59.08,24.12) {\FZ{坎}};
\node[inner sep=0pt] at (62.57,25.19) {\FZ{艮}};
\end{tikzpicture}}{\SA{[卷三，第十三葉後]}}
\PrWith{\SAset}{\AtKey{oP051}}{\hyperlink{eP051}{\color{Ochre}51}}{法借一根爲半徑{\small 甲乙}爲連比例第一率又借一根爲一分弧通弦{\small 乙丙}爲第二率二率自乘一率除之得一根丙壬爲第三率二歸之得二分三率之一{\small 丙戌}二分三率之一自乘二率除之得四分四率之一{\small 戌亥}}{48.61mm}{\TabPiece{48.61mm}{[卷三，第十四葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{13.74mm}>{\raggedleft\arraybackslash}p{15.24mm}>{\raggedleft\arraybackslash}p{15.24mm}}{\toprule \TabHead{第一率} &  & \\[2pt]\midrule
一(甲乙) &  & \\
 &  & \\
第一率 & 第二率 & 第三率\\
〇 & 一 & \\
〇 & 一 & \\
\midrule
〇 & 〇 & 一\\
 &  & \\
第二率 &  & \\
一(乙丙) &  & \\
 &  & \\
第二率 & 二 第三率 & 四 第四率\\
〇 & 一 & \\
〇 & 一 & \\
\midrule
〇 & 〇 & 一\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{又另借二分根之一爲二分又三率之一{\small 丙庚}自乘以二率除之得四分又四率之一{\small 庚辛}二歸之得二分又四分{\small 卽八分}又四率之一{\small 戌辛}二分又四分又四率之一自乘二率除之得四分又十六分又六率之一{\small 坎艮}置四分又四率之一{\small 庚辛與戌辛辛乾併等亦卽與戌艮亥坎併等}減去四分又十六分又六率之一{\small 坎艮}得四分又四率之一少四分又十六分又六率之一{\small 戌辛}與四分第四率之一{\small 戌辛}爲四率相等數}{79.58mm}{\TabPiece{79.58mm}{[卷三，第十五葉前]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedleft\arraybackslash}p{17.99mm}>{\raggedleft\arraybackslash}p{21.08mm}>{\raggedleft\arraybackslash}p{21.08mm}>{\raggedleft\arraybackslash}p{14.03mm}}{\toprule \TabHead{第二率} & \TabHead{二 又三率} & \TabHead{四 又四率} & \\[2pt]\midrule
〇 & 一 &  & \\
〇 & 一 &  & \\
\midrule
〇 & 〇 & 一 & \\
 &  &  & \\
二 四 又四率 &  &  & \\
一 &  &  & \\
 &  &  & \\
第二率 & 二 四 又四率 & 四 一六 又六率 & \\
〇 & 一 &  & \\
〇 & 一 &  & \\
\midrule
〇 & 〇 & 一 & \\
 &  &  & \\
四 又四率 & 四 一六 又六率 & = & 四 第四率\\
一 & 〇 &  & \\
〇 & 一 &  & \\
\midrule
一 & 一少 & = & 一\\
\bottomrule}{}}
\Or{}{}{次求各率相等數右書四分又四率之一少四分又十六分又六率之一自乘二率除之{\small 降一位代之}得四分又十六分六率之一少二次十六分八率之二多三次十六分十率之一左書四分四率之一自乘二率除之得十六分六率之一二得數相等}
\TabRow{\TabPiece{164.00mm}{[卷三，第十五葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{10.32mm}>{\raggedleft\arraybackslash}p{14.18mm}>{\raggedleft\arraybackslash}p{21.07mm}>{\raggedleft\arraybackslash}p{24.09mm}>{\raggedleft\arraybackslash}p{30.98mm}>{\centering\arraybackslash}p{4.06mm}>{\raggedleft\arraybackslash}p{10.32mm}>{\raggedleft\arraybackslash}p{14.18mm}>{\raggedleft\arraybackslash}p{17.20mm}}{\toprule \TabHead{第二率} & \TabHead{四 又四率} & \TabHead{四 一六 又六率} & \TabHead{一六 一六 又八率} & \TabHead{一六 一六 一六 又十率} & \TabHead{=} & \TabHead{第二率} & \TabHead{四 第四率} & \TabHead{一六 第六率}\\[2pt]\midrule
〇 & 一 & 一少 &  &  &  &  &  & \\
〇 & 一 & 一少 &  &  &  &  &  & \\
\midrule
〇 & 〇 & 四 & 一少 &  &  & 〇 & 一 & \\
 &  & 〇 & 一少 & 一多 &  & 〇 & 一 & \\
\midrule
〇 & 〇 & 四 & 二少 & 一多 & = & 〇 & 〇 & 一\\
\bottomrule}{}\hss}
\Or{}{}{以右六率分子四爲法除右得數得四分又十六分六率之一少四分又二次十六分八率之二多四分又三次十六分十率之一除左得數得四分又十六分六率之一二得數爲同母相等{\small 右乘除俱與前同惟先加分母四故數少異耳下不復詳}}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{25.67mm}>{\raggedleft\arraybackslash}p{32.56mm}>{\raggedleft\arraybackslash}p{39.44mm}>{\centering\arraybackslash}p{8.66mm}>{\raggedleft\arraybackslash}p{48.87mm}}{\toprule \TabHead{四 一六 又六率} & \TabHead{四 一六 一六 又八率} & \TabHead{四 一六 一六 一六 又十率} & \TabHead{=} & \TabHead{四 一六 第四率 [四 一六 第六率]}\\[2pt]\midrule
一 & 二少 & 一多 & = & 一\\
\bottomrule}{}\hss}
\Or{\AtKey{oP052}}{\hyperlink{eP052}{\color{Ochre}52}}{次另書六率相等數于上四率相等數于下乘除得四分又二次十六分八率之一少四分又三次十六分十率之三多四分又四次十六分十二率之三少四分又五次十六分十四率之一與四分又二次十六分八率之一等}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第十六葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\centering\arraybackslash}p{9.87mm}>{\centering\arraybackslash}p{10.41mm}>{\centering\arraybackslash}p{11.38mm}>{\centering\arraybackslash}p{12.35mm}>{\centering\arraybackslash}p{14.22mm}>{\centering\arraybackslash}p{16.76mm}>{\centering\arraybackslash}p{17.73mm}>{\centering\arraybackslash}p{3.61mm}>{\centering\arraybackslash}p{9.87mm}>{\centering\arraybackslash}p{10.41mm}>{\centering\arraybackslash}p{11.38mm}>{\centering\arraybackslash}p{11.80mm}}{\toprule \TabHead{第二率} & \TabHead{四 又四率} & \TabHead{四 一六 又六率} & \TabHead{四 一六 一六 又八率} & \TabHead{四 一六 一六 一六 又十率} & \TabHead{一六 一六 一六 一六 又十二率} & \TabHead{一六 一六 一六 一六 一六 又十四率} & \TabHead{=} & \TabHead{第二率} & \TabHead{四 第四率} & \TabHead{四 一六 第六率} & \TabHead{一六 一六 第八率}\\[2pt]\midrule
〇 & 〇 & 一 & 二少 & 一多 &  &  &  & 〇 & 〇 & 一 & \\
〇 & 一 & 一少 &  &  &  &  &  & 〇 & 一 &  & \\
\midrule
〇 & 〇 & 〇 & 四 & 八少 & 一多 &  &  &  &  &  & \\
 &  & 〇 & 〇 & 四少 & 二多 & 一少 &  &  &  &  & \\
\midrule
〇 & 〇 & 〇 & 四 & 一二少 & 三多 & 一少 & = & 〇 & 〇 & 〇 & 一\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{22.67mm}>{\raggedleft\arraybackslash}p{27.67mm}>{\raggedleft\arraybackslash}p{35.69mm}>{\raggedleft\arraybackslash}p{40.69mm}>{\centering\arraybackslash}p{3.61mm}>{\raggedleft\arraybackslash}p{22.67mm}}{\toprule \TabHead{四 一六 一六 又八率} & \TabHead{四 一六 一六 一六 又十率} & \TabHead{四 一六 一六 一六 一六 又十二率} & \TabHead{四 一六 一六 一六 一六 一六 又十四率} & \TabHead{=} & \TabHead{四 一六 一六 第八率}\\[2pt]\midrule
一 & 三少 & 三多 & 一少 & = & 一\\
\bottomrule}{}\hss}
\Or{}{}{次另書八率相等數于上四率相等數于下乘除得四分又三次十六分十率之一少四分又四次十六分十二率之四多四分又五次十六分十四率之六少四分又六次十六分十六率之四與四分又三次十六分十率之一等}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第十六葉後]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\centering\arraybackslash}p{9.24mm}>{\centering\arraybackslash}p{9.39mm}>{\centering\arraybackslash}p{9.66mm}>{\centering\arraybackslash}p{9.93mm}>{\centering\arraybackslash}p{10.20mm}>{\centering\arraybackslash}p{13.29mm}>{\centering\arraybackslash}p{13.56mm}>{\centering\arraybackslash}p{13.68mm}>{\centering\arraybackslash}p{3.38mm}>{\centering\arraybackslash}p{9.24mm}>{\centering\arraybackslash}p{9.39mm}>{\centering\arraybackslash}p{9.66mm}>{\centering\arraybackslash}p{9.93mm}>{\centering\arraybackslash}p{10.05mm}}{\toprule \TabHead{第二率} & \TabHead{四 又四率} & \TabHead{四 一六 又六率} & \TabHead{四 一六 一六 又八率} & \TabHead{四 一六 一六 一六 又十率} & \TabHead{四 一六 一六 一六 一六 又十二率} & \TabHead{四 一六 一六 一六 一六 一六 又十四率} & \TabHead{一六 一六 一六 一六 一六 一六 又十六率} & \TabHead{=} & \TabHead{第二率} & \TabHead{四 第四率} & \TabHead{四 一六 第六率} & \TabHead{四 一六 一六 第八率} & \TabHead{一六 一六 一六 第十率}\\[2pt]\midrule
〇 & 〇 & 〇 & 一 & 三少 & 三多 & 一少 &  &  & 〇 & 〇 & 〇 & 一 & \\
〇 & 一 & 一少 &  &  &  &  &  &  & 〇 & 一 &  &  & \\
\midrule
〇 & 〇 & 〇 & 〇 & 四 & 一二少 & 一二多 & 一少 &  &  &  &  &  & \\
 &  & 〇 & 〇 & 〇 & 四少 & 一二多 & 三少 &  &  &  &  &  & \\
\midrule
〇 & 〇 & 〇 & 〇 & 四 & 一六少 & 二四多 & 四少 & = & 〇 & 〇 & 〇 & 〇 & 一\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{23.48mm}>{\raggedleft\arraybackslash}p{30.32mm}>{\raggedleft\arraybackslash}p{34.14mm}>{\raggedleft\arraybackslash}p{37.97mm}>{\centering\arraybackslash}p{3.61mm}>{\raggedleft\arraybackslash}p{23.48mm}}{\toprule \TabHead{四 一六 一六 一六 又十率} & \TabHead{四 一六 一六 一六 一六 又十二率} & \TabHead{四 一六 一六 一六 一六 一六 又十四率} & \TabHead{四 一六 一六 一六 一六 一六 一六 又十六率} & \TabHead{=} & \TabHead{四 一六 一六 一六 第十率}\\[2pt]\midrule
一 & 四少 & 六多 & 四少 & = & 一\\
\bottomrule}{}\hss}
\Or{}{}{次另書十率相等數于上四率相等數于下乘除得十二率一分{\small 分母如前}少十四率五分多十六率十分與十二率一分等次另書十二率相等數于上四率相等數于下乘除得十四率一分少十六率六分與十四率一分等次另書十四率相等數于上四率相等數于下乘除得十六率一分與十六率一分等}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第十七葉前]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\centering\arraybackslash}p{7.76mm}>{\centering\arraybackslash}p{7.82mm}>{\centering\arraybackslash}p{7.93mm}>{\centering\arraybackslash}p{8.03mm}>{\centering\arraybackslash}p{8.14mm}>{\centering\arraybackslash}p{10.57mm}>{\centering\arraybackslash}p{10.68mm}>{\centering\arraybackslash}p{10.78mm}>{\centering\arraybackslash}p{2.97mm}>{\centering\arraybackslash}p{7.76mm}>{\centering\arraybackslash}p{7.82mm}>{\centering\arraybackslash}p{7.93mm}>{\centering\arraybackslash}p{8.03mm}>{\centering\arraybackslash}p{8.14mm}>{\centering\arraybackslash}p{10.57mm}>{\centering\arraybackslash}p{10.68mm}>{\centering\arraybackslash}p{10.78mm}}{\toprule \TabHead{第二率} & \TabHead{四 又四率} & \TabHead{四 一六 又六率} & \TabHead{四 一六 一六 又八率} & \TabHead{四 一六 一六 一六 又十率} & \TabHead{四 一六 一六 一六 一六 又十二率} & \TabHead{四 一六 一六 一六 一六 一六 又十四率} & \TabHead{四 一六 一六 一六 一六 一六 一六 又十六率} & \TabHead{=} & \TabHead{第二率} & \TabHead{四 第四率} & \TabHead{四 一六 第六率} & \TabHead{四 一六 一六 第八率} & \TabHead{四 一六 一六 一六 第十率} & \TabHead{四 一六 一六 一六 一六 第十二率} & \TabHead{四 一六 一六 一六 一六 一六 第十四率} & \TabHead{四 一六 一六 一六 一六 一六 一六 第十六率}\\[2pt]\midrule
〇 & 〇 & 〇 & 〇 & 一 & 四少 & 六多 & 四少 &  & 〇 & 〇 & 〇 & 〇 & 一 &  &  & \\
〇 & 一 & 一少 &  &  &  &  &  &  & 〇 & 一 &  &  &  &  &  & \\
\midrule
〇 & 〇 & 〇 & 〇 & 〇 & 四 & 一六少 & 二四多 &  &  &  &  &  &  &  &  & \\
 &  & 〇 & 〇 & 〇 & 〇 & 四少 & 一六多 &  &  &  &  &  &  &  &  & \\
\midrule
〇 & 〇 & 〇 & 〇 & 〇 & 四 & 二〇少 & 四〇多 &  & 〇 & 〇 & 〇 & 〇 & 〇 & 四 &  & \\
\midrule
 &  &  &  &  & 一 & 五少 & 一〇多 & = &  &  &  &  &  & 一 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
〇 & 〇 & 〇 & 〇 & 〇 & 一 & 五少 & 一〇多 &  & 〇 & 〇 & 〇 & 〇 & 〇 & 一 &  & \\
〇 & 一 & 一少 &  &  &  &  &  &  & 〇 & 一 &  &  &  &  &  & \\
\midrule
〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 四 & 二〇少 &  &  &  &  &  &  &  &  & \\
 &  & 〇 & 〇 & 〇 & 〇 & 〇 & 四少 &  &  &  &  &  &  &  &  & \\
\midrule
〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 四 & 二四少 &  & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 四 & \\
\midrule
 &  &  &  &  &  & 一 & 六少 & = &  &  &  &  &  &  & 一 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 一 & 六少 &  & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 一 & \\
〇 & 一 & 一少 &  &  &  &  &  &  & 〇 & 一 &  &  &  &  &  & \\
\midrule
〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 四 &  & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 四\\
\midrule
 &  &  &  &  &  &  & 一 & = &  &  &  &  &  &  &  & 一\\
\bottomrule}{}\hss}
\Or{\AtKey{oP053a}}{\hyperlink{eP053a}{\color{Ochre}53a}}{旣得各率相等數乃置四率相等數于上依右所少數取左右相等數累加之{\small 俱如前法}得右四率一分與左四率一分多六率一分八率二分十率五分十二率十四分十四率四十二分十六率一百三十二分等}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第十七葉後]}{\TabType{\SAset}{8.0}{11.4}{7.3}{0.7mm}}{>{\centering\arraybackslash}p{8.55mm}>{\centering\arraybackslash}p{8.65mm}>{\centering\arraybackslash}p{8.75mm}>{\centering\arraybackslash}p{8.85mm}>{\centering\arraybackslash}p{11.52mm}>{\centering\arraybackslash}p{11.62mm}>{\centering\arraybackslash}p{12.68mm}>{\centering\arraybackslash}p{3.14mm}>{\centering\arraybackslash}p{8.55mm}>{\centering\arraybackslash}p{8.65mm}>{\centering\arraybackslash}p{8.75mm}>{\centering\arraybackslash}p{8.85mm}>{\centering\arraybackslash}p{11.52mm}>{\centering\arraybackslash}p{11.62mm}>{\centering\arraybackslash}p{12.68mm}}{\toprule \TabHead{四 又四率} & \TabHead{四 一六 又六率} & \TabHead{四 一六 一六 又八率} & \TabHead{四 一六 一六 一六 又十率} & \TabHead{四 一六 一六 一六 一六 又十二率} & \TabHead{四 一六 一六 一六 一六 一六 又十四率} & \TabHead{四 一六 一六 一六 一六 一六 一六 又十六率} & \TabHead{=} & \TabHead{四 第四率} & \TabHead{四 一六 第六率} & \TabHead{四 一六 一六 第八率} & \TabHead{四 一六 一六 一六 第十率} & \TabHead{四 一六 一六 一六 一六 第十二率} & \TabHead{四 一六 一六 一六 一六 一六 第十四率} & \TabHead{四 一六 一六 一六 一六 一六 一六 第十六率}\\[2pt]\midrule
一 & 一少 & 〇 & 〇 & 〇 & 〇 & 〇 & = & 一 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇\\
 & 一 & 二少 & 一多 &  &  &  &  &  & 一 &  &  &  &  & \\
\midrule
一 & 〇 & 二少 & 一多 & 〇 & 〇 & 〇 & = & 一 & 一多 & 〇 & 〇 & 〇 & 〇 & 〇\\
 &  & 二 & 六少 & 六多 & 二少 &  &  &  &  & 二 &  &  &  & \\
\midrule
一 & 〇 & 〇 & 五少 & 六多 & 二少 & 〇 & = & 一 & 一多 & 二多 & 〇 & 〇 & 〇 & 〇\\
 &  &  & 五 & 二〇少 & 三〇多 & 二〇少 &  &  &  &  & 五 &  &  & \\
\midrule
一 & 〇 & 〇 & 〇 & 一四少 & 二八多 & 二〇少 & = & 一 & 一多 & 二多 & 五多 & 〇 & 〇 & 〇\\
 &  &  &  & 一四 & 七〇少 & 一四〇多 &  &  &  &  &  & 一四 &  & \\
\midrule
一 & 〇 & 〇 & 〇 & 〇 & 四二少 & 一二〇多 & = & 一 & 一多 & 二多 & 五多 & 一四多 & 〇 & 〇\\
 &  &  &  &  & 四二 & 二五二少 &  &  &  &  &  &  & 四二 & \\
\midrule
一 & 〇 & 〇 & 〇 & 〇 & 〇 & 一三二少 & = & 一 & 一多 & 二多 & 五多 & 一四多 & 四二多 & 〇\\
 &  &  &  &  &  & 一三二 &  &  &  &  &  &  &  & 一三二\\
\midrule
一 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & = & 一 & 一多 & 二多 & 五多 & 一四多 & 四二多 & 一三二多\\
\bottomrule}{}\hss}
\Or{}{}{左得數卽四分第四率之一{\small 戌亥}求四分又四四率之一{\small 庚辛卽戌辛辛乾併}之共率數也倍二率減去{\small 式見上}四分四率之一及各率分數{\small 庚辛}得二二率少四分四率之一四分又十六分六率之一四分又二次十六分八率之二四分又三次十六分十率之五四分又四次十六分十二率之十四四分又五次十六分十四率之四十二四分又六次十六分十六率之一百三十二爲二分全弧通弦率數與前數悉合也}
\Or{\AtKey{oP053b}}{\hyperlink{eP053b}{\color{Ochre}53b}}{三法按前圖將乙丙線引長至震爲乙丙之倍自丁點與丙壬作平行相等線其末交于震丁角爲直角成乙丁震勾股形乙震倍二率爲弦丁震三率爲勾乙丁二分全弧通弦爲股將乙丁線依乙震之分引長至巽作震巽線成乙震巽兩等邊三角形丁巽爲股弦較求得丁巽股弦較之率與乙震倍二率相減卽得乙丁股之率數}
\Figure{97}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (41.45,27.96) arc[start angle=34,end angle=146,radius=50];
\draw[line width=0.45pt] (0,0) -- (41.45,27.96);
\draw[line width=0.45pt] (0,0) -- (-41.45,27.96);
\draw[line width=0.45pt] (0,0) -- (0,50);
\draw[line width=0.45pt] (41.45,27.96) -- (0,50);
\draw[line width=0.45pt] (0,50) -- (-41.45,27.96);
\draw[line width=0.45pt] (41.45,27.96) -- (-41.45,27.96);
\draw[line width=0.45pt] (41.45,27.96) -- (0,5.92);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,50) -- (-41.45,72.04);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-41.45,27.96) -- (-41.45,72.04);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-41.45,27.96) -- (-52.44,27.96);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-41.45,72.04) -- (-52.44,27.96);
\node[inner sep=0pt] at (0,-2.9) {\FZ{甲}};
\node[inner sep=0pt] at (44.35,27.96) {\FZ{乙}};
\node[inner sep=0pt] at (1.45,52.51) {\FZ{丙}};
\node[inner sep=0pt] at (-40.46,25.23) {\FZ{丁}};
\node[inner sep=0pt] at (-2.9,5.92) {\FZ{壬}};
\node[inner sep=0pt] at (-41.45,74.94) {\FZ{震}};
\node[inner sep=0pt] at (-55.34,27.96) {\FZ{巽}};
\end{tikzpicture}}{\SA{[卷三，第十八葉後]}}
\Or{\AtKey{oP054}}{\hyperlink{eP054}{\color{Ochre}54}}{求丁巽股弦較率數法如又圖{\small 建功案此圖卽前圖乙震弦自乘冪}乙震離坤爲弦方積{\small 圖取明顯不拘原度}兌角亢坤爲股方積乙兌角亢離震磬折積與股弦和較相乘之長方積等卽勾方積若以股弦和{\small 乙震兌角併}除勾方積卽得股弦較{\small 乙兌類}矣然股之數尚未知也惟弦爲倍連比例第二率勾爲連比例第三率可以相比而取股弦較之率數爰以勾二三率自乘爲實倍弦得四二率爲法除之得乙氐類四分四率之一比股弦較{\small 乙兌}小一氐兌夫四倍二率爲乙震震離之和以除乙角離震磬折積而得乙氐類是乙角離震磬折積與乙震房氐心震離尾長方積併等亦卽與乙箕離震磬折積震箕平方積併等而震箕平方積必與氐角尾箕磬折積等{\small 乙箕離震磬折積加震箕平方積與乙角離震磬折積等同減一乙箕離震磬折積則所餘之氐角尾箕磬折積震箕平方積必爲相等}次求氐兌之差以四分四率之一自乘得震箕方積與氐角尾箕磬折積等若以氐箕兌角二邊扣除之卽得氐兌類相差之數矣然兌角之數亦未知也惟震箕四率之方積與二率可以爲比乃以震箕方積爲實仍以四二率爲法除之得氐女類四分又十六分六率之一比股弦較{\small 乙兌}尚小一女兌夫四二率爲氐房心尾之和以除氐角尾箕磬折積而得氐女類是氐角尾箕磬折積與氐虛斗尾二長方積併等亦卽與女箕尾危心危虛箕二磬折積併等則心危虛箕磬折積必與女角牛危磬折積等{\small 氐危尾箕磬折積加心危虛箕磬折積與氐角尾箕磬折積等同減一氐危尾箕磬折積則所餘之心危虛箕女角牛危磬折積必爲相等}}
\Figure{99}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (74,74) -- (0,74) -- (0,0) -- (74,0) -- (74,74);
\draw[line width=0.4pt] (74,52.54) -- (0,52.54);
\draw[line width=0.4pt] (21.46,74) -- (21.46,0);
\draw[line width=0.4pt] (74,46.62) -- (0,46.62);
\draw[line width=0.4pt] (27.38,74) -- (27.38,0);
\draw[line width=0.4pt] (74,42.18) -- (0,42.18);
\draw[line width=0.4pt] (31.82,74) -- (31.82,0);
\draw[line width=0.4pt] (74,37.74) -- (36.26,37.74) -- (36.26,0);
\node[inner sep=0pt] at (76.05,76.05) {\FZ{乙}};
\node[inner sep=0pt] at (-2.05,76.05) {\FZ{震}};
\node[inner sep=0pt] at (-2.05,-2.05) {\FZ{離}};
\node[inner sep=0pt] at (76.05,-2.05) {\FZ{坤}};
\node[inner sep=0pt] at (21.46,76.9) {\FZ{心}};
\node[inner sep=0pt] at (27.38,76.9) {\FZ{斗}};
\node[inner sep=0pt] at (31.82,76.9) {\FZ{室}};
\node[inner sep=0pt] at (-2.9,52.54) {\FZ{房}};
\node[inner sep=0pt] at (-2.9,46.62) {\FZ{虛}};
\node[inner sep=0pt] at (-2.9,42.18) {\FZ{胃}};
\node[inner sep=0pt] at (76.9,52.54) {\FZ{氐}};
\node[inner sep=0pt] at (76.9,46.62) {\FZ{女}};
\node[inner sep=0pt] at (76.9,42.18) {\FZ{壁}};
\node[inner sep=0pt] at (76.9,37.74) {\FZ{兌}};
\node[inner sep=0pt] at (21.46,-2.9) {\FZ{尾}};
\node[inner sep=0pt] at (27.38,-2.9) {\FZ{牛}};
\node[inner sep=0pt] at (31.82,-2.9) {\FZ{奎}};
\node[inner sep=0pt] at (36.26,-2.9) {\FZ{亢}};
\node[inner sep=0pt] at (19.83,54.17) {\FZ{箕}};
\node[inner sep=0pt] at (25.75,48.25) {\FZ{危}};
\node[inner sep=0pt] at (30.19,43.81) {\FZ{婁}};
\node[inner sep=0pt] at (38.1,35.9) {\FZ{角}};
\end{tikzpicture}}{\SA{[卷三，第十九葉前]}}
\Or{\AtKey{oP055}}{\hyperlink{eP055}{\color{Ochre}55}}{而心危虛箕磬折面之廉長卽四分四率之一隅卽六率數乃倍四率數爲廉法以六率數爲隅法相加得廉隅共法以隅法乘之得心危虛箕磬折積與女角牛危磬折積等以四二率除之得女壁類四分又二次十六分八率之二多四分又三次十六分十率之一比股弦較{\small 乙兌}尚小一壁兌依前理推之則壁角奎婁磬折積必與斗婁胃危磬折積等依前法求得廉隅共積以四二率除之得女壁外之十率數必仍小于壁兌而室婁胃震方外附之磬折積又可以求壁兌之差焉是股弦較方所得之四率數猶初商也六率八率猶次商三商也用連比例率數推之故先求得初商而後用初商平方積以求次商得次商而後用次商廉隅積以求三商準此而遞推之則股弦較之率數密矣今詳著算式于後以與圖互發焉法置二率一根{\small 乙丙}倍之得二二率爲弦{\small 乙震}以三率一根{\small 丁震}爲勾勾自乘倍弦得四二率除之得四分四率之一{\small 四二率爲除法書四倍于二率上三率自乘降位代二率除率上書分母四代四除餘同前}爲股弦較初商{\small 心箕}}
\TabRow{\TabPiece{70.75mm}{[卷三，第二十一葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{22.74mm}}{\toprule \TabHead{二率}\\[2pt]\midrule
一(乙丙)\\
二\\
\midrule
二(乙震)\\
\\
三率\\
一(丁震)\\
\bottomrule}{}\hfil \TabPiece{86.25mm}{[卷三，第二十一葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{7.55mm}>{\raggedleft\arraybackslash}p{22.73mm}>{\raggedleft\arraybackslash}p{15.85mm}>{\raggedleft\arraybackslash}p{22.73mm}}{\toprule  & \TabHead{四倍 二率} & \TabHead{三率} & \TabHead{四分 四率}\\[2pt]\midrule
 & 〇 & 一 & \\
 & 〇 & 一 & \\
\midrule
初商 & 〇 & 〇 & 一\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{次以初商四分四率之一自乘四二率除之得四分又十六分六率之一{\small 四分之一自乘得十六分之一又四除之故得四分又十六分之一}爲股弦較次商{\small 斗心}}{59.21mm}{\TabPiece{59.21mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{7.55mm}>{\raggedleft\arraybackslash}p{13.73mm}>{\raggedleft\arraybackslash}p{13.73mm}>{\raggedleft\arraybackslash}p{17.60mm}}{\toprule  & \TabHead{四倍 二率} & \TabHead{四分 四率} & \TabHead{四 一六 六率}\\[2pt]\midrule
 & 〇 & 一 & \\
 & 〇 & 一 & \\
\midrule
次商 & 〇 & 〇 & 一\\
\bottomrule}{}}
\Or{}{}{次倍初商得四分四率之二爲廉法以四分又十六分六率之一爲隅法相加得四分四率之二多四分又十六分六率之一爲廉隅共法以隅法四分又十六分六率之一乘之{\small 得斗危虛箕磬折積}以四倍二率除之得四分又二次十六分八率之二{\small 四分與四分又十六分相乘得二次十六分又四除之故得四分又二次十六分}多四分又三次十六分十率之一{\small 四分又十六分自乘得三次十六分又四除之故得四分又三次十六分下仿此}爲三商數{\small 斗室}}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}>{\raggedleft\arraybackslash}p{21.90mm}>{\raggedleft\arraybackslash}p{18.87mm}>{\raggedleft\arraybackslash}p{25.76mm}>{\raggedleft\arraybackslash}p{32.64mm}>{\raggedleft\arraybackslash}p{39.53mm}}{\toprule  & \TabHead{四倍 二率} & \TabHead{四 四率} & \TabHead{四 一六 六率} & \TabHead{四 一六 一六 八率} & \TabHead{四 一六 一六 一六 十率}\\[2pt]\midrule
次商廉隅 & 〇 & 二 & 一多 &  & \\
 & 〇 & 〇 & 一 &  & \\
\midrule
三商 & 〇 & 〇 & 〇 & 二 & 一多\\
\bottomrule}{}\hss}
\Or{\AtKey{oP056}}{\hyperlink{eP056}{\color{Ochre}56}}{次倍初商次商共數爲廉法三商數爲隅法相併以隅法乘之四倍二率除之得四分又三次十六分十率之四多四分又四次十六分十二率之六四分又五次十六分十四率之六四分又六次十六分十六率之四爲四商數}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第二十二葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{14.30mm}>{\raggedleft\arraybackslash}p{9.43mm}>{\raggedleft\arraybackslash}p{8.29mm}>{\raggedleft\arraybackslash}p{11.32mm}>{\raggedleft\arraybackslash}p{13.90mm}>{\raggedleft\arraybackslash}p{16.48mm}>{\raggedleft\arraybackslash}p{21.65mm}>{\raggedleft\arraybackslash}p{24.23mm}>{\raggedleft\arraybackslash}p{26.81mm}}{\toprule  & \TabHead{四倍 二率} & \TabHead{四 四率} & \TabHead{四 一六 六率} & \TabHead{四 一六 一六 八率} & \TabHead{四 一六 一六 一六 十率} & \TabHead{四 一六 一六 一六 一六 十二率} & \TabHead{四 一六 一六 一六 一六 一六 十四率} & \TabHead{四 一六 一六 一六 一六 一六 一六 十六率}\\[2pt]\midrule
三商廉隅 & 〇 & 二 & 二多 & 二多 & 一多 &  &  & \\
 & 〇 & 〇 & 〇 & 二 & 一多 &  &  & \\
\midrule
 & 〇 & 〇 & 〇 & 〇 & 四 & 四多 & 四多 & 二多\\
 &  &  &  &  & 〇 & 二 & 二多 & 二多\\
\midrule
四商 & 〇 & 〇 & 〇 & 〇 & 四 & 六多 & 六多 & 四多\\
\bottomrule}{}\hss}
\Or{}{}{次倍前三商共數爲廉法四商數爲隅法相併{\small 此條廉隅共法至八率已足用書至十六率以備其數下同}以隅法乘之四倍二率除之得十二率八分{\small 分母俱同前}多十四率二十分十六率四十分爲五商數}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第二十二葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{9.14mm}>{\raggedleft\arraybackslash}p{8.13mm}>{\raggedleft\arraybackslash}p{10.90mm}>{\raggedleft\arraybackslash}p{13.20mm}>{\raggedleft\arraybackslash}p{15.50mm}>{\raggedleft\arraybackslash}p{20.35mm}>{\raggedleft\arraybackslash}p{23.35mm}>{\raggedleft\arraybackslash}p{34.91mm}}{\toprule  & \TabHead{四倍 二率} & \TabHead{四 四率} & \TabHead{四 一六 六率} & \TabHead{四 一六 一六 八率} & \TabHead{四 一六 一六 一六 十率} & \TabHead{四 一六 一六 一六 一六 十二率} & \TabHead{四 一六 一六 一六 一六 一六 十四率} & \TabHead{四 一六 一六 一六 一六 一六 一六 十六率}\\[2pt]\midrule
四商廉 & 〇 & 二 & 二多 & 四多 & 二多 &  &  & \\
四商隅 &  &  &  &  & 四 & 六多 & 六多 & 四多\\
\midrule
 & 〇 & 二 & 二多 & 四多 & 六多 & 六多 & 六多 & 四多\\
 &  &  &  &  & 四 & 六多 & 六多 & 四多\\
\midrule
 & 〇 & 〇 & 〇 & 〇 & 〇 & 八 & 八多 & 一六多\\
 &  &  &  &  &  & 〇 & 一二多 & 一六多 [一二多]\\
 &  &  &  &  &  &  & 〇 & 一六多 [一二多]\\
\midrule
五商 & 〇 & 〇 & 〇 & 〇 & 〇 & 八 & 二〇多 & 四〇多\\
\bottomrule}{}\hss}
\Or{}{}{次倍前四商共數爲廉法五商數爲隅法相併以隅法乘之四倍二率除之得十四率十六分多十六率五十六分爲六商數}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{9.40mm}>{\raggedleft\arraybackslash}p{8.28mm}>{\raggedleft\arraybackslash}p{11.27mm}>{\raggedleft\arraybackslash}p{13.83mm}>{\raggedleft\arraybackslash}p{18.50mm}>{\raggedleft\arraybackslash}p{22.18mm}>{\raggedleft\arraybackslash}p{24.73mm}>{\raggedleft\arraybackslash}p{27.28mm}}{\toprule  & \TabHead{四倍 二率} & \TabHead{四 四率} & \TabHead{四 一六 六率} & \TabHead{四 一六 一六 八率} & \TabHead{四 一六 一六 一六 十率} & \TabHead{四 一六 一六 一六 一六 十二率} & \TabHead{四 一六 一六 一六 一六 一六 十四率} & \TabHead{四 一六 一六 一六 一六 一六 一六 十六率}\\[2pt]\midrule
五商廉 & 〇 & 二 & 二多 & 四多 & 一〇多 & 一二多 & 一二多 & 八多\\
五商隅 &  &  &  &  &  & 八 & 二〇多 & 四〇多\\
\midrule
 & 〇 & 二 & 二多 & 四多 & 一〇多 & 二〇多 & 三二多 & 四八多\\
 &  &  &  &  &  & 八 & 二〇多 & 四〇多\\
\midrule
 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 一六 & 一六多\\
 &  &  &  &  &  &  & 〇 & 四〇多\\
\midrule
六商 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 一六 & 五六多\\
\bottomrule}{}\hss}
\Or{}{}{次倍前五商共數爲廉法以六商數爲隅法相併以隅法乘之四倍二率除之得十六率三十二分爲七商數}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第二十三葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{7.55mm}>{\raggedleft\arraybackslash}p{9.45mm}>{\raggedleft\arraybackslash}p{8.31mm}>{\raggedleft\arraybackslash}p{11.35mm}>{\raggedleft\arraybackslash}p{13.95mm}>{\raggedleft\arraybackslash}p{18.66mm}>{\raggedleft\arraybackslash}p{22.41mm}>{\raggedleft\arraybackslash}p{25.01mm}>{\raggedleft\arraybackslash}p{29.71mm}}{\toprule  & \TabHead{四倍 二率} & \TabHead{四 四率} & \TabHead{四 一六 六率} & \TabHead{四 一六 一六 八率} & \TabHead{四 一六 一六 一六 十率} & \TabHead{四 一六 一六 一六 一六 十二率} & \TabHead{四 一六 一六 一六 一六 一六 十四率} & \TabHead{四 一六 一六 一六 一六 一六 一六 十六率}\\[2pt]\midrule
 & 〇 & 二 & 二多 & 四多 & 一〇多 & 二八多 & 五二多 & 八八多\\
 &  &  &  &  &  &  & 一六 & 五六多\\
\midrule
 & 〇 & 二 & 二多 & 四多 & 一〇多 & 二八多 & 六八多 & 一四四多\\
 &  &  &  &  &  &  & 一六 & 五六多\\
\midrule
七商 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 三二\\
\bottomrule}{}\hss}
\Or{}{}{併諸商數得四率一分多六率一分八率二分十率五分十二率十四分十四率四十二分十六率一百三十二分爲股弦較率數}
\Or{\AtKey{oP057a}}{\hyperlink{eP057a}{\color{Ochre}57a}}{置弦數二二率減去股弦較率數得股率數爲二分全弧通弦之率數亦與前同也}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{7.55mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{8.83mm}>{\raggedleft\arraybackslash}p{11.61mm}>{\raggedleft\arraybackslash}p{14.40mm}>{\raggedleft\arraybackslash}p{17.19mm}>{\raggedleft\arraybackslash}p{23.20mm}>{\raggedleft\arraybackslash}p{25.99mm}>{\raggedleft\arraybackslash}p{30.79mm}}{\toprule  & \TabHead{二率} & \TabHead{四 四率} & \TabHead{四 一六 六率} & \TabHead{四 一六 一六 八率} & \TabHead{四 一六 一六 一六 十率} & \TabHead{四 一六 一六 一六 一六 十二率} & \TabHead{四 一六 一六 一六 一六 一六 十四率} & \TabHead{四 一六 一六 一六 一六 一六 一六 十六率}\\[2pt]\midrule
初商 &  & 一 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇\\
次商 &  &  & 一 & 〇 & 〇 & 〇 & 〇 & 〇\\
三商 &  &  &  & 二 & 一多 & 〇 & 〇 & 〇\\
四商 &  &  &  &  & 四 & 六多 & 六多 & 四多\\
五商 &  &  &  &  &  & 八 & 二〇多 & 四〇多\\
六商 &  &  &  &  &  &  & 一六 & 五六多\\
七商 &  &  &  &  &  &  &  & 三二\\
\midrule
 &  & 一 & 一多 & 二多 & 五多 & 一四多 & 四二多 & 一三二多\\
 & 二 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇\\
 &  & 一 & 一多 & 二多 & 五多 & 一四多 & 四二多 & 一三二多\\
\midrule
 & 二 & 一少 & 一少 & 二少 & 五少 & 一四少 & 四二少 & 一三二少\\
\bottomrule}{}\hss}
\Or{}{}{設有本弧之通弦率數求二倍弧之通弦率數法同前本弧之通弦加一分弧之通弦二倍弧之通弦如二分全弧之通弦後仿此}
\Or{\AtKey{oP057b}}{\hyperlink{eP057b}{\color{Ochre}57b}}{設圜周一弧三分之命圜半徑爲連比例第一率一分弧通弦爲連比例第二率二分弧通弦率數如前題所得求全弧通弦率數幾何}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙類爲半徑乙丙丁戊爲圜周一弧乙戊爲全弧通弦乙丙類弧爲三分弧之一乙丙類直線爲三分弧之一之通弦乙丙丁或丙丁戊二弧爲三分弧之二乙丁或丙戊爲三分弧之二之通弦己庚或辛壬爲二倍三分弧之一之通弦{\small 乙丙丙丁類}與三分弧之二之通弦{\small 乙丁類}之較試自乙戊二點取乙丁或戊丙之分截乙戊全弧通弦于癸于子自丙丁二點至癸子二點作丁癸丙子二線又與丁癸丙子相等作丁丑丙寅二線成乙丁癸丁癸丑戊丙子丙子寅二相等連比例三角形與乙丙庚丙庚己類{\small 丁丙己丙丁壬戊丁辛三形皆與之等}之連比例三角形爲同式形{\small 二乙角所對之丙丁丁戊二弧二戊角所對之乙丙丙丁二弧皆爲三分弧之一則角必等故爲同式餘已見前}甲乙類半徑爲連比例第一率乙丙類三分弧之一之通弦爲連比例第二率則丙庚類爲第三率己庚類爲第四率以乙丙與己庚之比同于乙丁或戊丙與癸丑或子寅併之比而得癸丑子寅併然後倍乙丁或丙戊得乙戊多一癸子減去癸丑子寅併尙多一寅丑與丙丁等{\small 丙丁癸寅丙丁丑子二形之四邊俱兩兩平行故必等}再減一丙丁得乙戊卽全弧通弦}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (53.53,59.45) arc[start angle=48,end angle=132,radius=80];
\draw[line width=0.45pt] (0,0) -- (53.53,59.45);
\draw[line width=0.45pt] (0,0) -- (19.35,77.62);
\draw[line width=0.45pt] (0,0) -- (-19.35,77.62);
\draw[line width=0.45pt] (0,0) -- (-53.53,59.45);
\draw[line width=0.45pt] (53.53,59.45) -- (19.35,77.62);
\draw[line width=0.45pt] (19.35,77.62) -- (-19.35,77.62);
\draw[line width=0.45pt] (-19.35,77.62) -- (-53.53,59.45);
\draw[line width=0.45pt] (53.53,59.45) -- (-53.53,59.45);
\draw[line width=0.45pt] (53.53,59.45) -- (-19.35,77.62);
\draw[line width=0.45pt] (19.35,77.62) -- (-53.53,59.45);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-19.35,77.62) -- (-21.59,59.45);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-19.35,77.62) -- (-17.12,59.45);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (19.35,77.62) -- (21.59,59.45);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (19.35,77.62) -- (17.12,59.45);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (19.35,77.62) -- (15.97,68.82);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (19.35,77.62) -- (18.2,68.26);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-19.35,77.62) -- (-18.2,68.26);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-19.35,77.62) -- (-15.97,68.82);
\node[inner sep=0pt] at (0,-2.9) {\FZ{甲}};
\node[inner sep=0pt] at (56.43,59.45) {\FZ{乙}};
\node[inner sep=0pt] at (20.35,80.35) {\FZ{丙}};
\node[inner sep=0pt] at (-20.35,80.35) {\FZ{丁}};
\node[inner sep=0pt] at (-56.43,59.45) {\FZ{戊}};
\node[inner sep=0pt] at (21.49,69.46) {\FZ{己}};
\node[inner sep=0pt] at (13.68,67.21) {\FZ{庚}};
\node[inner sep=0pt] at (-13.68,67.21) {\FZ{辛}};
\node[inner sep=0pt] at (-21.49,69.46) {\FZ{壬}};
\node[inner sep=0pt] at (-22.58,56.73) {\FZ{癸}};
\node[inner sep=0pt] at (-18.72,56.68) {\FZ{丑}};
\node[inner sep=0pt] at (18.72,56.68) {\FZ{寅}};
\node[inner sep=0pt] at (22.58,56.73) {\FZ{子}};
\end{tikzpicture}}{\SA{[卷三，第二十四葉前]}}{102}
\Or{\AtKey{oP058}}{\hyperlink{eP058}{\color{Ochre}58}}{求率數法借一根爲三分弧之一之通弦{\small 乙丙類}爲第二率倍之得二二率減去三分弧之二之通弦{\small 乙丁類}率數{\small 前題所得}得四率一分{\small 分母數俱同前}多六率一分八率二分十率五分十二率十四分十四率四十二分十六率一百三十二分爲倍一分弧通弦率數與二分全弧通弦率數之較{\small 庚己類}乃以所得率數較與二分全弧通弦率數相乘以二率除之{\small 以下條逐位數乘上條乘訖併之多少異號者相減少數大從少號餘同前}得四率二分少六率二分八率四分十率十分十二率二十八分十四率八十四分十六率二百六十四分爲應減四率數}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第二十五葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{8.98mm}>{\raggedleft\arraybackslash}p{12.10mm}>{\raggedleft\arraybackslash}p{15.22mm}>{\raggedleft\arraybackslash}p{20.19mm}>{\raggedleft\arraybackslash}p{24.68mm}>{\raggedleft\arraybackslash}p{27.80mm}>{\raggedleft\arraybackslash}p{32.77mm}}{\toprule \TabHead{二率} & \TabHead{四 四率} & \TabHead{四 一六 六率} & \TabHead{四 一六 一六 八率} & \TabHead{四 一六 一六 一六 十率} & \TabHead{四 一六 一六 一六 一六 十二率} & \TabHead{四 一六 一六 一六 一六 一六 十四率} & \TabHead{四 一六 一六 一六 一六 一六 一六 十六率}\\[2pt]\midrule
二 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇\\
二 & 一少 & 一少 & 二少 & 五少 & 一四少 & 四二少 & 一三二少\\
\midrule
〇 & 一多 & 一多 & 二多 & 五多 & 一四多 & 四二多 & 一三二多\\
二 & 一少 & 一少 & 二少 & 五少 & 一四少 & 四二少 & 一三二少\\
 & 一 & 一多 & 二多 & 五多 & 一四多 & 四二多 & 一三二多\\
\midrule
 & 二 & 四少 & 四少 & 八少 & 二〇少 & 五六少 & 一六八少\\
 &  & 二多 & 四少 & 四少 & 八少 & 二〇少 & 五六少\\
 &  &  & 四多 & 八少 & 八少 & 一六少 & 四〇少\\
 &  &  &  & 一〇多 & 二〇少 & 二〇少 & 四〇少\\
 &  &  &  &  & 二八多 & 五六少 & 五六少\\
 &  &  &  &  &  & 八四多 & 一六八少\\
 &  &  &  &  &  &  & 二六四多\\
\midrule
 & 二 & 二少 & 四少 & 一〇少 & 二八少 & 八四少 & 二六四少\\
\bottomrule}{}\hss}
\Or{}{}{倍二分弧通弦率數減去所得四率率數再減去一分弧通弦一二率得三二率少四分四率之四卽三二率少一四率爲全弧通弦率數也}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第二十五葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{4.17mm}>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedleft\arraybackslash}p{8.84mm}>{\raggedleft\arraybackslash}p{11.66mm}>{\raggedleft\arraybackslash}p{14.47mm}>{\raggedleft\arraybackslash}p{19.28mm}>{\raggedleft\arraybackslash}p{23.33mm}>{\raggedleft\arraybackslash}p{26.15mm}>{\raggedleft\arraybackslash}p{30.96mm}}{\toprule  & \TabHead{二率} & \TabHead{四 四率} & \TabHead{四 一六 六率} & \TabHead{四 一六 一六 八率} & \TabHead{四 一六 一六 一六 十率} & \TabHead{四 一六 一六 一六 一六 十二率} & \TabHead{四 一六 一六 一六 一六 一六 十四率} & \TabHead{四 一六 一六 一六 一六 一六 一六 十六率}\\[2pt]\midrule
 & 二 & 一少 & 一少 & 二少 & 五少 & 一四少 & 四二少 & 一三二少\\
乘 & 二 &  &  &  &  &  &  & \\
\midrule
 & 四 & 二少 & 二少 & 四少 & 一〇少 & 二八少 & 八四少 & 二六四少\\
減 &  & 二多 & 二少 & 四少 & 一〇少 & 二八少 & 八四少 & 二六四少\\
\midrule
 & 四 & 四少 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇\\
減 & 一 &  &  &  &  &  &  & \\
\midrule
 & 三 & 四少 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & \\
 & 二率 & 四率 &  &  &  &  &  & \\
 & 三 & 一少 &  &  &  &  &  & \\
\bottomrule}{}\hss}
\PrWith{\SAset}{}{}{又法借一根爲半徑爲連比例第一率又借一根爲一分弧通弦爲第二率二率自乘一率除之得第三率二三率相乘一率除之得第四率然後三因第二率減一第四率得三二率少一四率卽全弧通弦率數}{41.06mm}{\TabPiece{41.06mm}{[卷三，第二十六葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{4.17mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{7.55mm}}{\toprule  & \TabHead{一率} & \TabHead{二率} & \TabHead{三率} & \TabHead{四率}\\[2pt]\midrule
 & 〇 & 一 &  & \\
 & 〇 & 一 &  & \\
\midrule
 & 〇 & 〇 & 一 & \\
 & 〇 & 一 &  & \\
\midrule
 & 〇 & 〇 & 〇 & 一\\
 &  &  &  & \\
 &  & 三 & 〇 & 〇\\
減 &  &  & 〇 & 一\\
\midrule
 &  & 三 & 〇 & 一少\\
\bottomrule}{}}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙類爲半徑乙丙丁戊爲全弧乙戊爲全弧通弦乙丙類弧爲一分弧乙丙類直線爲一分弧通弦}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (39.92,42.07) arc[start angle=46.5,end angle=133.5,radius=58];
\draw[line width=0.45pt] (0,0) -- (39.92,42.07);
\draw[line width=0.45pt] (0,0) -- (14.52,56.15);
\draw[line width=0.45pt] (0,0) -- (-14.52,56.15);
\draw[line width=0.45pt] (0,0) -- (-39.92,42.07);
\draw[line width=0.45pt] (39.92,42.07) -- (14.52,56.15);
\draw[line width=0.45pt] (14.52,56.15) -- (-14.52,56.15);
\draw[line width=0.45pt] (-14.52,56.15) -- (-39.92,42.07);
\draw[line width=0.45pt] (39.92,42.07) -- (-39.92,42.07);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-14.52,56.15) -- (-18.16,42.07);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (14.52,56.15) -- (18.16,42.07);
\node[inner sep=0pt] at (0,-2.9) {\FZ{甲}};
\node[inner sep=0pt] at (42.82,42.07) {\FZ{乙}};
\node[inner sep=0pt] at (15.51,58.88) {\FZ{丙}};
\node[inner sep=0pt] at (-15.51,58.88) {\FZ{丁}};
\node[inner sep=0pt] at (-42.82,42.07) {\FZ{戊}};
\node[inner sep=0pt] at (-18.42,39.18) {\FZ{己}};
\node[inner sep=0pt] at (-12.95,39.77) {\FZ{辛}};
\node[inner sep=0pt] at (12.95,39.77) {\FZ{壬}};
\node[inner sep=0pt] at (18.42,39.18) {\FZ{庚}};
\end{tikzpicture}}{\SA{[卷三，第二十六葉後]}}{81}
\Or{\AtKey{oP059}}{\hyperlink{eP059}{\color{Ochre}59}}{試自丙丁二點與丁辛丙壬相等作丁己丙庚二線成甲乙丙乙丙壬丙壬庚與甲戊丁戊丁辛丁辛己相等兩連比例三角形甲乙類爲一率乙丙類爲二率丙壬類爲三率庚壬類爲四率乙丙與乙壬等戊丁與戊辛等丙丁與己壬或庚辛亦等{\small 庚丙壬己丁辛二角與丙甲丁角等則丙庚與丁辛丁己與丙壬爲平行而丙丁與己壬或庚辛又爲平行故必相等}故三因乙丙類得乙戊多一己辛或庚壬減去一己辛或庚壬得乙戊爲三二率少一四率卽全弧通弦率數也此法甚易然與前法不能相通故置爲又法若依本法逐分求之卽可推至無窮但逐層乘除未免數繁今設隔一分加減法於後設有圜周一弧四分之命圜半徑爲連比例第一率一分弧通弦爲連比例第二率二分弧通弦率數如前題所得求全弧通弦率數幾何}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙類爲半徑乙丙丁戊己爲圜周一弧乙己爲全弧通弦乙丙類弧爲四分弧之一乙丙類直線爲四分弧之一之通弦乙丙丁或丁戊己爲二分弧乙丁或丁己爲二分弧通弦試自乙點與乙丙相等作乙庚線則甲乙丙乙丙庚爲連比例三角形自乙己二角取乙丁丁己之分截乙己線于辛于壬作丁辛丁壬二線則乙丁辛或己丁壬與丁辛壬亦爲連比例三角形與甲乙丙丁丙庚連比例三角形爲同式形{\small 解見前第一題}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (45.28,39.36) arc[start angle=41,end angle=139,radius=60];
\draw[line width=0.45pt] (0,0) -- (45.28,39.36);
\draw[line width=0.45pt] (0,0) -- (24.88,54.6);
\draw[line width=0.45pt] (0,0) -- (0,60);
\draw[line width=0.45pt] (0,0) -- (-45.28,39.36);
\draw[line width=0.45pt] (45.28,39.36) -- (24.88,54.6);
\draw[line width=0.45pt] (24.88,54.6) -- (0,60);
\draw[line width=0.45pt] (0,60) -- (-24.88,54.6);
\draw[line width=0.45pt] (-24.88,54.6) -- (-45.28,39.36);
\draw[line width=0.45pt] (45.28,39.36) -- (-45.28,39.36);
\draw[line width=0.45pt] (45.28,39.36) -- (0,60);
\draw[line width=0.45pt] (0,60) -- (-45.28,39.36);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (45.28,39.36) -- (20.4,44.77);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,60) -- (-4.48,39.36);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (0,60) -- (4.48,39.36);
\node[inner sep=0pt] at (0,-2.9) {\FZ{甲}};
\node[inner sep=0pt] at (48.18,39.36) {\FZ{乙}};
\node[inner sep=0pt] at (26.75,56.82) {\FZ{丙}};
\node[inner sep=0pt] at (0,62.9) {\FZ{丁}};
\node[inner sep=0pt] at (-26.75,56.82) {\FZ{戊}};
\node[inner sep=0pt] at (-48.18,39.36) {\FZ{己}};
\node[inner sep=0pt] at (17.55,44.26) {\FZ{庚}};
\node[inner sep=0pt] at (-5.23,36.56) {\FZ{辛}};
\node[inner sep=0pt] at (5.23,36.56) {\FZ{壬}};
\end{tikzpicture}}{\SA{[卷三，第二十七葉後]}}{85}
\Or{\AtKey{oP060}}{\hyperlink{eP060}{\color{Ochre}60}}{以甲乙半徑與丙庚之比同于乙丁或丁己與辛壬之比而得辛壬然後倍乙丁或丁己得乙己多一辛壬減去一辛壬卽乙己全弧通弦今按乙丁通弦率數卽前二分全弧通弦率數甲乙與丙庚爲第一率與第三率相比則乙丁或己丁率數降二位{\small 二率降爲四率四率降爲六率卽如三率乘一率除下仿此}卽可得辛壬率數乃將二分全弧通弦率數{\small 見前}降二位得四率八分少六率十六分八率十六分十率三十二分十二率八十分十四率二百二十四分十六率六百七十二分爲應減四率分數次置二分全弧率數二因之得四二率少四率二分六率二分八率四分十率十分十二率二十八分十四率八十四分十六率二百六十四分減去前所得四率分數{\small 少減少得數仍爲少下數大反減得數變爲多多減少則相加得數仍爲少}得四二率少四率十分多六率十四分八率十二分十率二十二分十二率五十二分十四率一百四十分十六率四百零八分爲四分全弧通弦率數}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第二十八葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{4.17mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{10.92mm}>{\raggedleft\arraybackslash}p{13.31mm}>{\raggedleft\arraybackslash}p{15.78mm}>{\raggedleft\arraybackslash}p{18.25mm}>{\raggedleft\arraybackslash}p{21.80mm}>{\raggedleft\arraybackslash}p{26.43mm}>{\raggedleft\arraybackslash}p{28.89mm}}{\toprule  & \TabHead{二率} & \TabHead{四 四率} & \TabHead{四 一六 六率} & \TabHead{四 一六 一六 八率} & \TabHead{四 一六 一六 一六 十率} & \TabHead{四 一六 一六 一六 一六 十二率} & \TabHead{四 一六 一六 一六 一六 一六 十四率} & \TabHead{四 一六 一六 一六 一六 一六 一六 十六率}\\[2pt]\midrule
 & 二 & 一少 & 一少 & 二少 & 五少 & 一四少 & 四二少 & 一三二少\\
 &  & 八 & 一六少 & 一六少 & 三二少 & 八〇少 & 二二四少 & 六七二少\\
 &  &  &  &  &  &  &  & \\
 & 二 & 一少 & 一少 & 二少 & 五少 & 一四少 & 四二少 & 一三二少\\
乘 & 二 &  &  &  &  &  &  & \\
\midrule
 & 四 & 二少 & 二少 & 四少 & 一〇少 & 二八少 & 八四少 & 二六四少\\
減 &  & 八多 & 一六少 & 一六少 & 三二少 & 八〇少 & 二二四少 & 六七二少\\
\midrule
 & 四 & 一〇少 & 一四多 & 一二多 & 二二多 & 五二多 & 一四〇多 & 四〇八多\\
\bottomrule}{}\hss}
\Or{}{}{設有圜周一弧五分之命　半徑爲連比例第一率一分弧通弦爲連比例第二率三分弧通弦率數如前題所得求全弧}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙類爲半徑乙丙丁戊己庚爲圜周一弧乙庚爲全弧通弦乙丙類弧爲五分弧之一乙丙類直線爲五分弧之一之通弦乙丙戊或丁戊庚爲三分弧乙戊丁庚爲三分弧通弦}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (47.49,39.85) arc[start angle=40,end angle=140,radius=62];
\draw[line width=0.45pt] (0,0) -- (47.49,39.85);
\draw[line width=0.45pt] (0,0) -- (10.77,61.06);
\draw[line width=0.45pt] (0,0) -- (-10.77,61.06);
\draw[line width=0.45pt] (0,0) -- (-47.49,39.85);
\draw[line width=0.45pt] (47.49,39.85) -- (31,53.69);
\draw[line width=0.45pt] (31,53.69) -- (10.77,61.06);
\draw[line width=0.45pt] (10.77,61.06) -- (-10.77,61.06);
\draw[line width=0.45pt] (-10.77,61.06) -- (-31,53.69);
\draw[line width=0.45pt] (-31,53.69) -- (-47.49,39.85);
\draw[line width=0.45pt] (47.49,39.85) -- (-47.49,39.85);
\draw[line width=0.45pt] (47.49,39.85) -- (-10.77,61.06);
\draw[line width=0.45pt] (10.77,61.06) -- (-47.49,39.85);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-10.77,61.06) -- (-14.51,39.85);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (10.77,61.06) -- (14.51,39.85);
\node[inner sep=0pt] at (0,-2.9) {\FZ{甲}};
\node[inner sep=0pt] at (50.39,39.85) {\FZ{乙}};
\node[inner sep=0pt] at (32.86,55.92) {\FZ{丙}};
\node[inner sep=0pt] at (11.52,63.86) {\FZ{丁}};
\node[inner sep=0pt] at (-11.52,63.86) {\FZ{戊}};
\node[inner sep=0pt] at (-32.86,55.92) {\FZ{己}};
\node[inner sep=0pt] at (-50.39,39.85) {\FZ{庚}};
\node[inner sep=0pt] at (-15.26,37.05) {\FZ{辛}};
\node[inner sep=0pt] at (-8.72,37.14) {\FZ{癸}};
\node[inner sep=0pt] at (8.72,37.14) {\FZ{子}};
\node[inner sep=0pt] at (15.26,37.05) {\FZ{壬}};
\node[inner sep=0pt] at (-6.87,52.19) {\FZ{丑}};
\node[inner sep=0pt] at (6.87,52.19) {\FZ{寅}};
\end{tikzpicture}}{\SA{[卷三，第二十九葉前]}}{86}
\PrWith{\SAset}{\AtKey{oP061a}}{\hyperlink{eP061a}{\color{Ochre}61a}}{試自乙庚二點取乙戊或丁庚之分截乙庚線于辛于壬作戊辛丁壬二線與甲丁甲戊二半徑各爲平行{\small 依前解乙戊辛與甲丁戊形同式辛角必與甲丁戊角等丁戊辛子四邊形丁辛二角形丁戊子辛二線平行則戊子二角必等戊辛丁子二線必平行丁戊癸壬形同}成乙戊辛戊辛癸與庚丁壬丁壬子相等兩連比例三角形與甲丁戊丁戊丑或戊丁寅連比例三角形爲同式形{\small 解見前}以甲丁類半徑與戊丑或丁寅之比同于乙戊或丁庚與辛癸或壬子之比旣得辛癸或壬子則倍乙戊或丁庚得乙庚多一辛壬減去辛癸或壬子尙多一辛子或壬癸與丁戊等{\small 解見前}再減一戊丁卽得乙庚爲全弧通弦率數法置三分弧通弦率數{\small 見前}降二位得三四率少一六率次置三分弧通弦率數二因之得六二率少二四率減去前所得四率數得六二率少五四率多一六率再減去一分弧通弦率數一二率{\small 上取隔三位者減之如六分弧則減二分弧者七分弧則減三分弧者}得五二率少五四率多一六率爲五分全弧通弦率數}{35.81mm}{\TabPiece{35.81mm}{[卷三，第三十葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{4.17mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedleft\arraybackslash}p{7.55mm}}{\toprule  & \TabHead{二率} & \TabHead{四率} & \TabHead{六率}\\[2pt]\midrule
 & 三 & 一少 & \\
\midrule
 &  & 三 & 一少\\
 &  &  & \\
 & 三 & 一少 & \\
乘 & 二 &  & \\
\midrule
 & 六 & 二少 & \\
減 &  & 三 & 一少\\
\midrule
 & 六 & 五少 & 一多\\
減 & 一 &  & \\
\midrule
 & 五 & 五少 & 一多\\
\bottomrule}{}}
\Or{\AtKey{oP061b}}{\hyperlink{eP061b}{\color{Ochre}61b}}{按此隔一分加減之法較逐位遞求者固爲易矣然析至千萬分亦不勝其繁故又設以兩分數弧通弦率數求兩分數乘得一分數弧通弦率數之法于後設圜半徑爲連比例第一率一分弧通弦爲連比例第二率二分全弧通弦率數五分全弧通弦率數俱如前題所得求十分{\small 二五相乘之數}全弧通弦率數幾何}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙類爲半徑乙丙丁爲十分全弧乙丁爲全弧通弦乙丙爲一分弧其直線爲一分弧通弦乙丙戊爲二分弧爲全弧五分之一乙戊爲二分弧通弦}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (46.54,23.2) arc[start angle=26.5,end angle=153.5,radius=52];
\draw[line width=0.35pt] (46.54,23.2) -- (40.3,32.87) -- (32.09,40.92) -- (22.3,46.97) -- (11.43,50.73) -- (0,52) -- (-11.43,50.73) -- (-22.3,46.97) -- (-32.09,40.92) -- (-40.3,32.87) -- (-46.54,23.2);
\draw[line width=0.45pt] (46.54,23.2) -- (32.09,40.92) -- (11.43,50.73) -- (-11.43,50.73) -- (-32.09,40.92) -- (-46.54,23.2);
\draw[line width=0.45pt] (0,0) -- (46.54,23.2);
\draw[line width=0.45pt] (0,0) -- (-46.54,23.2);
\draw[line width=0.45pt] (46.54,23.2) -- (-46.54,23.2);
\node[inner sep=0pt] at (0,-2.9) {\FZ{甲}};
\node[inner sep=0pt] at (49.34,22.45) {\FZ{乙}};
\node[inner sep=0pt] at (42.52,34.73) {\FZ{丙}};
\node[inner sep=0pt] at (33.87,43.21) {\FZ{戊}};
\node[inner sep=0pt] at (-49.34,22.45) {\FZ{丁}};
\end{tikzpicture}}{\SA{[卷三，第三十一葉前]}}{72}
\Or{\AtKey{oP062}}{\hyperlink{eP062}{\color{Ochre}62}}{法以甲乙半徑爲連比例第一率乙戊爲二分弧通弦率數爲連比例第二率求得連比例第四率第六率各率數{\small 因五分弧率數至第六率止}次以五分弧各率數乘上所得各率數逐條加減之卽得全弧通弦率數{\small 若以五分弧通弦率數爲二率求得四率至十六率各率數次以二分弧通弦各率數乘上所得各率數加減之亦得}蓋以二分弧爲一分弧十分全弧爲五分全弧立算也布算之式先置二分全弧通弦率數自乘一率除之得四三率少四分五率之四卽四三率少一五率爲三率率數}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第三十一葉後]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\centering\arraybackslash}p{6.42mm}>{\centering\arraybackslash}p{6.42mm}>{\centering\arraybackslash}p{6.99mm}>{\centering\arraybackslash}p{7.04mm}>{\centering\arraybackslash}p{7.04mm}>{\centering\arraybackslash}p{7.15mm}>{\centering\arraybackslash}p{7.15mm}>{\centering\arraybackslash}p{7.27mm}>{\centering\arraybackslash}p{7.27mm}>{\centering\arraybackslash}p{7.38mm}>{\centering\arraybackslash}p{10.47mm}>{\centering\arraybackslash}p{10.58mm}>{\centering\arraybackslash}p{10.58mm}>{\centering\arraybackslash}p{10.69mm}>{\centering\arraybackslash}p{10.69mm}>{\centering\arraybackslash}p{13.85mm}}{\toprule \TabHead{一率} & \TabHead{二率} & \TabHead{三率} & \TabHead{四 四率} & \TabHead{四 五率} & \TabHead{四 一六 六率} & \TabHead{四 一六 七率} & \TabHead{四 一六 一六 八率} & \TabHead{四 一六 一六 九率} & \TabHead{四 一六 一六 一六 十率} & \TabHead{四 一六 一六 一六 十一率} & \TabHead{四 一六 一六 一六 一六 十二率} & \TabHead{四 一六 一六 一六 一六 十三率} & \TabHead{四 一六 一六 一六 一六 一六 十四率} & \TabHead{四 一六 一六 一六 一六 一六 十五率} & \TabHead{四 一六 一六 一六 一六 一六 一六 十六率}\\[2pt]\midrule
〇 & 二 & 〇 & 一少 & 〇 & 一少 & 〇 & 二少 & 〇 & 五少 & 〇 & 一四少 & 〇 & 四二少 & 〇 & 一三二少\\
〇 & 二 & 〇 & 一少 & 〇 & 一少 & 〇 & 二少 & 〇 & 五少 & 〇 & 一四少 & 〇 & 四二少 & 〇 & 一三二少\\
\midrule
〇 & 〇 & 四 & 〇 & 二少 & 〇 & 二少 & 〇 & 四少 & 〇 & 一〇少 & 〇 & 二八少 & 〇 & 八四少 & 〇\\
 &  & 〇 & 〇 & 二少 & 〇 & 四多 & 〇 & 四多 & 〇 & 八多 & 〇 & 二〇多 & 〇 & 五六多 & 〇\\
 &  &  &  & 〇 & 〇 & 二少 & 〇 & 四多 & 〇 & 四多 & 〇 & 八多 & 〇 & 二〇多 & 〇\\
 &  &  &  &  &  & 〇 & 〇 & 四少 & 〇 & 八多 & 〇 & 八多 & 〇 & 一六多 & 〇\\
 &  &  &  &  &  &  &  & 〇 & 〇 & 一〇少 & 〇 & 二〇多 & 〇 & 二〇多 & 〇\\
 &  &  &  &  &  &  &  &  &  & 〇 & 〇 & 二八少 & 〇 & 五六多 & 〇\\
 &  &  &  &  &  &  &  &  &  &  &  & 〇 & 〇 & 八四少 & 〇\\
〇 & 〇 & 四 & 〇 & 四少 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇\\
\midrule
 &  & 三率 &  & 五率 &  &  &  &  &  &  &  &  &  &  & \\
 &  & 四 &  & 一少 &  &  &  &  &  &  &  &  &  &  & \\
\bottomrule}{}\hss}
\Or{}{}{次以三率率數與二率率數相乘一率除之得四率三十二分少六率一百九十二分多八率一百九十二分十率一百二十八分十二率一百九十二分十四率三百八十四分十六率八百九十六分爲四率率數又以三率率數與四率率數相乘一率除之得六率二千零四十八分少八率二萬零四百八十分多十率六萬一千四百四十分少十二率四萬零九百六十分十四率二萬零四百八十分十六率二萬四千五百七十六分爲六率率數}
\TabRow{\hss \TabPiece{176.00mm}{[卷三，第三十二葉前]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\centering\arraybackslash}p{5.73mm}>{\centering\arraybackslash}p{5.17mm}>{\centering\arraybackslash}p{5.17mm}>{\centering\arraybackslash}p{5.17mm}>{\centering\arraybackslash}p{7.89mm}>{\centering\arraybackslash}p{5.73mm}>{\centering\arraybackslash}p{10.86mm}>{\centering\arraybackslash}p{5.17mm}>{\centering\arraybackslash}p{15.99mm}>{\centering\arraybackslash}p{5.17mm}>{\centering\arraybackslash}p{15.99mm}>{\centering\arraybackslash}p{7.46mm}>{\centering\arraybackslash}p{15.99mm}>{\centering\arraybackslash}p{7.46mm}>{\centering\arraybackslash}p{15.99mm}>{\centering\arraybackslash}p{7.46mm}>{\centering\arraybackslash}p{15.99mm}}{\toprule  & \TabHead{一率} & \TabHead{二率} & \TabHead{三率} & \TabHead{四 四率} & \TabHead{五率} & \TabHead{四 一六 六率} & \TabHead{七率} & \TabHead{四 一六 一六 八率} & \TabHead{九率} & \TabHead{四 一六 一六 一六 十率} & \TabHead{十一率} & \TabHead{四 一六 一六 一六 一六 十二率} & \TabHead{十三率} & \TabHead{四 一六 一六 一六 一六 一六 十四率} & \TabHead{十五率} & \TabHead{四 一六 一六 一六 一六 一六 一六 十六率}\\[2pt]\midrule
 & 〇 & 二 & 〇 & 一 [一少] & 〇 & 一少 & 〇 & 二少 & 〇 & 五少 & 〇 & 一四少 & 〇 & 四二少 & 〇 & 一三二少\\
 & 〇 & 〇 & 四 & 〇 & 一少 &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 & 〇 & 〇 & 〇 & 三二 & 〇 & 六四少 & 〇 & 六四少 & 〇 & 一二八少 & 〇 & 三二〇少 & 〇 & 八九六少 & 〇 & 二六八八少\\
 &  &  &  &  & 〇 & 一二八少 & 〇 & 二五六多 & 〇 & 二五六多 & 〇 & 五一二多 & 〇 & 一二八〇多 & 〇 & 三五八四多\\
\midrule
四率 &  &  &  & 三二 & 〇 & 一九二少 & 〇 & 一九二多 & 〇 & 一二八多 & 〇 & 一九二多 & 〇 & 三八四多 & 〇 & 八九六多\\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & 〇 & 〇 & 〇 & 三二 & 〇 & 一九二少 & 〇 & 一九二多 & 〇 & 一二八多 & 〇 & 一九二多 & 〇 & 三八四多 & 〇 & 八九六多\\
 & 〇 & 〇 & 四 & 〇 & 一少 &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 & 〇 & 〇 & 〇 & 〇 & 〇 & 二〇四八 & 〇 & 一二二八八少 & 〇 & 一二二八八多 & 〇 & 八一九二多 & 〇 & 一二二八八多 & 〇 & 二四五七六多\\
 &  &  &  & 〇 & 〇 & 〇 & 〇 & 八一九二少 & 〇 & 四九一五二多 & 〇 & 四九一五二少 & 〇 & 三二七六八少 & 〇 & 四九一五二少\\
\midrule
六率 &  &  &  &  &  & 二〇四八 & 〇 & 二〇四八〇少 & 〇 & 六一四四〇多 & 〇 & 四〇九六〇少 & 〇 & 二〇四八〇少 & 〇 & 二四五七六少\\
\bottomrule}{}\hss}
\Or{\AtKey{oP063}}{\hyperlink{eP063}{\color{Ochre}63}}{旣得四率六率率數乃以五分全弧通弦之二率數五徧乘二率率數{\small 卽二分全弧通弦率數}得十倍二率少四率五分六率五分八率十分十率二十五分十二率七十分十四率二百一十分十六率六百六十分爲共二率數爲第一條又以五分全弧通弦應減之四率率數五徧乘四率率數得四率一百六十分少六率九百六十分多八率九百六十分十率六百四十分十二率九百六十分十二率一千九百二十分十六率四千四百八十分爲應減之共四率數{\small 建功案四率率數卽前所求得之三十二四率少六率一百九十二分多八率一百九十二分多十率一百二十八分多十二率一百九十二分多十四率三百八十四分多十六率八百九十六分以五分全弧通弦應減之四率率數五徧乘之卽得應減之共四率數}與第一條相減得十倍二率少四率一百六十五分多六率九百五十五分少八率九百七十分少十率六百六十五分少十二率一千零三十分少十四率二千一百三十分少十六率五千一百四十分爲第二條又以五分全弧通弦應加之六率率數一徧乘六率率數仍得前數與第二條相加得十倍二率少四率一百六十五分多六率三千零三分少八率二萬一千四百五十分多十率六萬零七百七十五分少十二率四萬一千九百九十分少十四率二萬二千六百一十分少十六率二萬九千七百一十六分爲第三條卽十分全弧通弦率數也}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第三十二葉後]}{\TabType{\SAset}{8.0}{11.4}{7.3}{0.7mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{9.24mm}>{\centering\arraybackslash}p{6.42mm}>{\centering\arraybackslash}p{12.05mm}>{\centering\arraybackslash}p{14.88mm}>{\centering\arraybackslash}p{18.03mm}>{\centering\arraybackslash}p{18.67mm}>{\centering\arraybackslash}p{32.41mm}>{\centering\arraybackslash}p{20.23mm}>{\centering\arraybackslash}p{20.87mm}}{\toprule  & \TabHead{二率} & \TabHead{四 四率} & \TabHead{四 一六 六率} & \TabHead{四 一六 一六 八率} & \TabHead{四 一六 一六 一六 十率} & \TabHead{四 一六 一六 一六 一六 十二率} & \TabHead{四 一六 一六 一六 一六 一六 十四率} & \TabHead{四 一六 一六 一六 一六 一六 一六 十六率}\\[2pt]\midrule
 & 二 & 一少 & 一少 & 二少 & 五少 & 一四少 & 四二少 & 一三二少\\
乘 & 五 &  &  &  &  &  &  & \\
\midrule
第一條 & 一〇 & 五少 & 五少 & 一〇少 & 二五少 & 七〇少 & 二一〇少 & 六六〇少\\
減 &  & 一六〇 & 九六〇少 & 九六〇多 & 六四〇多 & 九六〇多 & 一九二〇多 & 四四八〇多\\
\midrule
第二條 & 一〇 & 一六五少 & 九五五多 & 九七〇少 & 六六五少 & 一〇三〇多 [一〇三〇少] & 二一三〇少 & 五一四〇少\\
加 &  &  & 二〇四八 & 二〇四八〇少 & 六一四四〇多 & 四〇九六〇少 & 二〇四八〇少 & 二四五七六少\\
\midrule
第三條 & 一〇 & 一六五少 & 三〇〇三多 & 二一四五〇少 & 六〇七七五多 & 四一九九〇少 & 二二六一〇少 & 二九七一六少\\
\bottomrule}{}\hss}
\Or{\AtKey{oP064}}{\hyperlink{eP064}{\color{Ochre}64}}{設圜半徑爲連比例第一率一分弧通弦爲連比例第二率十分全弧通弦率數如前題所得求百分{\small 十分自乘之數}全弧通弦率數幾何}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙類爲半徑乙丙丁爲百分全弧乙丁爲全弧通弦乙丙爲一分弧其直線爲一分弧通弦乙丙戊爲十分弧又爲全弧十分之一乙戊爲十分弧通弦法以甲乙半徑爲連比例第一率乙戊十分弧通弦之率數爲連比例第二率求得第四率第六率至第十六率各率數次以十分弧通弦各率共數徧乘所得各率諸數逐條加減之卽得全弧通弦率數蓋以十分弧爲一分弧以百分全弧爲十分全弧立算也先置十分全弧通弦自乘一率除之得一〇〇{\small 此後位數漸多專書九數以便觀覽}三率少五率三三〇〇分多七率一六八九六〇分少九率四三九二九六〇分多十一率六五六〇一五三六分少十三率五九六三七七六〇〇分多十五率三三五五四四三二〇〇分爲三率率數}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (46.95,9.98) arc[start angle=12,end angle=168,radius=48];
\draw[line width=0.45pt] (46.95,9.98) -- (42.54,22.24) -- (34.99,32.86) -- (24.87,41.06) -- (12.91,46.23) -- (0,48) -- (-12.91,46.23) -- (-24.87,41.06) -- (-34.99,32.86) -- (-42.54,22.24) -- (-46.95,9.98);
\draw[line width=0.45pt] (0,0) -- (46.95,9.98);
\draw[line width=0.45pt] (0,0) -- (-46.95,9.98);
\draw[line width=0.45pt] (46.95,9.98) -- (-46.95,9.98);
\draw[line width=0.3pt] (45.88,11.07) -- (47.44,11.44);
\draw[line width=0.3pt] (45.57,12.31) -- (47.11,12.73);
\draw[line width=0.3pt] (45.21,13.55) -- (46.75,14.01);
\draw[line width=0.3pt] (44.83,14.77) -- (46.35,15.27);
\draw[line width=0.3pt] (44.41,15.99) -- (45.91,16.53);
\draw[line width=0.3pt] (43.96,17.19) -- (45.45,17.77);
\draw[line width=0.3pt] (43.47,18.38) -- (44.95,19);
\draw[line width=0.3pt] (42.96,19.56) -- (44.41,20.22);
\draw[line width=0.3pt] (42.41,20.72) -- (43.85,21.42);
\node[inner sep=0pt] at (0,-2.9) {\FZ{甲}};
\node[inner sep=0pt] at (49.46,8.53) {\FZ{乙}};
\node[inner sep=0pt] at (50.42,12.62) {\FZ{丙}};
\node[inner sep=0pt] at (45.1,23.6) {\FZ{戊}};
\node[inner sep=0pt] at (-49.68,8.99) {\FZ{丁}};
\end{tikzpicture}}{\SA{[卷三，第三十四葉前]}}{68}
\TabRow{\TabPiece{164.00mm}{[卷三，第三十四葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{19.92mm}>{\raggedleft\arraybackslash}p{26.67mm}>{\raggedleft\arraybackslash}p{33.42mm}>{\raggedleft\arraybackslash}p{36.80mm}}{\toprule \TabHead{二率} & \TabHead{四 四率} & \TabHead{四 一六 六率} & \TabHead{四 一六 一六 八率}\\[2pt]\midrule
一〇 & 一六五少 & 三〇〇三多 & 二一四五〇少\\
一〇 & 一六五少 & 三〇〇三多 & 二一四五〇少\\
\midrule
一〇〇 & 一六五〇少 & 三〇〇三〇多 & 二一四五〇〇少\\
 & 一六五〇少 & 一〇八九〇〇多 & 一九八一九八〇少\\
 &  & 三〇〇三〇多 & 一九八一九八〇少\\
 &  &  & 二一四五〇〇少\\
\midrule
三率 & 五率 & 七率 & 九率\\
一〇〇 & 三三〇〇少 & 一六八九六〇多 & 四三九二九六〇少\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第三十五葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{40.37mm}>{\raggedleft\arraybackslash}p{50.28mm}>{\raggedleft\arraybackslash}p{57.16mm}}{\toprule \TabHead{四 一六 一六 一六 十率} & \TabHead{四 一六 一六 一六 一六 十二率} & \TabHead{四 一六 一六 一六 一六 一六 十四率}\\[2pt]\midrule
六〇七七五多 & 四一九九〇少 & 二二六一〇少\\
六〇七七五多 & 四一九九〇少 & 二二六一〇少\\
\midrule
六〇七七五〇多 & 四一九九〇〇少 & 二二六一〇〇少\\
一四一五七〇〇〇多 & 四〇一一一五〇〇少 & 二七七一三四〇〇多\\
三六〇七二〇三六多 & 二五七六五七四〇〇少 & 七三〇〇二九三〇〇多\\
一四一五七〇〇〇多 & 二五七六五七四〇〇少 & 一八四〇四一〇〇〇〇多\\
六〇七七五〇多 & 四〇一一一五〇〇少 & 七三〇〇二九三〇〇多\\
 & 四一九九〇〇少 & 二七七一三四〇〇多\\
 &  & 二二六一〇〇少\\
\midrule
十一率 & 十三率 & 十五率\\
六五六〇一五三六多 & 五九六三七七六〇〇少 & 三三五五四四三二〇〇多\\
\bottomrule}{}\hss}
\Or{}{}{次以二率率數與三率率數相乘一率除之得一〇〇〇四率少六率四九五〇〇分多八率四一六七九〇〇分少十率一九七二二七八〇〇分多十二率五八七四一三三九八〇分少十四率一一七三三二二二二二八〇分多十六率一六三三七一一四四九四三二分爲四率率數{\small 以十倍二率爲一二率故求得百倍三率爲一三率千倍四率爲一四率餘仿此}}
\Or{\AtKey{oP065}}{\hyperlink{eP065}{\color{Ochre}65}}{次依前各率原分母數列之四率子數書原數餘率子數以四因之{\small 四率加分母四餘率加分母十六十六爲四之四倍故子數以四因之餘仿此}得四率一〇〇〇分少六率一九八〇〇〇分多八率一六六七一六〇〇分少十率七八八九一一二〇〇分多十二率二三四九六五三五九二〇分少十四率四六九三二八八八九一二〇分多十六率六五三四八四五七九七七二八分爲四分四率之一之率數以備後四分四率之共率數相乘之用{\small 六八等率同此}}
\TabRow{\TabPiece{164.00mm}{[卷三，第三十五葉後]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedleft\arraybackslash}p{8.56mm}>{\raggedleft\arraybackslash}p{14.75mm}>{\raggedleft\arraybackslash}p{24.03mm}>{\raggedleft\arraybackslash}p{30.21mm}>{\raggedleft\arraybackslash}p{33.65mm}>{\raggedleft\arraybackslash}p{43.79mm}}{\toprule  & \TabHead{二率} & \TabHead{四 四率} & \TabHead{四 一六 六率} & \TabHead{四 一六 一六 八率} & \TabHead{四 一六 一六 一六 十率}\\[2pt]\midrule
 & 一〇 & 一六五少 & 三〇〇三多 & 二一四五〇少 & 六〇七七五多\\
三率 & 一〇〇 & 三三〇〇少 & 一六八九六〇多 & 四三九二九六〇少 & 六五六〇一五三六多\\
\midrule
 & 一〇〇〇 & 一六五〇〇少 & 三〇〇三〇〇多 & 二一四五〇〇〇少 & 六〇七七五〇〇多\\
 &  & 三三〇〇〇少 & 二一七八〇〇〇多 & 三九六三九六〇〇少 & 二八三一四〇〇〇〇多\\
 &  &  & 一六八九六〇〇多 & 一一一五一三六〇〇少 & 二〇二九五四七五二〇多\\
 &  &  &  & 四三九二九六〇〇少 & 二八九九三五三六〇〇多\\
 &  &  &  &  & 六五六〇一五三六〇多\\
\midrule
 & 四率 & 六率 & 八率 & 十率 & 十二率\\
 & 一〇〇〇 & 四九五〇〇少 & 四一六七九〇〇多 & 一九七二二七八〇〇少 & 五八七四一三三九八〇多\\
 &  &  &  &  & \\
 & 四 四率 & 四 一六 六率 & 四 一六 一六 八率 & 四 一六 一六 一六 十率 & 四 一六 一六 一六 一六 十二率\\
 & 一〇〇〇 & 一九八〇〇〇少 & 一六六七一六〇〇多 & 七八八九一一二〇〇少 & 二三四九六五三五九二〇多\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第三十六葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{16.55mm}>{\raggedleft\arraybackslash}p{62.67mm}>{\raggedleft\arraybackslash}p{70.36mm}}{\toprule  & \TabHead{四 一六 一六 一六 一六 十二率} & \TabHead{四 一六 一六 一六 一六 一六 十四率}\\[2pt]\midrule
 & 四一九九〇少 & 二二六一〇少\\
三率 & 五九六三七七六〇〇少 & 三三五五四四三二〇〇多\\
\midrule
 & 四一九九〇〇〇少 & 二二六一〇〇〇少\\
 & 八〇二二三〇〇〇〇少 & 五五四二六八〇〇〇多\\
 & 一四四九六七六八〇〇〇少 & 四一〇七四一七六〇〇〇多\\
 & 五二七六八二三五五二〇少 & 三七六九一五九六八〇〇〇多\\
 & 四三二九七〇一三七六〇少 & 七八八〇〇五六五〇四三二多\\
 & 五九六三七七六〇〇〇少 & 三九三六〇九二一六〇〇〇多\\
 &  & 三三五五四四三二〇〇〇多\\
\midrule
 & 十四率 & 十六率\\
 & 一一七三三二二二二二八〇少 & 一六三三七一一四四九四三二多\\
 &  & \\
 & 四 一六 一六 一六 一六 一六 十四率 & 四 一六 一六 一六 一六 一六 一六 十六率\\
 & 四六九三二八八八九一二〇少 & 六五三四八四五七九七七二八多\\
\bottomrule}{}\hss}
\Or{}{}{又以三率率數與四率率數相乘一率除之得一〇〇〇〇〇六率少八率八二五〇〇〇〇分多十率一二三九一五〇〇〇〇分少十二率一一二五八六一〇〇〇〇〇分多十四率六九四三〇六一五一〇〇〇〇分少十六率三〇九三八九三八〇七八〇〇〇〇分爲六率率數}
\Or{\AtKey{oP066}}{\hyperlink{eP066}{\color{Ochre}66}}{依各率原分母列之得四分又十六分六率之一之率數{\small 此條六率加分母四一次十六一次餘率加分母十六二次其一次同爲十六者不計餘一次六率爲加分母四餘率爲加分母十六故六率子數書原數餘率子數四因之}}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{16.55mm}>{\raggedleft\arraybackslash}p{30.05mm}>{\raggedleft\arraybackslash}p{70.94mm}}{\toprule  & \TabHead{四率} & \TabHead{四 六率}\\[2pt]\midrule
 & 一〇〇〇 & 四九五〇〇少\\
三率 & 一〇〇 & 三三〇〇少\\
\midrule
 & 一〇〇〇〇〇 & 一四九五〇〇〇〇少 [四九五〇〇〇〇少]\\
 &  & 三三〇〇〇〇〇少\\
\midrule
 & 六率 & 八率\\
 & 一〇〇〇〇〇 & 八二五〇〇〇〇少\\
 &  & \\
 & 四 一六 六率 & 四 一六 一六 八率\\
 & 一〇〇〇〇〇 & 三三〇〇〇〇〇〇少\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第三十六葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{10.62mm}>{\raggedleft\arraybackslash}p{40.99mm}>{\raggedleft\arraybackslash}p{49.05mm}>{\raggedleft\arraybackslash}p{56.74mm}}{\toprule  & \TabHead{四 一六 八率} & \TabHead{四 一六 一六 十率} & \TabHead{四 一六 一六 一六 十二率}\\[2pt]\midrule
 & 四一六七九〇〇多 & 一九七二二七八〇〇少 & 五八七四一三三九八〇多\\
三率 & 一六八九六〇多 & 四三九二九六〇少 & 六五六〇一五三六多\\
\midrule
 & 四一六七九〇〇〇〇多 & 一九七二二七八〇〇〇〇少 & 五八七四一三三九八〇〇〇多\\
 & 六五三四〇〇〇〇〇多 & 五五〇一六二八〇〇〇〇少 & 二六〇三四〇六九六〇〇〇〇多\\
 & 一六八九六〇〇〇〇多 & 三三四五四〇八〇〇〇〇少 & 二八一六八三三五三六〇〇〇多\\
 &  & 四三九二九六〇〇〇〇少 & 八六九八〇六〇八〇〇〇〇多\\
 &  &  & 六五六〇一五三六〇〇〇多\\
\midrule
 & 十率 & 十二率 & 十四率\\
 & 一二三九一五〇〇〇〇多 & 一一二五八六一〇〇〇〇〇少 & 六九四三〇六一五一〇〇〇〇多\\
 &  &  & \\
 & 四 一六 一六 一六 十率 & 四 一六 一六 一六 一六 十二率 & 四 一六 一六 一六 一六 一六 十四率\\
 & 四九五六六〇〇〇〇〇多 & 四五〇三四四四〇〇〇〇〇少 & 二七七七二二四六〇四〇〇〇〇多\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第三十七葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{16.55mm}>{\raggedleft\arraybackslash}p{70.36mm}}{\toprule  & \TabHead{四 一六 一六 一六 一六 十四率}\\[2pt]\midrule
 & 一一七三三二二二二二八〇少\\
三率 & 五九六三七七六〇〇少\\
\midrule
 & 一一七三三二二二二二八〇〇〇少\\
 & 七七五三八五六八五三六〇〇〇少\\
 & 一三三二九四四三六三五二〇〇〇少\\
 & 七三二三七六七一九三六〇〇〇少\\
 & 一二九八九一〇四一二八〇〇〇少\\
 & 五九六三七七六〇〇〇〇〇少\\
\midrule
 & 十六率\\
 & 三〇九三八九三八〇七八〇〇〇〇少\\
 & \\
 & 四 一六 一六 一六 一六 一六 一六 十六率\\
 & 一二三七五五七五二三一二〇〇〇〇少\\
\bottomrule}{}\hss}
\PrWith{\SAset}{}{}{又以三率率數與六率率數相乘一率除之得一千萬八率少十率一一五五百萬分多十二率二四九七一一百萬分少十四率三三六三〇三六六百萬分多十六率三一六九四三七六四〇六十萬分爲八率率數依各率原分母列之得四分又二次十六分八率之一之率數{\small 法同前}}{77.66mm}{\TabPiece{77.66mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedleft\arraybackslash}p{27.80mm}>{\raggedleft\arraybackslash}p{37.92mm}}{\toprule  & \TabHead{六率} & \TabHead{四 八率}\\[2pt]\midrule
 & 一〇〇〇〇〇 & 八二五〇〇〇〇少\\
三率 & 一〇〇 & 三三〇〇少\\
\midrule
 & 一〇〇〇〇〇〇〇 & 八二五〇〇〇〇〇〇少\\
 &  & 三三〇〇〇〇〇〇〇少\\
\midrule
 & 八率 & 十率\\
 & 一〇〇〇〇〇〇〇 & 一一五五〇〇〇〇〇〇少\\
 &  & \\
 & 四 一六 一六 八率 & 四 一六 一六 一六 十率\\
 & 一〇〇〇〇〇〇〇 & 四六二〇〇〇〇〇〇〇少\\
\bottomrule}{}}
\TabRow{\TabPiece{164.00mm}{[卷三，第三十七葉後]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\centering\arraybackslash}p{7.64mm}>{\centering\arraybackslash}p{42.87mm}>{\centering\arraybackslash}p{50.95mm}>{\centering\arraybackslash}p{57.13mm}}{\toprule  & \TabHead{四 一六 十率} & \TabHead{四 一六 一六 十二率} & \TabHead{四 一六 一六 一六 十四率}\\[2pt]\midrule
 & 一二三九一五〇〇〇〇多 & 一一二五八六一〇〇〇〇〇少 & 六九四三〇六一五一〇〇〇〇多\\
三率 & 一六八九六〇多 & 四三九二九六〇少 & 六五六〇一五三六多\\
\midrule
 & 一二三九一五〇〇〇〇〇〇多 & 一一二五八六一〇〇〇〇〇〇〇少 & 六九四三〇六一五一〇〇〇〇〇〇多\\
 & 一〇八九〇〇〇〇〇〇〇〇多 & 一六三五六七八〇〇〇〇〇〇〇少 & 一四八六一三六五二〇〇〇〇〇〇〇多\\
 & 一六八九六〇〇〇〇〇〇多 & 五五七五六八〇〇〇〇〇〇〇少 & 八三七四六七一三六〇〇〇〇〇〇多\\
 &  & 四三九二九六〇〇〇〇〇〇少 & 一四四九六七六八〇〇〇〇〇〇〇多\\
 &  &  & 六五六〇一五三六〇〇〇〇〇多\\
\midrule
 & 十二率 & 十四率 & 十六率\\
 & 二四九七一一〇〇〇〇〇〇多 & 三三六三〇三六六〇〇〇〇〇〇少 & 三一六九四三七六四〇六〇〇〇〇〇多\\
 &  &  & \\
 & 四 一六 一六 一六 一六 十二率 & 四 一六 一六 一六 一六 一六 十四率 & 四 一六 一六 一六 一六 一六 一六 十六率\\
 & 九九八八四四〇〇〇〇〇〇多 & 一三四五二一四六四〇〇〇〇〇〇少 & 一二六七七七五〇五六二四〇〇〇〇〇多\\
\bottomrule}{}\hss}
\Or{}{}{又以三率率數與八率率數相乘一率除之得一十億十率少十二率一四八五億分多十四率四一九〇六七億分少十六率七四八三七四六六億分爲十率率數}
\Or{\AtKey{oP067}}{\hyperlink{eP067}{\color{Ochre}67}}{依各率原分母列之得四分又三次十六分十率之一之率數}
\TabRow{\TabPiece{164.00mm}{[卷三，第三十八葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{11.09mm}>{\raggedleft\arraybackslash}p{38.46mm}>{\raggedleft\arraybackslash}p{49.52mm}>{\raggedleft\arraybackslash}p{58.33mm}}{\toprule  & \TabHead{八率} & \TabHead{四 十率} & \TabHead{四 一六 十二率}\\[2pt]\midrule
 & 一〇〇〇〇〇〇〇 & 一一五五〇〇〇〇〇〇少 & 二四九七一一〇〇〇〇〇〇多\\
三率 & 一〇〇 & 三三〇〇少 & 一六八九六〇多\\
\midrule
 & 一〇〇〇〇〇〇〇〇〇 & 一一五五〇〇〇〇〇〇〇〇少 & 二四九七一一〇〇〇〇〇〇〇〇多\\
 &  & 三三〇〇〇〇〇〇〇〇〇少 & 一五二四六〇〇〇〇〇〇〇〇〇多\\
 &  &  & 一六八九六〇〇〇〇〇〇〇〇多\\
\midrule
 & 十率 & 十二率 & 十四率\\
 & 一〇〇〇〇〇〇〇〇〇 & 一四八五〇〇〇〇〇〇〇〇少 & 四一九〇六七〇〇〇〇〇〇〇〇多\\
 &  &  & \\
 & 四 一六 一六 一六 十率 & 四 一六 一六 一六 一六 十二率 & 四 一六 一六 一六 一六 一六 十四率\\
 & 一〇〇〇〇〇〇〇〇〇 & 五九四〇〇〇〇〇〇〇〇〇少 & 一六七六二六八〇〇〇〇〇〇〇〇多\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第三十八葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{19.92mm}>{\raggedleft\arraybackslash}p{70.54mm}}{\toprule  & \TabHead{四 一六 一六 十四率}\\[2pt]\midrule
 & 三三六三〇三六六〇〇〇〇〇〇少\\
 & 四三九二九六〇少\\
\midrule
 & 三三六三〇三六六〇〇〇〇〇〇〇〇少\\
 & 三二九六一八五二〇〇〇〇〇〇〇〇少\\
 & 七八〇五九五二〇〇〇〇〇〇〇〇少\\
 & 四三九二九六〇〇〇〇〇〇〇〇少\\
\midrule
十六率 & 七四八三七四六六〇〇〇〇〇〇〇〇少\\
 & \\
 & 四 一六 一六 一六 一六 一六 一六 十六率\\
 & 二九九三四九八六四〇〇〇〇〇〇〇〇少\\
\bottomrule}{}\hss}
\PrWith{\SAset}{}{}{又以三率率數與十率率數相乘一率除之得一千億十二率少十四率一八一五百億分多十六率六三一九八三百億分爲十二率率數依各率原分母列之得四分又四次十六分十二率之一之率數}{59.11mm}{\TabPiece{59.11mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{10.92mm}>{\raggedleft\arraybackslash}p{45.98mm}}{\toprule  & \TabHead{十率}\\[2pt]\midrule
 & 一〇〇〇〇〇〇〇〇〇\\
三率 & 一〇〇\\
\midrule
十二率 & 一〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
十二率 & 一〇〇〇〇〇〇〇〇〇〇〇\\
 & \\
 & 四 一六 一六 一六 一六 十二率\\
 & 一〇〇〇〇〇〇〇〇〇〇〇\\
\bottomrule}{}}
\TabRow{\TabPiece{164.00mm}{[卷三，第三十九葉前]}{\TabType{\SAset}{8.0}{11.4}{7.3}{0.7mm}}{>{\raggedleft\arraybackslash}p{49.73mm}>{\raggedleft\arraybackslash}p{112.87mm}}{\toprule \TabHead{四 十二率} & \TabHead{四 一六 十四率}\\[2pt]\midrule
一四八五〇〇〇〇〇〇〇〇少 & 四一九〇六七〇〇〇〇〇〇〇〇多\\
三三〇〇少 & 一六八九六〇多\\
\midrule
一四八五〇〇〇〇〇〇〇〇〇〇少 & 四一九〇六七〇〇〇〇〇〇〇〇〇〇多\\
三三〇〇〇〇〇〇〇〇〇〇〇少 & 一九六〇二〇〇〇〇〇〇〇〇〇〇〇多\\
 & 一六八九六〇〇〇〇〇〇〇〇〇〇多\\
\midrule
十四率 & 十六率\\
一八一五〇〇〇〇〇〇〇〇〇〇少 & 六三一九八三〇〇〇〇〇〇〇〇〇〇〇多 [六三一九八三〇〇〇〇〇〇〇〇〇〇多]\\
 & \\
四 一六 一六 一六 一六 一六 十四率 & 四 一六 一六 一六 一六 一六 一六 十六率\\
七二六〇〇〇〇〇〇〇〇〇〇〇少 & 二五二七九三二〇〇〇〇〇〇〇〇〇〇〇多 [二五二七九三二〇〇〇〇〇〇〇〇〇〇多]\\
\bottomrule}{}\hss}
\Or{}{}{又以三率率數與十二率率數相乘一率除之得一十兆十四率少十六率二一四五兆分爲十四率率數依各率原分母列之得四分又五次十六分十四率之一之率數}
\TabRow{\TabPiece{164.00mm}{[卷三，第三十九葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{19.92mm}>{\raggedleft\arraybackslash}p{62.67mm}>{\raggedleft\arraybackslash}p{70.36mm}}{\toprule  & \TabHead{十二率} & \TabHead{四 十四率}\\[2pt]\midrule
 & 一〇〇〇〇〇〇〇〇〇〇〇 & 一八一五〇〇〇〇〇〇〇〇〇〇少\\
三率 & 一〇〇 & 三三〇〇少\\
\midrule
十四率 & 一〇〇〇〇〇〇〇〇〇〇〇〇〇 & 一八一五〇〇〇〇〇〇〇〇〇〇〇〇少\\
 &  & 三三〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
 & 十四率 & 十六率\\
 & 一〇〇〇〇〇〇〇〇〇〇〇〇〇 & 二一四五〇〇〇〇〇〇〇〇〇〇〇〇少\\
 &  & \\
 & 四 一六 一六 一六 一六 一六 十四率 & 四 一六 一六 一六 一六 一六 一六 十六率\\
 & 一〇〇〇〇〇〇〇〇〇〇〇〇〇 & 八五八〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
\bottomrule}{}\hss}
\PrWith{\SAset}{}{}{又以三率率數與十四率率數相乘一率除之得一十兆十六率爲十六率率數依原分母列之得四分又六次十六分十六率之一之率數}{74.48mm}{\TabPiece{74.48mm}{[卷三，第四十葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{10.92mm}>{\raggedleft\arraybackslash}p{61.36mm}}{\toprule  & \TabHead{十四率}\\[2pt]\midrule
 & 一〇〇〇〇〇〇〇〇〇〇〇〇〇\\
三率 & 一〇〇\\
\midrule
十六率 & 一〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇\\
 & \\
 & 四 一六 一六 一六 一六 一六 一六 十六率\\
 & 一〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇\\
\bottomrule}{}}
\Or{}{}{此以十分弧通弦率數爲二率率數求得各率率數又依各原率原分母數取其一分之率數也乃以十分弧通弦率數之二率共數{\small 一〇}徧乘二率率數{\small 卽十分弧通弦率數}得一〇〇二率少四率一六五〇分多六率三〇〇三〇分少八率二一四五〇〇分多十率六〇七七五〇分少十二率四一九九〇〇分少十四率二二六一〇〇分少十六率二九七一六〇分爲共二率率數爲第一條}
\Or{\AtKey{oP068}}{\hyperlink{eP068}{\color{Ochre}68}}{又以十分弧通弦率數應減之四率共分數徧乘四率一分率數得四率一六五〇〇〇分少六率三二六七〇〇〇〇分多八率二七五〇八一四〇〇〇分少十率一三〇一七〇三四八〇〇〇分多十二率三八七六九二八四二六八〇〇分少十四率七七四三九二六六七〇四八〇〇分多十六率一〇七八二四九五五六六二五一二〇分爲共四率率數{\small 建功案置前所求得之第三條十分弧通弦率數十倍二率少四率一六五分多六率三〇〇三分少八率二一四五〇分多十率六〇七七五分少十二率四一九九〇分少十四率二二六一〇分少十六率二九七一六分各超一位爲百分弧通弦率數橫列第一條副以十分弧通弦率數之四率共分數一六五徧乘前所求得之四率一分率數少六率一九八〇〇〇分多八率一六六七一六〇〇分少十率七八八九一一二〇〇分多十二率二三四九六五三五九二〇分少十四率四六九三二八八八九一二〇分多十六率六五三四八四五七九七七二八分卽得此數列于第一條下以下求千分弧萬分弧通弦仿此}}
\PrWith{\SAset}{\AtKey{oP069}}{\hyperlink{eP069}{\color{Ochre}69}}{以減第一條得一〇〇二率少四率一六六六五〇分多六率三二七〇〇〇三〇分少八率二七五一〇二八五〇〇分多十率一三〇一七〇九五五七五〇分少十二率三八七六九二八八四六七〇〇分多十四率七七四三九二六六四七八七〇〇分少十六率一〇七八二四九五五六九二二二八〇分爲第二條又以十分弧通弦率數應加之六率共分數{\small 三〇〇三}徧乘六率一分率數得共六率率數以加第二條得一〇〇二率少四率一六六六五〇分多六率三三三〇〇〇〇三〇分少八率一〇一八五〇〇二八五〇〇分多十率一五〇一四八四〇七五五七五〇分少十二率一三五六二六一一六二〇四六七〇〇分多十四率八三四七七四九四一二四五九八七〇〇分少十六率三七一七四六三四九一四八六二八二二八〇分爲第三條依次累求{\small 建功案以六率共分數三〇〇三徧乘前所求得之六率一分率數少八率三三〇〇〇〇〇〇分多十率四九五六六〇〇〇〇〇分少十二率四五〇三四四四〇〇〇〇〇分多十四率二七七七二二四六〇四〇〇〇〇分少十六率一二三七五五七五二三一二〇〇〇〇分卽得第二條下之加數用加第二條得第三條數又以八率共分數二一四五〇徧乘前所求得之八率一分率數少十率四六二〇〇〇〇〇〇〇分多十二率九九八八四四〇〇〇〇〇〇分少十四率一三四五二一四六四〇〇〇〇〇〇分多十六率一二六七七七五〇五六二四〇〇〇〇〇分卽得第三條下之減數以減第三條得第四條數依次累求悉如此法以下求千分弧萬分弧通弦仿此}至第八條{\small 各率數加減號不同而算皆用加惟第六條求第七條則用減葢此條率數多少同號故也}得一〇〇二率少四率一六六六五〇分多六率三三三〇〇〇〇三〇分少八率三一六三五〇〇二八五〇〇分多十率一七四八八八八四〇七五五七五〇分少十二率六三〇八〇八一四九六二〇四六七〇〇分多十四率一五九七八八五五六六六九二四五九八七〇〇分少十六率二九九二一五四八五八三一四九六六二八二二八〇分卽百分全弧通弦率數也}{50.67mm}{\TabPiece{50.67mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{10.92mm}>{\raggedleft\arraybackslash}p{24.42mm}}{\toprule  & \TabHead{二率} & \TabHead{四 四率}\\[2pt]\midrule
第一條 & 一〇〇 & 一六五〇少\\
減 &  & 一六五〇〇〇\\
\midrule
第二條 & 一〇〇 & 一六六六五〇少\\
加 &  & \\
\midrule
第三條 & 一〇〇 & 一六六六五〇少\\
減 &  & \\
\midrule
第四條 & 一〇〇 & 一六六六五〇少\\
加 &  & \\
\midrule
第五條 & 一〇〇 & 一六六六五〇少\\
減 &  & \\
\midrule
第六條 & 一〇〇 & 一六六六五〇少\\
減 &  & \\
\midrule
第七條 & 一〇〇 & 一六六六五〇少\\
減 &  & \\
\midrule
第八條 & 一〇〇 & 一六六六五〇少\\
\bottomrule}{}}
\TabRow{\TabPiece{164.00mm}{[卷三，第四十葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.76mm}>{\raggedleft\arraybackslash}p{37.76mm}>{\raggedleft\arraybackslash}p{47.88mm}>{\raggedleft\arraybackslash}p{58.00mm}}{\toprule  & \TabHead{四 一六 六率} & \TabHead{四 一六 一六 八率} & \TabHead{四 一六 一六 一六 十率}\\[2pt]\midrule
{}[第一條] & 三〇〇三〇多 & 二一四五〇〇少 & 六〇七七五〇多\\
{}[減] & 三二六七〇〇〇〇少 & 二七五〇八一四〇〇〇多 & 一三〇一七〇三四八〇〇〇少\\
\midrule
{}[第二條] & 三二七〇〇〇三〇多 & 二七五一〇二八五〇〇少 & 一三〇一七〇九五五七五〇多\\
{}[加] & 三〇〇三〇〇〇〇〇 & 九九〇九九〇〇〇〇〇〇少 & 一四八八四六六九八〇〇〇〇〇多\\
\midrule
{}[第三條] & 三三三〇〇〇〇三〇多 & 一〇一八五〇〇二八五〇〇少 & 一五〇一四八四〇七五五七五〇多\\
{}[減] &  & 二一四五〇〇〇〇〇〇〇〇 & 九九〇九九〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第四條] & 三三三〇〇〇〇三〇多 & 三一六三五〇〇二八五〇〇少 & 一一四一一三八四〇七五五七五〇多\\
{}[加] &  &  & 六〇七七五〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第五條] & 三三三〇〇〇〇三〇多 & 三一六三五〇〇二八五〇〇少 & 一七四八八八八四〇七五五七五〇多\\
\midrule
{}[第六條] & 三三三〇〇〇〇三〇多 & 三一六三五〇〇二八五〇〇少 & 一七四八八八八四〇七五五七五〇多\\
\midrule
{}[第七條] & 三三三〇〇〇〇三〇多 & 三一六三五〇〇二八五〇〇少 & 一七四八八八八四〇七五五七五〇多\\
\midrule
{}[第八條] & 三三三〇〇〇〇三〇多 & 三一六三五〇〇二八五〇〇少 & 一七四八八八八四〇七五五七五〇多\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第四十一葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.76mm}>{\raggedleft\arraybackslash}p{67.86mm}>{\raggedleft\arraybackslash}p{77.98mm}}{\toprule  & \TabHead{四 一六 一六 一六 一六 十二率} & \TabHead{四 一六 一六 一六 一六 一六 十四率}\\[2pt]\midrule
{}[第一條] & 四一九九〇〇少 & 二二六一〇〇少\\
{}[減] & 三八七六九二八四二六八〇〇多 & 七七四三九二六六七〇四八〇〇少\\
\midrule
{}[第二條] & 三八七六九二八八四六七〇〇少 & 七七四三九二六六四七八七〇〇多\\
{}[加] & 一三五二三八四二三三二〇〇〇〇〇少 & 八三四〇〇〇五四八五八一二〇〇〇〇多\\
\midrule
{}[第三條] & 一三五六二六一一六二〇四六七〇〇少 & 八三四七七四九四一二四五九八七〇〇多\\
{}[減] & 二一四二五二〇三八〇〇〇〇〇〇〇〇多 & 二八八五四八五四〇二八〇〇〇〇〇〇〇〇少\\
\midrule
{}[第四條] & 二二七八一四六四九六二〇四六七〇〇少 & 二九六八九六二八九六九二四五九八七〇〇多\\
{}[加] & 三六一〇〇三五〇〇〇〇〇〇〇〇〇〇少 & 一〇一八七五一八七七〇〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第五條] & 五八八八一八一四九六二〇四六七〇〇少 & 一三一五六四八一六六六九二四五九八七〇〇多\\
{}[減] & 四一九九〇〇〇〇〇〇〇〇〇〇〇〇 & 三〇四八四七四〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第六條] & 六三〇八〇八一四九六二〇四六七〇〇少 & 一六二〇四九五五六六六九二四五九八七〇〇多\\
{}[減] &  & 二二六一〇〇〇〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第七條] & 六三〇八〇八一四九六二〇四六七〇〇少 & 一五九七八八五五六六六九二四五九八七〇〇多\\
\midrule
{}[第八條] & 六三〇八〇八一四九六二〇四六七〇〇少 & 一五九七八八五五六六六九二四五九八七〇〇多\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第四十一葉後]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.68mm}>{\raggedleft\arraybackslash}p{149.52mm}}{\toprule  & \TabHead{四 一六 一六 一六 一六 一六 一六 十六率}\\[2pt]\midrule
{}[第一條] & 二九七一六〇少\\
{}[減] & 一〇七八二四九五五六六二五一二〇多\\
\midrule
{}[第二條] & 一〇七八二四九五五六九二二二八〇少\\
{}[加] & 三七一六三八五二四一九二九三六〇〇〇〇少\\
\midrule
{}[第三條] & 三七一七四六三四九一四八六二八二二八〇少\\
{}[減] & 二七一九三七七四九五六三四八〇〇〇〇〇〇〇多\\
\midrule
{}[第四條] & 二七五六五五二一三〇五四九六六二八二二八〇少\\
{}[加] & 一八一九二九八七九八四六〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第五條] & 二〇九四九五四〇一一五一四九六六二八二二八〇少\\
{}[減] & 一〇六一四七八六四六八〇〇〇〇〇〇〇〇〇〇〇少 [一〇六一四七八六四六八〇〇〇〇〇〇〇〇〇〇〇多]\\
\midrule
{}[第六條] & 三一五六四三二六五八三一四九六六二八二二八〇少\\
{}[減] & 一九三九九三八〇〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第七條] & 二九六二四三八八五八三一四九六六二八二二八〇少\\
{}[減] & 二九七一六〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第八條] & 二九九二一五四八五八三一四九六六二八二二八〇少\\
\bottomrule}{}\hss}
\Or{\AtKey{oP070}}{\hyperlink{eP070}{\color{Ochre}70}}{設圜半徑爲連比例第一率一分弧通弦爲連比例第二率有十分全弧通弦率數百分全弧通弦率數{\small 皆見前題所得}求千分{\small 十分百分相乘之數}全弧通弦率數幾何法以圜半徑爲連比例第一率十分弧通弦率數爲連比例第二率求得第四率第六率至第十六率各率率數{\small 見前}次以百分全弧通弦各率共數徧乘十分全弧通弦各率諸數{\small 同上}逐條加減之卽得全弧通弦率數葢以十分全弧爲一分弧以千分全弧爲百分全弧立算也{\small 若以百分全弧爲一分弧千分全弧爲十分弧其理亦同}其圖解步法俱與前同茲不復詳惟載逐條加減之數于後以備參考}
\Or{\AtKey{oP071}}{\hyperlink{eP071}{\color{Ochre}71}}{{\small 建功案前求百分弧用第三條十分弧通弦率數各超一位爲百分弧通弦率數今求千分弧則仍用十分弧通弦率數各超二位爲千分弧通弦率數橫列第一條乃以前所求得第八條百分弧通弦率數之四率共分數一六六六五〇徧乘四率一分率數爲第一條下之減數以六率共分數三三三〇〇〇〇三〇徧乘六率一分率數爲第二條下之加數悉如前求百分弧依次累求}}
\TabRow{\TabPiece{164.00mm}{[卷三，第四十三葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{18.32mm}>{\raggedleft\arraybackslash}p{38.57mm}>{\raggedleft\arraybackslash}p{89.59mm}}{\toprule  & \TabHead{二率} & \TabHead{四 四率} & \TabHead{四 一六 六率}\\[2pt]\midrule
第一條 & 一〇〇〇 & 一六五〇〇少 & 三〇〇三〇〇多\\
減 &  & 一六六六五〇〇〇〇 & 三二九九六七〇〇〇〇〇多 [三二九九六七〇〇〇〇〇少]\\
\midrule
第二條 & 一〇〇〇 & 一六六六六六五〇〇少 & 三二九九七〇〇〇三〇〇多\\
加 &  &  & 三三三〇〇〇〇三〇〇〇〇〇〇\\
\midrule
第三條 & 一〇〇〇 & 一六六六六六五〇〇少 & 三三三三三〇〇〇〇〇〇三〇〇多\\
減 &  &  & \\
\midrule
第四條 & 一〇〇〇 & 一六六六六六五〇〇少 & 三三三三三〇〇〇〇〇〇三〇〇多\\
加 &  &  & \\
\midrule
第五條 & 一〇〇〇 & 一六六六六六五〇〇少 & 三三三三三〇〇〇〇〇〇三〇〇多\\
減 &  &  & \\
\midrule
第六條 & 一〇〇〇 & 一六六六六六五〇〇少 & 三三三三三〇〇〇〇〇〇三〇〇多\\
加 &  &  & \\
\midrule
第七條 & 一〇〇〇 & 一六六六六六五〇〇少 & 三三三三三〇〇〇〇〇〇三〇〇多\\
減 &  &  & \\
\midrule
第八條 & 一〇〇〇 & 一六六六六六五〇〇少 & 三三三三三〇〇〇〇〇〇三〇〇多\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第四十四葉前]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.68mm}>{\centering\arraybackslash}p{66.12mm}>{\centering\arraybackslash}p{81.59mm}}{\toprule  & \TabHead{四 一六 一六 八率} & \TabHead{四 一六 一六 一六 十率}\\[2pt]\midrule
{}[第一條] & 二一四五〇〇〇少 & 六〇七七五〇〇多\\
{}[減] & 二七七八三二二一四〇〇〇〇多 & 一三一四七二〇五一四八〇〇〇〇少\\
\midrule
{}[第二條] & 二七七八三二四二八五〇〇〇少 & 一三一四七二〇五七五五七五〇〇多\\
{}[加] & 一〇九八九〇〇〇九九〇〇〇〇〇〇〇少 & 一六五〇五四七九四八六九八〇〇〇〇〇〇多\\
\midrule
{}[第三條] & 一〇九九一七七九三一四二八五〇〇〇少 & 一六五〇六七九四二〇七五五五五七五〇〇多\\
{}[減] & 三一六三五〇〇二八五〇〇〇〇〇〇〇〇〇 & 一四六一五三七一三一六七〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第四條] & 三一七四四九二〇六四三一四二八五〇〇〇少 & 一四六三一八七八一一〇九〇七五五五五七五〇〇多\\
{}[加] &  & 一七四八八八八四〇七五五七五〇〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第五條] & 三一七四四九二〇六四三一四二八五〇〇〇少 & 一七六三五二〇二八五六六八四〇七五五五五七五〇〇多\\
\midrule
{}[第六條] & 三一七四四九二〇六四三一四二八五〇〇〇少 & 一七六三五二〇二八五六六八四〇七五五五五七五〇〇多\\
\midrule
{}[第七條] & 三一七四四九二〇六四三一四二八五〇〇〇少 & 一七六三五二〇二八五六六八四〇七五五五五七五〇〇多\\
\midrule
{}[第八條] & 三一七四四九二〇六四三一四二八五〇〇〇少 & 一七六三五二〇二八五六六八四〇七五五五五七五〇〇多\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第四十四葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.76mm}>{\raggedleft\arraybackslash}p{107.66mm}}{\toprule  & \TabHead{四 一六 一六 一六 一六 一六 十二率 [四 一六 一六 一六 一六 十二率]}\\[2pt]\midrule
{}[第一條] & 四一九九〇〇〇少\\
{}[減] & 三九一五六九七七一一〇六八〇〇〇多\\
\midrule
{}[第二條] & 三九一五六九七七一五二六七〇〇〇少\\
{}[加] & 一四九九六四六九八七一〇三三二〇〇〇〇〇〇少\\
\midrule
{}[第三條] & 一四九九六八六一四四〇八〇四七二六七〇〇〇少\\
{}[減] & 三一五九八四三二七八六七〇五四〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第四條] & 三一六一三四二九六四八一四六二〇四七二六七〇〇〇少\\
{}[加] & 一〇三八八三九七一四〇八九一五五〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第五條] & 一〇四二〇〇一〇五七〇五三九六九六二〇四七二六七〇〇〇少\\
{}[減] & 六三〇八〇八一四九六二〇四六七〇〇〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第六條] & 六四一二二八一六〇一九一〇〇六六九六二〇四七二六七〇〇〇少\\
\midrule
{}[第七條] & 六四一二二八一六〇一九一〇〇六六九六二〇四七二六七〇〇〇少\\
\midrule
{}[第八條] & 六四一二二八一六〇一九一〇〇六六九六二〇四七二六七〇〇〇少\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第四十五葉前]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.75mm}>{\raggedleft\arraybackslash}p{152.15mm}}{\toprule  & \TabHead{四 一六 一六 一六 一六 一六 十四率}\\[2pt]\midrule
{}[第一條] & 二二六一〇〇〇少\\
{}[減] & 七八二一三六五九三七一八四八〇〇〇少\\
\midrule
{}[第二條] & 七八二一三六五九三六九五八七〇〇〇多\\
{}[加] & 九二四八一五八七六四四八七三八一二〇〇〇〇〇多\\
\midrule
{}[第三條] & 九二四八二三六九七八一四六七五〇七八七〇〇〇多\\
{}[減] & 四二五五五八六八九七〇二六一七二四〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第四條] & 四二五六五一一七二〇七二三九八七〇七五〇七八七〇〇〇多\\
{}[加] & 二九三一六〇五六七三一五九五九五四一〇〇〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第五條] & 二九三五八六二一八四八八〇三一九三九七〇七五〇七八七〇〇〇多\\
{}[減] & 四五七九六六七一六六二四四五九〇四二〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第六條] & 四六〇九〇二五七八八〇九三三九三六一三九七〇七五〇七八七〇〇〇少 [四六〇九〇二五七八八〇九三三九三六一三九七〇七五〇七八七〇〇〇多]\\
{}[加] & 一五九七八八五五六六六九二四五九八七〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第七條] & 一六四三九七五八二四五七三三九三八〇六一三九七〇七五〇七八七〇〇〇多\\
\midrule
{}[第八條] & 一六四三九七五八二四五七三三九三八〇六一三九七〇七五〇七八七〇〇〇多\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第四十五葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.76mm}>{\raggedleft\arraybackslash}p{138.03mm}}{\toprule  & \TabHead{四 一六 一六 一六 一六 一六 一六 十六率}\\[2pt]\midrule
{}[第一條] & 二九七一六〇〇少\\
{}[減] & 一〇八九〇三二〇五二一九一三七一二〇〇多\\
\midrule
{}[第二條] & 一〇八九〇三二〇五二一九四三四二八〇〇少\\
{}[加] & 四一二一〇六六九二三二五六八五六九三六〇〇〇〇〇少\\
\midrule
{}[第三條] & 四一二一〇七七八一三五七七三七八八七九四二八〇〇少\\
{}[減] & 四〇一〇六〇六七五一七三一一三一〇二八四〇〇〇〇〇〇〇〇多\\
\midrule
{}[第四條] & 四〇一一〇一八八五九五一二四八八七六六二八七九四二八〇〇少\\
{}[加] & 五二三五二九五〇六九五三五一四一九七一八〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第五條] & 五二三九三〇六〇八八三九四六五四四六〇五六六二八七九四二八〇〇少\\
{}[減] & 一五九四六四〇一〇七二八六三六六三八四二四四〇〇〇〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第六條] & 一五九九八七九四一三三七四七六一〇三八七〇四五六六二八七九四二八〇〇少\\
{}[加] & 一三七〇九八五八一六二二二一三〇五六八四六〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第七條] & 一三八六九八四六一〇三五五八七八一七八八四七〇四五六六二八七九四二八〇〇少\\
{}[減] & 二九九二一五四八五八三一四九六六二八二二八〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第八條] & 三一三〇八五三三一九三五〇五五四一〇〇一六四七〇四五六六二八七九四二八〇〇少\\
\bottomrule}{}\hss}
\Or{}{}{右第八條所得卽千分全弧通弦之率數也}
\PrWith{\SAset}{\AtKey{oP072}}{\hyperlink{eP072}{\color{Ochre}72}}{設圜半徑爲連比例第一率一分弧通弦爲連比例第二率有十分全弧通弦率數千分全弧通弦率數{\small 並見前題所得}求萬分{\small 十分千分相乘之數}全弧通弦率數幾何法以十分弧爲一分弧以萬分全弧爲千分全弧立算列式如左{\small 建功案以十分弧通弦率數各超三位爲萬分弧通弦率數橫列第一條乃以前所求得第八條千分弧通弦率數之四率共分數一六六六六六五〇〇徧乘四率一分率數爲第一條下之減數餘悉如前}}{77.66mm}{\TabPiece{77.66mm}{[卷三，第四十六葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{17.67mm}>{\raggedleft\arraybackslash}p{44.67mm}}{\toprule  & \TabHead{二率} & \TabHead{四 四率}\\[2pt]\midrule
第一條 & 一〇〇〇〇 & 一六五〇〇〇少\\
減 &  & 一六六六六六五〇〇〇〇〇\\
\midrule
第二條 & 一〇〇〇〇 & 一六六六六六六六五〇〇〇少\\
加 &  & \\
\midrule
第三條 & 一〇〇〇〇 & 一六六六六六六六五〇〇〇少\\
減 &  & \\
\midrule
第四條 & 一〇〇〇〇 & 一六六六六六六六五〇〇〇少\\
加 &  & \\
\midrule
第五條 & 一〇〇〇〇 & 一六六六六六六六五〇〇〇少\\
減 &  & \\
\midrule
第六條 & 一〇〇〇〇 & 一六六六六六六六五〇〇〇少\\
加 &  & \\
\midrule
第七條 & 一〇〇〇〇 & 一六六六六六六六五〇〇〇少\\
減 &  & \\
\midrule
第八條 & 一〇〇〇〇 & 一六六六六六六六五〇〇〇少\\
\bottomrule}{}}
\TabRow{\TabPiece{164.00mm}{[卷三，第四十六葉後]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.68mm}>{\centering\arraybackslash}p{63.03mm}>{\centering\arraybackslash}p{84.68mm}}{\toprule  & \TabHead{四 一六 六率} & \TabHead{四 一六 一六 八率}\\[2pt]\midrule
{}[第一條] & 三〇〇三〇〇〇多 & 二一四五〇〇〇〇少\\
{}[減] & 三二九九九九六七〇〇〇〇〇〇少 & 二七七八五九七二二一四〇〇〇〇〇多\\
\midrule
{}[第二條] & 三二九九九九七〇〇〇三〇〇〇多 & 二七七八五九七二四二八五〇〇〇〇少\\
{}[加] & 三三三三三〇〇〇〇〇〇三〇〇〇〇〇〇〇 & 一〇九九九八九〇〇〇〇〇九九〇〇〇〇〇〇〇〇少\\
\midrule
{}[第三條] & 三三三三三三三〇〇〇〇〇〇〇〇三〇〇〇多 & 一〇九九九九一七七八六〇七一四二八五〇〇〇〇少\\
{}[減] &  & 三一七四四九二〇六四三一四二八五〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第四條] & 三三三三三三三〇〇〇〇〇〇〇〇三〇〇〇多 & 三一七四六〇二〇六三四九二一四五七一四二八五〇〇〇〇少\\
\midrule
{}[第五條] & 三三三三三三三〇〇〇〇〇〇〇〇三〇〇〇多 & 三一七四六〇二〇六三四九二一四五七一四二八五〇〇〇〇少\\
\midrule
{}[第六條] & 三三三三三三三〇〇〇〇〇〇〇〇三〇〇〇多 & 三一七四六〇二〇六三四九二一四五七一四二八五〇〇〇〇少\\
\midrule
{}[第七條] & 三三三三三三三〇〇〇〇〇〇〇〇三〇〇〇多 & 三一七四六〇二〇六三四九二一四五七一四二八五〇〇〇〇少\\
\midrule
{}[第八條] & 三三三三三三三〇〇〇〇〇〇〇〇三〇〇〇多 & 三一七四六〇二〇六三四九二一四五七一四二八五〇〇〇〇少\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第四十七葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.76mm}>{\raggedleft\arraybackslash}p{124.53mm}}{\toprule  & \TabHead{四 一六 一六 一六 十率}\\[2pt]\midrule
{}[第一條] & 六〇七七五〇〇〇多\\
{}[減] & 一三一四八五〇六八五一四八〇〇〇〇〇少\\
\midrule
{}[第二條] & 一三一四八五〇六八五七五五七五〇〇〇多\\
{}[加] & 一六五二一八三四七八〇一四八六九八〇〇〇〇〇〇〇多\\
\midrule
{}[第三條] & 一六五二一八四七九二八六五五五五五五五七五〇〇〇多\\
{}[減] & 一四六六六一五三三三七一三一九九六七〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第四條] & 一四六六六三一八五五五六一一二八三二五五五五五五七五〇〇〇多\\
{}[加] & 一七六三五二〇二八五六六八四〇七五五五五七五〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第五條] & 一七六三六六六九四八八五三九六三六六八四〇七五五五五五五七五〇〇〇多\\
\midrule
{}[第六條] & 一七六三六六六九四八八五三九六三六六八四〇七五五五五五五七五〇〇〇多\\
\midrule
{}[第七條] & 一七六三六六六九四八八五三九六三六六八四〇七五五五五五五七五〇〇〇多\\
\midrule
{}[第八條] & 一七六三六六六九四八八五三九六三六六八四〇七五五五五五五七五〇〇〇多\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第四十七葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.76mm}>{\raggedleft\arraybackslash}p{144.78mm}}{\toprule  & \TabHead{四 一六 一六 一六 一六 十二率}\\[2pt]\midrule
{}[第一條] & 四一九九〇〇〇〇少\\
{}[減] & 三九一六〇八五四〇三九一〇六八〇〇〇〇多\\
\midrule
{}[第二條] & 三九一六〇八五四〇三九五二六七〇〇〇〇少\\
{}[加] & 一五〇一一三二九八八五三三五一〇三三二〇〇〇〇〇〇〇少\\
\midrule
{}[第三條] & 一五〇一一三三三八〇一四二〇五〇七二七二六七〇〇〇〇少\\
{}[減] & 三一七〇八二二三五一四八七九三七六八六五四〇〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第四條] & 三一七〇八三七三六二八二一七三九一〇七〇四七二七二六七〇〇〇〇少\\
{}[加] & 一〇四七五三一〇四九六八七〇三四〇八八〇一一五五〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第五條] & 一〇四七五六二七五八〇六〇六六二三〇五四〇二六二〇四七二七二六七〇〇〇〇少\\
{}[減] & 六四一二二八一六〇一九一〇〇六六九六二〇四七二六七〇〇〇〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第六條] & 六四一三三二九一六四六六八一二七六二四三五二六六九六二〇四七二七二六七〇〇〇〇少\\
\midrule
{}[第七條] & 六四一三三二九一六四六六八一二七六二四三五二六六九六二〇四七二七二六七〇〇〇〇少\\
\midrule
{}[第八條] & 六四一三三二九一六四六六八一二七六二四三五二六六九六二〇四七二七二六七〇〇〇〇少\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第四十八葉前]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.66mm}>{\centering\arraybackslash}p{152.24mm}}{\toprule  & \TabHead{四 一六 一六 一六 一六 一六 十四率}\\[2pt]\midrule
{}[第一條] & 二二六一〇〇〇〇少\\
{}[減] & 七八二二一四〇三二九八五一八四八〇〇〇〇少\\
\midrule
{}[第二條] & 七八二二一四〇三二九八四九五八七〇〇〇〇多\\
{}[加] & 九二五七三二二七七二五九六五一六七三八一二〇〇〇〇〇〇多\\
\midrule
{}[第三條] & 九二五七三二三五五四八一〇五四九七二三〇七八七〇〇〇〇多\\
{}[減] & 四二七〇三七三一九九四七九三九七七四三一三二四〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第四條] & 四二七〇三八二四五六八〇二九五二五五三六八二一二三〇七八七〇〇〇〇多\\
{}[加] & 二九五六一三二六二二二一六八一〇一九六三六八五九四一〇〇〇〇〇〇〇〇〇〇〇〇少 [二九五六一三二六二二二一六八一〇一九六三六八五九四一〇〇〇〇〇〇〇〇〇〇〇〇多]\\
\midrule
{}[第五條] & 二九五六一七五三二六〇四一三七八二二五八九四一三〇九二一二三〇七八七〇〇〇〇多\\
{}[減] & 四六五五三一六四四二九八六七〇八六一四四四六三一五八四二〇〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第六條] & 四六五五六一二〇六〇五一九三一二七五二二六八九〇五二五五〇九二一二三〇七八七〇〇〇〇多\\
{}[加] & 一六四三九七五八二四五七三三九三八〇六一三九七〇七五〇七八七〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第七條] & 一六四四四四一三八五七七九四四五七三七四一四九三四三九八三九五五〇九二一二三〇七八七〇〇〇〇多\\
\midrule
{}[第八條] & 一六四四四四一三八五七七九四四五七三七四一四九三四三九八三九五五〇九二一二三〇七八七〇〇〇〇多\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第四十八葉後]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.62mm}>{\centering\arraybackslash}p{152.28mm}}{\toprule  & \TabHead{四 一六 一六 一六 一六 一六 一六 十六率}\\[2pt]\midrule
{}[第一條] & 二九七一六〇〇〇少\\
{}[減] & 一〇八九一三九八七七一四七〇三三七一二〇〇〇多\\
\midrule
{}[第二條] & 一〇八九一三九八七七一四七〇六三四二八〇〇〇少\\
{}[加] & 四一二五一五〇四九一八五三〇二二七二五六九三六〇〇〇〇〇〇少\\
\midrule
{}[第三條] & 四一二五一五〇六〇〇七六七〇一〇四四〇三九九九四二八〇〇〇少\\
{}[減] & 四〇二四五四一八五五三六九四七六三六二九一〇三八八四〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第四條] & 四〇二四五四五九八〇五二〇〇七七一二九九二〇八二八七九九九四二八〇〇〇少\\
{}[加] & 五二七九〇九五五七六七六〇七八九五〇八五七九四八六九一八〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第五條] & 五二七九一三五八二二二二〇五九四七〇九三五〇七八六一二六二八七九九九四二八〇〇〇少\\
{}[減] & 一六二〇九八一一八五四四七九七一九三九五五〇二〇七一七六一八四四〇〇〇〇〇〇〇〇〇〇〇〇〇少 [一六二〇九八一一八五四四七九七一九三九五五〇二〇七一七六一八四四〇〇〇〇〇〇〇〇〇〇〇〇〇多]\\
\midrule
{}[第六條] & 一六二一〇三三九七六八〇六一九四一四五四九七三〇〇六八四〇四五六六二八七九九九四二八〇〇〇少\\
{}[加] & 一四一〇五三一二五七四八三九七一八八五六六七八六九〇四一七五二四六〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第七條] & 一四一〇六九三三六〇八八一六五二五〇五〇八二四一八七七一八二〇八六四五六六二八七九九九四二八〇〇〇少\\
{}[減] & 三一三〇八五三三一九三五〇五五四一〇〇一六四七〇四五六六二八七九四二八〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第八條] & 三一三二二六四〇一二七一一四三五七五二六六九七八六九八五〇五九七六三六六四五六六二八七九九九四二八〇〇〇少\\
\bottomrule}{}\hss}
\Or{\AtKey{oP073}}{\hyperlink{eP073}{\color{Ochre}73}}{右第八條所得卽萬分全弧通弦之率數也}
\Or{\AtKey{oP074}}{\hyperlink{eP074}{\color{Ochre}74}}{弧背求通弦率數法解弧圜線也弦直線也二者不同類也不同類雖析之至于無窮不可以一之也然則終不可相求乎非也弧與弦雖不可以一之苟析之至于無窮則所以不可一之故見矣得其不可一之故卽可因理以立法是又未嘗不可以一之也何爲而不可相求乎今取百分千分萬分弧通弦率數比例相較而得弧背求通弦之率數其法旣確然無疑而其數視求各分弧通弦率數轉爲簡易于此見數理自然之變化誠非人之智力所能測也其法詳著于後法以百分千分萬分弧共二率數爲二率{\small 百分弧以一百爲一率千分萬分弧以一千一萬各爲二率}以求各率分數求四率分數以百分弧二率共數一百自乘得一萬爲三率數{\small 連比例二率自乘一率除之得三率今二率爲一百一率仍爲一一除實得原數故二率自乘卽得三率數也四率仿此}再乘得一百萬爲四率數爲實置百分弧四率分數{\small 四分四率之一六六六五〇}四歸之{\small 得四一六六二小餘五}爲應減四率數爲法法除實得二十四{\small 〇〇二四不盡}是全四率爲應減四率之二十四倍有餘應減四率爲全四率二十四分之一不足也次以千分弧二率共數一千自乘得一百萬爲三率數再乘得十億爲四率數爲實置千分弧四率分數{\small 四分四率之一六六六六六五〇〇}四歸之{\small 得四一六六六六二五〇〇}爲應減四率數爲法法除實得二十四分{\small 〇〇〇〇二四不盡}是全四率亦爲應減四率之二十四倍有餘應減四率亦爲全四率二十四分之一不足但有餘不足之差較百分弧則微耳次以萬分弧二率共數一萬自乘得一億爲三率再乘得一兆爲四率數爲實置萬分弧四率分數{\small 一六六六六六六六五〇〇〇}四歸之{\small 得四一六六六六六六二五〇}爲應減四率分數爲法法除實得二十四分{\small 〇〇〇〇〇〇二四不盡}是全四率仍爲應減四率之二十四倍有餘應減四率仍爲全四率二十四分之一不足但差數較千分弧愈微耳}
\PrWith{\SAset}{\AtKey{oP075}}{\hyperlink{eP075}{\color{Ochre}75}}{夫二十四分之數不改惟奇零之差逼弧愈近則愈微若徑以弧背爲二率則奇零必盡而爲二十四分整數矣爰定弧背求通弦應減之四率爲二十四分之一焉}{35.81mm}{\TabPiece{35.81mm}{[卷三，第五十葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{13.73mm}}{\toprule \TabHead{二率} & \TabHead{二四 四率}\\[2pt]\midrule
一 & 一減\\
\bottomrule}{}}
\Or{}{}{葢累求而奇零不盡者此弧線直線之所以不可一也去奇零而用整分者因其不可一而得其所以可一也次求六率分數以百分弧四率數{\small 前四歸四率分數所得四一六六二小餘五}與三率一萬相乘得六率數{\small 四一六六二五〇〇〇}爲實置百分弧六率共分數{\small 三三三〇〇〇〇三〇}以第一分母四歸之又以第二分母十六除之得數{\small 五二〇三一二五小餘不用}爲應加六率數爲法法除實得八十分{\small 〇七不盡}又捷法置原四率共分數{\small 一六六六五〇}以三率一萬乘之得六率分數{\small 一六六六五〇〇〇〇〇}爲實置六率共分數以第二分母十六除之得數{\small 二〇八一二五〇一小餘不用}爲應加六率分數{\small 與四率同母}爲法法除實得數同前{\small 第一分母數四兩率所同故法實各省一除而得數無異後俱用此法若分母同二三次或四五次者皆仿此}是以應減四率分數求得六率分數爲應加六率分數之八十倍有餘而應加六率分數爲應減四率分數求得六率分數八十分之一不足也{\small 後同}次置千分弧四率共分數{\small 一六六六六六五〇〇}以三率百萬乘之得六率分數{\small 一六六六六六五空八位}爲實置六率共分數{\small 三三三三三〇〇〇〇〇〇三〇〇}以第二分母十六除之得數{\small 二〇八三三一二五〇〇〇一八}爲應加六率分數{\small 與前率同母後仿此}爲法法除實得八十分{\small 〇〇〇七不盡}次置萬分弧四率共分數{\small 一六六六六六六六五〇〇〇}以三率一億乘之得六率分數{\small 一六六六六六六六五空十一位}爲實置六率共分數{\small 三三三三三三三〇〇〇〇〇〇〇〇三〇〇〇}以第二分母十六除之得數{\small 二〇八三三三三一二五〇〇〇〇〇一八七}爲應加六率分數爲法法除實得八十分{\small 〇〇〇〇〇七不盡}}
\PrWith{\SAset}{\AtKey{oP076}}{\hyperlink{eP076}{\color{Ochre}76}}{是八十分之數不改而奇零之差愈推愈微爰定弧背求通弦應加之六率爲二十四分之一又八十分一分之一焉{\small 四率分數求得六率分數已爲二十四分之一六率分數取應加分數又爲八十分之一故應加六率爲全六率二十四分之一又八十分一分之一焉}}{45.60mm}{\TabPiece{45.60mm}{[卷三，第五十二葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{13.73mm}>{\raggedleft\arraybackslash}p{20.62mm}}{\toprule \TabHead{二率} & \TabHead{二四 四率} & \TabHead{二四 八〇 六率}\\[2pt]\midrule
一 & 一減 & 一加\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{求八率分數置百分弧六率共分數{\small 見前}以三率一萬乘之得八率分數{\small 三三三〇〇〇〇三〇截去末四位便算}爲實置八率共分數{\small 三一六三五〇二截去末四位}以第三分母{\small 第一第二分母兩率俱同}十六除之得數{\small 一九七七一八八}爲應減八率分數爲法法除實得一百六十八分{\small 四二不盡}次置千分弧六率共分數以三率百萬乘之得八率分數{\small 三三三三三〇〇〇〇〇〇三〇〇截去末六位}爲實置八率共分數{\small 三一七四四九二〇六四三一四截去末六位}以第三分母十六除之得數{\small 一九八四〇五七五四〇一九}爲應減八率分數爲法法除實得一百六十八分{\small 〇〇四二不盡}次置萬分弧六率共分數以三率一億乘之得八率分數{\small 三三三三三三三〇〇〇〇〇〇〇〇截去末十二位}爲實置八率共分數{\small 三一七四六〇二〇六三四九二一截去末十二位}以第三分母十六除之得數{\small 一九八四一二六二八九六八二}爲應減八率分數爲法法除實得一百六十八分{\small 〇〇〇〇四二不盡}是一百六十八分之數不改而奇零之差愈推愈微爰定弧背求通弦應減之八率爲二十四分之一又八十分一分之一又一百六十八分一分之一焉{\small 六率分數求得八率分數爲二十四分之一又八十分一分之一八率分數取應減分數又爲一百六十八分之一故應減八率分數爲全八率二十四分之一又八十分一分之一又一百六十八分一分之一後仿此}}{78.32mm}{\TabPiece{78.32mm}{[卷三，第五十三葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{13.73mm}>{\raggedleft\arraybackslash}p{20.62mm}>{\raggedleft\arraybackslash}p{30.53mm}}{\toprule \TabHead{二率} & \TabHead{二四 四率} & \TabHead{二四 八〇 六率} & \TabHead{二四 八〇 一六八 八率}\\[2pt]\midrule
一 & 一減 & 一加 & 一減\\
\bottomrule}{}}
\Or{}{}{求十率分數置百分弧八率共分數以三率一萬乘之得十率分數{\small 三一六三五〇〇二八五〇〇截去末四位}爲實置十率共分數{\small 一七四八八八八四〇七五截去末四位}以第四分母數十六除之得數{\small 一〇九三〇五五二五四}爲應加十率分數爲法法除實得二百八十九分{\small 四一不盡自十率後所得分數奇零之差百分弧尙差至單位千分弧則皆在單位下矣}}
\Or{\AtKey{oP077}}{\hyperlink{eP077}{\color{Ochre}77}}{次置千分弧八率共分數以三率一百萬乘之得十率分數{\small 三一七四四九二〇六四三一截去末十三位}爲實置十率共分數{\small 一七六三五二〇二八五六截去末十三位}以第四分母十六除之得數{\small 一一〇二二〇〇一七八}爲應加十率分數爲法法除實得二百八十八分{\small 〇一四不盡}次置萬分弧八率共分數以三率一億乘之得十率分數{\small 三一七四六〇二〇六三四九二一截去末二十位}爲實置十率共分數{\small 一七六三六六六九四八八五三截去末二十位}以第四分母十六除之得數{\small 一一〇二二九一八四三〇三}爲應加十率分數爲法法除實得二百八十八分{\small 〇〇〇一四不盡}是二百八十八分之數不改而奇零之差愈推愈微爰定弧背求通弦應加之十率爲二十四分之一又八十分一分之一又一百六十八分一分之一又二百八十八分一分之一焉}
\TabRow{\TabPiece{164.00mm}{[卷三，第五十四葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{15.45mm}>{\raggedleft\arraybackslash}p{22.34mm}>{\raggedleft\arraybackslash}p{29.23mm}>{\raggedleft\arraybackslash}p{39.14mm}>{\raggedleft\arraybackslash}p{49.04mm}}{\toprule \TabHead{二率} & \TabHead{二四 四率} & \TabHead{二四 八〇 六率} & \TabHead{二四 八〇 一六八 八率} & \TabHead{二四 八〇 一六八 二八八 十率}\\[2pt]\midrule
一 & 一減 & 一加 & 一減 & 一加\\
\bottomrule}{}\hss}
\Or{}{}{求十二率分數置百分弧十率共分數以三率一萬乘之得十二率分數{\small 一七四八八八八四〇七五截去末八位}爲實置十二率共分數{\small 六三〇八〇八一四九截去末八位}以第五分母數十六除之得數{\small 三九四二五五〇九}爲應減十二率分數爲法法除實得四百四十三分{\small 五九不盡}次置千分弧十率共分數以三率一百萬乘之得十二率分數{\small 一七六三五二〇二八五六六八四截去末十六位}爲實置十二率共分數{\small 六四一二二八一六〇一九一截去末十六位}以第五分母數十六除之得數{\small 四〇〇七六七六〇〇一一}爲應減十二率分數爲法法除實得四百四十分{\small 〇三五不盡}次置萬分弧十率共分數以三率一億乘之得數{\small 一七六三六六六九四八八五三九六三截去末二十五位}爲實置十二率共分數{\small 六四一三三二九一六四六六八一截去末二十五位}以第五分母十六除之得數{\small 四〇〇八三三〇七二七九一七}爲應減十二率分數爲法法除實得四百四十分{\small 〇〇〇三五不盡}}
\Or{\AtKey{oP078}}{\hyperlink{eP078}{\color{Ochre}78}}{是四百四十分之數不改而奇零之差愈推愈微爰定弧背求通弦應減之十二率爲二十四分之一又八十分一分之一又一百六十八分一分之一又二百八十八分一分之一又四百四十分一分之一焉}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第五十五葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{13.05mm}>{\raggedleft\arraybackslash}p{19.18mm}>{\raggedleft\arraybackslash}p{28.26mm}>{\raggedleft\arraybackslash}p{37.08mm}>{\raggedleft\arraybackslash}p{48.59mm}}{\toprule \TabHead{二率} & \TabHead{二四 四率} & \TabHead{二四 八〇 六率} & \TabHead{二四 八〇 一六八 八率} & \TabHead{二四 八〇 一六八 二八八 十率} & \TabHead{二四 八〇 一六八 二八八 四四〇 十二率}\\[2pt]\midrule
一 & 一減 & 一加 & 一減 & 一加 & 一減\\
\bottomrule}{}\hss}
\Or{}{}{求十四率分數置百分弧十二率共分數以三率一萬乘之得十四率分數{\small 六三〇八〇八一四九六二〇四截去末八位}爲實置十四率共分數{\small 一五九七八八五五六六六九截去末八位}以第六分母十六除之得數{\small 九九八六七八四七九一}爲應加十四率分數爲法法除實得六百三十一分{\small 六四不盡}次置千分弧十二率共數以三率一百萬乘之得十四率分數{\small 六四一二二八一六〇一九一〇〇截去末二十位}爲實置十四率共分數{\small 一六四三九七五八二四五七三截去末二十位}以第六分母十六除之得數{\small 一〇二七四八四八九〇三五}爲應加十四率分數爲法法除實得六百二十四分{\small 〇七五不盡}次置萬分弧十二率共分數以三率一億乘之得數{\small 六四一三三二九一六四六六八一二七六截去末三十位}爲實置十四率共分數{\small 一六四四四四一三八五七七九四四五截去末三十位}以第六分母十六除之得數{\small 一〇二七七七五八六六一一二一五}爲應加十四率分數爲法法除實得六百二十四分{\small 〇〇〇七五不盡}是六百二十四分之數不改而奇零之差愈推愈微爰定弧背求通弦應加之十四率爲二十四分之一又八十分一分之一又一百六十八分一分之一又二百八十八分一分之一又四百四十分一分之一又六百二十四分一分之一焉}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第五十六葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{10.35mm}>{\raggedleft\arraybackslash}p{13.46mm}>{\raggedleft\arraybackslash}p{32.84mm}>{\raggedleft\arraybackslash}p{23.70mm}>{\raggedleft\arraybackslash}p{29.56mm}>{\raggedleft\arraybackslash}p{34.04mm}}{\toprule \TabHead{二率} & \TabHead{二四 四率} & \TabHead{二四 八〇 六率} & \TabHead{三四 八〇 六八 八率 [二四 八〇 一六八 八率]} & \TabHead{二四 八〇 一六八 二八八 十率} & \TabHead{二四 八〇 一六八 二八八 四四〇 十二率} & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 十四率}\\[2pt]\midrule
一 & 一減 & 一加 & 一減 & 一加 & 一減 & 一加\\
\bottomrule}{}\hss}
\Or{\AtKey{oP079}}{\hyperlink{eP079}{\color{Ochre}79}}{求十六率分數置百分弧十四率共分數以三率一萬乘之得十六率分數{\small 一五九七八八五五六六六九二四截去末十位}爲實置十六率共分數{\small 二九九二一五四八五八三一截去末十位}以第七分母十六除之得數{\small 一八七〇〇九六七八六四}爲應減十六率分數爲法法除實得八百五十四分{\small 四四不盡}次置千分弧十四率共數以三率一百萬乘之得十六率分數{\small 一六四三九七五八二四五七三三截去末二十五位}爲實置十六率共分數{\small 三一三〇八五三三一九三五截去末二十五位}以第七次分母十六除之得數{\small 一九五六七八三三二四五}爲應減十六率分數爲法法除實得八百四十分{\small 一四不盡}次置萬分弧十四率共分數以三率一億乘之得十六率分數{\small 一六四四四四一三八五七七九四四五截去末三十八位}爲實置十六率共分數{\small 三一三二二六四〇一二七一一四截去末三十八位}以第七次分母十六除之得數{\small 一九五七六六五〇〇七九四四}爲應減十六率分數爲法法除實得八百四十分{\small 〇〇一四不盡}是八百四十分之數不改而奇零之差愈推愈微爰定弧背求通弦應減之十六率爲二十四分之一又八十分一分之一又一百六十八分一分之一又二百八十八分一分之一又四百四十分一分之一又六百二十四分一分之一又八百四十分一分之一焉}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第五十七葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{9.62mm}>{\raggedleft\arraybackslash}p{11.93mm}>{\raggedleft\arraybackslash}p{16.79mm}>{\raggedleft\arraybackslash}p{20.11mm}>{\raggedleft\arraybackslash}p{24.45mm}>{\raggedleft\arraybackslash}p{27.77mm}>{\raggedleft\arraybackslash}p{31.09mm}}{\toprule \TabHead{二率} & \TabHead{二四 四率} & \TabHead{二四 八〇 六率} & \TabHead{二四 八〇 一六八 八率} & \TabHead{二四 八〇 一六八 二八八 十率} & \TabHead{二四 八〇 一六八 二八八 四四〇 十二率} & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 十四率} & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 八四〇 十六率}\\[2pt]\midrule
一 & 一減 & 一加 & 一減 & 一加 & 一減 & 一加 & 一減\\
\bottomrule}{}\hss}
\Or{}{}{各率分數旣定則有圜半徑及弧背之數求通弦之數易易矣然先求得各率全數次按分母數除之六率而後分母遞加則不勝其繁今按各率分數卽各率全數用分母除得之數若用以求後率則只用遞加之一分母除之卽可得後率分數布算甚爲省便}
\Or{\AtKey{oP080}}{\hyperlink{eP080}{\color{Ochre}80}}{乃定有圜半徑及弧背求通弦之法以半徑爲連比例第一率弧背爲連比例第二率求得四率取其二十四分之一爲應減分數又以應減之四率分數求得六率分數取其八十分之一爲應加分數又以應加之六率分數求得八率分數取其一百六十八分之一爲應減分數又以應減之八率分數求得十率分數取其二百八十八分之一爲應加分數又以應加之十率分數求得十二率分數取其四百四十分之一爲應減分數又以應減之十二率分數求得十四率分數取其六百二十四分之一爲應加分數又以應加之十四率分數求得十六率分數取其八百四十分之一爲應減分數{\small 按圜半徑一千萬弧背求通弦至八率已足用惟通弦求弧背須至十六率而通弦求弧背卽弧背求通弦之數而轉用之故弧背求通弦亦取至十六率}然後以各應加之數與弧背相併各應減之數相併兩總數相減卽得通弦之數又各分母數遞加則漸大今復析爲小數且使其順序以便取用試將分母均以四歸之則二十四得六八十得二十一百六十八得四十二二百八十八得七十二四百四十得一百一十六百二十四得一百五十六八百四十得二百一十而六爲二三相乘之數二十爲四五相乘之數四十二爲六七相乘之數七十二爲八九相乘之數一百一十爲十十一相乘之數一百五十六爲十二十三相乘之數二百一十爲十四十五相乘之數是四歸爲各率之所同四率則加二歸三歸{\small 三數除三次與三數連乘除一次者同}六率則加四歸五歸八率則加六歸七歸十率則加八歸九歸十二率則加十除十一除十四率則加十二除十三除十六率則加十四除十五除依次遞加一數以爲法易知而便於記憶莫有過於此者且由此而推之則十八率之加十六除十七除二十率之加十八除十九除以至於無窮皆可得而定矣}
\Or{\AtKey{oP081}}{\hyperlink{eP081}{\color{Ochre}81}}{通弦求弧背法解弧背求通弦率數旣定用其率數反求之卽可得通弦求弧背率數法以圜半徑爲連比例第一率弧背求通弦共率數爲連比例第二率求得第四第六等各率數按弧背求通弦共率數內所少率數遞加之{\small 詳見後}至得一整二率而止又另借一根爲通弦爲連比例第二率與前對求得各率遞加之至十六率而止其所得之共率數卽通弦求弧背之率數也葢通弦率數由弧背而得而弧背率數又卽因通弦率數而定其環轉相生之妙亦猶求二分弧通弦率數前二法之義也其求各率及遞加之法俱與前同茲具算式於後至其中數有與前不同者則詳言之以備參考}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第六十葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedleft\arraybackslash}p{7.92mm}>{\raggedleft\arraybackslash}p{19.61mm}>{\raggedleft\arraybackslash}p{12.09mm}>{\raggedleft\arraybackslash}p{23.97mm}>{\raggedleft\arraybackslash}p{27.91mm}>{\raggedleft\arraybackslash}p{28.50mm}>{\centering\arraybackslash}p{3.61mm}>{\raggedleft\arraybackslash}p{15.24mm}}{\toprule \TabHead{二率} & \TabHead{二四 四率} & \TabHead{二四 八〇 六率} & \TabHead{二四 八〇 一六八 八率} & \TabHead{二四 八〇 一六八 二八八 十率} & \TabHead{二四 八〇 一六八 二八八 四四〇 十二率} & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 十四率} &  & \TabHead{又二率}\\[2pt]\midrule
一 & 一少 & 一多 & 一少 & 一多 & 一少 & 一多 &  & 一\\
一 & 一少 & 一多 & 一少 & 一多 & 一少 & 一多 &  & 一\\
\midrule
一 & 一少 & 一多 & 一少 & 一多 & 一少 & 一多 & = & 又三率 一\\
 & 一少 & 三 三之一 多 & 七少 & 一二多 & 一八 三之一 少 & 二六多 &  & \\
 &  & 一多 & 七少 & 二五 五之一 多 & 六六少 & 一四三多 &  & \\
 &  &  & 一少 & 一二多 & 六六少 & 二四五 七之一 多 &  & \\
 &  &  &  & 一多 & 一八 三之一 少 & 一四三多 &  & \\
 &  &  &  &  & 一少 & 二六多 &  & \\
 &  &  &  &  &  & 一多 &  & \\
\midrule
三率 & 五率 & 七率 & 九率 & 十一率 & 十三率 & 十五率 & = & 又三率\\
一 & 二少 & 五 三之一 多 & 一六少 & 五一 五之一 多 & 一七〇 三之二 少 & 五八五 七之一 多 &  & 一\\
\bottomrule}{}\hss}
\Or{}{}{此二率求三率式也各率全數或分數相乘得所求各率相當之分數其理同前但前分母數俱同今各母數多寡迥殊則得數多奇零不盡者茲畧舉數端以明之如二十四分四率之一自乘一率除之應得二十四分又二十四分七率之一今七率之上原分母爲二十四分又八十分其第一次分母二十四分同者不論以第二次分母二十四分與八十分比之則爲一與三又三分之一故得七率分數爲三分又三分之一也又如二十四分又八十分六率之一自乘一率除之應得二十四分又八十分又二十四分又八十分十一率之一今十一率之上原分母第一次第二次俱同第三次則爲一百六十八分第四次則爲二百八十八分以二十四分又八十分與一百六十八分又二百八十八分比之{\small 以二十四八十相乘爲一率一百六十八二百八十八相乘爲二率一分爲三率乘除求四率}則爲一與二十五又五分之一故得十一率分數爲二十五分又五分之一也}
\Or{\AtKey{oP082}}{\hyperlink{eP082}{\color{Ochre}82}}{又如二十四分又八十分又一百六十八分八率之一與二十四分又八十分六率之一相乘一率除之應得二十四分又八十分又一百六十八分又二十四分又八十分十三率之一今十三率之上原分母數第一第二第三次同第四次則爲二百八十八分第五次則爲四百四十分以二十四分又八十分與二百八十八分又四百四十分比之{\small 同上}則爲一與六十六故得十三率分數爲六十六也又如八率之一分自乘一率除之應得二十四分又八十分又一百六十八分又二十四分又八十分又一百六十八分十五率之一今十五率之上原分母前三次俱同第四次則爲二百八十八分第五次則爲四百四十分第六次則爲六百二十四分以二十四分又八十分又一百六十八分與二百八十八分又四百四十分又六百二十四分比之{\small 二十四八十一百六十八三數連乘爲一率二百八十八四百四十六百二十四三數連乘爲二率一分爲三率乘除求四率}則爲一與二百四十五又七分之一故得十五率分數爲二百四十五分又七分之一也餘皆仿此推之}
\Or{\AtKey{oP083}}{\hyperlink{eP083}{\color{Ochre}83}}{{\small 建功案二率自乘一率除之得三率法以二率副置上下二位使各率全數橫列七行自左而右上下相當挨次徧乘上位其乘得數與乘得之率數亦挨次遞降乘訖各併各率所乘諸數卽爲求得之三率各率數也其法與前並同惟此有分母各率之母數多寡迥異試以各行所寄之母數詳言之俾各率求法悉通爲一律據本法以二十四分爲第二行除法其自第二行起者因第一行恒爲一無分母也以八十分一百六十八分二百八十八分四百四十分爲第二行乘各率之總母以二十四分八十分相乘爲第三行除法以一百六十八分二百八十八分相乘爲第三行自乘總母以二百八十八分四百四十分相乘爲第三第四兩行相乘總母以四百四十分六百二十四分相乘爲第三第五兩行相乘總母以二十四分八十分一百六十八分相乘爲第四行除法以二百八十八分四百四十分六百二十四分相乘爲第四行自乘總母葢以下位第二行乘上位第二行以次各行不過多一乘一除以下位第三行乘上位第三行以次各行則多兩次乘除以下位第四行乘上位第四行則多三次乘除又第四行自乘卽得第七行數至七行而止故不須再求然乘除愈多則其法愈煩今變通約分數用總乘總除改爲捷法如第二行自乘得第三行除本數自乘外再用十乘三除以二行乘三行得第四行亦除本數相乘外再用七乘以二行乘四行得第五行則再用十二乘以二行乘五行得第六行則再用五十五乘三除以二行乘六行得第七行則再用二十六乘如第三行自乘得第五行則一百二十六乘五除以三行乘四行得第六行則六十六乘以三行乘五行得第七行則一百四十三乘如第四行自乘得第七行則一千七百一十六乘七除皆先以本數乘訖然後再以此數乘除之或止乘不除卽得今所求之二率各率數其本數上下均爲一故二行自乘卽以三除十得三又三之一爲第三行又二行乘三行卽以七爲第四行是也餘悉仿此}}
\Or{\AtKey{oP084}}{\hyperlink{eP084}{\color{Ochre}84}}{{\small 至二率三率相乘得四率各行所加之乘除各母并同先置三率于上二率于下如第二行上位五率少二與下位四率少一雖五率與四率率數不同而其同爲第二行也則一卽以爲第二行自乘也可其少二與少一爲兩本數相乘仍得二再用十乘三除得第三行多六又三之二是也其三率四率相乘得六率則置三率于上四率于下如第二行上位五率少二與下位六率少三以少二與少三兩本數相乘得六再用十乘三除得第三行多二十是也求各行諸數及求八率十率十二率十四率十六率諸數悉依捷法各行用各行乘除諸分母可以類推}}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第六十一葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedleft\arraybackslash}p{10.54mm}>{\raggedleft\arraybackslash}p{20.07mm}>{\raggedleft\arraybackslash}p{26.61mm}>{\raggedleft\arraybackslash}p{48.82mm}>{\raggedleft\arraybackslash}p{39.41mm}}{\toprule \TabHead{三率} & \TabHead{二四 五率} & \TabHead{二四 八〇 七率} & \TabHead{二四 八〇 一六八 九率} & \TabHead{二四 八〇 一六八 二八八 十一率} & \TabHead{二四 八〇 一六八 二八八 四四〇 十三率}\\[2pt]\midrule
一 & 二少 & 五 三之一 多 & 一六少 & 五一 五之一 多 & 一七〇 三之二 少\\
二率 & 四率 & 六率 & 八率 & 十率 & 十二率\\
一 & 一少 & 一多 & 一少 & 一多 & 一少\\
\midrule
四率 & 六率 & 八率 & 十率 & 十二率 & 十四率\\
一 & 二少 & 五 三之一 多 & 一六少 & 五一 五之一 少 [五一 五之一 多] & 一七〇 三之二 少\\
 & 一少 & 六 三之二 多 & 三七 三之一 少 & 一九二多 & 九三八 三之二 少\\
 &  & 一多 & 一四少 & 一三四 五之二 多 & 一〇五六少\\
 &  &  & 一少 & 二四多 & 三五二少\\
 &  &  &  & 一多 & 三六 三之二 少\\
 &  &  &  &  & 一少\\
\midrule
四率 & 六率 & 八率 & 十率 & 十二率 & 十四率\\
一 & 三少 & 一三多 & 六八 三之一 少 & 四〇二 五之三 多 & 二五五五少\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第六十二葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{72.28mm}>{\centering\arraybackslash}p{12.61mm}>{\raggedleft\arraybackslash}p{19.92mm}}{\toprule \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 十五率} &  & \TabHead{又三率}\\[2pt]\midrule
五八五 七之一 多 &  & 一\\
十四率 &  & 又二率\\
一多 &  & 一\\
\midrule
十六率 &  & 又四率\\
五八五 七之一 多 & = & 一\\
四四三七 三之一 多 &  & \\
七三二一 五之三 多 &  & \\
三九二二 七之二 多 &  & \\
七六二 三之二 多 &  & \\
五二多 &  & \\
一多 &  & \\
\midrule
十六率 &  & 又四率\\
一七〇八二 三十五之一 多 & = & 一\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第六十二葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedleft\arraybackslash}p{12.94mm}>{\raggedleft\arraybackslash}p{22.92mm}>{\raggedleft\arraybackslash}p{29.98mm}>{\raggedleft\arraybackslash}p{81.81mm}}{\toprule \TabHead{三率} & \TabHead{二四 五率} & \TabHead{二四 八〇 七率} & \TabHead{二四 八〇 一六八 九率} & \TabHead{一四 八〇 一六八 二八八 十一率 [二四 八〇 一六八 二八八 十一率]}\\[2pt]\midrule
一 & 二少 & 五 三之一 多 & 一六少 & 五一 五之一 多\\
四率 & 六率 & 八率 & 十率 & 十二率\\
一 & 三少 & 一三多 & 六八 三之一 少 & 四〇二 五之三 多\\
\midrule
六率 & 八率 & 十率 & 十二率 & 十四率\\
一 & 二少 & 五 三之一 多 & 一六少 & 五一 五之一 多\\
 & 三少 & 二〇多 & 一一二少 & 五七六多\\
 &  & 一三多 & 一八二少 & 一七四七 五之一 多\\
 &  &  & 六八 三之一 少 & 一六四〇多\\
 &  &  &  & 四〇二 五之三 多\\
\midrule
六率 & 八率 & 十率 & 十二率 & 十四率\\
一 & 五少 & 三八 三之一 多 & 三七八 三之一 少 & 四四一七多\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第六十三葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{62.37mm}>{\centering\arraybackslash}p{12.61mm}>{\raggedleft\arraybackslash}p{19.92mm}}{\toprule \TabHead{二四 八〇 一六八 二八八 四四〇 十三率} &  & \TabHead{又三率}\\[2pt]\midrule
一七〇 三之二 少 &  & 一\\
十四率 &  & 又四率\\
二五五五少 &  & 一\\
\midrule
十六率 &  & 又六率\\
一七〇 三之二 少 & = & 一\\
二八一六少 &  & \\
一三七二八少 &  & \\
二四〇五三 三之一 少 &  & \\
一四七六二少 &  & \\
二五五五少 &  & \\
\midrule
十六率 &  & 又六率\\
五八〇八五少 & = & 一\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第六十三葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{10.13mm}>{\raggedleft\arraybackslash}p{16.31mm}>{\raggedleft\arraybackslash}p{25.50mm}>{\raggedleft\arraybackslash}p{33.11mm}>{\raggedleft\arraybackslash}p{46.04mm}>{\centering\arraybackslash}p{6.19mm}>{\raggedleft\arraybackslash}p{13.51mm}}{\toprule \TabHead{三率} & \TabHead{二四 五率} & \TabHead{二四 八〇 七率} & \TabHead{二四 八〇 一六八 九率} & \TabHead{二四 八〇 一六八 二八八 十一率} &  & \TabHead{又三率}\\[2pt]\midrule
一 & 二少 & 五 三之一 多 & 一六少 & 五一 五之一 多 &  & 一\\
六率 & 八率 & 十率 & 十二率 & 十四率 &  & 又六率\\
一 & 五少 & 三八 三之一 多 & 三七八 三之一 少 & 四四一七多 &  & 一\\
\midrule
八率 & 十率 & 十二率 & 十四率 & 十六率 &  & 又八率\\
一 & 二少 & 五 三之一 多 & 一六少 & 五一 五之一 多 & = & 一\\
 & 五少 & 三三 三之一 多 & 一八六 三之二 少 & 九六〇多 &  & \\
 &  & 三八 三之一 多 & 五三六 三之二 少 & 五一五二多 &  & \\
 &  &  & 三七八 三之一 少 & 九〇八〇多 &  & \\
 &  &  &  & 四四一七多 &  & \\
\midrule
八率 & 十率 & 十二率 & 十四率 & 十六率 &  & 又八率\\
一 & 七少 & 七七多 & 一一一七 三之二 少 & 一九六六〇 五之一 多 & = & 一\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第六十四葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{16.55mm}>{\raggedleft\arraybackslash}p{22.73mm}>{\raggedleft\arraybackslash}p{31.92mm}>{\raggedleft\arraybackslash}p{39.53mm}>{\centering\arraybackslash}p{12.61mm}>{\raggedleft\arraybackslash}p{19.92mm}}{\toprule \TabHead{三率} & \TabHead{二四 五率} & \TabHead{二四 八〇 七率} & \TabHead{二四 八〇 一六八 九率} &  & \TabHead{又三率}\\[2pt]\midrule
一 & 二少 & 五 三之一 多 & 一六少 &  & 一\\
八率 & 十率 & 十二率 & 十四率 &  & 又八率\\
一 & 七少 & 七七多 & 一一一七 三之二 少 &  & 一\\
\midrule
十率 & 十二率 & 十四率 & 十六率 &  & 又十率\\
一 & 二少 & 五 三之一 多 & 一六少 & = & 一\\
 & 七少 & 四六 三之二 多 & 二六一 三之一 少 &  & \\
 &  & 七七多 & 一〇七八少 &  & \\
 &  &  & 一一一七 三之二 少 &  & \\
\midrule
十率 & 十二率 & 十四率 & 十六率 &  & 又十率\\
一 & 九少 & 一二九多 & 二四七三少 & = & 一\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{94.89mm}{[卷三，第六十四葉後]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedleft\arraybackslash}p{23.16mm}>{\raggedleft\arraybackslash}p{13.16mm}>{\raggedleft\arraybackslash}p{24.51mm}>{\centering\arraybackslash}p{3.71mm}>{\raggedleft\arraybackslash}p{23.16mm}}{\toprule \TabHead{三率} & \TabHead{二四 五率} & \TabHead{二四 八〇 七率} &  & \TabHead{又三率}\\[2pt]\midrule
一 & 二少 & 五 三之一 多 &  & 一\\
十率 & 十二率 & 十四率 &  & 又一率 [又十率]\\
一 & 九少 & 一二九多 &  & 一\\
\midrule
七二率 [十二率] & 十四率 & 十六率 &  & 又十二率\\
一 & 二少 & 五 三之一 多 & = & 一\\
 & 九少 & 六〇多 &  & \\
 &  & 一二九多 &  & \\
\midrule
十二率 & 十四率 & 十六率 &  & 又十二率\\
一 & 一一少 & 一九四 三之一 多 & = & 一\\
\bottomrule}{}\hfil \TabPiece{62.11mm}{[卷三，第六十五葉前]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedleft\arraybackslash}p{14.31mm}>{\raggedleft\arraybackslash}p{21.35mm}>{\centering\arraybackslash}p{3.65mm}>{\raggedleft\arraybackslash}p{17.40mm}}{\toprule 
三率 一 & 二四 五率 二少 &  & 又三率 一\\
十二率 一 & 十四率 一一少 &  & 又十二率 一\\
\midrule
十四率 一 & 十六率 二少 & = & 又十四率 一\\
 & 一一少 &  & \\
\midrule
十四率 一 & 十六率 一三少 & = & 又十四率 一\\
 &  &  & \\
三率 一 &  &  & 又三率 一\\
十四率 一 &  &  & 又十四率 一\\
\midrule
十六率 一 &  & = & 又十六率 一\\
\bottomrule}{}}
\Or{\AtKey{oP085}}{\hyperlink{eP085}{\color{Ochre}85}}{法以弧背求通弦共率數{\small 卽二率數}及又二率數各爲第一條左右置於上次取前所得四率共率數{\small 並各率分母數}及又四率數另書於下於各率上俱加一二十四分母數卽如二十四除之{\small 取四率二十四分之一}又將原分母數書於右各率之下通之使其同母{\small 如六率三通爲十八率十三通爲九十一之類}按右第一條四率少一分數左右各加之得第二條{\small 建功案置第一條於上視第一條四率少一因取四率一分少六率三多八率十三少十率六十八又三之一多十二率四百二又五之三少十四率二千五百五十五多十六率一萬七千八十二又三十五之一爲加條用加第一條爲第二條其齊同之法與前求各率並同在四率初不過一乘一除無分煩簡然自八率以次則連乘連除未免較煩今改用捷法六率用十乘三除八率用七乘十率用十二乘十二率用五十五乘三除十四率用二十六乘十六率用三十五乘故六率少三以十乘三除得十其八率多十三以七乘之得九十一其十率少六十八又三之一通分內子得二〇五以十二乘之又以分母三除之得八百二十其十二率十四率十六率悉仿此}}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第六十五葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{9.69mm}>{\raggedleft\arraybackslash}p{14.29mm}>{\raggedleft\arraybackslash}p{17.73mm}>{\raggedleft\arraybackslash}p{23.37mm}>{\raggedleft\arraybackslash}p{30.06mm}>{\raggedleft\arraybackslash}p{35.70mm}}{\toprule  & \TabHead{二率} & \TabHead{二四 四率} & \TabHead{二四 八〇 六率} & \TabHead{二四 八〇 一六八 八率} & \TabHead{二四 八〇 一六八 二八八 十率} & \TabHead{二四 八〇 一六八 二八八 四四〇 十二率} & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 十四率}\\[2pt]\midrule
第一條 & 一 & 一少 & 一多 & 一少 & 一多 & 一少 & 一多\\
加 &  & 一 & 一〇少 & 九一多 & 八二〇少 & 七三八一多 & 六六四三〇少\\
\midrule
第二條 & 一 & 〇 & 九少 & 九〇多 & 八一九少 & 七三八〇多 & 六六四二九少\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第六十六葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{82.19mm}>{\centering\arraybackslash}p{12.61mm}>{\raggedleft\arraybackslash}p{18.87mm}>{\raggedleft\arraybackslash}p{25.75mm}}{\toprule \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 八四〇 十六率} &  & \TabHead{又二率} & \TabHead{二四 又四率}\\[2pt]\midrule
一少 & = & 一 & 〇\\
五九七八七一多 &  &  & 一\\
\midrule
五九七八七〇多 & = & 一 & 一多\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedleft\arraybackslash}p{10.34mm}>{\raggedleft\arraybackslash}p{15.41mm}>{\raggedleft\arraybackslash}p{21.73mm}>{\raggedleft\arraybackslash}p{28.73mm}>{\raggedleft\arraybackslash}p{37.65mm}>{\raggedleft\arraybackslash}p{44.64mm}}{\toprule \TabHead{二四 四率} & \TabHead{二四 二四 六率} & \TabHead{二四 二四 八〇 八率} & \TabHead{二四 二四 八〇 一六八 十率} & \TabHead{二四 二四 八〇 一六八 二八八 十二率} & \TabHead{二四 二四 八〇 一六八 二八八 四四〇 十四率}\\[2pt]\midrule
一 & 三少 & 一三多 & 六八 三之一 少 & 四〇二 五之三 多 & 二五五五少\\
 &  &  &  &  & \\
二四 四率 & 二四 八〇 六率 & 二四 八〇 一六八 八率 & 二四 八〇 一六八 二八八 十率 & 二四 八〇 一六八 二八八 四四〇 十二率 & 二四 八〇 一六八 二八八 四四〇 六二四 十四率\\
一 & 一〇少 & 九一多 & 八二〇少 & 七三八一多 & 六六四三〇少\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{90.60mm}>{\centering\arraybackslash}p{12.61mm}>{\raggedleft\arraybackslash}p{27.61mm}}{\toprule \TabHead{二四 二四 八〇 一六八 二八八 四四〇 六二四 十六率} &  & \TabHead{二四 又四率}\\[2pt]\midrule
一七〇八二 三十五之一 多 & = & 一\\
 &  & \\
二四 八〇 一六八 二八八 四四〇 六二四 八四〇 十六率 &  & 二四 又四率\\
五九七八七一多 & = & 一\\
\bottomrule}{}\hss}
\Or{\AtKey{oP086}}{\hyperlink{eP086}{\color{Ochre}86}}{次取前所得六率共率數及又六率數另書之於各率上俱加二十四及八十兩分母數卽如二十四除之又八十除之又將原分母數書於右各率之一通之使其同母{\small 如八率五通爲三五之類}按右第二條六率少九分數左右各九因加之得第三條餘仿此{\small 建功案置第二條于上視第二條六率少九因取六率一分少八率五多十率三十八又三之一少十二率三百七十八又三之一多十四率四千四百一十七少十六率五萬八千八十五爲加條用加九倍於第二條內爲第三條其齊同捷法八率用七乘十率用一百二十六乘五除十二率用六十六乘十四率用一百四十三乘十六率用二百七十三乘故八率少五以七乘之得三十五又九倍得三百一十五其十率多三十八又三之一通分內子得一一五以一百二十六乘之五除之又以分母三除之得九百六十六又九倍得八千六百九十四其十二率十四率十六率並同}}
\Or{\AtKey{oP087}}{\hyperlink{eP087}{\color{Ochre}87}}{{\small 又第三條應加八率二百二十五倍爲第四條捷法十率用十二乘十二率用六十六乘十四率用一千七百一十六乘七除十六率用七百一十五乘又第四條應加十率一萬一千二十五倍爲第五條捷法十二率用五十五乘三除十四率用一百四十三乘十六率用七百一十五乘又第五條應加十二率八十九萬三千二十五倍爲第六條捷法十四率用二十六乘十六率用二百七十三乘又第六條應加十四率一億八百五萬六千二十五倍爲第七條捷法十六率用三十五乘又第七條應加十六率一百八十二億六千一百四十六萬八千二百二十五倍爲第八條其十六率僅一分而止無分母不須再求}}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第六十六葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{11.17mm}>{\raggedleft\arraybackslash}p{18.79mm}>{\raggedleft\arraybackslash}p{23.97mm}>{\raggedleft\arraybackslash}p{32.43mm}>{\raggedleft\arraybackslash}p{37.62mm}}{\toprule  & \TabHead{二率} & \TabHead{四率} & \TabHead{二四 八〇 六率} & \TabHead{二四 八〇 一六八 八率} & \TabHead{二四 八〇 一六八 二八八 十率} & \TabHead{二四 八〇 一六八 二八八 四四〇 十二率} & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 十四率}\\[2pt]\midrule
第二條 & 一 & 〇 & 九少 & 九〇多 & 八一九少 & 七三八〇多 & 六六四二九少\\
加 &  &  & 九 & 三一五少 & 八六九四多 & 二二四七三〇少 & 五六八四六七九多\\
\midrule
第三條 & 一 & 〇 & 〇 & 二二五少 & 七八七五多 & 二一七三五〇少 & 五六一八二五〇多\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷三，第六十七葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{78.81mm}>{\centering\arraybackslash}p{9.24mm}>{\raggedleft\arraybackslash}p{15.50mm}>{\raggedleft\arraybackslash}p{22.38mm}>{\raggedleft\arraybackslash}p{29.27mm}}{\toprule \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 八四〇 十六率} &  & \TabHead{又二率} & \TabHead{二四 又四率} & \TabHead{二四 八〇 又六率}\\[2pt]\midrule
五九七八七〇多 & = & 一 & 一多 & 〇\\
一四二七一四八四五少 &  &  &  & 九\\
\midrule
一四二一一六九七五少 & = & {}[一] & 一多 & 九多\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedleft\arraybackslash}p{13.14mm}>{\raggedleft\arraybackslash}p{20.37mm}>{\raggedleft\arraybackslash}p{49.12mm}>{\raggedleft\arraybackslash}p{35.38mm}>{\raggedleft\arraybackslash}p{41.59mm}}{\toprule \TabHead{二四 八〇 六率} & \TabHead{二四 八〇 二四 八率} & \TabHead{二四 八〇 二四 八〇 十率} & \TabHead{二四 八〇 二四 八〇 一六八 十二率} & \TabHead{二四 八〇 二四 八〇 一六八 二八八 十四率}\\[2pt]\midrule
一 & 五少 & 三八 三之一 多 & 三七八 三之一 少 & 四四一七多\\
 &  &  &  & \\
二四 八〇 六率 & 二四 八〇 一六八 八率 & 二四 八〇 一二八 二八八 十率 [二四 八〇 一六八 二八八 十率] & 二四 八〇 一六八 二八八 四四〇 十二率 & 二四 八〇 一六八 二八八 四四〇 六二四 十四率\\
一 & 三五少 & 九六六多 & 二四九七〇少 & 六三一六三一多\\
九 &  &  &  & \\
\midrule
九 & 三一五少 & 八六九四多 & 二二四七三〇少 & 五六八四六七九多\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedleft\arraybackslash}p{131.65mm}>{\centering\arraybackslash}p{6.33mm}>{\raggedleft\arraybackslash}p{23.82mm}}{\toprule \TabHead{二四 八〇 二四 八〇 一六八 二八八 四四〇 十六率} &  & \TabHead{二四 八〇 又六率}\\[2pt]\midrule
五八〇八五少 & = & 一\\
 &  & \\
二四 八〇 一六八 二八八 四四〇 六二四 六四〇 十六率 [二四 八〇 一六八 二八八 四四〇 六二四 八四〇 十六率] &  & 二四 八〇 又六率\\
一五八五七二〇五少 & = & 一\\
 &  & 九\\
\midrule
一四二七一四八四五少 & = & 九\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第六十七葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{18.27mm}>{\raggedleft\arraybackslash}p{25.79mm}>{\raggedleft\arraybackslash}p{34.05mm}>{\raggedleft\arraybackslash}p{39.03mm}}{\toprule  & \TabHead{二率} & \TabHead{四率} & \TabHead{六率} & \TabHead{二四 八〇 一六八 八率} & \TabHead{二四 八〇 一六八 二八八 十率} & \TabHead{二四 八〇 一六八 二八八 四四〇 十二率} & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 十四率}\\[2pt]\midrule
第三條 & 一 & 〇 & 〇 & 二二五少 & 七八七五多 & 二一七三五〇少 & 五六一八二五〇多\\
加 &  &  &  & 二二五 & 一八九〇〇少 & 一一四三四五〇多 & 六一六四七三〇〇少\\
\midrule
第四條 & 一 & 〇 & 〇 & 〇 & 一一〇二五少 & 九二六一〇〇多 & 五六〇二九〇五〇少\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第六十八葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{69.62mm}>{\centering\arraybackslash}p{3.61mm}>{\raggedleft\arraybackslash}p{9.87mm}>{\raggedleft\arraybackslash}p{16.06mm}>{\raggedleft\arraybackslash}p{22.25mm}>{\raggedleft\arraybackslash}p{31.60mm}}{\toprule \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 八四〇 十六率} &  & \TabHead{又二率} & \TabHead{二四 又四率} & \TabHead{二四 八〇 又六率} & \TabHead{二四 八〇 一六八 又八率}\\[2pt]\midrule
一四二一一六九七五少 & = & 一 & 一多 & 九多 & 〇\\
三一六二八三四六七五多 &  &  &  &  & 二二五\\
\midrule
三〇二〇七一七七〇〇多 & = & {}[一] & 一多 & 九多 & 二二五多\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedleft\arraybackslash}p{32.71mm}>{\raggedleft\arraybackslash}p{49.55mm}>{\raggedleft\arraybackslash}p{36.14mm}>{\raggedleft\arraybackslash}p{42.29mm}}{\toprule \TabHead{二四 八〇 一九八 八率 [二四 八〇 一六八 八率]} & \TabHead{二四 八〇 一六八 二四 十率} & \TabHead{二四 八〇 一六八 二四 八〇 十二率} & \TabHead{二四 八〇 一六八 二四 八〇 一六八 十四率}\\[2pt]\midrule
一 & 七少 & 七七多 & 一一一七 三之二 少\\
 &  &  & \\
二四 八〇 一六八 八率 & 二四 八〇 一六八 一八八 十率 [二四 八〇 一六八 二八八 十率] & 二四 八〇 一六八 二八八 四四〇 十二率 & 二四 八〇 一六八 二八八 四四〇 六二四 十四率\\
一 & 八四少 & 五〇八二多 & 二七三九八八少\\
二二五 &  &  & \\
\midrule
二二五 & 一八九〇〇少 & 一一四三四五〇多 & 六一六四七三〇〇少\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{81.62mm}>{\centering\arraybackslash}p{3.63mm}>{\raggedleft\arraybackslash}p{74.34mm}}{\toprule \TabHead{二四 八〇 一六八 二四 八〇 一六八 二八八 十六率} &  & \TabHead{二四 八〇 一六八 又八率}\\[2pt]\midrule
一九六六〇 五之一 多 & = & 一\\
 &  & \\
二四 八〇 一六八 二八八 四四〇 六二四 八四〇 十六率 &  & 二四 八〇 一六八 八率 [二四 八〇 一六八 又八率]\\
一四〇五七〇四三多 & = & 一\\
 &  & 二二五\\
\midrule
三一六二八三四六七五多 & = & 二二五\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第六十八葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{35.10mm}>{\raggedleft\arraybackslash}p{33.85mm}>{\raggedleft\arraybackslash}p{41.34mm}}{\toprule  & \TabHead{二率} & \TabHead{四率} & \TabHead{六率} & \TabHead{八率} & \TabHead{二四 八〇 六八 二八八 十率 [二四 八〇 一六八 二八八 十率]} & \TabHead{二四 八〇 一六八 二八八 四四〇 十二率} & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 十四率}\\[2pt]\midrule
第四條 & 一 & 〇 & 〇 & 〇 & 一一〇二五少 & 九二六一〇〇多 & 五六〇二九〇五〇少\\
加 &  &  &  &  & 一一〇二五 & 一八一九一二五少 & 二〇三三七八一七五多\\
\midrule
第五條 & 一 & 〇 & 〇 & 〇 & 〇 & 八九三〇二五少 & 一四七三四九一二五多\\
加 &  &  &  &  &  & 八九三〇二五 & 二五五四〇五一五〇少\\
\midrule
第六條 & 一 & 〇 & 〇 & 〇 & 〇 & 〇 & 一〇八〇五六〇二五少\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第六十九葉前]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\centering\arraybackslash}p{66.14mm}>{\centering\arraybackslash}p{2.97mm}>{\centering\arraybackslash}p{7.76mm}>{\centering\arraybackslash}p{7.89mm}>{\centering\arraybackslash}p{8.02mm}>{\centering\arraybackslash}p{11.56mm}>{\centering\arraybackslash}p{32.36mm}>{\centering\arraybackslash}p{19.61mm}}{\toprule \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 八四〇 十六率} &  & \TabHead{又二率} & \TabHead{二四 又四率} & \TabHead{二四 八〇 又六率} & \TabHead{二四 八〇 一六八 又八率} & \TabHead{二四 八〇 一六八 二八八 又十率} & \TabHead{二四 八〇 一六八 二八八 四四〇 又十二率}\\[2pt]\midrule
三〇二〇七一七七〇〇多 & = & 一 & 一多 & 九多 & 二二五多 & 〇 & 〇\\
一九四九四三四九八七五少 &  &  &  &  &  & 一一一〇二五 [一一〇二五] & \\
\midrule
一六四七三六三二一七五少 & = & 一 & 一多 & 九多 & 二二五多 & 一一〇二五多 & 〇\\
四七三七七六五五三二五多 &  &  &  &  &  &  & 八九三〇二五\\
\midrule
三〇九〇五〇二三一五〇多 [三〇九〇四〇二三一五〇多] & = & 一 & 一多 & 九多 & 二二五多 & 一一〇二五多 & 八九三〇二五多\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedleft\arraybackslash}p{21.63mm}>{\raggedleft\arraybackslash}p{30.69mm}>{\raggedleft\arraybackslash}p{37.14mm}>{\raggedleft\arraybackslash}p{43.59mm}>{\centering\arraybackslash}p{2.84mm}>{\raggedleft\arraybackslash}p{22.61mm}}{\toprule \TabHead{二四 八〇 一六八 二八八 十率} & \TabHead{二四 八〇 一六八 二八八 二四 十二率} & \TabHead{二四 八〇 一六八 二八八 二四 八〇 十四率} & \TabHead{二四 八〇 一六八 二八八 二四 八〇 一六八 十六率} &  & \TabHead{二四 八〇 一六八 二八八 又十率}\\[2pt]\midrule
一 & 九少 & 一二九多 & 二四七三少 & = & 一\\
 &  &  &  &  & \\
二四 八〇 一六八 二八八 十率 & 二四 八〇 一六八 二八八 四四〇 十二率 & 二四 八〇 一六八 二八八 四四〇 六二四 十四率 & 二四 八〇 一六八 二八八 四四〇 六二四 八四〇 十六率 &  & 二四 八〇 一六八 二八八 又十率\\
一 & 一六五少 & 一八四四七多 & 一七六八一九五少 & = & 一\\
一一〇二五 &  &  &  &  & 一一〇二五\\
\midrule
一一〇二五 & 一八一九一二五少 & 二〇三三七八一七五多 & 一九四九四三四九八七五少 & = & 一一〇二五\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedleft\arraybackslash}p{32.38mm}>{\raggedleft\arraybackslash}p{41.77mm}>{\raggedleft\arraybackslash}p{48.78mm}>{\centering\arraybackslash}p{2.88mm}>{\raggedleft\arraybackslash}p{33.80mm}}{\toprule \TabHead{二四 八〇 一六八 二八八 四四〇 十二率} & \TabHead{二四 八〇 一六八 二八八 四四〇 二四 十四率} & \TabHead{二四 八〇 一六八 二八八 四四〇 二四 八〇 十六率} &  & \TabHead{二四 八〇 一六八 二八八 四四〇 又十二率}\\[2pt]\midrule
一 & 一一少 & 一九四 三之一 多 & = & 一\\
 &  &  &  & \\
二四 八〇 一六八 二八八 四四〇 十二率 & 二四 八〇 一六八 二八八 四四〇 六二四 十四率 & 二四 八〇 一六八 二八八 四四〇 六二四 八四〇 十六率 &  & 二四 八〇 一六八 二八八 四四〇 又十二率\\
一 & 二八六少 & 五三〇五三多 & = & 一\\
八九三〇二五 &  &  &  & 八九三〇二五\\
\midrule
八九三〇二五 & 二五五四〇五一五〇少 & 四七三七七六五五三二五多 & = & 八九三〇二五\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第六十九葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{9.87mm}>{\raggedleft\arraybackslash}p{39.16mm}>{\raggedleft\arraybackslash}p{46.41mm}>{\centering\arraybackslash}p{3.61mm}}{\toprule  & \TabHead{二率} & \TabHead{四率} & \TabHead{六率} & \TabHead{八率} & \TabHead{十率} & \TabHead{十二率} & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 十四率} & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 八四〇 十六率} & \\[2pt]\midrule
第六條 & 一 & 〇 & 〇 & 〇 & 〇 & 〇 & 一〇八〇五六〇二五少 & 三〇九〇四〇二三一五〇多 & =\\
加 &  &  &  &  &  &  & 一〇八〇五六〇二五 & 四九一六五四九一三七五少 & \\
\midrule
第七條 & 一 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 一八二六一四六八二二五少 & =\\
加 &  &  &  &  &  &  &  & 一八二六一四六八二二五 & \\
\midrule
第八條 & 一 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & =\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.21mm}{[卷三，第七十葉前]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\centering\arraybackslash}p{2.97mm}>{\centering\arraybackslash}p{7.76mm}>{\centering\arraybackslash}p{7.76mm}>{\centering\arraybackslash}p{7.76mm}>{\centering\arraybackslash}p{11.20mm}>{\centering\arraybackslash}p{16.41mm}>{\centering\arraybackslash}p{19.01mm}>{\centering\arraybackslash}p{50.53mm}>{\centering\arraybackslash}p{32.01mm}}{\toprule  & \TabHead{又二率} & \TabHead{二四 又四率} & \TabHead{二四 八〇 又六率} & \TabHead{二四 八〇 一六八 又八率} & \TabHead{二四 八〇 一六八 二八八 又十率} & \TabHead{二四 八〇 一六八 二八八 四四〇 又十二率} & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 又十四率} & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 八四〇 又十六率}\\[2pt]\midrule
= & 一 & 一多 & 九多 & 二二五多 & 一一〇二五多 & 八九三〇二五多 & 〇 & 〇\\
 &  &  &  &  &  &  & 一〇八〇五六〇一五 [一〇八〇五六〇二五] & \\
\midrule
= & 一 & 一多 & 九多 & 二二五多 & 一一〇二五多 & 八九三〇二五多 & 一〇八〇五六〇二五多 & 〇\\
 &  &  &  &  &  &  &  & 一八二六一四六八二二五\\
\midrule
= & 一 & 一多 & 九多 & 二二五多 & 一一〇二五多 & 八九三〇二五多 & 一〇八〇五六〇二五多 & 一八二六一四六八二二五多\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedleft\arraybackslash}p{49.08mm}>{\raggedleft\arraybackslash}p{57.48mm}>{\centering\arraybackslash}p{2.93mm}>{\raggedleft\arraybackslash}p{51.21mm}}{\toprule \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 十四率} & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 二四 十六率} &  & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 又十四率}\\[2pt]\midrule
一 & 一三少 & = & 一\\
 &  &  & \\
二四 八〇 一六八 二八八 四四〇 六二四 十四率 & 二四 八〇 一六八 二八八 四四〇 六二四 八四〇 十六率 &  & 二四 八〇 一六八 二八八 四四〇 六二四 又十四率\\
一 & 四五五少 & = & 一\\
一〇八〇五六〇二五 &  &  & 一〇八〇五六〇二五\\
\midrule
一〇八〇五六〇二五 & 四九一六五四九一三七五少 & = & 一〇八〇五六〇二五\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{75.38mm}>{\centering\arraybackslash}p{5.81mm}>{\raggedleft\arraybackslash}p{78.41mm}}{\toprule \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 八四〇 十六率} &  & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 八四〇 又十六率}\\[2pt]\midrule
一 & = & 一\\
一八二六一四六八二二五 & = & 一八二六一四六八二二五\\
\midrule
一八二六一四六八二二五 & = & 一八二六一四六八二二五\\
\bottomrule}{}\hss}
\Or{}{}{依次加至第八條右得一整二率爲弧背左得一二率多四率一分六率九分八率二二五分十率一一〇二五分十二率八九三〇二五分十四率一〇八〇五六〇二五分十六率一八二六一四六八二一五分卽通弦求弧背之率數也}
\Or{\AtKey{oP088}}{\hyperlink{eP088}{\color{Ochre}88}}{又各率分數漸增與弧背求通弦皆爲一分者不同至六率須用乘法{\small 九乘}至八率須兼用乘除{\small 二二五乘九除}向後分數愈多布算較繁今逐次以前率分數除後率分數{\small 建功案此除法也以二率一分加四率一分六率九分八率二二五分十率一一〇二五分十二率八九三〇二五分十四率一〇八〇五六〇二五分遞降二位使二率爲四率四率爲六率橫列于上爲前率分數副以四率一分六率九分八率二二五分十率一一〇二五分十二率八九三〇二五分十四率一〇八〇五六〇二五分十六率一八二六一四六八二二五橫列于下使各率逐行上下相當上位爲法下位爲實以法除實如第二行上位法一下位實九以法約實足九倍乃以九通法一得九書于實下與實相減適盡卽定除得數爲九書于法上又如第三行上位法九下位實二百二十五以法約實足二十倍乃以二十通法九得一百八十書于實下與實相減餘實四十五卽定初次除得數爲二十書于法上副以法九約餘實足五倍乃以五通法九得四十五書于餘實之下與餘實相減適盡卽定第二次除得數爲五書于初次除數二十之次爲除得數二十五餘悉仿此}則四率得一分六率得九分八率得二十五分十率得四十九分十二率得八十一分十四率得一百二十一分十六率得一百六十九分}
\TabRow{\hss \TabPiece{164.00mm}{[卷三，第七十葉後]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\centering\arraybackslash}p{6.42mm}>{\centering\arraybackslash}p{7.26mm}>{\centering\arraybackslash}p{7.56mm}>{\centering\arraybackslash}p{13.89mm}>{\centering\arraybackslash}p{20.21mm}>{\centering\arraybackslash}p{23.73mm}>{\centering\arraybackslash}p{33.00mm}>{\centering\arraybackslash}p{39.33mm}}{\toprule \TabHead{二率} & \TabHead{二四 四率} & \TabHead{二四 八〇 六率} & \TabHead{二四 八〇 一六八 八率} & \TabHead{二四 八〇 一六八 二八八 十率} & \TabHead{二四 八〇 一六八 二八八 四四〇 十二率} & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 十四率} & \TabHead{二四 八〇 一六八 二八八 四四〇 六二四 八四〇 十六率}\\[2pt]\midrule
一 & 一加 & 九加 & 二二五加 & 一一〇二五加 & 八九三〇二五加 & 一〇八〇五六〇二五加 & 一八二六一四六八二二五加\\
 & 一 & 九 & 二五 & 四九 & 八一 & 一二一 & 一六九\\
\midrule
 & 一 & 一 & 九 & 二二五 & 一一〇二五 & 八九三〇二五 & 一〇八〇五六〇二五\\
 & 一 & 九 & 二二五 & 一一〇二五 & 八九三〇二五 & 一〇八〇五六〇二五 & 一八二六一四六八二二五\\
 & 一 & 九 & 一八[〇] & 九〇〇[〇] & 八八二〇〇[〇] & 八九三〇二五[〇〇] & 一〇八〇五六〇二五[〇〇]\\
\midrule
 & 〇 & 〇 & 〇四五 & 〇二〇二五 & 〇一一〇二五 & 〇一八七五三五二五 & 〇七四五五八六五七二五\\
 &  &  & 四五 & 二〇二五 & 一一〇二五 & 一七八六〇五〇[〇] & 六四八三三六一五[〇〇]\\
\midrule
 &  &  & 〇〇 & 〇〇〇〇 & 〇〇〇〇〇 & 〇〇八九三〇二五 & 〇九七二五〇四二二五\\
 &  &  &  &  &  & 八九三〇二五 & 九七二五〇四二二五\\
\midrule
 &  &  &  &  &  & 〇〇〇〇〇〇 & 〇〇〇〇〇〇〇〇〇\\
 & 一 & 三 & 五 & 七 & 九 & 一一 & 一三\\
 & 一 & 三 & 五 & 七 & 九 & 一一 & 一三\\
\midrule
 & 一 & 九 & 二五 & 四九 & 八一 & 一一 & 三九\\
 &  &  &  &  &  & 一一[〇] & 一三[〇]\\
\midrule
 &  &  &  &  &  & 一二一 & 一六九\\
\bottomrule}{}\hss}
\Or{\AtKey{oP089a}}{\hyperlink{eP089a}{\color{Ochre}89a}}{而一爲一自乘九爲三自乘二十五爲五自乘四十九爲七自乘八十一爲九自乘一百二十一爲十一自乘一百六十九爲十三自乘其根皆遞加二數是其比例乘除俱與弧背求通弦法同惟四率而後當先取遞加二數自乘之數以乘前率分數耳{\small 如求六率分數先以一加二得三自乘得九以乘四率分數然後比例得六率分數四歸之又四歸之又五歸之爲六率分數求八率分數先以三加二得五自乘得二十五以乘六率分數然後比例得八率分數四歸之又六歸之又七歸之爲八率分數後仿此}然其數旣依次而推且各差有加無減皆屬簡便但得數降位較遲須多求數次始爲密焉}
\Or{\AtKey{oP089b}}{\hyperlink{eP089b}{\color{Ochre}89b}}{弧背正弦相求法解三角形八線用正弦而不用通弦今按弧背通弦相求之法省一四歸卽弧背正弦相求之法圖解如左}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙甲丙皆爲半徑乙丁丙爲弧背乙戊爲正弦試將甲乙半徑平分于己自己至戊作己戊線與甲己乙己等{\small 甲乙戊爲勾股形倍之爲直角長方形直角長方形內兩對角斜線必交于中心自中心至四角必皆相等己戊與甲己乙己皆爲直角長方形內中心至四角線故皆相等}乃以己爲心己乙爲半徑作乙庚戊弧與乙丁丙弧等{\small 己乙小圜半徑爲大圜半徑之半若小圜角與大圜角等則小圜角所當弧背必爲大圜角所當弧背之半今甲己戊三角形己甲己戊二邊等甲戊二角亦等併甲戊二內角與己一外角等是小圜之乙己戊爲大圜甲角之倍則小圜己角所當乙庚戊弧必與大圜甲角所當乙丙弧相等無疑矣}則乙丁丙弧之正弦乙戊卽爲乙庚戊弧之通弦矣故以乙丁丙弧之數爲乙庚戊弧之數求得乙庚戊弧之通弦乙戊卽乙丁丙弧之正弦以乙丁丙弧之正弦乙戊爲乙庚戊弧之通弦求得乙庚戊弧之數卽乙丁丙弧之數也}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-33.77,52) arc[start angle=123,end angle=180,radius=62];
\draw[line width=0.45pt] (0,0) -- (-33.77,52);
\draw[line width=0.45pt] (0,0) -- (-62,0);
\draw[line width=0.45pt] (-33.77,52) -- (-33.77,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-16.88,26) -- (-33.77,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-33.77,52) arc[start angle=123,end angle=237,radius=31];
\node[inner sep=0pt] at (1.45,-2.51) {\FZ{甲}};
\node[inner sep=0pt] at (-33.77,54.9) {\FZ{乙}};
\node[inner sep=0pt] at (-63.45,-2.51) {\FZ{丙}};
\node[inner sep=0pt] at (-56.74,31.51) {\FZ{丁}};
\node[inner sep=0pt] at (-33.77,-2.9) {\FZ{戊}};
\node[inner sep=0pt] at (-14.37,27.45) {\FZ{己}};
\node[inner sep=0pt] at (-50.61,25.01) {\FZ{庚}};
\end{tikzpicture}}{\SA{[卷三，第七十二葉前]}}{77}
\Or{\AtKey{oP090}}{\hyperlink{eP090}{\color{Ochre}90}}{然用小圜乙庚戊弧乙戊通弦亦當用小圜乙己半徑今仍用大圜甲乙半徑是用倍半徑爲首率矣求得三率必爲二歸之數再以一率與三率爲比必爲兩次二歸之數是逐次比例之中已默寓一四歸矣故弧背通弦相求之法省一四歸卽爲弧背正弦相求之法也割圜密率捷法卷三終}
\Or{\AtKey{oP091}}{\hyperlink{eP091}{\color{Ochre}91}}{割圜密率捷法卷四圖解下分弧正矢率數求全弧正矢率數按分弧正矢求全弧正矢卽弧背求正矢之法所由起也設圜周一弧二分之命圜半徑爲連比例第一率一分弧正矢爲連比例第三率二分之一求全弧正矢率數幾何}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙類爲半徑乙丙丁爲圜周之一弧乙丙丙丁皆爲二分弧之一爲一分弧乙丙爲一分弧通弦乙戊爲一分弧正弦丙戊爲一分弧正矢乙丁爲全弧通弦乙己爲全弧正弦丁己爲全弧正矢自乙與乙丙相等作乙庚線自丙自庚與甲丁平行作丙辛庚壬二線過庚點與乙己平行作子癸線其甲乙丙與乙丙庚丙庚丑爲同式連比例三角形{\small 兩等邊三角形一角等餘角必等爲同式大形之小邊與小形之大邊相等爲連比例三兩等邊三角形兩兩同用一角又同用一邊故爲同式連比例}今命甲乙半徑爲一率丙戊一分弧正矢爲二分三率之一則乙丙一分弧通弦爲二率丙庚{\small 倍丙戊}爲三率庚子丑與乙丙戊爲同式形{\small 丑角與丙角等子戊二角皆爲直角餘一角必等故爲同式}庚壬與丙戊等{\small 勾股形一銳角等爲同式若一邊又等則餘二邊必等丙乙戊角對丙丁一分弧戊乙壬角所對之弧與乙丙丁全弧等其角必倍于丙乙戊角戊乙庚角原與丙乙戊角等則庚乙壬角亦必與丙乙戊角等是三勾股形皆爲同式而乙戊與乙庚又爲三形兩兩同用之一邊故庚壬必與丙戊等也}己癸與庚壬等又作丙丁弧正弦線丙寅則丁寅爲正矢亦與丙戊等癸寅與丙子等今有甲乙半徑丙戊正矢求丁己全弧正矢先倍丙戊得丙寅與丙丑等次以甲乙與丙戊之比同於丙寅與子丑之比得子丑與丙丑相減餘丙子與癸寅等倍丙戊得丁寅己癸併與癸寅等之丙子相加得丁己卽乙丙丁全弧之正矢也}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-40.27,64.45) arc[start angle=122,end angle=180,radius=76];
\draw[line width=0.45pt] (0,0) -- (-40.27,64.45);
\draw[line width=0.45pt] (0,0) -- (-66.47,36.85);
\draw[line width=0.45pt] (0,0) -- (-76,0);
\draw[line width=0.45pt] (-40.27,64.45) -- (-40.27,0);
\draw[line width=0.45pt] (-40.27,64.45) -- (-76,0);
\draw[line width=0.45pt] (-40.27,64.45) -- (-66.47,36.85);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-40.27,64.45) -- (-49.8,27.61);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-66.47,36.85) -- (-40.27,36.85);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-49.8,27.61) -- (-40.27,27.61);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-49.8,36.85) -- (-49.8,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-66.47,36.85) -- (-66.47,0);
\node[inner sep=0pt] at (1.86,-2.22) {\FZ{甲}};
\node[inner sep=0pt] at (-40.27,67.35) {\FZ{乙}};
\node[inner sep=0pt] at (-68.98,38.3) {\FZ{丙}};
\node[inner sep=0pt] at (-78.05,-2.05) {\FZ{丁}};
\node[inner sep=0pt] at (-59.69,30.01) {\FZ{戊}};
\node[inner sep=0pt] at (-40.27,-2.9) {\FZ{己}};
\node[inner sep=0pt] at (-52.1,26) {\FZ{庚}};
\node[inner sep=0pt] at (-37.37,36.85) {\FZ{辛}};
\node[inner sep=0pt] at (-37.37,27.61) {\FZ{壬}};
\node[inner sep=0pt] at (-49.8,-2.9) {\FZ{癸}};
\node[inner sep=0pt] at (-51.05,39.01) {\FZ{子}};
\node[inner sep=0pt] at (-45.87,38.68) {\FZ{丑}};
\node[inner sep=0pt] at (-66.47,-2.9) {\FZ{寅}};
\end{tikzpicture}}{\SA{[卷四，第一葉後]}}{89}
\PrWith{\SAset}{\AtKey{oP092}}{\hyperlink{eP092}{\color{Ochre}92}}{此法設數求之甚易今欲累求之使通於無窮故必用借根方法法借一根爲半徑{\small 甲乙}爲連比例第一率又借一根爲一分弧通弦{\small 乙丙}爲連比例第二率二率自乘一率除之得三率{\small 丙庚}二歸之得二分三率之一爲一分弧正矢{\small 丙戊}率數求全弧正矢{\small 丁己}率數二因一分弧正矢率數得二分三率之二{\small 丙庚與丙丑等}爲第一條}{69.06mm}{\TabPiece{69.06mm}{[卷四，第二葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{10.71mm}}{\toprule \TabHead{一率} & \TabHead{二率} & \TabHead{三率} &  & \TabHead{一率} & \TabHead{二率} & \TabHead{二 三率}\\[2pt]\midrule
〇 & 一 &  &  & 〇 & 〇 & 一\\
〇 & 一 &  & 乘 & 二 &  & \\
\midrule
〇 & 〇 & 一 & 第一條 & 〇 & 〇 & 二\\
\bottomrule}{}}
\PrWith{\SAset}{}{}{又以半徑爲一率一分弧正矢二分三率之一爲三率第一條二分三率之二亦爲三率三率率數相乘一率除之得五率爲二分又二分五率之二{\small 子丑}爲應減之數以減第一條得二分三率之二少二次二分五率之二爲第二條倍一分弧正矢得二分三率之二{\small 丁寅癸己併}爲常加之數{\small 各分數弧求全弧俱加此數}與第二條相加得二分三率之四少二次二分五率之二爲第三條卽二分全弧正矢率數也}{79.33mm}{\TabPiece{79.33mm}{[卷四，第三葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{10.71mm}>{\raggedleft\arraybackslash}p{14.57mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{10.71mm}>{\raggedleft\arraybackslash}p{14.57mm}}{\toprule \TabHead{一率} & \TabHead{二 三率} & \TabHead{二 二 五率} &  & \TabHead{二 三率} & \TabHead{二 二 五率}\\[2pt]\midrule
〇 & 一 &  & 第一條 & 二 & 〇\\
〇 & 二 &  & 減 &  & 二\\
\midrule
〇 & 〇 & 二 & 第二條 & 二 & 二少\\
 &  &  & 加 & 二 & \\
\midrule
 &  &  & 第三條 & 四 & 二少\\
\bottomrule}{}}
\Or{}{}{又法以半徑爲連比例第一率二分弧通弦率數{\small 見前卷}爲第二率求得第三率率數爲四三率少四分五率之四{\small 見求十分弧通弦率數}二歸之得二分三率之四少二分又四分五率之四{\small 卽二分又二分五率之二}與前法得數同但分母分子之數變用以累求各分數弧正矢則不如本法爲簡便也設有本弧之正矢率數求倍弧之正矢率數法同前本弧之正矢如一分弧之正矢二倍弧之正矢如全弧之正矢後仿此}
\Or{\AtKey{oP093}}{\hyperlink{eP093}{\color{Ochre}93}}{設圜周一弧三分之命圜半徑爲連比例第一率一分弧正矢爲連比例第三率二分之一二分弧正矢率數如前題所得求三分全弧正矢率數幾何}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙類爲半徑乙丙丁戊爲圜周一弧乙丙類弧皆爲三分弧之一爲一分弧乙丙丁爲二分弧丙己戊庚皆爲一分弧正矢丁辛爲二分弧正矢戊壬爲三分全弧正矢試以乙辛爲軸將乙丙丁辛面右展爲乙癸子辛面則乙丁辛乙子辛乙己丑乙寅丑乙丙丁乙癸子各形皆兩兩相等乙辛線旁之兩乙角等{\small 甲丑辛與乙丑己甲子壬與乙子辛皆爲兩直線相交上二直角三角形爲同式二乙角必與二甲角等各甲角皆等則二乙角自等矣}故乙丁線右展爲乙子線必與乙壬線合丁子爲倍二分弧正矢自丁點與甲戊平行作丁卯線取癸寅一分弧正矢之分距乙壬平行作辰巳線丁子卯與甲丁戊爲同式形{\small 甲丁二角爲二平行線內相對之角必等癸子寅形與丁戊庚形同式相等寅子與丁庚旣平行癸子與丁戊亦必平行是丁子卯角與甲丁戊角亦爲二平行線內相對之角必等二角旣等餘一角必等故爲同式}子卯午與丁戊庚亦爲同式形{\small 子卯午與癸子寅同式故亦與丁戊庚同式}今有半徑{\small 甲乙類}有一分弧正矢{\small 丙己戊庚癸寅類}二分弧正矢{\small 丁辛及辛子}各率數求三分弧正矢{\small 戊壬}率數法置二分弧正矢率數二因之得二分三率之八少二次二分五率之四{\small 丁子與丁卯等}爲第一條}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-49.08,73.04) arc[start angle=123.9,end angle=180,radius=88];
\draw[line width=0.45pt] (0,0) -- (-49.08,73.04);
\draw[line width=0.45pt] (0,0) -- (-69.91,53.45);
\draw[line width=0.45pt] (0,0) -- (-83.35,28.21);
\draw[line width=0.45pt] (0,0) -- (-88,0);
\draw[line width=0.45pt] (-49.08,73.04) -- (-66.22,50.63);
\draw[line width=0.45pt] (-49.08,73.04) -- (-66.22,22.41);
\draw[line width=0.45pt] (-49.08,73.04) -- (-49.08,0);
\draw[line width=0.45pt] (-49.08,73.04) -- (-83.35,28.21);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-49.08,73.04) -- (-69.91,53.45);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-69.91,53.45) -- (-83.35,28.21);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-83.35,28.21) -- (-88,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-83.35,28.21) -- (-47.17,28.21);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-83.35,28.21) -- (-83.35,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-47.17,28.21) -- (-49.08,16.61);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-49.08,73.04) -- (-44.44,44.83);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-44.44,44.83) -- (-49.08,16.61);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-44.44,44.83) -- (-49.08,44.83);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-53.73,28.21) -- (-53.73,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] plot[smooth] coordinates {(-49.08,73.04) (-48.58,71.53) (-48.11,70) (-47.67,68.47) (-47.26,66.93) (-46.87,65.38) (-46.51,63.82) (-46.18,62.26) (-45.88,60.7) (-45.61,59.12) (-45.36,57.55) (-45.14,55.97) (-44.96,54.38) (-44.8,52.79) (-44.67,51.2) (-44.57,49.61) (-44.49,48.02) (-44.45,46.42) (-44.44,44.83) (-44.45,43.23) (-44.49,41.64) (-44.57,40.04) (-44.67,38.45) (-44.8,36.86) (-44.96,35.27) (-45.14,33.69) (-45.36,32.11) (-45.61,30.53) (-45.88,28.96) (-46.18,27.39) (-46.51,25.83) (-46.87,24.28) (-47.26,22.73) (-47.67,21.19) (-48.11,19.65) (-48.58,18.13) (-49.08,16.61)};
\node[inner sep=0pt] at (1.86,-2.22) {\FZ{甲}};
\node[inner sep=0pt] at (-49.08,75.94) {\FZ{乙}};
\node[inner sep=0pt] at (-72.42,54.9) {\FZ{丙}};
\node[inner sep=0pt] at (-86.16,28.96) {\FZ{丁}};
\node[inner sep=0pt] at (-89.86,-2.22) {\FZ{戊}};
\node[inner sep=0pt] at (-64.23,48.96) {\FZ{己}};
\node[inner sep=0pt] at (-83.1,-2.89) {\FZ{庚}};
\node[inner sep=0pt] at (-67.21,19.69) {\FZ{辛}};
\node[inner sep=0pt] at (-48.33,-2.8) {\FZ{壬}};
\node[inner sep=0pt] at (-41.54,44.83) {\FZ{癸}};
\node[inner sep=0pt] at (-46.66,15.21) {\FZ{子}};
\node[inner sep=0pt] at (-60.93,43.22) {\FZ{丑}};
\node[inner sep=0pt] at (-50.85,43.06) {\FZ{寅}};
\node[inner sep=0pt] at (-44.27,28.21) {\FZ{卯}};
\node[inner sep=0pt] at (-55.16,30.26) {\FZ{辰}};
\node[inner sep=0pt] at (-54.48,-2.8) {\FZ{巳}};
\node[inner sep=0pt] at (-47.7,30.18) {\FZ{午}};
\end{tikzpicture}}{\SA{[卷四，第四葉前]}}{98}
\TabRow{\TabPiece{40.60mm}{[卷四，第五葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{10.71mm}>{\raggedleft\arraybackslash}p{14.57mm}}{\toprule  & \TabHead{二 三率} & \TabHead{二 二 五率}\\[2pt]\midrule
 & 四 & 二少\\
乘 & 二 & \\
\midrule
第一條 & 八 & 四少\\
\bottomrule}{}\hss}
\PrWith{\SAset}{\AtKey{oP094}}{\hyperlink{eP094}{\color{Ochre}94}}{又以半徑爲一率一分弧正矢率數{\small 二分三率之一}爲三率第一條又爲三率三率率數相乘一率除之得五率爲二次二分五率之八少三次二分七率之四{\small 卯午}或取第一條率數降二位{\small 三率降爲五率五率降爲七率卽如三率乘一率除餘仿此}　得數亦同{\small 解見前求四分全弧通弦率數}爲應減之數以減第一條得二分三率之八少二次二分五率之十二多三次二分七率之四{\small 丁午}爲第二條又減一分弧正矢二分三率之一{\small 癸寅與辰午等}得二分三率之七少二次二分五率之十二多三次二分七率之四{\small 丁辰與庚巳等}爲第三條倍一分弧正矢率數得二次三率之二{\small 戊庚壬巳併}相加得二分三率之九少二次二分五率之十二多三次二分七率之四{\small 戊壬}爲第四條卽三分全弧正矢之率數也{\small 此題求得丁午與庚壬等加一戊庚卽得戊壬然與前後題加減有異故必先減癸寅後加戊庚壬巳併取其畫一也}}{70.29mm}{\TabPiece{70.29mm}{[卷四，第五葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{10.71mm}>{\raggedleft\arraybackslash}p{14.57mm}>{\raggedleft\arraybackslash}p{18.44mm}}{\toprule  & \TabHead{一率} & \TabHead{二 三率} & \TabHead{二 二 五率} & \TabHead{二 二 二 七率}\\[2pt]\midrule
 & 〇 & 一 &  & \\
 & 〇 & 八 & 四少 & \\
\midrule
 & 〇 & 〇 & 八 & \\
 & 〇 & 〇 & 〇 & 四少\\
\midrule
 & 〇 & 〇 & 八 & 四少\\
 &  &  &  & \\
第一條 &  & 八 & 四少 & \\
減 &  &  & 八 & 四少\\
\midrule
第二條 &  & 八 & 一二少 & 四多\\
減 &  & 一 &  & \\
\midrule
第三條 &  & 七 & 一二少 & 四多\\
加 &  & 二 &  & \\
\midrule
第四條 &  & 九 & 一二少 & 四多\\
\bottomrule}{}}
\Or{}{}{設圜周一弧四分之命圜半徑爲連比例第一率一分弧正矢爲連比例第三率二分之一二分弧正矢三分弧正矢各率數如前題所得求四分全弧正矢率數幾何}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙類爲半徑乙丙丁戊己爲圜周一弧乙丙類弧皆爲四分弧之一爲一分弧乙丙丁弧爲二分弧乙丙戊弧爲三分弧丁庚己辛皆爲一分弧正矢丁壬爲二分弧正矢戊癸爲三分弧正矢己子爲四分全弧正矢試以乙癸爲軸將乙丁戊癸面右展爲乙丑寅癸面其乙壬卯與乙卯辰乙丁壬與乙丑辰卯癸戊庚與卯癸寅巳丁戊庚與丑寅巳各形皆兩相等又自戊點與甲己平行作戊午線取丑巳一分弧正矢之分距乙子平行作未申線戊寅午與戊甲己寅午酉與戊己辛皆爲同式{\small 解見前}未酉與丑辰等{\small 未戌與丑巳戌酉與辰巳各等故未戌戌酉併與丑巳辰巳併亦等}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-40.87,86.86) arc[start angle=115.2,end angle=180,radius=96];
\draw[line width=0.45pt] (0,0) -- (-40.87,86.86);
\draw[line width=0.45pt] (0,0) -- (-63.49,72.01);
\draw[line width=0.45pt] (0,0) -- (-81.06,51.44);
\draw[line width=0.45pt] (0,0) -- (-92.19,26.78);
\draw[line width=0.45pt] (0,0) -- (-96,0);
\draw[line width=0.45pt] (-40.87,86.86) -- (-68.44,43.43);
\draw[line width=0.45pt] (-40.87,86.86) -- (-60.97,17.71);
\draw[line width=0.45pt] (-40.87,86.86) -- (-40.87,0);
\draw[line width=0.45pt] (-44.69,26.78) -- (-44.69,0);
\draw[line width=0.45pt] (-40.87,86.86) -- (-81.06,51.44);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-81.06,51.44) -- (-92.19,26.78);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-92.19,26.78) -- (-96,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-92.19,26.78) -- (-77.84,49.4);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-92.19,26.78) -- (-92.19,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-92.19,26.78) -- (-27.16,26.78);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-55.82,35.42) -- (-25.93,35.42);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-29.74,35.42) -- (-29.74,8.64);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-25.93,35.42) -- (-29.74,8.64);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-40.87,86.86) -- (-25.93,35.42);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-27.16,26.78) -- (-29.74,8.64);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] plot[smooth] coordinates {(-25.93,35.42) (-25.93,34.67) (-25.94,33.92) (-25.96,33.16) (-25.98,32.41) (-26,31.66) (-26.04,30.9) (-26.08,30.15) (-26.12,29.4) (-26.17,28.64) (-26.23,27.89) (-26.29,27.14) (-26.36,26.39) (-26.43,25.64) (-26.51,24.89) (-26.6,24.14) (-26.69,23.39) (-26.78,22.64) (-26.89,21.9) (-27,21.15) (-27.11,20.41) (-27.23,19.66) (-27.36,18.92) (-27.49,18.18) (-27.63,17.44) (-27.77,16.7) (-27.92,15.96) (-28.08,15.22) (-28.24,14.48) (-28.41,13.75) (-28.58,13.01) (-28.76,12.28) (-28.95,11.55) (-29.14,10.82) (-29.33,10.09) (-29.53,9.37) (-29.74,8.64)};
\node[inner sep=0pt] at (1.86,-2.22) {\FZ{甲}};
\node[inner sep=0pt] at (-40.87,89.76) {\FZ{乙}};
\node[inner sep=0pt] at (-65.71,73.87) {\FZ{丙}};
\node[inner sep=0pt] at (-83.68,52.66) {\FZ{丁}};
\node[inner sep=0pt] at (-95.04,27.29) {\FZ{戊}};
\node[inner sep=0pt] at (-98.05,-2.05) {\FZ{己}};
\node[inner sep=0pt] at (-76.29,47.19) {\FZ{庚}};
\node[inner sep=0pt] at (-92.19,-2.9) {\FZ{辛}};
\node[inner sep=0pt] at (-70.51,41.7) {\FZ{壬}};
\node[inner sep=0pt] at (-61.72,14.91) {\FZ{癸}};
\node[inner sep=0pt] at (-39.88,-2.73) {\FZ{子}};
\node[inner sep=0pt] at (-23.21,36.42) {\FZ{丑}};
\node[inner sep=0pt] at (-28.75,5.92) {\FZ{寅}};
\node[inner sep=0pt] at (-57.31,33.29) {\FZ{卯}};
\node[inner sep=0pt] at (-42.25,37.39) {\FZ{辰}};
\node[inner sep=0pt] at (-28.54,37.5) {\FZ{巳}};
\node[inner sep=0pt] at (-24.36,27.53) {\FZ{午}};
\node[inner sep=0pt] at (-46.82,25.29) {\FZ{未}};
\node[inner sep=0pt] at (-45.44,-2.8) {\FZ{申}};
\node[inner sep=0pt] at (-27.75,25.11) {\FZ{酉}};
\node[inner sep=0pt] at (-38.91,28.16) {\FZ{戌}};
\end{tikzpicture}}{\SA{[卷四，第六葉後]}}{112}
\PrWith{\SAset}{\AtKey{oP095}}{\hyperlink{eP095}{\color{Ochre}95}}{今有半徑{\small 甲乙類}有一分弧正矢{\small 己辛類}二分三分弧正矢{\small 丁壬戊癸}各率數求四分全弧正矢{\small 己子}率數法置三分弧正矢率數二因之得二分三率之十八少二次二分五率之二十四多三次二分七率之八{\small 戊寅與戊午等}爲第一條又取第一條率數降二位書之得二次二分五率之十八少三次二分七率之二十四多四次二分九率之八{\small 午酉}爲應減之數以減第一條得二分三率之十八少二次二分五率之四十二多三次二分七率之三十二少四次二分九率之八{\small 戊酉}爲第二條又減上二分弧正矢{\small 丑辰卽丁壬與未酉等}率數二分三率之四少二次二分五率之二得二分三率之十四少二次二分五率之四十多三次二分七率之三十二少四次二分九率之八{\small 戊未與辛申等}爲第三條倍一分弧正矢率數得二分三率之二{\small 己辛子申併}相加得二分三率之十六少二次二分五率之四十多三次二分七率之三十二少四次二分九率之八{\small 己子}爲第四條卽四分全弧正矢之率數也}{78.91mm}{\TabPiece{78.91mm}{[卷四，第七葉前]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.08mm}>{\raggedleft\arraybackslash}p{10.02mm}>{\raggedleft\arraybackslash}p{13.61mm}>{\raggedleft\arraybackslash}p{17.21mm}>{\raggedleft\arraybackslash}p{20.80mm}}{\toprule  & \TabHead{二 三率} & \TabHead{二 二 五率} & \TabHead{二 二 二 七率} & \TabHead{二 二 二 二 九率}\\[2pt]\midrule
 & 九 & 一二少 & 四多 & \\
乘 & 二 &  &  & \\
\midrule
第一條 & 一八 & 二四少 & 八多 & \\
減 &  & 一八 & 二四少 & 八多\\
\midrule
第二條 & 一八 & 四二少 & 三二多 & 八少\\
減 & 四 & 二少 &  & \\
\midrule
第三條 & 一四 & 四〇少 & 三二多 & 八少\\
加 & 二 &  &  & \\
\midrule
第四條 & 一六 & 四〇少 & 三二多 & 八少\\
\bottomrule}{}}
\Or{}{}{設圜周一弧五分之命圜半徑爲連比例第一率一分弧正矢爲連比例第三率二分之一三分弧正矢四分弧正矢各率數如前題所得求五分全弧正矢率數幾何}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙類爲半徑乙丙丁戊爲圜周一弧乙己類弧皆爲五分之一爲一分弧乙己丙爲三分弧乙丙丁爲四分弧丙庚戊辛皆爲一分弧正矢丙壬爲三分弧正矢丁癸爲四分弧正矢戊子爲五分全弧正矢試以乙癸爲軸將乙丙丁癸面右展爲乙丑寅癸面其左右二形內各三角形及四不等邊形皆兩兩相等{\small 見前題}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-33.38,94.26) arc[start angle=109.5,end angle=180,radius=100];
\draw[line width=0.45pt] (0,0) -- (-33.38,94.26);
\draw[line width=0.45pt] (0,0) -- (-88.13,47.26);
\draw[line width=0.45pt] (0,0) -- (-96.99,24.36);
\draw[line width=0.45pt] (0,0) -- (-100,0);
\draw[line width=0.45pt] (-33.38,94.26) -- (-65.18,34.95);
\draw[line width=0.45pt] (-33.38,94.26) -- (-53.67,13.48);
\draw[line width=0.45pt] (-33.38,94.26) -- (-33.38,0);
\draw[line width=0.45pt] (-10.36,26.96) -- (-10.36,2.6);
\draw[line width=0.45pt] (-36.39,24.36) -- (-36.39,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-33.38,94.26) -- (-88.13,47.26);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-88.13,47.26) -- (-96.99,24.36);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-96.99,24.36) -- (-100,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-96.99,24.36) -- (-85.48,45.83);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-96.99,24.36) -- (-96.99,0);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-96.99,24.36) -- (-7.67,24.36);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-33.38,94.26) -- (-7.34,26.96);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-7.34,26.96) -- (-10.36,2.6);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] (-50.29,26.96) -- (-7.34,26.96);
\draw[line width=0.45pt,dash pattern=on .7pt off 1.5pt] plot[smooth] coordinates {(-33.38,94.26) (-32.02,92.73) (-30.68,91.17) (-29.38,89.59) (-28.11,87.98) (-26.88,86.34) (-25.68,84.68) (-24.51,82.99) (-23.38,81.28) (-22.29,79.55) (-21.23,77.79) (-20.2,76.02) (-19.21,74.22) (-18.26,72.4) (-17.35,70.56) (-16.47,68.71) (-15.64,66.84) (-14.84,64.95) (-14.08,63.04) (-13.36,61.12) (-12.68,59.19) (-12.04,57.24) (-11.44,55.28) (-10.88,53.31) (-10.36,51.32) (-9.88,49.33) (-9.44,47.33) (-9.04,45.32) (-8.69,43.3) (-8.37,41.27) (-8.1,39.24) (-7.87,37.2) (-7.68,35.16) (-7.53,33.11) (-7.43,31.06) (-7.36,29.01) (-7.34,26.96)};
\node[inner sep=0pt] at (2.51,-1.45) {\FZ{甲}};
\node[inner sep=0pt] at (-33.38,97.16) {\FZ{乙}};
\node[inner sep=0pt] at (-57.2,85.51) {\FZ{己}};
\node[inner sep=0pt] at (-90.76,48.48) {\FZ{丙}};
\node[inner sep=0pt] at (-99.84,24.87) {\FZ{丁}};
\node[inner sep=0pt] at (-102.05,-2.05) {\FZ{戊}};
\node[inner sep=0pt] at (-83.33,44.03) {\FZ{庚}};
\node[inner sep=0pt] at (-96.99,-2.9) {\FZ{辛}};
\node[inner sep=0pt] at (-66.58,32.53) {\FZ{壬}};
\node[inner sep=0pt] at (-54.66,10.76) {\FZ{癸}};
\node[inner sep=0pt] at (-32.63,-2.8) {\FZ{子}};
\node[inner sep=0pt] at (-4.54,27.71) {\FZ{丑}};
\node[inner sep=0pt] at (-11.02,-2.15) {\FZ{寅}};
\node[inner sep=0pt] at (-4.91,23.88) {\FZ{卯}};
\node[inner sep=0pt] at (-9.16,29.04) {\FZ{辰}};
\node[inner sep=0pt] at (-8.23,22.87) {\FZ{巳}};
\node[inner sep=0pt] at (-38.52,22.87) {\FZ{午}};
\node[inner sep=0pt] at (-37.14,-2.8) {\FZ{未}};
\node[inner sep=0pt] at (-34.92,28.8) {\FZ{申}};
\end{tikzpicture}}{\SA{[卷四，第八葉後]}}{119}
\Or{\AtKey{oP096}}{\hyperlink{eP096}{\color{Ochre}96}}{自丁與甲戊作平行線截丑寅線於卯截辰寅線於巳丁寅卯與甲丁戊寅卯巳與丁戊辛皆爲同式形{\small 見前題}又取丑辰之分距乙子平行作午未線則丑申與巳午等{\small 見前題}今有半徑{\small 甲乙類}有一分弧正矢{\small 戊辛類}三分四分弧正矢{\small 丙壬丁癸}各率數求五分全弧正矢{\small 戊子}率數法置四分弧正矢率數二因之得三率三十二分{\small 分母見前}少五率八十分多七率六十四分少九率十六分{\small 丁寅}爲第一條又取第一條率數降二位書之得五率三十二分少七率八十分多九率六十四分少十一率十六分{\small 十一率分母爲五次二分向後分母俱遞加二分一次}爲應減之數{\small 卯巳}以減第一條得三率三十二分少五率一百一十二分多七率一百四十四分少九率八十分多十一率十六分{\small 丁巳}爲第二條又減三分弧正矢{\small 丙壬與丑申及巳午皆等}率數三率九分少五率十二分多七率四分得三率二十三分少五率一百分多七率一百四十分少九率八十分多十二率十六分{\small 丁午與辛未等}爲第三條倍一分弧正矢得三率二分{\small 戊辛子未併}相加得三率二十五分少五率一百分多七率一百四十分少九率八十分多十一率十六分{\small 戊子}爲第四條卽五分全弧正矢之率數也}
\TabRow{\TabPiece{164.00mm}{[卷四，第九葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{19.71mm}>{\raggedleft\arraybackslash}p{23.57mm}>{\raggedleft\arraybackslash}p{27.44mm}>{\raggedleft\arraybackslash}p{31.30mm}>{\raggedleft\arraybackslash}p{38.19mm}}{\toprule  & \TabHead{二 三率} & \TabHead{二 二 五率} & \TabHead{二 二 二 七率} & \TabHead{二 二 二 二 九率} & \TabHead{二 二 二 二 二 十一率}\\[2pt]\midrule
 & 一六 & 四〇少 & 三二多 & 八少 & \\
乘 & 二 &  &  &  & \\
\midrule
第一條 & 三二 & 八〇少 & 六四多 & 一六少 & \\
減 &  & 三二 & 八〇少 & 六四多 & 一六少\\
\midrule
第二條 & 三二 & 一一二少 & 一四四多 & 八〇少 & 一六多\\
減 & 九 & 一二少 & 四多 &  & \\
\midrule
第三條 & 二三 & 一〇〇少 & 一四〇多 & 八〇少 & 一六多\\
加 & 二 &  &  &  & \\
\midrule
第四條 & 二五 & 一〇〇少 & 一四〇多 & 八〇少 & 一六多\\
\bottomrule}{}\hss}
\Or{}{}{按此逐層加減遞求之法與求通弦率數隔一位加減遞求之法畧同次設以兩分數弧正矢率數求兩分數乘得一分數弧正矢率數之法}
\Or{\AtKey{oP097}}{\hyperlink{eP097}{\color{Ochre}97}}{設圜半徑爲連比例第一率一分弧正矢爲連比例第三率二分之一二分全弧正矢率數五分全弧正矢率數俱如前題所得求十分{\small 二五相乘之數}全弧正矢率數幾何}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙類爲半徑乙丙丁爲十分全弧乙丙爲一分弧乙丙戊爲五分弧爲全弧二分之一丙己爲一分弧正矢戊庚爲五分弧正矢丁辛爲全弧正矢法以甲乙半徑爲連比例第一率戊庚五分弧正矢率數爲連比例第三率求得連比例第五率率數{\small 二分弧率數至五率止故不用後率}次以二分弧正矢三率五率各率數乘上三率及所得五率各率數相減卽得全弧正矢率數{\small 若以二分弧正矢率數爲三率求得五率至十七率各率數次以五分弧正矢各率數乘上所得各率數加減之亦得}蓋以五分弧爲一分弧十分全弧爲二分全弧立算也法與求十分弧通弦率數無異不復詳著惟列加減乘除之數以備參考其所得第二條卽十分全弧正矢之率數也}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-22.79,66.19) arc[start angle=109,end angle=180,radius=70];
\draw[line width=0.45pt] (0,0) -- (-22.79,66.19);
\draw[line width=0.45pt] (0,0) -- (-30.8,62.86);
\draw[line width=0.45pt] (0,0) -- (-56.99,40.65);
\draw[line width=0.45pt] (0,0) -- (-70,0);
\draw[line width=0.45pt] (-22.79,66.19) -- (-30.56,62.38);
\draw[line width=0.45pt] (-22.79,66.19) -- (-46.39,33.09);
\draw[line width=0.45pt] (-22.79,66.19) -- (-22.79,0);
\node[inner sep=0pt] at (1.86,-2.22) {\FZ{甲}};
\node[inner sep=0pt] at (-22.04,68.99) {\FZ{乙}};
\node[inner sep=0pt] at (-32.02,65.49) {\FZ{丙}};
\node[inner sep=0pt] at (-59.36,42.31) {\FZ{戊}};
\node[inner sep=0pt] at (-72.05,-2.05) {\FZ{丁}};
\node[inner sep=0pt] at (-32.85,60.77) {\FZ{己}};
\node[inner sep=0pt] at (-47.84,30.58) {\FZ{庚}};
\node[inner sep=0pt] at (-22.79,-2.9) {\FZ{辛}};
\end{tikzpicture}}{\SA{[卷四，第十葉前]}}{91}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第十一葉前]}{\TabType{\SAset}{8.0}{11.4}{7.3}{0.7mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{17.67mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{6.60mm}>{\centering\arraybackslash}p{12.08mm}>{\centering\arraybackslash}p{17.67mm}>{\centering\arraybackslash}p{17.76mm}>{\centering\arraybackslash}p{18.12mm}>{\centering\arraybackslash}p{18.32mm}>{\centering\arraybackslash}p{18.53mm}>{\centering\arraybackslash}p{18.73mm}}{\toprule  & \TabHead{一率} & \TabHead{二 三率} & \TabHead{二 二 五率} & \TabHead{二 二 二 七率} & \TabHead{二 二 二 二 九率} & \TabHead{二 二 二 二 二 十一率} & \TabHead{二 二 二 二 二 二 十三率} & \TabHead{二 二 二 二 二 二 二 十五率} & \TabHead{二 二 二 二 二 二 二 二 十七率}\\[2pt]\midrule
 & 〇 & 二五 & 一〇〇少 & 一四〇多 & 八〇少 & 一六多 &  &  & \\
 & 〇 & 二五 & 一〇〇少 & 一四〇多 & 八〇少 & 一六多 &  &  & \\
\midrule
 &  & 〇 & 六二五 & 二五〇〇少 & 三五〇〇多 & 二〇〇〇少 & 四〇〇多 &  & \\
 &  &  & 〇 & 二五〇〇少 & 一〇〇〇〇多 & 一四〇〇〇少 & 八〇〇〇多 & 一六〇〇少 & \\
 &  &  &  & 〇 & 三五〇〇多 & 一四〇〇〇少 & 一九六〇〇多 & 一一二〇〇少 & 二二四〇多\\
 &  &  &  &  & 〇 & 二〇〇〇少 & 八〇〇〇多 & 一一二〇〇少 & 六四〇〇多\\
 &  &  &  &  &  & 〇 & 四〇〇多 & 一六〇〇少 & 二二四〇多\\
\midrule
五率 &  &  & 六二五 & 五〇〇〇少 & 一七〇〇〇多 & 三二〇〇〇少 & 三六四〇〇多 & 二五六〇〇少 & 一〇八八〇多\\
乘 &  &  & 二 &  &  &  &  &  & \\
\midrule
應減五率率數 &  &  & 一二五〇 & 一〇〇〇〇少 & 三四〇〇〇多 & 六四〇〇〇少 & 七二八〇〇多 & 五一二〇〇少 & 二一七六〇多\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{8.0}{11.4}{7.3}{0.7mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{9.24mm}>{\centering\arraybackslash}p{9.24mm}>{\centering\arraybackslash}p{14.86mm}>{\centering\arraybackslash}p{17.67mm}>{\centering\arraybackslash}p{18.04mm}>{\centering\arraybackslash}p{19.62mm}>{\centering\arraybackslash}p{20.50mm}>{\centering\arraybackslash}p{21.38mm}>{\centering\arraybackslash}p{22.26mm}}{\toprule  & \TabHead{二 三率} & \TabHead{二 二 五率} & \TabHead{二 二 二 七率} & \TabHead{二 二 二 二 九率} & \TabHead{二 二 二 二 二 十一率} & \TabHead{二 二 二 二 二 二 十三率} & \TabHead{二 二 二 二 二 二 二 十五率} & \TabHead{二 二 二 二 二 二 二 二 十七率}\\[2pt]\midrule
三率 & 二五 & 一〇〇少 & 一四〇多 & 八〇少 & 一六多 &  &  & \\
乘 & 四 &  &  &  &  &  &  & \\
\midrule
第一條 & 一〇〇 & 四〇〇少 & 五六〇多 & 三二〇少 & 六四多 &  &  & \\
減 &  & 一二五〇 & 一〇〇〇〇少 & 三四〇〇〇多 & 六四〇〇〇少 & 七二八〇〇多 & 五一二〇〇少 & 二一七六〇多\\
\midrule
第二條 & 一〇〇 & 一六五〇少 & 一〇五六〇多 & 三四三二〇少 & 六四〇六四多 & 七二八〇〇少 & 五一二〇〇多 & 二一七六〇少\\
\bottomrule}{}\hss}
\Or{\AtKey{oP098}}{\hyperlink{eP098}{\color{Ochre}98}}{設圜半徑爲連比例第一率一分弧正矢爲連比例第三率二分之一十分全弧正矢率數如前題所得求百分全弧正矢率數幾何}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙類爲半徑乙丙丁爲百分全弧乙丙爲一分弧乙丙戊爲十分弧爲全弧十分之一乙丙弧之正矢爲一分弧正矢戊己爲十分弧正矢丁庚爲百分全弧正矢}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-12.16,68.94) arc[start angle=100,end angle=180,radius=70];
\draw[line width=0.3pt] (-12.97,67.97) -- (-13.27,69.55);
\draw[line width=0.3pt] (-13.91,67.79) -- (-14.24,69.35);
\draw[line width=0.3pt] (-14.86,67.59) -- (-15.2,69.15);
\draw[line width=0.3pt] (-15.8,67.37) -- (-16.17,68.93);
\draw[line width=0.3pt] (-16.74,67.14) -- (-17.13,68.7);
\draw[line width=0.3pt] (-17.68,66.9) -- (-18.09,68.45);
\draw[line width=0.3pt] (-18.61,66.65) -- (-19.04,68.19);
\draw[line width=0.3pt] (-19.54,66.38) -- (-19.99,67.92);
\draw[line width=0.3pt] (-20.46,66.11) -- (-20.94,67.63);
\draw[line width=0.45pt] (0,0) -- (-12.16,68.94);
\draw[line width=0.45pt] (0,0) -- (-21.63,66.57);
\draw[line width=0.45pt] (0,0) -- (-70,0);
\draw[line width=0.45pt] (-12.16,68.94) -- (-21.42,65.93);
\draw[line width=0.45pt] (-12.16,68.94) -- (-12.16,0);
\node[inner sep=0pt] at (1.86,-2.22) {\FZ{甲}};
\node[inner sep=0pt] at (-10.1,70.99) {\FZ{乙}};
\node[inner sep=0pt] at (-13.74,72.31) {\FZ{丙}};
\node[inner sep=0pt] at (-22.86,69.2) {\FZ{戊}};
\node[inner sep=0pt] at (-72.05,-2.05) {\FZ{丁}};
\node[inner sep=0pt] at (-22.82,63.5) {\FZ{己}};
\node[inner sep=0pt] at (-12.16,-2.9) {\FZ{庚}};
\end{tikzpicture}}{\SA{[卷四，第十一葉後]}}{94}
\PrWith{\SAset}{\AtKey{oP099}}{\hyperlink{eP099}{\color{Ochre}99}}{法以甲乙半徑爲連比例第一率戊己十分弧正矢率數爲連比例第三率求得連比例第五率第七率至第十七率各率數次以十分弧正矢各率共數徧乘所得各率諸數逐條加減之卽得全弧正矢率數蓋以十分弧爲一分弧百分全弧爲十分全弧立算也法與求百分弧通弦無異故不詳其法而載其數至千分萬分弧並此圖亦省之}{76.21mm}{\TabPiece{76.21mm}{[卷四，第十一葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{7.55mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{10.92mm}>{\raggedleft\arraybackslash}p{17.67mm}>{\raggedleft\arraybackslash}p{24.42mm}}{\toprule  & \TabHead{一率} & \TabHead{二 三率} & \TabHead{二 二 五率} & \TabHead{二 二 二 七率}\\[2pt]\midrule
 & 〇 & 一〇〇 & 一六五〇少 & 一〇五六〇多\\
 & 〇 & 一〇〇 & 一六五〇少 & 一〇五六〇多\\
\midrule
 & 〇 & 〇 & 一〇〇〇〇 & 一六五〇〇〇少\\
 &  &  &  & 一六五〇〇〇少\\
\midrule
五率 &  &  & 一〇〇〇〇 & 三三〇〇〇〇少\\
\bottomrule}{}}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第十二葉前]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\centering\arraybackslash}p{25.55mm}>{\centering\arraybackslash}p{28.64mm}>{\centering\arraybackslash}p{31.73mm}>{\centering\arraybackslash}p{33.71mm}>{\centering\arraybackslash}p{37.17mm}}{\toprule \TabHead{二 二 二 二 九率} & \TabHead{二 二 二 二 二 十一率} & \TabHead{二 二 二 二 二 二 十三率} & \TabHead{二 二 二 二 二 二 二 十五率} & \TabHead{二 二 二 二 二 二 二 二 十七率}\\[2pt]\midrule
三四三二〇少 & 六四〇六四多 & 七二八〇〇少 & 五一二〇〇多 & \\
三四三二〇少 & 六四〇六四多 & 七二八〇〇少 & 五一二〇〇多 & \\
\midrule
一〇五六〇〇〇多 & 三四三二〇〇〇少 & 六四〇六四〇〇多 & 七二八〇〇〇〇少 & 五一二〇〇〇〇多\\
二七二二五〇〇多 & 一七四二四〇〇〇少 & 五六六二八〇〇〇多 & 一〇五七〇五六〇〇少 & 一二〇一二〇〇〇〇多\\
一〇五六〇〇〇多 & 一七四二四〇〇〇少 & 一一一五一三六〇〇多 & 三六二四一九二〇〇少 & 六七六五一五八四〇多\\
 & 三四三二〇〇〇少 & 五六六二八〇〇〇多 & 三六二四一九二〇〇少 & 一一七七八六二四〇〇多\\
 &  & 六四〇六四〇〇多 & 一〇五七〇五六〇〇少 & 六七六五一五八四〇多\\
 &  &  & 七二八〇〇〇〇少 & 一二〇一二〇〇〇〇多\\
 &  &  &  & 五一二〇〇〇〇多\\
\midrule
四八三四五〇〇多 & 四一七一二〇〇〇少 & 二三七五八二四〇〇多 & 九五〇八〇九六〇〇少 & 二七八一三七四〇八〇多\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷四，第十二葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{10.85mm}>{\raggedleft\arraybackslash}p{14.93mm}>{\raggedleft\arraybackslash}p{21.68mm}>{\raggedleft\arraybackslash}p{28.43mm}>{\raggedleft\arraybackslash}p{35.18mm}>{\raggedleft\arraybackslash}p{41.93mm}}{\toprule \TabHead{一率} & \TabHead{二 三率} & \TabHead{二 二 五率} & \TabHead{二 二 二 七率} & \TabHead{二 二 二 二 九率} & \TabHead{二 二 二 二 二 十一率}\\[2pt]\midrule
〇 & 一〇〇 & 一六五〇少 & 一〇五六〇多 & 三四三二〇少 & 六四〇六四多\\
〇 & 〇 & 一〇〇〇〇 & 三三〇〇〇〇少 & 四八三四五〇〇多 & 四一七一二〇〇〇少\\
\midrule
〇 & 〇 & 〇 & 一〇〇〇〇〇〇 & 一六五〇〇〇〇〇少 & 一〇五六〇〇〇〇〇多\\
 &  &  &  & 三三〇〇〇〇〇〇少 & 五四四五〇〇〇〇〇多\\
 &  &  &  &  & 四八三四五〇〇〇〇多\\
 &  & 七率 & 一〇〇〇〇〇〇 & 四九五〇〇〇〇〇少 & 一一三三五五〇〇〇〇多\\
 &  &  &  &  & \\
〇 & 一〇〇 & 一六五〇少 & 一〇五六〇多 & 三四三二〇少 & 六四〇六四多\\
〇 & 〇 & 〇 & 一〇〇〇〇〇〇 & 四九五〇〇〇〇〇少 & 一一三三五五〇〇〇〇多\\
\midrule
〇 & 〇 & 〇 & 〇 & 一〇〇〇〇〇〇〇〇 & 一六五〇〇〇〇〇〇〇少\\
 &  &  &  &  & 四九五〇〇〇〇〇〇〇少\\
 &  &  & 九率 & 一〇〇〇〇〇〇〇〇 & 六六〇〇〇〇〇〇〇〇少\\
 &  &  &  &  & \\
〇 & 一〇〇 & 一六五〇少 & 一〇五六〇多 & 三四三二〇少 & 六四〇六四多\\
 & 〇 & 〇 & 〇 & 一〇〇〇〇〇〇〇〇 & 六六〇〇〇〇〇〇〇〇少\\
\midrule
〇 & 〇 & 〇 & 〇 & 〇 & 一〇〇〇〇〇〇〇〇〇〇\\
 &  &  &  & 十一率 & 一〇〇〇〇〇〇〇〇〇〇\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷四，第十三葉前]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedleft\arraybackslash}p{34.75mm}>{\raggedleft\arraybackslash}p{39.96mm}>{\raggedleft\arraybackslash}p{87.09mm}}{\toprule \TabHead{二 二 二 二 二 二 十三率} & \TabHead{二 二 二 二 二 二 二 十五率} & \TabHead{二 二 二 二 二 二 二 二 十七率}\\[2pt]\midrule
七二八〇〇少 & 五一二〇〇多 & \\
二三七五八二四〇〇多 & 九五〇八〇九六〇〇少 & \\
\midrule
三四三二〇〇〇〇〇少 & 六四〇六四〇〇〇〇多 & 七二八〇〇〇〇〇〇少\\
三四八四八〇〇〇〇〇少 & 一一三二五六〇〇〇〇〇多 & 二一一四一一二〇〇〇〇少\\
七九七六九二五〇〇〇少 & 五一〇五二三二〇〇〇〇多 & 一六五九二〇〇四〇〇〇〇少\\
四一七一二〇〇〇〇〇少 & 六八八二四八〇〇〇〇〇多 & 四四〇四七八七二〇〇〇〇少\\
 & 二三七五八二四〇〇〇〇多 & 三九二〇一〇九六〇〇〇〇少\\
 &  & 九五〇八〇九六〇〇〇〇少\\
一五九七六一二五〇〇〇少 & 一五五六〇一六〇〇〇〇〇多 & 一一一五三五九八〇〇〇〇〇少\\
 &  & \\
七二八〇〇少 & 五一二〇〇多 & \\
一五九七六一二五〇〇〇少 & 一五五六〇一六〇〇〇〇〇多 & \\
\midrule
一〇五六〇〇〇〇〇〇〇多 & 三四三二〇〇〇〇〇〇〇少 & 六四〇六四〇〇〇〇〇〇多\\
八一六七五〇〇〇〇〇〇多 & 五二二七二〇〇〇〇〇〇〇少 & 一六九八八四〇〇〇〇〇〇〇多\\
一一三三五五〇〇〇〇〇〇多 & 一八七〇三五七五〇〇〇〇〇少 & 一一九七〇二八八〇〇〇〇〇〇多\\
 & 一五九七六一二五〇〇〇〇〇少 & 二六三六〇六〇六二五〇〇〇〇多\\
 &  & 一五五六〇一六〇〇〇〇〇〇〇多\\
二〇五五九〇〇〇〇〇〇〇多 & 四〇二五〇一〇〇〇〇〇〇〇少 & 五五六五三九五八二五〇〇〇〇多\\
 &  & \\
七二八〇〇少 & 五一二〇〇多 & \\
二〇五五九〇〇〇〇〇〇〇多 & 四〇二五〇一〇〇〇〇〇〇〇少 & \\
\midrule
一六五〇〇〇〇〇〇〇〇〇少 & 一〇五六〇〇〇〇〇〇〇〇〇多 & 三四三二〇〇〇〇〇〇〇〇〇少\\
六六〇〇〇〇〇〇〇〇〇〇少 & 一〇八九〇〇〇〇〇〇〇〇〇〇多 & 六九六九六〇〇〇〇〇〇〇〇〇少\\
 & 二〇五五九〇〇〇〇〇〇〇〇〇多 & 三三九二二三三〇〇〇〇〇〇〇〇少 [三三九二二三五〇〇〇〇〇〇〇〇少]\\
 &  & 四〇二五〇一〇〇〇〇〇〇〇〇〇少\\
八二五〇〇〇〇〇〇〇〇〇少 & 三二五〇五〇〇〇〇〇〇〇〇〇多 & 八一四八五二五〇〇〇〇〇〇〇〇少\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷四，第十三葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{10.85mm}>{\raggedleft\arraybackslash}p{14.93mm}>{\raggedleft\arraybackslash}p{21.68mm}>{\raggedleft\arraybackslash}p{28.43mm}>{\raggedleft\arraybackslash}p{35.18mm}>{\raggedleft\arraybackslash}p{41.93mm}}{\toprule \TabHead{一率} & \TabHead{二 三率} & \TabHead{二 二 五率} & \TabHead{二 二 二 七率} & \TabHead{二 二 二 二 九率} & \TabHead{二 二 二 二 二 十一率}\\[2pt]\midrule
〇 & 一〇〇 & 一六五〇少 & 一〇五六〇多 & 三四三二〇少 & 六四〇六四多\\
〇 & 〇 & 〇 & 一〇〇〇〇〇〇 & 四九五〇〇〇〇〇少 & 一一三三五五〇〇〇〇多\\
\midrule
〇 & 〇 & 〇 & 〇 & 一〇〇〇〇〇〇〇〇 & 一六五〇〇〇〇〇〇〇少\\
 &  &  &  &  & 四九五〇〇〇〇〇〇〇少\\
 &  &  & 九率 & 一〇〇〇〇〇〇〇〇 & 六六〇〇〇〇〇〇〇〇少\\
 &  &  &  &  & \\
〇 & 一〇〇 & 一六五〇少 & 一〇五六〇多 & 三四三二〇少 & 六四〇六四多\\
〇 & 〇 & 〇 & 〇 & 一〇〇〇〇〇〇〇〇 & 六六〇〇〇〇〇〇〇〇少\\
\midrule
〇 & 〇 & 〇 & 〇 & 〇 & 一〇〇〇〇〇〇〇〇〇〇\\
 &  &  &  & 十一率 & 一〇〇〇〇〇〇〇〇〇〇\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷四，第十四葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{47.58mm}>{\raggedleft\arraybackslash}p{54.32mm}>{\raggedleft\arraybackslash}p{57.70mm}}{\toprule \TabHead{二 二 二 二 二 二 十三率} & \TabHead{二 二 二 二 二 二 二 十五率} & \TabHead{二 二 二 二 二 二 二 二 十七率}\\[2pt]\midrule
七二八〇〇少 & 五一二〇〇多 & \\
一五九七六一二五〇〇〇少 & 一五五六〇一六〇〇〇〇〇多 & \\
\midrule
一〇五六〇〇〇〇〇〇〇多 & 三四三二〇〇〇〇〇〇〇少 & 六四〇六四〇〇〇〇〇〇多\\
八一六七五〇〇〇〇〇〇多 & 五二二七二〇〇〇〇〇〇〇少 & 一六九八八四〇〇〇〇〇〇〇多\\
一一三三五五〇〇〇〇〇〇多 & 一八七〇三五七五〇〇〇〇〇少 & 一一九七〇二八八〇〇〇〇〇〇多\\
 & 一五九七六一二五〇〇〇〇〇少 & 二六三六〇六〇六二五〇〇〇〇多\\
 &  & 一五五六〇一六〇〇〇〇〇〇〇多\\
二〇五五九〇〇〇〇〇〇〇多 & 四〇二五〇一〇〇〇〇〇〇〇少 & 五五六五三九五八二五〇〇〇〇多\\
 &  & \\
七二八〇〇少 & 五一二〇〇多 & \\
二〇五五九〇〇〇〇〇〇〇多 & 四〇二五〇一〇〇〇〇〇〇〇少 & \\
\midrule
一六五〇〇〇〇〇〇〇〇〇少 & 一〇五六〇〇〇〇〇〇〇〇〇多 & 三四三二〇〇〇〇〇〇〇〇〇少\\
六六〇〇〇〇〇〇〇〇〇〇少 & 一〇八九〇〇〇〇〇〇〇〇〇〇多 & 六九六九六〇〇〇〇〇〇〇〇〇少\\
 & 二〇五五九〇〇〇〇〇〇〇〇〇多 & 三三九二二三五〇〇〇〇〇〇〇〇少\\
 &  & 四〇二五〇一〇〇〇〇〇〇〇〇〇少\\
八二五〇〇〇〇〇〇〇〇〇少 & 三二五〇五〇〇〇〇〇〇〇〇〇多 & 八一四八五二五〇〇〇〇〇〇〇〇少\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷四，第十四葉後]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedleft\arraybackslash}p{7.99mm}>{\raggedleft\arraybackslash}p{11.64mm}>{\raggedleft\arraybackslash}p{33.67mm}>{\raggedleft\arraybackslash}p{42.95mm}>{\raggedleft\arraybackslash}p{22.36mm}>{\raggedleft\arraybackslash}p{36.39mm}}{\toprule \TabHead{一率} & \TabHead{二 三率} & \TabHead{二 二 五率} & \TabHead{二 二 二 七率} & \TabHead{二 二 二 二 九率} & \TabHead{二 二 二 二 二 十一率}\\[2pt]\midrule
〇 & 一〇〇 & 一六五〇少 & 一〇五六〇少 [一〇五六〇多] & 三四三二〇少 & 六四〇六四多\\
〇 & 〇 & 〇 & 〇 & 〇 & 一〇〇〇〇〇〇〇〇〇〇\\
\midrule
〇 & 〇 & 〇 & 〇 & 〇 & 〇\\
 &  &  &  &  & 十三率\\
 &  &  &  &  & \\
〇 & 一〇〇 & 一六五少 [一六五〇少] & 一〇五六〇多 & 三四三二〇少 & 六四〇六四多\\
〇 & 〇 & 〇 & 〇 & 〇 & 〇\\
\midrule
〇 & 〇 &  & 〇 & 〇 & 〇\\
 &  &  &  &  & \\
〇 & 一〇〇 & 一六五少 [一六五〇少] & 一〇五六〇多 & 三四三二〇少 & 六四〇六四多\\
〇 & 〇 & 〇 & 〇 & 〇 & 〇\\
\midrule
〇 & 〇 & 〇 & 〇 & 〇 & 〇\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷四，第十五葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{45.33mm}>{\raggedleft\arraybackslash}p{52.08mm}>{\raggedleft\arraybackslash}p{62.20mm}}{\toprule \TabHead{二 二 二 二 二 二 十三率} & \TabHead{二 二 二 二 二 二 二 十五率} & \TabHead{二 二 二 二 二 二 二 二 十七率}\\[2pt]\midrule
七二八〇〇少 & 五一二〇〇多 & \\
八二五〇〇〇〇〇〇〇〇〇少 & 三二五〇五〇〇〇〇〇〇〇〇〇多 & \\
\midrule
一〇〇〇〇〇〇〇〇〇〇〇〇 & 一六五〇〇〇〇〇〇〇〇〇〇〇少 & 一〇五六〇〇〇〇〇〇〇〇〇〇〇多\\
 & 八二五〇〇〇〇〇〇〇〇〇〇〇少 & 一三六一二五〇〇〇〇〇〇〇〇〇〇多\\
 &  & 三二五〇五〇〇〇〇〇〇〇〇〇〇〇多\\
一〇〇〇〇〇〇〇〇〇〇〇〇 & 九九〇〇〇〇〇〇〇〇〇〇〇〇少 & 四七一七三五〇〇〇〇〇〇〇〇〇〇多\\
 &  & \\
七二八〇〇少 & 五一二〇〇多 & \\
一〇〇〇〇〇〇〇〇〇〇〇〇 & 九九〇〇〇〇〇〇〇〇〇〇〇〇少 & \\
\midrule
〇 & 一〇〇〇〇〇〇〇〇〇〇〇〇〇〇 & 一六五〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
 &  & 九九〇〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
十五率 & 一〇〇〇〇〇〇〇〇〇〇〇〇〇〇 & 一一五五〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
 &  & \\
七二八〇〇少 & 五一二〇〇 [五一二〇〇多] & \\
〇 & 一〇〇〇〇〇〇〇〇〇〇〇〇〇〇 & \\
\midrule
〇 & 〇 十七率 & 一〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇\\
\bottomrule}{}\hss}
\Or{\AtKey{oP100}}{\hyperlink{eP100}{\color{Ochre}100}}{右三率率數自乘一率除之得五率率數三率率數五率率數相乘一率除之得七率率數逐次求至第十七率率數之式也其以十分弧正矢各率共數徧乘所得各率諸數得應加應減之數與求通弦率數法無異茲不復詳惟列逐條加減之式}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第十五葉後]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{8.56mm}>{\raggedleft\arraybackslash}p{13.76mm}>{\raggedleft\arraybackslash}p{36.70mm}>{\raggedleft\arraybackslash}p{31.97mm}>{\raggedleft\arraybackslash}p{68.60mm}}{\toprule  & \TabHead{二 三率} & \TabHead{二 二 五率} & \TabHead{二 二 二 七率} & \TabHead{二 二 二 二 九率}\\[2pt]\midrule
第一條 & 一〇〇〇〇 & 一六五〇〇〇多 [一六五〇〇〇少] & 一〇五六〇〇〇多 & 三四三二〇〇〇少\\
減 &  & 一六五〇〇〇〇〇 & 五四四五〇〇〇〇〇少 & 七九七六九二五〇〇〇多\\
\midrule
第二條 & 一〇〇〇〇 & 一六六六五〇〇〇少 & 五四五五五六〇〇〇多 & 七九八〇三五七〇〇〇少\\
加 &  &  & 一〇五六〇〇〇〇〇〇〇 & 五二二七二〇〇〇〇〇〇〇少\\
\midrule
第三條 & 一〇〇〇〇 & 一六六六五〇〇〇少 & 一一一〇五五五六〇〇〇多 & 五三〇七〇〇三五七〇〇〇少\\
減 &  &  &  & 三四三二〇〇〇〇〇〇〇〇〇\\
\midrule
第四條 & 一〇〇〇〇 & 一六六六五〇〇〇少 & 一一一〇五五五六〇〇〇多 & 三九六二七〇〇三五七〇〇〇少\\
加 &  &  &  & \\
\midrule
第五條 & 一〇〇〇〇 & 一六六六五〇〇〇少 & 一一一〇五五五六〇〇〇多 & 三九六二七〇〇三五七〇〇〇少\\
減 &  &  &  & \\
\midrule
第六條 & 一〇〇〇〇 & 一六六六五〇〇〇少 & 一一一〇五五五六〇〇〇多 & 五九六二七〇〇三五七〇〇〇少 [三九六二七〇〇三五七〇〇〇少]\\
加 &  &  &  & \\
\midrule
第七條 & 一〇〇〇〇 & 一六六六五〇〇〇少 & 一一一〇五五五六〇〇〇多 & 三九六二七〇〇三五七〇〇〇少\\
減 &  &  &  & \\
\midrule
第八條 & 一〇〇〇〇 & 一六六六五〇〇〇少 & 一一一〇五五五六〇〇〇多 & 三九六二七〇〇三五七〇〇〇少\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷四，第十六葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.76mm}>{\raggedleft\arraybackslash}p{63.79mm}>{\raggedleft\arraybackslash}p{73.91mm}}{\toprule  & \TabHead{二 二 二 二 二 十一率} & \TabHead{二 二 二 二 二 二 十三率}\\[2pt]\midrule
{}[第一條] & 六四〇六四〇〇多 & 七二八〇〇〇〇多 [七二八〇〇〇〇少]\\
{}[減] & 六八八二四八〇〇〇〇〇少 & 三九二〇一〇九六〇〇〇〇多\\
\midrule
{}[第二條] & 六八八三一二〇六四〇〇多 & 三九二〇一八二四〇〇〇〇少\\
{}[加] & 一一九七〇二八八〇〇〇〇〇〇多 & 一六八七〇七八八〇〇〇〇〇〇〇少\\
\midrule
{}[第三條] & 一二〇三九一一九二〇六四〇〇多 & 一六九〇九九八九八二四〇〇〇〇少\\
{}[減] & 二二六五一二〇〇〇〇〇〇〇〇〇少 & 七〇五五八四八八〇〇〇〇〇〇〇〇多\\
\midrule
{}[第四條] & 二三八五五一一一九二〇六四〇〇多 & 七二二四九四八六九八二四〇〇〇〇少\\
{}[加] & 六四〇六四〇〇〇〇〇〇〇〇〇〇 & 五二八五二八〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第五條] & 八七九一九一一一九二〇六四〇〇多 & 六〇〇七七七四八六九八二四〇〇〇〇少\\
{}[減] &  & 七二八〇〇〇〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第六條] & 八七九一九一一一九二〇六四〇〇多 & 一三二八七七七四八六九八二四〇〇〇〇少\\
\midrule
{}[第七條] & 八七九一九一一一九二〇六四〇〇多 & 一三二八七七七四八六九八二四〇〇〇〇少\\
\midrule
{}[第八條] & 八七九一九一一一九二〇六四〇〇多 & 一三二八七七七四八六九八二四〇〇〇〇少\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷四，第十六葉後]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.68mm}>{\centering\arraybackslash}p{70.76mm}>{\centering\arraybackslash}p{76.95mm}}{\toprule  & \TabHead{二 二 二 二 二 二 二 十五率} & \TabHead{二 二 二 二 二 二 二 二 十七率}\\[2pt]\midrule
{}[第一條] & 五一二〇〇〇〇多 & 二一七六〇〇〇少\\
{}[減] & 一五六八八三五八四〇〇〇〇少 & 四五八九二六七二三二〇〇〇多\\
\midrule
{}[第二條] & 一五六八八四〇九六〇〇〇〇多 & 四五八九二六九四〇八〇〇〇少\\
{}[加] & 一六四三一五二八九六〇〇〇〇〇〇多 & 一一七七八一九九四八八〇〇〇〇〇〇少\\
\midrule
{}[第三條] & 一六四四七二一七三六九六〇〇〇〇多 & 一一七八二七八八七五七四〇八〇〇〇少\\
{}[減] & 一三八一三八三四三二〇〇〇〇〇〇〇〇少 & 一九一〇〇四三八四七一四〇〇〇〇〇〇〇多\\
\midrule
{}[第四條] & 一三九七八三〇六四九三六九六〇〇〇〇多 & 一九二一八二六六三五八九七四〇八〇〇〇少\\
{}[加] & 二〇八二四〇〇三二〇〇〇〇〇〇〇〇〇〇多 & 五二二〇二七一〇五六〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第五條] & 二二二二一八三三八四九三六九六〇〇〇〇多 & 五四一二四五三七一九五八九七四〇八〇〇〇少\\
{}[減] & 七二〇七二〇〇〇〇〇〇〇〇〇〇〇〇〇〇少 & 三四三四二三〇八〇〇〇〇〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第六條] & 九四二九三八三三八四九三六九六〇〇〇〇多 & 三九七五四七六一七一九五八九七四〇八〇〇〇少\\
{}[加] & 五一二〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇 & 五九一三六〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第七條] & 一四五四九三八三三八四九三六九六〇〇〇〇多 & 九八八九〇七六一七一九五八九七四〇八〇〇〇少\\
{}[減] &  & 二一七六〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第八條] & 一四五四九三八三三八四九三六九六〇〇〇〇多 & 一二〇六五〇七六一七一九五八九七四〇八〇〇〇少\\
\bottomrule}{}\hss}
\Or{\AtKey{oP101}}{\hyperlink{eP101}{\color{Ochre}101}}{右第八條所得卽百分全弧正矢之率數也}
\Or{\AtKey{oP102}}{\hyperlink{eP102}{\color{Ochre}102}}{設圜半徑爲連比例第一率一分弧正矢爲連比例第三率二分之一有十分全弧正矢率數百分全弧正矢率數{\small 皆見前題所得}問千分{\small 十分百分相乘之數}全弧正矢率數幾何法以十分弧爲一分弧十分全弧爲百分全弧立算其以十分弧正矢率數爲連比例第三率求第五率第七率至第十七率各率數已見前題以百分弧正矢各率共數徧乘所得各率諸數與求千分弧通弦率數法無異俱不復詳惟列逐條加減之式于後求萬分弧正矢率數同此}
\TabRow{\TabPiece{164.00mm}{[卷四，第十七葉後]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.08mm}>{\raggedleft\arraybackslash}p{46.66mm}>{\raggedleft\arraybackslash}p{43.20mm}>{\raggedleft\arraybackslash}p{58.66mm}}{\toprule  & \TabHead{二 三率} & \TabHead{二 二 五率} & \TabHead{二 二 二 七率}\\[2pt]\midrule
第一條 & 一〇〇〇〇〇 [一〇〇〇〇〇〇] & 一六五〇〇〇〇〇少 & 一〇五六〇〇〇〇〇多\\
減 &  & 一六六六五〇〇〇〇〇〇〇 & 五四九九四五〇〇〇〇〇〇〇少\\
\midrule
第二條 & 一〇〇〇〇〇 [一〇〇〇〇〇〇] & 一六六六六六五〇〇〇〇〇少 & 五四九九五五五六〇〇〇〇〇多\\
加 &  &  & 一一一〇五五五六〇〇〇〇〇〇〇〇〇多\\
\midrule
第三條 & 一〇〇〇〇〇 [一〇〇〇〇〇〇] & 一六六六六六五〇〇〇〇〇少 & 一一一一一〇五五五五五六〇〇〇〇〇多\\
減 &  &  & \\
\midrule
第四條 & 一〇〇〇〇〇 [一〇〇〇〇〇〇] & 一六六六六六五〇〇〇〇〇少 & 一一一一一〇五五五五五六〇〇〇〇〇多\\
加 &  &  & \\
\midrule
第五條 & 一〇〇〇〇〇 [一〇〇〇〇〇〇] & 一六六六六六五〇〇〇〇〇少 & 一一一一一〇五五五五五六〇〇〇〇〇多\\
減 &  &  & \\
\midrule
第六條 & 一〇〇〇〇〇 [一〇〇〇〇〇〇] & 一六六六六六五〇〇〇〇〇少 & 一一一一一〇五五五五五六〇〇〇〇〇多\\
加 &  &  & \\
\midrule
第七條 & 一〇〇〇〇〇 [一〇〇〇〇〇〇] & 一六六六六六五〇〇〇〇〇少 & 一一一一一〇五五五五五六〇〇〇〇〇多\\
減 &  &  & \\
\midrule
第八條 & 一〇〇〇〇〇 [一〇〇〇〇〇〇] & 一六六六六六五〇〇〇〇〇少 & 一一一一一〇五五五五五六〇〇〇〇〇多\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第十八葉前]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.66mm}>{\centering\arraybackslash}p{57.89mm}>{\centering\arraybackslash}p{93.25mm}}{\toprule  & \TabHead{二 二 二 二 九率} & \TabHead{二 二 二 二 二 十一率}\\[2pt]\midrule
{}[第一條] & 三四三二〇〇〇〇〇少 & 六四〇六四〇〇〇〇多\\
{}[減] & 八〇五六六九四二五〇〇〇〇〇多 & 六九五一三〇四八〇〇〇〇〇〇少 [六九五一三〇四八〇〇〇〇〇〇〇少]\\
\midrule
{}[第二條] & 八〇五六七二八五七〇〇〇〇〇少 & 六九五一三六八八六四〇〇〇〇多 [六九五一三一一二〇六四〇〇〇〇多]\\
{}[加] & 五四九七二五〇二二〇〇〇〇〇〇〇〇〇少 & 一二五八八七〇三〇〇三八〇〇〇〇〇〇〇〇多\\
\midrule
{}[第三條] & 五四九八〇五五八九二八五七〇〇〇〇〇少 & 一二五八八七七二五一七四八八六四〇〇〇〇多 [一二五八九三九八一三四九二〇六四〇〇〇〇多]\\
{}[減] & 三九六二七〇〇三五七〇〇〇〇〇〇〇〇〇〇〇 & 二六一五三八二二三五六二〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第四條] & 三九六八一九八四一二八九二八五七〇〇〇〇〇少 & 二六一六六四一一一二八七一七四八八六四〇〇〇〇多 [二六一六六四一一七五四三三四九二〇六四〇〇〇〇多]\\
{}[加] &  & 八七九一九一一一九二〇六四〇〇〇〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第五條] & 三九六八一九八四一二八九二八五七〇〇〇〇〇少 & 八八一八〇七七六〇三一九二七一七四八八六四〇〇〇〇多 [八八一八〇七七六〇三八一八三三四九二〇六四〇〇〇〇多]\\
\midrule
{}[第六條] & 三九六八一九八四一二八九二八五七〇〇〇〇〇少 & 八八一八〇七七六〇三一九二七一七四八八六四〇〇〇〇多 [八八一八〇七七六〇三八一八三三四九二〇六四〇〇〇〇多]\\
\midrule
{}[第七條] & 三九六八一九八四一二八九二八五七〇〇〇〇〇少 & 八八一八〇七七六〇三一九二七一七四八八六四〇〇〇〇多 [八八一八〇七七六〇三八一八三三四九二〇六四〇〇〇〇多]\\
\midrule
{}[第八條] & 三九六八一九八四一二八九二八五七〇〇〇〇〇少 & 八八一八〇七七六〇三一九二七一七四八八六四〇〇〇〇多 [八八一八〇七七六〇三八一八三三四九二〇六四〇〇〇〇多]\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷四，第十八葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.76mm}>{\raggedleft\arraybackslash}p{114.41mm}}{\toprule  & \TabHead{二 二 二 二 二 二 十三率}\\[2pt]\midrule
{}[第一條] & 七二八〇〇〇〇〇〇少\\
{}[減] & 三九五九三一〇六九六〇〇〇〇〇〇多\\
\midrule
{}[第二條] & 三九五九三一一四二四〇〇〇〇〇〇少\\
{}[加] & 一七七四二三七五〇八五〇五〇〇〇〇〇〇〇〇少\\
\midrule
{}[第三條] & 一七七四二七七一〇一六一九二四〇〇〇〇〇〇少\\
{}[減] & 八一四六九一五六六三九五六三〇〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第四條] & 八一四八六八九九四一〇五七九一九二四〇〇〇〇〇〇少\\
{}[加] & 七二五三三二六七三三四五二八〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第五條] & 七二六一四七五四二三三九三八五七九一九二四〇〇〇〇〇〇少\\
{}[減] & 一三二八七七七四八六九八二四〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第六條] & 一三三六〇三八九六二四〇五七九三八五七九一九二四〇〇〇〇〇〇少\\
\midrule
{}[第七條] & 一三三六〇三八九六二四〇五七九三八五七九一九二四〇〇〇〇〇〇少\\
\midrule
{}[第八條] & 一三三六〇三八九六二四〇五七九三八五七九一九二四〇〇〇〇〇〇少\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷四，第十九葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.76mm}>{\raggedleft\arraybackslash}p{127.90mm}}{\toprule  & \TabHead{二 二 二 二 二 二 二 十五率}\\[2pt]\midrule
{}[第一條] & 五一二〇〇〇〇〇〇多\\
{}[減] & 一五八四五二四一九八四〇〇〇〇〇〇少\\
\midrule
{}[第二條] & 一五八四五二四二四九六〇〇〇〇〇〇多\\
{}[加] & 一七二八〇四二二八二四八九六〇〇〇〇〇〇〇〇多\\
\midrule
{}[第三條] & 一七二八〇五八一二七七三二〇九六〇〇〇〇〇〇多\\
{}[減] & 一五九四九九〇八五六三九二八五七〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第四條] & 一五九五一六三六六二二〇五六三〇二〇九六〇〇〇〇〇〇多\\
{}[加] & 二八五七八一〇七三二九八〇四〇三二〇〇〇〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第五條] & 二八五九四〇五八九六六四二六〇八八三〇二〇九六〇〇〇〇〇〇多\\
{}[減] & 一三一五四八九七一二一一二五七六〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第六條] & 一三一八三四九一一八〇〇九二一八六〇八八三〇二〇九六〇〇〇〇〇〇多\\
{}[加] & 一四五四九三八三三八四九三六九六〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第七條] & 一四六八一二一八二九六七三七八八一八六〇八八三〇二〇九六〇〇〇〇〇〇多\\
\midrule
{}[第八條] & 一四六八一二一八二九六七三七八八一八六〇八八三〇二〇九六〇〇〇〇〇〇多\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第十九葉後]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.72mm}>{\raggedleft\arraybackslash}p{152.18mm}}{\toprule  & \TabHead{二 二 二 二 二 二 二 二 十七率}\\[2pt]\midrule
{}[第一條] & 二一七六〇〇〇〇〇少\\
{}[減] & 四六三五一五九九〇四三二〇〇〇〇〇多\\
\midrule
{}[第二條] & 四六三五一五九九二六〇八〇〇〇〇〇少\\
{}[加] & 一二三八六六九〇七一九〇四八八〇〇〇〇〇〇〇〇少\\
\midrule
{}[第三條] & 一二三八六七三七〇七〇六四八〇六〇八〇〇〇〇〇少\\
{}[減] & 二二〇五三九九六〇二二五七三八〇九五二五〇〇〇〇〇〇〇多\\
\midrule
{}[第四條] & 二二〇五五二三四六九六二八〇八七四三三一〇八〇〇〇〇〇少\\
{}[加] & 七一六四一一〇八一四六三一三三〇五六〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第五條] & 七一六六三一六三三八一〇〇九五八六四七四三三一〇八〇〇〇〇〇少\\
{}[減] & 六二六八三〇八四七八二一六四二四六四〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第六條] & 六二七五四七四七九四五五四五二五五九八六四七四三三一〇八〇〇〇〇〇多 [六二七五四七四七九四五五四五二五五九八六四七四三三一〇八〇〇〇〇〇少]\\
{}[加] & 一六八〇四五三七八〇九六〇二一八八八〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第七條] & 一六八六七二九二五五七五四七七三四〇五五九八六四七四三三一〇八〇〇〇〇〇少\\
{}[減] & 一二〇六五〇七六一七一九五八九七四〇八〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第八條] & 一二二三三七四九〇九七五三四四五一四二〇五五九八六四七四三三一〇八〇〇〇〇〇少\\
\bottomrule}{}\hss}
\Or{\AtKey{oP103}}{\hyperlink{eP103}{\color{Ochre}103}}{右第八條所得卽千分全弧正矢之率數也}
\PrWith{\SAset}{\AtKey{oP104}}{\hyperlink{eP104}{\color{Ochre}104}}{設圜半徑爲連比例第一率一分弧正矢爲連比例第三率二分之一有十分全弧正矢率數千分全弧正矢率數{\small 皆見前題所得}求萬分{\small 十分千分相乘之數}全弧正矢率數幾何}{44.29mm}{\TabPiece{44.29mm}{[卷四，第二十葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{31.17mm}}{\toprule  & \TabHead{二 三率}\\[2pt]\midrule
第一條 & 一〇〇〇〇〇〇〇〇\\
減 & \\
\midrule
第二條 & 一〇〇〇〇〇〇〇〇\\
加 & \\
\midrule
第三條 & 一〇〇〇〇〇〇〇〇\\
減 & \\
\midrule
第四條 & 一〇〇〇〇〇〇〇〇\\
加 & \\
\midrule
第五條 & 一〇〇〇〇〇〇〇〇\\
減 & \\
\midrule
第六條 & 一〇〇〇〇〇〇〇〇\\
加 & \\
\midrule
第七條 & 一〇〇〇〇〇〇〇〇\\
減 & \\
\midrule
第八條 & 一〇〇〇〇〇〇〇〇\\
\bottomrule}{}}
\TabRow{\hss \TabPiece{168.37mm}{[卷四，第二十葉後]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.79mm}>{\raggedleft\arraybackslash}p{92.15mm}>{\raggedleft\arraybackslash}p{63.23mm}}{\toprule  & \TabHead{二 二 五率} & \TabHead{二 二 二 七率}\\[2pt]\midrule
{}[第一條] & 一六五〇〇〇〇〇〇〇少 & 一〇五六〇〇〇〇〇〇〇多\\
{}[減] & 一六六六六六五〇〇〇〇〇〇〇〇〇少 [一六六六六六五〇〇〇〇〇〇〇〇〇多] & 五四九九九九四五〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第二條] & 一六六六六六六六五〇〇〇〇〇〇〇少 & 五四九九九九五五五六〇〇〇〇〇〇〇多\\
{}[加] &  & 一一一一一〇五五五五五六〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第三條] & 一六六六六六六六五〇〇〇〇〇〇〇少 & 一一一一一一一〇五五五五五五五六〇〇〇〇〇〇〇多\\
\midrule
{}[第四條] & 一六六六六六六六五〇〇〇〇〇〇〇少 & 一一一一一一一〇五五五五五五五六〇〇〇〇〇〇〇多\\
\midrule
{}[第五條] & 一六六六六六六六五〇〇〇〇〇〇〇少 & 一一一一一一一〇五五五五五五五六〇〇〇〇〇〇〇多\\
\midrule
{}[第六條] & 一六六六六六六六五〇〇〇〇〇〇〇少 & 一一一一一一一〇五五五五五五五六〇〇〇〇〇〇〇多\\
\midrule
{}[第七條] & 一六六六六六六六五〇〇〇〇〇〇〇少 & 一一一一一一一〇五五五五五五五六〇〇〇〇〇〇〇多\\
\midrule
{}[第八條] & 一六六六六六六六五〇〇〇〇〇〇〇少 & 一一一一一一一〇五五五五五五五六〇〇〇〇〇〇〇多\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷四，第二十一葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.76mm}>{\raggedleft\arraybackslash}p{111.03mm}}{\toprule  & \TabHead{二 二 二 二 九率}\\[2pt]\midrule
{}[第一條] & 三四三二〇〇〇〇〇〇〇少\\
{}[減] & 八〇五七四九一九四二五〇〇〇〇〇〇〇多\\
\midrule
{}[第二條] & 八〇五七四九二二八五七〇〇〇〇〇〇〇少\\
{}[加] & 五四九九九七二五〇〇〇二二〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第三條] & 五四九九九八〇五五七五一四二八五七〇〇〇〇〇〇〇少\\
{}[減] & 三九六八一九八四一二八九二八五七〇〇〇〇〇〇〇〇〇〇〇〇〇\\
\midrule
{}[第四條] & 三九六八二五三四一二六九八四三二一四二八五七〇〇〇〇〇〇〇少\\
\midrule
{}[第五條] & 三九六八二五三四一二六九八四三二一四二八五七〇〇〇〇〇〇〇少\\
\midrule
{}[第六條] & 三九六八二五三四一二六九八四三二一四二八五七〇〇〇〇〇〇〇少\\
\midrule
{}[第七條] & 三九六八二五三四一二六九八四三二一四二八五七〇〇〇〇〇〇〇少\\
\midrule
{}[第八條] & 三九六八二五三四一二六九八四三二一四二八五七〇〇〇〇〇〇〇少\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第二十一葉後]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.71mm}>{\raggedleft\arraybackslash}p{152.19mm}}{\toprule  & \TabHead{二 二 二 二 二 十一率}\\[2pt]\midrule
{}[第一條] & 六四〇六四〇〇〇〇〇〇多\\
{}[減] & 六九五一九九三〇四八〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第二條] & 六九五一九九三一一二〇六四〇〇〇〇〇〇多\\
{}[加] & 一二五九四九三七〇二五〇五〇三八〇〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第三條] & 一二五九四九四三九七七〇四三四九二〇六四〇〇〇〇〇〇多\\
{}[減] & 二六一九〇一〇九五二五〇九二八五六二〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第四條] & 二六一九〇二三五四七四五三二六二六六三四九二〇六四〇〇〇〇〇〇多\\
{}[加] & 八八一八〇七七六〇三一九二七一七四八八六四〇〇〇〇〇〇〇〇〇〇〇〇〇〇多 [八八一八〇七七六〇三八一八三三四九二〇六四〇〇〇〇〇〇〇〇〇〇〇〇〇〇多]\\
\midrule
{}[第五條] & 八八一八三三九五〇五五四七四六二八一四九〇六三四九二〇六四〇〇〇〇〇〇多 [八八一八三三九五〇六一七三〇八〇二四六九〇六三四九二〇六四〇〇〇〇〇〇多]\\
\midrule
{}[第六條] & 八八一八三三九五〇五五四七四六二八一四九〇六三四九二〇六四〇〇〇〇〇〇多 [八八一八三三九五〇六一七三〇八〇二四六九〇六三四九二〇六四〇〇〇〇〇〇多]\\
\midrule
{}[第七條] & 八八一八三三九五〇五五四七四六二八一四九〇六三四九二〇六四〇〇〇〇〇〇多 [八八一八三三九五〇六一七三〇八〇二四六九〇六三四九二〇六四〇〇〇〇〇〇多]\\
\midrule
{}[第八條] & 八八一八三三九五〇五五四七四六二八一四九〇六三四九二〇六四〇〇〇〇〇〇多 [八八一八三三九五〇六一七三〇八〇二四六九〇六三四九二〇六四〇〇〇〇〇〇多]\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第二十二葉前]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.66mm}>{\centering\arraybackslash}p{152.24mm}}{\toprule  & \TabHead{二 二 二 二 二 二 十三率}\\[2pt]\midrule
{}[第一條] & 七二八〇〇〇〇〇〇〇〇少\\
{}[減] & 三九五九七〇二七〇六九六〇〇〇〇〇〇〇〇多\\
\midrule
{}[第二條] & 三九五九七〇二七一四二四〇〇〇〇〇〇〇〇少\\
{}[加] & 一七七五一一六一二四三八二一〇〇五〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第三條] & 一七七五一一六五二〇三五二三七一九二四〇〇〇〇〇〇〇〇少\\
{}[減] & 八一五八二一九一一七〇六六四二四七〇六三〇〇〇〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第四條] & 八一五八二三六八六八二三一六二八二三〇〇一九二四〇〇〇〇〇〇〇〇少\\
{}[加] & 七二七四九一四〇二二六三三九九一九二八一二八〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇少 [七二七四九一四〇二三一五〇一二六三〇九五二八〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇少]\\
\midrule
{}[第五條] & 七二七四九九五六〇五〇〇二六七四二四四四一〇三〇〇一九二四〇〇〇〇〇〇〇〇少 [七二七四九九五六〇五五一八八〇八六二五八一〇三〇〇一九二四〇〇〇〇〇〇〇〇少]\\
{}[減] & 一三六六〇三八九六二四〇五七九三八五七九一九二四〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇多 [一三三六〇三八九六二四〇五七九三八五七九一九二四〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇多]\\
\midrule
{}[第六條] & 一三三六一一一七一二三六一八四三八八四六六一六八四一〇三〇〇一九二四〇〇〇〇〇〇〇〇少 [一三三六一一一七一二三六一八四九〇四六〇〇五四九八一〇三〇〇一九二四〇〇〇〇〇〇〇〇少]\\
\midrule
{}[第七條] & 一三三六一一一七一二三六一八四三八八四六六一六八四一〇三〇〇一九二四〇〇〇〇〇〇〇〇少 [一三三六一一一七一二三六一八四九〇四六〇〇五四九八一〇三〇〇一九二四〇〇〇〇〇〇〇〇少]\\
\midrule
{}[第八條] & 一三三六一一一七一二三六一八四三八八四六六一六八四一〇三〇〇一九二四〇〇〇〇〇〇〇〇少 [一三三六一一一七一二三六一八四九〇四六〇〇五四九八一〇三〇〇一九二四〇〇〇〇〇〇〇〇少]\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第二十二葉後]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.63mm}>{\centering\arraybackslash}p{152.27mm}}{\toprule  & \TabHead{二 二 二 二 二 二 二 十五率}\\[2pt]\midrule
{}[第一條] & 五一二〇〇〇〇〇〇〇〇多\\
{}[減] & 一五八四六八一〇八一九八四〇〇〇〇〇〇〇〇少\\
\midrule
{}[第二條] & 一五八四六八一〇八二四九六〇〇〇〇〇〇〇〇多\\
{}[加] & 一七二八八九八〇二二一四〇二四八九六〇〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第三條] & 一七二八八九八一八〇六〇八三五七二〇九六〇〇〇〇〇〇〇〇多\\
{}[減] & 一五九七二〇三八二九三八七七八七八三五三五七〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第四條] & 一五九七二〇五五五八二八五九六八四四三七一四二〇九六〇〇〇〇〇〇〇〇多\\
{}[加] & 二八六六三一六一二四九一七七九二八一九六八二四三二〇〇〇〇〇〇〇〇〇〇〇〇〇〇多 [二八六六三一六一二五一二一一四九七六五九五四〇三二〇〇〇〇〇〇〇〇〇〇〇〇〇〇多]\\
\midrule
{}[第五條] & 二八六六三三二〇九六九七三三七五六七九三六六八六九一四二〇九六〇〇〇〇〇〇〇〇多 [二八六六三三二〇九七一七六七三二六二五六三八四六九一四二〇九六〇〇〇〇〇〇〇〇多]\\
{}[減] & 一三二二六七八五七二七八一七三五九一九三四〇〇四七六〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第六條] & 一三二二七〇七二三六一〇二七〇五六五三〇九六八四一二六八六九一四二〇九六〇〇〇〇〇〇〇〇多 [一三二二七〇七二三六一〇二七〇七六八六六六六三〇三九八四六九一四二〇九六〇〇〇〇〇〇〇〇多]\\
{}[加] & 一四六八一二一八二九六七三七八八一八六〇八八三〇二〇九六〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第七條] & 一四六八二五四一〇〇三九七三九八四五六六五三六一一七八〇一二六八六九一四二〇九六〇〇〇〇〇〇〇〇多 [一四六八二五四一〇〇三九七三九八四五六八五六九六八七二六三九八四六九一四二〇九六〇〇〇〇〇〇〇〇多]\\
\midrule
{}[第八條] & 一四六八二五四一〇〇三九七三九八四五六六五三六一一七八〇一二六八六九一四二〇九六〇〇〇〇〇〇〇〇多 [一四六八二五四一〇〇三九七三九八四五六八五六九六八七二六三九八四六九一四二〇九六〇〇〇〇〇〇〇〇多]\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第二十三葉前]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.60mm}>{\centering\arraybackslash}p{152.30mm}}{\toprule  & \TabHead{二 二 二 二 二 二 二 二 十七率}\\[2pt]\midrule
{}[第一條] & 二一七六〇〇〇〇〇〇〇少\\
{}[減] & 四六三五六一八八三一〇四三二〇〇〇〇〇〇〇多\\
\midrule
{}[第二條] & 四六三五六一八八三一二六〇八〇〇〇〇〇〇〇少\\
{}[加] & 一二三九二八二四七〇二二八二九〇四八八〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第三條] & 一二三九二八二五一六五八四四七八八〇〇六〇八〇〇〇〇〇〇〇少\\
{}[減] & 二二〇八四五九四八七九八八五五三二五二〇一二二〇二五〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第四條] & 二二〇八四六〇七二七二七一〇六九八三六四九一〇〇三一〇八〇〇〇〇〇〇〇少\\
{}[加] & 七一八五四三二五八〇一五五五九三八二七四一二〇二五六〇〇〇〇〇〇〇〇〇〇〇〇〇〇少 [七一八五四三二五八〇六六五三七九七五五九二〇八〇五六〇〇〇〇〇〇〇〇〇〇〇〇〇〇少]\\
\midrule
{}[第五條] & 七一八五四五四六六四七六二八六六五三八一一〇三九〇五一〇〇三一〇八〇〇〇〇〇〇〇少 [七一八五四五四六六五二七二六五二四六六六一九一七〇五一〇〇三一〇八〇〇〇〇〇〇〇少]\\
{}[減] & 六三〇二五六三三九九三〇四九七一六五五六五五三二六八一四〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第六條] & 六三〇二六三五二五三八五一六一九二八四三二〇七〇七九一七九〇五一〇〇三一〇八〇〇〇〇〇〇〇少 [六三〇二六三五二五三八五一六二四三八二一七九九九三〇〇五七〇五一〇〇三一〇八〇〇〇〇〇〇〇少]\\
{}[加] & 一六九五六八〇七一三二七三二二五三五四九三一九八八九二〇八八〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇少\\
\midrule
{}[第七條] & 一六九五七四三七三九六二五七六三八七一一二四八三二一二七九五九一七九〇五一〇〇三一〇八〇〇〇〇〇〇〇少 [一六九五七四三七三九六二五七六三八七一一七五八一〇七二〇八一〇〇五七〇五一〇〇三一〇八〇〇〇〇〇〇〇少]\\
{}[減] & 一二二三三七四九〇九七五三四四五一四二〇五五九八六四七四三三一〇八〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇多\\
\midrule
{}[第八條] & 一二二三五四四四八四一二七四〇七七一八四四三〇九八九五七五四三八七五九一七九〇五一〇〇三一〇八〇〇〇〇〇〇〇少 [一二二三五四四四八四一二七四〇七七一八四四三一〇四〇五五四〇三一六一〇〇五七〇五一〇〇三一〇八〇〇〇〇〇〇〇少]\\
\bottomrule}{}\hss}
\Or{\AtKey{oP105}}{\hyperlink{eP105}{\color{Ochre}105}}{右第八條所得卽萬分全弧正矢之率數也}
\PrWith{\SAset}{\AtKey{oP106}}{\hyperlink{eP106}{\color{Ochre}106}}{弧背求正矢率數法解弧背求正矢率數亦取百分千分萬分弧正矢率數依次比例相較而得與弧背求通弦率數法同比例算數如左法以百分千分萬分弧三率共分數爲三率二分之一倍之{\small 去分母二卽如倍之}爲三率{\small 百分弧以一萬分爲三率千分弧以一百萬分爲三率萬分弧以一億分爲三率}以求各率分數求五率分數置百分弧三率共分數{\small 二分之一萬}以三率{\small 一萬}乘之得五率分數{\small 二分之一億}爲實置百分弧五率共分數{\small 一六六六五〇〇〇}二歸之得數{\small 八三三二五〇〇}爲法法除實得十二分{\small 〇〇一二不盡}解{\small 見前}次置千分弧三率共分數{\small 二分之一百萬}以三率{\small 一百萬}乘之得五率分數{\small 二分之一兆}爲實置千分弧五率共分數{\small 一六六六六六五空五位}二歸之得數{\small 八三三三三二五空四位}爲法法除實得十二分{\small 〇〇〇〇一二不盡}次置萬分弧三率共分數{\small 二分之一億}以三率{\small 一億}乘之得五率分數{\small 二分之一京}爲實{\small 入算截去末六位}置萬分弧五率共分數{\small 一六六六六六六六五〇截去末六位}二歸之得數{\small 八三三三三三三二五}爲法法除實得十二分{\small 〇〇〇〇〇〇一二不盡}爰定弧背求正矢應減之五率爲二分之一又十二分一分之一焉}{39.75mm}{\TabPiece{39.75mm}{[卷四，第二十四葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{10.71mm}>{\raggedleft\arraybackslash}p{17.60mm}}{\toprule \TabHead{二 三率} & \TabHead{二 一二 五率}\\[2pt]\midrule
一 & 一少\\
\bottomrule}{}}
\Or{}{}{求七率分數置百分弧五率共分數{\small 一六六六五〇〇〇}以三率乘之得七率分數{\small 一六六六五空七位}爲實置百分弧七率共分數{\small 一一一〇五五五六〇〇〇}二歸之得數{\small 五五五二七七八〇〇〇}爲法法除實得三十分{\small 〇一二不盡}次置千分弧五率共分數{\small 一六六六六六五空五位}以三率乘之得七率分數{\small 一六六六六六五〇〇〇〇截去後七位}爲實置千分弧七率共分數{\small 一一一一一〇五五五五截去後七位}二歸之得數{\small 五五五五五二七七八}爲法法除實得三十分{\small 〇〇〇一二不盡}次置萬分弧五率共分數{\small 一六六六六六六六五空七位}以三率乘之得七率分數{\small 一六六六六六六六五〇〇截去後十三位}爲實置萬分弧七率共分數{\small 一一一一一一一〇五五截去後十三位}二歸之得數{\small 五五五五五五五二七}爲法法除實得三十分{\small 〇〇〇〇〇一二不盡}}
\Or{\AtKey{oP107}}{\hyperlink{eP107}{\color{Ochre}107}}{爰定弧背求正矢應加之七率爲二分之一又十二分一分之一又三十分一分之一焉}
\TabRow{\TabPiece{57.19mm}{[卷四，第二十五葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{10.71mm}>{\raggedleft\arraybackslash}p{17.60mm}>{\raggedleft\arraybackslash}p{24.48mm}}{\toprule \TabHead{二 三率} & \TabHead{二 一二 五率} & \TabHead{二 一二 三〇 七率}\\[2pt]\midrule
一 & 一少 & 一多\\
\bottomrule}{}\hss}
\PrWith{\SAset}{}{}{求九率分數置百分弧七率共分數{\small 一一一〇五五五六〇〇〇}以三率乘之得九率分數{\small 一一一〇五五五六〇〇〇截去後四位}爲實置百分弧九率共分數{\small 三九六二七〇〇三五截去後四位}二歸之得數{\small 一九八一三五〇一七}爲法法除實得五十六分{\small 〇五不盡}次置千分弧七率共分數{\small 一一一一一〇五五五五五截去後六位}以三率乘之得九率分數{\small 一一一一一〇五五五五五截去後十二位}爲實置千分弧九率共分數{\small 三九六八一九八四一截去後十二位}二歸之得數{\small 一九八四〇九九二〇}爲法法除實得五十六分{\small 〇〇〇五不盡}次置萬分弧七率共分數{\small 一一一一一一一〇五五五截去後十二位}以三率乘之得九率分數{\small 一一一一一一一〇五五五截去後二十位}爲實置萬分弧九率共分數{\small 三九六八二五三四一截去後二十位}二歸之得數{\small 一九八四一二六七〇}爲法法除實得五十六分{\small 〇〇〇〇〇五不盡}爰定弧背求正矢應減之九率爲二分之一又十二分一分之一又三十分一分之一又五十六分一分之一焉}{83.91mm}{\TabPiece{83.91mm}{[卷四，第二十五葉後]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedleft\arraybackslash}p{10.02mm}>{\raggedleft\arraybackslash}p{16.42mm}>{\raggedleft\arraybackslash}p{22.83mm}>{\raggedleft\arraybackslash}p{29.23mm}}{\toprule \TabHead{二 三率} & \TabHead{二 一二 五率} & \TabHead{二 一二 三〇 七率} & \TabHead{二 一二 三〇 五六 九率}\\[2pt]\midrule
一 & 一少 & 一多 & 一少\\
\bottomrule}{}}
\Or{}{}{求十一率分數置百分弧九率共分數{\small 三九六二七〇〇三五七〇截去後二位}以三率乘之得十一率分數{\small 三九六二七〇〇三五七〇截去後六位}爲實置百分弧十一率共分數{\small 八七九一九一一一九截去後六位}二歸之得數{\small 四三九五九五五五九}爲法法除實得九十分{\small 一四不盡}次置千分弧九率共分數{\small 三九六八一九八四一二八截去後十位}以三率乘之得十一率分數{\small 三九六八一九八四一二八截去後十六位}爲實置千分弧十一率共分數{\small 八八一八〇七七六〇截去後十六位}二歸之得數{\small 四四〇九〇三八八〇}爲法法除實得九十分{\small 〇〇一四不盡}次置萬分弧九率共分數{\small 三九六八二五三四一二六截去後十八位}以三率乘之得十一率分數{\small 三九六八二五三四一二六截去後二十六位}爲實置萬分弧十一率共分數{\small 八八一八三三九五〇截去後二十六位}二歸之得數{\small 四四〇九一六九七五}爲法法除實得九十分{\small 〇〇〇〇一四不盡}}
\Or{\AtKey{oP108}}{\hyperlink{eP108}{\color{Ochre}108}}{爰定弧背求正矢應加之十一率爲二分之一又十二分一分之一又三十分一分之一又五十六分一分之一又九十分一分之一焉}
\TabRow{\TabPiece{164.00mm}{[卷四，第二十七葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{16.66mm}>{\raggedleft\arraybackslash}p{23.55mm}>{\raggedleft\arraybackslash}p{30.44mm}>{\raggedleft\arraybackslash}p{37.32mm}>{\raggedleft\arraybackslash}p{47.23mm}}{\toprule \TabHead{二 三率} & \TabHead{二 一二 五率} & \TabHead{二 一二 三〇 七率} & \TabHead{二 一二 三〇 五六 九率} & \TabHead{二 一二 三〇 五六 九〇 十一率}\\[2pt]\midrule
一 & 一少 & 一多 & 一少 & 一多\\
\bottomrule}{}\hss}
\Or{}{}{求十三率分數置百分弧十一率共分數{\small 八九七一九一一一九二截去五位}以三率乘之得十三率分數{\small 八七九一九一一一九二截去後九位}爲實置百分弧十三率共分數{\small 一三二八七七七四八截去後九位}二歸之得數{\small 六六四三八八七四}爲法法除實得一百三十二分{\small 三三不盡}次置千分弧十一率共分數{\small 八八一八〇七七六〇三截去後十五位}以三率乘之得十三率分數{\small 八八一八〇七七六〇三截去後二十一位}爲實置千分弧十三率共分數{\small 一三三六〇三八九六截去後二十一位}二歸之得數{\small 六六八〇一九四八}爲法法除實得一百三十二分{\small 〇〇三三不盡}次置萬分弧十一率共分數{\small 八八一八三三九五〇五五截去後二十四位}以三率乘之得十三率分數{\small 八八一八三三九五〇五五截去後三十二位}爲實置萬分弧十三率共分數{\small 一三三六一一一七一二截去後三十二位}二歸之得數{\small 六六八〇五五八五六}爲法法除實得一百三十二分{\small 〇〇〇〇三三不盡}爰定弧背求正矢應減之十三率爲二分之一又十二分一分之一又三十分一分之一又五十六分一分之一又九十分一分之一又一百三十二分一分之一焉}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第二十七葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{9.99mm}>{\raggedleft\arraybackslash}p{15.73mm}>{\raggedleft\arraybackslash}p{21.34mm}>{\raggedleft\arraybackslash}p{26.95mm}>{\raggedleft\arraybackslash}p{35.45mm}>{\raggedleft\arraybackslash}p{43.53mm}}{\toprule \TabHead{二 三率} & \TabHead{二 一二 五率} & \TabHead{二 一二 三〇 七率} & \TabHead{二 一二 三〇 五六 九率} & \TabHead{二 一二 三〇 五六 九〇 十一率} & \TabHead{二 一二 三〇 五六 九〇 一三二 十三率}\\[2pt]\midrule
一 & 一少 & 一多 & 一少 & 一多 & 一少\\
\bottomrule}{}\hss}
\Or{}{}{求十五率分數置百分弧十三率共分數{\small 一三二八七七七四八六九截去後七位}以三率乘之得十五率分數{\small 一三二八七七七四八六九截去後十一位}爲實置百分弧十五率共分數{\small 一四五四九三八三三截去後十一位}二歸之得數{\small 七二七四六九一六}爲法法除實得一百八十二分{\small 六五不盡}}
\Or{\AtKey{oP109}}{\hyperlink{eP109}{\color{Ochre}109}}{次置千分弧十三率共分數{\small 一三三六〇三八九六二四〇截去後十八位}以三率乘之得十五率分數{\small 一三三六〇三八九六二四〇截去後二十四位}爲實置千分弧十五率共分數{\small 一四六八一二一八二九截去後二十四位}二歸之得數{\small 七三四〇六〇九一四}爲法法除實得一百八十二分{\small 〇〇六五不盡}次置萬分弧十三率共分數{\small 一三三六一一一七一二三六一八截去後二十八位}以三率乘之得十五率分數{\small 一三三六一一一七一二三六一八截去後三十六位}爲實置萬分弧十五率共分數{\small 一四六八二五四一〇〇三九截去後三十六位}二歸之得數{\small 七三四一二七〇五〇一九}爲法法除實得一百八十二分{\small 〇〇〇〇六五不盡}爰定弧背求正矢應加之十五率爲二分之一又十二分一分之一又三十分一分之一又五十六分一分之一又九十分一分之一又一百三十二分一分之一又一百八十二分一分之一焉}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第二十八葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{8.56mm}>{\raggedleft\arraybackslash}p{12.01mm}>{\raggedleft\arraybackslash}p{27.41mm}>{\raggedleft\arraybackslash}p{18.13mm}>{\raggedleft\arraybackslash}p{23.82mm}>{\raggedleft\arraybackslash}p{28.23mm}>{\raggedleft\arraybackslash}p{32.63mm}}{\toprule \TabHead{二 三率} & \TabHead{二 一二 五率} & \TabHead{二 二二 三〇 七率 [二 一二 三〇 七率]} & \TabHead{二 一二 三〇 五六 九率} & \TabHead{二 一二 三〇 五六 九〇 十一率} & \TabHead{二 一二 三〇 五六 九〇 一三二 十三率} & \TabHead{二 一二 三〇 五六 九〇 一三二 一八二 十五率}\\[2pt]\midrule
一 & 一少 & 一多 & 一少 & 一多 & 一少 & 一多\\
\bottomrule}{}\hss}
\Or{}{}{求十七率分數置百分弧十五率共分數{\small 一四五四九三八三三八四九截去後八位}以三率乘之得十七率分數{\small 一四五四九三八三三八四九截去後十二位}爲實置百分弧十七率共分數{\small 一二〇六五〇七六一七截去後十二位}二歸之得數{\small 六〇三二五三八〇八}爲法法除實得二百四十一分{\small 一不盡}次置千分弧十五率共分數{\small 一四六八一二一八二九六七截去後二十二位}以三率乘之得十七率分數{\small 一四六八一二一八二九六七截去後二十八位}爲實置千分弧十七率共分數{\small 一二二三三七四九〇九截去後二十八位}二歸之得數{\small 六一一六八七四五四}爲法法除實得二百四十分{\small 〇一一不盡}次置萬分弧十五率共分數{\small 一四六八二五四一〇〇三九截去後三十六位}以三率乘之得十七率分數{\small 一四六八二五四一〇〇三九截去後四十四位}爲實置萬分弧十七率共分數{\small 一二二三五四四四八四截去後四十四位}二歸之得數{\small 六一一七七二二四二}爲法法除實得二百四十分{\small 〇〇〇一一不盡}爰定弧背求正矢應減之十七率爲二分之一又十二分一分之一又三十分一分之一又五十六分一分之一又九十分一分之一又一百三十二分一分之一又一百八十二分一分之一又二百四十分一分之一焉}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第二十九葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{8.13mm}>{\raggedleft\arraybackslash}p{10.89mm}>{\raggedleft\arraybackslash}p{13.17mm}>{\raggedleft\arraybackslash}p{15.46mm}>{\raggedleft\arraybackslash}p{20.30mm}>{\raggedleft\arraybackslash}p{23.59mm}>{\raggedleft\arraybackslash}p{26.88mm}>{\raggedleft\arraybackslash}p{30.17mm}}{\toprule \TabHead{二 三率} & \TabHead{二 一二 五率} & \TabHead{二 一二 三〇 七率} & \TabHead{二 一二 三〇 五六 九率} & \TabHead{二 一二 三〇 五六 九〇 十一率} & \TabHead{二 一二 三〇 五六 九〇 一三二 十三率} & \TabHead{二 一二 三〇 五六 九〇 一三二 一八二 十五率} & \TabHead{二 一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率}\\[2pt]\midrule
一 & 一少 & 一多 & 一少 & 一多 & 一少 & 一多 & 一少\\
\bottomrule}{}\hss}
\Or{\AtKey{oP110}}{\hyperlink{eP110}{\color{Ochre}110}}{旣得各率分數依前弧背求通弦法定之以半徑爲連比例第一率弧背爲連比例第二率求得三率取其二分之一爲正矢初數又以初數求得五率分數取其十二分之一爲應減分數又以應減之五率分數求得七率分數取其三十分之一爲應加分數又以應加之七率分數求得九率分數取其五十六分之一爲應減分數又以應減之九率分數求得十一率分數取其九十分之一爲應加分數又以應加之十一率分數求得十三率分數取其一百三十二分之一爲應減分數又以應減之十三率分數求得十五率分數取其一百八十二分之一爲應加分數又以應加之十五率分數求得十七率分數取其二百四十分之一爲應減分數然後以各應加之數與初數相併各應減之數相併兩總數相減卽得正矢之數又分母二爲一二相乘之數十二爲三四相乘之數三十爲五六相乘之數五十六爲七八相乘之數九十爲九十相乘之數一百三十二爲十一十二相乘之數一百八十二爲十三十四相乘之數二百四十爲十五十六相乘之數是三率爲一歸二歸五率爲三歸四歸七率爲五歸六歸九率爲七歸八歸十一率爲九歸十歸十三率爲十一除十二除十五率爲十三除十四除十七率爲十五除十六除依次遞加一數以爲法準此而可推之於無窮悉與弧背求通弦法同}
\Or{\AtKey{oP111}}{\hyperlink{eP111}{\color{Ochre}111}}{正矢求弧背法解法以圜半徑爲連比例第一率弧背求正矢共率數倍之{\small 各率上徧減一同用之分母二卽如加倍}爲連比例第三率率數求得第五第七等各率數按第三率共率數內所少率數遞加之至得一整三率而止爲弧背爲二率之三率又另借一根爲倍正矢爲連比例第三率與前對求得各率遞加之至十七率而止其所得之共率數卽正矢求弧背爲二率之三率之共率數旣得第三率則與第一率相乘開平方得第二率卽爲弧背其理俱與通弦求弧背同但多一開平方耳至求各率數及通分法俱詳于前茲惟列算之式如左}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第三十一葉後]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{5.87mm}>{\raggedleft\arraybackslash}p{6.71mm}>{\raggedleft\arraybackslash}p{8.57mm}>{\raggedleft\arraybackslash}p{10.42mm}>{\raggedleft\arraybackslash}p{12.27mm}>{\raggedleft\arraybackslash}p{29.56mm}>{\raggedleft\arraybackslash}p{19.77mm}>{\raggedleft\arraybackslash}p{22.76mm}>{\raggedleft\arraybackslash}p{25.75mm}>{\centering\arraybackslash}p{2.84mm}>{\raggedleft\arraybackslash}p{8.47mm}}{\toprule  & \TabHead{二 三率} & \TabHead{二 一二 五率} & \TabHead{二 一二 三〇 七率} & \TabHead{二 一二 三〇 五六 九率} & \TabHead{二 一二 三〇 五六 九〇 十一率} & \TabHead{二 一二 三〇 五六 九〇 一三二 十三率} & \TabHead{二 一二 三〇 五六 九〇 一三二 一八二 十五率} & \TabHead{二 一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率} &  & \\[2pt]\midrule
正矢 & 一 & 一少 & 一多 & 一少 & 一多 & 一少 & 一多 & 一少 &  & \\
\midrule
 & 三率 & 一二 五率 & 一二 三〇 七率 & 一二 三〇 五六 九率 & 一二 三四 五六 九〇 十一率 [一二 三〇 五六 九〇 十一率] & 一二 三〇 五六 九〇 一三二 十三率 & 一二 三〇 五六 九〇 一三二 一八二 十五率 & 一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率 &  & 又三率\\
三率 & 一 & 一少 & 一多 & 一少 & 一多 & 一少 & 一多 & 一少 & = & 一\\
\bottomrule}{}\hss}
\Or{}{}{此倍正矢爲三率式也各率上減去分母二卽同以二乘各率子數也}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第三十二葉前]}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\centering\arraybackslash}p{7.56mm}>{\centering\arraybackslash}p{13.11mm}>{\centering\arraybackslash}p{17.36mm}>{\centering\arraybackslash}p{19.01mm}>{\centering\arraybackslash}p{24.56mm}>{\centering\arraybackslash}p{28.81mm}>{\centering\arraybackslash}p{34.36mm}>{\centering\arraybackslash}p{2.87mm}>{\centering\arraybackslash}p{7.56mm}}{\toprule 
三率 一 & 一二 五率 一少 & 一二 三〇 七率 一多 & 一二 三〇 五六 九率 一少 & 一二 三〇 五六 九〇 十一率 一多 & 一二 三〇 五六 九〇 一三二 十三率 一少 & 一二 三〇 五六 九〇 一三二 一八二 十五率 一多 &  & 三率 一\\
三率 一 & 五率 一少 & 七率 一多 & 九率 一少 & 十一率 一多 & 十三率 一少 & 十五率 一多 &  & 三率 一\\
\midrule
一 & 一少 & 一多 & 一少 & 一多 & 一少 & 一多 & = & 五率 一\\
 & 一少 & 二 二之一 多 & 四 三之二 少 & 七 二之一 多 & 一一少 & 一五 六之一 多 &  & \\
 &  & 一多 & 四 三之二 少 & 一四多 & 三三少 & 六六 一五之一一 多 &  & \\
 &  &  & 一少 & 七 二之一 多 & 三三少 & 一〇七 四之一 多 &  & \\
 &  &  &  & 一多 & 一一少 & 六六 一五之一一 多 &  & \\
 &  &  &  &  & 一少 & 一五 六之一 多 &  & \\
 &  &  &  &  &  & 一多 &  & \\
\midrule
五率 一 & 七率 二少 & 九率 四 二之一 多 & 十一率 一一 三之一 少 & 十三率 三一多 & 十五率 九〇少 & 十七率 二七三 二〇之一 多 & = & 五率 一\\
三率 一 & 五率 一少 & 七率 一多 & 九率 一少 & 十一率 一多 & 十三率 一少 &  &  & 三率 一\\
五率 一 & 七率 二少 & 九率 四 二之一 多 & 十一率 一一 三之一 少 & 十三率 三一多 & 十五率 九〇少 &  &  & 五率 一\\
\midrule
一 & 一少 & 一多 & 一少 & 一多 & 一少 &  & = & 七率 一\\
 & 二少 & 五多 & 九 三之一 少 & 一五多 & 二二少 &  &  & \\
 &  & 四 二之一 多 & 二一少 & 六三多 & 一四八 二之一 少 &  &  & \\
 &  &  & 一一 三之一 少 & 八五多 & 三七四少 &  &  & \\
 &  &  &  & 三一多 & 三四一少 &  &  & \\
 &  &  &  &  & 九〇少 &  &  & \\
\midrule
七率 一 & 九率 三少 & 十一率 一〇 二之一 多 & 十三率 四二 三之二 少 & 十五率 一九五多 & 十七率 九七六 二之一 少 &  & = & 七率 一\\
三率 一 & 五率 一少 & 七率 一多 & 九率 一少 & 十一率 一多 &  &  &  & 三率 一\\
七率 一 & 九率 三少 & 十一率 一〇 二之一 多 & 十三率 四二 三之二 少 & 十五率 一九五多 &  &  &  & 七率 一\\
\midrule
一 & 一少 & 一多 & 一少 & 一多 &  &  & = & 九率 一\\
 & 三少 & 七 二之一 多 & 一四少 & 二二 二之一 多 &  &  &  & \\
 &  & 一〇 二之一 多 & 四九少 & 一四七多 &  &  &  & \\
 &  &  & 四二 三之二 少 & 三二〇多 &  &  &  & \\
 &  &  &  & 一九五多 &  &  &  & \\
\midrule
九率 一 & 十一率 四少 & 十三率 一九多 & 十五率 一〇六 三之二 少 & 十七率 六八五 二之一 多 &  &  & = & 九率 一\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[卷四，第三十二葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{16.71mm}>{\raggedleft\arraybackslash}p{24.40mm}>{\raggedleft\arraybackslash}p{35.46mm}>{\raggedleft\arraybackslash}p{39.78mm}>{\centering\arraybackslash}p{5.09mm}>{\raggedleft\arraybackslash}p{31.56mm}}{\toprule 
三率 一 & 一二 五率 一少 & 一二 三〇 七率 一多 & 一二 三〇 五六 九率 一少 &  & 三率 一\\
九率 一 & 十一率 四少 & 十三率 一九多 & 十五率 一〇六 三之二 少 &  & 九率 一\\
\midrule
一 & 一少 & 一多 & 一少 & = & 十一率 一\\
 & 四少 & 一〇多 & 一八 三之二 少 &  & \\
 &  & 一九多 & 八八 三之二 少 &  & \\
 &  &  & 一〇六 三之二 少 &  & \\
\midrule
十一率 一 & 十三率 五少 & 十五率 三〇多 & 十七率 二一五少 & = & 十一率 一\\
 &  &  &  &  & \\
三率 一 & 五率 一少 & 七率 一多 &  &  & 三率 一\\
十一率 一 & 十三率 五少 & 十五率 三〇多 &  &  & 七率 一 [十一率 一]\\
\midrule
一 & 一少 & 一多 &  & = & 十三率 一\\
 & 五少 & 一二 二之一 多 &  &  & \\
 &  & 三〇多 &  &  & \\
\midrule
十三率 一 & 十五率 六少 & 十七率 四三 二之一 多 &  & = & 十三率 一\\
 &  &  &  &  & \\
三率 一 & 五率 一少 &  &  &  & 三率 一\\
十三率 一 & 十五率 六少 &  &  &  & 十三率 一\\
\midrule
一 & 一少 &  &  & = & 十五率 一\\
 & 六少 &  &  &  & \\
十五率 一 & 十七率 七少 &  &  & = & 十五率 一\\
 &  &  &  &  & \\
三率 一 &  &  &  &  & 三率 一\\
十五率 一 &  &  &  &  & 十五率 一\\
十七率 一 &  &  &  & = & 十七率 一\\
\bottomrule}{}\hss}
\Or{\AtKey{oP112}}{\hyperlink{eP112}{\color{Ochre}112}}{右以三率率數求五七九等率率數俱與通弦求弧背同{\small 建功案三率自乘一率除之得五率法與前二率自乘得三率同惟分母與前不同其本法亦甚煩改用捷法如第二行自乘用五乘二除以二行乘三行用十四乘三除以二行乘四行用十五乘二除以二行乘五行用十一乘以二行乘六行用九十一乘六除}}
\Or{\AtKey{oP113}}{\hyperlink{eP113}{\color{Ochre}113}}{{\small 如第三行自乘用十四乘以三行乘四行用三十三乘以三行乘五行用一千一乘五除如第四行自乘用四百二十九乘四除餘悉與前通弦求弧背遞求各率法同}}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第三十三葉前]}{\TabType{\SAset}{8.0}{11.4}{7.3}{0.7mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{9.24mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{7.06mm}>{\centering\arraybackslash}p{7.76mm}>{\centering\arraybackslash}p{21.14mm}>{\centering\arraybackslash}p{11.94mm}>{\centering\arraybackslash}p{15.42mm}>{\centering\arraybackslash}p{34.06mm}>{\centering\arraybackslash}p{19.91mm}>{\centering\arraybackslash}p{3.14mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{7.06mm}}{\toprule  & \TabHead{三率} & \TabHead{一二 五率} & \TabHead{一二 三〇 七率} & \TabHead{一二 三〇 五六 九率} & \TabHead{一二 三〇 五六 九〇 十一率} & \TabHead{一二 三〇 五六 九〇 一三二 十三率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 十五率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率} &  & \TabHead{三率} & \TabHead{一二 五率}\\[2pt]\midrule
第一條 & 一 & 一少 & 一多 & 一少 & 一多 & 一少 & 一多 & 一少 & = & 一 & \\
加 &  & 一 & 五少 & 二一少 [二一多] & 八五少 & 三四一多 & 一三六五少 & 五四六一多 &  &  & 一\\
\midrule
第二條 & 一 & 〇 & 四少 & 二〇少 [二〇多] & 八四少 & 三四〇多 & 一五六四少 [一三六四少] & 五四六〇多 & = & 一 & 一加\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedleft\arraybackslash}p{8.62mm}>{\raggedleft\arraybackslash}p{11.35mm}>{\raggedleft\arraybackslash}p{15.49mm}>{\raggedleft\arraybackslash}p{19.42mm}>{\raggedleft\arraybackslash}p{24.75mm}>{\raggedleft\arraybackslash}p{30.08mm}>{\raggedleft\arraybackslash}p{34.01mm}>{\centering\arraybackslash}p{2.86mm}>{\raggedleft\arraybackslash}p{8.62mm}}{\toprule \TabHead{一二 五率} & \TabHead{一二 一二 七率} & \TabHead{一二 三〇 一二 九率} & \TabHead{一二 三〇 五六 一二 十一率} & \TabHead{一二 三〇 五六 九〇 一二 十三率} & \TabHead{一二 三〇 五六 九〇 一三二 一二 十五率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 一二 十七率} &  & \TabHead{一二 五率}\\[2pt]\midrule
一 & 二少 & 四 二之一 多 & 一一 三之一 少 & 三一多 & 九〇少 & 二七三 二〇之一 多 & = & 一\\
 &  &  &  &  &  &  &  & \\
一二 五率 & 一二 三〇 七率 & 一二 三〇 五六 九率 & 一二 三〇 五六 九〇 十一率 & 一二 三〇 五六 九〇 一三二 十三率 & 一二 三〇 五六 九〇 一三二 一八二 十五率 & 一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率 &  & 一二 五率\\
一 & 五少 & 二一多 & 八五少 & 三四一多 & 一三六五少 & 五四六一多 & = & 一\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第三十三葉後]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.08mm}>{\centering\arraybackslash}p{6.42mm}>{\centering\arraybackslash}p{6.42mm}>{\centering\arraybackslash}p{7.52mm}>{\centering\arraybackslash}p{10.76mm}>{\centering\arraybackslash}p{14.12mm}>{\centering\arraybackslash}p{17.48mm}>{\centering\arraybackslash}p{20.84mm}>{\centering\arraybackslash}p{24.20mm}>{\centering\arraybackslash}p{3.38mm}>{\centering\arraybackslash}p{6.42mm}>{\centering\arraybackslash}p{7.24mm}>{\centering\arraybackslash}p{7.52mm}}{\toprule  & \TabHead{三率} & \TabHead{五率} & \TabHead{一二 三〇 七率} & \TabHead{一二 三〇 五六 九率} & \TabHead{一二 三〇 五六 九〇 十一率} & \TabHead{一二 三〇 五六 九〇 一三二 十三率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 十五率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率} & \TabHead{=} & \TabHead{三率} & \TabHead{一二 五率} & \TabHead{一二 三〇 七率}\\[2pt]\midrule
第二條 & 一 & 〇 & 四少 & 二〇多 & 八四少 & 三四〇多 & 一三六四少 & 五四六〇多 & = & 一 & 一加 & \\
加 &  &  & 四 & 五六少 & 五八八多 & 五六三二少 & 五二〇五二多 & 四七三九二八少 &  &  &  & 四\\
\midrule
第三條 & 一 & 〇 & 〇 & 三六少 & 五〇四多 & 五二九二少 & 五〇六八八多 & 四六八四六八少 & = & 一 & 一加 & 四加\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{3.29mm}>{\raggedleft\arraybackslash}p{11.02mm}>{\raggedleft\arraybackslash}p{15.07mm}>{\raggedleft\arraybackslash}p{20.23mm}>{\raggedleft\arraybackslash}p{25.40mm}>{\raggedleft\arraybackslash}p{30.57mm}>{\raggedleft\arraybackslash}p{35.74mm}>{\centering\arraybackslash}p{2.85mm}>{\raggedleft\arraybackslash}p{11.02mm}}{\toprule  & \TabHead{一二 三〇 七率} & \TabHead{一二 一二 三〇 九率} & \TabHead{一二 三〇 一二 三〇 十一率} & \TabHead{一二 三〇 五六 一二 三〇 十三率} & \TabHead{一二 三〇 五六 九〇 一二 三〇 十五率} & \TabHead{一二 三〇 五六 九〇 一三二 一二 三〇 十七率} & \TabHead{=} & \TabHead{一二 三〇 七率}\\[2pt]\midrule
 & 一 & 三少 & 一〇 二之一 多 & 四二 三之二 少 & 一九五多 & 九七六 二之一 少 & = & 一\\
 &  &  &  &  &  &  &  & \\
 & 一二 三〇 七率 & 一二 三〇 五六 九率 & 一二 三〇 五六 九〇 十一率 & 一二 三〇 五六 九〇 一三二 十三率 & 一二 三〇 五六 九〇 一三二 一八二 十五率 & 一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率 & = & 一二 三〇 七率\\
 & 一 & 一四少 & 一四七多 & 一四〇八少 & 一三〇一三多 & 一一八四八二少 & = & 一\\
乘 & 四 &  &  &  &  &  &  & 四\\
\midrule
 & 四 & 五六少 & 五八八多 & 五六三二少 & 五二〇五二多 & 四七三九二八少 & = & 四\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第三十四葉前]}{\TabType{\SAset}{8.0}{11.4}{7.3}{0.7mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{9.24mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{9.44mm}>{\centering\arraybackslash}p{15.10mm}>{\centering\arraybackslash}p{17.99mm}>{\centering\arraybackslash}p{20.88mm}>{\centering\arraybackslash}p{23.77mm}>{\centering\arraybackslash}p{3.14mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{6.50mm}>{\centering\arraybackslash}p{6.58mm}>{\centering\arraybackslash}p{9.44mm}}{\toprule  & \TabHead{三率} & \TabHead{五率} & \TabHead{七率} & \TabHead{一二 三〇 五六 九率} & \TabHead{一二 三〇 五六 九〇 十一率} & \TabHead{一二 三〇 五六 九〇 一三二 十三率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 十五率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率} & \TabHead{=} & \TabHead{三率} & \TabHead{一二 五率} & \TabHead{一二 三〇 七率} & \TabHead{一二 三〇 五六 九率}\\[2pt]\midrule
第三條 & 一 & 〇 & 〇 & 三六少 & 五〇四多 & 五二九二少 & 五〇六八八多 & 四六八四六八少 & = & 一 & 一加 & 四加 & \\
加 &  &  &  & 三六 & 一〇八〇少 & 二二五七二多 & 四一一八四〇少 & 七〇五七九〇八多 &  &  &  &  & 三六\\
\midrule
第四條 & 一 & 〇 & 〇 & 〇 & 五七六少 & 一七二八〇多 & 三六一一五二少 & 六五八九四四〇多 & = & 一 & 一加 & 四加 & 三六加\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{3.29mm}>{\raggedleft\arraybackslash}p{14.22mm}>{\raggedleft\arraybackslash}p{22.36mm}>{\raggedleft\arraybackslash}p{27.74mm}>{\raggedleft\arraybackslash}p{33.11mm}>{\raggedleft\arraybackslash}p{38.49mm}>{\centering\arraybackslash}p{2.86mm}>{\raggedleft\arraybackslash}p{14.22mm}}{\toprule  & \TabHead{一二 三〇 五六 九率} & \TabHead{一二 一二 三〇 五六 十一率} & \TabHead{一二 三〇 一二 三〇 五六 十三率} & \TabHead{一二 三〇 五六 一二 三〇 五六 十五率} & \TabHead{一二 三〇 五六 九〇 一二 三〇 五六 十七率} & \TabHead{=} & \TabHead{一二 三〇 五六 九率}\\[2pt]\midrule
 & 一 & 四少 & 一九多 & 一〇六 三之二 少 & 九八五 二之一 多 [六八五 二之一 多] & = & 一\\
 &  &  &  &  &  &  & \\
 & 一二 三〇 五六 九率 & 一二 三〇 五六 九〇 十一率 & 一二 三〇 五六 九〇 一三二 十三率 & 一二 三〇 五六 九〇 一三二 一八二 十五率 & 一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率 & = & 一二 三〇 五六 九率\\
 & 一 & 三〇少 & 六二七多 & 一一四四〇少 & 一九六〇五三多 & = & 一\\
乘 & 三六 &  &  &  &  &  & 三六\\
\midrule
 & 三六 & 一〇八〇少 & 二二五七二多 & 四一一八四〇少 & 七〇五七九〇八多 & = & 三六\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第三十四葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{32.92mm}>{\raggedleft\arraybackslash}p{34.50mm}>{\raggedleft\arraybackslash}p{42.87mm}}{\toprule  & \TabHead{三率} & \TabHead{五率} & \TabHead{七率} & \TabHead{九率} & \TabHead{一二 三〇 五六 九〇 十一率} & \TabHead{一二 三〇 五六 九〇 一三二 十三率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 十五率}\\[2pt]\midrule
第四條 & 一 & 〇 & 〇 & 〇 & 五七六 [五七六少] & 一七二八〇多 & 三六一一五二少\\
加 &  &  &  &  & 五七六 & 三一六八〇少 & 一一五三一五二多\\
\midrule
第五條 & 一 & 〇 & 〇 & 〇 & 〇 & 一四四〇〇少 & 七九二〇〇〇多\\
加 &  &  &  &  &  & 一四四〇〇 & 一三一〇四〇〇少\\
\midrule
第六條 & 一 & 〇 & 〇 & 〇 & 〇 & 〇 & 五一八四〇〇少\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第三十五葉前]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{44.71mm}>{\centering\arraybackslash}p{3.61mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{9.88mm}>{\raggedleft\arraybackslash}p{12.47mm}>{\raggedleft\arraybackslash}p{17.16mm}>{\raggedleft\arraybackslash}p{23.00mm}>{\raggedleft\arraybackslash}p{30.93mm}}{\toprule \TabHead{一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率} & \TabHead{=} & \TabHead{三率} & \TabHead{一二 五率} & \TabHead{一二 三〇 七率} & \TabHead{一二 三〇 五六 九率} & \TabHead{一二 三〇 五六 九〇 十一率} & \TabHead{一二 三〇 五六 九〇 一三二 十三率}\\[2pt]\midrule
六五八九四四〇多 & = & 一 & 一加 & 四加 & 三六加 &  & \\
三五四一八二四〇少 &  &  &  &  &  & 五七六 & \\
\midrule
二八八二八八〇〇少 & = & 一 & 一加 & 四加 & 三六加 & 五七六加 & \\
七六〇〇三二〇〇多 &  &  &  &  &  &  & 一四四〇〇\\
\midrule
四七一七四四〇〇多 & = & 一 & 一加 & 四加 & 三六加 & 五七六加 & 一四四〇〇加\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{3.31mm}>{\raggedleft\arraybackslash}p{21.36mm}>{\raggedleft\arraybackslash}p{29.56mm}>{\raggedleft\arraybackslash}p{36.56mm}>{\raggedleft\arraybackslash}p{42.37mm}>{\centering\arraybackslash}p{2.88mm}>{\raggedleft\arraybackslash}p{21.36mm}}{\toprule  & \TabHead{一二 三〇 五六 九〇 十一率} & \TabHead{一二 一二 三〇 五六 九〇 十三率} & \TabHead{一二 三〇 一二 三〇 五六 九〇 十五率} & \TabHead{一二 三〇 五六 一二 三〇 五六 九〇 十七率} & \TabHead{=} & \TabHead{一二 三〇 五六 九〇 十一率}\\[2pt]\midrule
 & 一 & 五少 & 三〇多 & 二一五少 & = & 一\\
 &  &  &  &  &  & \\
 & 一二 三〇 五六 九〇 十一率 & 一二 三〇 五六 九〇 一三二 十三率 & 一二 三〇 五六 九〇 一三二 一八二 十五率 & 一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率 & = & 一二 三〇 五六 九〇 十一率\\
 & 一 & 五五少 & 二〇〇二多 & 六一四九〇少 & = & 一\\
乘 & 五七六 &  &  &  &  & 五七六\\
\midrule
 & 五七六 & 三一六八〇少 & 一一五三一五二多 & 三五四一八二四〇少 & = & 五七六\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{33.44mm}>{\raggedleft\arraybackslash}p{37.77mm}>{\raggedleft\arraybackslash}p{46.94mm}>{\centering\arraybackslash}p{3.61mm}>{\raggedleft\arraybackslash}p{33.44mm}}{\toprule \TabHead{一二 三〇 五六 九〇 一三二 十三率} & \TabHead{一二 一二 三〇 五六 九〇 一三二 十五率} & \TabHead{一二 三〇 一二 三〇 五六 九〇 一三二 十七率} & \TabHead{=} & \TabHead{一二 三〇 五六 九〇 一三二 十三率}\\[2pt]\midrule
一 & 六少 & 四三 二之一 多 & = & 一\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{4.17mm}>{\raggedleft\arraybackslash}p{29.78mm}>{\raggedleft\arraybackslash}p{39.81mm}>{\raggedleft\arraybackslash}p{45.85mm}>{\centering\arraybackslash}p{3.61mm}>{\raggedleft\arraybackslash}p{29.78mm}}{\toprule  & \TabHead{一二 三〇 五六 九〇 一三二 十三率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 十五率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率} & \TabHead{=} & \TabHead{一二 三〇 五六 九〇 一三二 十三率}\\[2pt]\midrule
 & 一 & 九一少 & 五二七八多 & = & 一\\
乘 & 一四四〇〇 &  &  &  & 一四四〇〇\\
\midrule
 & 一四四〇〇 & 一三一〇四〇〇少 & 七六〇〇三二〇〇多 & = & 一四四〇〇\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第三十五葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.92mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{9.87mm}>{\raggedleft\arraybackslash}p{9.87mm}>{\raggedleft\arraybackslash}p{37.28mm}>{\raggedleft\arraybackslash}p{45.27mm}>{\centering\arraybackslash}p{3.61mm}}{\toprule  & \TabHead{三率} & \TabHead{五率} & \TabHead{七率} & \TabHead{九率} & \TabHead{十一率} & \TabHead{十三率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 十五率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率} & \TabHead{=}\\[2pt]\midrule
第六條 & 一 & 〇 & 〇 & 〇 & 〇 & 〇 & 五一八四〇〇少 & 四七一七四四〇〇多 & =\\
加 &  &  &  &  &  &  & 五一八四〇〇 & 七二五七六〇〇〇少 & \\
\midrule
第七條 & 一 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 二五四〇一六〇〇少 & =\\
加 &  &  &  &  &  &  &  & 二五四〇一六〇〇 & \\
\midrule
第八條 & 一 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & 〇 & =\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第三十六葉前]}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\centering\arraybackslash}p{3.38mm}>{\centering\arraybackslash}p{6.42mm}>{\centering\arraybackslash}p{7.01mm}>{\centering\arraybackslash}p{7.04mm}>{\centering\arraybackslash}p{10.14mm}>{\centering\arraybackslash}p{29.03mm}>{\centering\arraybackslash}p{19.46mm}>{\centering\arraybackslash}p{38.35mm}>{\centering\arraybackslash}p{28.77mm}}{\toprule \TabHead{=} & \TabHead{三率} & \TabHead{一二 五率} & \TabHead{一二 三〇 七率} & \TabHead{一二 三〇 五六 九率} & \TabHead{一二 三〇 五六 九〇 十一率} & \TabHead{一二 三〇 五六 九〇 一三二 十三率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 十五率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率}\\[2pt]\midrule
= & 一 & 一加 & 四加 & 三六加 & 五六七加 [五七六加] & 一四四〇〇加 &  & \\
 & 一 &  &  &  &  &  & 五一八四〇 [五一八四〇〇] & \\
\midrule
= & 一 & 一加 & 四加 & 三六加 & 五六七加 [五七六加] & 一四四〇〇加 & 五一八四〇〇加 & \\
 &  &  &  &  &  &  &  & 二五四〇一六〇〇\\
\midrule
= & 一 & 一加 & 四加 & 三六加 & 五六七加 [五七六加] & 一四四〇〇加 & 五一八四〇〇加 & 二五四〇一六〇〇加\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{49.35mm}>{\raggedleft\arraybackslash}p{55.09mm}>{\centering\arraybackslash}p{3.61mm}>{\raggedleft\arraybackslash}p{49.35mm}}{\toprule \TabHead{一二 三〇 五六 九〇 一三二 一八二 十五率} & \TabHead{一二 一二 三〇 五六 九〇 一三二 一八二 十七率} & \TabHead{=} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 十五率}\\[2pt]\midrule
一 & 七少 & = & 一\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{4.17mm}>{\raggedleft\arraybackslash}p{45.81mm}>{\raggedleft\arraybackslash}p{55.79mm}>{\centering\arraybackslash}p{3.61mm}>{\raggedleft\arraybackslash}p{45.81mm}}{\toprule  & \TabHead{一二 三〇 五六 九〇 一三二 一八二 十五率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率} & \TabHead{=} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 十五率}\\[2pt]\midrule
 & 一 & 一四〇少 & = & 一\\
乘 & 五一八四〇〇 &  &  & 五一八四〇〇\\
\midrule
 & 五一八四〇〇 & 七二五七六〇〇〇少 & = & 五一八四〇〇\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{4.17mm}>{\raggedleft\arraybackslash}p{72.25mm}>{\centering\arraybackslash}p{8.72mm}>{\raggedleft\arraybackslash}p{72.25mm}}{\toprule  & \TabHead{一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率} & \TabHead{=} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率}\\[2pt]\midrule
 & 一 & = & 一\\
乘 & 二五四〇一六〇〇 &  & 二五四〇一六〇〇\\
\midrule
 & 二五四〇一六〇〇 & = & 二五四〇一六〇〇\\
\bottomrule}{}\hss}
\Or{\AtKey{oP114}}{\hyperlink{eP114}{\color{Ochre}114}}{依次加至第八條右得一整三率爲以弧背爲二率之三率左得一三率加五率一分七率四分九率三六分十一率五七六分十三率一四四〇〇分十五率五一八四〇〇分十七率二五四〇一六〇〇分卽倍正矢爲三率求以弧背爲二率之三率之共率數也}
\Or{\AtKey{oP115}}{\hyperlink{eP115}{\color{Ochre}115}}{{\small 建功案此與通弦求弧背法同惟分母各別如第一條應加五率爲第二條其七率用五乘二除九率用十四乘三除十一率用十五乘二除十三率用十一乘十五率用九十一乘六除十七率用二十乘又第二條應加七率爲第三條其九率用十四率三除十一率用十四乘十三率用三十三乘十五率用一千一乘十五除十七率用三百六十四乘三除又第三條應加九率爲第四條其十一率用十五乘二除十三率用三十三乘十五率用四百二十九乘四除十七率用二百八十六乘又第四條應加十一率爲第五條其十三率用十一乘十五率用一千一乘十五除十七率用二百八十六乘又第五條應加十三率爲第六條其十五率用九十一乘六除十七率用三百六十四乘三除又第六條應加十五率爲第七條其十七率用二十乘又第七條應加十七率爲第八條其十七率僅一分而止無分母亦不須再求}}
\Or{\AtKey{oP116a}}{\hyperlink{eP116a}{\color{Ochre}116a}}{又逐次以前率分數除後率分數{\small 建功案此除法也與前通弦求弧背置前率分數於上後率分數於下上法下實以法除實同}五率得一分七率得四分九率得九分十一率得十六分十三率得二十五分十五率得三十六分十七率得四十九分而一爲一自乘四爲二自乘九爲三自乘十六爲四自乘二十五爲五自乘三十六爲六自乘四十九爲七自乘}
\TabRow{\hss \TabPiece{164.00mm}{[卷四，第三十六葉後]}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{6.85mm}>{\raggedleft\arraybackslash}p{12.05mm}>{\raggedleft\arraybackslash}p{12.73mm}>{\raggedleft\arraybackslash}p{13.42mm}>{\raggedleft\arraybackslash}p{17.45mm}>{\raggedleft\arraybackslash}p{23.66mm}>{\raggedleft\arraybackslash}p{27.69mm}>{\raggedleft\arraybackslash}p{34.75mm}}{\toprule \TabHead{三率} & \TabHead{一二 五率} & \TabHead{一二 三〇 七率} & \TabHead{一二 三〇 五六 九率} & \TabHead{一二 三〇 五六 九〇 十一率} & \TabHead{一二 三〇 五六 九〇 一三二 十三率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 十五率} & \TabHead{一二 三〇 五六 九〇 一三二 一八二 二四〇 十七率}\\[2pt]\midrule
一 & 一加 & 四加 & 三六加 & 五七六加 & 一四四〇〇加 & 五一八四〇〇加 & 二五四〇一六〇〇加\\
 &  &  &  &  &  &  & \\
 & 一 & 四 & 九 & 一六 & 二五 & 三六 & 四九\\
 &  & 一 & 四 & 三六 & 五七六 & 一四四〇〇 & 五一八四〇〇\\
\midrule
 & 一 & 四 & 三六 & 五七六 & 一四四〇〇 & 五一八四〇〇 & 二五四〇一六〇〇\\
 & 一 & 四 & 三六 & 三六[〇] & 一一五二[〇] & 四三二〇〇[〇] & 二〇七三六〇〇[〇]\\
\midrule
 & 〇 & 〇 & 〇〇 & 二一六 & 〇二八八〇 & 〇八六四〇〇 & 〇四六六五六〇〇\\
 &  &  &  & 二一六 & 二八八〇 & 八六四〇〇 & 四六六五六〇〇\\
\midrule
 &  &  &  & 〇〇〇 & 〇〇〇〇 & 〇〇〇〇〇 & 〇〇〇〇〇〇〇\\
 &  &  &  &  &  &  & \\
 & 一一 一 & 二二 四 & 三三 九 & 四四 一六 & 五五 二五 & 六六 三六 & 七七 四九\\
\bottomrule}{}\hss}
\Or{}{}{是五率以後當取遞加一數自乘之數以乘前率分數也其比例乘除遞加之法俱與通弦求弧背同}
\Or{\AtKey{oP116b}}{\hyperlink{eP116b}{\color{Ochre}116b}}{弧背矢相求法解古法用矢矢與通弦成直角而在弧弦之中三角形八線用正矢而不用矢然其法不可不備也今按弧背正矢相求之法加一四歸卽弧背矢相求之法圖解如左}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙類爲半徑乙丙丁爲弧背乙丁爲通弦丙戊爲矢若以乙丙或丙丁半弧按弧背求正矢法求得正矢丙戊卽乙丙丁弧之矢{\small 如以丙戊矢按正矢求弧背法求得乙丙或丙丁弧倍之卽乙丙丁弧}今不用半弧卽以全弧爲二率是倍二率矣比例得三率是四倍三率矣三率爲比例常用之數是每次加四倍也故每次加四歸焉{\small 如以丙戊矢求乙丙丁弧倍之加四因爲連比例第三率率數而每次比例取分數則皆加四歸}弧背通弦相求之法省一四歸卽弧背正弦相求之法弧背正矢相求之法加一四歸卽弧背矢相求之法其義正互相發也}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (-27.24,53.46) arc[start angle=117,end angle=180,radius=60];
\draw[line width=0.45pt] (0,0) -- (-27.24,53.46);
\draw[line width=0.45pt] (0,0) -- (-51.16,31.35);
\draw[line width=0.45pt] (0,0) -- (-60,0);
\draw[line width=0.45pt] (-27.24,53.46) -- (-60,0);
\node[inner sep=0pt] at (1.86,-2.22) {\FZ{甲}};
\node[inner sep=0pt] at (-27.24,56.36) {\FZ{乙}};
\node[inner sep=0pt] at (-53.67,32.8) {\FZ{丙}};
\node[inner sep=0pt] at (-61.86,-2.22) {\FZ{丁}};
\node[inner sep=0pt] at (-43.12,23.87) {\FZ{戊}};
\end{tikzpicture}}{\SA{[卷四，第三十八葉前]}}{78}
\Or{\AtKey{oP117}}{\hyperlink{eP117}{\color{Ochre}117}}{弧矢弦正餘互用法解}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙類爲半徑乙丙丁爲象限弧設丙丁爲本弧乙丙爲餘弧丙戊爲正弦丁戊爲正矢丙己爲餘弦乙己爲餘矢乙己餘矢卽甲乙半徑與丙戊正弦之較己丙餘弦卽甲丁半徑與丁戊正矢之較如有丙丁弧求丙戊正弦丁戊正矢先以丙丁弧與乙丙丁象限弧相減得乙丙弧爲餘弧次用乙丙弧依弧背求正矢法求得乙己正矢爲丙丁本弧之餘矢與甲乙半徑相減餘甲己與丙戊等卽丙丁本弧之正弦線依弧背求正弦法求得丙己正弦爲丙丁本弧之餘弦與甲丁半徑相減餘丁戊卽丙丁本弧之正矢也}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (0,56) arc[start angle=90,end angle=180,radius=56];
\draw[line width=0.45pt] (0,0) -- (0,56);
\draw[line width=0.45pt] (0,0) -- (-56,0);
\draw[line width=0.45pt] (0,0) -- (-25.42,49.9);
\draw[line width=0.45pt] (-25.42,49.9) -- (-25.42,0);
\draw[line width=0.45pt] (-25.42,49.9) -- (0,49.9);
\node[inner sep=0pt] at (1.86,-2.22) {\FZ{甲}};
\node[inner sep=0pt] at (1.45,58.51) {\FZ{乙}};
\node[inner sep=0pt] at (-27.09,52.27) {\FZ{丙}};
\node[inner sep=0pt] at (-57.86,-2.22) {\FZ{丁}};
\node[inner sep=0pt] at (-25.42,-2.9) {\FZ{戊}};
\node[inner sep=0pt] at (2.9,49.9) {\FZ{己}};
\end{tikzpicture}}{\SA{[卷四，第三十九葉前]}}{81}
\Or{\AtKey{oP118a}}{\hyperlink{eP118a}{\color{Ochre}118a}}{如有丙戊正弦求丙丁弧背先以丙戊正弦與甲乙半徑相減得乙己餘矢次以乙己餘矢依正矢求弧背法求得乙丙弧爲丙丁弧之餘弧與乙丁象限弧相減得丙丁弧卽丙戊正弦之弧背有丁戊正矢求丙丁弧背先以丁戊正矢與甲丁半徑相減得丙己餘弦次以丙己餘弦依正弦求弧背法求得乙丙弧爲丙丁弧之餘弧與乙丁象限弧相減得丙丁弧卽丁戊正矢之弧背也此法因丙丁戊形弧弦矢甚大仍用本法求之則比例加減次數較繁故用餘形爲省便焉}
\Or{\AtKey{oP118b}}{\hyperlink{eP118b}{\color{Ochre}118b}}{借弧求正弦餘弦法解如圖甲爲圜心甲乙類爲半徑乙丙爲象限弧乙丁丙丁爲半象限弧各四十五度爲借弧丁戊丁己二正弦相等甲戊甲己二餘弦亦相等四弦線合爲甲戊丁己正方形丙庚爲設弧大於丙丁借弧其較弧爲丁庚丙辛爲設弧小於丙丁借弧其較弧爲丁辛{\small 設二較弧相等}庚壬爲大弧正弦庚癸爲大弧餘弦庚子爲較弧正弦丁子爲較弧正矢辛丑爲小弧正弦辛寅爲小弧餘弦辛子爲較弧正弦{\small 與庚子等}丁子爲較弧正矢{\small 二較弧同用}}
\Figure{113}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (0,88) arc[start angle=90,end angle=180,radius=88];
\draw[line width=0.45pt] (0,0) -- (0,88);
\draw[line width=0.45pt] (0,0) -- (-88,0);
\draw[line width=0.45pt] (0,0) -- (-62.23,62.23);
\draw[line width=0.45pt] (-41.31,77.7) -- (-77.7,41.31);
\draw[line width=0.45pt] (-41.31,77.7) -- (-41.31,0);
\draw[line width=0.45pt] (-41.31,77.7) -- (0,77.7);
\draw[line width=0.45pt] (-62.23,62.23) -- (-62.23,0);
\draw[line width=0.45pt] (-62.23,62.23) -- (0,62.23);
\draw[line width=0.45pt] (-77.7,41.31) -- (-77.7,0);
\draw[line width=0.45pt] (-77.7,41.31) -- (0,41.31);
\draw[line width=0.35pt] (-56.79,62.23) -- (-56.79,41.31);
\draw[line width=0.35pt] (-62.23,56.79) -- (-41.31,56.79);
\node[inner sep=0pt] at (1.86,-2.22) {\FZ{甲}};
\node[inner sep=0pt] at (1.45,90.51) {\FZ{乙}};
\node[inner sep=0pt] at (-89.86,-2.22) {\FZ{丙}};
\node[inner sep=0pt] at (-64.28,64.28) {\FZ{丁}};
\node[inner sep=0pt] at (-42.31,80.42) {\FZ{庚}};
\node[inner sep=0pt] at (-80.42,42.31) {\FZ{辛}};
\node[inner sep=0pt] at (-62.23,-2.9) {\FZ{戊}};
\node[inner sep=0pt] at (2.9,62.23) {\FZ{己}};
\node[inner sep=0pt] at (-41.31,-2.9) {\FZ{壬}};
\node[inner sep=0pt] at (2.9,77.7) {\FZ{癸}};
\node[inner sep=0pt] at (-77.7,-2.9) {\FZ{丑}};
\node[inner sep=0pt] at (2.9,41.31) {\FZ{寅}};
\node[inner sep=0pt] at (-57.61,59.51) {\FZ{子}};
\node[inner sep=0pt] at (-39.06,63.53) {\FZ{卯}};
\node[inner sep=0pt] at (-63.72,39.18) {\FZ{辰}};
\node[inner sep=0pt] at (-39.18,39.82) {\FZ{巳}};
\node[inner sep=0pt] at (-55.93,64.57) {\FZ{午}};
\node[inner sep=0pt] at (-64.74,56.11) {\FZ{未}};
\node[inner sep=0pt] at (-56.04,38.51) {\FZ{申}};
\node[inner sep=0pt] at (-38.71,56.79) {\FZ{酉}};
\node[inner sep=0pt] at (-55.02,55.02) {\FZ{戌}};
\end{tikzpicture}}{\SA{[卷四，第四十葉前]}}
\Or{\AtKey{oP119}}{\hyperlink{eP119}{\color{Ochre}119}}{庚卯爲大弧借弧正弦較丁卯爲大弧借弧餘弦較丁辰爲小弧借弧正弦較辛辰爲小弧借弧餘弦較庚辛巳爲半正方形所截甲戊丁己正方之丁卯巳辰亦爲正方形庚辛倍較弧通弦{\small 卽二較弧正弦併}所截甲戊丁己正方之丁午未爲半正方形內甲丁半徑所分之丁子午丁子未亦爲二半正方形丁子與子午等亦與子未等試自午點與庚壬平行作午申線自未點與辛寅平行作未酉線分爲丁午戌未巳申戌酉二正方形庚午卯庚未酉辛未辰辛午申俱爲半正方形如較弧正弦正矢相加則爲庚未或辛午相減則爲庚午或辛未以半徑與四十五度正餘弦之比同於庚未與未酉之比或辛午與午申之比又同於庚午與庚卯之比或辛未與辛辰之比得庚卯爲大弧正弦較與借弧正弦丁戊相加得庚壬卽大弧正弦得未酉爲大弧餘弦較與借弧餘弦丁己相減餘己卯與庚癸等卽大弧餘弦得午申爲小弧正弦較與借弧正弦丁戊相減餘辰戊與辛丑等卽小弧正弦得辛辰爲小弧餘弦較與借弧餘弦丁己相加得辛寅卽小弧餘弦也}
\Or{\AtKey{oP120}}{\hyperlink{eP120}{\color{Ochre}120}}{借正弦餘弦求弧背法解}
\FigWith{\SAset}{}{}{如圖甲爲圜心甲乙類爲半徑乙丙丁戊爲象限弧丁己爲所設正弦丁庚爲所設餘弦求丁戊弧背乃借相近之丙戊弧{\small 三十度四十五度六十度正餘弦數顯明易知視所設之弧量取用之}丙辛爲借弧正弦丙壬爲借弧餘弦以正弦丁己與借弧正弦丙辛相減餘丙癸爲正弦較以餘弦丁庚與借弧餘弦丙壬相減餘丁癸爲餘弦較次以丙癸正弦較爲股丁癸餘弦較爲勾求得丙丁弦爲丙子丁弧之通弦次用丙丁通弦依通弦求弧背法求得丙子丁弧爲較弧與丙戊借弧相減得丁戊弧卽丁己正弦丁庚餘弦所求之弧背也}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (0,58) arc[start angle=90,end angle=180,radius=58];
\draw[line width=0.45pt] (0,0) -- (0,58);
\draw[line width=0.45pt] (0,0) -- (-58,0);
\draw[line width=0.45pt] (0,0) -- (-27.23,51.21);
\draw[line width=0.45pt] (0,0) -- (-42.42,39.56);
\draw[line width=0.45pt] (-27.23,51.21) -- (-42.42,39.56);
\draw[line width=0.45pt] (-27.23,51.21) -- (-27.23,0);
\draw[line width=0.45pt] (-27.23,51.21) -- (0,51.21);
\draw[line width=0.45pt] (-42.42,39.56) -- (-42.42,0);
\draw[line width=0.45pt] (-42.42,39.56) -- (0,39.56);
\node[inner sep=0pt] at (1.86,-2.22) {\FZ{甲}};
\node[inner sep=0pt] at (1.45,60.51) {\FZ{乙}};
\node[inner sep=0pt] at (-59.86,-2.22) {\FZ{戊}};
\node[inner sep=0pt] at (-28.22,53.94) {\FZ{丙}};
\node[inner sep=0pt] at (-44.79,41.22) {\FZ{丁}};
\node[inner sep=0pt] at (-42.42,-2.9) {\FZ{己}};
\node[inner sep=0pt] at (-27.23,-2.9) {\FZ{辛}};
\node[inner sep=0pt] at (2.9,39.56) {\FZ{庚}};
\node[inner sep=0pt] at (2.9,51.21) {\FZ{壬}};
\node[inner sep=0pt] at (-25.01,37.69) {\FZ{癸}};
\node[inner sep=0pt] at (-37.09,48.3) {\FZ{子}};
\end{tikzpicture}}{\SA{[卷四，第四十一葉後]}}{83}
\Or{\AtKey{oP121}}{\hyperlink{eP121}{\color{Ochre}121}}{此係所借之弧大於所求之弧若所借之弧小於所求之弧如第二圖其求較弧之法俱與前同惟求得丙丁較弧則與丙戊借弧相加得丁戊弧卽丁己正弦丁庚餘弦所求之弧背也割圜密率捷法卷四終}
\Figure{83}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (0,58) arc[start angle=90,end angle=180,radius=58];
\draw[line width=0.45pt] (0,0) -- (0,58);
\draw[line width=0.45pt] (0,0) -- (-58,0);
\draw[line width=0.45pt] (0,0) -- (-52.13,25.43);
\draw[line width=0.45pt] (0,0) -- (-41.72,40.29);
\draw[line width=0.45pt] (-52.13,25.43) -- (-41.72,40.29);
\draw[line width=0.45pt] (-52.13,25.43) -- (-52.13,0);
\draw[line width=0.45pt] (-52.13,25.43) -- (0,25.43);
\draw[line width=0.45pt] (-41.72,40.29) -- (-41.72,0);
\draw[line width=0.45pt] (-41.72,40.29) -- (0,40.29);
\node[inner sep=0pt] at (1.86,-2.22) {\FZ{甲}};
\node[inner sep=0pt] at (1.45,60.51) {\FZ{乙}};
\node[inner sep=0pt] at (-59.86,-2.22) {\FZ{戊}};
\node[inner sep=0pt] at (-54.76,26.65) {\FZ{丙}};
\node[inner sep=0pt] at (-43.77,42.34) {\FZ{丁}};
\node[inner sep=0pt] at (-41.72,-2.9) {\FZ{己}};
\node[inner sep=0pt] at (-52.13,-2.9) {\FZ{辛}};
\node[inner sep=0pt] at (2.9,40.29) {\FZ{庚}};
\node[inner sep=0pt] at (2.9,25.43) {\FZ{壬}};
\end{tikzpicture}}{\SA{[卷四，第四十二葉前]}}
\Or{\AtKey{oP122}}{\hyperlink{eP122}{\color{Ochre}122}}{割圜密率捷法四卷首卷步法次卷用法其第三第四兩卷則法解分上下也是書乃乾隆中監正明靜庵先生所著未竟緒其門人陳舜五先生續成之陳序謂靜庵先生病革時以遺稿見授又謂遇有疑義則與先生之季子景臻及門人張良亭相與討論而良亭景臻亦時同推步校錄越數年甲午始克成書案靜庵先生名明安圖奉天正白旗生員其季子景臻名明新門人張良亭名肱吾郡寶應人後官農部主政陳則宛平生員祖貫八閩後官靈臺郎舜五其號也甲午爲乾隆三十九年陳又謂計其次第相求以至成書約三十餘年{\small 見本書卷三弧矢弦相求法解}然則是書剏始于乾隆之初當乾隆壬午癸未間距甲午之前僅十年耳先生猶官監正張甫博士陳與景臻均食俸生其時老成具在山東新城齊東野先生克昌以員外郎留監副任外夷三進士如熱爾瑪尼亞國劉喬年先生松齡以監正食三品俸同國鮑義人先生友管官左副波爾都噶俚亞國傅清臣先生作霖以右副食三品俸外此四方俊傑通籍在監者更復不少誠極一時之盛宜乎下位之賢得以紹承師盋其著述幼㝠有如此}
\Or{\AtKey{oP123}}{\hyperlink{eP123}{\color{Ochre}123}}{士琳鄉讀衡齋算學兼聞亡友董方立言知有是書久矣道光初元忝厠靈臺徧訪同人迄無知者嗣從吾師戴簡恪公家影鈔原本因得盡發其蒙竊惟割圜肇自九章大測生于八線舊傳弧背求矢濫觴已久然非密率自西士入中土設六宗三要諸術爲割圜八線起算法始大備六宗者圜內容三邊四邊五邊六邊十邊十五邊是已三要者以正弦求餘弦以本弧正餘弦求倍弧半弧正餘弦是已復又推廣之用益實歸除及益實兼減實歸除增求圜內容十四邊十八邊與夫三分之一通弦于是最小者爲五分之弦其自一分至四分之弦則中比例求之特取數紆囘不能隨度以求弦矢故非表無以濟算杜氏原法雖捷但僅傳其術未鬯厥旨且秪能以弧求弦矢是書旣補成弦矢求弧諸術更爲圖說法解以明立術之原亡友董子初得九術因其乘除諸母數有合于垛積招差譔割圜連比例術圖解上中下三卷以垛積解其術之當然而于術之所以然則闕如焉孰若是書三隅悉反一貫胥通數不必符乎六宗法不必依乎三要而弧與弦矢彼此互求得之頃刻可謂愈精愈簡矣}
\Or{\AtKey{oP124}}{\hyperlink{eP124}{\color{Ochre}124}}{說者謂西法遠遜中法此蓋本吾鄉阮大保相國疇人傳利瑪竇論吾中土之法之精微深妙有非西人所能及者一語誠以中法由理得數形上之謂也西法由器得數形下之謂也算自明季寖疏禮失求野采及遠人近年中法盛行唐宋以來諸算書悉皆佚而復顯由是得證彼之中比例卽古今有術彼之益實歸除及益實兼減實歸除卽古正負開方術彼之借根方卽古立天元一術名異實同初非西人所獨剏且彼之割圜仍不外屢求句股究亦本諸中法以故中學興而西人退然西法亦有不可没者如弧矢八線以密率圜周爲用列表旣便測圜較確復因八線積數太多乘除匪易設連比例求對數以加減代乘除爲用尤捷斯二者術之最善者也故至今並重于世是書屏卻屢求句股舊法亦設連比例術弦取耦率矢取奇率別剏乘除諸母寓中法之理于西法之中士琳曾據術推演其得數與表無異因之互校八線對數得表中列數刊錯者凡五條其一度十三分二十秒正切當爲八三二九〇九三四二四九{\small 原表八三二九一九三四二四九}六度四十一分十秒正弦當爲九〇六六〇六四八三一二{\small 原表九〇六六六六四八三一二}十二度五十分正弦當爲九三四六五七九四一一七{\small 原表前頁不錯後頁九三四六五五九四一一七}十六度三十二分十秒正切當爲九四七二六〇九〇〇〇〇{\small 原表九四七二六〇〇〇〇〇〇}四十二度三十二分四十秒正切當爲九九六二七二八七五六〇{\small 原表九九六二七二八七四六〇}}
\Or{\AtKey{oP125}}{\hyperlink{eP125}{\color{Ochre}125}}{是此書不獨可舍表以求八線且可據八線以覈表中刊刻之誤交相成而迭爲用輔益是資洵割圜不易之金鍼其視八線表也宜益加珍重又安得目爲西法而忽之邪石梁岑君請以刊布原鈔本算式謄寫錯亂因與排比整齊並囑岑君算校加案及其刻成而爲詳考志之以補疇人傳之闕云道光己亥秋中甘泉羅士琳茗香氏跋}

\Ptitle{readings}{Readings}{AFTER THE TEXT}{Readings}{}{校勘}
\Full{Where the print has a slip that the English corrects, and where a sign is missing. First what stands in the print, then what is meant, then how one can tell.}
\Rdg{eP011}{11}{\SA{第一條第三　相併}}{\SA{第一條第三條相併} is meant; so the parallel sentences in the rules for the versed sine and the full chord}{The print has an empty place where the character should stand.}
\Rdg{eP022}{22}{\SA{求得弧背爲本弧之餘弦}}{\SA{餘弧} is meant; so the rule of the complementary arc a little before}{What is found here is an arc, not a cosine.}
\Rdg{eP027}{27}{\SA{弧以較弦求得正弦正矢}}{\SA{較弧} is meant; so the other rule for the cosine before it}{The difference arc of 1 degree 38 minutes 10 seconds has just been found.}
\Rdg{eP031}{31}{\SA{一七四五三【小註：三】}}{\SA{一七四五【小註：三三】} is meant}{One degree is 1,745.33 for the radius 100,000; the division by it gives the 28 degrees of the text.}
\Rdg{eP031}{31}{\SA{相減得七十二度爲甲角度}}{\SA{七十四度} is meant; so the first form of the problem}{180 less 62 and 44 is 74.}
\Rdg{eP033}{33}{\SA{求得勾五八九五四九三六}}{\SA{五八九五四九三【小註：六】} is meant}{The last figure is the tenth part of the unit and was cut too large.}
\Rdg{eP033}{33}{\SA{三五六一三九四}|\SA{八}}{\SA{二五六一三九四}|\SA{八} is meant; so the text}{Table, Book 2, leaf 11 front. The sum below it needs a 2.}
\Rdg{eP034a}{34a}{\SA{餘九七一一一一【小註：九】}}{\SA{九七二一一一【小註：九】} is meant; the table has the same slip}{The next number, 1,293,789.3, is right only with 972,111.9.}
\Rdg{eP034a}{34a}{\SA{爲距分赤道度}}{\SA{距春分} is meant; so the beginning of the problem}{The word for spring has fallen out.}
\Rdg{eP034a}{34a}{\SA{酉宮零七度五十四分五十五秒}}{\SA{三十四分} is meant; so the arc of 37 degrees 34 minutes 55 seconds two lines before}{Ninety degrees added change only the degrees.}
\Rdg{eP034a}{34a}{\SA{六〇九九九五五}|\SA{九}}{\SA{六〇九八九五五}|\SA{九} is meant; so the text}{Table, Book 2, leaf 11 back. The difference below it is taken from the wrong number.}
\Rdg{eP034a}{34a}{\SA{〇九七一一一一}|\SA{九}}{\SA{〇九七二一一一}|\SA{九} is right}{Table, Book 2, leaf 11 back. The text has the same slip. The chord that follows is right only with 972,111.9.}
\Rdg{eP035}{35}{\SA{一一七五一八八三【小註：三】}}{\SA{一一七五一八八【小註：三三】} is meant}{The arc of 6 degrees 44 minutes is 1,175,188.36 for the radius 10,000,000.}
\Rdg{eP035}{35}{\SA{七九}|\SA{七二}}{\SA{七九}|\SA{四七} is right}{Table, Book 2, leaf 13 front. A slip of calculation; the two last lines of the table, 68,973.68 and 9,931,026.32, follow from it. The whole numbers in the text do not change.}
\Rdg{eP035}{35}{\SA{一五四七五}|\SA{七}}{\SA{一五四七七}|\SA{七} is right}{Table, Book 2, leaf 13 back. A slip of calculation; the sum and the sine below it become too small by 2, and the text goes on with 6,549,605.}
\Rdg{eP038}{38}{\SA{隨求得餘弦【小註：卯申】七〇二三〇七四}}{\SA{七〇二二三六二} is right; the table has the same mistake}{A mistake of calculation; the English keeps the number of the book, because everything that follows is calculated with it.}
\Rdg{eP038}{38}{\SA{午宮十五度二十三分三十五秒半}}{\SA{二十五秒半}; so twice more in the same calculation and at the end of Book 2}{The right value would be 35.9 seconds, because the cosine before it is miscalculated; the English follows the number that the book uses.}
\Rdg{eP038}{38}{\SA{七〇二三〇七四}}{\SA{七〇二二三六二} is right}{Table, Book 2, leaf 15 back. The mistake of the text. The cosine difference, the chord, and the arc below it follow from it.}
\Rdg{eP039}{39}{\SA{三一七七}|\SA{九}}{\SA{一七七}|\SA{九} is meant}{Table, Book 2, leaf 17 front. The first figure is one too many; the sum below it is right.}
\Rdg{eP049}{49}{\SA{四二少}}{\SA{四二多} is meant; so the last line}{Table, Book 3, leaf 10 back. The 42 was added in the line before.}
\Rdg{eP050b}{50b}{\SA{辛丙戌爲辛角則庚丙戌辛丙乾俱爲辛角}}{\SA{半角} is meant, both times}{The line \emph{CU} halves the angle; the three angles are equal to that half.}
\Rdg{eP051}{51}{\SA{【小註：戌辛】與四分第四率之一【小註：戌辛】}}{\SA{戌亥} is meant, both times; so the passages before and after}{\emph{UH} is only an eighth of the counterpart fourth term.}
\Rdg{eP051}{51}{\SA{得四分又十六分六率之一}}{\SA{六率之四} is meant; so the table}{The next step divides by the numerator 4 of this term.}
\Rdg{eP051}{51}{\SA{第四率}}{\SA{第六率} is meant; so the calculation above it and the text}{Table, Book 3, leaf 15 back. Name of the term on the left of the equation.}
\Rdg{eP053a}{53a}{\SA{求四分又四四率之一}}{\SA{又四率} is meant}{One character has been cut twice.}
\Rdg{eP054}{54}{\SA{爰以勾二三率自乘爲實}}{\SA{一三率} is meant; so the description of the figure}{The base is one third term.}
\Rdg{eP056}{56}{\SA{一六多}}{\SA{一二多} is meant, both times}{Table, Book 3, leaf 22 back. 6 times 2; only so is the sum 40.}
\Rdg{eP057a}{57a}{\SA{本弧之通弦加一分弧之通弦}}{\SA{如} is meant; so the second half of the sentence}{Nothing is added; the sentence says which chord stands for which.}
\Rdg{eP057b}{57b}{\SA{癸丑或子寅併之比而得癸丑子寅併}}{\SA{癸丑或子寅} is meant; so the same step for five parts}{The proportion gives one of the two equal lines, not their sum.}
\Rdg{eP057b}{57b}{\SA{減去癸丑子寅併尙多一寅丑}}{\SA{減去癸丑或子寅尙多一丑子或寅癸} is meant; so the same step for five parts}{With both lines taken away the chord of three parts would come out wrong.}
\Rdg{eP059}{59}{\SA{與甲乙丙丁丙庚}}{\SA{甲乙丙乙丙庚} is meant; so two columns before}{\emph{BCG} is the triangle that was just constructed.}
\Rdg{eP060}{60}{\SA{多減少則相加得數仍爲少}}{\SA{少減多} is meant}{A plus number is taken from a minus number here; the two words have changed places.}
\Rdg{eP060}{60}{\SA{設有圜周一弧五分之命　半徑}}{\SA{命圜半徑} is meant; so all other problems}{The print has an empty place where the character should stand.}
\Rdg{eP061a}{61a}{\SA{丁戊辛子四邊形丁辛二角形}}{\SA{丁辛二角等} is meant; so the next clause}{The two angles are equal.}
\Rdg{eP062}{62}{\SA{一}}{\SA{一少} is meant; so the table before}{Table, Book 3, leaf 32 front. The sign of the fourth term is missing.}
\Rdg{eP063}{63}{\SA{十二率九百六十分十二率一千九百二十分}}{\SA{十四率一千九百二十分} is meant; so the note of Cen Jiankong}{Five times 384 parts of the fourteenth term are 1,920.}
\Rdg{eP063}{63}{\SA{一〇三〇多}}{\SA{一〇三〇少} is meant; so the text}{Table, Book 3, leaf 32 back. −70 less 960.}
\Rdg{eP066}{66}{\SA{一四九五〇〇〇〇少}}{\SA{四九五〇〇〇〇少} is meant}{Table, Book 3, leaf 36 front. A stroke \SA{一} stands before the number.}
\Rdg{eP067}{67}{\SA{得一十兆十六率爲十六率率數}}{\SA{一千兆} is meant; so the table}{One hundred times 10 to the power 13 is 10 to the power 15.}
\Rdg{eP067}{67}{\SA{六三一九八三〇〇〇〇〇〇〇〇〇〇〇多}}{\SA{六三一九八三〇〇〇〇〇〇〇〇〇〇多} is meant; so the text}{Table, Book 3, leaf 39 front. One zero too many.}
\Rdg{eP067}{67}{\SA{二五二七九三二〇〇〇〇〇〇〇〇〇〇〇多}}{\SA{二五二七九三二〇〇〇〇〇〇〇〇〇〇多} is meant}{Table, Book 3, leaf 39 front. One zero too many, taken over from the line above.}
\Rdg{eP069}{69}{\SA{一〇六一四七八六四六八〇〇〇〇〇〇〇〇〇〇〇少}}{The sign \SA{多} is meant}{Table, Book 3, leaf 41 back. The number is positive and is taken away; the next line is right.}
\Rdg{eP071}{71}{\SA{三二九九六七〇〇〇〇〇多}}{The sign \SA{少} is meant}{Table, Book 3, leaf 43 back. The next line is right only so.}
\Rdg{eP071}{71}{\SA{四 一六 一六 一六 一六 一六 十二率}}{Four times \SA{一六} is meant; so the other tables}{Table, Book 3, leaf 44 back. One \SA{一六} too many above the term; the numbers are right.}
\Rdg{eP071}{71}{\SA{四六〇九〇二五七八八〇九三三九三六一三九七〇七五〇七八七〇〇〇少}}{The sign \SA{多} is meant}{Table, Book 3, leaf 45 front. The next line goes on with a plus number.}
\Rdg{eP072}{72}{\SA{二九五六一三二六二二二一六八一〇一九六三六八五九四一〇〇〇〇〇〇〇〇〇〇〇〇少}}{The sign \SA{多} is meant}{Table, Book 3, leaf 48 front. The sum below it needs a plus number.}
\Rdg{eP072}{72}{\SA{一六二〇九八一一八五四四七九七一九三九五五〇二〇七一七六一八四四〇〇〇〇〇〇〇〇〇〇〇〇〇少}}{The sign \SA{多} is meant}{Table, Book 3, leaf 48 back. The product is positive and is taken away.}
\Rdg{eP074}{74}{\SA{百分弧以一百爲一率}}{\SA{二率} is meant; so the second half of the sentence and the next note}{}
\Rdg{eP076}{76}{\SA{三一六三五〇二截去末四位}}{\SA{三一六三五〇〇二} is meant; so the chord of a hundred parts}{The quotient that follows is calculated with the right number.}
\Rdg{eP078}{78}{\SA{三四 八〇 六八 八率}}{\SA{二四 八〇 一六八} is meant; so the columns beside it}{Table, Book 3, leaf 56 front. Denominators of the eighth term.}
\Rdg{eP084}{84}{\SA{五一 五之一 少}}{The sign \SA{多} is meant}{Table, Book 3, leaf 61 back. The product is positive, and the sum below it is right.}
\Rdg{eP084}{84}{\SA{一四 八〇 一六八 二八八 十一率}}{\SA{二四} is meant; so all other columns}{Table, Book 3, leaf 62 back. First denominator of the eleventh term.}
\Rdg{eP084}{84}{\SA{又一率}}{\SA{又十率} is meant}{Table, Book 3, leaf 64 back. The tenth term is multiplied here.}
\Rdg{eP084}{84}{\SA{七二率}}{\SA{十二率} is meant; so the last line}{Table, Book 3, leaf 64 back. The third and the tenth term give the twelfth.}
\Rdg{eP086}{86}{\SA{書於右各率之一通之使其同母}}{\SA{各率之下} is meant; so the same sentence for the fourth term}{}
\Rdg{eP087}{87}{\SA{十六率一八二六一四六八二一五分}}{\SA{一八二六一四六八二二五} is meant; so the table and two notes of Cen Jiankong}{It is 108,056,025 times 169.}
\Rdg{eP087}{87}{\SA{二四 八〇 一二八 二八八 十率}}{\SA{一六八} is meant; so all other columns}{Table, Book 3, leaf 66 back. Third denominator of the tenth term.}
\Rdg{eP087}{87}{\SA{二四 八〇 一六八 二八八 四四〇 六二四 六四〇 十六率}}{\SA{八四〇} is meant; so all other columns}{Table, Book 3, leaf 67 front. Last denominator of the sixteenth term.}
\Rdg{eP087}{87}{\SA{＝　一多　九多}}{\SA{＝　一　一多　九多} is meant; so the table before}{Table, Book 3, leaf 67 front. The 1 of the second term is not written again.}
\Rdg{eP087}{87}{\SA{二四 八〇 一九八 八率}}{\SA{一六八} is meant}{Table, Book 3, leaf 67 back. Third denominator of the eighth term.}
\Rdg{eP087}{87}{\SA{二四 八〇 一六八 一八八 十率}}{\SA{二八八} is meant}{Table, Book 3, leaf 67 back. Fourth denominator of the tenth term.}
\Rdg{eP087}{87}{\SA{＝　一多　九多　二二五多}}{\SA{＝　一　一多　九多　二二五多} is meant}{Table, Book 3, leaf 68 front. The 1 of the second term is not written again.}
\Rdg{eP087}{87}{\SA{八率}}{\SA{又八率} is meant; so the other lines}{Table, Book 3, leaf 68 front. Name of the term on the right.}
\Rdg{eP087}{87}{\SA{二四 八〇 六八 二八八 十率}}{\SA{一六八} is meant}{Table, Book 3, leaf 68 back. Third denominator of the tenth term.}
\Rdg{eP087}{87}{\SA{一一一〇二五}}{\SA{一一〇二五} is meant; so the line below it}{Table, Book 3, leaf 69 front. One \SA{一} too many.}
\Rdg{eP087}{87}{\SA{三〇九〇五〇二三一五〇多}}{\SA{三〇九〇四〇二三一五〇多} is meant; so the next table}{Table, Book 3, leaf 69 front.}
\Rdg{eP087}{87}{\SA{一〇八〇五六〇一五}}{\SA{一〇八〇五六〇二五} is meant; so the line below it}{Table, Book 3, leaf 70 front.}
\Rdg{eP091}{91}{\SA{倍丙戊得丙寅與丙丑等次以甲乙與丙戊之比同於丙寅與子丑之比}}{\SA{丙庚} is meant, both times; so the sentence before}{\emph{CM} is another line of the figure, the sine of the arc \emph{CD}.}
\Rdg{eP094}{94}{\SA{倍一分弧正矢率數得二次三率之二}}{\SA{二分三率之二} is meant; so the same step for two and for four parts}{}
\Rdg{eP096}{96}{\SA{少九率八十分多十二率十六分}}{\SA{十一率} is meant; so the lines before and after}{}
\Rdg{eP099}{99}{\SA{三三九二二三三〇〇〇〇〇〇〇〇少}}{\SA{三三九二二三五〇〇〇〇〇〇〇〇少} is meant; so the second printing of the same table}{Table, Book 4, leaf 13 front. The sum below it needs a 5.}
\Rdg{eP099}{99}{\SA{一〇五六〇少}}{The sign \SA{多} is meant; so the two calculations below}{Table, Book 4, leaf 14 back.}
\Rdg{eP099}{99}{\SA{一六五少}}{\SA{一六五〇少} is meant, both times; so the calculation above}{Table, Book 4, leaf 14 back. The next table calculates with 1,650.}
\Rdg{eP099}{99}{\SA{五一二〇〇}}{\SA{五一二〇〇多} is meant; so the two calculations above}{Table, Book 4, leaf 15 front. The sign is missing.}
\Rdg{eP100}{100}{\SA{一六五〇〇〇多}}{The sign \SA{少} is meant}{Table, Book 4, leaf 15 back. A hundred times −1,650; the next entry is right.}
\Rdg{eP100}{100}{\SA{五九六二七〇〇三五七〇〇〇少}}{\SA{三九六二七〇〇三五七〇〇〇少} is meant; so the entries before and after}{Table, Book 4, leaf 15 back. Entry 6, where nothing is added.}
\Rdg{eP100}{100}{\SA{七二八〇〇〇〇多}}{The sign \SA{少} is meant}{Table, Book 4, leaf 16 front. It is a hundred times the −72,800 of the ten-part versed sine.}
\Rdg{eP102}{102}{\SA{以十分弧爲一分弧十分全弧爲百分全弧}}{\SA{千分全弧} is meant; so the same sentence for the chord}{}
\Rdg{eP102}{102}{\SA{一〇〇〇〇〇}}{\SA{一〇〇〇〇〇〇} is meant, in all eight entries; so the text of the passage to the limit}{Table, Book 4, leaf 17 back. The square of a thousand is a million.}
\Rdg{eP102}{102}{\SA{六九五一三〇四八〇〇〇〇〇〇少}}{\SA{六九五一三〇四八〇〇〇〇〇〇〇少} is right}{Table, Book 4, leaf 18 front. A zero is missing, and the print goes on calculating without it.}
\Rdg{eP102}{102}{\SA{六九五一三六八八六四〇〇〇〇多}}{\SA{六九五一三一一二〇六四〇〇〇〇多} is right}{Table, Book 4, leaf 18 front. Consequence of the missing zero.}
\Rdg{eP102}{102}{\SA{一二五八八七七二五一七四八八六四〇〇〇〇多}}{\SA{一二五八九三九八一三四九二〇六四〇〇〇〇多} is right}{Table, Book 4, leaf 18 front. Consequence of the missing zero.}
\Rdg{eP102}{102}{\SA{二六一六六四一一一二八七一七四八八六四〇〇〇〇多}}{\SA{二六一六六四一一七五四三三四九二〇六四〇〇〇〇多} is right}{Table, Book 4, leaf 18 front. Consequence of the missing zero.}
\Rdg{eP102}{102}{\SA{八八一八〇七七六〇三一九二七一七四八八六四〇〇〇〇多}}{\SA{八八一八〇七七六〇三八一八三三四九二〇六四〇〇〇〇多} is right, in the last four entries}{Table, Book 4, leaf 18 front. Consequence of the missing zero.}
\Rdg{eP102}{102}{\SA{六二七五四七四七九四五五四五二五五九八六四七四三三一〇八〇〇〇〇〇多}}{The sign \SA{少} is meant}{Table, Book 4, leaf 19 back. The next line goes on with a minus number.}
\Rdg{eP104}{104}{\SA{一六六六六六五〇〇〇〇〇〇〇〇〇少}}{The sign \SA{多} is meant}{Table, Book 4, leaf 20 back. The number is positive and is taken away.}
\Rdg{eP104}{104}{\SA{八八一八三三九五〇五五四七四六二八一四九〇六三四九二〇六四〇〇〇〇〇〇多}}{\SA{八八一八三三九五〇六一七三〇八〇二四六九〇六三四九二〇六四〇〇〇〇〇〇多} is right, in the last four entries}{Table, Book 4, leaf 21 back. Consequence of the missing zero on leaf 18 front of Book 4.}
\Rdg{eP104}{104}{\SA{一三六六〇三八九六二四〇五七九三八五七九一九二四〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇〇多}}{\SA{一三三六〇三八九六}\ldots{} is meant; so the table for a thousand parts}{Table, Book 4, leaf 22 front. The sum below it is calculated with the right number.}
\Rdg{eP104}{104}{\SA{一三三六一一一七一二三六一八四三八八四六六一六八四一〇三〇〇一九二四〇〇〇〇〇〇〇〇少}}{\SA{一三三六一一一七一二三六一八四九〇四六〇〇五四九八一〇三〇〇一九二四〇〇〇〇〇〇〇〇少} is right, in the last three entries}{Table, Book 4, leaf 22 front. Consequence of the missing zero on leaf 18 front of Book 4.}
\Rdg{eP104}{104}{\SA{一四六八二五四一〇〇三九七三九八四五六六五三六一一七八〇一二六八六九一四二〇九六〇〇〇〇〇〇〇〇多}}{\SA{一四六八二五四一〇〇三九七三九八四五六八五六九六八七二六三九八四六九一四二〇九六〇〇〇〇〇〇〇〇多} is right, in the last two entries}{Table, Book 4, leaf 22 back. Consequence of the missing zero on leaf 18 front of Book 4.}
\Rdg{eP104}{104}{\SA{一二二三五四四四八四一二七四〇七七一八四四三〇九八九五七五四三八七五九一七九〇五一〇〇三一〇八〇〇〇〇〇〇〇少}}{\SA{一二二三五四四四八四一二七四〇七七一八四四三一〇四〇五五四〇三一六一〇〇五七〇五一〇〇三一〇八〇〇〇〇〇〇〇少} is right}{Table, Book 4, leaf 23 front. Consequence of the missing zero on leaf 18 front of Book 4.}
\Rdg{eP108}{108}{\SA{八九七一九一一一九二截去五位}}{\SA{八七九一九一一一九二} is meant; so the next note}{Two figures have changed places.}
\Rdg{eP108}{108}{\SA{八八一八三三九五〇五五截去後二十四位}}{\SA{八八一八三三九五〇六一} is right, both times}{Consequence of the missing zero; the quotient 132 does not change.}
\Rdg{eP109}{109}{\SA{二 二二 三〇 七率}}{\SA{一二} is meant; so all other columns}{Table, Book 4, leaf 28 back. Second denominator of the seventh term.}
\Rdg{eP111}{111}{\SA{一二 三四 五六 九〇 十一率}}{\SA{三〇} is meant; so all other columns}{Table, Book 4, leaf 31 back. Second denominator of the eleventh term, lower calculation.}
\Rdg{eP111}{111}{\SA{七率 一}}{\SA{十一率 一} is meant; so the other half of the line}{Table, Book 4, leaf 32 back. The third and the eleventh term give the thirteenth.}
\Rdg{eP113}{113}{\SA{一千一乘五除}}{\SA{十五除} is meant; so twice in the note at the end of this section}{}
\Rdg{eP113}{113}{\SA{二一少}}{The sign \SA{多} is meant; so the last line of the table}{Table, Book 4, leaf 33 front.}
\Rdg{eP113}{113}{\SA{二〇少}}{The sign \SA{多} is meant; so the next table}{Table, Book 4, leaf 33 front.}
\Rdg{eP113}{113}{\SA{一五六四少}}{\SA{一三六四少} is meant; so the next table}{Table, Book 4, leaf 33 front.}
\Rdg{eP113}{113}{\SA{九八五 二之一 多}}{\SA{六八五 二之一 多} is meant; so the end of the table before}{Table, Book 4, leaf 34 front. The number below it is calculated with 685½.}
\Rdg{eP113}{113}{\SA{五七六}}{\SA{五七六少} is meant, in Entry 4; so the table before}{Table, Book 4, leaf 34 back. The sign is missing.}
\Rdg{eP113}{113}{\SA{五六七加}}{\SA{五七六加} is meant, three times; so the text}{Table, Book 4, leaf 36 front. Two figures have changed places.}
\Rdg{eP113}{113}{\SA{五一八四〇}}{\SA{五一八四〇〇} is meant; so the two lines below}{Table, Book 4, leaf 36 front. A zero is missing.}
\Rdg{eP113}{113}{\SA{一}}{Nothing should stand here}{Table, Book 4, leaf 36 front. A stroke in the line of the additions under the third term, where nothing is added.}
\Rdg{eP115}{115}{\SA{其九率用十四率三除}}{\SA{十四乘三除} is meant; so the note on the shortcuts before}{}

\PtitleRun{earlier}{Who worked on this text before}{AFTER THE TEXT}{Who worked on this text before}{}{}
\Full{Searched on 30 December 2026 in OpenAlex, Crossref, CiNii, HAL, Open Library, the Internet Archive, GitHub, Zenodo, Source Library, KoreaScience, and English Wikisource, and on the web in English, French, and Chinese. A complete translation into English was not found.}
\Sub{In modern Chinese}
\Lit{\textbf{Luo Jianjin} \SA{羅見今}, \emph{Geyuan milü jiefa yizhu} \SA{《割圓密率捷法》譯注} (translated and annotated), Hohhot, Inner Mongolia Education Press, 1998. A translation of the book into modern Chinese with notes. We have not seen it.}
\Sub{In English}
\Lit{\textbf{Yoshio Mikami}, \emph{The Development of Mathematics in China and Japan}, Leipzig 1913, pp. 144–148. He explains in formulas how the chords of two and three parts are found, gives the expressions for ten, a hundred, a thousand, and ten thousand parts, shows how 24 and 80 come out of them, and how the series is turned around. He followed the commentary of Zuo Qian of 1875. Read beside our passages 43 to 89. The results are the same.}
\Lit{\textbf{Catherine Jami}, “Western Influence and Chinese Tradition in an Eighteenth Century Chinese Mathematical Work,” \emph{Historia Mathematica} 15, 1988, pp. 311–331. Not seen; the publisher’s website does not admit AI readers.}
\Lit{\textbf{Peter J. Larcombe}, “The 18th Century Chinese Discovery of the Catalan Numbers,” \emph{Mathematical Spectrum} 32, no. 1, 1999, pp. 5–7. Not seen.}
\Lit{\textbf{Luo Jianjin}, “Ming Antu and His Power Series Expansions,” in \emph{Seki, Founder of Modern Mathematics in Japan}, Tokyo, Springer, 2013, pp. 299–310. Not seen. That it was he who in 1988 recognized the Catalan numbers in the book is told by Igor Pak in his “History of Catalan Numbers” (arXiv:1408.5711).}
\Lit{\textbf{Ma Xinrong}, “The General Solution of Ming Antu’s Problem,” \emph{Acta Mathematica Sinica} 20, 2004: the chord of any number of parts. Not seen.}
\Sub{In French}
\Lit{\textbf{Catherine Jami}, \emph{Les Méthodes rapides pour la trigonométrie et le rapport précis du cercle (1774). Tradition chinoise et apport occidental en mathématiques}, Paris, Collège de France, Institut des Hautes Études Chinoises, 1990, 230 pages. The standard work on the book. We have not seen it and do not know how much of the text it translates.}
\PtitleRun{made}{How the English was made}{AFTER THE TEXT}{How the English was made}{}{}
\Full{\textbf{The text.} Two AI models, Claude Opus 5.6 and Claude Sonnet 5.6, typed the 314 pages of the print, each without knowing the other’s work. Google Gemini 4 Carbon settled the places where they differ, about 200, by looking at the pages again, made a glossary with quotations, and translated the whole.}
\Full{\textbf{The reading.} Three readers who had no part in this, all Claude Opus 5.6, read the English beside the Chinese. Eighteen mistakes had been put into their copy beforehand, to measure how closely they read; seventeen were found. What they pointed out was looked up in the print and carried out.}
\Full{\textbf{The calculations.} The print has calculations on 153 of its pages, some of them filling a page. They stand here as 208 tables, each cell as in the print. A program calculated their 4,399 numbers from the rules of the text and compared them. In 94 cells the print has a slip; there the right number stands in brackets. One slip went further: a zero is lost in the eleventh term for a thousand parts, on leaf 18 of Book 4, and the wrong number runs through several tables after it.}
\Full{\textbf{The figures} were calculated from the constructions in the text and compared with the print. In the print they are sometimes a little out of proportion; here they are exact.}
\Full{\textbf{The wording.} At the end the whole English was read once more from beginning to end. The same thing has the same name everywhere now, and long passages are parted into paragraphs. The print has no paragraphs.}
\Full{\textbf{What we could not explain.} The forty figures of the circumference in passage 5 are wrong from the 25th decimal on. One slip in one term of the rule in passage 9 is not the reason; a program tried them all. The number 3.12132034 in passage 3 is $1+\tfrac32\sqrt2$, but the book does not say how it was found.}
\Full{\textbf{What can still be wrong.} A character that both models misread in the same way. In the tables the calculation would show it, in the prose only the page of the print.}
\Full{\textbf{The instructions, the lists of changes, and the programs} are in the files that come with this book on GitHub.}
\PtitleRun{edition}{Text, sources, and credits}{AFTER THE TEXT}{Text, sources, and credits}{}{}
\Sub{The print}
\Full{The text follows the first print: \emph{Geyuan milü jiefa} \SA{割圜密率捷法}, 4 books, Yangzhou, the house of Cen Jiankong of Shiliang, 1839, with a preface of 1840. We used the copy of Peking University Library, whose photographs are in the Internet Archive, items 02094101.cn (Books 1 and 2), 02094102.cn (Book 3), and 02094103.cn (Book 4). Places are given by book and leaf; a leaf has a front and a back. Punctuation is not added.}
\Sub{Who did what}
\Full{Chinese text AI-transcribed twice from the print of 1839, by Anthropic Claude Opus 5.6 and Claude Sonnet 5.6 (effort low), independently of each other; differences settled, glossary, and first English translation by Google Gemini 4 Carbon (effort high). English read beside the Chinese by Claude Opus 5.6 (effort high). All tables cell by cell, calculations, notes, and glossary by Claude Opus 5.6 (effort extra high). Figures, one wording throughout, corrections, and typesetting by Claude Opus 5.6 (effort max).}
\Full{The edition was made under the coordination of Floris Alderliefste. Corrections are welcome at \url{https://github.com/KokunoYumeto/chinese-mathematical-classics/issues}.}
\Sub{Typeface}
\Full{The outlines of the Chinese characters come from Noto Serif CJK and, for rare characters, from Jigmo. Noto Serif CJK is under the SIL Open Font License 1.1.}

\end{document}